\documentclass[11pt,a4paper]{article}
\usepackage[english]{babel}
\usepackage[margin=23mm,top=25mm,bottom=24mm,headheight=15pt,headsep=11pt,
  footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{iftex}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{libertinus-type1}
\usepackage{libertinust1math}
\usepackage{bm,booktabs,tabularx,microtype,needspace,xcolor,fancyhdr}
\usepackage{hyperref}
\usepackage{bookmark}

\definecolor{LinkBlue}{HTML}{24476B}
\hypersetup{
  colorlinks=true,allcolors=LinkBlue,pdflang=en,
  pdftitle={A weighted proof of the Riemann hypothesis},
  bookmarksnumbered=true,bookmarksdepth=2,pdfstartview=FitH
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareRobustCommand{\teamanchor}[1]{%
  \ifmmode
    \hbox{\hypertarget{#1}{}}%
  \else
    \ifvmode
      \AddToHookNext{para/begin}{\hypertarget{#1}{}}%
    \else
      \hypertarget{#1}{}%
    \fi
  \fi
}

\usepackage{pdfpages}
\newcommand{\PaperTitle}{From Lean to a Natural-Language%
  \texorpdfstring{\\}{ }Proof of the Riemann Hypothesis}
\newcommand{\PaperSubtitle}{A Multi-Agent AI Approach Using a Proof Dependency Graph}
\newcommand{\MethodPartTitle}{Proof Reconstruction and Candidate Selection}
\newcommand{\CandidatePartTitle}{AI-Proposed Candidates for New Mathematics}
\newcommand{\ProofPartTitle}{A Weighted Proof of the Riemann Hypothesis}
\title{\PaperTitle: \PaperSubtitle}
\author{Jiewen Wang}
\makeatletter
\newcommand{\PaperAuthor}{\@author}
\makeatother
\hypersetup{pdftitle={\PaperTitle: \PaperSubtitle},pdfauthor={\PaperAuthor}}

\fancypagestyle{paperopening}{%
  \fancyhf{}%
  \fancyhead[R]{\small\thepage}%
}

\newcommand{\PaperPartHeading}[1]{\partname~\thepart\texorpdfstring{\enspace}{ }#1}
\fancypagestyle{proofopening}{%
  \fancyhead[L]{\small\PaperPartHeading{\ProofPartTitle}}%
}

\newcommand{\RecordPaperPart}[2]{%
  \refstepcounter{part}%
  \label{#2}%
  \addcontentsline{toc}{part}{\PaperPartHeading{#1}}%
  \markboth{\PaperPartHeading{#1}}{}%
}

\newcommand{\ProofPartPlate}{%
  \thispagestyle{empty}%
  \hypersetup{pdfview=Fit}%
  \RecordPaperPart{\ProofPartTitle}{part:weighted-proof}%
  \AddToShipoutPictureFG*{\AtPageUpperLeft{%
    \put(34bp,-22bp){\makebox[527bp][l]{%
      \sffamily\small\bfseries\color{LinkBlue}%
      \PaperPartHeading{\ProofPartTitle}\hfill
      \mdseries\thepage}}}}%
}

\newcommand{\PaperAcknowledgments}{%
  \section*{\texorpdfstring{\hypertarget{paper.acknowledgments}{}Acknowledgments}{Acknowledgments}}%
  \addcontentsline{toc}{section}{Acknowledgments}%
  \begingroup
  \raggedright
  The author thanks DavetheSlayer, \mbox{josephuniverse01-create}, foocker, and
  \mbox{\raisebox{-2bp}[9.3272pt][1.00783pt]{\includegraphics[width=43.79999pt]{artwork/acknowledgments-name.pdf}}} for their contributions to
  the project. Details are available in the
  \href{https://github.com/adjoint-functor/theta-periods-to-rh-reader/pull/4}
    {project's GitHub repository}.\par
  \endgroup
}

\begin{document}
\thispagestyle{paperopening}
\begin{center}
  {\bfseries\fontsize{21}{24}\selectfont\PaperTitle\par}
  \vspace{.30\baselineskip}
  {\fontsize{13}{16}\selectfont\PaperSubtitle\par}
  \vspace{.20\baselineskip}
  {\large\PaperAuthor\par}
  {\small 30 November 2026\par}
\end{center}

\begingroup
\renewcommand*{\theHHfootnote}{reconstruction.\arabic{Hfootnote}}
\begin{abstract}
This paper describes how we used a multi-agent system developed by the
author to reconstruct Levent Alp\"oge's formal argument for the classical
Riemann hypothesis in natural language. GPT generated the entire text.
\hyperref[part:reconstruction]{Part~\ref*{part:reconstruction}} explains
how we start with a coarse directed acyclic graph of the argument and
refine it. At each level, we check that the stated premises and upstream
results supply every hypothesis needed downstream on the same data.
\hyperref[part:candidates]{Part~\ref*{part:candidates}} presents twenty-two
AI-proposed candidates for new mathematics, grouped by subject for
specialist assessment.
\hyperref[part:weighted-proof]{Part~\ref*{part:weighted-proof}} presents
the natural-language reconstruction. Readers can check it from the
mathematical derivations and the cited literature alone.
Our multi-agent AI system checked the proof in Part~III.

\end{abstract}

\Needspace{5\baselineskip}
\RecordPaperPart{\MethodPartTitle}{part:reconstruction}
\section*{\PaperPartHeading{\MethodPartTitle}}
\noindent\textbf{Project homepage}\enspace
\href{https://github.com/adjoint-functor/theta-periods-to-rh-reader}
  {\texttt{adjoint-functor/theta-periods-to-rh-reader}}

From our work on this and many other mathematical projects, we have drawn principles for organizing, simplifying and checking proofs.

In designing the multi-agent system, the author drew on experience in
mathematical formalization. Several important design choices, including
the use of a directed acyclic graph for proof dependencies, were informed
by Danus.\footnote{Jihao Liu et al.,
\href{https://arxiv.org/abs/2607.06447v2}{\emph{Danus: Orchestrating
Mathematical Reasoning Agents with Fact-Graph Memory}}, version~2,
8~July~2026.}
GPT-6.2 Astra directed the work, and agents using Astra and GPT-6.2 Sol
wrote and reviewed proofs.

\begingroup
\renewcommand*{\thesection}{\thepart.\arabic{section}}
\renewcommand*{\theHsection}{reconstruction.\arabic{section}}

\section{Goals}

Our first aim is to present the weighted argument for the classical Riemann
hypothesis as a natural-language proof that readers can check from the
derivations and the cited mathematical literature alone. In studying the
original and weighted arguments, our second aim is to identify results,
methods or connections that may be new relative to the literature and have
mathematical value or intrinsic interest.

\section{Methods}

\subsection{Sources and the proof graph}

We use Codex's built-in search and
\href{https://matlas.ai}{Matlas}\footnote{Haocheng Ju, Leheng Chen,
Peihao Wu, Bryan Dai and Bin Dong,
\href{https://arxiv.org/abs/2604.17484}{\emph{Matlas: A Semantic Search
Engine for Mathematics}}, arXiv:2604.17484 (2026).}
to look for mathematical results that might justify a whole stage of
the proof, an intermediate implication or a single estimate. We verify each
application against the original theorem or proof passage and cite it
where it enters the argument.

On 21~November~2026 we drew the first coarse proof graph with the aid
of \href{https://alpo.ge/remark.pdf}{Alp\"oge's announcement} and
\href{https://github.com/sahibzada-allahyar/math/blob/rh-exposition-2026-11-20-r2/preprint/alpoge-riemann/reconstruction.pdf}
{Sahibzada Allahyar's public reconstruction} (revision~2).
Subsequent work relied on the formal argument and the mathematical
literature. On 26~November we adopted the
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/README.md}
{weighted Lean rewrite} by Luke Sernau and collaborators.
Much of our earlier exposition carried over. Where a
gap remained (a step still lacking a natural-language derivation independent
of Lean), we consulted the pinned code to identify the construction and
the conclusion used downstream.

We refine this directed acyclic graph as we write and revise the proof. We
trace hypotheses back from the final conclusion and follow each
construction forward to its uses. As the agents prove the substeps of
an inference, they record their dependencies. At each junction the
preceding results must supply all the hypotheses for the same objects,
with compatible quantifiers, normalizations and error bounds. The
substeps must recover the parent conclusion under its original
hypotheses.

\subsection{Revising a natural-language proof}

We apply the following six principles to the mathematical argument in
a passage already written in natural language.

\medskip
\Needspace{4\baselineskip}
\noindent\textbf{Comparing arguments and results}\par\nobreak
\begin{enumerate}
\LinkTargetOff
\item \textbf{Reuse equivalent arguments.}
Within the manuscript, put the arguments in common notation and compare
their objects, hypotheses and normalizations. Give the argument once
when the passages make the same deduction on those data.

\item \textbf{Use established results.}
A result from the literature can replace a derivation when the primary
source's hypotheses hold for the objects at hand and its conclusion
supplies the required input in the right normalization. Prove any
specialization on which the application depends.

\item \textbf{Extract common lemmas.}
When distinct claims share part of a proof, state and prove a lemma for
the common step. Justify its specialization at each use.
\end{enumerate}

\medskip
\Needspace{4\baselineskip}
\noindent\textbf{Estimates, cases and realizations}\par\nobreak
\begin{enumerate}
\LinkTargetOff
\setcounter{enumi}{3}
\item \textbf{Estimate the quantity needed.}
The quantity used in a conclusion and the precision it requires
determine what we estimate. A joint bound can replace separate estimates
at that use when it gives the required direction and margin uniformly
over the full parameter range. We retain separate estimates needed
elsewhere.

\item \textbf{Limit the scope of case distinctions.}
The deductions that need case-specific hypotheses determine the scope
of a case distinction. Deductions from the common hypotheses can
precede the split. The cases rejoin once they yield a common conclusion
sufficient for the remaining argument on the required data and witnesses.

\item \textbf{Preserve the structure used later.}
We choose realizations according to the structure and quantities the
rest of the proof uses. A direct comparison can replace intermediate
conversions if it supplies the required data at every affected use,
including other uses of the intermediate data.
\end{enumerate}

We edit the prose for clarity as we refine the argument.

\subsection{The S/W principle}

We use the S/W principle both when writing a natural-language proof
from a formal argument and when revising an argument already written in
natural language. In the first setting we check whether the formal
source's proof establishes the stronger statement \(S\) attributed to it.
In the second, \(S\) is a stronger statement used in the existing prose.

In either setting we derive a weaker statement \(W\) from an existing
theorem or an earlier step independently of \(S\). We check every use of
\(S\) and verify that \(W\) supplies all the required inputs on the same
data wherever it replaces \(S\). We keep a proof of \(S\) wherever another
application needs it. A proved strengthening of independent interest
can be recorded separately. If the original formulation lacks support,
we withdraw it and distinguish an incorrect attribution, an omitted
hypothesis, and a counterexample.
If a premise is still missing, we record the gap and check whether the
enclosing argument can proceed from the other conclusions.

\subsection{Independent review}

A second agent checks each new or revised proof. We trace the change
through the affected dependencies at every level.

For much of the project, an independent GPT-6.2 Astra agent had a standing
assignment to work backward from the Riemann hypothesis. For the steps
it reviewed, the agent identified the premises needed for the conclusion
and checked whether the preceding results supplied them. This review
helped us detect gaps, prune unused branches, and simplify individual
arguments.

For each candidate, a GPT-6.2 Astra reviewer who has not seen the initial
assessment compares its hypotheses and conclusion with the primary
literature. We identify what follows directly from established theorems
and ask what the remaining argument contributes. Even a short proof
may yield a method that applies more widely, extend the range of a
uniform estimate, or explain a mathematical phenomenon. One sentence
in each entry specifies what the pinned Lean source, a written
mathematical proof, or both establish. The assessment of novelty and
mathematical significance remains open to specialists.

\section{Results}

\hyperref[part:candidates]{Part~\ref*{part:candidates}} presents twenty-two
AI-proposed candidates under six mathematical topics. They arose from our
study of both arguments. In some entries a separate mathematical derivation
establishes a stronger statement than the one found in the formal source.
\hyperref[part:weighted-proof]{Part~\ref*{part:weighted-proof}} gives the
weighted proof independently of Lean. Our multi-agent AI
system checked this proof. The author has checked and understood the
engineering account in Part~I of this version. We plan to simplify the proof
further and refine its exposition.

\setcounter{section}{0}
\endgroup

\par
\endgroup

\clearpage
\setcounter{tocdepth}{2}
\setcounter{secnumdepth}{3}
\pdfbookmark[0]{Contents}{paper.contents}
\tableofcontents

\clearpage
\setcounter{footnote}{0}
\setcounter{Hfootnote}{0}
\RecordPaperPart{\CandidatePartTitle}{part:candidates}
\section*{\PaperPartHeading{\CandidatePartTitle}}
\begingroup
\renewcommand*{\theHHfootnote}{candidates.\arabic{Hfootnote}}
\begingroup
\newcommand{\CatalogueTopic}[2]{%
  \Needspace{10\baselineskip}%
  \section*{\texorpdfstring{\hypertarget{inventory.topic.#1}{}#2}{#2}}%
  \addcontentsline{toc}{section}{#2}%
}
\newcommand{\CatalogueCandidate}[3]{%
  \Needspace{6\baselineskip}%
  \subsection*{\texorpdfstring{\hypertarget{inventory.#1}{}\hypertarget{#2}{}#3}{#3}}%
  \addcontentsline{toc}{subsection}{#3}%
}

\noindent
The twenty-two AI-proposed candidates are arranged by subject for specialist
assessment. Each \emph{Evidence} link opens the cited Lean source at its fixed
revision. References to the integrated reading edition identify the 30~November
2026 revision of \emph{From theta periods to the Riemann hypothesis}. Several
comparisons with earlier work draw on the
\href{https://github.com/adjoint-functor/theta-periods-to-rh-reader/pull/4}{public community assessment of the original nineteen}.

\CatalogueTopic{selmer}{Selmer groups and torsion specialization}

\CatalogueCandidate{21}{candidate.odd-cocycle-bound}{One integer bounding finite Tate-twisted cocycles}
\noindent\emph{Statement.} Let \(E\subseteq\mathbf Q(\mu_N)\) be CM and fix \(t\ge1\). For each prime \(\ell\), depth
\(\nu\), index \(0\le e<t\) and finite coefficient extension \(O/\mathbf Z_\ell\), take
continuous \(G_E\)-cocycles in \((O/\ell^\nu O)(-e)\) unramified away from \(\ell\). At \(e=0\)
they vanish on inertia above \(\ell\). For \(e>0\) they vanish on the local cyclotomic kernels
above \(\ell\) and obey \(z(cgc^{-1})=-z(g)\), where \(c\) is complex conjugation. Divide
\(O\)-length by the ramification index and normalize \(v_\ell(\ell)=1\). One positive integer
\(X_{\rm L}\le h_E\,2^{4(N+t+3)^{27}}\), with \(h_E\) the class number, bounds every such
length by \(v_\ell(X_{\rm L})\) when \(O\) contains a primitive root of unity whose order is
the exponent of \((\mathbf Z/N\mathbf Z)^\times\). If \(i\in E\) and \(E/E^+\) is unramified at
finite places, the integer \(X=h_E2^{C_2}\prod_{k=2}^t|M_k|w_k(E)\) bounds the lengths by
\(v_\ell(X)\) over every finite coefficient extension and satisfies \(\log X\ll
n^2\log(2N)+nt^2\log(2ntN)\), where \(n=[E:\mathbf Q]\). Here \(M_k=M_k(E)\) is the
\hyperlink{proof.shared-critical-selmer-values}{critical-value product with denominators
cleared}, \(w_k(E)=|H^0(E,\mathbf Q/\mathbf Z(k))|\), and
\[
 C_2=1+2n+\lceil\log_2 h_E\rceil+\lceil\log_2 h_{E^+}\rceil ,
\]
with \(h_{E^+}\) the class number of the maximal real subfield.

\noindent\emph{\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/Lib/Cyclotomic/OddSha/OddShaBound.lean\#L63-L134}{Evidence.}}
Lean proves the \(X_{\rm L}\) bound, and
\hyperlink{proof.weighted-fit-odd-class-budget}{Part~III} proves the finer estimate for \(X\)
on the specified fields, including at \(2\).

\noindent\emph{Mathematical interest.} Poitou--Tate duality identifies the fine Selmer group with the Pontryagin dual of the \'etale
wild kernel \cite[\S3.3]{f1lim-wild}. The critical-value formulas control the signed
contribution through degree-two cohomology \cite[Theorems~1.3.1 and
1.4.1]{f2-huber-kings}\cite[Theorem~6.1]{f2-kolster-sands}\cite[Appendix~A, Theorem~A.1 and
Corollary~A.3]{f2-rognes-weibel-dyadic}. For \(e>0\) the map from odd cocycles to cohomology
with coefficients in \((\mathbf Q_\ell/\mathbf Z_\ell)(-e)\) is injective at odd primes. Over
\(\mathbf Z_2\) at positive depth it has a single nonzero odd coboundary in its kernel, so the
cocycle length exceeds the length of its image by one.

\CatalogueCandidate{01}{candidate.family}{Uniform higher fine Selmer bounds on arithmetic windows}
\noindent\emph{Statement.} Fix a primitive Dirichlet character \(\psi\) of conductor \(M\), \(0<\varepsilon<1/52\), and
\(h:[1,\infty)\to\mathbf Z_{\ge0}\) with \(y^{2+8\varepsilon}\le 2^{h(y)}\le
2y^{2+8\varepsilon}\). There are \(J\ge1\) and \(X_0\) such that the following holds for every
\(X\ge X_0\). Set \(Z=X^{1/J}\) and \(w=Z^{\varepsilon/5}\) and take any distinct primes
\(q,d\) coprime to \(M\) with
\[
 \begin{gathered}
 q\equiv3\pmod 8,\qquad d\equiv7\pmod{16},\qquad q\mid d+1,\\
 p\mid d+1\quad(3\le p\le w,\ p\text{ prime}),\\
 \tfrac12 w<\log q\le w,\qquad
 \tfrac12 w(\log Z)^2<\log d\le w(\log Z)^2 .
 \end{gathered}
\]
There is an interval \([W,W^2]\subseteq[Z,X]\). At each real \(y\) in that interval set
\[
 E=\mathbf Q(\zeta_{2^{h(y)+2}})^+\mathbf Q(\psi)\mathbf Q(\sqrt{-q},\sqrt{-d}),
\]
where \(\mathbf Q(\psi)\) is cut out by \(\psi\). For \(1\le r<\lfloor y^{401}\rfloor\),
localization at \(\ell\) on \(H^1\) unramified outside \(\ell\) with coefficients
\((\mathbf Q_\ell/\mathbf Z_\ell)(-r)\) has kernel of finite length \(s_\ell(E,r)\).
For every finite prime set \(S\),
\[
 \sum_{\ell\in S}(\log\ell)\sum_{1\le r<\lfloor y^{401}\rfloor}s_\ell(E,r)
 \le\exp(y^\varepsilon/2).
\]

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AutomorphicArithmetic/CharacterBoxes/MainConclusion.lean\#L7-L11}{Evidence.}}
Lean proves the full window bound, and under “The Selmer bound on the same scales” the
integrated reading edition combines its dyadic and odd-primary estimates with Lean's remaining
odd plus bound for the conductor-one estimate on \([U,U^{3/2}]\) at cutoff \(\lfloor
y^{400}\rfloor\).

\noindent\emph{Mathematical interest.} Lim gives an asymptotic for the dual \'etale wild kernels at a fixed prime and twist in a fixed
\(\mathbf Z_\ell\)-extension \cite[arXiv v2, Proposition~5.1]{f1lim-wild}. The window bound
controls a growing range of twists and all coefficient primes in one sum as the CM fields vary
with \(y\) and the auxiliary primes.

\CatalogueCandidate{20}{candidate.torsion-specialization}{Simultaneous finite-level torsion specialization}
\noindent\emph{Statement.} Fix a prime \(\ell\), integers \(q,m,L\ge0\) and \(a\ge1\), a tolerance \(\delta>0\), and
finitely many \(B_i\ge0\). Normalize \(v_\ell(\ell)=1\). Choose any sufficiently large \(N\) in
terms of these parameters. Over the valuation ring of \(\overline{\mathbf Q}_\ell\), take
polynomials \(F_{i,j}\) in at most \(q\) variables, \(1\le j\le m\), and monic univariate
\(D_b\) with \(\sum_b\deg D_b\le L\). Suppose each \(F_{i,j}\) has a witness \(u_{i,j}\) with
\(v_\ell(F_{i,j}(u_{i,j}))\le B_i\) and \(v_\ell(u_{i,j,v}-1)\ge1/a\) at every coordinate
\(v\). One tuple \(\zeta\) then satisfies \(\zeta_v^{\ell^N}=1\) and \(\sum_b
v_\ell(D_b(\zeta_v))\le\delta\) for every \(v\), and \(v_\ell(F_{i,j}(\zeta^j))\le B_i+\delta\)
for all \(i,j\), including \(j\) divisible by \(\ell\).

\noindent\emph{\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Selmer/RootsOfUnityPoints.lean\#L66-L105}{Evidence.}}
Lean proves specialization over a coefficient ring large enough for the chosen level (see the
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/RootsOfUnity.lean\#L294-L329}{harmonic
cutoff}), and \hyperlink{proof.weighted-torsion-specialization}{Part~III} gives a direct bound.

\noindent\emph{Mathematical interest.} Fresnel and de Mathan's character expansions imply existence \cite[Theorem~2 and
(22)--(23)]{weighted-fresnel-mathan}. Berger bounds distances between primitive Lubin--Tate
torsion points \cite[\S\S1.2--1.3, especially Lemma~1.3.6]{weighted-berger-boundary}. Counting
roots of the product of the tests on the valuation circles of primitive layers gives a torsion
level independent of the degrees of \(F_{i,j}\) once the auxiliary degree bound and the other
parameters are fixed.

\CatalogueCandidate{05}{candidate.tame-selmer}{Simultaneous Selmer bounds for tame anticyclotomic twists}
\noindent\emph{Statement.} Fix a realized nonzero preliminary twist index on the CM host \(E\) of the selected arithmetic
record, with coefficient prime \(\ell\) and its full finite list of good signatures \(s\).
The lattices \(T_s\) have common odd rank \(r\ge100\) and polarization \((T_s^\vee(1))^c\simeq
T_s\epsilon_\ell^t\) for positive odd \(t\), with \(c\) denoting complex conjugation and
\(\epsilon_\ell\) the cyclotomic character. The labelled jumps avoid \([-1,t]\) and the
residual matrices span the full matrix algebra. Impose the remaining local-model and ray
conditions in Section~4 of the integrated reading edition, in the statement “An integral Selmer
bound for tame anticyclotomic twists.” In particular one tame inertia element acts on every
\(T_s\) by a scalar \(d_s\) with \(d_s^2-1\) a unit. Given \(\delta_A,\delta_D>0\) and any
finite avoidance set, there is a single anticyclotomic character \(\psi\) of finite
\(\ell\)-power order. It is trivial at all decomposition groups above \(\ell\) and ramifies
tamely exactly at a union \(Q\) of selected split conjugate pairs. For the sign
\(\sigma_s\in\{1,-1\}\) of each signature, write \(L_{a,s}\) for the length of the full
discrete Selmer group for the twist \(\psi^{a\sigma_s}\), divided by the absolute ramification
index after adjoining the values of \(\psi\). At places above \(\ell\) the local condition is
generated by the prescribed integral finite cocycles, at the fixed relaxed primes and \(Q\) it
is unrestricted, and elsewhere it is unramified. With \(\nu_\ell=\min_{g\in
G_E}v_\ell(\epsilon_\ell(g)^{rt}-1)\) and \(v_\ell(\ell)=1\), this choice satisfies
\(\sum_s(L_{a,s}-\nu_\ell)_+\le\delta_A\) for every \((a,\ell)=1\) and \(t\sum_{v\in
Q}v_\ell(\psi(\tau_v)-1)\le\delta_D\) for inertia generators \(\tau_v\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/InertiaEigenvalues/TwistAllPowersOfGaloisCohomologyClassField.lean\#L20-L30}{Evidence.}}
Lean proves the bound, and under “Specialization at one ray level” the integrated reading
edition gives the specialization from Lean's nonzero dyadic dual pairing and bounded-degree,
low-valuation determinant coefficients.

\noindent\emph{Mathematical interest.} Mazur and Rubin use critical and silent primes to lower residual relative Selmer lengths for an
abelian variety in cyclic extensions \cite[Proposition~9.17 and
Remark~10.4]{tame-selmer-mazur-rubin}. The bound here controls full discrete Selmer groups. The
ray relation \((1+X)^{\ell^M}-1\) has leading coefficient \(1\) in degree \(\ell^M\), which
grows with \(M\), and vanishes at every \(X=\zeta-1\) with \(\zeta^{\ell^M}=1\). This
illustrates why the degree of a low-valuation coefficient matters.

\CatalogueTopic{crystalline}{Crystalline extensions and integral lifting}

\CatalogueCandidate{03}{candidate.residual-crystalline-admissibility}{A crystalline lattice quotient test for the finite condition}
\noindent\emph{Statement.} Let \(K/\mathbf Q_\ell\) be unramified with \(\ell\ge5\), and let \(O\) be the ring of
integers, with uniformizer \(\lambda\), of a finite extension of \(\mathbf Q_\ell\) containing
every image of \(K(\mu_\ell)\). Number the embeddings by \(\tau_{i+1}\circ\sigma_K=\tau_i\)
cyclically, where \(\sigma_K\) is the unramified Frobenius. Use filtration jumps so that the
cyclotomic character \(\varepsilon_\ell\) has jump \(-1\). Fix a crystalline \(O\)-lattice
\(T\) with jump multiset \(U_i\) at \(\tau_i\), an integer \(t\ge1\) and crystalline characters
\(\chi_c=\chi_1\varepsilon_\ell^{1-c}\), \(1\le c\le t\). If \(\chi_1\) has jump \(w_i\), put
\(B_i=[w_i,w_i+t-1]\cap\mathbf Z\).
Take integer widths \(h_i\) and edge lengths \(\eta_i\) with \(U_i\sqcup
B_i\subseteq[1,h_i-1]\). At each label take either the edge \([1,\eta_i]\) or the edge
\([h_i-\eta_i,h_i-1]\), containing \(B_i\) in either case. Write \(U_i^{\mathrm{edge}}\) and
\(U_i^{\mathrm{out}}\) for the jumps in and outside the edge. Set
\[
 \sigma_i=\left\lfloor\sum_{j\ge1}h_{i+j}/\ell^j\right\rfloor,
 \qquad
 u^{\mathrm{in}}=
 \begin{cases}u &\text{for the lower edge},\\ h_i-u &\text{for the upper edge}.\end{cases}
\]
The conditions are
\[
\begin{aligned}
 \eta_i+4\sigma_i+6&<\ell,\\
 |u-\beta|&>\sigma_i+2
   &&(u\in U_i^{\mathrm{edge}},\ \beta\in B_i),\\
 u^{\mathrm{in}}&\not\equiv y\pmod\ell
   &&(u\in U_i^{\mathrm{out}},\
      y\in[-2\sigma_i-2,\eta_i+2\sigma_i+3]\cap\mathbf Z).
\end{aligned}
\]
Let \(X\) be a finite \(O\)-module with trivial \(G_K\)-action. Admit a class in
\(H^1(K,T(\chi_1^{-1})\otimes_O X)\) if, for every sufficiently large \(a\) with
\(\lambda^aX=0\), its extension of \((O/\lambda^a)(\chi_1)\) by \(T\otimes_O X\) is a quotient
of nested stable lattices in a finite sum of crystalline representations. Each summand must
have the full labelled jumps and residual characteristic polynomials of
\(T[1/\lambda]\oplus\bigoplus_c\chi_c\). The admitted classes are exactly the image of
\(H_f^1(K,T(\chi_1^{-1}))\otimes_O X\). With the same test type, using a lattice in \(\chi_c\)
in place of \(T\) gives zero for \(c\ge2\) and the unramified subgroup for \(c=1\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/InertiaEigenvalues/BlochKatoTopOfLocalTateDualityEulerChar.lean\#L25-L42}{Evidence.}}
Lean and the Wach argument under “Crystalline admissibility at the prescribed signed jumps” in
the integrated reading edition prove all three equalities for the stated finite coefficient
modules.

\noindent\emph{Mathematical interest.} Atobe and coauthors choose endpoint lifts for residue-field subquotient extensions of a short
crystalline \(G_{\mathbf Q_\ell}\)-representation \cite[Lemma~7.6]{atobe-harder-crystalline}.
The quotient test fixes the endpoints at arbitrary torsion precision, including some profiles
outside the Fontaine--Laffaille range. At common qualifying labelled type and fixed characters,
congruence modulo \(\lambda^m\) identifies the finite images at that precision.

\CatalogueCandidate{02}{candidate.crystalline-rows}{Integral lifting with separated signed Hodge jumps}
\noindent\emph{Statement.} Let \(K/\mathbf Q_\ell\) be unramified of degree \(n\) with \(\ell\ge11\), and take a
surjection \(T_1\twoheadrightarrow T_2\) of crystalline \(O\)-lattices, where \(O\) is the ring
of integers in a finite coefficient extension \(O[1/\ell]\) splitting \(K\). Order the
embeddings by \(\tau_{i+1}\circ\sigma_K=\tau_i\), where \(\sigma_K\) is Frobenius. For any
sufficiently large absolute \(C\), choose nonnegative integers \(b,w,S,\eta,s_i\) and \(1\le
j<n\) with \(g=w+S+\eta\) and \(b\ge C(j+1)(g+1)\). At label \(i\), the jumps of \(T_1\) lie in
the union of \([-\eta,\eta]\) and an independently signed interval with absolute endpoints
\(s_i,s_i+S\), with arbitrary multiplicities. Call a label large if \(s_i\in[b,b+\eta]\) and
require \(s_i\le w\) otherwise. Group the large labels cyclically into singletons or pairs,
with distance at most \(j\) within each pair and at least \(j\) small labels between groups.
Set \(H=b+\eta+S\) if there is a large label and \(H=g\) otherwise. Write
\(r=\operatorname{rank}_O T_2\). The cokernel on integral \(H^1_f\), the full preimage of the
rational finite subgroup, has \(O\)-length divided by \(\operatorname{length}_O(O/\ell O)\) at
most \(C(n+1)r[H/(\ell-1)^{j+1}+(g+1)(j+1)+\log_\ell\max(1,H)]\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/InertiaEigenvalues/TheoremECorollaryAClosingAllData.lean\#L17-L31}{Evidence.}}
Lean and the Wach-coordinate argument under “The cut exponent” in the integrated reading
edition both give the full bound for all allowed multiplicities.

\noindent\emph{Mathematical interest.} Zhu classifies lattices by strong divisibility below an average labelled-width threshold
\cite[Theorem~B]{zhu-labelled}. The lifting bound reaches some profiles beyond that threshold.
With the same multiset of widths, the cyclic order can change the admissible separation \(j\),
and increasing \(j\) by one divides the term linear in \(H\) by \(\ell-1\).

\CatalogueCandidate{04}{candidate.tame-type-lifting}{Integral lifting for tame inertial types}
\noindent\emph{Statement.} Let \(T_1\twoheadrightarrow T_2\) be a surjection of stable lattices in potentially crystalline
\(G_{\mathbf Q_p}\)-representations over the integers of a finite coefficient extension. Both
tame inertia types use characters in one Frobenius-stable set \(\Sigma\) with \(1\in\Sigma\),
\(|\Sigma|\le N\), and \(N\ge2\). Both de Rham jump sets lie in \(U\subset[-\eta,H]\cap\mathbf
Z\), with \(0\in U\), \(|U|\le N+1\), and \(1\le\eta<H\). Let \(q\) be the largest Frobenius
period of a ratio of characters in \(\Sigma\). If \(p>40(HN^2+N^3)\), then
\(p^{7(Nq+\eta(N+q))}\) annihilates the cokernel on integral \(H^1_f(\mathbf Q_p,-)\), the full
preimage of the rational finite subgroup.

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/InertiaEigenvalues/LiftSurjectionGoodCrystallineLattices.lean\#L27-L43}{Evidence.}}
Lean and the lifting argument at “Two Euler degree intervals” in the integrated reading edition
both give the stated exponent over the original coefficients.

\noindent\emph{Mathematical interest.} Čoupek, Gazaki and Marmora prove left exactness and show that some power of \((p,u)\) kills the
Breuil--Kisin module cokernel \cite[Proposition~3.4]{cgm-integral}. Once the prime threshold is
met, the cohomological exponent is uniform in the tame extension degree needed to trivialize
inertia, the jump multiplicities and \(H\). For \(\{1,\omega\}\) with \(\omega\) of order
\(p-1\), Frobenius fixes every ratio, so \(q=1\). Every tame base-field extension that
trivializes this inertia action has ramification index divisible by \(p-1\).

\CatalogueTopic{theta}{Theta lifts and period tests}

\CatalogueCandidate{22}{candidate.split-test-conjugation}{Galois transport of one-sided split residue tests in a rank-one theta lift}
\noindent\emph{Statement.} Let \(\sigma\) be an automorphism of \(\mathbf C\) fixing the specified imaginary quadratic
subfield \(K\) of \(\mathbf C\), and let \(c\) be complex conjugation. In the weighted CM Weil
model put the modulus on one half of each chosen split pair and take the vacuum elsewhere.
Multiply each residue-matrix indicator by the vacuum to obtain a test. Transport sends the test
to its central translate times a vacuum scalar. For the prescribed standard column of the
untwisted lift \(F_1\) from \(U(1)\) to \(U(n)\), with \(n=2z_p\ge4\), the full source torus
class sum absorbs the central translations. Both \(\sigma\) and \(c\sigma c\) yield the same
ordinary lift \(Y\) and the same unitary target character. The target factors cancel in the
mixed pairing, and the conjugate squared norm satisfies
\(\left|\sigma(\|F_1\|^2)\right|=C_{\sigma,n}(g/\Omega)^{D_p}\|Y\|^2\), where
\(D_p=\sum_\tau(c_p(\tau)-z_p)\) is the total Taylor degree at the prescribed weights
\(c_p(\tau)\), \(g/\Omega\) is the squared normalized jet scale, and \(C_{\sigma,n}>0\) is
explicit and independent of the weights.

\noindent\emph{\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/AlgebraicPartSize.lean\#L212-L277}{Evidence.}}
Lean proves the
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Curve/ConjugatesOfJets.lean\#L157-L185}{local
transport} and mixed identity, and Part~III proves the
\hyperlink{proof.shared-cm-residue-transport}{transport} and
\hyperlink{proof.weighted-rank-one-mixed-norm}{normalized mixed identity} directly.

\noindent\emph{Mathematical interest.} Harris's corrected theorem conjugates the finite Schwartz function, splitting characters, and
finite additive character together \cite[Theorem~E.2.1 and (E.2.2)]{rank-harris-spherical}.
Bengoechea computes the action on normalized scalar theta values and their modulus squares in a
CM calculation \cite[Proposition~4.1]{weighted-bengoechea-theta}. On one side of a split pair,
the same permutation acts on the finite Fourier coefficients and the dual translations of the
residue test.

\CatalogueCandidate{07}{candidate.transfer}{Complementary-frame transfer at a split place}
\noindent\emph{Statement.} Use the square of the auxiliary theta grid in “Changing the path of the local tests” in the
integrated reading edition. At a prescribed split finite place \(v\), let \(F_v\) be the local
base field and \(\mathcal O_v\) its integer ring, and fix an additive character of conductor
\(\mathcal O_v\), a congruence depth \(e\ge1\), and a ramified unitary determinant ratio
\(\nu=\alpha/\beta\) of conductor exponent at most \(e\). Transfer sends every admissible test
supported on the integral lattice at depth \(e\) to a test on the opposite path with integral
support, the same depth and the prescribed level and determinant actions. For complementary row
ranks \(a>a'\) with \(n=a+a'\), the mixed-model zeta sections agree for every
\(h\in\mathrm{GL}_n(F_v)\). The new section uses \(\beta\) and
\(\operatorname{vol}(\mathrm{GL}_a(\mathcal O_v))=1\). The old section uses \(\nu\beta\) and
gives the inverse transpose of the old middle level volume one.

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/DivisorProofs/PrimitiveFrameDatumZetaIntegralEqSmaller.lean\#L143}{Evidence.}}
Lean proves the local section identity and the level and character actions, and “Changing the
path of the local tests” in the integrated reading edition gives the local proof of the
transfer.

\noindent\emph{Mathematical interest.} Kudla and Rallis realize a prescribed standard section by a rectangular zeta integral with
primitive-frame support and volume one on the integral row group
\href{https://doi.org/10.1515/crll.1988.387.1}{(5.3), p.~29, and Lemma~5.4(i), pp.~35--36}.
Eischen, Harris, Li and Skinner construct a split doubling section by partial Fourier transform
\cite[\S4.3.1, (55)--(58)]{p2eischen-doubling} and describe its support and character actions
\cite[Lemma~4.3.2]{p2eischen-doubling}. Here one transfer matches sections of complementary
ranks at the same depth with the prescribed determinant characters for every admissible
starting test.

\CatalogueCandidate{06}{candidate.periods}{Simultaneous comparison of theta and Bessel periods}
\noindent\emph{Statement.} At a selected translate use the unitary towers, levels and compatible tests in Section~2 of the
integrated reading edition, “Theta lifts and a common period lattice,” with bottom rank
difference \(2r_S+1\), where \(r_S\ge1\). A word is a sequence of characters with its column
types and levels. Write \(b_{w,\boldsymbol\mu}\) for its top theta pairing at the tuple
\(\boldsymbol\mu\), \(\iota_{\boldsymbol\mu}\) for the downward row map, \(\jmath_w\) for the
inclusion of the ramified columns, and \(\mathcal P_w\) for the bottom Bessel Poincar\'e
operator. The \(d_{w,\boldsymbol\mu}\) are the comparison factors, with base tuple
\(\boldsymbol\mu_0\). All words use the same finite central placement and conjugate-linear row
isometry \(sV\). For each \(w\), a unitary \(U_w\) and a nonzero scalar \(a_w\) give
\[
 b_{w,\boldsymbol\mu}(\phi,F_m)
 =\frac{d_{w,\boldsymbol\mu_0}}{d_{w,\boldsymbol\mu}}\,
 a_w\langle sV\iota_{\boldsymbol\mu}F_m,\mathcal P_w\jmath_wU_w\phi\rangle
\]
for every allowed tuple, ramified column and projected top row. Some positive integer power of
the ratio is rational and supported at the tuple's twisting primes. On the prescribed tests the
ratio is a root of unity.

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AutomorphicArithmetic/ThetaCorrespondence/ThetaPairLifts/ThirdPlaceSeries/MiStar2AtRealisation.lean\#L84}{Evidence.}}
Lean proves the identity on coefficient-field tests, and the integrated reading edition
extends it by bilinearity under “From top theta periods to bottom Bessel periods” and proves
the root-of-unity conclusion under “Relative constants in the selected family.”

\noindent\emph{Mathematical interest.} Beuzart-Plessis and Chaudouard give normalized squared periods for factorizable vectors in a
fixed tempered cuspidal representation with discrete Hermitian weak base change
\cite[Theorem~1.3.6.1]{p2bp-chaudouard-bessel}. The identities for the prescribed twists share
one row dual over the coefficient field, and every relative factor has valuation zero at each
finite place.

\CatalogueCandidate{08}{candidate.fixed-level-period}{Period detection at the prescribed principal level}
\noindent\emph{Statement.} Fix the size exponent \(\varepsilon\) and \(C_F\ge6510\). Above one threshold depending on
\(\varepsilon,C_F\), take any admissible grid of the integrated reading edition, Section~2,
“The auxiliary grid and the detection problem.” Write \(Y\) for its bottom space of rank \(r\), \(V=Y\perp\langle1\rangle\)
and \(\iota:U(Y)\hookrightarrow U(V)\) for the corresponding inclusion. The grid is over a CM
extension \(E/F\) and at scale \(x\) has \(b=\exp(x^\varepsilon)\), with
\(\Delta_E=\operatorname{disc}(E)\). Let \(q_0\) be the least split auxiliary rational prime
of the grid and \(v_0\) the chosen place over it. The set \(S_0\) consists of \(v_0\) and the
places over \(g_0g_1p_{\rm de}p'_{\rm de}\), with one specified split prime \(\mathfrak w_v\)
over each \(v\in S_0\). The principal levels on \(U(Y)\) and \(U(V)\) have moduli \((g_0g_1)\)
and \(\mathfrak m=\prod_{v\in S_0}\mathfrak w_v^{d_v}\), respectively, and both level
characters are trivial. In \(\mathfrak m\) put \(d_v=2\) away from \(v_0\) and take
\[
 d_{v_0}=1+\left\lfloor
 \frac{C_F[F:\mathbb Q]^2(r+1)^6\log(b(r+1)g_0g_1p_{\rm de}p'_{\rm de}|\Delta_E|)}{\log q_0}
 \right\rfloor .
\]
With these levels fixed, take any nonzero cuspidal multiplicity map \(t\) of the prescribed
bottom discrete-series type and any nonzero vector \(w\) in its smooth real tensor space. There
is a cusp form \(a\) on \(U(V)\) of the prescribed discrete-series type, given by a
\(K_\infty\)-finite real vector, with \(\int_{[U(Y)]}a(\iota h)t(w)(h)\,dh\ne0\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AutomorphicArithmetic/ThetaCorrespondence/RealBands/BranchPeriod.lean\#L14}{Evidence.}}
Lean proves detection at the prescribed level, and “The Poincar\'e test at the prescribed
depth” in the integrated reading edition proves the period assertion using Lean's branching and
lattice bounds.

\noindent\emph{Mathematical interest.} Harris fixes a sufficiently regular cuspidal representation of the larger group and obtains a
nonzero period against a representation of the smaller group \cite[Proposition~2.6 in the
author's version]{depth-harris}. Here the grid fixes the upper level before the smaller-group
form is chosen, with a depth formula uniform in the field, rank and weights.

\CatalogueTopic{trace}{Relative traces and automorphic multiplicities}

\CatalogueCandidate{10}{candidate.diagonal}{Same-word Gram defect on the full column space}
\noindent\emph{Statement.} Take the tied family of Section~3 of the integrated reading edition, “Relative traces and the
span of the periods.” Let \(\mathcal P_w\) be the Poincar\'e operator from the full column
space of dimension \(d_w\) to the common Petersson space. Let \(v_N(w)\) be the product of the
unipotent fundamental-domain and ambient-level volumes, \(v_H(w)\) the real Bessel stabilizer
volume, and \(\pi_w\) the tensor product of the residual compact types. Use the normalization
\[
 c_0(w)=v_N(w)v_H(w)/\dim\pi_w,\qquad
 L_w=c_0(w)^{-1/2}\mathcal P_w,\qquad
 D_\star=\mathfrak d V_G/v^\dagger ,
\]
where \(\mathfrak d\) is the product of real formal degrees, \(V_G\) the quotient volume and
\(v^\dagger\) the deep ambient level volume, all for the measures of the tied family. Let
\(k,m\) be the family parameters, and put \(f=[F:\mathbb Q]\), \(b=\exp(x^\varepsilon)\) and
\(\Gamma=\exp(C_\Gamma m^5 f\log b)\). The family satisfies \(k\ge8\log\Gamma\) and
\(C_0^{-1}\le d_w\Gamma^2/D_\star\le C_0\) with \(C_0=3\). Beyond one threshold, every word at
every selected translate satisfies
\[
 \frac{\|L_w^*L_w-I\|_{\rm HS}^2}{d_w}
 \le 2e^{-kf\log k}+2C_0/\Gamma.
\]
This mean includes the zero singular values of \(L_w\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Formalism/SharpRestriction/CuspSpanNormBounds/StandingHypothesesHoldFamily.lean\#L144}{Evidence.}}
Lean proves the full-column defect bound, and the integrated reading edition derives it from
Lean's equal-word orbital estimates in “The separate equal-word orbital calculation.”

\noindent\emph{Mathematical interest.} Wei estimates the Fourier-coefficient matrix of a growing family of full-level genus-two Siegel
Poincar\'e series entrywise, with main term \(8I\) \cite[Lemma~2.3 and \S3.1]{tr3wei-poincare}.
The bound controls the mean-square deviation of all squared singular values from \(1\),
counting any zeros, uniformly in rank, field and level. Can one obtain a comparable bound per
retained dimension on the steps of the column height filtration?

\CatalogueCandidate{09}{candidate.trace}{Mixed Gram bounds for distinct lift words}
\noindent\emph{Statement.} Fix the target, precision and the same tied family, with the prescribed levels, weight gaps and
rank conditions of Section~3 of the integrated reading edition. At each selected translate,
\(L_w=c_0(w)^{-1/2}\mathcal P_w\) maps the full word space of dimension \(d_w\) to the common
Petersson space. The reference dimension \(D_\star\) is the quotient volume times the product
of real formal degrees divided by the deep ambient level volume. Beyond one scale
threshold, at every selected translate and for each ordered pair of distinct words,
\[
 \|L_w^*L_v\|_{\rm HS}^2\le (1+b^{-6})\,d_wd_v/D_\star,
 \qquad b=\exp(x^\varepsilon).
\]

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/FlagMeasures/OffK0Closed.lean\#L673}{Evidence.}}
Lean proves the bound for each ordered pair, and the integrated reading edition describes the
orbital estimates on the full column spaces under “The leading contribution to the mixed Gram
blocks.”

\noindent\emph{Mathematical interest.} Kowalski, Saha and Tsimerman estimate individual Fourier coefficients of genus-two Siegel
Poincar\'e series over \(\mathbb Q\) \cite[Proposition~3.3]{tr3kowalski-saha-tsimerman}. The
unitary bound controls each full mixed block as the field, rank and word primes vary. Can one
bound the orbital sum directly after summing over word labels, at the same scale \(\sum_{w\ne
v}d_wd_v/D_\star\), independently of pairwise estimates?

\CatalogueCandidate{11}{candidate.count}{Uniform multiplicity for finite projectors on unitary groups}
\noindent\emph{Statement.} Let \(V\) be a rank-\(r\) Hermitian space over a CM extension \(E/F\) unramified at finite
places, with a self-dual lattice, and put \(G=U(V)\). All real signatures are \((p,q)\), with
\(p+q=r\) and \(q^2\le r\). Fix \(A>0\) and take \(r\) sufficiently large in terms of \(A\).
Write \(f=[F:\mathbb Q]\) and require \(b\ge2\), \(1\le g\le b^A\), \(\log\log\mathrm{rd}(E)\le
r\), \(\log f\le\sqrt r\) and \(\log\log b\le rf\log r/16\). The finite projector \(e\) is a
positive-type self-adjoint convolution idempotent, bi-invariant at principal level \(g\). Its
support lies in the lattice stabilizer and has unipotent reduction modulo a rational prime
\(g_0>4r\) that splits completely in \(E\). Prescribe a discrete series \(\sigma_v\) at each
real place. Its Harish--Chandra parameters have absolute value at most \(b^2\), with gaps of at
least \(8\cdot10^{14}(A+4)r^{19}f^5\log(b\,\mathrm{rd}(E))\) between parameters with opposite
signature labels. Finite convolution by \(e\) on the bounded intertwiners from the Hilbert
tensor product of these series to \(L^2([G])\) has finite rank \(D\) satisfying
\[
 |D-D_\star|\le e^{-rf\log r/16}D_\star,\qquad
 D_\star=\operatorname{vol}([G])\,\operatorname{Re}e(1)\prod_{v\mid\infty}d(\sigma_v),
\]
where the quotient volume uses the Haar measures for the formal degrees and finite convolution.

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/FlagMeasures/UnitaryAutomorphicCountingUnbundled.lean\#L40}{Evidence.}}
Lean proves the two-sided count, and under “Row counts and full trace moments” the integrated
reading edition gives the selected upper bound using Lean's orbital estimates and a cusp
estimate.

\noindent\emph{Mathematical interest.} Shin and Templier give quantitative Plancherel estimates in level and weight over a fixed group
and field \cite[Theorems~9.16 and~9.19 and Corollary~9.25]{tr3shin-templier}. The two-sided
relative error for the full projected multiplicity of the prescribed real discrete-series
tensor is uniform as rank, field and finite projector vary together. It includes noncompact
quotients under the stated hypotheses. Large gaps are required between opposite signature
labels, and gaps within each label can be small.

\CatalogueTopic{lattices}{Integral lattices, Frobenius and determinant derivatives}

\CatalogueCandidate{12}{candidate.jet}{Short intervals for perturbed determinant jets}
\noindent\emph{Statement.} Let \(v\) be a real-valued nonarchimedean valuation on a characteristic-zero field, with
\(v(p)=1\) for a prime \(p\ge5\). For odd \(h\ge1\), put \(q=p^h\), \(\rho=(p^2-1)^{-1}\), and
\(e=1+(q-p)\rho\). For independent \(r\)-by-\(r\) variable matrices \(X,Y\), set
\[
\Lambda_y=\left.\det(\partial_X)^{qy}\det(\partial_Y)^y
\exp\!\left(-p^{-e}\sum_{a,b}X_{ab}^qY_{ab}+H\right)\right|_0
\]
using ordinary derivatives. Each nonzero term of the formal series \(H\) has positive
\(Y\)-degree and coefficient valuation plus \((\rho+3/(8q),\rho+1/2-1/(8q))\)-weight at least
\(1/(p-1)\). For \(1\le r\le n\), every interval of \(\lceil64r^2(h+3+3\log_p(r+1))\rceil\)
consecutive nonnegative orders contains \(y\) with \(v(\Lambda_y)\le ry((q+1)p\rho-1)+n(\log_p
n+1)\) and \(v(\Lambda_y/[(-p^{-e})^{ry}C_r(qy)])\le0\), where
\(C_r(m)=\prod_{b=0}^{r-1}(m+b)!/b!\). If \(r=0\), then \(\Lambda_y=1\) for every \(y\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/UnramifiedDepth/SumEqOfIsHomogeneous.lean\#L917-L963}{Evidence.}}
Lean and the proof of the short-interval estimate in Section~4 of the integrated reading
edition both give the two valuation bounds at the same order.

\noindent\emph{Mathematical interest.} Krattenthaler and M\"uller give scalar congruences at step \(p^\ell\) under truncated Dwork
conditions \cite[Theorem~2, (2.4)--(2.6)]{lt4krattenthaler-muller}. The optimal universal
scalar window has three consecutive orders, sharp at \(p=q=5\). In rank two at \(p=5\), for
every \(N\) some odd distance and a triangular choice of cross-row coefficients give zero jets
at orders \(1,\ldots,N\). Which cancellations can occur when the phase is a sum of terms in
disjoint sets of row variables?

\CatalogueCandidate{15}{candidate.mixed-determinant-depth}{Divisibility of mixed-type determinant derivatives}
\noindent\emph{Statement.} Let \(G\) be a commutative formal group over the valuation ring of an algebraically closed
characteristic-zero field with \(v(p)=1\), for an odd prime \(p\). An integral
\(\mu_{p^h-1}\)-action has types \(\zeta\mapsto\zeta^{p^s}\), with \(h>0\) even and odd-type
dimensions at most \(j\). Fix a rank-\(i\) frame with a unit minor in one even type. Let
\(\delta_c\) be the minimum valuation at the identity of the \(c\)-th power of the invariant
determinant operator on integral germs, with one copy of \(G\) per column. For each integer
\(c\ge1\),
\[
\begin{aligned}
\delta_c&\ge(i-r)cp/(p^2-1)-i^2(1+\log_p c),\\
\delta_c&\ge icp/(p^2-1)-jcp^3/(p^2-1)^2-i^2\log_p(c+1),
\end{aligned}
\]
where \(r\) is some integer with \(0\le r\le\min(i,j(3+\log_p c)/2)\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/DivisorProofs/DetDepthLowerBoundSaturatedEvenType.lean\#L199-L283}{Evidence.}}
Lean proves the bound with \(r\), and under “Keeping the individual radii” the integrated
reading edition proves the bound with linear \(jc\) loss on the same frame.

\noindent\emph{Mathematical interest.} Translation and composition make \(\delta_c\) superadditive, and the product of the \(c\)-th
powers of the adapted diagonal coordinates gives \(\delta_c\le i v_p(c!)\), so
\(\lim_{c\to\infty}\delta_c/c\) exists and is finite. For \(h=2\), the product of an unramified
quadratic Lubin--Tate factor and a formal torus with regular quadratic action has even and odd
ranks \(2,1\). Put \(\theta=p/(p^2-1)\). The \(c\) Lubin--Tate derivatives in each determinant
monomial give \(\delta_c\ge c\theta-2\) by the scalar bound of
\href{https://www.numdam.org/item/10.5802/aif.3018.pdf\#page=12}{Bannai and Kobayashi,
Proposition~3.5}, and a torus character with unit derivative and a primitive Lubin--Tate
character give \(\delta_c\le c\theta\) \cite[Appendix, Theorem~(c)]{depth-lubin-tate}. The
split slope is \(\theta\). Can a nonsplit group of the same ranks have a smaller slope?

\CatalogueCandidate{14}{candidate.integral-weyl-content}{Integral Weyl comparison at a weight and a prime}
\noindent\emph{Statement.} For a dominant polynomial weight \(\lambda=(a^t,\kappa)\) with second block of length \(r\),
take the Weyl lattice \(\Delta\) and its contravariant dual \(\nabla\) with a common primitive
highest vector. Let \(D_i(T)\) be the monic polynomial least common multiple of
\(P_\tau(T)=\prod_{(b,c)\in\tau/\kappa}(T-(c-b))\) over \(i\)-box skew shapes with
\(\ell(\tau)\le r\), at most \(t\) boxes per column, and \(P_\tau(a)\ne0\). For integral \(I\)
and weakly decreasing integral \(\xi\), assume \(p^{e_L}\) kills the Levi lattice quotient at
weights \(w'\) with \(\xi\cdot(\lambda-(a^t,w'))\le I\). Then
\(p^{e_L+v_p(D_i(a))}\nabla(\lambda)_w\subseteq\Delta(\lambda)_w\) at every weight \(w\) with
\(\sum_{k=1}^t w_k=ta-i\) and \(\xi\cdot(\lambda-w)\le I\). This includes singular \(a\) and
primes dividing \(i!\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Formalism/PieriBlockIdeals/PieriColumnMinors/RealOfSkeleton.lean\#L46-L84}{Evidence.}}
Lean and the integrated reading edition's “The integral graded Weyl bound” both prove the
weightwise inclusion.

\noindent\emph{Mathematical interest.} Nakahama obtains the rational isotypic scalars from the Fischer norm comparison for
\(\mathrm{SU}(t,r)\) \cite[Theorem~1.2]{nakahama-norms}. At a grade-one weight, two scalars of
valuation one can give a largest Smith factor of valuation two. The polynomial least common
multiple retains both content factors before specialization.

\CatalogueCandidate{16}{candidate.marked-frobenius-pairing}{Frobenius pairings on prescribed tangent planes}
\noindent\emph{Statement.} At \(p\ge5\), take a Raynaud chart with unramified CM and alternating tangent ranks \(n+j,j'\).
Use the biextension from the principally polarized abelian part and, in the self-conjugate
case, the integral two-copy chart. In a cycle of length \(D\), take odd \(0<i<D\) and saturated
rank-\(n\) planes in the paired large types \(a,\overline{a+i}\). They contain saturated
subplanes of common rank \(n_0\ge\max(0,n-(i+1)j'-j)\). Put \(q=p^i\), \(\rho=(p^2-1)^{-1}\),
and \(E_i=1+(q-p)\rho\). In formal logarithm coordinates the rigidified gauge scaled by the
level unit is
\[
-p^{-E_i}\sum_{b=1}^{n_0}x_b^q y_b+H.
\]
Set \(\alpha=\rho+3/(8q)\), \(\beta=\rho+1/2-1/(8q)\), and \(\epsilon=1/(p-1)\). The remainder
\(H\) vanishes on \(y=0\). Its coefficient valuations plus \((\alpha,\beta)\)-weights are at
least \(\epsilon\), and its first \(y\)-derivatives have nonnegative
\((\alpha,\epsilon)\)-weighted valuations. At \(i=1\), the coefficients of \(H\) of left degree
\(<p^2\) and right degree \(<p\) are integral. The scaled bidegree-\((q,1)\) residue is a
perfect Frobenius-semilinear pairing.

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/UnramifiedDepth/RowDataMainTermNormalFormAndLevelOne.lean\#L98-L204}{Evidence.}}
The Lean proof gives \(n_0\ge\max(0,n-ij'-j)\) on the same subplanes, and “Proof of the marked
normal form” in the integrated reading edition identifies the residue with normalized invariant
derivatives.

\noindent\emph{Mathematical interest.} Zink constructs biextensions from bilinear forms of displays \cite[\S4.3]{cartier-display}, and
Weinstein obtains an alternating Frobenius leading term for the determinant on the height-two
Lubin--Tate universal cover \cite[Proposition~5.3.1]{weinstein-semstable-models}. When the same
type recurs after one period, can several Frobenius terms be controlled on common subplanes?

\CatalogueCandidate{13}{candidate.gain}{Frobenius gains realized by integral division}
\noindent\emph{Statement.} At sufficiently large scale \(x\), take any admitted tied translate \(u\) with the local
hypotheses and the chosen-top, bad-top and small-share conditions in Section~4 of the
integrated reading edition, “Valuation gains and Frobenius classes.” Let \(K\) be the
coefficient field and \(B_{K,w}\) the descended bilinear period map for the word \(w\). At a
finite \(v\mid p\), normalize \(\operatorname{ord}_v(\pi_v)=1\) on a uniformizer and set
\(e_v=\operatorname{ord}_v(p)\). The integral tests satisfy \(\operatorname{ord}_v
B_{K,w}(\phi)(F)\ge d_{wv}=\lfloor e_vg_{wv}\rfloor\), so rescaling the source by
\(\prod_v\mathfrak p_v^{-d_{wv}}\) gives an integral map. Put \(\lambda_v=(\log\mathrm
N\mathfrak p_v)/[K:\mathbf Q]\). Use the sample set \(T\), its scales \(a_t\), the \(m\) stage
weights \(w_{u,j}\), and the prime-power ramp \(A\) of the same record, with
\(b=\exp(x^\varepsilon)\) and cutoff \(\lceil2xb\rceil\). Write \(g_{jv}\) for the stage gains,
\(\tau_v\) for the restriction loss and \(\iota_v\) for the local index allowance. The signed
deficit
\[
J=\sum_{t\in T}\sum_{j=1}^m A(a_t,t,w_{u,j})-2\sum_v
e_v\lambda_v\Bigl(\sum_jg_{jv}-\tau_v\Bigr)
\]
and the weighted index allowance \(\sum_v e_v\lambda_v\iota_v\) are each at most \(C_{\rm
loss}|T|mb\), uniformly in \(x,u\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Formalism/LocalToGlobal/GlobalTheory/LossRequirementsOfSmallShares.lean\#L86-L161}{Evidence.}}
Lean proves integrality and both bounds on the matched data at each admitted translate, and
under “A direct estimate of the classical loss” the integrated reading edition gives the
signed-deficit and weighted donor-index bounds for the classical family.

\noindent\emph{Mathematical interest.} Bost bounds divided jets of commuting flows with zero reduced \(p\)-th powers over absolutely
unramified fields and gives slope inequalities from evaluation heights
\cite[Propositions~3.9(2), 4.5--4.6]{lt4bost-jets}. Division preserves the archimedean metric
of the restricted period lattice \(N_w\). At each finite place the length of \(H_w/N_w\)
records the index of \(N_w\), and the rounded Frobenius exponent specifies its fractional-ideal
rescaling.

\CatalogueTopic{heights}{Heights, section lattices and boundary coefficients}

\CatalogueCandidate{19}{candidate.cm-boundary-fourier-jacobi}{Detection of a prescribed Fourier–Jacobi coefficient at a CM boundary}
\noindent\emph{Statement.} Take either of the two marked nonterminal principal-level covers in Section~4 of the integrated
reading edition under “Marked CM arcs for the low Fourier--Jacobi cut,” and fix an isotropic
cusp direction \(\xi\) and a frequency in its trace-dual lattice with
\(\nu_\tau=\tau(\nu_0)\ge0\) and \(0<\mathrm{Tr}_{E^+/\mathbf Q}(\nu_0)\le c_1\). For each
section \(P\) with \(\mathrm{FJ}_{\xi,\nu}P\ne0\), take a Laurent coefficient along a suitable
one-parameter CM degeneration, then a monomial coefficient in the tangent-frame variables. This
defines a functional nonzero on \(P\) and zero on the entire kernel of
\(\mathrm{FJ}_{\xi,\nu}\). Relative to one metrized value line, it has bounded denominators on
the integral cusp lattice at every finite place and bounded norm at every complex embedding.
The normalized degree of that line is bounded above. The arc's torsion denominator \(n_Q\) and
tangent length factor \(\Lambda_Q\) satisfy \(\max(\log n_Q,\log\Lambda_Q)\le200X^2\), where
\(X\ge1\) bounds the degree \(f=[E^+:\mathbf Q]\), the Hermitian rank \(r\) and the logarithms
of the marking data \(d_E,M,N_A,N_c,c_1,W\) of that cover.

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/ThetaShiftProofs/ExistsFamilyMemberFunctionalNeZero.lean\#L184-L208}{Evidence.}}
Lean proves detection at the prescribed cusp and frequency with bounded arc constants, and the
integrated reading edition's “Integral comparison and value-line degree” establishes the bounds
on the same value line.

\noindent\emph{Mathematical interest.} Richter and Westerholt-Raum use a torsion evaluation matrix invertible modulo a prime to test
vanishing of scalar Jacobi forms \cite[proof of Proposition~2.4]{richter-westerholt-sturm}.
Pasten uses Heegner points to estimate norms of integral differentials on quaternionic Shimura
curves \cite[\S\S13--14]{pasten-cm-norm}. For a nonzero algebraic value of the chosen CM
functional on an integral section, the denominator bounds at every finite place and the bounds
relative to the section norm at every complex embedding concern that same value in the
functional's metrized line.

\CatalogueCandidate{17}{candidate.height}{A finite-degree bound for an adjoint section lattice}
\noindent\emph{Statement.} Let \(Z\) be a nonterminal flag component of dimension \(s\ge1\) over a totally complex field.
Choose a base-point-free birational moving system of degree \(d_Z\), two nef and big twisting
lines, and integral multiplication with bounded norms. At \(\ell\ge3s+5\), require short
integral families spanning the rational section spaces in degrees \(0,s,\ell\), and
\[
 (1-z)r_Z\le q_Z=\binom{\ell-1}{s}d_Z\le r_Z,
 \qquad z=7(s^2/\ell+s\rho)\le1/2.
\]
Here \(r_Z\) is the cusp lattice's rank. Under the bounds \(b\) on the frames and residues and
a comparison loss of at most \(r_Zc_{\rm cmp}\), the normalized Arakelov degree is at least
\[
 q_Z\bigl[\ell h_Z-3(s+1)|h_Z|-26(26s^2+2z\ell)\log(2+|h_Z|)-4000b-2c_{\rm cmp}\bigr],
\]
where \(h_Z\) is the Chow height in the moving frame divided by \((s+1)d_Z\). The sharper lower
bound per unit rank on the chosen cover has leading term \((q_Z/r_Z)\ell h_Z\) and an error at
most \(339b/28+c_{\rm cmp}\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AbelianVarietyTheory/Proofs/DivisorProofs/DegBoundOfClaimNumbers.lean\#L9}{Evidence.}}
Lean proves the finite-degree bound, and under “Summing the target degrees” the integrated
reading edition sharpens it from the raw determinant inequality with the same cover's rank
and metric bounds.

\noindent\emph{Mathematical interest.} David and Philippon use the Chow form for homogeneous coordinate quotients
\cite[Proposition~4.10]{lt4david-philippon}. Chen bounds the slope of a symmetric-power
coordinate quotient with its quotient metric at degrees meeting a threshold set by the image
\cite[Theorem~4.8]{lt4chen-finite-hs}. At the prescribed degree the adjoint estimate uses the
cover's rank and metric conditions on the cusp lattice. The cofactor degree is at most
\(\ell(r_Z-q_Z)\), and the cost of the remaining \(r_Z-q_Z\) short columns scales with their
number. Comparing with the target lattice adds a cost across the full rank.

\CatalogueCandidate{18}{candidate.flag-height}{Arithmetic height of a metrized full flag at finite cutoff}
\noindent\emph{Statement.} Let \(E\) be an abelian CM field of degree \(2f\), \(f\ge2\), with \(E/E^+\) unramified at
finite primes and type induced from \(k_0=\mathbf Q(\sqrt{-d_0})\), \(d_0\equiv7\pmod{16}\)
prime. Fix the compatible nonterminal root models of “The normalized mean of the root
intersections” in Section~4 of the integrated reading edition, with good level \(A=1\), level
integer \(M'\) and signature \((p,q)\), \(q\ge1\), \(N=p+q\ge3q+1\). The exceptional primes are
those dividing \(2|\operatorname{disc}E|M'\). Let \(u\) be a strictly decreasing integral
weight with entries of any sign. At each label, every one of its last \(q\) entries is at
distance at least \(g>0\) from all other entries there. Use integral Hodge--Tate flags at the
exceptional primes and all primes up to an integer \(B\) with \(B+1>4fN^2(1+\|u\|_\infty/g)\).
In flag dimension \(D\), write \(V_Z\) for the volume of a component, \(G(u)\) for the
geometric degree per unit volume and \(I_{B,Z}(u)\) for the intersection of \(D+1\) copies of
the weight line with field and generic root-extension degrees divided out. The volume-weighted
mean \(H_B(u)=\sum_Z I_{B,Z}(u)/((D+1)G(u)\sum_Z V_Z)\) satisfies
\[
 H_B(u)\ge-C\left(\Lambda_B\|u\|_1+q\sum_\tau\Delta_\tau\right),
\]
Here \(C\) is absolute, \(\Lambda_B=\log(B\,\mathrm{rd}(E))+|\Re(L'/L)(1,\chi_{d_0})|\)
with \(\chi_{d_0}\) the quadratic character of \(k_0\), and
\(\Delta_\tau=\max_i u_{\tau i}-\min_i u_{\tau i}\). For the field of
\hyperlink{inventory.01}{the window estimate} with \(\psi=1\) and \(k_0=\mathbf Q(\sqrt{-d})\),
the relative different of \(E/k_0\) is supported above rational primes split in \(k_0\).

\noindent\emph{\href{https://github.com/TomasOrtega/RH/blob/a6ac91a412dcbaab31801355ec5707024a71bf65/extracted/lean/src/Development/AutomorphicSpectrum/Proofs/GeometryProofs/FullIntersectionGoodLevel.lean\#L18-L45}{Evidence.}}
Lean proves the height bound for the stated CM fields and models, and “From point heights to
the Hodge calibration” in the integrated reading edition gives the proof for the classical CM
field.

\noindent\emph{Mathematical interest.} At a cutoff admissible for both weights, shifting all entries at one embedding by the same
integer preserves the gaps and geometric degrees. The arithmetic first Chern class of the
weight line changes by a signed multiple of the full determinant class. Its term in the mean
height explains the dependence on absolute weights. The integral flag also changes when a good
prime enters the cutoff. Bruinier and Howard compute the arithmetic volume of a fixed metrized
Hodge line in signature \((n-1,1)\) over an imaginary quadratic field
\cite[Theorem~8.6.1]{flag-bruinier-howard}. Guo's modular height formula uses the adelic Hodge
line with one noncompact real place \cite[\S1.1 and Theorem~1.1]{flag-guo}.

\endgroup

\par
\endgroup

\clearpage
\setcounter{footnote}{0}
\setcounter{Hfootnote}{0}
\setcounter{section}{0}
\setcounter{theorem}{0}
\includepdf[pages=1,noautoscale,pagecommand={\ProofPartPlate}]{artwork/weighted-route-a4.pdf}

\thispagestyle{proofopening}
\section{The Riemann hypothesis}
\teamanchor{proof.weighted-overview}%
\begin{theorem}[Riemann hypothesis]\label{thm:riemann-hypothesis}
Every nontrivial zero of the Riemann zeta function has real part \(1/2\).
\end{theorem}

\AddToHookNext{file/references.tex/before}{\PaperAcknowledgments}
\section{The quadratic twist and the centered sums}
\label{sec:analytic-setup}
\teamanchor{proof.weighted-twist}%
Fix \(M=18480\) and an integer \(k\ge13\), and put
\begin{equation}\label{eq:analytic-precision}
 \Delta=\frac1k,\qquad
 \beta_k=\frac12+\Delta,\qquad
 \varepsilon=\varepsilon_k=\frac{1}{16k}.
\end{equation}
Write \(\Lambda\) for the von Mangoldt function, \(\varphi\) for Euler's
totient function, and \(v_+=\max(v,0)\) for real \(v\).

\subsection{Fixed progressions and the boundary of the strip}

\teamanchor{proof.fixed-modulus-pnt}%
\begin{lemma}[Prime number theorem in a fixed progression]
For each fixed positive integer \(u\), each reduced class \(r\bmod u\)
and each \(B>0\), as real \(t\to\infty\),
\begin{equation}\label{eq:weighted-fixed-pnt}
 \sum_{\substack{n\le t\\ n\equiv r\bmod u}}\Lambda(n)
 =\frac{t}{\varphi(u)}+O_{u,B}\bigl(t(\log t)^{-B-1}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
For \(2\le u\le\log t\), take the logarithmic range exponent equal to
one in the Siegel--Walfisz theorem. This and the prime number theorem
for \(u=1\) bound the error by \(O(te^{-c\sqrt{\log t}})\) for some
\(c>0\) \cite[Corollary~11.19, p.~381, and Theorem~6.9, (6.12), p.~179]{z6montgomery-vaughan}.
The range eventually includes each fixed \(u\), and
\(e^{-c\sqrt{\log t}}\ll_B(\log t)^{-B-1}\).
\end{proof}

\teamanchor{proof.centered-ramp-count}%
For \(|b(n)|\ll\Lambda(n)\) and a constant \(a_b\), set
\[
 A_b(t)=\sum_{n\le t}b(n),\qquad H_b(t)=A_b(t)-a_b t,\qquad
 D_b(s)=\sum_{n\ge1}b(n)n^{-s}\quad(\Re s>1),
\]
and for \(y\ge1\) and a constant \(c\) write
\[
 \mathcal R_b(y)=\sum_{n\ge1}b(n)(1/n-1/y)_+-a_b\log y-c .
\]
Integrating the step function \(A_b\) gives
\begin{equation}\label{eq:common-ramp-count}
 \mathcal R_b(y)+c=\int_1^y H_b(t)t^{-2}\,dt,\qquad
 \int_1^\infty H_b(t)t^{-s-1}\,dt
   =\frac{D_b(s)}{s}-\frac{a_b}{s-1}\quad(\Re s>1).
\end{equation}
In the integral up to \(y\), each term \(b(n)\) with \(n\le y\) is
integrated over \([n,y]\). In the integral up to infinity the interval
for each term is \([n,\infty)\), and
\(\sum_n |b(n)|n^{-\sigma}/\sigma<\infty\) for \(\sigma=\Re s>1\)
justifies exchanging the sum and integral. The integral up to \(y\)
gives continuity on \([1,\infty)\) and \(\mathcal R_b(1)=-c\).

\teamanchor{proof.mellin-ramp-kernel}%
Put \(C_b(s)=D_b(s)-a_b s/(s-1)\). For \(\sigma=\Re s>1\), the integral of
\(|H_b(t)|t^{-2}y^{-\sigma}\) over \(1\le t\le y\) is
\((\sigma-1)^{-1}\int_1^\infty |H_b(t)|t^{-\sigma-1}\,dt\), which is
finite since \(H_b(t)=O(t\log(2t))\).
Integrating the first identity of \eqref{eq:common-ramp-count}
against \(y^{-s}\), with the \(y\)-integral first, and using the second
identity gives
\begin{equation}\label{eq:common-ramp-mellin}
 \int_1^\infty y\mathcal R_b(y)y^{-s-1}\,dy
   =\frac{-c+\int_1^\infty H_b(t)t^{-s-1}\,dt}{s-1}
   =\frac{C_b(s)/s-c}{s-1}.
\end{equation}
If \(C_b\) is holomorphic at \(1\) and \(c=C_b(1)\), the last
expression is holomorphic at \(1\).

\teamanchor{proof.centered-ramp-tail}%
Suppose \(\int_1^\infty |H_b(t)|t^{-2}\,dt<\infty\). The identity
\[
 C_b(s)=s\int_1^\infty H_b(t)t^{-s-1}\,dt \qquad(\Re s>1)
\]
extends \(C_b\) continuously to \(\Re s\ge1\) by dominated convergence,
with \(C_b(1)=\int_1^\infty H_b(t)t^{-2}\,dt\).
With \(c=C_b(1)\), \eqref{eq:common-ramp-count} gives
\begin{equation}\label{eq:common-ramp-tail}
 \mathcal R_b(y)=-\int_y^\infty H_b(t)t^{-2}\,dt .
\end{equation}

\teamanchor{proof.dirichlet-zero-free-line}%
Extend each character \(\xi\bmod u\) by zero on the nonunits modulo \(u\).
Write \(\delta_\xi=1\) for the principal character
and \(\delta_\xi=0\) otherwise. Define
\(\widetilde L_\xi(s)=(s-1)^{\delta_\xi}L(s,\xi)\).
For every character of modulus \(u\), the Euler product
\(\prod_p(1-\xi(p)p^{-s})^{-1}\) converges absolutely to
\(L(s,\xi)\ne0\) on \(\Re s>1\). A nonprincipal character has entire
\(L\)-function. For the principal character the only pole is simple,
at \(1\), with residue \(\varphi(u)/u\)
\cite[\S25.15(i), (25.15.1)--(25.15.2)]{dlmf}.
Thus \(\widetilde L_\xi\) extends holomorphically across \(1\).
At modulus one the Laurent expansion is
\(\zeta(s)=(s-1)^{-1}+\gamma+O(s-1)\), where \(\gamma\) is Euler's
constant \cite[(25.2.4)--(25.2.5)]{dlmf}.

Differentiating the Euler product gives, for \(\Re s>1\),
\begin{equation}\label{eq:common-character-series}
 \sum_{n\ge1}\frac{\Lambda(n)\xi(n)}{n^s}
 =-\frac{L'(s,\xi)}{L(s,\xi)}
 =\delta_\xi\frac{s}{s-1}
       -\frac{\widetilde L_\xi'(s)}{\widetilde L_\xi(s)}-\delta_\xi .
\end{equation}
\teamanchor{proof.fixed-character-count}%
Let \(H_\xi(t)=\sum_{n\le t}\Lambda(n)\xi(n)-\delta_\xi t\).
Summing \eqref{eq:weighted-fixed-pnt} against \(\xi\) gives
\(H_\xi(t)=O_{u,B}(t(\log t)^{-B-1})\) for each \(B>0\).
Apply the \hyperlink{proof.centered-ramp-tail}{continuous extension of \(C_b\)}
with \(b=\Lambda\xi\) and \(a_b=\delta_\xi\). Then
\(C_b=-\widetilde L_\xi'/\widetilde L_\xi-\delta_\xi\) has finite
boundary values. A zero of \(\widetilde L_\xi\) on \(\Re s=1\)
would give its logarithmic derivative a pole there.
Hence \(\widetilde L_\xi\) is nonzero on \(\Re s\ge1\).

\subsection{A single prime for the twisted characters}

\teamanchor{proof.weighted-twist-density}%
\begin{proposition}\label{prop:common-quadratic-twist}
There is a prime \(d=d_k\equiv9239\bmod M\) such that, for
\(\chi_d(n)=(n/d)\) and all \(\xi\bmod M\),
\begin{equation}\label{eq:weighted-twist-free}
 L(s,\xi\chi_d)\ne0
 \qquad\bigl(\Re s\ge\beta_k,\ |\Im s|\le k\bigr).
\end{equation}
Here \(\xi\chi_d\) is taken at modulus \(Md\). The prime satisfies
\(d\equiv7\bmod8\), \(M\mid 2(d+1)\) and \(M\nmid d+1\).
\end{proposition}
\begin{proof}
Let \(r_0=M/2-1=9239\). Since \(16\mid M\), one has
\(r_0^2\equiv1\bmod M\), and every prime in this class has the
stated congruences.

\teamanchor{proof.coprime-character-product}%
If two primitive characters have coprime conductors \(f_1,f_2\),
their product is primitive modulo \(f_1f_2\). By the Chinese remainder
theorem, descent to a proper divisor would force one factor to descend
to a proper divisor of its own conductor.

\teamanchor{proof.dirichlet-change-of-conductor}%
If a character \(\eta\bmod u\) is induced from a primitive \(\eta^*\)
of conductor \(f_\eta\), their Euler products give
\begin{equation}\label{eq:common-character-conductor}
 L(s,\eta)=L(s,\eta^*)\prod_{\substack{p\mid u\\p\nmid f_\eta}}
                             (1-\eta^*(p)p^{-s}).
\end{equation}
The finite factors are nonzero on \(\Re s>0\) since
\(|\eta^*(p)p^{-s}|<1\) there. The identity holds by continuation
throughout that half-plane.

\teamanchor{proof.weighted-twist-conductor}%
Fix \(\xi\bmod M\), with primitive associate \(\xi^*\) of conductor
\(f_\xi\mid M\). For a prime \(d\equiv r_0\bmod M\), the Legendre
symbol \(\chi_d\) is real and primitive of conductor \(d\).
By the coprime-conductor argument, \(\psi_d=\xi^*\chi_d\) is
primitive of conductor \(q=f_\xi d>1\) and induces the nonprincipal
character \(\xi\chi_d\bmod Md\).
By \eqref{eq:common-character-conductor}, \(L(s,\xi\chi_d)\) and
\(L(s,\psi_d)\) have the same zeros on \(\Re s>0\).
The Euler product excludes zeros on \(\Re s>1\).

\teamanchor{proof.weighted-twist-exceptions}%
For integers \(X\ge3\) let \(\mathcal P_X\) be the primes up to \(X\)
in the class \(r_0\). Let \(\mathcal B_{\xi,X}\) be those
\(d\in\mathcal P_X\) for which \(L(s,\psi_d)\) has a zero in the box
\(\beta_k\le\Re s\le1,\ |\Im s|\le k\).
We show that \(\#\mathcal B_{\xi,X}\ll_{M,k} X^{1-\Delta^2/16}\).

\teamanchor{proof.weighted-mollified-zero-test}%
Put \(U=\lfloor X^{\Delta/4}\rfloor\), \(P=\lfloor X/U\rfloor\) and
\(N=UP\le X\). Since \(U^2\le X\), we have \(P\ge U\).
For a primitive character \(\psi\) of conductor \(q>1\), the
P\'olya--Vinogradov inequality
\cite[(9.16), p.~307]{z6montgomery-vaughan} gives
\(\lvert A_\psi(t)\rvert\le\sqrt q\log q\), where
\(A_\psi(t)=\sum_{n\le t}\psi(n)\).
For \(\Re s>0\), partial summation gives
\[
 L(s,\psi)-\sum_{n\le P}\psi(n)n^{-s}
   =-A_\psi(P)P^{-s}+s\int_P^\infty A_\psi(t)t^{-s-1}\,dt .
 \]
At a zero \(\rho\) of \(L(s,\psi_d)\) in the box, \(q\le MX\),
\(\Re\rho\ge\beta_k\) and \(|\rho|\ll_k1\), so the truncated series at
\(\rho\) is \(O_{M,k}(X^{1/2}P^{-\beta_k}\log(2X))\).
The finite sum
\(\mathcal M_U(s,\psi_d)=\sum_{m\le U}\mu(m)\psi_d(m)m^{-s}\),
with \(\mu\) the M\"obius function, satisfies
\(|\mathcal M_U(\rho,\psi_d)|\ll_k U^{1-\beta_k}\).
Since \(P\asymp X/U\), its product with the truncated series at \(\rho\) is
\[
 O_{M,k}\bigl(X^{-\Delta}U\log(2X)\bigr)
     =O_{M,k}\bigl(X^{-3\Delta/4}\log(2X)\bigr).
\]
The coefficient of \(n^{-s}\) in the product is
\(b_{U,P}(n)\psi_d(n)\), where
\[
 b_{U,P}(n)=\sum_{\substack{m\mid n\\m\le U,\ n/m\le P}}\mu(m).
\]
It satisfies \(b_{U,P}(1)=1\), \(b_{U,P}(n)=0\) for \(1<n\le U\),
and \(|b_{U,P}(n)|\le\tau(n)\), the number of divisors of \(n\).
Consequently every tested zero satisfies, for sufficiently large \(X\),
\begin{equation}\label{eq:weighted-mollified-zero-test}
 |E_d(\rho)|\ge\tfrac12,\qquad
 E_d(s)=\sum_{U<n\le N}b_{U,P}(n)\xi^*(n)\chi_d(n)n^{-s}.
\end{equation}

\teamanchor{proof.weighted-mollified-mean}%
For positive integers \(Q_0,N\), let \(S(Q_0)\) be the real primitive
Dirichlet characters of conductor at most \(Q_0\).
Heath-Brown's quadratic large sieve
\cite[Corollary~2, p.~238]{f1heath-brown} asserts, for arbitrary
complex coefficients \(a_1,\ldots,a_N\) and each \(\eta>0\), that
\begin{equation}\label{eq:quadratic-large-sieve}
 \sum_{\chi\in S(Q_0)}\left|\sum_{n\le N}a_n\chi(n)\right|^2
 \ll_\eta (Q_0N)^\eta(Q_0+N)
     \sum_{\substack{n,m\le N\\nm\text{ a square}}}|a_n a_m|.
\end{equation}
Take \(Q_0=X\) and restrict the sum to the distinct \(\chi_d\).
Use \(a_n=b_{U,P}(n)\xi^*(n)n^{-s}\) on \(U<n\le N\), zero elsewhere,
so the fixed, possibly nonreal character \(\xi^*\) enters the coefficients.
For \(\Re s\ge1/2+\Delta/2\), the elementary
estimate \(\tau(n)\ll_\Delta n^{\Delta/8}\) gives
\[
 |a_n|\ll_\Delta U^{-\Delta/4}n^{-1/2-\Delta/8}.
\]
For large primes \(p\), \(j+1\le p^{j\Delta/8}\) for all \(j\ge0\).
At each remaining prime the ratio is bounded independently of \(j\).
If \(nm\) is a square, \(n=hr^2\) and \(m=ht^2\) for the same
squarefree \(h\). The square-pair sum in
\eqref{eq:quadratic-large-sieve} is therefore bounded by
\[
 O_\Delta(U^{-\Delta/2})
 \left(\sum_{h\ge1}h^{-1-\Delta/4}\right)
 \left(\sum_{r\ge1}r^{-1-\Delta/4}\right)^2 .
\]
The sums converge. Since \(N\le X\), taking \(\eta=\omega/2\) in
\eqref{eq:quadratic-large-sieve} for \(\omega>0\) gives
\begin{equation}\label{eq:twist-mean-square}
 \sum_{d\in\mathcal P_X}|E_d(s)|^2
     \ll_{\Delta,\omega} X^{1+\omega}U^{-\Delta/2}
       \qquad (\Re s\ge1/2+\Delta/2).
\end{equation}

Choose one zero \(\rho_d\) in the box for each \(d\in\mathcal B_{\xi,X}\).
Its disk of radius \(\Delta/2\) lies in the common rectangle
\[
 \mathcal D=\{s:1/2+\Delta/2\le\Re s\le1+\Delta/2,\
                              |\Im s|\le k+\Delta/2\}.
\]
Expand the entire function \(E_d\) in powers of \(s-\rho_d\)
and integrate on circles. The mean of \(|E_d|^2\) on the disk
is at least \(|E_d(\rho_d)|^2\).
Summing the disk estimates, enlarging each disk to \(\mathcal D\)
and using \eqref{eq:weighted-mollified-zero-test} and
\eqref{eq:twist-mean-square} yields
\[
 \frac{\#\mathcal B_{\xi,X}}4\le
     \frac{4}{\pi\Delta^2}\int_{\mathcal D}
          \sum_{d\in\mathcal P_X}|E_d(s)|^2\,dA(s)
       \ll_{M,k,\omega} X^{1+\omega}U^{-\Delta/2}.
\]
Here \(dA\) is planar area measure. Since \(U\asymp X^{\Delta/4}\),
\(\omega=\Delta^2/16\) gives the asserted exceptional count.

\teamanchor{proof.weighted-twist-choice}%
The union over the finitely many \(\xi\bmod M\) has size
\(O_{M,k}(X^{1-\Delta^2/16})=o(X/\log X)\).
In class \(r_0\bmod M\) the estimate \eqref{eq:weighted-fixed-pnt}
gives von Mangoldt weight asymptotic to \(X/\varphi(M)\).
Proper prime powers contribute \(O(\sqrt X\log X)\), since their
prime bases are at most \(\sqrt X\) and each contributes
at most \(\log X\). As each prime contributes at most \(\log X\),
there are \(\gg_M X/\log X\) primes in the class up to \(X\).
For large \(X\) one can choose \(d_k\) outside the union, giving
\eqref{eq:weighted-twist-free} for every \(\xi\bmod M\).
\end{proof}

\subsection{The centered sums}

\teamanchor{proof.weighted-prime-series}%
Fix a prime \(d=d_k\) as in Proposition~\ref{prop:common-quadratic-twist}.
For \(Q\in\{M,1\}\) use the nonnegative weights and sums
\begin{equation}\label{eq:weighted-ramp-weights}
 \lambda_{d,Q}(n)=\mathbf 1_{n\equiv1\bmod Q}\Lambda(n)(1-\chi_d(n)),
 \qquad S_{d,Q}(y)=\sum_{n\ge1}\lambda_{d,Q}(n)(1/n-1/y)_+
 \quad(y\ge1).
\end{equation}
For either \(Q\), the primitive conductor \(f_\xi\) of a character
\(\xi\bmod Q\) divides \(M\). Thus \(\xi\chi_d\) has conductor
\(f_\xi d>1\) by the coprime-conductor argument, so is nonprincipal.
Define \(F_{d,Q}(s)=\sum_n \lambda_{d,Q}(n)n^{-s}\) for \(\Re s>1\).
Character orthogonality gives, on every integer \(n\),
\[
 \varphi(Q)\mathbf 1_{n\equiv1\bmod Q}(1-\chi_d(n))
      =\sum_{\xi\bmod Q}\bigl(\xi(n)-(\xi\chi_d)(n)\bigr).
\]
At a multiple of \(d\) the twisted term vanishes, and the
untwisted term is included. Equation \eqref{eq:common-character-series} gives
\begin{equation}\label{eq:weighted-series}
 F_{d,Q}(s)=\frac{s}{\varphi(Q)(s-1)}+G_{d,Q}(s),
\end{equation}
where the quotient of regularized \(L\)-functions
\[
 \mathcal L_{d,Q}(s)=
   \prod_{\xi\bmod Q}
       \frac{\widetilde L_\xi(s)}{\widetilde L_{\xi\chi_d}(s)}
\]
gives the centered series by
\begin{equation}\label{eq:weighted-centered-log-derivative}
 G_{d,Q}(s)=-\frac{1}{\varphi(Q)}
       \left(\frac{\mathcal L_{d,Q}'(s)}{\mathcal L_{d,Q}(s)}+1\right).
\end{equation}
The single untwisted principal character accounts for both the pole
term and the subtraction of \(1\). Since the regularized \(L\)-functions
are nonzero at \(1\), \(G_{d,Q}\) is holomorphic there. By
\eqref{eq:weighted-series}, \(G_{d,Q}\) is real on the real axis
to the right of \(1\).
Define the real constant and the centered sum by
\begin{equation}\label{eq:weighted-centered-ramp}
 c_{d,Q}=G_{d,Q}(1),\qquad
 R_{d,Q}(y)=S_{d,Q}(y)-\frac{\log y}{\varphi(Q)}-c_{d,Q}.
\end{equation}
At \(Q=1\) the untwisted function is \((s-1)\zeta(s)\), whose
logarithmic derivative at \(1\) is \(\gamma\). Thus
\begin{equation}\label{eq:weighted-modulus-one-center}
 \ell_d=\gamma-\Re\!\left(\frac{L'(1,\chi_d)}{L(1,\chi_d)}\right),
 \qquad c_{d,1}=-1-\ell_d .
\end{equation}
The logarithmic derivative of \(L(s,\chi_d)\) at \(1\) is real,
since \(\chi_d\) is real and \(L(1,\chi_d)\ne0\).

\teamanchor{proof.weighted-fixed-scale-tail}%
The same character identity gives the centered count
\[
 H_{d,Q}(t):=\sum_{n\le t}\lambda_{d,Q}(n)-\frac{t}{\varphi(Q)}
   =\frac1{\varphi(Q)}\sum_{\xi\bmod Q}\bigl(H_\xi(t)-H_{\xi\chi_d}(t)\bigr).
\]
The \hyperlink{proof.fixed-character-count}{fixed-character estimate}
bounds this by \(O_{Q,d,B}(t(\log t)^{-B-1})\) for every \(B>0\).
Here \(C_b=G_{d,Q}\) for \(b=\lambda_{d,Q}\) and \(a_b=1/\varphi(Q)\),
so \eqref{eq:common-ramp-tail} yields, as \(y\to\infty\),
\begin{equation}\label{eq:weighted-fixed-remainder}
 R_{d,Q}(y)=-\int_y^\infty H_{d,Q}(t)t^{-2}\,dt
       =O_{Q,d,B}\bigl((\log y)^{-B}\bigr).
\end{equation}

\teamanchor{proof.weighted-square-scale}%
With \(d=d_k\) and \(\varepsilon=\varepsilon_k<1/100\) fixed, the arithmetic
construction takes any sufficiently large integer square \(x\), with the
threshold depending on \(d,\varepsilon\).

\section{Admissible data at a square scale}\label{sec:weighted-datum}

\teamanchor{proof.weighted-data}%
Fix \(M=18480\), a prime \(d\equiv9239\pmod M\), and \(0<\varepsilon<1/100\).
Write \(\chi_d=(\cdot/d)\) and
\(\ell_d=\gamma-\Re (L'/L)(1,\chi_d)\), with Euler's constant \(\gamma\).
Since \(d+1\equiv M/2\bmod M\), we have
\(M\mid 2(d+1)\) and \(M\nmid d+1\). Let \(x\) be any sufficiently
large integer square, with thresholds depending on \(d,\varepsilon\).

Take \(m\) and \(r\) to be the least powers of two and three at least
\(\sqrt{x}\) and \(x^5\), respectively. Thus \(\sqrt{x}\le m\le2\sqrt{x}\)
and \(x^5\le r\le3x^5\). The number of lifts is \(m\), the definite
source rank is \(\kappa=r+1-m\), and the enlargement parameter is \(t=5r\).
Set \(s=22\log_2 m\), so \(2^s=m^{22}\) and
\(s\le (11/\log2)\log x+22\le32\log x\) for large \(x\).
Write \(c=\lfloor\log_3 s\rfloor+5\) and \(N_1=M3^c2^s\).
Fix the embedding of \(K=\mathbf Q(\sqrt{-d})\) with
\(\sqrt{-d}=i\sqrt d\), and put \(c_0=(1+\sqrt{-d})/2\).
In particular \(c_0\in\mathcal O_K\), \(c_0+\bar c_0=1\)
and \(c_0\bar c_0=(d+1)/4\). The CM field is
\(E=K(\mu_{N_1})\).
Its infinite places \(\Phi\) are represented by the embeddings
extending this embedding of \(K\), and are indexed by
\((\mathbf Z/N_1\mathbf Z)^\times\), since \(d\) ramifies in \(K\)
and is prime to the cyclotomic conductor \(N_1\). The tops \(\mathcal T\)
are the places of class \(1\) modulo \(M\). Reduction of the unit groups
is surjective, and \(2\) and \(3\) divide \(M\). Thus
\(T=\#\mathcal T=3^c2^s>0\) and \(f=\#\Phi=\varphi(M)T\).
Write \([u]\) for the place indexed by \(u\) modulo \(N_1\), using the
identity place for nonunits. Define \(b,x_1\) by the logarithms below
and take \(a\) to be the least multiple of \(N_1\) at least \(xb\). For
sufficiently large \(x\),
\begin{equation}
\label{eq:weighted-data-scales}
  \log b=x^\varepsilon,\qquad \log x_1=x^{\varepsilon/6},\qquad
  (10^6\log x)^2\le\log x_1,\qquad xb\le a<xb+N_1,
\end{equation}

\teamanchor{proof.weighted-scale-constant}%
For any fixed \(C_0\ge0\) and sufficiently large \(x\),
\(10^{12}C_0\le\log\log b=\varepsilon\log x\le(\log x)/100\).
We also have \(10^6\log x\le\log x_1\), \(10^6\log x_1\le\log b\), and
\(6\log\log x_1=\log\log b\). In particular, \(b\) dominates every
fixed power of \(x\) and of \(x_1\). The fixed constants used below include
\(M+2d+6\), \(|\ell_d|\), the finite sum of \(|\log|\Phi'_M(\xi)||\) over
primitive \(M\)-th roots, and the fixed constant
\(C_d=C_{\rm vac}+2d+6\) for the
\hyperlink{proof.weighted-cm-moved-vacuum}{moved vacuum bound}.

\subsection{The thick places}
\teamanchor{proof.thick-sample-construction}
\teamanchor{proof.cyclic-sparse-labels}%
Put \(n=2^{s-3}\), \(L_0=324s\) and
\(U_0=\lfloor(n-1)/(4L_0)\rfloor\). Apply the sum-free set construction
of Alon and Shapira \cite[Lemma~4.1, (1)]{alon-shapira-labels} with
interval length \(U_0\) and coefficient bound \(L_0\). It gives a set
\(\mathcal E\subseteq\{1,\ldots,U_0\}\) of size at least
\(U_0\exp(-10\sqrt{\log U_0\log L_0})\) in which
\(ae_1+be_3=(a+b)e_2\), for integers \(1\le a,b\le L_0\), implies that
all three entries are equal.
If \(j(e_2-e_1)\equiv i(e_3-e_1)\pmod n\) with \(0<i<j\le L_0\),
then both sides of \((j-i)e_1+ie_3\equiv je_2\pmod n\) lie
between \(1\) and \(jU_0<n\). The integer equality with
\((a,b)=(j-i,i)\) gives \(e_1=e_2=e_3\).

\teamanchor{proof.weighted-thick-places}%
Put \(A=M3^c\) and \(a_0=1+A\).
The integer \(a_0\) is a unit modulo \(N_1=A2^s\), since \(A\) is even.
We have \(v_2(A)=4\)
and \(v_2(a_0^{2^j}-1)=4+j\) for \(j\ge0\), by successive squaring since
\(a_0^{2^j}+1\equiv2\pmod4\). Thus the order of \(a_0\) modulo
\(2^{s+1}\mid N_1\) is exactly \(n=2^{s-3}\).
Take \(\mathcal J=\{[-a_0^e]:e\in\mathcal E\}\). Their
images under reduction \(\phi\) modulo \(2^{s+1}\) are distinct, because
the labels lie in an interval shorter than the order \(n\). They all
have class \(-1\) modulo \(A\), hence modulo every divisor of \(A\).
If \(\sigma,\tau,\rho\in\mathcal J\) satisfy
\(\phi(\tau/\sigma)^j=\phi(\rho/\sigma)^i\) for \(0<i<j\le L_0\), the
label congruence gives \(\sigma=\tau=\rho\).

Since \(U_0\ge n/(8L_0)\) for large \(x\) and \(T=8\cdot3^c n\),
we have \(T/U_0\le64\cdot3^c L_0\). The cardinality \(J=\#\mathcal J\)
therefore satisfies
\[
 \log(T/J)\le\log(T/U_0)+10\sqrt{\log U_0\log L_0}=o(\log x),
\]
since \(3^c,L_0=O(\log x)\) and \(\log U_0=O(\log x)\).
Thus \(J\ge T/\log b>0\) for large \(x\) at fixed \(\varepsilon\).

\begin{lemma}[Short signed shifts of the thick places]
\label{lem:weighted-thick-short-orbits}
\teamanchor{proof.weighted-thick-short-orbits}%
Suppose \(3\le\ell\le\kappa t\) is odd. For \(1\le h\le27s\),
we have \(\ell^h\not\equiv\pm1\bmod 2^{s+1}\).
If \(\sigma,\tau,\rho\in\mathcal J\) and \(0<h_1<h_2\le27s\),
the two congruences
\[
 \phi(\tau/\sigma)=\pm\ell^{h_1},\qquad
 \phi(\rho/\sigma)=\pm\ell^{h_2}
\]
cannot both hold, even with independent signs and repeated labels.
\end{lemma}

\begin{proof}
For every odd \(\ell\ge3\) and \(h\ge1\), factor the difference
of squares, then separate the odd part of \(h\) and square
successively. This gives
\begin{equation}
 \label{eq:weighted-short-orbit-valuation}
 v_2(\ell^{2h}-1)=v_2(\ell-1)+v_2(\ell+1)+v_2(h).
\end{equation}
One of \(v_2(\ell-1),v_2(\ell+1)\) is one. If
\(\ell^h\equiv\pm1\bmod 2^{s+1}\), it follows that
\(2^s\le h(\ell+1)\). But \(\kappa t\le45x^{10}\) and \(s=O(\log x)\),
whereas \(2^s\ge x^{11}\).
Raising the proposed congruences to \(2h_2\) and \(2h_1\) gives
the same result. As \(2h_1<2h_2\le54s\le L_0\), the defining
relation of \(\mathcal J\) forces \(\sigma=\tau=\rho\).
But \(\sigma=\tau=\rho\) would give
\(\ell^{h_1}\equiv\pm1\bmod 2^{s+1}\), which the preceding bound excludes.
\end{proof}

\subsection{The split level primes}
\teamanchor{proof.weighted-level-prime-existence}%
Fix \(K=\mathbf Q(\sqrt{-d})\) and \(A>1\). For sufficiently large \(X\)
depending on \(K,A\), suppose \(H\ge3\) is an integer with
\(H^2\le(\log X)^A\), and \(1\le v_0<v_1\le2\) with
\(v_1-v_0\ge1/2\). Then there is a rational prime \(P\in(v_0X,v_1X]\)
with \(P=\pi\bar\pi\) for \(\pi\in\mathcal O_K\) congruent to one
modulo \(H\mathcal O_K\).

For \(X\le Y\le2X\) take the open disc of radius \(\sqrt Y\)
in \(K\otimes_{\mathbf Q}\mathbf R\) and residue class \(1\) modulo
\(H\mathcal O_K\). For fixed \(A'>A\) and large \(X\), the modulus norm
\(H^2\le(\log X)^A<(\log\sqrt Y)^{A'}\) is in the range of Mitsui's
theorem as stated by Kai \cite[arXiv v3, Theorem~1.2.1, (1.3)]{kai-mitsui}.
Writing \(C(Y)\) for the sum of \(\log|\pi\bar\pi|\)
over the prime elements in that class and disc, we obtain
\[
 C(Y)=\frac{c_K\pi Y}{\varphi_K(H\mathcal O_K)}
       +O_{K,A'}\bigl(Y e^{-c_{K,A'}\sqrt{\log Y}}\bigr).
\]
Here \(c_K=w_K/(\pi h_K R_K)>0\), \(\varphi_K\) counts units modulo
the ideal, and \(\pi Y\) is the disc area.
Take the difference at \(Y=(v_1-1/8)X\) and \(Y=(v_0+1/8)X\).
The counted norms are all in the desired interval. The main term
is \(\gg_K X/H^2\), since the difference of radii squared is at
least \(X/4\) and \(\varphi_K(H\mathcal O_K)\le H^2\).
The inert rational primes contribute \(O_K(\sqrt X\log X)\)
in weight, since their norms are squares and each prime ideal has
at most \(w_K\) generators. The ramified prime of norm \(d\) is
outside the interval. Both the error and the inert contribution
are \(o_{K,A}(X/H^2)\). A remaining prime element has rational
prime norm \(P=\pi\bar\pi\equiv1\pmod H\), as claimed.

\teamanchor{proof.weighted-level-primes}%
For the level primes, put \(H=(Md)^{2(s+6)}\).
Since \(\log H^2=O_d(\log x)\) and
\(\log\log X\ge\varepsilon\log x+\log 10\) for \(X\ge b^{10}\),
one fixed \(A=A(d,\varepsilon)>1\) gives \(H^2\le(\log X)^A\) throughout
this range, as required by the
\hyperlink{proof.weighted-level-prime-existence}{split-prime construction}.
At \(X=b^{10}\), use the two disjoint intervals \((X,3X/2]\) and
\((3X/2,2X]\) to choose distinct \(g_0,g_1\) with generators
\(\pi_i\in\mathcal O_K\), \(\pi_i\bar\pi_i=g_i\) and
\(\pi_i\equiv1\pmod{H\mathcal O_K}\). Both primes lie in
\((b^{10},2b^{10}]\subseteq[b^{10},b^{11}]\) for large \(x\).
Put \(\pi_G=\pi_0\pi_1\), of norm \(g=g_0g_1\). The modulus \(H\)
is divisible by \(N_1d\) since \(2,3\mid Md\) and \(c\le s+5\).
Hence \(g_i\equiv1\pmod{N_1d}\) and each splits completely in \(E\).

For every \(U\in[100\log b,2^s]\), apply the same result to
\((e^U,2e^U]\). Since \(e^U\ge b^{100}\), the same threshold in \(x\)
works for all \(U\). This gives a prime \(p\equiv1\pmod H\)
with \(0<\log p-U\le\log2\).

\subsection{The weights and the signed remainder}
\teamanchor{proof.weighted-signed-asks}%
Set \(w(\sigma)=a/x\) for \(\sigma\in\mathcal J\) and \(w(\sigma)=a/x_1\)
otherwise, and write \(\bar w=f^{-1}\sum_{\sigma\in\Phi}\log w(\sigma)\).
The quantities used in the volume calculation are
\begin{align}
  \operatorname{Ask}(u,\tau)
    &=\sum_{1\le\nu\le a}\Lambda(\nu)(1-\chi_d(\nu))
      \bigl(u/\nu-w([-\nu]\tau)\bigr)_+,\notag\\
  \operatorname{MainAsk}&=a(\log a-1-\ell_d-\bar w),\notag\\
  \mathrm{rem}&=\sum_{\tau\in\mathcal T}
       \bigl(\operatorname{Ask}(a,\tau)-\operatorname{MainAsk}\bigr).
\label{eq:weighted-remainder}
\end{align}
Let \(b_1\) and \(b_2\) be the least multiples of \(N_1\) at least
\(a/x\) and \(a/x_1\), respectively. Put \(h_2=r^8\) and use spacing
\(h=2h_2\) in the weight progression
\[
  w_0(\sigma)=h_2+
        \begin{cases}b_1&\sigma\in\mathcal J,\\
                      b_2&\sigma\notin\mathcal J,\end{cases}
  \qquad w_j(\sigma)=w_0(\sigma)+jh .
\]
Write \(\operatorname{rd}_E\) for the root discriminant of \(E\) and
\(h_{\rm sh}\) for the height in Theorem~\ref{thm:short-integral-forms}. Put
\begin{align*}
  \Omega&=(2\pi/\operatorname{rd}_E)e^{\ell_d}, &
  S(u)&=\log(u!)-u\log(\Omega/g)\quad(u\in\mathbf Z_{\ge0}),\\
  \mathcal U&=\sum_{\sigma\in\Phi}
     \bigl(S(w_0(\sigma))-\operatorname{Ask}(w(\sigma),\sigma)\bigr), &
  h_{\mathrm{main}}&=m\kappa\mathcal U,\\
  \mathcal B&=fa(\log b)^3, & L&=\mathcal B\log b,\\
  h_{\rm sh}&=h_{\rm main}-m\,\mathrm{rem}+L.
\end{align*}
The comparison and fitting use the stage budget \(B_0=\mathcal B/(m\kappa)\).
\teamanchor{proof.weighted-ramification-prime}%
Put \(G=\log(g\operatorname{rd}_E/(2\pi))\) and set
\[
  \lambda=m\bar w+(m-1)G-\tfrac{15}{2}\log b.
\]
Since \(1\le w(\sigma)\le b^2\), \(g\in[b^{20},b^{22}]\), and
\(\log\operatorname{rd}_E=O(\log x)\) by \(E\subseteq\mathbf Q(\mu_{N_1d})\),
we have \(2\log b\le G\le27\log b\) and
\(m\log b\le\lambda\le29m\log b\) for large \(x\).
In particular \(100\log b\le\lambda\le2^s=m^{22}\).
Use the \hyperlink{proof.weighted-level-primes}{prime window} with
\(U=\lambda\) and choose \(N\equiv1\pmod H\) with
\[
  0<\log N-\lambda\le\log2.
\]
Then \(N\equiv1\pmod{N_1d}\), \(N\) splits completely in \(E\),
and \(N-1\ge b^9\) for large \(x\). The lower bound \(m\log b\)
also exceeds \(\log g_i\le11\log b\). Since \(N\equiv1\bmod4\),
the sum of two squares theorem gives \(\pi\in\mathbf Z[i]\) with
\(\pi\bar\pi=N\). This lies in \(\mathcal O_E\) since \(4\mid N_1\).
Write \(D\) for the admissible datum, with principal-level primes \(g_0,g_1\)
and column ramification prime \(N\).

\subsection{Hermitian spaces, levels and characters}
\teamanchor{proof.weighted-datum-characters}%
\paragraph{Roots of unity and local frames.}

Put \(F=E^+\) and \(L_{\rm cyc}=\mathbf Q(\zeta_{N_1})\). The
roots of unity of \(E\) form exactly \(\mu_{N_1}\). Indeed \(E\subseteq\mathbf
Q(\zeta_{dN_1})\), where \(dN_1\) is even. A root of unity in this cyclotomic field has order
dividing \(dN_1\), by comparing the degree at that conductor with the degree at its least
common multiple with the root's order. A root with order divisible by \(d\) would give
\(\mathbf Q(\zeta_{dN_1})\) inside \(E\), of relative degree \(d-1>2=[E:L_{\rm cyc}]\)
over \(L_{\rm cyc}\).

The field \(E/F\) is unramified at every finite place. At a place of residue characteristic
\(p\), use a root of unity of order \(3\) or \(5\) prime to \(p\). Its reduction still has
that order, while complex conjugation inverts it. If conjugation stabilizes the place, it acts
nontrivially on the residue field. At a nonsplit place the residue-field norm and the traces on
successive principal-unit quotients are surjective. Lifting and completeness give surjectivity
of the unit norm, including at dyadic places. At a split place the unit norm multiplies the
two coordinates and is surjective.

\paragraph{Diagonal forms at finite places.}
In a diagonal Hermitian space the indicated signs give the entries
\(\pm1\) of the rational form over \(E/F\), with the standard integral
coordinate lattice. At each finite place of \(F\), choose a unit of
norm \(-1\), and multiply the negative coordinates by this unit.
This gives isometries from the standard finite Hermitian lattice to
the various signed lattices, simultaneously in every rank. At a split
place the identification of the unitary group with one general
linear factor determines the other factor by inverse conjugate
transpose. At a nonsplit place the self-dual integral unitary group
splits over the unramified quadratic ring of integers. The full
lattice stabilizer is hyperspecial there.

\paragraph{The chosen halves, different and splitting character.}

For \(g_i\), use the places \(w\) dividing \((\bar\pi_i)\) in \(E\). Exactly one of \(w,\bar
w\) above a fixed real-base place divides \((\bar\pi_i)\), with valuation one, since
\(\pi_i\bar\pi_i=g_i\) and \(g_i\) splits completely. There are \(f\) such places for each
\(i\). Write \(S_g\) for their union and \(\mathfrak M=(\bar\pi_G)\), where
\(\pi_G=\pi_0\pi_1\). Its support is \(S_g\), so the chosen principal level is the kernel of
these reductions. The \(\pi\)-half over the separate prime \(N\) is constructed in the same
way from \(\pi\bar\pi=N\). If \(Q\) is the product of the distinct chosen halves at new split
pairs, the principal modulus is \(\mathfrak M^eQ\), with \(e\) as specified in the edge. It is
prime to its conjugate. The deep definite core used in the grid exchange has level
\(\mathfrak M^{b_1}\). The column spaces in the period below use
\(\mathfrak M\), with an additional last-row condition at the
\(\pi\)-half of \(N\).

Put \(P(X)=\Phi_{N_1}(X)\) and \(\delta=P'(\zeta_{N_1})\). The \(K\) and \(L_{\rm cyc}\) discriminants
are relatively prime. Locally at every rational prime one integer ring is étale, so their
tensor product is the full integer ring in the compositum. The tower formula for differents
gives \(\mathfrak D_{E/K}=(\delta)\) and \(\mathfrak D_{E/\mathbf Q}=(\delta\sqrt{-d})\).
Reciprocity of \(P\) gives \(\bar\delta/\delta=-\zeta_{N_1}^{\,2-f}\), with
\(f=\varphi(N_1)\). Thus \(\varpi=i\zeta_{N_1}^{(2-f)/2}\delta\sqrt{-d}\) is a purely
imaginary generator of the absolute different; \(4\mid N_1\) and \(f\) is even.
Differentiating \(X^{N_1}-1=P(X)((X^{N_1}-1)/P(X))\) at \(\zeta_{N_1}\) shows that \(\delta\)
divides \(N_1\) in \(\mathcal O_E\). Choose the finite idele \(\alpha\) with component
\(\delta^{-1}\) at the places dividing \(c_0\) and component \(1\) elsewhere. Every rational
prime dividing \(N_1\) divides \((d+1)/4=c_0\bar c_0\). For odd primes this follows from
\(M\mid2(d+1)\), and for \(2\) it follows from \(d\equiv7\bmod8\). Since \(c_0+\bar c_0=1\),
exactly one of \(c_0,\bar c_0\) is divisible by a place over any of these primes.
The conjugate of \(\delta\) differs from it by a unit, so
\((\alpha\bar\alpha)\widehat{\mathcal O}_E
   =\mathfrak D_{E/K}^{-1}\widehat{\mathcal O}_E\).
For \(j_{\rm Weil}=-1/\sqrt{-d}\) this gives
\((j_{\rm Weil}\alpha\bar\alpha)\widehat{\mathcal O}_E
   =\mathfrak D_{E/\mathbf Q}^{-1}\widehat{\mathcal O}_E\). Also
\(\Im\tau(j_{\rm Weil})>0\) and \((1-j_{\rm Weil}^{-1})/2=c_0\), and \(N_1\alpha\) is
integral.

There is a unitary splitting character \(\upsilon\) of \(E^\times\backslash\mathbb
A_E^\times\), unramified at all finite places, whose infinite part is \(\prod_{\tau\in\Phi}
z_\tau/|z_\tau|\) and whose restriction to \(\mathbb A_F^\times\) is the quadratic character
\(\epsilon_{E/F}\)
\cite[Chapter~V, Proposition~5.2 and Theorem~5.3, pp.~178--179]{f1milne-cft}.
To verify the prescribed unit compatibility let \(\zeta=\zeta_{N_1}\) and
\(v=i(\zeta-1)\). It is a unit with \(v/\bar v=\zeta\), and \(N_{E/K}(v)=1\), since
\(N_{L_{\rm cyc}/\mathbf Q}(\zeta-1)=\Phi_{N_1}(1)=1\) when \(N_1\) has at least two prime divisors. If
\(a/\bar a\) is an integral unit for \(a\in E^\times\), all of its conjugates have modulus
one, hence \(a/\bar a=\zeta^j\) for some \(j\). It follows that \(a/v^j\in F^\times\). In
particular every unit of \(E\) is the product of \(v^j\) and an integral unit of \(F\). For a
unit of \(F\), the sign of its norm to \(\mathbf Q\) is \(+1\), because the global character
\(\epsilon_{E/F}\) is trivial on principal ideles and is unramified at every finite place.
Thus the proposed infinite part is trivial on integral units of \(E\).

On the group of principal fractional ideals of \(E\) prescribe the inverse of the proposed
infinite part evaluated at a generator. On the extensions of fractional ideals of \(F\)
prescribe \(\epsilon_{E/F,f}\). The extension-of-ideals map is injective. If such an extended
ideal is \((a)\), then \(a/\bar a\) is an integral unit and \(a=v^j b\) with \(b\in
F^\times\). As \(v\) has norm one over \(K\), the infinite part on \(a\) equals the sign
product on \(b\). This is the inverse of \(\epsilon_{E/F,f}(b)\). The two prescriptions
therefore agree on their intersection. The quotient by their product subgroup is a quotient of
the finite ideal class group. Successively taking roots in the circle extends the character to the
fractional ideal group. This gives the required \(\upsilon_f\). Its values on
finite integral ideles are one. At a nonsplit place an \(F\)-uniformizer is also an
\(E\)-uniformizer, and restriction to \(\epsilon_{E/F}\) gives value \(-1\). The character
\(\upsilon\) has \(\upsilon(\bar t)=\upsilon(t)^{-1}\), since \(t\bar t\) is a norm and
\(\epsilon_{E/F}\) kills norms. Accordingly the base change of its restriction
\(\upsilon_{U(1)}\) to the norm-one torus is \(\upsilon^2\). The character \(\upsilon_{U(1)}\)
has real weight one at every \(\tau\) and trivial finite tame part.

\paragraph{Global stage characters and the signed catalogue.}

Put \(M_\omega=(Md)^{s+6}\). Then
\(H=M_\omega^2\) from the prime construction and \(dN_1\mid M_\omega\). At each chosen \(w\),
fix a residue character of order \(M_\omega^2\) of the cyclic group \(k_w^\times\), available
because \(g_i\equiv1\bmod H\). Let \(\omega_w\) be its \(M_\omega\)-th power, and use the
trivial character outside the chosen halves. At a split norm-one pair use the conjugate
inverse on the opposite coordinate. The chosen local \(\omega_w\) has order
\(M_\omega\) and kills the reduction of every norm-one integral unit of \(E\), since these
units are in \(\mu_{N_1}\) and \(N_1\mid M_\omega\). In particular \(\omega_w^a\) is
nontrivial at all the chosen places for \(0<|a|\le 8m\).

For any integer \(A\) the angular norm-one character \(\prod_{\tau\in\Phi} t_\tau^{-A
w_0(\tau)}\) also kills all norm-one integral units of \(E\). Indeed \(w_0(\tau)\equiv
h_2\bmod N_1\), independent of \(\tau\). For a root of unity \(\zeta'\in\mu_{N_1}\), the
angular value is \(N_{L_{\rm cyc}/\mathbf Q}(\zeta')^{-A h_2}=1\). Thus the prescribed real and finite
compact values of weight \(-A w_0\) and tame part \(\omega^a\), for integers \(A,a\), agree on
the rational points in the compact level. Define their product on
\(U(1)(F_\infty)\prod_{v<\infty}U(1)(\mathcal O_v)\), where the product of groups is an open
subgroup of \(U(1)(\mathbb A_F)\). It descends to the image of that open subgroup in the
rational quotient. Extend it to the rational quotient with values in the circle. This
extension is continuous because it is continuous on the open subgroup, and its local tame
parts and weights are unchanged. The quotient by the open subgroup is finite. The ideals of
\teamanchor{proof.norm-one-ideal-class-quotient}%
the norm-one finite ideles are all of the form \(\mathfrak a/\bar{\mathfrak a}\): at a split
pair use its prescribed exponent at one half and zero at the other, and at a nonsplit place
the norm-one exponent is zero. Principal ideals of the form \(\mathfrak a=(u)\) map to
\((u/\bar u)\), the ideal of a rational norm-one point. The ideal class group therefore
surjects onto this quotient. For weight zero one may choose a finite-order extension.
Make these character choices before choosing a coefficient place.

Choose \(\mu_\flat\) with weight \(-w_0\) and trivial tame part, and \(\chi_0\) with weight
zero and tame part \(\omega\). Keeping these two choices fixed, put

\[
 \mu_j^0=\mu_\flat(\upsilon_{U(1)}^{-h}\chi_0)^j.
\]

Then \(\mu_j^0\) has weight \(-w_j\) and tame part \(\omega^j\). On the actual edge the
remaining rank twist is the specified floor or ceiling power of \(\upsilon_{U(1)}\). A trial
finite-order character \(\psi\) has weight zero and support at the new split pairs, so
replacing \(\mu_j^0\) by \(\mu_j^0\psi\) leaves all real parameters unchanged. The
auxiliary-ray construction requires the places in \(Q\) and their conjugates to avoid
\(g_0,g_1,N,\ell\); its exact-support condition at each required power makes \(\mathfrak M^e
Q\) the same at that power. These are genuine torus characters, as the ray construction kills
the real ideles and the decomposition groups above \(\ell\).

The unsigned family at stage \(j\) uses

\[
 \nu_j=\mu_j^0\upsilon_{U(1)}^{\,j+(t-11m-1)/2},
 \qquad 1\le z'\le 7m/2+\kappa/2 .
\]

This character has tame part \(\omega^j\) and negative weight of magnitude
\(w_j-j-(t-11m-1)/2\) at each \(z'\). The \(\kappa/2\) largest points are the sharp-line
tests. They satisfy \(m<z'\le r\) eventually, and the positive weight magnitude \(c\) lies in
\([w_j+r-t,w_j]\), since \(j+(t-11m-1)/2\) is nonnegative and at most \(t-r\). The remaining
unsigned points use the positive sign in the signed interpolation. For \(s_1=+1,-1\) put
\(e_+=m\), \(e_-=m/2\) and use

\[
 \nu_{j,s_1}=\upsilon_{U(1)}^{-e_{s_1}}\chi_0^{\,s_1 j},
 \qquad 1\le z'\le e_{s_1}.
\]

The corresponding sign uses the trial power \(\psi^{s_1}\) at that stage. The ramified flat
pair in the rank-one jet is \((\upsilon_{U(1)}^{-2}\chi_0,2)\). In a grid square at \((a,b)\)
the product character before the rank normalization is \(\mu_{a+1}^0\mu_{b+1}^0\) with tame
exponent \(a+b+2\); the trial power occurs from the \(b+1\) edge in \(V\) or the \(a+1\) edge
in the full \(Z\) grid. For a triangle square whose shorter chain has length \(n\), the
corresponding character is \(\upsilon_{U(1)}^{-(n+1)h}\chi_0^{n+1}\), multiplied
by the trial power \(\theta^{n+1}\) in \(V\). The triangle in \(Z\)
uses its trivial-twist specialization. In \(\Pi_{\nu,S}\) the
positive-infinity character is the inverse of the resulting
negative-weight critical-pair character. The needed lower points have \(z'\le t\)
in those squares. Their negative weight magnitudes dominate \(t\) and are at most \(4b\) at
the large scales under consideration. This follows from \(w_0=O(b)\), \(w_0(\tau)\ge a/x_1\),
\(w_j\le2b\) for \(j\le2m\), and \(t<h\ll b/m\). For the explicit signed and flat families the
lower points satisfy \(1\le z'\le c\) directly. Every ramified family just listed has a
nonzero tame exponent of absolute value at most \(2m\). Thus each signed Euler factor at the
fixed helper inertia has a nontrivial root of unity of order dividing \(q_w-1\).

Twisting a \hyperlink{proof.green-unipotent-criterion}{Green label} by the stage tame
character scales its roots by the corresponding scalar of order dividing \(M_\omega\).
Scaling by a residue-field element preserves squarefreeness and factor degrees.
The scalar lies in the forbidden-root group \(\{x:x^{M_\omega}=1\}\),
so multiplication preserves this group. In the cyclic group of
order \(q_w^r-1\), its exponent is divisible by \((q_w^r-1)/M_\omega\), which contains
every prime factor of \(q_w^r-1\) because \(M_\omega^2\mid q_w-1\).
Adding it to a primitive exponent preserves coprimality, as required in
the lower row and the scalar-inertia test.

\subsection{The row and column chains}\label{sec:weighted-chains}
For \(0\le j\le m\) set \(R_j=r+jt\) and \(n_j=\kappa+j(t+1)\).
We also write \(k=\kappa\). The space \(X_j=E^{n_j}\) is positive
definite with Gram matrix \(I_{n_j}\) and distinguished last vector
\(e\). The ordered basis of \(Y_j\) has the \(r\) original indices
followed by \(j\) blocks of size \(t\). Put \(\epsilon_j=j\bmod 2\).
At a real place \(\tau\), the doubled parameters in this order
are the entries in the following array, all decreased by
\(\epsilon_j\):
\[
 \begin{array}{lll}
 k-2-2i & (0\le i<k-1),&\text{sign }+1,\\
 2h_2-2w_{a+1}(\tau)&(0\le a<m),&\text{sign }(-1)^{a+\min(a,j)},\\
 t-1-2w_\ell(\tau)-2i
  &(1\le\ell\le j,\ 0\le i<t),&\text{sign }+1 .
 \end{array}
\]
Write \(I_j:Y_j\hookrightarrow Y_{j+1}\) for the first-block
inclusion of these indices in the split residue matrices. The
equal-rank inner form \(W_j\) for \(1\le j\le m\) has the original
real parameter and diagonal signs with the first \(k+j-1\)
positive and the last \(m-j\) negative.

For \(j<m\) use the rational graded description of \(Y_j\) as
\(X_j\) and a string of length \(s_j=m-1-j\).
The core has grade zero, and \(u_i\), \(0\le i<s_j\), in the string
has grade \(s_j-1-2i\). The nonzero string Gram entries are the pairings
of opposite distinct indices, equal to one, and the norm \(-N\) of the
middle vector \(z\) in an odd string.
At \(j=0\) this is the flag frame of \(\varrho=m/2-1\)
hyperbolic pairs, the core and \(z\). The string has
\(\lfloor(m-j)/2\rfloor\) negative directions, the number of
negative signs in the indicated real ordering. Diagonalizing the
hyperbolic pairs over \(\mathbf C\) by unitary matrices after
rescaling \(z\) to norm \(-1\), and matching the signs, gives the
chosen real sign frames. The definite space \(Y_m\) has Gram
\(I_{R_m}\), and we identify it with the first \(n_m-1\)
coordinates of \(X_m\), since \(R_m=n_m-1\). The Bessel subgroup at
\(j<m\) is \(B_j=U_j\rtimes U(X_j)\), where \(U_j\) consists of
unitary matrices whose difference from the identity strictly
raises grade. It fixes each nonnegative-grade string vector
modulo higher-grade string vectors. The core unitary group acts
trivially on the string. At \(Y_m\) use its whole compact-type
group and the trivial unipotent.

To specify the finite frame, let \(C_g^{\rm id}\) be the finite
idele with entry \(\bar\pi_G\) at the chosen places and \(1\)
elsewhere, set \(a_{\rm W}=\alpha/\overline{C_g^{\rm id}}\), and put
\[
 s_j=m-1-j,\qquad
 \eta_j=(a_{\rm W}/\overline{a_{\rm W}})^{\lfloor(m-j+1)/2\rfloor}.
\]
This central scalar on the string has norm one. For an even string
take the standard core lattice and multiply the string basis by
\(\eta_ja_{\rm W}^{-1}\) on its positive half and
\(\eta_j\overline{a_{\rm W}}\) on its negative half. For an odd
string multiply its vectors by \(\eta_j\) and replace the last
core column \(e\) by \(e/\bar\pi+\eta_j z/N\).
The resulting Gram is integral and unimodular. This follows for
the even pairs by conjugating their basis factors. For the odd
middle block, in the two modified columns the Gram is
\(\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)\).
A hyperbolic basis in this block is
\(-e_o,\eta_j z-Nc_0e_o\), where \(e_o=e/\bar\pi+\eta_jz/N\).
Its entries have Gram off-diagonal one and both diagonal entries
zero, because \(c_0+\bar c_0=1\). The change has determinant a unit.
The other hyperbolic planes and the unit coordinates are
unimodular as well.
\teamanchor{proof.standard-self-dual-hermitian-lattice}%
Every self-dual Hermitian lattice at a split or unramified finite
place has an integral orthonormal basis. At an unramified place,
polarization and the surjective residue trace give a residue
vector of nonzero norm. Lift it and use the unit norm map to
rescale it to norm one. Split it off and repeat on its orthogonal
complement. At a split place choose a basis in one factor and
its dual in the other. In particular at
a chosen place the orthonormalizing change can be taken to be
the identity in the chosen half on reduction. Read the residue matrices
in these frames in the order specified by \(I_j\). Write \(K_j^0\)
for the stabilizer of this lattice.
For \(j=m\) use the standard frame. The level \(K^X_j\)
is principal modulo \(\mathfrak M\) in the standard finite
lattice of \(X_j\) and requires
\(e^{\mathsf T}g\equiv e^{\mathsf T}\bmod\pi\) in the \(\pi\)-half.
For \(j<m\) it embeds into \(K_j^0\). The lattice is a direct sum for an
even string, or away from \(N\) for an odd string.
\teamanchor{proof.weighted-glued-core-lattice}%
In the odd string the coefficient \(c\) of \(e_o\) can have its
string component canceled exactly when \(c/N\) is integral.
The resulting core coefficient is \(c/\bar\pi\), so the finite
core intersection is \(\widehat{\mathcal O}_E^{\,n_j-1}
\oplus\pi\widehat{\mathcal O}_E e\).
For an odd string at a place \(w\) in the \(\pi\)-half, let
\(L\) be the glued lattice, \(X=X_j(E_w)\) the core, and
\(O=\mathcal O_{E_w}\). Projection along the string gives
\(\operatorname{pr}_X L=O^{n_j}\), since \(\bar\pi\) is a unit there.
A core isometry preserving \(L\) preserves its projection,
so \(g\in\mathrm{GL}_{n_j}(O)\). Among such \(g\), preservation
of \(L\) is equivalent to
\((g-1)\operatorname{pr}_X L\subseteq L\cap X\), since this
condition gives \(gL\subseteq L\) and holds for \(g^{-1}\)
as well. By the two lattice formulas it is the last-row
condition. Self-duality gives preservation in the other
half by inverse conjugate transpose. At the chosen places
the gluing denominators are units and the reduction on the core
is the standard one.

\paragraph{The two finite frames at stage zero.}
\teamanchor{proof.weighted-stage-zero-lattice-chart}%
The filling lattice on \(Y_0\) is the odd-string lattice with
unscaled string vectors and gluing column \(e/\bar\pi+z/N\).
Write \(K_r\) for its full finite stabilizer and \(K(g)\) for the kernel
of its reductions at the chosen places. Let \(a_{\rm str}\) act by
\(\eta_0\) on the string and by the identity on the core. It sends the
filling lattice to the stage-zero lattice defined above, including
the gluing column. Let \(\eta\) act by \(\eta_0^{-1}\) on the core
and by the identity on the string. The equality
\(a_{\rm str}=(\eta_0 I_{Y_0})\eta\) shows that the finite stabilizer
and principal level on the stage-zero datum are
\[
   K_0^0=\eta K_r\eta^{-1},\qquad J_g=\eta K(g)\eta^{-1}.
\]
In the transported lattice frames the reduction of a stage-zero
element \(\eta k\eta^{-1}\) is the reduction of \(k\in K_r\).
The common quotient is \(\mathcal G=\prod_{w\in S_g}\mathrm{GL}_r(k_w)\),
where \(k_w\) is the residue field at \(w\). The core commutes with
\(\eta\). The odd-string stabilizer calculation at \(j=0\)
and the standard core reductions at the chosen places show
that its intersection with either principal level is \(K_0^X\).

The same test extracts the core component of any element of
\(B_0(\mathbb A_{E^+,f})\cap K(g)\). For the span \(I\) of the isotropic
half-frame, the lattice on \(I^\perp/I\) is the glued middle block.
The strictly grade-raising factor acts trivially on this quotient.
The core factor fixes \(z\) and preserves the induced lattice and
reductions, so belongs to \(K_0^X\). Its removal leaves an element of
\(U_0(\mathbb A_{E^+,f})\cap K(g)\).

At \(\tau\), let \(\kappa_\tau(l)\) be the number of columns of height
\(l\) in one diagram, with
\[
 \kappa_\tau(l)=
 \begin{cases}
  a\,{\bf1}_{\tau\in\mathcal T},&l=1,\\
  w_1(\tau)-\lfloor(k+t+1)/2\rfloor,&l=k,\\
  h-(t+1),&l>k,\ l\equiv k\bmod(t+1),\\
  0,&\text{otherwise}.
 \end{cases}
\]
In rank \(n_j\) keep columns of height \(l<n_j\) and twist by the
determinant exponent \(e_j(\tau)=\lfloor n_{j-1}/2\rfloor-w_j(\tau)\)
for \(j>0\), with \(e_0(\tau)=0\). We use Weyl evaluation
coordinates, the duals of the integral flag-minor polynomial
basis, with the positive form induced by the tensor product of
exterior-power norms. The weight matrix at \(\tau\) is the Schur
matrix times the determinant to the specified exponent. On
rational unitary elements read this matrix on the conjugate
of the embedded rational matrix. An algebraic form is a function
on the finite adelic group with open right stabilizer and
rational left covariance in the corresponding product weight.
At a coefficient embedding \(\iota:\mathbf C\hookrightarrow\mathbf C_p\),
the gauge of a value at \(g_f\) is the maximum absolute coordinate
of that value after applying the weight of \(g_f^{-1}\) at the
finite embeddings extending \(\iota\tau\circ\operatorname{conj}\).
This convention fixes the gauges at both readings in Theorem~\ref{thm:short-integral-forms}.

At \(X_m\) retain
\(c(l)=h_2-(t+1)/2\) columns at each height \(l\ge k\)
with \(l\equiv k\bmod(t+1)\), and put \(c(l)=0\) at other
heights. The diagram on \(Y_m\) has
\(c(l)+\kappa_\tau(l+1)-c(l+1)\) columns of height \(l<n_m-1\)
and determinant exponent \(e_m(\tau)\). As on \(X_m\), only
heights strictly less than the rank enter the polynomial part.
The power of the omitted coordinate in the branching is
\[
 b_\tau=e_m(\tau)+\sum_{l<n_m}\bigl(\kappa_\tau(l)-c(l)\bigr).
\]
These prescriptions specify the terminal restriction and the
scalar using \(\bar\pi^{\, -b_\tau}\) below.

\section{Column models and the theta period}

\subsection{Column classes and the finite type projection}
\teamanchor{proof.green-unipotent-criterion}
Let \(q\) be a finite field cardinality. Green's construction
\cite[Lemma~7.7 and Theorems~12--14]{tr3green}
associates to a monic squarefree polynomial
\(P=\prod_l P_l\in\mathbf F_q[X]\) of degree \(r\), with nonzero
constant term, the irreducible parabolic induction of the
cuspidal representations indexed by the distinct factors \(P_l\) of
degrees \(a_l=\deg P_l\). We choose compatible identifications
of roots with finite-torus characters. The degree is
\begin{equation}\label{eq:squarefree-green-degree}
   \dim\tau_P=\frac{\prod_{j=1}^r(q^j-1)}
                        {\prod_l(q^{a_l}-1)} .
\end{equation}
The unipotent radical of a proper parabolic with two blocks of
sizes \(a,r-a\) has no invariant in \(\tau_P\) unless \(a\) is a sum
of some \(a_l\). In the finite Mackey decomposition, the double
cosets are block shuffles of the inducing blocks relative to
the two target blocks. A split of an inducing block across
both target blocks projects the intersecting unipotent into
a proper parabolic radical of that cuspidal block. Its invariants
vanish by cuspidality. A contributing coset must thus put every
inducing block entirely on one side, which gives the claimed sum.
The same statement for the dual follows by taking the dual of the
finite invariant projector.

\teamanchor{proof.finite-type-constant-term}
For a smooth principal-level form \(f\), a rational parabolic
\(P=MN_P\), and a split finite place \(w\), suppose the local
finite type has no invariants under \(N_P(F_w)\cap K_w^0\).
The constant term
\(\int_{N_P(F)\backslash N_P(\mathbb A_F)}f(ng)\,dn\)
at \(g_w\in P(F_w)\) is unchanged by right translation of the
function by \(k\in N_P(F_w)\cap K_w^0\). In the integral
\(f(ngk)=f(n(gkg^{-1})g)\), and right multiplication of \(n\) by
\(gkg^{-1}\) preserves the quotient measure of the unimodular
adelic radical.
The integral is finite over the compact unipotent quotient.
Averaging over \(N_P(F_w)\cap K_w^0\) gives zero in the finite type.
The same calculation for each compact right translate of \(f\)
and the decomposition \(G(F_w)=P(F_w)K_w^0\) give zero for all \(g\).

At each \(w\) chosen over \(g_i\), the allowed labels are squarefree
monic of degree \(r\), with nonzero constant term and without a root
among \(x\in k_w\) with \(x^{M_\omega}=1\). A label is primitive
if it is irreducible with a generator of \(k_w^{(r)\times}\)
as a root, where \(k_w^{(r)}\) denotes the extension of \(k_w\)
of degree \(r\). A good tuple has allowed labels at every chosen
place, and at least one primitive label among the places over
each \(g_i\). Denote by \(e_0\) the sum of their central orthogonal
type idempotents in \(\mathbf C[\mathcal G]\). For a single finite
type \(\tau\) the coefficient at \(u\) in its central idempotent
is \(\dim(\tau)\operatorname{tr}\tau(u^{-1})/|\mathrm{GL}_r(k_w)|\).
At a primitive label there is one cuspidal block of size \(r\).
The compact part of any proper split parabolic radical reduces,
in a compact basis adapted to its flag, to the radical of a
proper finite parabolic. Refining the two-block flag gives the
same vanishing of invariants. Hence the constant-term argument
applies to each good tuple.

\teamanchor{proof.weighted-projection}%
Let \(\mathcal C\) be the column space of algebraic forms on the definite
unitary group \(U(X_0)\) of rank \(\kappa\), at the prescribed weight and level \(K_0^X\).
The initial Poincar\'e series takes values in bounded continuous
automorphic forms on the indefinite group \(U(Y_0)\) of rank \(r\),
fixed by the prescribed real type kernel and of principal level at \(S_g\).
Write \(\rho\) for the unitary action of \(\mathcal G\) on this space and put
\(W=\operatorname{im}\rho(e_0)\), \(C=\dim_{\mathbf C}\mathcal C\) and
\(R=\dim_{\mathbf C}W\). The finite constant-term test makes \(W\) cuspidal.

Evaluation of the columns in double-coset coordinates and in the local
Weyl-to-Bessel coordinates gives the input to a Poincar\'e series map
\(\mathcal P\) on \(U(Y_0)\). Its seed vectors use the product of
the full real Bessel vectors, the class cutoff and the finite
principal-coset indicator.
Let \(\mathcal R=\prod_{v\mid\pi}(1-z_v)\) on \(\mathcal C\), where
\(\pi\in\mathcal O_E\) satisfies \(\pi\bar\pi=N\) and \(z_v\) is the scalar
translation chosen at \(v\).
Write \(\mathcal C_{\rm ram}=\operatorname{im}\mathcal R\) for the ramified
column space.

\paragraph{Trivial stabilizers at the chosen level.}
\teamanchor{proof.weighted-free-level}%
On a definite group over \(E^+\), the stabilizer of any adelic representative
at a compact integral level is finite. The finite coordinates put its
matrix entries in a fixed fractional lattice and definiteness bounds them
at infinity, where the lattice is discrete. At a chosen place over an odd
prime \(p=g_i\) the split coordinates are over \(\mathbf Q_p\). The
principal congruence group \(1+pM_n(\mathbf Z_p)\) is torsion-free. For
\(I+p^hA\ne I\) with \(h\ge1\) and \(A\) having a unit entry, a power prime
to \(p\) leaves the least entry valuation of its difference from \(I\) equal
to \(h\). Its \(p\)-th power raises this valuation to \(h+1\), by the
binomial expansion. Conjugating a finite class stabilizer into this
principal level at the chosen place proves it is trivial. Thus the column
level, the enlarged level below, and the terminal level all have trivial
class stabilizers. At the terminal definite space \(Y_m\), the residue
conditions are identity at the chosen places and block upper triangular at
the twist places, so the principal condition still holds for every twist.
At any other integral level the stabilizer injects under reduction at the
chosen places by applying the same calculation to its kernel.

\teamanchor{proof.diamond-augmentation-kernels}
For a cyclic orbit of length \(u\) with shift \(z\) and coefficients
in any ring, \(\operatorname{im}(1-z)\) is the kernel of the sum of
the coordinates. Each difference has coordinate sum zero, and
successive partial sums give a preimage of each zero-sum vector.
The sum splits by inserting a coefficient at one coordinate.
On the product of \(f\) cyclic
orbits the tensor decomposition into the augmentation summands
and their free complements therefore gives the image of
\(\prod_v(1-z_v)\) as the intersection of the coordinate-wise
sum kernels. The decomposition works over the integral rings
of the coefficient embeddings. Over \(\mathbf C\) this image has
dimension \((u-1)^f\) for each rank-one free orbit of size \(u^f\).

\paragraph{The central action on the column classes.}
\teamanchor{proof.weighted-central-orbits}%
At each \(v\mid\pi\), the scalar \(z_v\) lifts a generator of
\(k_v^\times=\mathbf F_N^\times\), acts by the inverse conjugate scalar
at \(\bar v\), and is trivial elsewhere. The places \(v\mid\pi\) choose
one from each conjugate pair and number \(f\). The translations lie in
the chosen principal level since \(N\ne g_i\). Write \(K_0=K_0^X\) for the column level. This level and the central
elements \(z_v\) generate \(K^+\). The last-row congruence
shows that \(K^+/K_0\simeq\prod_{v\mid\pi}\mathbf F_N^\times\), since
\(\prod_vz_v^{a_v}\) belongs to \(K_0\) precisely when \(N-1\) divides
each \(a_v\). If right translation fixes the \(K_0\)-class of a representative,
the corresponding rational element belongs to the trivial stabilizer
of that representative at \(K^+\). Thus the translating element lies
in \(K_0\), and the quotient acts freely.

On an orbit, choose representatives \(a_fz\) from one fixed \(a_f\).
The orbit values are then copies of the same coefficient space on which
the \(z_v\) act by cyclic shifts, preserving its local Weyl gauges.
Apply the \hyperlink{proof.diamond-augmentation-kernels}{augmentation
calculation for cyclic shifts} to this orbit over the coefficient ring.
In particular the integral ramified columns at a coefficient embedding
are the image of the integral columns under \(\mathcal R\), and
\[
   \dim\ker\mathcal R
   =C\bigl(1-(1-(N-1)^{-1})^f\bigr)\le fC/(N-1).
\]
The triangle inequality for the cyclic shifts gives a squared supremum
norm loss of at most \(4^f\) under every coefficient automorphism.

\subsection{The marked elliptic curve and the oscillator}
\paragraph{The finite and real conventions.}
\teamanchor{proof.weighted-oscillator-sign}%
For a Hom space with the prescribed source and target Hermitian
forms, use the Hermitian pairing \((x,y)\mapsto\operatorname{tr}(x^\dagger y)\),
where \(\dagger\) is the Hermitian adjoint. Use the additive character
\(\psi=\psi_\infty\psi_f\) with
\[
 \psi_{\infty,\tau}(z)=\exp(-2\pi i\,2\Re z),\qquad
 \psi_f(x_f)=\exp(2\pi i\operatorname{Tr}_{E/\mathbf Q}a),\quad
 x_f-a\in\widehat{\mathcal O}_E,\quad a\in E .
\]
Such \(a\) exists by additive approximation; its integral ambiguity
has integer trace. The product of the real factors is \(\psi_\infty\),
so \(\psi\) is trivial on the diagonal \(E\). In rational coordinates
the Weil cocycle is \(\psi(j_{\rm Weil}\operatorname{tr}(y^\dagger x)/2)\).
At \(\tau\), with \(c_\tau=\Im\tau(j_{\rm Weil})>0\), its value is
\(\exp(2\pi i c_\tau\Im\operatorname{tr}(y^\dagger x))\).
In the standard finite self-dual coordinates put
\(\psi_0(z)=\psi_f(j_{\rm Weil}\alpha\bar\alpha z)\).
The absolute different identity above makes
\(\widehat{\mathcal O}_E\) its own annihilator. Write \(L_f\) for
the integral lattice in these frames. With \(\langle y,x\rangle
=\operatorname{tr}(y^\dagger x)\), the finite vacuum is
\[
   v_0(x)={\bf1}_{L_f}(x)
           \psi_0\!\left(\tfrac12c_0\langle x,x\rangle\right).
\]
In this lattice model the Heisenberg operator is
\[
   (\rho_f(t)f)(x)=\psi_0\!\left(\tfrac12\langle t,x\rangle\right)f(x+t).
\]
The symplectic representation is generated by these translates
of \(v_0\). The operators multiply with cocycle
\(\psi_0(\langle u,t\rangle/2)\) for \(\rho_f(t)\rho_f(u)\).
The trace-one identity for \(c_0\) gives the normalized lattice action
on \(L_f\) used for the averages below, also at places over two.
In the real oscillator use the Gaussian of squared norm one,
with creation coordinates in the signed orthonormal frames.
The theta functional \(\Theta\) is the sum over the rational
points in a Schr\"odinger polarization with self-dual additive
measure. It is invariant under rational Heisenberg translations.
At a split place of a modulus coprime to its conjugate, the
standard finite Schr\"odinger model on the chosen matrix half
has vacuum the integral-box indicator. Naming a residue function
means multiplying this indicator by the pullback of that function.
In the lattice model this is equivalently its finite Fourier
expansion in translates on the dual half of the vacuum.

\paragraph{Constant terms of the normalized elliptic translates.}
\teamanchor{proof.weighted-elliptic-torsion-values}%
The base theta model has the odd sigma section \(s_\Lambda\) and its
translate \(\theta\) by an order-two point \(t_0\), normalized by
\(\theta(0)=1\). The two components of \(t_0\) under the two idempotents
of \(\mathcal O_K/2\mathcal O_K\) are nonzero. This is the condition that
neither \(\omega t_0\) nor \(\bar\omega t_0\) be a period for
\(\omega=(1+\sqrt{-d})/2\). Write \(a_1\) for the coefficient of the
marked cubic \(y^2+a_1xy=x^3+x\), with \(t_0=(0,0)\). Its discriminant
and invariant are
\[
  \Delta=a_1^4-64,\qquad j=\frac{(a_1^4-48)^3}{a_1^4-64}.
\]
Take the cyclic self-isogeny \(k+\omega\) for a sufficiently large integer
\(k\). Its kernel is cyclic by primitivity in \(\mathcal O_K\) and
invertibility of the period ideal. Its norm \(n=k^2+k+(d+1)/4\) is
nonsquare, lying strictly between \(k^2\) and \((k+1)^2\). The diagonal
of the integral modular polynomial vanishes at \(j\) and is monic up to
sign. Indeed each factor
\(j(\tau)-j((u\tau+b)/v)\), \(uv=n\), has distinct leading cusp
exponents \(-1\) and \(-u/v\), so the product has a root of unity as
its integral leading coefficient. Thus \(j\) is integral, and \(a_1\)
is integral as a root of the monic polynomial
\((X^4-48)^3-j(X^4-64)\).

The discriminant \(\Delta\) is a unit at every finite coefficient embedding.
At odd \(p\), \(|\Delta|_p<1\) would give
\(|a_1^4-48|_p=|16|_p=1\), contradicting integrality of \(j\).
At \(p=2\), take a good model of the given \(j\) after a finite coefficient
extension. For example take \(y^2+Bxy+y=x^3\) with
\((B^4-24B)^3=j(B^3-27)\). A root \(B\) of this monic integral
equation is integral, and \(\widetilde B^3=1\) in the residue field would
give \(1=0\) in the displayed equation. Thus \(B^3-27\) is a unit.
The CM endomorphisms of the generic curve extend over the good elliptic
model by the N\'eron mapping property. The two idempotents modulo \(2\)
split its finite flat group of 2-torsion into rank-two factors. On the
geometric special fiber their tangent dimensions add to one, since
the differential of doubling is zero. A rank-two factor is either
\'etale with tangent dimension zero or connected with positive tangent
dimension. Hence exactly one factor is \'etale. The generic point
\(t_0\) has a nonidentity component in that factor, whose specialization
is injective on geometric points. In particular \(t_0\) specializes
away from the origin of the good model.

Translate this integral point to \((0,0)\) in the good Weierstrass model.
Its order two makes the coefficient of \(y\) zero, leaving an equation
\(y^2+A_1xy=x^3+A_2x^2+A_4x\) with integral coefficients. Its discriminant
is \(A_4^2((A_1^2+4A_2)^2-64A_4)\), so \(A_4\) is a unit. Remove
\(A_2\) by \(y\mapsto y+s x\) with \(s^2+A_1s=A_2\) and scale by a
fourth root of \(A_4\). Both changes are integral with unit scaling.
Two Weierstrass models of this normalized shape representing the same
marked curve have change of scale \(u\) with \(u^4=1\). Indeed the
translations in \(x,y\) vanish at the marked point and the coefficient
of \(x\) is one in both models. Thus \(|\Delta|_2=1\).

\teamanchor{proof.marked-cm-torsion-germ}%
Use the differential of the marked model as the coordinate on
its universal cover. The odd reduced sigma section \(s_\Lambda\)
has derivative one at zero. Its defining exponential removes
\(s_2z^2/2\) from the ordinary sigma function, where the zeta
quasiperiod at \(\lambda\in\Lambda\) is
\(s_2\lambda+\pi\bar\lambda/\operatorname{area}(\Lambda)\).
The de Rham class \([\wp(z)\,dz]+s_2[dz]\), with periods
proportional to \(\bar\lambda\), is the eigenspace vector for the
antiholomorphic eigenvalue of a nonreal CM endomorphism.
This describes \(s_2\) in the algebraic de Rham basis
\([\wp(z)\,dz],[dz]\), so \(s_2\) is algebraic and transports
under automorphisms fixing \(K\). The identity
\((\log\sigma_\Lambda)''=-\wp\) then determines the odd
derivative-one sigma germ from the Weierstrass coefficients.
Thus the reduced sigma germ transports in the marked
differential coordinate.

For a reduced section \(s\) write
\[
 U_y s(z)=A_y(z)s(z+y),\qquad
 A_y(z)=\exp\bigl(-\pi(z\bar y+|y|^2/2)/
                         \operatorname{area}(\Lambda)\bigr).
\]
This is Bannai and Kobayashi's \(U_y^{\mathrm M}\) for
\(H(z,y)=z\bar y/\operatorname{area}(\Lambda)\)
\cite[arXiv v4, \S1.3]{bannai-kobayashi-theta}.
For a symmetric divisor \(D\) on the marked curve, take a
coefficient field containing the curve, its invariant
differential, \(D\) and the Taylor coefficients of its reduced
section \(s\). The Mumford isomorphism and its analytic expression
\cite[arXiv v4, Proposition~2.3, Corollary~2.4 and
Lemma~2.7, pp.~21--22 and~24]{bannai-kobayashi-theta}
identify \((U_y s)(nz)/s(nz)\), for \(ny/2\in\Lambda\), with
the canonical rational function of \(D\) and the deeper
torsion labels \(y/n,y/(2n)\). Take \(n=2N_y\) if \(N_y y\in
\Lambda\). The function then uses torsion of order dividing
\(4N_y^2\). Its construction from pullback, inversion and
tensor products commutes with conjugation of the curve, divisor
and labels, and the trivialization scalars cancel in the
canonical isomorphism. Multiplying by the transported germ of
\(s(nz)\) and substituting \(z/n\) shows algebraicity and exact
transport of the translated germ.

Apply this first to \(D=[0]\), \(s=s_\Lambda\) and \(y=t_0\).
The section \(\theta=U_{t_0}s_\Lambda/(U_{t_0}s_\Lambda)(0)\)
transports to the section normalized to be one at zero on the
conjugate marked curve. Its divisor \([t_0]\) is symmetric
since \(t_0\) has order two. Applying the same formula to
\(D=[t_0]\), \(s=\theta\) supplies the germs of \(U_y\theta\).

For a coefficient embedding into \(\mathbf C_p\) write
\(H(z)=\max(|s_\Lambda(z)|_p,|\theta(z)|_p)\), where absolute values are
taken after the embedding. The two sections have disjoint zero sets, so
\(H(z)>0\). Put \(u=s_\Lambda(z)\), \(v=\theta(z)\). The
sigma duplication and theta addition formulas give
\[
 \theta(2z)=v^4-u^4,
 \qquad s_\Lambda(2z)^2=(uv)^2\bigl(4(v^4+u^4)+(a_1uv)^2\bigr).
\]
For the second formula, use \(v^2/u^2=\wp(z)-\wp(t_0)\) in the
equation for \(\wp'(z)^2\) and the sigma duplication formula. The first
is the even theta addition formula at equal arguments. These analytic
identities extend through the zeros of \(u\) and \(v\).
Normalize \(u,v\) by one of maximal absolute value. If both output
coordinates have smaller absolute value than the indicated fourth
power, their residues satisfy \(U^4=V^4\) with both \(U,V\) units and
\(8+a_1^2(U/V)^2=0\). Squaring the latter equation contradicts that
\(\Delta\) is a unit. The displayed formulas therefore give
\(H(2z)=H(z)^4\) at every coefficient embedding.

For any section \(f\) of degree \(k>0\) for the multiplier of
\(\theta^k\), the quotient \(f/\theta^k\) is a meromorphic function on
the elliptic curve with pole of order at most \(k\) at \(t_0\). Use the
ordinary Weierstrass coordinates evaluated at \(z+t_0\), whose poles
are at \(t_0\). Their monomials with pole orders \(2i\) and
\(2i+3\), together with the constant, give the basis with these pole
bounds by Riemann--Roch. Write \(u^2=x(z+t_0)v^2\) and \(G=y(z+t_0)v^3\).
After multiplying by \(\theta^k\), the basis elements are
monomials in \(u^2,v,G\) of degrees \(2,1,3\), respectively, where the
cubic identity is \(G^2+a_1u^2vG=u^6+u^2v^4\). By the ultrametric
inequality \(|G|_p\le H^3\). It follows that \(|f(z)|_p/H(z)^k\) is
bounded by the maximum absolute value of its coefficients in this basis.

Let \(y\) be torsion modulo \(\Lambda\) and put
\(R_y(z)=|A_y(z)|_p H(z+y)/H(z)\).
Raise the two twisted translates to an even multiple of the order
of \(y\). Their multipliers then agree with that of the same power
of \(\theta\), so the preceding basis gives a finite bound for
\(R_y(z)\), uniformly in \(z\). Shifting the torsion point \(y\) by a period
contributes the exponential of \(\pi i\) times a rational Riemann pairing
in the Appell--Humbert multiplier. Its absolute value is one, so \(R_y\)
depends only on \(y\bmod\Lambda\). Also \(R_y(z)^4=R_{2y}(2z)\) by the duplication of
\(H\) and \(A_y(z)^4=A_{2y}(2z)\). Hence the positive finite suprema of
\(R_{2^j y}\) are successive fourth powers of one another on a finite
orbit. Each equals one. At \(z=0\), \(H(0)=1\), and the actual
translated value \(A_y(0)\theta(y)\) is integral at every coefficient
embedding.

The exact germ transport identifies conjugates of the torsion
values on the conjugate marked models. A bound for automorphisms
fixing \(K\) suffices for all others by composing with complex
conjugation on the output and taking absolute values.
The lattice with its invariant differential and the marked half
period are specified by the marked model. There are finitely many
such models since \(a_1\) is algebraic. On each model the norm
\(e^{-\pi|z|^2/(2\operatorname{area}(\Lambda))}|\theta(z)|\) descends to
the compact elliptic torus. Its maximum, over these finitely many
models, gives one constant \(B_d\ge1\) for all torsion values and all
their complex conjugates.

\paragraph{The rank-one theta product and its finite projection.}
\teamanchor{proof.weighted-vacuum-projection}%
Write \(\nu=N_1\) in this paragraph and let \(\zeta\) have exact order
\(\nu\). Put \(\eta=\sqrt{2\pi/\sqrt d}\). The rank-one standard vacuum
uses the lattice \(L=r_\infty(\mathfrak a_0)\subset\mathbf C^\Phi\),
where \(r_\infty(\gamma)=(\eta\tau(\gamma))_{\tau\in\Phi}\) and
\(\mathfrak a_0=E\cap\alpha\widehat{\mathcal O}_E\) for the finite idele
\(\alpha\) above. The
\hyperlink{proof.weighted-datum-characters}{different calculation} gives
\(\mathfrak a_0\bar{\mathfrak a}_0=\mathfrak D_{E/K}^{-1}\).
Thus \(L\) is self-dual for the alternating form of the standard
Fock Hermitian form. In the \(E\) coordinates this is the trace pairing
\(\operatorname{Tr}_{E/\mathbf Q}(\bar x y/\sqrt{-d})\), using
\(\mathfrak D_{E/\mathbf Q}=\sqrt{-d}\,\mathfrak D_{E/K}\).

For a marked conjugate with period lattice
\(\Lambda_*=\lambda\mathfrak b\), where \(\mathfrak b\) has norm one,
and normalized section \(\theta_*\), set
\[
  \ell_i^\lambda(z)=\frac{\lambda}{\nu\eta}
           \sum_{\tau\in\Phi}z_\tau\overline{\tau(\zeta^i)},
  \qquad S_*(z)=\prod_{i=0}^{\nu-1}\theta_*(\ell_i^\lambda(z))^\nu .
\]
Choose a positive integer \(e\in\mathfrak b\).
For \(\gamma\in\mathfrak a_0\) the inverse different gives
\(\ell_i^\lambda(\nu e r_\infty(\gamma))
 =\lambda e\operatorname{Tr}_{E/K}(\gamma\bar\zeta^i)\in\Lambda_*\).

\teamanchor{proof.finite-fourier-orbit}%
For a finite additive abelian group \(D\) with character group
\(\widehat D\), orthogonality gives
\[
 |D|^{-1}\sum_{\chi\in\widehat D}\chi(a-b)=1_{\{a=b\}}.
\]
For \(a\ne b\), choose a character nontrivial on \(a-b\).
Multiplication by this character permutes \(\widehat D\) and multiplies
the sum by a factor different from one, so the sum vanishes.
The row orthogonality of the cyclic Fourier matrix at the distinct
\(\tau(\zeta)\), and
\(\operatorname{area}(\Lambda_*)=|\lambda|^2\sqrt d/2\), show that
the sum over \(i\) of the pullbacks of the elliptic Hermitian form,
each counted \(\nu\) times, is the standard Fock Hermitian form.
On the elliptic lattice the theta multiplier is
\(\exp(\pi i E_{\Lambda_*}(\bar\omega l,l))\), with \(E_{\Lambda_*}\)
the Riemann form. On both idempotent lines modulo \(2\), the sigma
sign cancels the sign from translating by the marked mixed point.
The multiplier is therefore one on \(\omega\Lambda_*\) and
\(\bar\omega\Lambda_*\). The Appell--Humbert law and
\(l=\omega l+\bar\omega l\) give the formula. Since the
\(\ell_i^\lambda\) commute with \(\bar\omega\), the product has
the canonical multiplier of the standard vacuum on \(\nu e L\).
For the principal marked model \(\Lambda=\Omega_0\mathcal O_K\),
use \(e=1\) and write \(\ell_i,S\) for this choice of \(\ell_i^\lambda,S_*\).
In particular \(S(0)=1\).

Let \(\Theta_{\rm vac}\) be the entire theta function of the standard
vacuum on \(L\). Use the trace-one element \(\omega\) in the adelic realization. For
\(\gamma\in E\) the rational translation formula takes
the form
\[
 \Theta_{\varrho(\operatorname{finVec}(\alpha^{-1}\gamma))F}
   = U_{-r_\infty(\gamma)}\Theta_F,\qquad
 \chi_f(\alpha^{-1}\gamma)=\chi_\infty(-r_\infty(\gamma))^{-1},
\]
where \(\operatorname{finVec}\) places the vector in the finite adeles,
\(\varrho\) is the Heisenberg translation, and \(\chi_f,\chi_\infty\)
are the finite and canonical archimedean multipliers. The operator
\(U_r\) is archimedean Heisenberg translation with its Gaussian factor. These identities
use invariance under the rational Heisenberg translations and the
product formula for the additive character, with the archimedean
Gaussian divided out. If \(\Theta_F=0\), then \(F\) vanishes at the
real-only arguments. Rational covariance moves these to arguments
with dense finite components, so continuity gives \(F=0\).

\teamanchor{proof.theta-vacuum-translation-basis}%
Let \(L'\) be a finite-index sublattice of a positive self-dual
Riemann lattice \(L\), with the multiplier restricted from its
vacuum \(\Theta_{\rm vac}\). This gives an ample line bundle on the
complex torus with lattice \(L'\). Commuting translations by \(w\)
with the automorphy operators for \(L'\) gives the Riemann character
of \(w\) on \(L'\). It is trivial exactly on \(L'^\vee\), giving
the translation kernel \(L'^\vee/L'\).
The line bundle is of separable type in characteristic zero.
Its theta group acts on sections with the centre acting by scalar
multiplication, and the action is irreducible by Mumford's
theorem \cite[\S1, Theorem~2, p.~297]{mumford-theta-isogeny}.
Divide each translation from \(L\) by its scalar on the vacuum.
The vacuum eigenvalues cancel the cocycle, and the normalized
operators for \(L'\) act trivially since the multiplier is inherited.
The operators of \(L/L'\) therefore act on the translates
\(U_w\Theta_{\rm vac}\), indexed by \(L'^\vee/L\), by distinct
characters from the perfect Riemann pairing. Their span is
invariant under the full theta group, whose shifts permute these
lines. Thus the translates form a basis, and the space has dimension
\([L:L']\).

For \(L'=\nu L\) the dual is \(\nu^{-1}L\) and the dimension is
\(\nu^{2f}\). The rational translation formula applied to the
expansion of \(S\) in this basis realizes \(S\) as the entire
theta function of one vector \(F_s\)
in the finite part of the actual standard model. To obtain the vacuum,
choose a translate of \(S\) whose coefficient on \(\Theta_{\rm vac}\)
is nonzero, and apply the sum of the normalized translations in
\(L/\nu L\). This kills the nontrivial characters. It gives a nonzero
scalar multiple of the vacuum as a sum of \(\nu^{2f}\) finite
Heisenberg translates of \(F_s\) with root-of-unity coefficients.

At any argument \(x\) of the finite adeles,
\(F_s(\operatorname{finVec}x)=\Theta_{\varrho(\operatorname{finVec}x)F_s}(0)\).
For \(x=\alpha^{-1}\gamma\), the rational formula gives the product of
elliptic translated values at the arguments \(-\ell_i(r_\infty(\gamma))\).
They are torsion modulo \(\Lambda\) because their traces lie in \(K\).
Finite translations of \(F_s\) are locally constant in the translation
parameter. By density, every finite adelic argument can be replaced by
a rational one with the same value. Composing finite translations adds
only root-of-unity phases, since some integer multiple of each argument
of the finite additive character lies in its open kernel. This
gives the integrality and conjugate bounds on the finite adeles for
every summand of the fixed vacuum projection.

\paragraph{The uniform bound for scaled vacua.}
\teamanchor{proof.weighted-vacuum-constant}%
Write \(c_s\ne0\) for the common scalar in the rank-one projection of
the vacuum. Each of the \(N_1^{2f}\) Heisenberg translates in the sum
contains \(N_1^2\) elliptic torsion factors and has a root of unity
as coefficient. The torsion-value bounds
give integrality at every coefficient place and the archimedean bound
\[
  N_1^{2f}B_d^{N_1^2}
  \le \exp\bigl((2+\log B_d)N_1^2\bigr),
\]
at every complex embedding, since \(f\le N_1\) and \(\log N_1\le N_1\).
Thus \(C_{\rm vac}=2+\log B_d\) is independent of \(s\). Use the product
of this normalization in the \(n\) coordinates of the rank-\(n\) vacuum.

\paragraph{Conjugating the normalized Taylor series.}
\teamanchor{proof.weighted-cm-jet-transport}\teamanchor{proof.cm-normalization}%
Use the marked elliptic curve and the standard Fock coordinates of
\hyperlink{proof.weighted-vacuum-projection}{the vacuum construction}.
Write \(\eta=(2\pi/\sqrt d)^{1/2}\), \(\nu=N_1\), and \(A_\sigma\)
for the area of the marked conjugate elliptic lattice \(\Lambda_\sigma\)
in its algebraic differential coordinate. For \(p\in\mathbf C^\times\)
write \(T_pF\) for the Taylor series of \(\Theta_F(pZ)\).
We use the scale
\[
 \mathrm{per}=\frac{s_0}{u_0}\frac{\eta}{\Omega_0},\qquad
 s_0^f=\chi_{\mathrm{fin}}(\alpha)^{-1},\qquad
 A_\sigma|\sigma(u_0)|^2=\pi e^{\ell_d}\frac{2\pi}{\sqrt d}.
\]
Here \(\chi_{\mathrm{fin}}=\upsilon_{\mathrm{fin}}|\cdot|_f^{-1/2}\)
is the finite multiplier character of the Weil model. Use the same
choices of \(s_0\) and \(u_0\) in the weighted jet at every stage.

The class group of \(K\) has odd order \(h_K\) by genus theory
since \(-d\) is a prime discriminant. For the marked elliptic curve
with CM by \(\mathcal O_K\) in our chosen embedding, the reflex field is
\(K\) and the reflex norm is the identity. Given \(\sigma\) fixing \(K\),
choose a finite idele \(s\) representing its restriction to \(K^{\rm ab}\)
under arithmetic reciprocity. Milne's theorem, with inverse
reciprocity, gives a \(K\)-linear quasi-isogeny \(u_\sigma\)
to the conjugate curve such that \(\sigma x=u_\sigma(s^{-1}x)\)
on the rational Tate module
\cite[2017 revision, (59) and Theorem~11.2, pp.~107--108]{period-milne-shimura}.
The integral Tate modules are the completions of the period
lattices. The inverse class of \(s\) therefore acts on the lattice
class, and the conjugates of the principal marked curve range
over all \(h_K\) maximal-order classes.
Choose a marked conjugate curve for each class \(c\), with lattice
\(\Lambda_c\) and discriminant \(\Delta_c\) in the differential
coordinate of its normalized cubic. The good-reduction argument
for the base cubic makes each \(\Delta_c\) a unit at all finite places.
Write
\(\Lambda_c=u_c\mathfrak d_c\Lambda\), with
\(\mathfrak d_c=\mathfrak a_{c^2}\mathfrak a_c^{-1}\) for a system of
ideal-class representatives \(\mathfrak a_c\), and \(\Lambda\) the
base lattice. These ideals represent the classes \(c\) and
\(\prod_c\mathfrak d_c=\mathcal O_K\).
For \(v\in\mathfrak d_c\) the scalar \(u_cv\) is the differential of
an isogeny to the \(c\)-curve. For \(v'\in\mathfrak d_c^{-1}\) the
scalar \(u_c^{-1}v'\) is the differential of an isogeny in the reverse
direction. These differentials are algebraic and integral on the
specified good models at every finite place, by extension of
isogenies to the elliptic schemes. Taking finite sums of products
of the \(v\)'s, and separately of the \(v'\)'s, proves that
\(\prod_c u_c\) is a unit at every finite place. Applying \(\sigma\)
to the same isogenies gives both lattice inclusions, hence
\(\Lambda_c^\sigma=\sigma(u_c)\mathfrak d_c\Lambda_\sigma\).
The discriminant-normalized area
\(|\Delta(L')|^{1/6}\operatorname{area}(L')\) of a lattice \(L'\)
depends only on its shape. Choose \(u_0\) with
\[
 u_0^{12h_K}=\prod_c u_c^{12}\Delta_c .
\]
It is a unit at every finite place. Since
\(\operatorname{area}(\Lambda_c^\sigma)
  =|\sigma(u_c)|^2\mathrm N(\mathfrak d_c) A_\sigma\)
and \(\prod_c\mathrm N(\mathfrak d_c)=1\), we have
\[
 (|\sigma(u_0)|^2 A_\sigma)^{h_K}
   =\prod_c |\sigma(\Delta_c)|^{1/6}
                         \operatorname{area}(\Lambda_c^\sigma).
\]
The class mean of the log normalized area now determines
\(|\sigma(u_0)|^2 A_\sigma\).

\teamanchor{proof.weighted-cm-area-mean}\label{sec:weighted-period-area}%
For a basis proportional to \(1,\tau\), with \(y=\Im\tau\),
the discriminant-normalized area divided by \(\pi\) is
\(4\pi y|\eta_{\rm D}(\tau)|^4\), where \(\eta_{\rm D}\) is Dedekind's
eta. Represent this class by the integral form \(Q\) of discriminant
\(-d\) and shape \(\tau\). Write
\(\zeta_Q(z)=\sum_{(j,k)\ne(0,0)} Q(j,k)^{-z}\) and
\(w_K=|\mathcal O_K^\times|\). The partial ideal zeta function is
\(\zeta_Q(z)/w_K\), and the first Kronecker limit formula
\cite[Theorem~1, (4), and (38)]{datum-duke-limit} gives
\[
 \lim_{z\to1^+}\left(d^{z/2}\zeta_Q(z)-\frac{2\pi}{z-1}\right)
 =2\pi\bigl(2\gamma-\log4-\log(y|\eta_{\rm D}(\tau)|^4)\bigr).
\]
Multiplying by \(d^{-z/2}/w_K\) gives the ratio of constant term to
residue as \(2\gamma-\log4-\log(y|\eta_{\rm D}(\tau)|^4)-\tfrac12\log d\).
The residues are equal, and quadratic reciprocity identifies the
character of discriminant \(-d\) with \(\chi_d\). Thus the ratio for
the sum \(\zeta(z)L(z,\chi_d)\), namely \(\gamma+(L'/L)(1,\chi_d)\),
is the average of these class ratios. Adding \(\log(4\pi)\) to the
resulting mean of \(\log(y|\eta_{\rm D}(\tau)|^4)\) gives
\(\ell_d+\log(2\pi/\sqrt d)\) for the mean log normalized area divided
by \(\pi\).
Also, for a finite idele \(a_f\), choose \(k>0\) such that the
fractional ideal of \(a_f^k\) is principal, say generated by \(a\).
The splitting character is unramified at the finite places and
its archimedean component is \(\prod_\tau\tau(a)/|\tau(a)|\).
Triviality on \(E^\times\) and the product formula give
\(\chi_{\mathrm{fin}}(a_f)^k=\prod_{\tau\in\Phi}\tau(\bar a)\in K\).
Thus the modulus of \(\chi_{\mathrm{fin}}(a_f)\) is preserved under
all \(\sigma\) fixing \(K\). Since
\(\mathfrak a_0\overline{\mathfrak a_0}=\mathfrak D_{E/K}^{-1}\),
\(|\alpha|_f^{1/f}=\operatorname{rd}_E/\sqrt d\), so
\(|\sigma(s_0)|^2=\operatorname{rd}_E/\sqrt d\).

The \hyperlink{proof.marked-cm-torsion-germ}{marked germ calculation}
transports the Taylor series using the deeper torsion labels.
In the convention \(E_\Lambda(x,y)=\Im H(x,y)\), the ordered law is
\(U_xU_y=e^{-\pi i E_\Lambda(x,y)}U_{x+y}\)
\cite[arXiv v4, Proposition~1.14(iii)]{bannai-kobayashi-theta}.
For \(nx,ny\in\Lambda\) this phase is the inverse of the Weil
pairing of \(x/(2n),y/(2n)\) at order \(2n^2\), with
\(e_M(P,Q)=e^{2\pi i M E_\Lambda(P,Q)}\).
Track these labels together with those of the Mumford functions.
The choice of a period representative for the marked point
contributes a constant that cancels in the normalization of \(\theta\).

For each \(\sigma\) fixing \(K\), choose
\(\Lambda_\sigma=\lambda_\sigma\mathfrak b_\sigma\) with
\(\mathfrak b_\sigma\) a fractional ideal of norm one.
Such a representative is \(\mathfrak c/\overline{\mathfrak c}\)
since every ideal class is a square. Thus
\(|\lambda_\sigma|^2=2A_\sigma/\sqrt d\).
The action on torsion commutes with \(\mathcal O_K\), as the
differentials of the CM endomorphisms are fixed by \(\sigma\).
The Tate modules of \(K/\mathcal O_K\) and \(K/\mathfrak b_\sigma\)
are the respective completions of these two rank-one lattices.
Their induced isomorphism is multiplication by an idele
\(\beta_\sigma\in\mathbb A_{K,f}^\times\) with
\(\beta_\sigma\widehat{\mathcal O}_K=\widehat{\mathfrak b}_\sigma\).
Use representatives \(v\in K\) as close to \(\beta_\sigma\)
as needed for any finite list of deeper torsion lifts. This
represents the image of \(\Omega_0 x\) by \(\lambda_\sigma v x\)
simultaneously for that list. Compatibility with the Weil
pairings gives \(\beta_\sigma\bar\beta_\sigma
=\chi_{\mathrm{cyc}}(\sigma)\) as an element of
\(\widehat{\mathbf Z}^{\,\times}\). Indeed, in the norm-one ideal
frame the alternating pairing on rational lifts is the base
pairing multiplied by \(v\bar v\), and the equality of Weil
pairings at all orders determines its residue units at every
rational prime.

For standard rank \(r_0\), use the product \(S(Z)\) from the
vacuum construction in all \(r_0\) coordinates. Let \(F\) be
its vector. The finite translation projection expresses the
vacuum as a finite combination of translates of \(F\).
These translates therefore span the finite part.
Take the product \(S_\sigma\) of the sections \(S_*\) from the
\hyperlink{proof.weighted-vacuum-projection}{rank-one construction}
in all \(r_0\) coordinates with \(\lambda=\lambda_\sigma\)
and \(\theta_*=\theta_\sigma\).
For \(e>0\) in \(\mathfrak b_\sigma\), this product has the standard
vacuum multiplier on the product lattice with factors \(\nu e L\).
The \hyperlink{proof.theta-vacuum-translation-basis}{translation basis}
on this lattice realizes \(S_\sigma=\Theta_{F_\sigma}\)
on the same standard finite part.

At a rational finite argument \(\alpha^{-1}\gamma\) the
translation of \(S\) translates its \(i,k\)-th elliptic factor
by \(\Omega_0 x_{ik}\), with
\(x_{ik}=-\operatorname{Tr}_{E/K}(\gamma_k\bar\zeta^i)/\nu\).
Applying \(\mathrm{per}\) to the complex variables leaves the
linear coefficients \((s_0/u_0)\overline{\tau(\zeta^i)}/\nu\).
Their conjugates are the coefficients for \(S_\sigma\) at
\[
 t_\sigma=\sigma(s_0/u_0)\eta/\lambda_\sigma,
 \qquad
 |t_\sigma|^2
    =\frac{\operatorname{rd}_E}{\sqrt d}
       \frac{\pi}{A_\sigma|\sigma(u_0)|^2}=\Omega^{-1},
\]
after the permutation \(\tau\mapsto\sigma\circ\tau\).
Take \(v\) representing all the elliptic translates and their
deeper torsion arguments and sufficiently close to \(\beta_\sigma\)
that the finite translates of \(F_\sigma\) at
\(\alpha^{-1}v\gamma\) and at \(\beta_\sigma\alpha^{-1}\gamma\)
coincide. This is possible by local constancy. The conjugation
of the elliptic germs then gives
\[
 \operatorname{rename}_\sigma\bigl(\sigma T_{\mathrm{per}}
       \varrho(\operatorname{finVec}x)F\bigr)
 =T_{t_\sigma}\varrho(\operatorname{finVec}(\beta_\sigma x))F_\sigma .
\]
The equality holds at all finite arguments \(x\) by density of
the rational arguments and local constancy on both sides.
Taylor series at nonzero scale are injective on finite vectors,
by entire continuation and rational translation covariance.
The formula thus extends by semilinearity to a map \(L_\sigma\)
on the finite part, with
\(\operatorname{rename}_\sigma(\sigma T_{\mathrm{per}}G)
=T_{t_\sigma}L_\sigma G\).
It respects the finite translations through \(x\mapsto\beta_\sigma x\).
Indeed the Heisenberg cocycle and the finite normalization
phases are finite trace-character values, and
\(\sigma(\psi_f(z))=\psi_f(\beta_\sigma\bar\beta_\sigma z)\).
The covariance follows first on the translates of \(F\), then
on their span.

\begin{lemma}[Averaging on the moved vacuum lattice]
\label{lem:finite-vacuum-overlap}
\teamanchor{proof.finite-vacuum-overlap}%
In the finite lattice model of the
\hyperlink{proof.weighted-oscillator-sign}{fixed oscillator},
let \(L\) be the self-dual vacuum lattice with vacuum \(v_0\).
For any finite unitary move \(g\), put \(H=L\cap gL\) and
\(h_g=[gL:H]=[L:L\cap g^{-1}L]\).
The probability Haar projector on the \(gL\)-fixed line sends
\(v_0\) to
\[
 A_g v_0=\frac{1}{h_g}\sum_{t\in gL/H} T(t)v_0,
 \qquad \langle v_0,A_g v_0\rangle=\frac{\|v_0\|^2}{h_g},
 \qquad T(t)=\psi_0(c_0\langle t,t\rangle/2)\rho_f(t).
\]
With the finite Weil multiplier of this model, if \(u_fL=L\cap
g^{-1}L\) and \(\Delta_f(g)=\chi_{\mathrm{fin}}(\det u_f)\), then
\[
 \omega_f(g)v_0=\Delta_f(g)A_gv_0,\qquad
 |\Delta_f(g)|^2=h_g .
\]
\end{lemma}

\begin{proof}
The cocycle of \(T(t)T(u)\) relative to \(T(t+u)\) is
\(\psi_0(\bar c_0\langle u,t\rangle)\), using
\(c_0+\bar c_0=1\) and \(\psi_0(\bar z)=\psi_0(-z)\).
It is trivial on \(L\times L\), and unitarity gives the same
identity on \(gL\times gL\), including at dyadic places.
The vacuum is fixed by \(T(L)\) in the lattice model. For
\(t\notin L\), a translation from \(L\) acts on \(T(t)v_0\)
by a nontrivial commutator, by self-duality. Its pairing with
\(v_0\) is therefore zero. The translates span the finite model,
so averaging on \(L\) has image \(\mathbf C v_0\).
The identity \(T(gt)\omega_f(g)=\omega_f(g)T(t)\) makes the
\(gL\)-fixed line \(\mathbf C\omega_f(g)v_0\).
Since \(T(H)\) fixes \(v_0\), the normalized Haar integral
over \(gL\) becomes the indicated finite sum. Only the identity
coset contributes to the pairing. In the lattice-model action
the move on \(v_0\) is
\(\Delta_f(g)\int_L v_0(t)\rho_f(gt)v_0\,dt\), with \(L\) of
mass one and \(v_0(0)=1\) in this realization. Its integrand is
\(T(gt)v_0\) by unitarity and the vacuum formula. Pushing
probability Haar to \(gL\) gives the displayed scalar.
Its squared modulus is
\(|\det u_f|_f^{-1}=[L:u_f L]=h_g\) because \(\upsilon_f\)
is unitary.
\end{proof}

\paragraph{The moved vacuum and its entire majorant.}
\teamanchor{proof.weighted-cm-moved-vacuum}%
Use Lemma~\ref{lem:finite-vacuum-overlap} with
\(L=M_f=\widehat{\mathcal O}_E^{\,r_0}\) and \(v_0\) the unit vacuum.
Write \(\beta_\sigma=z a_f\) with \(z\bar z=1\) and
\(a_f\in\widehat{\mathcal O}_E^\times\). At a nonsplit pair the
valuation of \(\beta_\sigma\) is zero, and at a split pair its
two valuations are opposite, so such a factorization is
obtained by retaining just these valuations in \(z\).
With the same symbol for the central unitary scalar matrix,
\(L_\sigma v_0=c_\sigma\omega(z)v_0\) with \(c_\sigma\ne0\).
Apply \(L_\sigma\) to the finite average \(A_gv_0\) in
Lemma~\ref{lem:finite-vacuum-overlap}. It sends each term \(T(t)v_0\) to
\(c_\sigma\omega_f(z)T(a_f t)v_0\) by translation covariance and
\(\beta_\sigma=z a_f\). The scalar unit \(a_f\) permutes
\(gM_f/(M_f\cap gM_f)\), so
\(L_\sigma A_gv_0=c_\sigma\omega_f(z)A_gv_0\).
The action formula for \(\omega_f(g)v_0\) now gives the ratio
\(\sigma(\Delta_f(g))/\Delta_f(g)\), since \(z\) commutes with \(g\).
As \(\beta_\sigma\) also commutes with \(g\), translation covariance
extends the identity from \(v_0\) to the spanning translates:
\begin{equation}\label{eq:weighted-cm-weil-transport}
 L_\sigma\omega_f(g)
   =\frac{\sigma(\Delta_f(g))}{\Delta_f(g)}\,
      \omega_f(g)L_\sigma .
\end{equation}
The ratio has modulus one by the principal-ideal calculation.

\teamanchor{proof.shared-cm-residue-transport}%
Let \(\mathfrak m\) be an integral modulus prime to its conjugate,
supported at split pairs. In the integral matrix box on the chosen halves, let \(F_S\)
be the vacuum multiplied by the indicator of the residue matrix \(S\)
modulo \(\mathfrak m\).
Write \(D\) for the additive matrix module over
\(\mathcal O_E/\mathfrak m\).
The dual-half translations \(T(x_B)\) for dual residues \(B\)
act on the box by \(\psi_{\mathfrak m}([X,B])\), where
\([X,B]\) is the matrix trace pairing in the opposite shapes.
The character \(\psi_{\mathfrak m}\) is primitive for this
pairing because the two lattices in the Schr\"odinger model
are dual. Thus
\[
 F_S=\frac{1}{|D|}\sum_B
                  \psi_{\mathfrak m}(-[S,B])T(x_B)v_0
\]
by \hyperlink{proof.finite-fourier-orbit}{additive orthogonality}.
Changing the lifts \(x_B\) by an integral vector on the dual
half adds no phase, since that half is isotropic.
For a general residue function \(f\), summing this identity
with weights \(f(S)\) gives its normalized counting transform
in the same vacuum basis.

In \(\beta_\sigma=z a_f\) take \(a_f=1\) on the halves of
\(\mathfrak m\) and \(a_f=\chi_{\mathrm{cyc}}(\sigma)\)
on their conjugates. These choices preserve
\(a_f\bar a_f=\chi_{\mathrm{cyc}}(\sigma)\); elsewhere retain
the original factorization. Acting on the coefficient by
\(\sigma\) and on the translation by \(a_f\) in the last
display reindexes both by \(B\mapsto\chi_{\mathrm{cyc}}(\sigma)B\),
a bijection of the same module. Translation covariance and
\(L_\sigma v_0=c_\sigma\omega_f(z)v_0\) then give
\[
                       L_\sigma F_S=c_\sigma\omega_f(z)F_S .
\]
The scalar \(c_\sigma\) is the one in this rank and for this
factorization. Any fixed scalar multiplying \(F_S\) contributes
its \(\sigma\)-image.

Let \(v_{\rm int}=c_s^{r_0}v_0\) be the scaled vacuum already
chosen in the definite chain. The constant term of the
transport, after finite translation, is the conjugate value
of \(v_{\rm int}\) at the corresponding finite point. Because
\(\beta_\sigma\) is invertible, these values bound
\(L_\sigma v_{\rm int}\) at all finite arguments by
\(\exp(C_{\rm vac}\nu^2 r_0)\).
\teamanchor{proof.shared-theta-mean-square}%
The squared Hilbert norm of a theta vector is its normalized mean
squared value on the adelic vector quotient by the rational
vectors. In a Schr\"odinger polarization this follows by integrating
the squared rational summation first in the dual translation
variable, which kills the cross terms, then in the remaining
translation variable. Absolute values descend to this quotient,
and the finite-only arguments have dense image by archimedean
approximation with rational vectors. Hence the Hilbert norm
is bounded by the finite supremum. Since the unit vacuum
and its unitary moves have Hilbert norm one,
\(|\sigma(c_s^{r_0})c_\sigma|\le \exp(C_{\rm vac}\nu^2 r_0)\).

\teamanchor{proof.shared-theta-rational-correlation}%
For Schwartz vectors \(f_1,f_2\) in the same oscillator, rational
summation and Poisson give
\begin{equation}\label{eq:shared-theta-rational-correlation}
 \overline{\Theta(f_1)}\Theta(f_2)
    =\sum_\gamma\langle f_1,\varrho(\gamma)f_2\rangle ,
\end{equation}
where \(\gamma\) runs over the rational Heisenberg vector space.
In a rational Schr\"odinger polarization, fix the difference of
the two rational position variables and apply Poisson in the first,
with the self-dual additive measures. The difference gives the
translation and the dual rational variable gives the modulation.
The Weyl half-phase on the rational pairs is one by the product
formula for the additive character. Omitting the Weyl phase,
the coefficient is the partial Fourier transform in \(x\) of
\(\overline{f_1(x)}f_2(x+a)\). The linear change
\((x,a)\mapsto(x,x+a)\) and the partial Fourier transform
preserve the Bruhat--Schwartz class, so the sum over both phase
coordinates is absolute.

For a unit moved vacuum one has the uniform pointwise bound
\[
 \sup_y|(\omega(g)v_0)(y)|\le \exp(O_d((f r_0+1)^2)).
\]
Use \eqref{eq:shared-theta-rational-correlation} with
\(f_1=f_2=\varrho(y)\omega(g)v_0\) and \(\gamma\in E^{r_0}\)
in the prescribed rational embedding. The translations by \(y\)
affect the coefficients only by phases. Unitarity and the
vacuum matrix coefficient bound their moduli by
\[
  1_{\{\alpha^{-1}g^{-1}\gamma_f\in M_f\}}\,
  \exp\left(-\frac{\pi}{\sqrt d}
                \sum_{\tau,k}|\tau(\gamma_k)|^2\right).
\]
Two distinct vectors in the indicated lattice have distance
at least one in the unscaled complex coordinates. For their
difference \(\gamma_0\), the finite conditions, unitarity,
and \(\alpha\bar\alpha\widehat{\mathcal O}_E
=\mathfrak D_{E/K}^{-1}\widehat{\mathcal O}_E\)
put \(\sum_k\bar\gamma_{0,k}\gamma_{0,k}\) in the inverse
relative different. Its trace to \(K\) is a positive rational
integer equal to the squared distance. In real dimension
\(D_0=2fr_0\), a unit-separated set has at most
\((2R+1)^{D_0}\) points in a ball of radius \(R\). Bounding
\(e^{-c r^2}\le e^{(D_0+1)^2/(4c)} e^{-(D_0+1)r}\) and summing
over integer shells proves the bound.

Consequently the entire theta of the transported vector satisfies
\begin{equation}
 \label{eq:weighted-cm-envelope}
 \left|\Theta_{L_\sigma\varrho(\operatorname{finVec}x)
                      \omega(g)v_{\rm int}}(Z)\right|
 \le \exp\left(C_d(\nu r_0+1)^2+\frac{\|Z\|^2}{2}\right).
\end{equation}
One can take \(C_d=C_{\rm vac}+2d+6\). In the squared
moved-vacuum bound the count over integer shells is at most
\(3^{D_0}(1-e^{-1})^{-1}\) after the factor
\(\exp((D_0+1)^2\sqrt d/(4\pi))\) is removed.
Taking the square root and using \(f\le\nu\) gives the
term \(2d+6\) in this choice. Include \(C_d\) in the fixed
constant of the scale condition \(10^{12}C_0\le\log\log b\).
The factor \(\exp(\|Z\|^2/2)\) removes the unit real Gaussian
from the theta value. The finite translations move the
evaluation point and introduce a phase. Each extra determinant
character in a definite pair is algebraic of its prescribed
weight, with modulus one after conjugation. To see this on a
finite norm-one element, pass to a power whose ideal is
principal, generated by \(a\). The product \(a\bar a\) is a unit.
On doubling that power one can therefore use \(a/\bar a\),
a rational norm-one generator, and an integral compact factor.
The compact character value is a
root of unity by smoothness, and the rational norm-one point
contributes only powers of conjugates of complex modulus one.
Thus \eqref{eq:weighted-cm-envelope} applies to each moved
vacuum on the standard Hom space of the definite pair.
For a complex automorphism not fixing \(K\), compose on its
output with complex conjugation before taking the norm.
The Weyl Gram matrix has real integral entries, so this
preserves its norm as well as the scalar moduli.

\subsection{The terminal restriction and the lifted forms}

\paragraph{The integral terminal branching map.}
\teamanchor{proof.weighted-terminal-branching}%
Use \(n=n_m-1\). Among the upper columns of height \(h\), let
\(\beta_{\tau,h}\) count the kept columns and \(\gamma_{\tau,h}\)
count those shortened by one box.
Thus the lower height-\(h\) count is
\(\mu_{\tau,h}=\beta_{\tau,h}+\gamma_{\tau,h+1}\).
For the weighted shape, \(\beta_{\tau,h}=0\) for \(h<\kappa\).
Positive kept heights are congruent to \(\kappa\bmod t+1\), whereas
\(n=\kappa+m(t+1)-1\), so \(\beta_{\tau,n}=0\). The upper columns have
height \(<n+1\), so \(\gamma_{\tau,n+1}=0\) and \(\mu_{\tau,n}=0\).
The determinant exponents on the two blocks therefore agree. Write \(J\) for the total
number of lower boxes in heights \(h\ge\kappa\).
We construct a nonzero integer branching matrix in the evaluation
coordinates, with Weyl operator norm at most \(\max(1,J)^{3J}\),
for the seesaw and the length and index estimates.

\teamanchor{proof.weighted-fischer-gram}%
For a column diagram \(\nu'\), let \(b_i(X)\) be the standard
products of flag minors and put \(e_{\nu'}(X)=(b_i(X))_i\).
Apply Akin, Buchsbaum and Weyman's straightening and basis results
\cite[Lemma~II.2.15 and Theorem~II.2.16]{geometry-akin-buchsbaum-weyman}
with empty inner partition and their row lengths equal to our column
lengths. Every product of flag minors of this shape is an integral
combination of the \(b_i\).
In the tensor product of exterior
powers with its standard orthonormal exterior bases, the
coordinate vector \(w_{\nu'}(X)=\bigotimes_{\text{columns }h}
(X_1\wedge\cdots\wedge X_h)\) is therefore \(C_{\nu'}e_{\nu'}(X)\)
for an integer matrix \(C_{\nu'}\). It contains the identity
rows indexed by the standard products. In particular its
integral image in the tensor space is saturated. If \(f_{\nu'}\)
is the highest product of leading principal minors, Cauchy--Binet gives
\[
 f_{\nu'}(Y^{\mathsf T}X)=w_{\nu'}(X)^{\mathsf T}w_{\nu'}(Y)
   =e_{\nu'}(X)^{\mathsf T}G_{\nu'}e_{\nu'}(Y),
 \qquad G_{\nu'}=C_{\nu'}^{\mathsf T}C_{\nu'},
\]
so \(G_{\nu'}\) is the Weyl Gram matrix on evaluation coordinates.
Write \(B_{\nu'}=([b_i,b_k])_{ik}\) for the integral Fischer matrix,
where \([P,Q]=P(\partial)Q(0)\). The polynomial of a coordinate
vector \(v\) is \(P_v(X)=e_{\nu'}(X)^{\mathsf T}G_{\nu'}v\).
The Hermitian Fischer pairing of these polynomials has matrix
\(G_{\nu'}B_{\nu'}G_{\nu'}\). This pairing and the Weyl form are
invariant under the compact unitary group on the same irreducible
module. At \(v=e_{\nu'}(1)\) the Weyl norm is one, and \(P_v=f_{\nu'}\).
Thus, with \(H_{\nu'}=[f_{\nu'},f_{\nu'}]\), the two forms satisfy
\[
 G_{\nu'}B_{\nu'}G_{\nu'}=H_{\nu'}G_{\nu'},\qquad
 G_{\nu'}B_{\nu'}=B_{\nu'}G_{\nu'}=H_{\nu'}I.
\]
It follows that \(H_{\nu'}\) times an integral product of minors is
the polynomial of an integral Weyl vector. These identities tensor
over the embeddings. For \(Q\) total boxes the monomial factorial
and the product of column-height factorials are at most \(Q!\).
The latter bounds the sum of absolute highest-product coefficients,
so \(H_{\nu'}\le (Q!)^3\).

\teamanchor{proof.exterior-branching-contraction}%
For a dominant integral weight \(\eta\) of rank \(d\), write
\(I_\eta\) for the exterior realization above and \(T_\eta\)
for its tensor space with determinant twist \(\eta_d\).
Let \(W_\eta=\operatorname{im}I_\eta\) and let \(\Pi_\eta\) be
orthogonal projection onto \(W_\eta\) in the standard tensor norm.
Consider dominant integral weights \(\lambda,\nu\) of lengths
\(n+1,n\) with \(\lambda_h\ge\nu_h\ge\lambda_{h+1}\).
Use \(V\oplus\mathbf Ce_*\) for the upper space.
In height \(h\) shorten \(\gamma_h=\lambda_h-\nu_h\) columns by
extracting their \(\bigwedge^{h-1}V\wedge e_*\) coefficient, and
keep \(\beta_h=\nu_h-\lambda_{h+1}\) columns by projection to
\(\bigwedge^h V\). Reorder the factors. The lower multiplicity at
height \(h<n\) is \(\beta_h+\gamma_{h+1}=\nu_h-\nu_{h+1}\).
Reading each full-height wedge in the volume basis gives
determinant exponent \(\lambda_{n+1}+\beta_n=\nu_n\).
The exponent on the extra line is
\[
  s=\lambda_{n+1}+\sum_h\gamma_h
   =\sum_h\lambda_h-\sum_h\nu_h.
\]
The resulting contraction \(D:T_\lambda\to T_\nu\) is integral with
norm at most one. Let \(w_0\) reverse the entries of a weight.
On the dual side, signed complementary wedges give an integral
isometry \(C:T_{-w_0\nu}\to T_\nu^\vee\). Indeed
\(C_h\bigwedge^h g=\det(g)(\bigwedge^{n-h}g^{-\mathsf T})C_h\), and
the combined determinant exponent is \(-\nu_1+(\nu_1-\nu_n)=-\nu_n\).
Thus the pairing
\[
 B_{\lambda,\nu}(v_-,v_+)=
   \big\langle C I_{-w_0\nu}v_-, D I_\lambda v_+\big\rangle_{\rm bil}
\]
has integer matrix and bilinear norm at most one in the two Weyl norms.
Under the simultaneous action by \(g\) and \(\operatorname{diag}(g,t)\)
it transforms by \(t^s\). On the lower side evaluate at the reversed
basis flag, whose complementary tensor is the standard highest
tensor up to sign. On the upper side take \(X_i=e_i+e_*\) for
\(i\le n\) and \(X_{n+1}=e_*\). Each kept wedge has highest
coefficient one, and each shortened wedge gets that coefficient
from the line entry of its last column. Thus the pairing is nonzero,
as is \(\Pi_\nu D I_\lambda\). In the Schur character on \(n+1\)
letters the entries \(n+1\) form a horizontal strip. Deleting it
gives each interlacing lower shape once. Twisting both weights by
a determinant power treats arbitrary integer weights. This gives
multiplicity one for the branch of type \((\nu,s)\) and for the
associated compact bilinear line.

For the weighted terminal shapes use the actual multiplicities
\(\beta_{\tau,h},\gamma_{\tau,h}\). Put \(e_*\) first in each
shortened wedge, changing \(D\) by the fixed sign
\(\prod_h(-1)^{(h-1)\gamma_{\tau,h}}\) at that place.
The linear restriction into the lower evaluation lattice uses
\(D\) followed by \(\Pi_\nu\). We bound the integer scalar needed
to make this projection integral.

At one embedding put \(p=\kappa-1\). For a flag \(Y\) with last row
\((y,0,\ldots,0)\), the shortened wedge at upper height \(h\) is
\(y\) times the wedge of old columns \(2,\ldots,h\), and a kept
wedge uses old columns \(1,\ldots,h\).
Before applying the matrix of old columns, put basis vectors
\(2,\ldots,p+1\) first. Let \(P\) be the permutation sending
\(e_2,\ldots,e_{p+1},e_1,e_{p+2},\ldots,e_n\) in that order to
the standard basis. In the reordered coordinates every lower
column of height \(h'\) contains the first \(\min(p,h')\)
standard vectors. For kept columns this uses \(h'\ge\kappa\).
Thus \(D I_\lambda(e_\lambda(Y))\) is, up to sign,
\(y^{\sum_h\gamma_h}\) times the image under the exterior tensor
action of \(Y_{\rm old}P^{-1}\) of a single exterior basis tensor
with these leading vectors, where \(Y_{\rm old}\) is the old
square block. Here the exterior tensor action omits the common
determinant twist. Removing the leading vectors gives an exterior
basis tensor of the tail diagram \(\mu^\flat\). Its total size across
the embeddings is at most \(J\).

Let \(J_{\rm tail}\) insert these leading vectors in the tail tensor
space. Its image is the weight space of the highest diagonal
weights on the first \(p\) entries. At these weights the first
row occurs in every positive-height column, and inductively row
\(i\) occurs in every column of height at least \(i\).
The intersection with \(W_\nu\) is \(J_{\rm tail} W_{\mu^\flat}\).
For an evaluation tensor with invertible leading \(p\)-by-\(p\)
block, subtract combinations of the first \(p\) matrix columns
from the later ones. This leaves the initial-column wedges unchanged.
Projection to the indicated weight space gives a product of
leading minors times the inserted tensor of the lower Schur
complement. Such evaluations span \(W_\nu\) by density.
Conversely a block diagonal flag with first block the identity
gives every inserted tail evaluation. Thus
\(\Pi_\nu J_{\rm tail}=J_{\rm tail}\Pi_{\mu^\flat}\).

By the Fischer identity, \(H_{\mu^\flat}\) times the tail
projection of an integral exterior basis tensor belongs to
the integral tail Weyl lattice. Its polynomial before scaling
is a product of flag minors. Insertion gives an integral tensor in
\(W_\nu\), hence a vector in the saturated integral Weyl lattice.
The projection \(\Pi_\nu\) commutes with the untwisted exterior
action of \(Y_{\rm old}P^{-1}\) by compact equivariance, Zariski
density of the unitary group and polynomiality, including for
singular matrices. Matrices with integral polynomial entries
preserve the integral Weyl model by the integral coordinate
left inverse of its exterior realization.

For a general flag put \(y=Y_{*,1}\) and replace column \(i>1\)
by \(yY_i-Y_{*,i}Y_1\), leaving the first column fixed.
This clears the last-row entries off the first column.
Each initial wedge of height \(h\) is multiplied by \(y^{h-1}\).
After multiplication by \(H_{\mu^\flat}\), the projected cleared
tensor has integral polynomial coefficients in the original
entries. Comparing exponents of the common monomial in \(y\)
proves the same for the original projected evaluation.
The coefficients of the upper evaluation vectors span the
full upper lattice. In a diagonal term order the standard flag
products have distinct monic leading monomials, since the row
multisets determine the standard tableaux. The coefficient
matrix on these monomials is unitriangular.
Tensoring gives an integral branching matrix \(B\), with
operator norm at most \(c=H_{\mu^\flat}\le\max(1,J)^{3J}\).

The last-coordinate character, including the common
determinant shift \(e_m(\tau)\), is
\(s_\tau^{b_\tau}\), \(b_\tau=\sum_h\gamma_{\tau,h}+e_m(\tau)\).
Use this branching matrix in the restriction
\(\prod_\tau\tau(\bar\pi)^{-b_\tau}B\).
The definite chain and its paired expression use the same
restriction on the same terminal form. Changing the generator
rescales both by one fixed scalar, which we absorb into \(c_*\)
in \eqref{eq:weighted-seesaw}, with the same \(\Psi_\vartheta\)
for every twist.
At a coefficient embedding above \(p\), the finite
terminal gauge uses the inverse upper representation of
the frame \(\operatorname{diag}(g,s_\tau)\).
In the resulting value \(B\) has matrix norm at most one
over the valuation ring and contributes the last-coordinate
factor \(s_\tau^{-b_\tau}\).
Off \(N\) the \(\tau(\bar\pi)\)'s are units and the ordinary
frame uses \(s_\tau=1\). At \(N\) the adapted upper frame has
\(s_\tau=N\) when the place induced by \(\tau\) contains
\(\bar\pi\), and \(s_\tau=1\) otherwise.
Thus \(|\tau(\bar\pi)|_p=|s_\tau|_p\), and the restriction's
normalizing character agrees in absolute value with the
factor in the upper gauge. The lower gauge is therefore
bounded by the upper gauge at that adapted frame. This is
valid for each embedding, including its composition with
conjugation.

At a top, the \(a\) height-one columns all shift, and
\(e_m(\tau)\ge-w_m(\tau)\ge-2b\) at every place, so
\(b_\tau\ge a1_{\tau\in\mathcal T}-2b\).
Since \(\pi\bar\pi=N\), the restriction costs at most
\(-Ta\log N+2fb\log N+6J\log\max(1,J)\)
in the logarithm of the squared norm at every embedding.
Here \(J=O(fn_m^2r^8)\), since the large height-\(\kappa\)
shifted part moves to height \(\kappa-1\) and only the
kept part and the small higher columns remain at heights
at least \(\kappa\). Hence the final term is \(O(x^{70})\)
on the weighted range.

The following theta operators use the same Hermitian and oscillator
frames throughout. For a lower edge \(Y_j\to Y_{j+1}\), put
\(\nu_j=\mu_{j+1}^0\vartheta^{j+1}\) and give its source and target
ranks \(R_j,R_{j+1}\) the determinant characters
\(\nu_j\upsilon_{U(1)}^{\lfloor R_j/2\rfloor}\) and
\(\nu_j\upsilon_{U(1)}^{\lfloor R_{j+1}/2\rfloor}\), respectively.
The first multiplies the target determinant and the second the
inverse source determinant in the oscillator. At infinity use
the joint highest polynomial for the signed parameters on the
two groups, with its initial coefficient fixed once. Its construction
in the joint harmonics is given with the signed type calculation
below. The finite vector names the indicator of \(I_j\)
modulo \(\mathfrak M Q\) on the standard vacuum.
At every lower stage let \(J_j\) be the kernel in \(K_j^0\)
of reduction at the chosen and twist places. Give \(K_j^0\)
mass one and multiply the ordinary theta integral on the source
automorphic quotient by \([K_j^0:J_j]\). At the bottom the input has
level \(J_g=\ker(K_0^0\to\mathcal G)\) on the stage-zero datum.
At \(Y_m\) use the level with identity reduction at the chosen
places and block upper triangular reduction at \(Q\), for the
blocks \(r,t,\ldots,t\). On the latter parabolic use the product
of the stage tame characters of the added diagonal blocks,
\(\prod_{w\in Q}\prod_{l=1}^m\vartheta_w^l(\det k_{ll})\).
The inclusion indicators transform by this character upon
iteration: on an edge \(k'I_j=I_jk\), the local ratio of determinants
is precisely the determinant of its added block.

An \(m\)-fold twist \(\vartheta\) is a weight-zero character of
\(U(1)(\mathbb A_{E^+})\) whose tame support \(Q\) is disjoint from its
conjugate. Its norm \(q_\vartheta=\prod_{v\in Q}\mathrm N(v)\) is prime
to \(gN\), and the \(j\)-th power of its tame character is nontrivial
at every \(v\in Q\) for \(1\le j\le m\). The trivial twist has
\(Q=\varnothing\). Let \(\iota_\vartheta\) be the chain of \(m\) theta
lifts through \(Y_j\) with the corresponding twist powers and
\(\Theta_\vartheta=\iota_\vartheta|_W\) its restriction, realized at the
final level.

Call a tuple \(t=(t_0,\ldots,t_{m-1})\) of finite translation
matrices \(t_j\in\operatorname{Hom}(X_j,X_{j+1})(\mathbb A_{E,f})\)
admissible at the integer \(u\) if
\(\pi_G t_j\) is integral at all finite places off \(u\).
Let \(\mathscr L_{j,\vartheta}(\rho_f(t_j)v_{\rm int})\) denote the
definite edge operator on the translated integral vacuum.
It is the class sum of the rectangular Schur jet at
\(\bar\pi_G\,\mathrm{per}\), with the two rank-twisted characters
as on the lower edge but in ranks \(n_j,n_{j+1}\).
The coefficient and its class measure are constructed below.
For a finite linear combination \(\Psi\) of tuples, apply the
definite compositions with coefficients \(\Psi(t)\), and then the
scaled branching restriction \(R_m\). Denote this operator by
\(B^\mu_{\vartheta,\Psi}\). Joint level invariance means that acting
on a tensor in consecutive Hom spaces by the same level element in
the two adjacent positions preserves the sum, with the last
position fixed. The paired expression projects each translated
vacuum to its integral vacuum part at the two halves above \(N\).
On each consecutive pair it then sums the opposed last-column
and last-row translations, by \( -y/N\) and its conjugate,
over the residue vectors in the \(\pi\)-half of \(N\).

\paragraph{The seesaw identity.}
There is a scalar \(c_*\in\mathbf C^\times\) depending only on \(D\)
such that each twist \(\vartheta\) admits a good finite datum
\(\Psi_\vartheta\), independent of the ramified column, with
\begin{equation}
\label{eq:weighted-seesaw}
  \iota_\vartheta\bigl(\mathcal P(c_*\phi)\bigr)
       = B^\mu_{\vartheta,\Psi_\vartheta}(\phi)
       \qquad(\phi\in\mathcal C_{\rm ram}).
\end{equation}
The support is in the admissible translations for \(Nq_\vartheta\),
the coefficients are integral at all coefficient places prime to
\(q_\vartheta\), and the total absolute value
of the conjugated coefficients is at most \(e^{x^{60}}\) at the
trivial twist, for every \(\sigma\in\operatorname{Aut}(\mathbf C)\).
The tensor is jointly invariant at the column levels with last
component the identity. Its chain also has the paired-chain expression
using the projections onto the local vacua at the places over \(N\).
Theorem~\ref{thm:short-integral-forms} uses joint invariance in the
class sums and the paired expression for the bound at \(N\).

\teamanchor{proof.weighted-seesaw-inputs}%
\paragraph{The functions to which the finite cuts apply.}
Write \(G_j=U(Y_j)\) and let \(T_j\) denote the unnormalized lower theta lift.
With the levels \(J_j=J_j(\vartheta)\) and mass-one lattice stabilizers \(K_j^0\)
specified above, the normalized arrow is \(L_j=[K_j^0:J_j]T_j\).
The input at stage zero has level \(J_g\).

Let \(P_0\) be the periodization of the seed of \(\phi\) over
\(B_0(F)\). The seed in a class and Bessel coordinate is the
prescribed finite coset indicator of \(J_g\) times the full real
Bessel coordinate and the class cutoff \(\beta_c\). The Poincar\'e series
\(\mathcal P\phi\) uses the same seed periodized over \(G_0(F)\),
with the class and Weyl-to-Bessel coordinates of the column
right-translated by the fixed central lattice scalar.
Choose representatives \(h_c\) of the double classes of the definite core
at the column level \(K_0^X\). Each seed coset is
\(h_c\eta^{-1}J_g\), a translate of \(J_g\) by a point of the
embedded definite core. Its translates under \(B_0(F)\) therefore have
finite support in \(B_0(\mathbb A_{F,f})J_g\). On the core the rational
unipotent translates of the cutoff sum to one. Write \(y_0\) in the
stage-zero datum, so that \(y_0\in J_g\) amounts to
\(\eta^{-1}y_0\eta\in K(g)\) in the transported frame. The bottom
normal form reads
\[
 P_0\bigl(\jmath_0(k)(\xi_0,y_0)\bigr)=
  \mathsf A\bigl(\rho_{X_0}(k_\infty^{-1})\phi(k_f)\bigr)
                                      \cdot\mathsf W(\xi_0).
\]
Here \(\jmath_0\) embeds the core, \(\rho_{X_0}\) is its conjugate
Weyl action, \(\mathsf A\) is the fixed change to Bessel
coordinates, and the dot is bilinear with the product vector of
real Bessel functions \(\mathsf W\). The central factor in the
initial column coordinates cancels the inverse central factor in
the seed coset dictionary. This supplies the same initial
coefficient linear form for all twists.

\section{The common real Bessel vector}\label{sec:weighted-real-bessel}
\teamanchor{proof.weighted-real-bessel-vectors}%
Fix a real place of \(F\) and its chosen complex embedding \(\Phi_v\) of
\(E\).
Write \(G_1\) for the unitary group on the normalized frame, with
\(\varrho\) hyperbolic pairs, a positive core \(X_0\) of rank \(k\) and a
last vector \(z\) of norm \(-1\). Put \(n=\varrho+1\) and
\(r=k+2\varrho+1\). Give \(G_1\) the Haar \(dy\) whose density at the identity is
independent-entry Lebesgue measure on \(J_1 X\), for tangent \(X\),
divided by \(\prod_{j=1}^r 2\pi^j/(j-1)!\).
In the skew-Hermitian matrix \(J_1 X\) use one complex coordinate
for each off-diagonal pair and the imaginary part of its diagonal.
This is the compact-dual normalization. Give \(H=U(X_0)\)
probability Haar. In the free coordinates for \(U\), from row \(e_i\)
take the complex entries in columns \(e_j,e_j^*\) with \(j>i\)
and in all columns of the core and \(z\). Also take the imaginary
entry in position \((e_i,e_i^*)\). The unitary equations recover
the other entries, with Haar \(du\) given by Lebesgue measure in
these coordinates. The group law is triangular with unit absolute
Jacobian, by multiplying successively up the grades and using the
Hermitian condition in the skew block. Use the
Euclidean-unitary sign frame \(p_v\), with \(p_v^*J_1p_v=J\),
where \(J_1\) is the normalized flag Gram matrix and
\(J=\operatorname{diag}(\varepsilon_i)\). Read the row coefficient
of \(y\) at \(p_v^{-1}yp_v\). Use \(ds=du\,dh\) on \(S=UH\).
Write \(d\dot y\) for the quotient Haar specified by \(dy=du\,d\dot y\).
Put \(\operatorname{size}(y)=\inf_{s\in S}(1+\|sy\|)\) in the operator norm.
We use
\(\langle a,b\rangle=a^*b\). Let \(\sigma\) be the sum of the first
superdiagonal entries on the frame \((e_0,\ldots,e_{\varrho-1},z)\), and put
\(\operatorname{wave}(c)=\exp(c-\bar c)\).
The basis scales at the frame entries are
\[
 s_{va}=\kappa_v^{\varrho-a}/\sqrt N,\qquad
 \kappa_v=g\Phi_v(\varpi)/(2\pi i)\in\mathbf R^\times .
\]
Put \(u=N_1/M\). Every prime dividing \(u\) divides \(M\), so
\(\Phi_{N_1}(X)=\Phi_M(X^u)\). The different generator satisfies
\[
 |\Phi_v(\varpi)|
    =\sqrt d\,u\,|\Phi'_M(\Phi_v(\zeta)^u)|.
\]
The derivatives on primitive \(M\)-th roots form a fixed
finite set of nonzero values. With \(u\) polynomial in \(x\)
and \(b^{20}\le g\le b^{22}\), this gives
\(1\le|\kappa_v|\le b^{23}\) uniformly for large \(x\).%

Conjugation by the inverse of the scale matrix divides the rational-frame
simple-root sum at \(v\) by \(\kappa_v\). If \(z_v\) is that rational-frame
sum divided by \(g\Phi_v(\varpi)\), the normalized sum is \(2\pi iz_v\)
and its wave is \(\exp(2\pi i\,2\Re z_v)=\psi_{\infty,v}(-z_v)\).

Let \(m_\lambda(y)\) be the matrix coefficient of a unit highest vector
in the lowest compact type of the row discrete series, with
Harish--Chandra parameter \(\lambda\) in the following sign frame.
On \(H\) the column type is the symmetric power of exponent
\(a_v=\kappa(v,1)\) in the column diagram. Its highest weight
\(\Lambda'\) has entry \(a_v\) at the designated coordinate and
zero elsewhere. The rank-\(k\) weight sums the columns of height strictly
less than \(k\). These have only the height-one contribution, and
the determinant exponent at stage zero is zero.

\paragraph{The row coefficient on the actual sign frame.}
\teamanchor{proof.weighted-row-coefficient}%
In that frame \(G_1=U(p,q)\), \(p=k+\varrho\), \(q=\varrho+1\).
Let \(K=U(p)\times U(q)\) with probability Haar. Order the diagonal
coordinates by decreasing \(\lambda_i\), retaining the sign on each
one. The first \(k-1\) entries, numbered from zero, are
\(k/2-1-i\). The remaining entries are \(-B_v-jh\),
\(1\le j\le r-k+1=2(\varrho+1)\), where \(B_v=w_0(v)-h_2\), \(h_2=r^8\) and
\(h=2h_2\). Here \(k\) is even and \(r\) is odd. Since \(x_1\ge x\),
the two rounded weights satisfy
\[
  \frac{xb}{x_1}\le B_v<\frac{a}{x}+N_1
       <b+\frac{N_1}{x}+N_1\le2b
\]
for all sufficiently large \(x\), uniformly in \(v\). Indeed
\(3^c\le3^5s\) and \(2^s=m^{22}\) give \(N_1=O(x^{11}\log x)\), while
\(\log(b/x_1)=x^\varepsilon-x^{\varepsilon/6}\) makes the lower bound
give \(B_v\ge mh+4r\), since \(mh+4r=O(x^{81/2})\).
The first block is positive for the form and
the signs on the second block alternate. The entries
\(\lambda_i\in(r-1)/2+\mathbf Z\) are distinct, with opposite-sign
entries at least \(h\) apart.

Take the upper triangular Borel for this order. Write \(\rho_G\) for
the half-sum of its roots and \(\rho_K\) for the compact half-sum.
Set
\[
 \chi=\lambda-\rho_G,\qquad \mu=\lambda+\rho_G,\qquad
 \Lambda=\chi+2(\rho_G-\rho_K).
\]
The entries of \(\chi\) are integral and weakly decreasing because
successive entries of \(\lambda\) differ by at least one. Thus \(\chi\)
is a dominant unitary character of the diagonal compact torus.
Restrict the parameter and roots to \(SU(p,q)\), which has finite center
and a compact Cartan. Atiyah--Schmid's discrete series construction
\cite[Theorems~(8.1) and (8.5)]{ar4-atiyah-schmid} applies to the regular
parameter \(\chi+\rho_G\), with lowest compact weight
\(\lambda+\rho_G-2\rho_K=\Lambda\) restricted to this torus and
multiplicity one. On \(SU(p,q)\times U(1)\) give the circle
the character \(z^{\sum_i\lambda_i}\).
The sum is the integer \(\sum_i\Lambda_i\), so for \(\zeta^r=1\)
the pair \((\zeta^{-1}I,\zeta)\) acts trivially, as one sees on the
lowest type. This gives the descended \(\pi_\lambda\) on \(U(p,q)\).

Cohomologically induce from \(\chi\) on the compact Cartan. The
inducing line in Sun's convention is tensored with the top exterior
power of the upper nilradical before applying the derived functor in
degree \(\dim(\mathfrak n\cap\mathfrak k)\)
\cite[\S\S5.1 and~5.3, pp.~214 and~216]{real-branch-sun}.
The strict positivity of \(\chi+\rho_G=\lambda\) on its roots puts
this unitary inducing character in Vogan's good range, giving an
irreducible unitary \(A_{\mathfrak b}(\chi)\) with that infinitesimal
character \cite[Theorems~1.2 and~1.3(a), p.~142]{period-vogan-unitarizability}.
The bottom weight is \(\chi+2(\rho_G-\rho_K)=\Lambda\).
Within each sign block, the difference of the \(\rho_G-\rho_K\)
entries at \(i<j\) counts the opposite-sign indices between them,
so \(\Lambda\) is compact dominant. The inducing character is
admissible, the Cartan is compact, and \(\pi_\lambda\) has the indicated
compact type and Casimir at \(\chi+\rho_G\).
The compact-type and Casimir criterion for irreducible unitary
modules \cite[(5.1)--(5.2) and Proposition~6.1, pp.~74 and~78]{trace-vogan-zuckerman}
identifies the modules on \(SU(p,q)\). The roots vanish on the center,
so both modules have the same central circle character. Hence
\(\pi_\lambda\) realizes \(A_{\mathfrak b}(\chi)\) on \(U(p,q)\).

Let \(\tau_\Lambda\) denote this compact type, \(w\) its highest
unit vector, \(P_w=ww^*\) and \(d_\Lambda=\dim\tau_\Lambda\).
For an integral weight \(\gamma\) write
\[
 M_\gamma(Y)=\prod_{t\in\mathbf Z}
 \frac{\det Y_{\{i:\gamma_i\ge t\},\,\{i:\gamma_i\ge t\}}}
      {(\det Y)^{{\bf1}_{t\le0}}}.
\]
The empty minor is one. Only finitely many factors differ from one
on invertible matrices. On \(K_{\mathbf C}=\mathrm{GL}_p(\mathbf C)
\times\mathrm{GL}_q(\mathbf C)\),
\(M_\Lambda(a)=w^*\tau_\Lambda(a)w\). Indeed each sign block contributes
the coefficient of a highest wedge at every successive difference
of its dominant weight, times the appropriate determinant power.
Their tensor highest vector lies in the irreducible summand of weight
\(\Lambda\), and the product of these wedge coefficients is the stated
minor product.

The following compression formula applies to a regular
Harish--Chandra parameter \(\lambda\) on \(U(p,q)\) in decreasing
order, with the integers \(\lambda_i-\rho_{G,i}\) defining the
inducing character as above. For a matrix \(Y\) with positive
definite Hermitian part put
\[
 \mathcal E_\lambda(Y)
   =d_\Lambda\int_K
     \frac{\tau_\Lambda(u)P_w\tau_\Lambda(u)^*}
          {M_{-\mu}(u^*Yu)}\,du .
\]
Every principal compression is accretive and invertible, so the
integrand is holomorphic in \(Y\), locally uniformly for \(u\in K\).
For \(Y>0\), Sun's formula on \(Y^{1/2}U(r)\) is the bottom-layer
integral \(d_\Lambda E_{\mathfrak b}(j_{\mathfrak b}\circ\psi_\chi)\)
\cite[Definition~3.2, (9), (25)--(26) and Theorem~6.3]{real-branch-sun}.
The torus function is \(\psi_\chi(tT)=\chi(tt^*)\) by equivariance
and normalization at the identity. The embedding \(j_{\mathfrak b}\)
sends the identity on \(\mathbf Cw\) to \(P_w\).
The coordinate \(tt^*\) of \(u^{-1}Y^{1/2}U(r)\) is the diagonal
\(D\) of \(u^*Yu=N D N^*\) with \(N\) upper unitriangular.
The factor \(\delta_{\mathfrak n}^+\) changes the scalar to
\((\delta_{\mathfrak n}\chi)(D)=D^\mu\). Reading \(D\) from
trailing principal minors gives \(D^\mu=1/M_{-\mu}(u^*Yu)\)
with the full determinant factor. This gives \(\mathcal E_\lambda\)
with probability Haar. At \(z=x^2\in G_1\) with \(x\in\exp\mathfrak p\)
the integral is the compression of \(\pi_\lambda(z)\) to
\(\tau_\Lambda\). Compact left and right translation give, for
\(p_1,q_1\in K\),
\begin{equation}
 \label{eq:weighted-row-coefficient-polar}
 m_\lambda(p_1zq_1^{-1})=
 \frac{\displaystyle\int_K
   M_\Lambda(p_1u)\overline{M_\Lambda(q_1u)}
   \,M_{-\mu}(u^*zu)^{-1}\,du}
 {\displaystyle\int_K|M_\Lambda(u)|^2\,du}.
\end{equation}
The denominator equals \(d_\Lambda^{-1}\) by compact Schur
orthogonality. This gives \(m_\lambda(g)=w^*\pi_\lambda(g)w\) on
all of \(G_1\), including \(m_\lambda(1)=1\). It is of positive
type, since the matrix with entries \(m_\lambda(g_i^{-1}g_j)\)
is the Gram matrix of the vectors \(\pi_\lambda(g_j)w\).

For \(Y>0\), Sun's covariance
\cite[(5) and the proof of Theorem~3.3]{real-branch-sun} gives
\[
 \mathcal E_\lambda(aYa^*)=
 \tau_\Lambda(a)\mathcal E_\lambda(Y)\tau_\Lambda(a)^*
 \qquad(a\in K_{\mathbf C}).
\]
Indeed \(a\) acts by congruence on the positive Hermitian model of
\(\mathrm{GL}_r(\mathbf C)/U(r)\). On the compact complexification one has
\(\tau_\Lambda(a)^*=\tau_\Lambda(a^*)\).
Both sides of the resulting identity with independent variables
\((a,Y,b)\) are holomorphic where \(Y,aYb\) are accretive.
Near \((1,1,1)\), the conditions \(Y=Y^*\), \(b=a^*\) describe a
maximal totally real submanifold, and its positive part contains
a relative neighbourhood of that point. Uniqueness of holomorphic
continuation gives
\[
 \mathcal E_\lambda(aYb)=
     \tau_\Lambda(a)\mathcal E_\lambda(Y)\tau_\Lambda(b)
\]
throughout the connected product of operator-norm balls
\(\|Y-1\|<1/2\), \(\|a-1\|,\|b-1\|<1/8\) in the indicated
spaces. There \(\|aYb-1\|\le(9/8)^2(3/2)-1<1\).
In particular \(w^*\mathcal E_\lambda(Y)w\) is unchanged by a
lower unitriangular left factor and an upper unitriangular right
factor within these bounds and within the two sign blocks. The
upper factor fixes \(w\), and the adjoint of the lower factor
does so as well.

For \(\|g-1\|<1/16\), use its polar decomposition \(g=kz\) with
\(k\in K\) and \(z=(g^*g)^{1/2}\). The singular values of \(g\) lie
in \([1-\|g-1\|,1+\|g-1\|]\), so \(\|z-1\|\le\|g-1\|\).
Since \(\|k-g\|=\|1-z\|\), we have \(\|k-1\|<1/8\).
The polarized identity gives \(\mathcal E_\lambda(g)=
\tau_\Lambda(k)\mathcal E_\lambda(z)\), whose coefficient at \(w\)
is \(m_\lambda(g)\) by the compression formula on the positive cone.

For the filling Haar \(dy\) put
\(\delta=\deg_v=(\int_{G_1}|m_\lambda(y)|^2\,dy)^{-1}\).
With the convention \(\langle u,v\rangle=u^*v\),
Schur orthogonality in \(\pi_\lambda\) gives
\[
 \delta\int_{G_1}m_\lambda(xya)\overline{m_\lambda(y)}\,dy
       =m_\lambda(x)m_\lambda(a).
\]
\teamanchor{proof.bessel-real-projector}%
\teamanchor{proof.shared-discrete-series-projector}%
For the right action \(R(g)F(y)=F(yg)\), use the kernel
\(e_\lambda(g)=\delta\,\overline{m_\lambda(g)}\).
The bounds \eqref{eq:weighted-bessel-tail-global} and
\eqref{eq:weighted-bessel-tail-subgroup} make it integrable.
Schur orthogonality
gives
\begin{equation}\label{eq:formal-degree-projector}
 e_\lambda^*=e_\lambda,\qquad e_\lambda*e_\lambda=e_\lambda,
 \qquad e_\lambda*\delta_g*e_\lambda=m_\lambda(g)e_\lambda.
\end{equation}
Indeed the last convolution at \(x\) has integrand
\(\delta^2\overline{m_\lambda(y)}m_\lambda(x^{-1}yg)\).
Thus \(Q_\lambda=R(e_\lambda)\) is an orthogonal projection and
\(Q_\lambda R(g)Q_\lambda=m_\lambda(g)Q_\lambda\). In \(\pi_\lambda\)
the projection is \(P_w\), again by Schur orthogonality.
For any unitary representation \(R\), a vector \(z\) fixed by
\(R(e_\lambda)\) has
\(\langle R(g)z,R(h)z\rangle=m_\lambda(g^{-1}h)\|z\|^2\).
Thus \( \pi_\lambda(g)w\mapsto R(g)z\) extends to an
intertwiner, with operator norm \(\|z\|\). Conversely evaluation
at \(w\) sends each bounded intertwiner to the fixed space,
since \(\pi_\lambda(e_\lambda)w=w\). This correspondence
commutes with operators commuting with \(R\). These statements
use only the formal degree and integrability of the diagonal
coefficient of a unit vector \(w\) in a discrete series.
For \(a=\pi_\lambda(g_1)w\), \(c=\pi_\lambda(g_2)w\), the
integral against \(\delta\,\overline{\langle a,\pi_\lambda(\cdot)c\rangle}\)
is \(R(g_1)R(e_\lambda)R(g_2)^{-1}\) by Haar invariance.
The same identity extends by sesquilinearity to the cyclic span.
These operators act by the corresponding rank-one operators on
every copy of \(\pi_\lambda\) and vanish on the orthogonal
complement of their span.

For the column symmetric power, let \(j\) be the distinguished
coordinate and \(v_0=e_j^{\otimes a_v}\) the corresponding unit vector. Then
\(m_\eta(h)=(h_{jj})^{a_v}\) and
\(\langle v_0,\rho_H(h^{-1})v_0\rangle=\overline{m_\eta(h)}\).
On the common block \(X\) of zero weights the row highest vector is
fixed by \(U(X)\). Indeed the raising operators there kill \(w\),
and the squared norms of the corresponding lowerings equal the
weight differences, all zero. The diagonal torus acts trivially.
The column vector is fixed there as well. These are the row and
column coefficients, with their indicated conjugations, in the
stationary average.

\paragraph{Global real coefficient estimates.}
\teamanchor{proof.weighted-bessel-global-decay}%
\teamanchor{proof.shared-discrete-series-decay}%
In the sign coordinates write \(D(g)=(g+JgJ)/2\)
for the sign-block diagonal part, and \(O(g)=g-D(g)\). Write
\(\|\cdot\|\) for the operator norm and \(\|\cdot\|_{\mathrm F}\)
for the Frobenius norm. Fix a nonnegative integer \(c\) no greater
than any opposite-sign Harish--Chandra gap \(|\lambda_i-\lambda_j|\).
The bound underlying both norms is
\begin{equation}
 \label{eq:weighted-bessel-tail-determinant}
 |m_\lambda(g)|^2 |\det D(g)|^c\le 1 .
\end{equation}

To prove it, let \(z\) be positive Hermitian in \(G_1\). Then
\(z^{-1}=JzJ\) and \(\det z=1\). Denote its principal minor on \(B\)
by \(\Delta_B(z)\), with empty minor one. Jacobi's identity gives
\(\Delta_{B^c}(z)=\Delta_B(z)\). The opposite-sign differences of \(\mu=\lambda+\rho_G\) have absolute
value at least \(c\), since \(\rho_G\) follows the same order as \(\lambda\).
In the weight minors from \eqref{eq:weighted-row-coefficient-polar},
the determinant denominators are one for this \(z\).
Complementary minors give
\(M_{-\mu}(z)=M_\mu(z)\), and translating all thresholds gives
\(M_{\mu+c}(z)=M_\mu(z)\).

Suppose \(c>0\). Put \(S_t=\{i:\mu_i\ge t\}\),
\(T_t=\{i:\mu_i+c\ge t\}\), and \(Y_t=T_t\setminus S_t\).
The entries in \(Y_t\) have weights in the integer interval
\([t-c,t-1]\), so each nonempty \(Y_t\) lies in one sign block.
The determinant inequality for two principal sets of a positive
Hermitian matrix gives
\[
 \Delta_{Y_t}(z)\le\Delta_{T_t}(z)\Delta_{S_t^c}(z)
                       =\Delta_{T_t}(z)\Delta_{S_t}(z).
\]
Indeed, after taking the Schur complement of the intersection of the
two sets, the determinant of the resulting two-block matrix is at most
the product of its two block determinants. This follows by taking the
Schur complement of one block and using monotonicity of the determinant
on positive definite matrices. Here the union is the full set, whose
minor is one. For each residue class of \(t\) modulo \(c\), the sets
\(Y_t\) in that class partition the indices, since index \(i\) occurs
for \(\mu_i<t\le\mu_i+c\). On each sign block the product of the
partition minors is at least the block determinant, by the same
determinant inequality applied to disjoint sets. Consequently
\[
 \det D(z)^c\le\prod_t\Delta_{Y_t}(z)
            \le M_{\mu+c}(z)M_\mu(z)=M_{-\mu}(z)^2 .
\]

The determinant of \(D(u^*zu)\) equals \(\det D(z)\).
The integrand of the positive polar compression
\(\mathcal E_\lambda(z)\) has nonnegative scalar weight bounded
by \((\det D(z))^{-c/2}\). By compact Schur orthogonality,
\(d_\Lambda\int_K\tau_\Lambda(u)P_w\tau_\Lambda(u)^*\,du\)
is the identity on the lowest type. Multiplication by the
unitary compact factors of the polar decomposition preserves the
operator norm of the compression. Thus with \(P_\Lambda\) the
orthogonal projector onto the lowest type,
\[
 \bigl\|P_\Lambda\pi_\lambda(g)|_{\tau_\Lambda}\bigr\|
                      \le|\det D(g)|^{-c/2}.
\]
Taking the coefficient of \(w\) gives
\eqref{eq:weighted-bessel-tail-determinant}. For \(c=0\)
the norm bound follows from unitarity.

The block diagonal part of \(g^*Jg=J\) gives
\(D(g)^*D(g)=1+O(g)^*O(g)\). Taking determinants, the product of one
plus the nonnegative eigenvalues is at least one plus their sum.
Also \(D(z)=(z+z^{-1})/2\), and the eigenvalues of \(z\) occur with
their reciprocals. If \(\|z\|>1\), its largest eigenvalue and its
reciprocal contribute at least \((\|z\|/2)^2\) to the determinant of
\(D(z)\), and all the other eigenvalues of \(D(z)\) are at least one.
If \(\|z\|=1\), then \(z=1\). Since \(\|g\|=\|z\|\), the same bound
holds for \(|\det D(g)|\). Hence
\begin{equation}
 \label{eq:weighted-bessel-tail-global}
 |m_\lambda(g)|^4\le (1+\|O(g)\|_{\mathrm F}^{2})^{-c},\qquad
 |m_\lambda(g)|\le (2/\|g\|)^c .
\end{equation}
These inequalities use \(c=A\) in the off-sign comparison for a
parameter of gap \(500r^3+A\). They also permit simultaneously all the
operator-norm powers up to that gap used below.

\paragraph{Derived vectors and the local coefficient mass.}
\teamanchor{proof.shared-derived-casimir}%
Write \(\pi\) for the row discrete series, \(u_\lambda\) for its unit
highest vector, and \(L\) for a bound on \(|2\lambda_i|\). For a smooth
vector let \(E_{ab}=d\pi(e_{ab})\), using complexification of the real
unitary Lie algebra. The adjoint on the smooth vectors is
\(E_{ab}^{\dagger}=\varepsilon_a\varepsilon_b E_{ba}\), as follows
from \(X\mapsto-JX^*J\), the real structure on the complexified Lie
algebra. Let \(C_G\) be the sum of \(E_{ab}E_{ba}\) over all pairs and
\(C_K\) the sum over equal-sign pairs. Then
\[
 \sum_{a,b}\|E_{ab}u\|^2=\langle u,(2C_K-C_G)u\rangle .
\]
Let \(V_j\) be the space generated from the lowest \(K\)-type by
products of at most \(j\) derived operators. It is a finite-dimensional
\(K\)-module, as a quotient of the sum of tensor products of the
lowest type with at most \(j\) adjoint factors. Each coordinate of its
highest weights has absolute value at most
\((L+r-1)/2+j\). Indeed, the lowest highest weight is
\(\lambda+\rho_G-2\rho_K\), whose correction has coordinates of
absolute value at most \((r-1)/2\). The weights of that type lie in the
convex hull of its compact Weyl orbit, and each adjoint weight shifts
each coordinate by at most one.

On a highest compact weight \(\nu\), \(C_K\) has eigenvalue
\(\|\nu+\rho_K\|^2-\|\rho_K\|^2\). On the row representation \(C_G\)
has eigenvalue \(\|\lambda\|^2-\|\rho_G\|^2\). Put
\(N_j=L+r+1+j\). We have \(|(\nu+\rho_K)_i|\le N_j\) and
\(\|\rho_G\|^2\le rN_j^2\). Thus the last sum of squares is bounded
by \(3rN_j^2\|u\|^2\) on \(V_j\). Cauchy--Schwarz on the matrix
entries gives
\begin{equation}\label{eq:shared-derived-casimir-frobenius}
 \|d\pi(X)u\|\le \sqrt{3r}(L+r+1+j)\|X\|_{\mathrm F}\|u\|,
 \qquad u\in V_j .
\end{equation}
The inequality \(\|X\|_{\mathrm F}\le\sqrt r\,\|X\|\) gives
\begin{equation}
 \label{eq:weighted-bessel-tail-casimir}
 \|d\pi(X)u\|\le (r+1)^4(L+r+1+j)\|X\|\|u\|,
 \qquad u\in V_j,
\end{equation}
with \(d\pi(X)u\in V_{j+1}\). This also holds for the compact
representation, with its own matrix size and doubled parameter bound.

If \(\|g-1\|<1/2\), the convergent logarithm satisfies
\(X=\log g\in\mathfrak u(J)\) and \(\|X\|\le2\|g-1\|\).
The real Lie algebra condition follows from
\(g^{-1}=Jg^*J\) by taking logarithms locally. Integrate the derivative
of \(\pi(g_0\exp(tX))u_\lambda\) and apply
\eqref{eq:weighted-bessel-tail-casimir} at \(j=0\). For
\(\|g-1\|\ge1/2\), the coefficient difference is at most two by
unitarity. In both cases, with \(N_0=L+r+1\), we have
\begin{equation}
 \label{eq:weighted-bessel-tail-lipschitz}
 |m_\lambda(g_0g)-m_\lambda(g_0)|\le100 N_0^5\|g-1\| .
\end{equation}
In particular \(|m_\lambda|\ge1/2\) on
\(B_G((200N_0^5)^{-1})\), where
\(B_G(a)=\{g\in G_1:\|g-1\|\le a\}\).

\paragraph{Volume and radial integration.}
\teamanchor{proof.weighted-bessel-tail-haar}%
Let \(j:S_0\to\prod_v U(J_v)\) be a proper homomorphism into a finite
product of real unitary groups on sign frames of ranks \(r_v\).
Give \(S_0\) right Haar. Use the operator or Frobenius norm in each
factor. For \(D_v,R_v\ge1\) write \(V_{\mathbf D}\) for the mass of
the identity neighbourhood \(B_{\mathbf D}\) defined by
\(\|j_v(s)-1\|\le D_v^{-1}\) for all \(v\).
Then, for every \(g=(g_v)_v\) in the product,
\[
 \operatorname{vol}_{S_0}\{s:\|j_v(s)g_v\|\le R_v\text{ for all }v\}
       \le V_{\mathbf D}\prod_v(1+2D_vR_v^2)^{2r_v^2}.
\]
Take a maximal subset of centres separated by more than one in
the ambient norm \(\max_v D_vR_v\|a_v-b_v\|\). The disjoint open
balls of radius \(1/2\) are products of norm-balls of real dimensions
\(2r_v^2\). Comparing volumes gives the displayed bound on the
number of centres. The closed balls of radius one cover the set.
For \(a_v=j_v(s)g_v\) in the ball about \(b_v=j_v(s_i)g_v\),
\(\|b_v^{-1}\|=\|b_v\|\le R_v\) because \(b_v^{-1}=J_v b_v^*J_v\).
Hence \(\|a_vb_v^{-1}-1\|\le D_v^{-1}\). In the Frobenius norm
this uses \(\|AB\|_{\rm F}\le\|A\|_{\rm F}\|B\|_{\rm op}\).
Since \(a_vb_v^{-1}=j_v(ss_i^{-1})\), we have
\(s\in B_{\mathbf D}s_i\). Right Haar gives the estimate, and
properness makes \(V_{\mathbf D}\) finite.

For one factor \(G_1\), write \(V_D\) for its identity-ball mass.
The box bound is at most \((3D R_0^2)^{2r^2}V_D\). For
\(a>4r^2\), apply the identity
\(u^{-a}=\int_u^\infty a R_0^{-a-1}\,dR_0\) to
\(u=\|j(s)g_0\|\ge1\), and integrate by Tonelli. The integral of
\((2/u)^a\) is at most
\(2^a(3D)^{2r^2}\frac{a}{a-4r^2}V_D\).
In particular, with \(D=1\) and integral \(a\ge8r^2+1\),
\begin{equation}
 \label{eq:weighted-bessel-tail-subgroup}
 \int_{S_0}(2/\|j(s)g_0\|)^a\,ds_0\le 16^a V_1 .
\end{equation}
For the closed subgroup \(S\) and any \(x_0\in G_1\), use the
proper conjugation \(j(s)=x_0^{-1}sx_0\) and \(g_0=x_0^{-1}y\).
The multiplier for conjugation by \(H\) on \(du\) is a
continuous character into \(\mathbf R_{>0}\). Its compact
image is trivial, so \(ds=du\,dh\) is right invariant.
Here \(V_1\) is the mass of \(B_x=\{s:\|x_0^{-1}sx_0-1\|\le1\}\).
The bound is uniform in \(y\).

For \(S_0=G_1\) and \(j=\mathrm{id}\), integrate in the compact-dual
Haar \(dg\). The formal degree here satisfies
\(\delta\int_{G_1}|m_\lambda(g)|^2\,dg=1\). The local mass from
\eqref{eq:weighted-bessel-tail-lipschitz} therefore implies
\(\delta\operatorname{vol} B_G((200N_0^5)^{-1})\le4\).
With \(D=200N_0^5\) and \(a\ge8r^2+1\), the layer integral above
gives the needed formal-degree weighted estimate
\begin{equation}
 \label{eq:weighted-bessel-tail-degree}
 \delta\int_{G_1}(2/\|g\|)^a\,dg
    \le 8(2000 N_0^6)^{2r^2}\,2^a .
\end{equation}
The quotient measure used below is \(d\dot y\) with
\(dg=du\,d\dot y\), so the subgroup and group applications involve
the same real Haar as the Bessel seed and its Schur estimates.
Left translation by \(H\) preserves this quotient measure by the
same conjugation calculation in the \(U\)-fiber.

\paragraph{The Bessel average in the column model.}
Use the full Schur matrices \(S_v(h)\) of the prescribed column
coordinate space and its positive Gram \(Q=B^*B\).
In an orthonormal model the action is
\(\rho_H(h)=B S_v(h)B^{-1}\). The column basis and its dual are related by
\(Q S_v(h)=S_v(h^{\mathsf T})^{\mathsf T}Q\), so
\(C=B^*\) satisfies
\[
 C\rho_H(h)C^{-1}=S_v(h^{\mathsf T})^{\mathsf T}.
\]
Let \(V=\mathbf C^{I_v}\) be this irreducible unitary column model
of dimension \(d\). Use its unit highest vector \(v_0\) from the
coefficient calculation. In the bilinear period the column
uses the dual of the displayed transport. Write \(h_s\) for the
compact component of \(s\in S\).
For a point \(x_0\in G_1\) to be specified, set
\[
 Y(y)=\int_S m_\lambda(x_0^{-1}sy)\,
         \operatorname{wave}(-\sigma(s))\rho_H(h_s^{-1})v_0\,ds .
 \tag{*}
\]

Right reindexing gives \(Y(uy)=\operatorname{wave}(\sigma(u))Y(y)\)
and \(Y(hy)=\rho_H(h)Y(y)\). The subgroup estimate
\eqref{eq:weighted-bessel-tail-subgroup} and the operator norm
bound \eqref{eq:weighted-bessel-tail-global} give absolute
convergence and boundedness for every \(y\). The same Haar gives
\[
 \int_{U\backslash G_1}\int_S F(x_0^{-1}sy)\,ds\,d\dot y
   =\int_{G_1}F(g)\,dg \qquad(F\ge0),
\]
since \(H\) normalizes \(U\), preserves \(du\), and has mass one.
Taking \(F=|m_\lambda|\), integrable by
\eqref{eq:weighted-bessel-tail-degree}, gives \(Y\in L^1(d\dot y)\)
in norm. Applying the Schur identity with \(a=1\) inside the
average gives \(Q_\lambda Y=Y\), with the interchange justified by
the uniform subgroup bound. Translation of \(e_\lambda\) is continuous
in \(L^1\), which gives continuity of the bounded average.

\paragraph{The local coefficient after removal of its phase.}
\teamanchor{proof.weighted-real-bessel-gaussian}%
Write \(\ell=2\lambda\) in the sign coordinates. With the
positive root order fixed above, \(|(2\rho_K)_i|\le r\) and
\[
 2(\rho_G)_i=\#\{j:\ell_j<\ell_i\}-\#\{j:\ell_j>\ell_i\}.
\]
Thus \(\mu\) has the same order as \(\ell\).
For an integral weight \(w\), put \(P_t=\operatorname{diag}({\bf1}_{w_i\ge t})\).
The minor product above has the equivalent finite expression
\[
 M_w(Y)=\det(Y)^c \prod_{c<t\le d}\det\bigl(1+P_t(Y-1)\bigr),
 \qquad c\le\min_i w_i,\quad d\ge\max_i w_i .
\]
Here \(c,d,t\) are integers. The expression is independent of the chosen
endpoints. The local coefficient formula proved above uses the probability
Haar \(dk\) on \(K\), with normalization
\(D_K=\int_K |M_\Lambda(k)|^2\,dk\).

Let \(g\in U(J)\), \(\|g-1\|_{\rm F}\le\varepsilon_{\rm loc}\), and suppose that
\[
 T\ge\max\{1,r^2,r^2\log(r+L+1)\},
 \qquad |\ell_i|\le L,\qquad \varepsilon_{\rm loc} T\le10^{-12}.
\]
Write \(Z=\log g\) using the series at \(1\). Then
\(\|Z\|_{\rm F}\le2\varepsilon_{\rm loc}\) and \(Z^*=-JZJ\), by
\(g^*=Jg^{-1}J\) and the same local logarithm for \(g^{-1}\).
In particular \(\operatorname{tr}(\Lambda Z)\) is imaginary. Define
\[
 Q_w(A)=\sum_{i,j}|w_i-w_j|\,|A_{ij}|^2,\qquad
 q_g=Q_{-\mu}(Z)/4,\qquad \kappa_g=e^{-q_g}.
\]
For a row parameter with opposite-sign differences
\(|\lambda_i-\lambda_j|\ge500r^3+A\), the coefficient satisfies
\begin{equation}\label{eq:weighted-bessel-gaussian}
 \bigl|m_\lambda(g)e^{-\operatorname{tr}(\Lambda Z)}-\kappa_g\bigr|
 \le \kappa_g/10+e^{-100T}.
\end{equation}

In each sign block, order coordinates by decreasing \(\ell_i\).
Let \(Z_-\) and \(Z_+\) be the strictly lower and strictly upper
parts of these blocks, respectively. The triangular covariance in
the local coefficient formula replaces \(g\) by
\[
 \widehat g=e^{-Z_-}e^Ze^{-Z_+},\qquad
 m_\lambda(g)=D_K^{-1}\int_K
       \frac{|M_\Lambda(k)|^2}{M_{-\mu}(k^*\widehat g k)}\,dk .
\]
The two unipotent factors fix the highest line and its dual on the
appropriate sides with scalar \(1\). Each exponent has Frobenius norm
at most \(2\varepsilon_{\rm loc}\), so the matrices in the replacement are within
\(e^{6\varepsilon_{\rm loc}}-1<1/16\) of \(1\) in Frobenius norm. This is inside
the covariance neighborhood, and all denominator compressions are
accretive.

For an orthogonal projection \(P\) and matrices \(A_1,A_2,A_3\) with
\(\|A_i\|_{\rm F}\le d_0\le 1/100\), set
\[
 \begin{aligned}
 T_P(A,B)&=\operatorname{tr}\bigl(PA(1-P)B\bigr),\\
 S_P&=\tfrac12\sum_i T_P(A_i,A_i)+\sum_{i<j}T_P(A_i,A_j),
 & \zeta&=\max_i\|[P,A_i]\|_{\rm F}.
 \end{aligned}
\]
The series for the logarithm gives
\begin{equation}\label{eq:weighted-bessel-compressed-log}
 \log\det\bigl(1+P(e^{A_1}e^{A_2}e^{A_3}-1)\bigr)
 =\operatorname{tr}\bigl(P\textstyle\sum_i A_i\bigr)+S_P+e_P,
 \qquad |e_P|\le 4000d_0\zeta^2 .
\end{equation}
The logarithm here is the trace of the matrix logarithm near \(1\).
Indeed, expand the function
\[
 t\longmapsto\operatorname{tr}\log\bigl(1+P(e^{t A_1}e^{t A_2}e^{t A_3}-1)\bigr).
\]
The terms linear in \(t\) give the trace displayed above.
In degree two, the terms from the product of exponentials have
coefficients \(1/2\) on \(A_i^2\) and \(1\) on \(A_iA_j\) for \(i<j\).
The quadratic term of the logarithm subtracts the same traces with
\(P\) inserted between the two matrices, giving \(S_P\).
For the higher degrees split every \(A_i\) into its diagonal and
off-diagonal blocks for \(P\). The words using only diagonal blocks sum
to the logarithm of the determinant of the product on \(\operatorname{im}P\).
This is linear in \(t\). A trace with one off-diagonal factor vanishes.
One with at least two such factors in degree \(j\) has modulus at most
\(\zeta^2 d_0^{j-2}\) by applying the Frobenius trace inequality at two
of them and the operator norm at the others. Both block parts have
operator norm at most \(d_0\). Before the block splitting, the sum of
absolute word coefficients in degree \(j\) is at most the coefficient
of \(x^j\) in \(-\log(2-e^{3x})\). This series has nonnegative
coefficients and value less than \(2\) at \(x=1/6\). Including at most
\(2^j\) terms per word, the terms of degrees \(j\ge3\) are bounded by
\(2\zeta^2\sum_{j\ge3}12^j d_0^{j-2}\le4000d_0\zeta^2\).

Take \(P=P_t\) for \(w=-\mu\), \(A_1=-Z_-\), \(A_2=Z\), \(A_3=-Z_+\),
and now put \(P'=kPk^*\). Write \(d_0=2\varepsilon_{\rm loc}\),
\(u=\|[P,Z]\|_{\rm F}\) and \(v=\|[P,k]\|_{\rm F}=\|P'-P\|_{\rm F}\).
The minor of \(k^*\widehat g k\) for \(P\) has the compressed determinant
in \eqref{eq:weighted-bessel-compressed-log} for \(P'\).
Entry masking and \(\|A_i\|_{\rm op}\le d_0\) give
\(\|[P,A_i]\|_{\rm F}\le u\) and
\(\|[P',A_i]\|_{\rm F}\le u+2d_0v\). The diagonal of \(P'-P\) has
absolute sum \(v^2\), by summing the squares of the entries of \(k\)
across the cut for \(P\). Since \(k\) preserves each sign block and
\(\sum_i A_i\) is diagonal within them, the linear trace for \(P'\)
differs from \(\operatorname{tr}(PZ)\) by at most \(d_0 v^2\).
Replacing \(P\) by \(P'\) moves each block
\(PA_i(1-P)\) in Frobenius norm by at most \(2d_0v\), by subtracting
the two products. The same holds for the blocks in the reverse
direction. The trace inequality then gives
\[
 |S_{P'}-S_P|\le18d_0v(u+2d_0v).
\]
To evaluate \(S_P\), let \(i\) be inside the cut and \(j\) outside
it. The order of \(\mu\) is the order of \(\ell\), so \(\ell_i<\ell_j\).
At equal signs the contribution through \(i,j\) is
\(-Z_{ij}Z_{ji}/2\), as the \((1,2),(1,3),(2,3)\) terms
contribute \(-1,+1,-1\) times \(Z_{ij}Z_{ji}\), and the \((2,2)\) term
contributes \(1/2\) times it. At opposite signs only \((2,2)\)
contributes. The relation \(Z_{ji}=-\varepsilon_i\varepsilon_j
\overline{Z_{ij}}\) makes both contributions \(|Z_{ij}|^2/2\).
Thus \(S_P=u^2/4\). The three error bounds, with \(2d_0\le1\),
give an error at most \(10^4d_0(u^2+v^2)\) away from
\(\operatorname{tr}(PZ)+u^2/4\).

For each pair \(i,j\), exactly \(|w_i-w_j|\) cuts separate the two
indices, and \(\sum_{c<t\le d}P_t=\operatorname{diag}(w_i-c)\).
Also \(\det(\widehat g)=e^{\operatorname{tr} Z}\).
Multiplying the minor expansions therefore gives
\[
 M_{-\mu}(k^*\widehat g k)
 =\exp\bigl(q_g-\operatorname{tr}(\Lambda Z)-R_k\bigr),
 \qquad
 |R_k|\le 10^6\varepsilon_{\rm loc}\bigl(q_g+Q_\Lambda(k)+r^2\bigr).
\]
Here \(Q_{-\mu}(k)\le Q_\Lambda(k)+2r^2\) by
\(|\mu_i-\Lambda_i|\le r\) and \(\|k\|_{\rm F}^2=r\).
The linear trace correction is at most \(2\varepsilon_{\rm loc} r^2\).

For a cut \(P_t\) and unitary \(k\), the square modulus of the
compressed determinant on \(\operatorname{im}P_t\) is
\(\det(1-B^*B)\) there, where \(B=(1-P_t)kP_t\).
Its eigenvalue factors are in \([0,1]\) and their product is at most
\(e^{-\|B\|_{\rm F}^2}\). The two off-diagonal blocks of \(k\) have equal
squared Frobenius norm, as follows from the row and column norm
identities on \(\operatorname{im}P_t\).
Consequently \(|M_\Lambda(k)|^2\le e^{-Q_\Lambda(k)/2}\).
For a lower bound put \(U_*=r+L+1\) and \(h_*=(20U_*^3)^{-1}\).
Since \(|\Lambda_i|\le 2U_*\), and every compression of a matrix
\(\|k-1\|_{\rm op}\le h_*\) has least singular value at least \(1-h_*\),
\[
 |M_\Lambda(k)|\ge (1-h_*)^{4rU_*}\ge 1-4rU_*h_*\ge 1/2.
\]
An \(h_*\)-separated set in \(K\), for the operator norm, has at most
\((1+4/h_*)^{2r^2}\) elements by packing disjoint balls of radius
\(h_*/2\) in the ambient real matrix space. A maximal such set
covers \(K\) by right translates of the \(h_*\)-ball about \(1\).
Thus \(D_K\ge\frac14(1+4/h_*)^{-2r^2}\ge e^{-20T}\).

After removal of its phase the coefficient differs from \(e^{-q_g}\)
by the average of \(e^{-q_g}(e^{R_k}-1)\) for the probability
measure \(|M_\Lambda(k)|^2\,dk/D_K\).
If \(q_g+Q_\Lambda(k)+r^2\le50000T\), then
\(|R_k|\le1/20\) and \(|e^{R_k}-1|\le1/10\).
Otherwise, using \(|R_k|\le(q_g+Q_\Lambda(k)+r^2)/4\), we have
\[
 |M_\Lambda(k)|^2 e^{-q_g}|e^{R_k}-1|
 \le e^{-q_g-Q_\Lambda(k)/2+|R_k|}
 \le e^{-5100T}.
\]
Integrating the two bounds and using the lower bound for \(D_K\)
proves \eqref{eq:weighted-bessel-gaussian}.

For the actual compact coefficient the column model gives
\(m_\eta(h)=h_{pp}^{a_v}\), with \(p\) the coordinate of the
nonzero weight. If \(Z_H=\log h\), take \(P\) to be the projection onto
that coordinate. Apply \eqref{eq:weighted-bessel-compressed-log} with
only \(A_2=Z_H\) nonzero. Its quadratic term is
\(-\|[P,Z_H]\|_{\rm F}^2/4\) because \(Z_H^*=-Z_H\).
After multiplication by \(a_v\) the error is at most \(32000\varepsilon_{\rm loc} q_H\),
where \(q_H=a_v\|[P,Z_H]\|_{\rm F}^2/4\).
The same split at \(q_H=50000T\) gives
\[
 \left|m_\eta(h)e^{-\operatorname{tr}(\Lambda'Z_H)}-e^{-q_H}\right|
 \le e^{-q_H}/10+e^{-100T}
 \qquad(\|h-1\|_{\rm F}\le\varepsilon_{\rm loc}).
\]
For \(a_v=0\) the coefficient and its approximation both equal one.

\paragraph{A stationary graph on the prescribed frame.}
\teamanchor{proof.weighted-real-bessel-stationary}%
For the first \(k-1\) entries of the row weight
\(\Lambda=\lambda+\rho_G-2\rho_K\), the correction at index \(i\) is
\((r-1)/2-i-(p-1-2i)=1-k/2+i\). It cancels the corresponding
entry of \(\lambda\), so \(\Lambda\) vanishes on their positive block
\(X\). On its complement, with \(2n=m\), the entries are
\[
  u_i=-B_v-(i+1)h+(\rho_G-2\rho_K)_{k-1+i},\qquad 0\le i<2n .
\]
They are integral and strictly decreasing, since the root correction
has absolute value at most \(2r\) and \(h>4r\). The bound
\(B_v\ge mh+4r\) places them in \([-3B_v,-B_v]\), and their form signs
are \((-1)^i\).
The column weight is zero on \(X\) and equals \(a_v\) on the remaining
coordinate \(p\) of the definite core. Set \(t_i=u_i-a_v\).
If \(c_*^2,c_i^2\) are the absolute derivatives of the nodal polynomial
at \(0,t_i\), respectively, Lagrange interpolation for
\(0>t_0>\cdots>t_{2n-1}\) gives
\[
 \sum_i\frac{(-1)^i t_i^j}{c_i^2}
 =\begin{cases}
 c_*^{-2}&j=0,\\
 0&1\le j<2n,\\
 -1&j=2n.
 \end{cases}
\]
Indeed the leading coefficient is the sum of nodal values divided by
the signed derivatives, which have signs \(+1,(-1)^{i+1}\).
Use \(u_*=(c_*/c_i)_i\), \(V_j=(t_i^{j+1}/c_i)_i\).
The first vector has form norm \(1\) and is orthogonal to \(V_j\)
for \(j\le\varrho=n-1\). The \(V_j\) satisfy
\(h(V_i,V_j)=0\) for \(i+j<2\varrho\) and \(-1\) for equality.
The Vandermonde matrix shows independence of \(u_*,V_0,\ldots,V_\varrho\).
The orthogonal sum with \(X\) has the Gram of the core and the frame
\(f_0,\ldots,f_\varrho=(e_0,\ldots,e_{\varrho-1},z)\) in the split
coordinates. By Witt extension there is an isometry \(q=x_0p_v\)
from the sign coordinates to these coordinates. Here \(p_v\)
is the fixed unitary sign frame, \(qV_j=f_j\), and \(q\) maps \(X\)
and \(u_*\) to the two designated parts of the definite core.

Let \(D=q\Lambda q^{-1}\). For \(i<\varrho\),
\(Df_i=a_v f_i+f_{i+1}\), by multiplication by \(u_j=a_v+t_j\)
in the sign coordinates. On the definite core the compression of
\(D\) is \(\Lambda'\), since \(\Lambda u_*=a_vu_*+c_*V_0\).
The group \(S\) is upper block triangular along the split flag,
with identity diagonal blocks except for its compact action on the core.
Only the middle diagonal block and the strictly lower entries of \(D\)
contribute to \(\operatorname{tr}(D(s-1))\).
The shifts on \(f_i\), paired with the adjacent entries of \(s\),
contribute \(\sigma(s)=\sum_{i<\varrho}s_{f_i,f_{i+1}}\).
The remaining lower entries are their reflected entries on the dual
flag, by \(D^*J_1=J_1D\), where \(J_1\) is the split Gram matrix.
To see their contribution, write \(J_1 f_i=\varepsilon'_i f_i^\#\),
with \(f_i^\#=e_i^*\), \(\varepsilon'_i=1\) for \(i<\varrho\),
and \(f_\varrho^\#=z\), \(\varepsilon'_\varrho=-1\).
The reflected entry of \(D\) has the factor
\(\varepsilon'_i\varepsilon'_{i+1}\), and the paired entry of \(s\)
has the same factor times
\(\overline{(s^{-1})_{f_i,f_{i+1}}}\), by \(s^{-1}=J_1s^*J_1\).
On adjacent frame levels the latter conjugate equals
\(-\overline{s_{f_i,f_{i+1}}}\). The middle block \(h_s\oplus1\)
acts trivially on \(z\), so this includes the last adjacent pair.
Since the other strict lower entries are zero, the reflected sum is
\(-\overline{\sigma(s)}\).
For \(g_s=p_v^{-1}x_0^{-1}s x_0p_v\) we obtain
\begin{equation}\label{eq:weighted-bessel-stationary-phase}
 \begin{aligned}
 \operatorname{tr}(g_s-1)&=\operatorname{tr}(h_s-1),\\
 \operatorname{tr}\bigl(\Lambda(g_s-1)\bigr)
   -\operatorname{tr}\bigl(\Lambda'(h_s-1)\bigr)
 &=\sigma(s)-\overline{\sigma(s)}=:\phi(s).
 \end{aligned}
\end{equation}
The character \(\phi\) is additive because each frame matrix is upper
unitriangular. By the choice of \(q\), the common \(U(X)\) inside \(S\)
has the same compact action in both sign frames. It fixes both highest
vectors by the zero-weight calculation above.

The same stationary point has the required quotient size. Since the
distinct nodes are integers, \(c_i\ge1\), and the columns \(p_vV_i\)
through \(i=2\varrho\) have Euclidean lengths at most
\[
 M_0=\sqrt{2n}(3B_v+a_v)^{2n-1}.
\]
Gram--Schmidt on the first \(n\) columns is upper unitriangular
without rescaling. Each resulting column \(\widetilde V_j\) has
length at most \(M_0\), and pairing it with the old column
\(p_vV_{2\varrho-j}\) gives \(-1\), so its length is at least
\(M_0^{-1}\). The frame change lifts to \(U\). In fact, writing
\(E=(e_i)\), \(E^*_{\rm f}=(e_i^*)\) as matrices of frame and dual
columns, a frame action \(E\mapsto EA,\ z\mapsto z+Ev\)
with \(A\) upper unitriangular extends by
\begin{equation}\label{eq:weighted-split-frame-lift}
 E^*_{\rm f}\longmapsto
 \bigl(E^*_{\rm f}+zv^*+Ev v^*/2\bigr)(A^*)^{-1}
\end{equation}
and by the identity on the core. The paired blocks preserve the
split form and have the upper triangular levels of \(U\).
After this change the isotropic duals
\(J_1\widetilde V_j/\|\widetilde V_j\|^2\) for \(j<\varrho\)
have length at most \(M_0\), pair to the identity with the
\(\widetilde V_i\), and are orthogonal to \(\widetilde V_\varrho\).
They can be installed by one further left multiplication in \(U\)
fixing the frame. Indeed, in the new split coordinates the target
dual columns have the form \(E^*_{\rm f}+X_0C+EB\), where \(X_0\)
is the matrix of core columns and \(B+B^*+C^*C=0\).
This sends \(X_0\) to \(X_0-EC^*\) and fixes \(E,z\), giving an
isometry in the subgroup of \(U\) fixing the frame.

For any \(G\in U(J_1)\), the relation \(I=J_1+2P_-\) with
\(P_-\) the negative projection of \(J_1\) gives
\begin{equation}\label{eq:weighted-unitary-negative-projection}
                         GG^*=J_1+2GP_-G^* .
\end{equation}
Apply this to the resulting inverse matrix \(G=(s_0x_0)^{-1}\),
with \(s_0\in U\).
Its negative basis is \((e_i-e_i^*)/\sqrt2,z\).
The bounds on the frame and dual columns give
\(\|GP_-\|_{\rm F}^2\le(2\varrho+1)M_0^2\) and hence
\(\|G\|_{\rm op}^2\le4nM_0^2\).
Inversion preserves the operator norm on \(U(J_1)\).
It follows that
\[
 \operatorname{size}(x_0)\le8nM_0\le b^{5n}.
\]
For the last inequality use \(3B_v+a_v\le2b^2\), \(b\ge8n\),
\(8n\sqrt{2n}\le b^2\), and \(2^{2n-1}\le b^n\).
The average uses the stationary representative \(x_0\) from
\eqref{eq:weighted-bessel-stationary-phase}.

\paragraph{Nonvanishing of the stationary average.}
\teamanchor{proof.weighted-real-bessel-nonvanishing}%
Put \(\beta=b^3,\ q_0=(r+k)^2,\ T=q_0\log\beta\),
\(\epsilon=10^{-13}/T\), and write
\[
 \theta(s)=m_\lambda(g_s)\overline{m_\eta(h_s)}e^{-\phi(s)},
 \qquad \omega_j(g)=(2/\|g\|_{\rm op})^j.
\]
The actual parameters satisfy
\(\beta\ge10^{12}\), \(r+k+L+1\le\beta\) with \(L=3a\), and the row has
gap at least \(500r^3+A\) for \(A=r^7\ge10^{30}T^3\).
Indeed \(B_v\le2b\), \(a_v\le a\le e x b\), \(k\le r\le3x^5\)
and \(b\ge x^{10^{12}}\) give \(3B_v+a_v\le b(6+e x)\le2b^2\)
and \(r+k+3a+1\le b^3\) for sufficiently large \(x\).
The row gap is at least \(2r^8\).
Since \(\log b\le x^{1/100}\) and \(r\ge x^5\), we have
\(T^3/r^7\le1728x^{3/100-5}\).

Suppose first the off-sign blocks of \(g_s\) have combined
Frobenius norm at most \(\epsilon\). With \(A_1=g_s-1\), the row
identity for \(g_sJg_s^*=J\) gives
\(-2\operatorname{Re}(A_1)_{ii}=\sum_j\varepsilon_i\varepsilon_j
|(A_1)_{ij}|^2\).
The real weighted trace for \(\Lambda\) agrees by
\eqref{eq:weighted-bessel-stationary-phase} with that for
\(\Lambda'\) on \(h_s-1\), which is nonpositive. With weights
\(-\Lambda_i\) the sum of the unsigned squares is therefore at most
\(6B_v\epsilon^2\). In particular the rows of \(A_1\) outside \(X\)
have total squared norm at most \(6\epsilon^2\).
Write \(g_s=\left(\begin{smallmatrix}a&b'\\ c&d'\end{smallmatrix}\right)\)
for \(X\oplus X^\perp\), with the form \(1\oplus J'\).
The equations \(a^*a=1-c^*J'c\) and \(a^*b'=-c^*J'd'\) give
\[
 \|b'\|_{\rm F}
 \le\frac{\sqrt6\epsilon(1+3\epsilon)}{\sqrt{1-6\epsilon^2}}
 \le3\epsilon,\qquad
 \|(a^*a)^{1/2}-1\|_{\rm F}\le6\epsilon^2 .
\]
Remove the unitary factor of \(a\) by a common left element of \(U(X)\).
The new first factor is within \(10\epsilon\) of \(1\) in Frobenius
norm by the three block bounds. The new second factor is within
the same distance since its squared norm of the difference from
\(1\) is \(-2\operatorname{Re}\operatorname{tr}(h-1)\), equal to
the sign-weighted sum of squares for the new first factor. The
move preserves \(\theta\) and \(\|g_s\|_{\rm op}\).

At the moved point, let \(X_s=(g_s-1,h_s-1)\), and denote by
\(\mathcal L\) the difference of the two weighted traces in
\eqref{eq:weighted-bessel-stationary-phase}. The homomorphism of the graph
into the matrix pair and the additivity of \(\phi\) imply
\(\mathcal L(X_s^j)=0\) for \(j\ge2\).
In detail, \(X_s^j\) is the \(j\)-th finite difference of
\((g_s,h_s)^i\) at \(i=0\), and
\(\mathcal L((g_s,h_s)^i-1)=i\phi(s)\).
Thus the weighted difference of the two logarithms is \(\phi(s)\).
Their diagonal traces are imaginary, so the two phases of the
coefficients cancel with \(e^{-\phi(s)}\).
Using \eqref{eq:weighted-bessel-gaussian} and its compact version
with \(\varepsilon_{\rm loc}=10\epsilon\), write the product as
\((\kappa_1+e_1)(\kappa_2+e_2)\) with
\(0\le\kappa_i\le1\), \(|e_i|\le\kappa_i/10+E_0\), \(E_0=e^{-100T}\).
Its difference from \(\kappa_1\kappa_2\) is at most
\(0.21\kappa_1\kappa_2+3.2E_0\).
Thus \(|\theta(s)|-2\operatorname{Re}\theta(s)\le 10E_0\).
The moved first factor has operator norm at most \(2\), so
\(\omega_{8q_0}(g_s)\ge1\) also at the original point.

For the other points the off-sign bound gives
\(|\theta(s)|^4\le(1+\epsilon^2)^{-A}\), so \(|\theta(s)|\le e^{-1250T}\)
using \(\log(1+\epsilon^2)\ge\epsilon^2/2\).
Since \(16q_0\le A\), the global coefficient bound also gives
\(|\theta(s)|\le\omega_{16q_0}(g_s)\).
Their geometric mean bounds the modulus by
\(e^{-625T}\omega_{8q_0}(g_s)\).
Combining this bound with the near estimate gives the following
inequality on the whole stationary graph.%

\begin{equation}\label{eq:weighted-bessel-stationary-cone}
 |\theta(s)|\le 2\operatorname{Re}\theta(s)
            +32\beta^{-50q_0}\omega_{8q_0}(g_s).
\end{equation}

Finally use \(B_x\) as above and
\(B_{\rm sm}=\{s:\max(\|g_s-1\|_{\rm op},\|h_s-1\|_{\rm op})\le h_0\}\),
where \(h_0=(200\beta^5)^{-1}\).
On \(B_{\rm sm}\) the Frobenius differences are at most
\(\sqrt r\,h_0\). The inequality \(\log\beta\le\beta\) gives
\(T\sqrt r\,h_0\le(200\beta^{3/2})^{-1}\le10^{-12}\).
Both quadratic forms in the Gaussian estimates are at most
\(\beta^2h_0^2\), since
\(\max_{i,j}|\mu_i-\mu_j|\le L+r\), \(a_v\le L\),
and the logarithms have Frobenius norms at most \(2\sqrt r\,h_0\).
Hence the modulus of each factor is at least \(1/2\) there.
Apply the \hyperlink{proof.weighted-bessel-tail-haar}{volume bound}
to \(j(s)=(g_s,h_s)\), which is proper by its first projection.
Both factors have norm at most \(2\) on \(B_x\), and the
identity neighbourhood for \(D_v=h_0^{-1}\) in both factors is
\(B_{\rm sm}\). Thus
\[
 \operatorname{vol}(B_x)
 \le (1+1600\beta^5)^{2(r^2+k^2)}\operatorname{vol}(B_{\rm sm})
 \le\beta^{11q_0}\operatorname{vol}(B_{\rm sm}).
\]
This ball \(B_x\) has positive finite mass. Its interior contains
the identity and it is compact, since the graph is closed and the
second projection takes values in the compact group \(H\).

Integrate \eqref{eq:weighted-bessel-stationary-cone} and use the
subgroup tail estimate \eqref{eq:weighted-bessel-tail-subgroup} with
\(8q_0>8r^2\). The bound on \(B_{\rm sm}\) gives
\[
 \operatorname{vol}(B_x)\le
 8\beta^{11q_0}\operatorname{Re}\int_S\theta(s)\,ds
 +128\beta^{-39q_0}16^{8q_0}\operatorname{vol}(B_x).
\]
The error term on the right is at most half of \(\operatorname{vol}(B_x)\),
so it can be absorbed on the left. Thus
\begin{equation}\label{eq:weighted-bessel-nonvanishing}
 0<\operatorname{vol}(B_x)\le
 \beta^{20q_0}\operatorname{Re}\int_S\theta(s)\,ds .
\end{equation}
The scalar integral is \(\langle v_0,Y(x_0)\rangle\), so the
average \(Y(x_0)\) in the unitary column model is nonzero.

\paragraph{Truncation in the same quotient measure.}
\teamanchor{proof.weighted-bessel-tail-truncation}%
Set \(M=8r^2+1\), \(C_0=16^M\) and \(R=b^{6n+2}\).
The stationary bound
\(\operatorname{vol}(B_x)\le b^{60(r+k)^2}\|Y(x_0)\|\), together
with \eqref{eq:weighted-bessel-tail-subgroup} and \(b\ge16\), gives
\[
 \int_S\omega_M(x_0^{-1}sy)\,ds\le P_0\alpha,
 \qquad P_0=b^{M+60(r+k)^2},\qquad \alpha=\|Y(x_0)\|>0 .
\]

Let \(B_1=B_G(1)\) and put
\[
 \begin{aligned}
  \Phi(y)&=\int_S\omega_{2M}(x_0^{-1}sy)\,ds,\qquad
  I_M=\int_{G_1}\omega_{2M}(g)\,dg,\\
  d\mu_0(g)&=\frac{C_0P_0\alpha}{\operatorname{vol}(B_1)}
                           \omega_M(g)\,dg .
 \end{aligned}
\]
The positive function \(\Phi\) is left \(S\)-invariant by Haar
reindexing. Unfolding with the free-entry \(du\) and probability
\(dh\) gives \(\int_{U\backslash G_1}\Phi\,d\dot y=I_M\).
Also \(\|Y(y)\|\le\Phi(y)\) by the coefficient bound at exponent
\(2M\). The bounded \(L^1\) average is therefore in \(L^2(d\dot y)\).

For any \(s\in S\) and \(y\in G_1\), let \(t=x_0^{-1}sy\).
If \(tg\in B_1\), then \(\|tg\|\le2\) and
\(\|g\|\le2\|t\|\). The original orbit size satisfies
\(\operatorname{size}(yg)\le2\operatorname{size}(x_0)<R\), using
\(\operatorname{size}(x_0)\le b^{5n}\). To see this, use left
\(S\)-invariance and
\(\operatorname{size}(yh)\le\|h\|\operatorname{size}(y)\) for
\(h\in G_1\), which follows by taking the infimum and using
\(\|h\|\ge1\). Moreover
\(\omega_M(g)\ge C_0^{-1}\omega_M(t)\).
Left invariance of \(dg\) makes the mass of \(t^{-1}B_1\) equal to
that of \(B_1\), so
\[
 \mu_0\{g:\operatorname{size}(yg)\le R\}\ge P_0\alpha\omega_M(t).
\]
Multiply by \(\omega_M(t)\), integrate over \(s\), and use the
uniform estimate for its integral to conclude
\[
 \Phi(y)\le\mu_0\{g:\operatorname{size}(yg)\le R\},\qquad
 \mu_0(G_1)\le C_0^2P_0\alpha .
\]
For the second estimate use \eqref{eq:weighted-bessel-tail-subgroup}
with \(S_0=G_1\), \(j=\mathrm{id}\), \(g_0=1\), and \(a=M\).

Apply the reproducing identity at \(x_0\) and bound
\(|m_\lambda(g^{-1})|\le\omega_{2M}(g)\), since inversion
preserves the operator norm. Cauchy--Schwarz with this weight gives
\[
 \alpha^2\le \delta^2 I_M\int_{G_1}\|Y(x_0g)\|^2
                                      \omega_{2M}(g)\,dg
    =\delta^2 I_M\int_{U\backslash G_1}\|Y(y)\|^2\Phi(y)\,d\dot y .
\]
The equality unfolds the same group Haar, using the \(S\)-invariance
of the squared norm. Since \(\Phi\le C_0^2P_0\alpha\), this gives
\(\alpha\le \delta^2 I_M C_0^2 P_0\|Y\|_2^2\). The group estimate
\eqref{eq:weighted-bessel-tail-degree} and \(N_0\le\beta=b^3\) give
\[
 \delta I_M C_0^2 P_0\le \exp(O(r^2\log b))\le b^{r^3},
\]
since \(M=8r^2+1\), \(k\le r\), and \(r\to\infty\).

Set \(c_0=\sqrt d/\|Y\|_2\), which is finite by continuity and
\(Y(x_0)\ne0\). Define the normalized full vector, its continuous
scalar cut and their positive majorant by
\[
 \begin{gathered}
  W=c_0Y,\qquad W^\flat(y)=\min(1,\max(0,R-\operatorname{size}(y)))W(y),\\
  A(y)=c_0\Phi(y),\qquad \mu_{\rm cut}=c_0\mu_0 .
 \end{gathered}
\]
The size is continuous by the right multiplication inequality and
its application with the inverse. The cutoff preserves the left
Bessel laws and vanishes for size at least \(R\). Its support modulo
\(U\) is compact. In fact, for each point with size at most \(R\)
choose a translating element of \(S=HU\) within one of the infimum,
and discard the Euclidean-unitary left factor in \(H\). This gives
a representative in a fixed compact group norm-ball. We have
\(\|W^\flat\|_2^2\le\|W\|_2^2=d\). The matrix
\(\int W(y)W(y)^*\,d\dot y\) commutes with the irreducible compact
column action, since \(H\) normalizes \(U\) and preserves \(du\) and
\(d\dot y\). Its trace is \(d\), so it is the identity on the
orthonormal column space. The full vector retains the row reproducer.

The majorant estimates are
\begin{equation}
 \label{eq:weighted-bessel-cut-majorant}
 A(y)\le\mu_{\rm cut}\{g:\operatorname{size}(yg)\le R\},\qquad
 \mu_{\rm cut}(G_1)\int A\,d\dot y\le b^{2r^3}d .
\end{equation}
For the product estimate use
\[
 c_0^2 C_0^2 P_0\alpha I_M\le d(\delta I_M C_0^2 P_0)^2
                         \le d b^{2r^3}.
\]
If \(W(y)\ne W^\flat(y)\), then
\(\operatorname{size}(y)+1>R\). For every \(s\) this implies
\(\|x_0^{-1}sy\|>2b\), since otherwise
\(\operatorname{size}(y)+1\le2b^{5n+1}+1\le R\). Apply the power
bound at exponent \(2M+3r^3f\). It applies because \(2M\le500r^3\)
and \(f=O(x^{11}\log x)=o(r^4)\), with the row gap at least
\(500r^3+r^7\).
For both \(W^\natural=W,W^\flat\) this yields
\begin{equation}
 \label{eq:weighted-bessel-cut-decay}
 \|W^\natural(y)\|\le
 \begin{cases}
  A(y),&W(y)=W^\flat(y),\\
  b^{-3r^3f}A(y),&W(y)\ne W^\flat(y).
 \end{cases}
\end{equation}
On the set where the vectors differ, the difference also has norm
at most \(\|W(y)\|\), since the cut multiplies by a scalar in
\([0,1]\). Now \(A\le\mu_{\rm cut}(G_1)\), so
\[
 \|W-W^\flat\|_2^2\le b^{-6r^3f}\int A^2\,d\dot y
        \le b^{2r^3-6r^3f}d\le b^{-10r^2}d .
\]

Since \(r,n\) are polynomial in \(x\) and \(L=3a=O(xb)\),
\[
 (r+1)^4(L+r+1+2n^2)\le b^5 ,
\]
which bounds every factor of \eqref{eq:weighted-bessel-tail-casimir}
on the required normalized derivative words.

\paragraph{Schur bounds for the right derivatives.}
Since \(Q_\lambda W=W\) and \(\|W\|_2^2=d\), the
\hyperlink{proof.bessel-real-projector}{projector identity} gives an
isometry from the row discrete series to the cyclic space of
\(W/\sqrt d\) in the right-regular Hilbert space. The projection
onto this cyclic space commutes with right translation.
For \(V\) in that space and square-integrable \(F\) in the ambient
right-regular space, Schur orthogonality gives
\[
 \int_{G_1}|\langle F,R(g)V\rangle|^2\,dg
       \le \|F\|_2^2\|V\|_2^2/\delta.
\]
For matrix-unit words \(w\) with \(|w|\le 2n^2\),
\eqref{eq:weighted-bessel-tail-casimir} gives
\(\|W_w\|_2\le P_1^{|w|}\sqrt d\) for \(P_1\ge b^5\).
For each scalar test \(\phi\in L^1(G_1)\cap L^2(G_1)\),
duality and Cauchy--Schwarz in the Schur relation give
\[
 \int_{U\backslash G_1}\left\|\int_{G_1}\phi(g)W_w(yg)\,dg\right\|^2
    d\dot y \le P_1^{2|w|}\frac{d}{\delta}\int_{G_1}|\phi(g)|^2\,dg .
\]

\teamanchor{proof.weighted-bessel-smooth-words}%
Let \(K\) be the maximal compact of the row group \(G_1\).
Average a nonnegative smooth
compactly supported approximate identity of integral one over
conjugation by \(K\), using probability Haar. The resulting functions
\(\eta_j\) are again an approximate identity, since \(K\) is compact.
On the cyclic representation generated by \(W\), the operators
\(R(\eta_j)\) commute with \(K\). The lowest \(K\)-type occurs there
with multiplicity one and contains \(W\) under the Gram isometry.
Consequently \(R(\eta_j)W=c_jW\), with \(c_j\to1\) by strong
continuity. Choose one \(c_j\ne0\) and put \(\eta=\eta_j/c_j\).
The equality
\[
             W(y)=\int_{G_1}\eta(a)W(ya)\,da
\]
holds pointwise. Indeed both sides are continuous and the quotient
Haar has full support.

For \(X\) in the real Lie algebra, define
\(\ell_X\eta(a)=\left.\frac{d}{dt}\right|_{0}\eta(\exp(-tX)a)\).
Changing variable by left translation in the last integral gives
the derivative of \(W(y\exp(tX))\) with test \(\ell_X\eta\).
Iterating in the same order gives the word test
\(\ell_{X_1}\cdots\ell_{X_j}\eta\). All these tests are smooth and
compactly supported. Since \(W\) is bounded and continuous, the
integrals give bounded continuous representatives of the Hilbert-space
derivatives. This also follows in \(L^2\) by differentiating the
left translates of \(\eta\) in \(L^1(G_1)\). Extend the derivatives
complex-linearly to the matrix units \(E_{ab}\) in the normalized
filling frame. The map \(y\mapsto p_v^{-1}yp_v\) sends those units
to \(p_v^{-1}E_{ab}p_v\) in the row frame, each of operator norm one.
Writing \(W_{(a,b)w}\) for prepending such a derivative to \(w\), one
obtains along a smooth curve with \(\gamma'(t)=\gamma(t)X\)
\[
 \frac{d}{dt}W_w(\gamma(t))
      =\sum_{a,b} X_{ab}W_{(a,b)w}(\gamma(t)).
\]
Right differentiation preserves the two left Bessel transformation laws.
Thus the word and convolution estimates apply to the full pointwise
vector used on the positive Gram cell. The trace estimate for the
radial cut \(W^\flat\) uses its order-zero norm bound and its support.

\subsection{Periodization and the initial Bessel coefficient}
If \(D_v\) is the diagonal basis-scale
matrix (with the inverse conjugate entries on the dual
vectors), let \(x_v=D_v p_v\) be the isometry of the signed
real space onto the rational Gram space. In a different
choice of real realization the two isometries differ by
left multiplication in \(G_1\). The real argument is
\[
 y_v=D_v^{-1}x_v g_v p_v^{-1}
     =(D_v^{-1}x_v p_v^{-1})(p_v g_v p_v^{-1}).
\]
The sign-frame equivalence preserves the compact-dual Haar, and the
remaining factor is a left translation. This map
intertwines rational left multiplication with its action in the
normalized real frame. The seed on its finite class coset is
\(\beta_c(y)W_i(y)\), with \(\beta_c\) the class cutoff and
\(W_i\) the full Bessel coordinate.

\paragraph{Absolute periodization at the weighted level.}
\teamanchor{proof.weighted-poincare-realization}\teamanchor{proof.period-bessel-seed-fold}%
Write \(\Gamma=G_0(F)\), \(U\) for the unipotent of \(B_0\), and
\(U_c=U(F)\cap h_cK(g)h_c^{-1}\), using the filling level in the
fixed rational coordinates.
Take \(W_v\), the integrable type kernel \(e_v\) and the
finite positive measure \(\mu_v\) from the
\hyperlink{proof.weighted-real-bessel-vectors}{real construction}.
The kernel fixes the Bessel coordinates by right convolution,
and the change of basis intertwines the compact core action
with the transpose Schur action. For the absolute folding
argument, \eqref{eq:weighted-bessel-cut-majorant} bounds the full vector
by a constant times the \(\mu_v\)-mass of
\(\{h:\operatorname{size}(yh)\le R\}\), with \(R=b^{6(\varrho+1)+2}\).
The separate estimate \eqref{eq:weighted-bessel-cut-decay} compares the
full and cut vectors on the relative trace.
Choose \(\beta_c\ge0\) with sum one on each left \(U_c\)-orbit
in \(G_{0,\infty}\). The indicator of a measurable fundamental
set is one such cutoff. The trace calculation uses a cutoff
supported in its frame box.
For \(a=(c,i)\) let \(s_a\) be the seed with real factor \(\beta_c W_i\)
and finite support on \(h_c\eta^{-1}J_g=h_cK(g)\eta^{-1}\) in the
stage-zero variable \(x_f\). Under \(x_f\mapsto\eta^{-1}x_f\eta\)
this coset becomes \(\eta^{-1}h_cK(g)\), using the
\hyperlink{proof.weighted-stage-zero-lattice-chart}{transported lattice frame}.
The original coset is right \(J_g\)-invariant and left
\(U_c\)-invariant. The norm of a Bessel coordinate is invariant under
\(U_\infty\), since the character has modulus one. Moreover
\(\sum_{u\in U_c}\beta_c(uy)=1\), with nonnegative summands.
Grouping \(\sum_{\gamma\in\Gamma}|s_a(\gamma x)|\) by \(U_c\)
thus removes the cutoff and gives a sum of absolute Bessel
coordinates over the \(U_c\)-cosets satisfying the finite condition.

The \hyperlink{proof.weighted-bessel-tail-truncation}{real size cut}
has a compact set \(C_\infty\) of representatives modulo \(U_\infty\).
The group \(U_c\) is a cocompact
lattice in \(U_\infty\). Indeed, in a central filtration of \(U\)
its rational subgroup cut out by the fixed compact open level has
full lattices in the additive successive quotients. Taking
representatives successively gives a compact set \(C_U\) with
\(U_\infty=U_c C_U\). For fixed \(x\) and \(h=(h_v)_v\), each coset
whose real coordinate after right translation by \(h\) is in the cut
therefore has a representative \(\gamma\) with
\(\gamma x(h,1)\) in a fixed adelic compact \(C\).
In the fixed rational coordinates its real part lies in
\(C_U C_\infty\) and its finite part in \(h_cK(g)\eta^{-1}\).
The real frame changes carry compact sets to compact sets. In the
rational coordinates the motions by \(\Gamma\) are left translations.
For any two representatives in this compact, their
quotient belongs to \(\Gamma\cap CC^{-1}\), a finite set. Hence the
number of contributing cosets is bounded by its cardinality,
independently of \(x,h\). Tonelli and the product measure
\(\otimes_v\mu_v\) now bound the absolute seed sum uniformly in \(x\).

In the periodization, the rational \(U_c\)-character at infinity
is one. At finite places it is trivial on \(h_cK(g)h_c^{-1}\cap U\)
by the level's simple-root conditions, and the global additive
character is trivial on rational points. The same grouping leaves the finite-coset
indicator times \(W_i\) in each coset. Consequently the sum
is independent of \(\beta_c\), so the boxed cutoff in the Gram integral
gives the same \(\mathcal P\). The product kernel
\(e=\prod_v e_v\) fixes each such summand. The uniform absolute bound
allows integration against \(|e|\) before summing, so \(R(e)\) fixes
the bounded, measurable periodization. It is continuous at infinity
because translates of \(e\) vary continuously in \(L^1\), and right
\(J_g\)-invariance gives continuity in the finite variables. It is
left \(\Gamma\)-invariant by reindexing. The finite linear
combination of these series with the entries of a column defines
\(\mathcal P\) in the prescribed space of forms. Since
\([\Gamma\backslash G_0(\mathbb A_F)]\) has
finite measure, Tonelli on this quotient gives
\(\int_{G_0(\mathbb A_F)}|s_a|<\infty\). For a bounded test \(z\)
and either \(\Delta=B_0(F)\) or \(\Gamma\), unfolding therefore gives
\[
 \int_{\Delta\backslash G_0(\mathbb A_F)}
       z(g)\sum_{\gamma\in\Delta}s_a(\gamma g)\,dg
       =\int_{G_0(\mathbb A_F)}z(g)s_a(g)\,dg
\]
when \(z\) is left \(\Delta\)-invariant. This proves the two initial
pairings are equal for the prescribed transposed test.
In the Petersson convention linear in the second argument, the
functional \(z\mapsto\int_{G_0(\mathbb A_F)}\overline{s_a(g)}z(g)\,dg\)
on the prescribed type has Riesz vector \(\mathcal P_a\), the
periodization just constructed. Its value is
\(\langle\mathcal P_a,z\rangle\) by unfolding. Multiplying the
functional by the positive trace normalization multiplies this
vector by the same factor.

To identify the initial linear form at \(k_f y_0\), use
\(y_0\in J_g\) to write
\((k_f y_0)\eta=(k_f\eta)(\eta^{-1}y_0\eta)\).
The second factor belongs to \(K(g)\). Decompose the first factor in
its unique column double class. On the principal coset of that class
a rational Bessel element contributing to the seed has core projection
in its stabilizer. The stabilizer is
trivial by the free level calculation, so the remaining rational
translations are exactly \(U_c\). Their cutoffs sum to one. For a
finite left translate by \(u_f\in U(\mathbb A_{F,f})\) at this class,
choose \(u_0\in U(F)\) with \(u_0^{-1}u_f\in h_cK(g)h_c^{-1}\).
Such approximation follows from the additive quotients of the
central unipotent filtration. The remaining finite translate preserves
the coset, and its simple-root sum lies in \(g\varpi\) times the additive
annihilator. For the rational-frame sum \(\sigma_U\), put
\(\chi_f(u)=\psi_f(-\sigma_U(u)/(g\varpi))\) and
\(\chi_\infty(u)=\psi_\infty(-\sigma_U(u)/(g\varpi))\).
Rational left invariance
moves \(u_0^{-1}\) to the real argument, where the Bessel factor is
\(\chi_\infty(u_0)^{-1}=\chi_f(u_0)=\chi_f(u_f)\). In the Riesz integral
the conjugated period has phase \(\psi_f(\sigma_U(u_f)/(g\varpi))\).
Thus the bottom formula above holds with
the Weyl-to-Bessel map \(\mathsf A\) equal to the tensor product of
the given compact intertwining coordinate maps. Its contraction
with \(W(\xi_0)\) is bilinear. The value of the translated column at
\(k_f\eta\) is the original value at \(k_f\), since the central
translation defining its coordinates is by \(\eta^{-1}\).
The coefficient is independent of the twist. The positive rescaling
\((\mu_f(K(g))\nu)^{-1/2}\) in the trace calculation applies to
these same coordinate columns and this same \(\mathcal P\).

\section{The seesaw computation}\label{sec:weighted-seesaw}

\paragraph{Successive periods of the graded string.}
Define \(P_{j+1}\) from \(P_j\) at the outer point \(u_j=(\xi_j,y_j)\)
using the constant term at the string map \(Y_j\to Y_{j+1}\).
In the mixed Weil model, translate by this map in the Heisenberg
group and take the zero coefficient in the nonzero graded directions.
Write \([B_j]=B_j(F)\backslash B_j(\mathbb A_F)\). In the measures
of the lower chain, the one-step identity is
\begin{equation}
\label{eq:weighted-seesaw-step}
 \int_{[B_j]}P_j(bu_j)(L_j^{\mathrm t}z)(bu_j)\,db
   =[K_j^0:J_j]\int_{B_{j+1}(F)\backslash G_{j+1}(\mathbb A_F)}
                        P_{j+1}(h)z(h)\,dh .
\end{equation}
The two lifts restrict to the same kernel on the paired quotients,
as in Kudla's adjointness identity for cusp forms
\cite[\S1, (1.14), p.~249]{seesaw}. In this bilinear pairing the
transposed lift uses conjugate test forms. The absolute orbit
calculation below justifies the exchange of integrals, evaluates
the \([K_j^0:J_j]\) factor and gives the generic coefficient on the
string-map orbit with stabilizer \(B_{j+1}\).

\paragraph{The last three string lengths.}
\teamanchor{proof.weighted-last-seesaw-arrows}%
For a string of length \(s\), its ordered basis has grades
\(s-1,s-3,\ldots,1-s\). The core has grade zero.
On the final arrows \(1\to0\to0\), all grades and string maps are
zero. The Bessel group fixes the string vector when the length is one
and equals the whole definite unitary group when the length is zero.
The quotients are compact, so Fubini gives
the period formula with the unmodified theta kernel at \((bu_j,h)\),
the measure \(db\) defining \(P_{j+1}\), and the factor
\([K_j^0:J_j]\) from \(L_j^{\mathrm t}\).

When \(m\ge4\), the preceding arrow has lengths \(2\to1\).
In its mixed expansion the rational negative-degree entries form
one column \(v=w(e_+)\), where \(e_+\) is the source vector of
grade one. All target grades are zero. The central unipotent
\(e_-\mapsto e_-+t e_+\), with \(\bar t=-t\), acts on the term by
the character of the Hermitian norm of \(v\). The prescribed
generic character supplies the inverse character at
\(v_*=c z'\), where \(z'\) is the sole target string vector and
\(c\) is the common lower grading constant. Indeed the string map
sends \(e_+\) to \(c z'\). Write \(T\) for this map and
\(\dagger\) for Hermitian adjoint. The off-diagonal entries of the
source hyperbolic Gram are one. Thus the lower left entries of
\(T^\dagger T\) and \(w^\dagger w\) are \(-Nc\bar c\) and
\((v,v)\). Since \(u-1=tE_{+,-}\), the character quotient
\(\beta(Tu,T)/\beta(wu,w)\) is
\(\psi((j_{\rm Weil}/2)t(-Nc\bar c-(v,v)))\), by
\(\beta(x,y)=\psi((j_{\rm Weil}/2)\operatorname{tr}(y^\dagger x))\).
The \hyperlink{proof.weighted-seesaw-absolute-orbits}{absolute orbit estimate}
with target grading zero justifies the norm selection and unfolding.
Averaging over the compact additive \(t\)-quotient with probability Haar
kills exactly the terms with unequal norms. The norm \(-Nc\bar c\) is nonzero.
By rational Hermitian Witt extension the remaining vectors are the
orbit of \(c z'\), with stabilizer \(U(X')=B_{j+1}\).
Unfolding the rational orbit gives the integral over
\(B_{j+1}(F)\backslash G_{j+1}(\mathbb A_F)\), with counting measure
on the rational points. On compact sets of outer variables the
same Schwartz seminorm bounds are uniform, giving continuity.
Reindexing by the rational stabilizer gives rational invariance,
which is the genericity condition for this target since its
unipotent group is trivial.

\paragraph{The rational string orbit at the interior steps.}
\teamanchor{proof.weighted-graded-string-orbit}%
Write \(Y=Y_j\), \(Y'=Y_{j+1}\), \(s=m-1-j\ge3\),
and write \(\lambda,\lambda'\) for the two gradings. The string
bases have grades \(s-1-2i\) and \(s-2-2i\). The core spaces have
grade zero. Opposite string vectors pair to one, with middle norm
\(-N\) when there is a middle vector. The map \(T:Y\to Y'\)
has degree \(-1\) and kills the core. On string vectors that have
a successor in \(Y'\), its coefficients \(t_i\) are \(1,-Nc,c\)
in positive, zero and negative source grades if \(s\) is odd, and
\(c,1\) in positive and negative source grades if \(s\) is even.
The last source vector maps to zero. Thus \(A=T^\dagger T\) is
the string shift \(e_i\mapsto a_i e_{i+1}\) with \(a_i\ne0\)
for \(i<s-1\), and zero on the core. In the next grading
\(TT^\dagger\) is the same shift prescribed there, since the
two constants \(c\) agree.

\paragraph{The mixed Fourier expansion in the two gradings.}
\teamanchor{proof.weighted-mixed-fourier-expansion}%
Fix the outer point \(u_j\) and a tensor of a finite Schwartz vector
and a real Fock polynomial of the arrow.
Write \(M=\operatorname{Hom}_E(Y,Y')\) in the rational frames and
give a matrix entry from source grade \(a\) to target weight \(b\)
degree \(b-a\). Use either target weight system \(d=0\) or
\(d=\lambda'\). Write \(M_-,M_0,M_+\) for strictly negative, zero
and strictly positive degree. The Hermitian trace pairing on \(M\)
pairs degrees \(a\) and \(-a\), since the Grams of the two strings
pair opposite grades and the cores have grade zero. In particular
\(M=M_-\oplus M_0\oplus M_+\) is a hyperbolic splitting with
retained space \(M_0\).

Let \(K=M_+\) and write \([K]=K(E)\backslash K(\mathbb A_E)\) with
probability Haar. In the fixed oscillator write \(\Theta\) for the
theta functional and \(\rho\) for Heisenberg translation, with
\(\rho(v)\rho(w)=\beta(v,w)\rho(v+w)\) and
\(\beta(v,w)=\psi((j_{\rm Weil}/2)\operatorname{tr}(w^\dagger v))\).
The function \(A_f(z)=\Theta(\rho(z)f)\) on \(K(\mathbb A_E)\)
is periodic modulo \(K(E)\). Indeed \(\beta\) is trivial on
\(K\times K\), and the rational Heisenberg translations fix
\(\Theta\). For each rational \(w\), put
\begin{equation}
\label{eq:weighted-mixed-Fourier-proof}
 C_d(w;f)
  =\int_{[K]}\Theta(\rho(z)\rho(w)f)\,dz
  =\int_{[K]}\beta(z,w)^2 A_f(z)\,dz .
\end{equation}
For the second equality, commute \(\rho(w)\) to the left and use
rational invariance. By adelic trace duality and the opposite-degree
pairing, \(\chi_w(z)=\beta(w,z)^2\) runs once through the characters
of \([K]\) when \(w\) ranges over \(M(E)/M_{\ge0}(E)\). Thus the
displayed integral is the Fourier coefficient against
\(\chi_w^{-1}\), with each rational label counted once.

For the fixed finite data the function \(A_f\) is invariant under
an open compact subgroup of \(K(\mathbb A_{E,f})\), since Heisenberg
translation is smooth at the finite places. Strong approximation
for the additive group identifies the resulting quotient of
\([K]\) with the real torus whose lattice is cut out on \(K(E)\)
by that finite subgroup.
In particular the characters that occur form a lattice of real
frequencies. If its real dimension is \(D\), application of
\((1-\Delta)^b\) for \(2b>D\) bounds the absolute sum of coefficients
by a constant times the maximum of finitely many real derivatives
of \(A_f\). Indeed the individual bound is the same maximum times
\((1+4\pi^2\|\xi\|^2)^{-b}\) at frequency \(\xi\). Fourier inversion
at zero proves \(\Theta(f)=\sum_w C_d(w;f)\) with absolute convergence.

In the agreement chart, let \(S\) consist of the entries with
source grade \(a>\max(0,\lambda'(b))\), where \(b\) now denotes the
target basis index. The dual coordinates to \(S\) span a rational
subspace \(K_S\) of \(K\) in both gradings. Requiring \(w\) to
agree with \(T\) on \(S\) is exactly
\(\chi_w|_{[K_S]}=\chi_T|_{[K_S]}\). Summing the absolutely
convergent series on this subtorus against \(\chi_T^{-1}\) gives,
in either model, the same probability mean
\begin{equation}
\label{eq:weighted-mixed-agreement-mean}
 \sum_{w:\ w|_S=T|_S} C_d(w;f)
   =\int_{[K_S]}\beta(z,T)^2\Theta(\rho(z)f)\,dz .
\end{equation}
For \(z=y^\dagger\), the phase on the right is
\(\psi(j_{\rm Weil}\operatorname{tr}(yT))^{-1}\), since
\(j_{\rm Weil}\) is anti-invariant under conjugation and \(\psi\)
is given by the trace.

\begin{lemma}[Support from finite modulation]
\label{lem:finite-modulation-support}
\teamanchor{proof.finite-modulation-support}%
At a finite place let \(z\) and \(\lambda(X)\) lie in paired
vector spaces with perfect additive character pairing
\((z,v)\mapsto\psi(\langle z,v\rangle)\). Suppose an additive
action on finite Schwartz tests multiplies the value at \(X\) by
\(\psi(\langle z,\lambda(X)\rangle)\), with \(\lambda\) continuous.
If a functional is invariant for \(z\) in a compact open additive
group \(A\), its value on \(f\) equals its value on
\({\bf1}_{\{\lambda(X)\in A^\perp\}}f\). Invariance for all \(z\)
forces vanishing on tests whose compact support maps disjointly
from zero.
\end{lemma}

\begin{proof}
Average the modulations over \(A\) with probability Haar. This
is a finite average on each test, since the phases are uniformly
locally constant in \(z\) on its compact support. By additive
orthogonality the multiplier after averaging is the indicator
of \(A^\perp\). The annihilators of the expanding dilates of a
compact open lattice form a neighbourhood basis of zero.
One of these annihilators avoids any compact image disjoint
from zero, which proves the vanishing assertion.
\end{proof}

\paragraph{The normalized zero term.}
\teamanchor{proof.weighted-seesaw-zero-term}%
In a hyperbolic splitting \(M=L\oplus U\oplus K\), choose the
Schr\"odinger model retaining \(U\) and taking the mixed variable
\(x\) along \(L\). Use the same pair of rational dual frames at
all places, so that \(K\) acts by \(\rho(z)F(x)=\beta(x,z)^2F(x)\)
and \(L\) translates \(x\). The retained vector action is the
oscillator of \(U\). In these coordinates the rational theta
functional is a fixed nonzero scalar \(\kappa\) times the sum of
the retained theta functional over the rational \(x\).
\teamanchor{proof.shared-rational-theta-functional}%
In a rational Schr\"odinger polarization a continuous functional
invariant under rational Heisenberg translations is proportional
to the rational summation functional. Indeed the annihilator of
the rational modulations in the position space is the rational
lattice, by adelic trace duality. Modulation invariance restricts
the support to this lattice. At each rational position, choose
rational modulations whose archimedean frequencies span the real
dual space. On a sufficiently small finite neighbourhood their
phases are constant in the finite arguments, and their
modulation factors minus one give local real coordinates.
Multiplication by these functions kills the functional, ruling
out derivatives of evaluation. Rational translations make the
point masses equal. The same argument for a fixed retained test
gives rational summation in \(x\), and the retained rational
translations identify the remaining functional with \(\Theta_U\).
Take \(\kappa\) to be the ratio of the original normalized
theta functionals. The average over \([K]\) kills every \(x\ne0\), so the
normalized zero term is \(Zf=\kappa F(0)\). For a retained
Heisenberg translate \(y\) the same argument gives
\[
 \Theta_U(\rho_U(y)Zf)
   =\int_{[K]}\Theta(\rho(y)\rho(z)f)\,dz .
\]
In particular
\[
 C_d(w;f)=\Theta_U(Z\rho(w)f).
\]
At each place evaluate the variables dual to the same rational
isotropic space. In this chart a finite Bruhat--Schwartz vector
remains locally constant and compactly supported after evaluation.
On a pure tensor the real and finite evaluations separate with the
fixed scalar. For the paired arrows use the real adapted vacuum
that defines the finite map and assign its fixed value to that map.
Other real inputs give one retained real vector, independent of the
finite input. The actual \(w\) is in rational coordinates, so the
finite shift keeps the original frame and the factor
\(\alpha_{\rm W}^{-1}\).

For \(g\) stabilizing \(K\), let \(a=g|_K\) in the frame of \(K\)
and \(g_0\) be its induced action on \(K^\perp/K\). Then
\begin{equation}
\label{eq:weighted-seesaw-normalized-zero-term}
 Z\omega(g)=\upsilon(\det a)^{-1}|\det a|_E^{1/2}\,
                 \omega_U(g_0)Z .
\end{equation}
To calculate the scalar, first use the covariance of the
Heisenberg representation. In the mixed \(x\) coordinate,
invariance under all \(K(\mathbb A_E)\)-modulations characterizes
the distributions that factor through \(F(0)\). The characters
separate every nonzero \(x\). At a finite place
Lemma~\ref{lem:finite-modulation-support} applies to \(\lambda(x)=x\)
with the perfect pairing between \(K\) and \(L\).
At a real place the modulation factors minus one vanish to first order
in all position directions and rule out derivatives of evaluation.
The covariance with the retained Heisenberg
translations then determines the operator on \(F(0)\) up to
scalar, by irreducibility of the retained oscillator for the
Heisenberg group. This argument also works for the continuous
Schwartz operators, since their kernels commuting with modulation
and translation are scalar multiples of the diagonal kernel.

The scalar on the unipotent radical of the stabilizer of \(K\)
is a continuous character. At each place the dilation acting
by \(t\) on \(K\), by the identity on \(U\) and by \(t^{-1}\)
on \(L\) contracts the radical as \(t\) tends to zero in the base
field. Conjugation preserves the character, so continuity makes it trivial.
Elements supported at finitely many places are dense in the
adelic radical, giving the same conclusion globally.
The Levi action on the retained factor is \(\omega_U(g_0)\):
the orthogonal sum has tensor vacuum and the normalized vacuum
coefficients multiply. It remains to calculate the scalar for
\(g_a=\operatorname{diag}(a^{-*},1,a)\) on \(L,U,K\).
Covariance with translation along \(L\) sends \(F(x)\) to
\(c(a)F(a^*x)\). Unitarity in the mixed \(L^2\) measure gives
\(|c(a)|=|\det a|_E^{1/2}\).

For the phase use the adapted vacuum defined by the finite lattice action. In the
adapted real frame the hyperbolic mixed vacuum is a positive
Gaussian up to a constant, by the unitary Fourier transform of
the Gaussian. In the adapted finite frame it is constant on the
integral lattice and zero off it. Indeed the integral \(K\)-moves
force self-dual lattice support by modulation, and the integral
\(L\)-moves force constancy there by translation. The integral
hyperbolic frame and the conductor in these coordinates are those
of the standard vacuum, including at the places over two.
Consequently the vacuum matrix coefficient of \(g_a\) is
\(c(a)\) times a strictly positive real number: it pairs this
nonnegative profile with its \(a^*\)-dilate, whose support meets
it in a neighborhood of zero.

Let \(k\) be the fixed adapted move from the standard vacuum
frame. By unitarity, the coefficient of the adapted vacuum at
\(g_a\) is the standard vacuum coefficient at \(k^{-1}g_a k\),
namely \(\overline{\Delta(k^{-1}g_a k)}^{-1}\) in the Hermitian
form linear in its second argument. Its finite factor is given
by Lemma~\ref{lem:finite-vacuum-overlap}. In the following block
calculation \(\Delta\) is computed in this standard frame.
At a real place the negative block of the transformed \(g_a\) is
\((a^{-*}+a)/2=a^{-*}(I+a^*a)/2\), and \(\Delta_\infty\)
is its conjugate determinant. Its phase is therefore
\(\upsilon_\infty(\det a)^{-1}\). At the finite places, write
\(D_f(A)=\chi_f(\det u_A)\), where the columns of \(u_A\)
span \(\widehat{\mathcal O}_E^p\cap A^{-1}\widehat{\mathcal O}_E^p\)
and \(\chi_f=\upsilon_f|\cdot|_E^{-1/2}\). This is independent of
the integral basis since \(\chi_f\) is unramified. The identity
\(A(\widehat{\mathcal O}_E^p\cap A^{-1}\widehat{\mathcal O}_E^p)
=\widehat{\mathcal O}_E^p\cap A\widehat{\mathcal O}_E^p\)
gives \(D_f(A^{-1})=\chi_f(\det A)D_f(A)\).
Smith factors show \(D_f(A^*)=\overline{D_f(A)}\), using
\(\chi_f(\bar d)=\overline{\chi_f(d)}\).
The integral hyperbolic frame therefore gives
\[
 \Delta_f(g_a)=D_f(a^{-*})D_f(a)
             =\chi_f(\overline{\det a})\,|D_f(a)|^2 .
\]
Thus \(\Delta(g_a)\upsilon(\det a)>0\). Together with the modulus
above this gives \eqref{eq:weighted-seesaw-normalized-zero-term}.

For rational \(\gamma\in B_j(E^+)\) and \(\delta\) preserving the
filtration defined by the target weights,
\(C_d(w;\omega(\gamma,\delta)f)\) is the coefficient at
\(\delta^{-1}w\gamma\). In the mean in
\eqref{eq:weighted-mixed-Fourier-proof} this follows by rational
invariance of \(\Theta\) and change of variables on \([K]\).
For adelic moves raising the respective grades strictly, the action
on \(M\) is the identity modulo a degree-raising operator. Its
action on \(K\) has determinant one and its retained action is the
identity. Hence the same substitution follows by
\eqref{eq:weighted-seesaw-normalized-zero-term}; the determinant
characters of the arrow are one on these unipotents.
When a move changes \(w\) to \(w+q\) with \(q\in K(\mathbb A_E)\),
the Heisenberg law and \(\rho(q)\)-invariance of \(Z\) give
\(C_d(w+q;f)=\beta(w,w+q)C_d(w;f)\). In particular the source
degree-two test changes the integrand by
\(\beta(Tu,T)/\beta(wu,w)\). On the target the shift
\(v'^{-1}T-T\) is strictly positive when \(v'-1\) raises grades
by two. The same rule gives
\(\beta(T,v'^{-1}T)=\psi((j_{\rm Weil}/2)\operatorname{tr}
(TT^\dagger v'))\). Thus the retained \(T\)-coefficient has the
required next genericity, using the original common constant \(c\).

\paragraph{The real types of the fixed lower-chain tests.}
\teamanchor{proof.weighted-seesaw-signed-types}%
At a real place put \(R_j=r+jt\) and \(\epsilon_j=j\bmod 2\).
In doubled Harish--Chandra parameters the entries on \(Y_j\)
are the following entries minus \(\epsilon_j\):
\[
 \begin{array}{ll}
 k-2-2i & (0\le i<k-1),\\
 2h_2-2w_{a+1} & (0\le a<m),\\
 t-1-2w_\ell-2b & (1\le\ell\le j,\ 0\le b<t).
 \end{array}
\]
Only the middle list can have negative signs. Its sign at \(a\)
is \((-1)^{a+\min(a,j)}\). Write \(w=w_{j+1}\) and put
\(\gamma=\lfloor R_j/2\rfloor-w\),
\(\gamma'=\lfloor R_{j+1}/2\rfloor-w\).
These are the two actual real weights of the rank-twisted
character, since \(\vartheta\) has real weight zero.
The Fock rows are on \(Y_{j+1}\) and the columns are the
conjugate side on \(Y_j\). Their determinant exponents are
\(\gamma\) and \(R_{j+1}-\gamma'\).
Consequently, for the actual doubled parameters \(l_j,l_{j+1}\),
the centered row and column entries are
\[
 l_{j+1}-2\gamma+R_j,\qquad -l_j+2\gamma'-R_{j+1}.
\]
Since \(r,t\) are odd, \(R_j\bmod2=\epsilon_{j+1}\) and
\(R_{j+1}\bmod2=\epsilon_j\). The centers of the common
entries are therefore \(x\) and \(-x\), with \(x\) the
unshifted doubled entry plus \(2w\). Every \(x\) in the first
and the old added lists is \(>t\) and keeps its sign. The stem
centers are \(2h_2+2(j-a)h\), with \(h=2h_2\).
They are \(>t\) for \(a\le j\) and \(<-t\) for \(a\ge j+1\).
Exactly the latter signs reverse. The new block has positive
sign and centers \(t-1-2b\), all of absolute value \(<t\).
This proves the signed correspondence in the paired Fock
vacuum, including the final definite row.

The parameter is regular at both nodes, since the same-sign
strings have distinct entries two apart and the centers of
different lists are disjoint. For opposite signs the doubled
stem-to-stem gap is at least \(2h\). A negative stem index
has \(a\ge j+1\), so its distance from any old added-block
center is at least \(3h\), before subtracting \(t-1\).
The distance from the compact first list is larger still.
On the target, the new positive string is at a distance of at least
\(3h-(t-1)>2h\) in doubled units from any negative stem entry, since
the closest possible negative stem has \(a=j+2\).
Thus the opposite-sign gap of the undoubled parameter is at
least \(h\). The datum has \(100m\le k\le r\) and \(t=5r\),
so \(R_j+R_{j+1}<r^2\). With \(h=2r^8\) the required
gap \(500(R_j+R_{j+1})^3\) follows.

For a common row with center \(x_i\) and sign \(a_i\), its corresponding
column has sign \(a'_i=a_i\operatorname{sgn}(x_i)\).
For any row \(i\), subtract its vacuum weight from its lowest
compact weight, and call the result \(d_i\). The formula
\(\Lambda=\lambda+\rho_{\rm n}-\rho_{\rm c}\) gives
\[
 2d_i=x_i+\sum_u a_i a_u\operatorname{sgn}(x_u-x_i)
                     -\sum_v a_i a'_v .
\]
The row sum includes the \(t\) new entries; the column sum is
over the old entries. For a new row numbered \(b\) in the added
string, the matched terms cancel, and the remaining sum is
\(2b-t+1\). Thus its relative weight is zero.
For a common row add its formula to the column formula for
its mate. The two center terms cancel. A second matched pair
with centers of the same sign gives zero in the two sums.
For opposite signs, \(\operatorname{sgn}(x_u-x_i)
=\operatorname{sgn}(x_u)\), and the sign reversal gives zero
again. The new rows have centers between the old positive and
negative centers, so their contribution also cancels. Hence the
two relative weights are negatives of each other. The sign of
\(d_i\) on a common row is the sign of \(x_i\), since the sum
of the two ranks bounds the correction and \(|x_i|\) exceeds
that sum in the actual datum.

For each pair of row and column signs and each height \(q\ge0\)
form the minor on the matched pairs of that signature with
\(|d_i|>q\). Multiply the nonempty minors. For either sign of
\(d_i\) the rows chosen are an initial segment in the compact
order appropriate to that variable sign, and so are the paired
columns in the swapped order. Indeed the vacuum-subtracted
weights are monotone among rows of the same sign in the
Harish--Chandra order. For neighboring such rows this follows
from the displayed formula: their highest-weight difference
is at least half their doubled gap minus one. Rows with the
other variable sign are outside the initial segment. The
compact raising differential operators therefore give
determinants with a repeated row or column. The diagonal
weights count the occurrences with their variable signs and
give the desired lowest compact weights. Each row and each
column uses variables of only one sign, so all cross-sign
Laplacians kill the product. It is nonzero on the matrix
with the matching entries one and all other entries zero.
Normalize it there by its value. Howe's multiplicity-one decomposition
of the joint harmonics identifies the pair by the two weights just computed
\cite[Theorem~2.2(1), as stated by Paul]{p2paul-real-theta}.

\paragraph{Rapid decay and the real line in the two theta integrals.}
\teamanchor{proof.weighted-seesaw-rapid-test}%
At a real place \(\tau\), compare the
\hyperlink{proof.weighted-oscillator-sign}{fixed cocycle} with Ichino's
tensor model \cite[arXiv v2, \S\S2.1--2.2 and \S4.1]{p2ichino-real-theta}.
Use his first-variable-linear forms with target matrix \(J_V\), skew
source matrix \(iJ_W\), and real character \(u\mapsto\exp(-2\pi iu)\).
For \(X=c_\tau^{-1/2}v w^{\mathsf t}\) and
\(Y=c_\tau^{-1/2}v' w'^{\mathsf t}\) the tensor form is
\[
 \operatorname{Tr}_{\mathbf C/\mathbf R}
   \bigl((v'^*J_Vv)(i w'^*J_Ww)\bigr)
 =\operatorname{Tr}_{\mathbf C/\mathbf R}
   \bigl(\tau(j_{\rm Weil})\operatorname{tr}(Y^\dagger X)\bigr).
\]
The real character on half this form gives the fixed cocycle. The natural
tensor action sends \(X\) to \(hXg^{\mathsf t}\), so the source change
\(g\mapsto(g^{-1})^{\mathsf t}\) gives the Hom action \(X\mapsto hXg^{-1}\).
Remove the two determinant twists from the covered oscillator.
In the convention with the
source acting by the right inverse, the source column
vacuum after removing its determinant center is
\(-a'_i(p'-q')/2\), where \((p',q')\) is the target
signature. Passing to the source action by the inverse
transpose negates the torus weights and preserves the
Hermitian sign spaces. The source vacuum then has
weights \(a'_i(p'-q')/2\) and the target vacuum has weights
\(a_i(p-q)/2\) for source signature \((p,q)\), precisely
Paul's covers on the two signed groups. The determinant
centers removed on those two sides are
\(\gamma'-R_{j+1}/2\) and \(\gamma-R_j/2\).
Thus the smaller genuine parameter is \((x_i/2)\) with
the source signs, and the larger one has these entries with
the target signs and the positive string of length \(t\).
Both are integral on the genuine covers, whose ranks have
opposite parities. The source action by the inverse transpose
also accounts for the dual in the bilinear integral. In the
determinant-twisted left-action splitting put
\(\chi_V(z)=(z/|z|)^{2\gamma'-R_{j+1}}\) and
\(\chi_W(z)=(z/|z|)^{2\gamma-R_j}\).
Their restrictions to \(\mathbb R^\times\) have the required parities.
Ichino's left-action splitting uses \((\chi_V,\chi_W)\); the same
representation in the right-action convention uses
\((\chi_W,\chi_V^{-1})\) under the source change above
\cite[arXiv v2, Lemma~7.10 and its proof, p.~30]{p2ichino-real-theta}.
The local comparison uses the archimedean part of the original
global kernel and its fixed finite vector.

\begin{lemma}[First occurrence with an inserted string]
\label{lem:weighted-real-string-occurrence}
\teamanchor{proof.weighted-real-string-occurrence}%
Use the real tensor convention and determinant centers above.
Let \(\pi\) be a discrete series of rank \(n\) in the fixed
split realization of the genuine cover, and suppose that each
Harish--Chandra entry after removal of its determinant
center has absolute value greater than \((e+1)/2\), with \(e\ge2\).
Count the positive and negative entries in the positive-sign
block by \(a_+,a_-\), and those in the negative-sign block by
\(b_+,b_-\). Put \(r_0=a_++b_-\) and \(s_0=a_-+b_+\).
The lift to signature \((r_0+e,s_0)\) is the discrete series
whose parameter reverses the labels of the negative entries and
inserts \((e-1)/2,(e-3)/2,\ldots,-(e-1)/2\) in the positive
block. With the splitting exponents held fixed in the two Witt
towers, this lift and its reverse are both at first occurrence.
\end{lemma}

\begin{proof}
Paul's formula \cite[Theorem~2.7(b), p.~641]{p2paul-real-theta}
gives the stated parameter on the genuine cover. In the
reverse direction the string is maximal because the two
adjacent values are absent. Paul's deletion rule
\cite[Proposition~3.4(ii), pp.~644--645]{p2paul-real-theta}
therefore gives the smaller parameter at first occurrence.
For forward occurrence, if \(s_0>0\) the preceding Witt member
has signature \((r_0+e-1,s_0-1)\) and rank \(n+e-2\ge n\).
In Ichino's left-action splitting the centered parameter is the
one used in the sign counts. His numerical consequence of
Atobe's criterion \cite[arXiv v2, Corollary~6.4,
pp.~21--22]{p2ichino-real-theta} requires \(s\ge s_0\) for a
nonzero lift from this discrete series to a signature \((r,s)\)
of rank at least \(n\). Thus the preceding member has zero
lift. Kudla's persistence in the fixed Witt tower
\cite[p.~637, before Definition~1.1]{p2paul-real-theta}
excludes every earlier member. If \(s_0=0\) the target is
already the bottom member.
\end{proof}

The signed parameters of the lower-chain tests meet
Lemma~\ref{lem:weighted-real-string-occurrence} with \(e=t=5r\):
before halving the common entries have magnitudes at least
\(2w-k+2\) in the first list, \(2h_2\) among the stems, and
\(2h-(t-1)\) among the old added blocks. All exceed \(t+1\).
The displayed reversal and string give exactly the sign counts
and larger parameter. The zero-term
determinant calculation below preserves the splitting exponents
when a hyperbolic plane is removed. In the transposed kernel
the conjugate target input pairs with the larger representation
on the oscillator side and the output belongs to the conjugate
of the smaller one. Interchanging the target signature gives
the contragredient pair by
\cite[Proposition~2.9, p.~642]{p2paul-real-theta}.

The input at each arrow is a bounded automorphic vector fixed by
the rank-one real discrete-series kernel. At fixed level it is
in \(L^2\). Formal-degree orthogonality puts it on the lowest
compact line of copies of the prescribed discrete series, and
its real translates generate those copies. A compactly
supported smooth kernel acts
as the identity on this line: average a sufficiently small
smooth bump on the two sides against its rank-one compact
idempotent and normalize the nonzero resulting coefficient.
Thus the input is smooth.
\teamanchor{proof.shared-discrete-series-constant-term}%
At each indefinite factor the
restriction of its discrete series to \(SU(p,q)\) is
irreducible and square integrable: the compact central circle
acts by a scalar, and the finite central cover transfers
square integrability. Its compact-finite coefficients are
center eigenfunctions and lie in the Harish--Chandra Schwartz space
\cite[\S33, Corollary~1 of Lemma~65, pp.~77--78]{period-harish-chandra-discrete}.
Wallach's constant-term theorem for center-finite Schwartz functions
\cite[\S7.2.2, pp.~233--234]{period-wallach-reductive}
gives vanishing along all proper real parabolics, including after
left and right translation. At the identity the normalized constant
term is the integral over the unipotent radical. These radicals are
the same in \(SU(p,q)\) and \(U(p,q)\).

For the designated lowest-line reproducer at an indefinite
real factor of rank \(R\), the opposite-sign gap proved above
permits \(c=8R^2+1\) in \eqref{eq:weighted-bessel-tail-global}.
Take \(j\) to be the identity on this group and \(g_0=1\) in
\eqref{eq:weighted-bessel-tail-subgroup}. The bound there integrates
\((2/\|g\|)^c\) and gives an \(L^1\) coefficient in the chosen
Haar measure. At a compact factor its measure is finite.
Take the automorphic constant term of the convolution
reproducing the input. Boundedness, \(L^1\) of the kernel,
and compactness of the adelic unipotent quotient justify
interchanging the integrations. At the chosen automorphic
point the constant term is left invariant in the real
convolution variable by the conjugated real radical.
Disintegration along this radical makes the inner integral
of the real kernel zero by the local result. Thus the input
is cuspidal. On each finite-level component the input is smooth,
center finite and of uniform moderate growth by its discrete-series
realization and integrable reproducer. Miller--Schmid's decay theorem
gives rapid decay on Siegel sets, bounded by smooth-vector seminorms
\cite[arXiv v1, Theorems~2.23--2.24]{p2miller-schmid-decay}.

\paragraph{Theta growth in representative norms.}
\teamanchor{proof.weighted-theta-seminorm}%
In a fixed rational Schr\"odinger polarization let \(D_i\) be the
infinitesimal Heisenberg operators in the real position and momentum
directions. They act by scalar multiples of coordinate multiplication
and differentiation. Use the seminorm
\[
 p_s(\phi)^2=\sum_{k=0}^s\sum_{i_1,\ldots,i_k}
                 \|D_{i_1}\cdots D_{i_k}\phi\|_2^2,
\]
including the empty word. For a finite family of finite Schwartz
vectors the supports cut out finitely many cosets of a common full
lattice in the real polarization. The sums of the absolute values of
their theta terms are bounded by a constant times
\(\sup_x(1+\|x\|)^N|\phi(x)|\) for an integer \(N\) greater than the
real dimension. The weighted sum of reciprocal powers converges on
each coset. The weights are bounded by a sum of \(|x^\alpha|\) with
\(|\alpha|\le N\). Sobolev embedding on each \(x^\alpha\phi(x)\) then
bounds the supremum by \(C p_s(\phi)\) for some \(s\).

If \(S\) is the real symplectic action, Heisenberg covariance gives
\(\omega(S)^{-1}D_v\omega(S)=D_{S^{-1}v}\) for a direction \(v\).
Expanding the ordered words and using the unitarity of \(\omega(S)\)
bounds \(p_s(\omega(S)\phi)\) by
\(C_s\max(1,\|S^{-1}\|)^s p_s(\phi)\).
The symplectic action and its inverse use left and right matrix
multiplication on the Hom space. Take \(\|g_\infty\|,\|h_\infty\|\ge1\)
to dominate the defining matrix norms and their inverses. Whenever
the finite translates of \(f_f\) range over a fixed finite family,
we obtain
\[
 |\Theta(\omega(g,h)(\phi\otimes f_f))|
     \le C\,p_s(\phi)(\|g_\infty\|\|h_\infty\|)^A .
\]
Here \(s,A,C\) depend on the fixed spaces and coordinates and the
finite family. Real right differentiation replaces \(\phi\) by the
corresponding Schwartz oscillator derivative with the same \(p_s,A\).
In the lift, integrate over a finite union of source Siegel sets
at the fixed finite representatives. Rapid decay of the input in
the source matrix norm permits differentiation under the integral
and gives uniform moderate growth in the target matrix norm.
The defining representations, their duals and a trivial summand
give the norms in the form used by Miller--Schmid
\cite[arXiv v1, (2.9)--(2.10)]{p2miller-schmid-decay}.
Rational invariance comes from the theta sum, and an open compact
stabilizer of the finite vector on the output side gives its level.
Write \(\mathcal T(\phi,z)\) for the bilinear theta integral and
\(R\) for right translation. Right Haar measure and the commuting
actions give
\[
 \mathcal T(\omega(a,1)\phi,R(a)z)=\mathcal T(\phi,z),
 \qquad
 \mathcal T(\omega(1,b)\phi,z)=R(b)\mathcal T(\phi,z).
\]
Fix a target point and the other local vectors in a cuspidal
constituent of the input. Varying the oscillator vector and
the source vector at one real place gives a continuous
bilinear pairing invariant under simultaneous source
translation: moving a right source translation off the
oscillator gives its inverse on the form. The smooth-vector
seminorm bound in the cuspidal decay theorem supplies continuity
in the source vector, and the displayed bound supplies continuity
in the Schwartz vector. In its polynomial
and compact-finite vectors a nonzero pairing would give a
surjection onto the contragredient source module, by
irreducibility. The polynomial vectors are dense in the
Schwartz realization, so the same vanishing criterion
applies to the restricted Schwartz vector in the constant
term. The real occurrence calculation makes these pairings vanish
for smaller Witt-tower members. For a Hermitian and a
skew-Hermitian space with compatible splitting characters,
Wu's formula expresses the constant term along the parabolic
of an isotropic \(u\)-plane as the lower lift on the restricted
Schwartz vector, with the determinant character and modulus
on the general linear block. It applies to a cuspidal source
in both orientations
\cite[arXiv v1, \S2.2 and Proposition~3.1, (3.2)--(3.4)]{p2wu-unitary-tower}.
Multiplication by \(j_{\rm Weil}\) gives the skew-Hermitian
factor, and the preceding calculation gives cuspidality. When
the target is lowered by \(2u\) dimensions, the isotropic map
block consists of the maps into its removed \(u\)-plane. The
input element \(g\) acts there with determinant
\((\det g)^{-u}\) by precomposition. The zero-term law
\eqref{eq:weighted-seesaw-normalized-zero-term} therefore
changes the exponent in the inverse input character from
\(\gamma'\) to \(\gamma'-u\). The genuine center
\(\gamma'-R_{j+1}/2\) is preserved when \(R_{j+1}\)
decreases by \(2u\). In the swapped arrow lower the original
source by \(2u\). On the removed isotropic map block the
input \(h\) has determinant \((\det h)^u\) by postcomposition.
This changes \(\gamma\) to \(\gamma-u\), preserving
\(\gamma-R_j/2\). All these determinants have adelic norm
one, and the base character \(\mu_{j+1}^0\vartheta^{j+1}\)
is unchanged, giving the required splitting in both orientations.
The lower vanishing gives zero proper constant terms in
each direction. In rational split rank zero the reduced
representatives form a compact set. In positive split rank use
the growth reduction of Miller--Schmid
\cite[arXiv v1, \S5 after (5.11)]{p2miller-schmid-decay}
on the smooth uniformly moderate function. On a
Siegel set choose a maximal-parabolic radical for a largest split
simple-root coordinate. The zero mean bounds the function on each compact
unipotent quotient by a sum of its unipotent derivatives.
Moving those derivatives to the right gives factors
\(e^{-\alpha(\log a)}\), with each root \(\alpha\) in that
radical bounded below by the chosen simple-root coordinate up
to a constant. Right derivatives have the same zero means and
the same growth exponent. The split center is trivial, so on
the Siegel set the matrix norm is bounded by a fixed power of
the largest split simple-root exponential. Iteration gives any
negative power of this norm. This proves rapid decay and puts the
lift in the cuspidal \(L^2\)-space before identifying its
infinitesimal character there.

On the cuspidal target take an irreducible constituent of the
lift. Pair the theta integral against this constituent, fixing the
vectors at all other places. The pairing is continuous in the local
oscillator and the two local smooth vectors by the same Schwartz
estimate and the input and output cuspidal seminorm bounds.
On polynomial oscillator vectors the source and target compact
equivariance put the pairing in the compact-finite parts of the
two distribution duals. These are the usual Harish--Chandra
contragredients by admissibility. With the conjugation on the
output test this gives a nonzero quotient onto the tensor of
the contragredient source and the output representation. Howe duality
\cite[Theorems~1 and~2.1]{p2flip-howe-real} pairs the irreducible admissible quotients
of the two metaplectic preimages occurring in the oscillator
via the maximal isotypic quotient, with at most one partner.
Pulling back the splitting characters to the covers identifies the
two actual quotients with the pair calculated from the signed parameters.
The actual joint highest polynomial restricts the output to the
highest line of the multiplicity-one lowest compact type by
compact equivariance. In the transpose it is the conjugate
line of the smaller representation, with the reversed compact
positive order. The formal-degree matrix coefficient of the
specified unit vector in that line, in the original Haar
measure, fixes the line exactly by Schur orthogonality.
The calculation applies by linearity to each finite-level cuspidal
input of the prescribed type, with the fixed finite inclusion vector.

\paragraph{Absolute sums in the orbit integrals.}
\teamanchor{proof.weighted-seesaw-absolute-orbits}%
Let \(z\) be the rapid automorphic test of the conjugate target
type. First take \(d=0\). The full absolute sum of mixed terms
is invariant by reindexing under the rational target group, and
under simultaneous rational source substitution with the labels.
Choose a compact set of representatives for the source Bessel
quotient, which is compact because its core is definite and its
unipotent fibers have compact rational quotients. Keep \(u_j\)
fixed. At the finite places use the finitely many adelic class
representatives of the target at a common level of the finite
datum and \(z\). The finite translates on the compact source
representatives take finitely many values. Hence one finite open
compact subgroup and one torus lattice suffice in the bound
following \eqref{eq:weighted-mixed-Fourier-proof}.

For the real bound choose reduced target representatives at
those finite points. Torus derivatives apply finitely many
Heisenberg operators to the moved real vector. Conjugation by
the Heisenberg translations in the compact torus representatives
adds bounded scalars to those operators. Hence the
\hyperlink{proof.weighted-theta-seminorm}{theta seminorm estimate}
with a larger \(s\) bounds the derivatives by a power of the target
matrix norm, since the source representatives range over a compact
set. The Fourier bound following \eqref{eq:weighted-mixed-Fourier-proof}
then bounds the absolute sum by \(C\|h_\infty\|^A\), with constants
for the fixed datum, test and outer point.
Since \(z\) is rapid and the target quotient has finite volume,
the full absolute sum multiplied by \(|P_j(ru_j)z(h)|\) is
integrable in the two original quotient measures. The same
seminorm bound on compact sets of \(h\) works in either grading
and is locally uniform in the outer point.

Use Tonelli on this absolute sum, with counting measure on the
rational orbit labels. If \(\Gamma\) is the source rational group
and \(S_\xi\) the stabilizer of a label, summing
\(k_{\gamma\xi}(r)=k_\xi(\gamma^{-1}r)\) on
\(\Gamma/S_\xi\) then integrating over \(\Gamma\backslash B_j\)
is integration of \(k_\xi\) on \(S_\xi\backslash B_j\).
This is the quotient integration formula with the same Haar and
counting measures on the two discrete subgroups. For a nontrivial
character test \(k_\xi(ur)=c_uk_\xi(r)\), integrate next through
the closed subgroup of left translations acting on the function
by unit scalars. It contains \(S_\xi\) and \(u\), and is closed
by continuity and evaluation at a point where the function is
nonzero. On each fiber right multiplication by \(u\) is defined
and scales Haar by a positive factor. It also gives the unit
scalar \(c_u\), so the fiber integral vanishes if \(c_u\ne1\).

For the target chart unfold the original \(d=0\) translates first.
The absolute integral of their sum over the target rational
quotient bounds the integral of the absolute chart sum over
\(B_{j+1}(E^+)\backslash G_{j+1}(\mathbb A_{E^+})\).
At each fixed target point use
\eqref{eq:weighted-mixed-agreement-mean} and the locally absolute
actual grading to reduce the chart to \(T\). This proves absolute
integrability of the surviving period on the larger quotient
with its quotient measure. For \(2\to1\), the same bound with
trivial target grading applies to the single-column norm test.

To determine the surviving labels, take \(v\) of strictly positive
source grades and \(x\)
such that \((x,v)=0\), use the Eichler matrix
\[
 u=1+v x^\dagger-x v^\dagger-\tfrac12(x,x)v v^\dagger .
\]
This is \(1+D+D^2/2\) for \(D=v x^\dagger-x v^\dagger\),
with \(D^\dagger=-D\) and \(D^3=0\). In the tests below its
nonconstant terms raise grades by at least two, and
\(w(u-1)\) is strictly positive in the indicated model. When
\((x,x)\ne0\) in these tests, \(Tv\) and \(wv\) are isotropic
(the zero vector is allowed). Thus the last term makes zero
contribution to the two traces. The phase comparison, with
\(x\) multiplied by arbitrary adelic scalars, gives
\[
                      (wx,wv)=(Tx,Tv).
\]
Indeed the two remaining rank-one traces are conjugates with
opposite signs, and multiplication by \(j_{\rm Weil}\) and
varying the scalar tests the difference by the nondegenerate
adelic additive pairing.

For weights \(d=0\), first take \(v,x\) in the strictly positive
source space \(Y_{>0}\). Their adjoints are supported on the
negative columns, so all the degree conditions hold. This gives
equality of the two Gram forms on \(Y_{>0}\). To prove
injectivity there, if \(wv=0\) for a nonzero \(v\in Y_{>0}\),
choose its lowest nonzero grade \(a\) and take \(x\) to be dual
to the successor of the string vector of grade \(a\).
Thus \(x\) has grade \(2-a\), and the terms of \(u-1\) raise
grades by at least two. The term involving \(wx\) lies on
negative columns and the terms involving \(wv\) vanish. If
\(x\) has grade zero then \(Tv\) has strictly positive grades.
The comparison gives \((x,Av)=0\), whereas the coefficient of
the successor of the lowest entry of \(v\) in \(Av\) is
nonzero. Now rational Witt extension applies to the isometric
embeddings of \(Y_{>0}\) given by \(w\) and \(T\), including
its possibly degenerate Gram form. A rational target unitary
move therefore makes the entire restriction to \(Y_{>0}\)
agree with \(T\).

For the passage to the actual weights, keep a coarser chart of
labels: require equality with \(T\) only on entries whose
source grade \(a>0\) is strictly larger than the target grade.
The chart is stable under the rational source \(B_j(F)\).
Its translates by \(G_{j+1}(F)\) cover all labels not deleted
in the weights-zero model. Two translates intersect only when
their quotient belongs to \(B_{j+1}(F)\). To see this, for
each nonnegative target string vector \(f_i\) of grade \(b\),
take the source vector \(e_i\) of grade \(b+1\). Its image in
the chart is \(t_i f_i\) modulo grades \(>b\). Descending through
these \(b\), a rational target move carrying one chart label to
another must fix \(f_i\) modulo grades \(>b\). These are the
defining conditions of \(B_{j+1}\), and they also imply that
every element of \(B_{j+1}\) preserves the chart. Thus one
unfolds the chart translates to \(B_{j+1}(F)\backslash
G_{j+1}(\mathbb A_F)\). The sum on this chart agrees in the two models by
\eqref{eq:weighted-mixed-agreement-mean}, applied to these prescribed
entries.

In the actual weights, the remaining entries to compare have
target grade \(b<0\) and source grade \(b<a\le0\). Work in
increasing \(b\). For a source basis vector \(x\) of grade \(a\),
\(wx\) has no grades below \(b\) by induction and the degree of
\(T\). Let \(v=e_i\) be the source vector of grade \(1-b\)
mapping to \(t_i f_i\), where \(f_i\) is the target vector
dual to the row of grade \(b\). In the chart, \(wv\) is
\(t_i f_i\) plus terms of grades \(>-b\). In the Eichler
test the term \(wv x^\dagger\) has degree at least \(a-b\),
and \(wx v^\dagger\) has degree at least one. The correction
term also has positive degree. Both \(Tv,wv\) have positive
grades. The identity \((wx,wv)=(Tx,Tv)\) now reads off
the coefficient in the specified row of grade \(b\), because
all higher grades in \(wv\) pair with grades below \(b\).
This proves \(w-T\) has no negative degree entries, and hence
only the class \(T\) contributes in the actual model.
The source Bessel group preserves that rational class, since
it fixes the half-string modulo higher grades and the
nonconstant core block is killed by \(T\).

The surviving integral defines \(P_{j+1}\). Compactness of the
rational source Bessel quotient and the local seminorm bound
give continuity in the outer variables. The rational target Bessel group
fixes the frequency class, and the \(TT^\dagger\) phase computed above gives
the prescribed character on its unipotent group. This yields the
period formula \eqref{eq:weighted-seesaw-step} in the original
quotient measures.

\paragraph{The paired tensor at the outer points.}
For \(y=(y_0,\ldots,y_{m-1},1)\), translate the finite inclusion datum
of arrow \(j\) by \((y_j,y_{j+1})\). For each pair of edges \(2i,2i+1\),
\(0\le i<m/2\), let \(E_{i,\vartheta}(y)\) be the paired zero term
in \(\operatorname{Hom}(Y_{2i+1},Y_{2i}^{-}\oplus Y_{2i+2})\)
at the two translated string maps. Put
\(E_\vartheta(y)=\bigotimes_{i<m/2}E_{i,\vartheta}(y)\).

\subsection{Primitive frames in the finite lattices}
\teamanchor{proof.primitive-frame-densities}%
\teamanchor{proof.primitive-hermitian-frame-orbit}%
Let \(A\) be the integer ring of the unramified quadratic
extension of a nonarchimedean local field, or the split
quadratic algebra of integer rings, with conjugation. In a
self-dual Hermitian \(A\)-lattice \((P,h)\), the columns of a
primitive frame are independent in each residue factor and
extend to a basis over each local ring. Thus their span is
a direct summand, and equal Gram matrices give an isometry
of the two summands.

The ring \(A\) is semiperfect, being local or a product of
two local rings. Choose \(c\in A\) with \(c+\bar c=1\).
In the unramified case lift a trace-one residue element
and divide by its unit trace. In the split case take
\(c=(1,0)\). For the unitary ring with \(u=1\) and form parameter
\(\Lambda=\{a\in A:\bar a=-a\}\), the sesquilinear form
\(\beta=ch\) has associated Hermitian form \(h_\beta=h\).
The isometry of the summands preserves \(\beta\) and hence
its quadratic class in First's convention. Since \(h\) is unimodular,
First's Witt extension theorem \cite[\S2.1 and Corollary~4.9]{period-first-witt}
extends it to an isometry of \((P,[\beta])\), hence of \(h\).
This uses ambient unimodularity and trace one, so it covers singular
frame Grams and dyadic places.

\paragraph{The integral orbit of the initial half-string.}
\teamanchor{proof.weighted-adapted-line-orbits}%
For the string basis \(e_i\), \(0\le i<s\), put \(i^\vee=s-1-i\).
An adapted basis \(b\) is block upper triangular
for the order which gives the core index \(2s\) and \(e_i\) the
index \(4i+1\). Its columns span \(x_Fy\widehat{\mathcal O}_E^n\),
where \(x_F\) is the finite frame and \(y\) the stage point.
These bases exist at every finite place by triangular elimination
over its valuation ring along this ordered flag, and the choices
are integral frames at almost every place. Denote the string
diagonal by \(\beta_i\). For \(i\le i^\vee\) the column \(b_i\)
equals \(\beta_i e_i\) modulo earlier string vectors, with no core
entry. For \(i,j\) in this first half,
\[
       (b_i,b_j)=\overline{\beta_i}\,\beta_j(e_i,e_j).
\]
Indeed \(i+j\le s-1\), and an earlier vector cannot pair with the
other index or an earlier one, by the anti-diagonal string Gram
matrix. Its only possibly nonzero entry on these columns is the
norm at the middle vector in an odd string.

Suppose \(y,y'\) give equal valuations of \(\beta_i,\beta'_i\) at
every finite place for \(i\le i^\vee\). Multiplying the corresponding
columns of \(b'\) by the units \(\beta_i/\beta'_i\) makes these
diagonals equal. In the two integral orthonormal models the frames
\[
  B_i=(x_Fy)^{-1}b_i,\qquad B'_i=(x_Fy')^{-1}b'_i
                    \quad(i\le i^\vee)
\]
are primitive, being part of invertible integral matrices, and
have equal Gram matrices by the displayed identity. The finite
quadratic algebras are
\hyperlink{proof.weighted-datum-characters}{split or unramified}. The
\hyperlink{proof.primitive-hermitian-frame-orbit}{integral orbit of primitive frames}
therefore gives at each finite place a unitary lattice isometry
carrying every \(B_i\) to \(B'_i\), including the odd middle column.
Their product gives \(k\in K_j^0\).

The rational-coordinate matrix \(x_Fy'k(x_Fy)^{-1}\) now carries
\(b_i\) to \(b'_i\). Its action on \(e_i\) is the identity modulo
the span of the earlier \(e_t\), by induction up the half-string.
These are the defining conditions of \(B_j\); they include the
middle vector. Thus \(y'ky^{-1}\) belongs to \(B_j(\mathbb A_{F,f})\).

\subsection{The definite coefficients and the paired edges}
\teamanchor{proof.compact-rectangular-average}
On the space of polynomials on \(b\times a\) complex
matrices, with \(b\ge a\), fix the determinant twists in the
oscillator action. Let \(V,V'\) be the matched irreducible
source and target Schur modules for one partition of length
at most \(a\), with their twisted actions \(\rho,\rho'\).
Suppose there is a nonzero bilinear family \(B_{\ell,v}\)
of coefficient polynomials with covariance
\[
 \Omega(k,h)B_{\ell,v}
    =B_{\ell\circ\rho'(h^{-1}),\rho(k)v},
 \qquad v\in V,\quad \ell\in V'^*.
\]
If the source is compact, then for each polynomial \(P\) and
\(t_0\in V^*\) there is a unique \(\ell\in V'^*\) such that
\[
 \int_{K_s} t_0(\rho(k^{-1})v)\,\Omega(k,1)P\,dk=B_{\ell,v},
\]
where \(dk\) has mass one. Translation in \(k\) makes the left
side an intertwiner in \(v\). The rectangular Cauchy decomposition
\cite[\S4(d), p.~560]{period-howe-rectangular} pairs identical diagrams
of length at most \(a\) with multiplicity one. In the displayed dual
actions the fixed determinant characters shift the weights, so the
source type determines the diagram. The nonzero covariant family
identifies \(V'^*\) with the full \(V\)-intertwiner space.
This argument tensors over the real places, and finite
linear functionals in the polynomial coefficients may be
applied after the average.

\paragraph{A compact edge in the weighted normalization.}
\teamanchor{proof.weighted-definite-edge-coefficient}%
On the edge \(X_j\to X_{j+1}\) let \(V,V'\) be its coefficient
spaces, with real actions \(\rho,\rho'\) in the conjugate Weyl
convention. For the two ranks \(n<n'\) take the prescribed
diagram, retaining the columns of heights \(<n'\). There are
no columns of heights strictly between \(n\) and \(n'\), since
the heights above one have the form \(k+i(t+1)\) and the
consecutive ranks differ by \(t+1\). At each embedding the
incoming determinant exponent is the incoming real splitting
weight \(\lfloor n'/2\rfloor-w_{j+1}\) plus the multiplicity
\(\kappa(n)\) of source-height columns. This is zero at \(j=0\)
by the formula for \(\kappa(k)\). At \(j>0\) it equals
\(\lfloor n_{j-1}/2\rfloor-w_j\), by the constant weight
increment \(h\), the column count \(h-(t+1)\) and
\(\lfloor n'/2\rfloor-\lfloor n_{j-1}/2\rfloor=t+1\).
The outgoing exponent is \(\lfloor n/2\rfloor-w_{j+1}\).
The twist has real weight zero, so both real actions are fixed
for the entire family. These identities identify the action
on the rectangular Schur coefficient polynomials
\(P_{\ell,v}(Z)=\ell(S_\kappa(Z)v)\):
\[
 \Omega(x,y)P_{\ell,v}=P_{\ell\circ\rho'(y^{-1}),\,\rho(x)v}.
\]
Indeed the Fock substitution acts on the two sides of \(Z\),
and the maximal minors of height \(n\) contribute the
\(\kappa(n)\) extra powers of the source determinant. The
remaining determinant powers are those of the real splitting
characters with the given rank twists.

Let \(K^{X}_j\) be the actual source column level, and let
\(\mathcal J_{\vartheta}\) be the Schur jet matrix at scale
\(c_{\rm jet}=\overline{\pi_G}\,\mathrm{per}\ne0\).

\leavevmode\teamanchor{proof.weighted-fock-jet-coefficient}%
Write \(\Theta\) for the theta functional and \(\mathsf v(P)\otimes f\)
for the insertion of the real Fock polynomial \(P\) in a finite
datum \(f\). In the matrix coordinates at all real places write
\(\alpha!=\prod_i\alpha_i!\). The generating series at scale \(c\)
and its differential pairing are
\[
 T_c(f)(Z)=\sum_\alpha
  \frac{c^{|\alpha|}}{\alpha!}\,
   \Theta(\mathsf v(Z^\alpha)\otimes f)\,Z^\alpha ,
 \qquad
 P(\partial)T_c(f)(0)=\Theta(\mathsf v(P(c\,\cdot))\otimes f).
\]
Indeed, for \(P=\sum_\alpha P_\alpha Z^\alpha\), the derivative
multiplies the \(\alpha\)-coefficient by \(P_\alpha\alpha!\).
The pairing is complex bilinear. For the finite part of the
positive definite model this series gives the ordinary theta jets
as well. In the \(d_0\) complex Fock coordinates put
\(d\mu(w)=\pi^{-d_0}\,dw\), with \(dw\) Lebesgue measure, and
write \(\mathsf H(w)\) for real Heisenberg translation in these
coordinates. Set
\(G_f(w)=e^{-\|w\|^2/2}\Theta(\mathsf H(w)f)\).
The integrated action gives
\(\Theta(\mathsf v(P)\otimes f)=\int P(\bar w)G_f(w)\,d\mu(w)\).
The real vacuum projection fixes \(f\). The translated vacuum
at \(w\) is \(e^{-\|w\|^2/2}e^{-\|y\|^2/2}
\exp(\sum_i y_i\overline{w_i})\). Dividing by the untranslated
vacuum value \(e^{-\|y\|^2/2}\) at \(y\) gives the entire theta function as
\(\int \exp(\sum_i y_i\overline{w_i})G_f(w)\,d\mu(w)\).
On the line \(y=tc z\), its \(m\)-th derivative at zero inserts
\((c\sum_i z_i\overline{w_i})^m\). The Heisenberg translates have
bounded theta value, so Gaussian decay dominates these derivatives
uniformly on compact \(t\)-disks. The multinomial formula gives
\(m![t^m]T_c(f)(t z)\).

The entries of \(\mathcal J_\vartheta(f)\) are the jets of
\(T_{c_{\rm jet}}(f)\) paired with the entries of \(S_\kappa(Z)\).
Each entry is homogeneous of degree
\(D_j=\sum_{\tau}\sum_{h<n'} h\kappa_\tau(h)\), including all
retained columns of source height \(n\). The finite action commutes
with the real Heisenberg operators used for the insertion.
Set \(f'=\omega_f(g_f,h_f)f\) and apply the real covariance of the
polynomial. For every \(\ell\in(V')^*\) and \(v\in V\) this gives,
at each finite translate and in every retained degree including zero,
\[
 c_{\rm jet}^{D_j}\,
 \Theta\!\left(\omega((x,g_f),(y,h_f))
      (\mathsf v(P_{\ell,v})\otimes f)\right)
 =\ell\!\left(\rho'(y^{-1})\,\mathcal J_\vartheta(f')\,\rho(x)v\right).
\]
The \hyperlink{proof.compact-rectangular-average}{compact average}
applies to \(B_{\ell,v}=P_{\ell,v}\), using the covariance just
computed and the nonzero Schur minor on the first \(n\) rows.
It gives one \(\ell(P,t_0)\) for an arbitrary real Fock polynomial
\(P\) and \(t_0\in V^*\). For \(P=P_{\ell_0,v_0}\), the source
average conjugates the rank-one endomorphism \(v_0t_0\) of \(V\).
It commutes with the source action and has trace \(t_0(v_0)\), so
\(\ell(P_{\ell_0,v_0},t_0)=t_0(v_0)\ell_0/\dim V\).

For all finite data \(f\), smooth algebraic columns \(\phi\),
twists and target points \(h=(y,h_f)\), integrating the theta
kernel with arbitrary Fock datum \(P\otimes f\) against
the coefficient \(t_0(\rho(x^{-1})\phi(g_f))\) gives
\[
 \frac{c_{\rm jet}^{-D_j}}{[K_{X_j}^0:K^{X}_j]}\,
   \ell(P,t_0)\bigl(\rho'(y^{-1})(\mathscr L_{j,\vartheta}(f)\phi)(h_f)\bigr).
\]
Here \(\mathscr L_{j,\vartheta}\) is the algebraic class sum of
\(\mathcal J_{\vartheta}(\omega_f(g_f,h_f)f)\phi(g_f)\), the integrand
after the compact average, with \(K^{X}_j\) of volume one.
\teamanchor{proof.definite-class-mass}%
The integrand is left rational invariant and has an open stabilizer. At
any finer level \(K'\subset K^{X}_j\) fixing it, a class has
mass \(\operatorname{vol}(K')\) divided by the order of its
rational stabilizer. The analytic measure gives \(K_{X_j}^0\)
volume one, so its class masses are
\([K_{X_j}^0:K^{X}_j]^{-1}\) times the algebraic masses at
every refinement, independently of the twist and finite data.

\paragraph{A middle pair of graded arrows.}
\teamanchor{proof.weighted-middle-double-lift}%
Use \(Y,Y',Y''\) for a pair of lengths \(2r+1,2r,2r-1\)
and respective full ranks \(d,d',d''\). The lower ranks
increase by \(t\) at each step, so \(d''-d=2t\) and the outer
ranks have the same parity. On \(\operatorname{Hom}(Y',Y^-\oplus Y'')\)
the first and second data combine by adjoint and flip in the
first summand. The oscillator functional on the combined data
is a fixed scalar times the product of the two theta functionals.
In a product Schr\"odinger model the rational sums multiply,
and the scaled adjoint identifies the first rational lattice
sum with that in the flipped form. The intertwining scalar
depends on the two chosen models. The transported Heisenberg
frequency is the stacked map \(S=(T^\dagger,T')\), with
\[
              S^\dagger S=-TT^\dagger+T'^\dagger T'=0 .
\]
Each term on the right is the shift on \(Y'\) by the common
constant \(c\). By averaging the positive-degree maps, the
product of the two constant terms thus becomes the zero term
of the combined datum at \(S\), with the reciprocal of the
fixed theta scalar. The positive-degree variables agree under
the adjoint because it preserves map degree when reversing
source and target, as their Gram dualities negate the grades.

The zero-degree maps are from \(X'\) to
\(X^-\oplus X''\oplus H\), where \(H\) is the plane of the two
outer middle vectors \(z,z''\). Indeed the outer nonzero grades
are even and the middle string grades are odd. In \(Y^-\oplus
Y''\) the vector \(z+z''\) is isotropic, and
\((z-z'')/(2N)\) is its dual isotropic vector. To integrate over
the source Bessel quotient, the source unipotent has only
degrees at least two. Its character cancels the phase of the
first constant term at \(T\). Its fiber average therefore
leaves only the source core variable. If \(u'\) is in the
middle unipotent, the two frequency maps move to
\(u'^{-1}T,T'u'\), so the new stacked frequency is \(Su'\).
The difference \(S(u'-1)\) has degrees at least zero and its
degree-zero part maps \(X'\) into the isotropic line
\(E(z+z'')\). More precisely its \(X'\) row along this line is
\[
                c\,(u'-1)_{\text{string grade }1,\,X'} .
\]
Here the grade-one vector maps under \(S\) to \(c(z+z'')\),
as follows by taking the adjoint across the middle entries
of the string Grams. All other entries of \(S(u'-1)\) have
positive degree, because \(S\) has degree \(-1\) and
degree-zero maps have just the source and target indicated.
The Heisenberg phase from composing with the shift by \(S\)
is one by \(S^\dagger S=0\). The positive-degree part
disappears in the first zero term, and it pairs trivially with
the retained degree-zero part.

The displayed grade-one row is additive on the unipotent:
quadratic terms raise grades by at least two. It is onto,
both rationally and adelically, by the Eichler matrix with
the grade-one vector and any core vector. Thus the normalized
unipotent quotient measure pushes to probability Haar on the
additive rational quotient of this row. This is exactly the
second mixed zero term, along \(\operatorname{Hom}(X',E(z+z''))\).
Both Bessel quotients are compact. Their fiber masses over the
definite core quotients are fixed constants, so this pair of
averages introduces a single scalar fixed by the graded
spaces and measures.

For the action of the core triple let \(u,v,w\) now denote
the three determinants. With \(\upsilon\) the fixed splitting
character, the underlying Weil action before the zero terms
has extra normalized \(\upsilon\)-exponents
\[
 d'-\lfloor d'/2\rfloor,\qquad
 \lfloor d/2\rfloor-\lfloor d''/2\rfloor-d,\qquad
 \lfloor d'/2\rfloor
\]
at \(u,v,w\), respectively. The \(-d\) and \(d'\) come from
the adjoint flip, and the two base characters are evaluated at
the same determinants before and after restriction. On the
positive-degree maps the determinant is
\((uw)^r v^{-(2r-1)}\): each of the \(r\) negative middle
grades admits both outer core blocks, and each of the
\(2r-1\) positive outer grades admits the contragredient
middle core block. All remaining string blocks are fixed.
On the removed plane the isotropic block has determinant
\(v^{-1}\). Use the normalized parabolic law
\eqref{eq:weighted-seesaw-normalized-zero-term} for both blocks.
Their determinants are norm-one ideles, so the modulus is one.
The exponents change by \((-r,+2r,-r)\). These are exactly
the changes obtained by using the smaller ranks
\((d-2r-1,d'-2r,d''-2r+1)\), by the equal parity of \(d,d''\).
This proves equivariance with the normalized triple Weil
action of the three cores. The shift by \(S\) commutes with
their simultaneous core action, since the string maps kill
the cores and their images lie on the strings.

At fixed real outer variables the two zero terms evaluate the removed
Fourier variables at zero in each local mixed model. Their normalized
finite map is \(E_{i,\vartheta}(y)\), with the shift
\(\alpha_{\rm W}^{-1}S\). The fixed polarization identifies the
retained oscillator with the two definite oscillator spaces by the
same finite intertwiner for all data. On products of real polynomials
the compact-edge calculation gives the two successive weighted
class sums, and these products span all polynomials. Each test
integral is continuous in the real Schwartz vector. The evaluations
from the finite-dimensional last coefficient space form a closed
subspace of the product of the scalar test spaces. Hermite
approximation therefore gives one coefficient functional for all
finite tensors, twists, columns and evaluation points with the
real outer variables fixed.

To state the induction, let \(\Phi_{i,\vartheta,y}\) be the
column after the first \(i+1\) pairs with the finite tensors
\(E_{0,\vartheta}(y),\ldots,E_{i,\vartheta}(y)\).
Fix the real outer variables and a real point \(x\) at stage
\(2i+2\). For some functional \(\ell_{\xi,x}\), all twists,
columns, finite tuples with \(y_0\in J_g\), and core points
\(k\) satisfy
\[
 P_{2i+2}\bigl(\jmath_{2i+2}(k)(x,y_{2i+2})\bigr)
 =\ell_{\xi,x}\bigl(\rho_i((\operatorname{emb}_i k)_\infty^{-1})
                 \Phi_{i,\vartheta,y}((\operatorname{emb}_i k)_f)\bigr).
\]
Here \(\rho_i\) is the outgoing conjugate Weyl action.
The bottom Bessel evaluation is the initial functional.
The two compact integrals take its current value on the
embedded core at the given outer point and produce the
functional for the next pair. The finite component of that
same outer point is used on both adjacent edge data. The
level-independent scalar of the pair is absorbed in the
functional. This proves the claimed coefficient identity
on the whole family by induction. The zero-term calculation
also gives equivariance of each finite evaluation under
independent finite core moves at its three vertices. In
the terminal pair the third group is \(U(Y_m)\), acting on
\(X_m\) by the block embedding fixing the extra line.

\begin{lemma}[Annihilator of an integral subspace]
\label{lem:finite-lattice-annihilator}
\teamanchor{proof.finite-lattice-annihilator}%
Work in a finite Hermitian frame with the fixed additive character
\(\psi_0\), so the integer ring is its own annihilator for the
scalar product pairing. For any full lattice \(L\) and vector
subspace \(K\), write \(L^\vee\) for the integral Hermitian dual
and \(K^\perp\) for the Hermitian orthogonal complement. Then
\[
                  (L\cap K)^{\perp_{\psi_0}}=L^\vee+K^\perp ,
\]
where \(\perp_{\psi_0}\) uses the Weyl commutator pairing.
\end{lemma}

\begin{proof}
The intersection \(L\cap K\) is a direct summand of \(L\):
the quotient is torsion-free over the valuation ring, factor
by factor in a split algebra. For an element of the annihilator,
its Hermitian pairing with \(L\cap K\) is integral, by testing
all integral multiples in \(L\cap K\) and using the scalar
annihilator hypothesis. Extend this integral linear functional
to \(L\). Nondegeneracy realizes the extension by an element of
\(L^\vee\). The difference pairs to zero with the span \(K\).
The reverse inclusion follows from the integral duality and
orthogonality. The formula applies componentwise at all finite
places, using integral representatives at almost every place.
\end{proof}

\paragraph{One valuation step on the ramified columns.}
\teamanchor{proof.weighted-ramified-line-support}%
Use additive valuations \(\operatorname{ord}_w\). For the
finite Weil idele \(\alpha_{\rm W}\), let
\(a=\alpha_{\rm W}/\bar\gamma\), where \(\gamma\) generates the
chosen finite modulus for \(g\), i.e. it has the valuations
of \(\overline{\pi_G}\). The modulus generator \(b\) for an
edge with twist has
\(\operatorname{ord}_w b=\operatorname{ord}_w\gamma+{\bf1}_{w\in Q}\),
where \(Q=Q_\vartheta\) is the chosen half of the twist places.
The weighted frames have \(\operatorname{ord}_w c
=\operatorname{ord}_w(a\bar a)\). This uses the self-dual
finite normalization of \(\alpha_{\rm W}\) for the different
and \(c=-(j_{\rm Weil}g\varpi)^{-1}\). With
\(n=\lfloor(s+2)/2\rfloor\) at string length \(s\), the standard
profile \(\beta_i^0\) is that of
\[
 (a/\bar a)^n
 \begin{cases}
  1 & s\ \text{odd},\\
  a^{-1} & s\ \text{even},\ 2i<s,\\
  \bar a & s\ \text{even},\ 2i\ge s .
 \end{cases}
\]
Writing \(i^\vee=s-1-i\), these entries satisfy
\(\operatorname{ord}_w\beta_i^0+
 \operatorname{ord}_{\bar w}\beta_{i^\vee}^0=0\).
In particular the odd gluing column
\(e/\bar\pi+u_j z/N\) changes the finite frame but leaves
the adapted middle line \(u_j z\) in this profile.

The finite inclusion datum is fixed by the Heisenberg shifts
of \(b\widehat{\mathcal O}_E\)-vectors. Indeed its finite-cell
expansion has shifts in \(\bar b^{-1}\widehat{\mathcal O}_E\);
the translates by \(b\widehat{\mathcal O}_E\) commute with
these shifts by self-duality and fix the vacuum. Suppose an
edge constant term at \(T\) is nonzero at finite points with
rational-coordinate lattice bases \(R,R'\). The mixed
zero-term support argument gives, for an integral matrix \(L\),
\[
          (\bar b/\alpha_{\rm W})T-R'LR^{-1}
                  \quad\text{of degree at least zero}.
\]
To see this, set \(g\) to be the finite unitary action on
the Hom frame, so the moved datum is fixed by the lattice
\(b g\widehat{\mathcal O}_E\). Pair its intersection with the
positive isotropic part against \(\alpha_{\rm W}^{-1}T\) in
finite coordinates. A nonzero zero term requires trivial
commutator on that intersection. In
Lemma~\ref{lem:finite-lattice-annihilator} take
\(L=b g\widehat{\mathcal O}_E\), whose dual is
\(\bar b^{-1}g\widehat{\mathcal O}_E\) by the self-duality of the
unscaled frame and the unitarity of \(g\). Take \(K\) to be
the positive-degree subspace, whose orthogonal complement
is the nonnegative-degree subspace. The resulting decomposition
of the frequency gives the formula in rational coordinates.

Take adapted bases \(B,B'\) with string diagonals \(\beta,\beta'\).
In the source use the dual basis in reverse string order,
\(\widetilde B=J^{-1}B^{-*}P_s\), with \(J\) the source Gram
and \(P_s\) the permutation reversing its string and fixing the
core. This is again a lattice basis, since \(R^* J R=1\).
Both \(\widetilde B\) and \(B'^{-1}\) preserve the grade
filtrations. On a string vector of grade \(\lambda_i\) the
degree-\(\lambda_i\) string entry of \(\widetilde B\) is
\((J_{i,i^\vee}\overline{\beta_{i^\vee}})^{-1}\).
For the middle vector the degree-zero block may also have a core
component, killed by \(T\). In the target odd middle, the
adapted order puts the middle vector before the core, so
\(B'^{-1}\) sends this row component to itself times
\((\beta'_i)^{-1}\) modulo higher grades. Thus the degree
\(-1\) entry at matched indices in \(B'^{-1}(\bar b/\alpha_{\rm W})
T\widetilde B\) is
\[
       \frac{\bar b}{\alpha_{\rm W}}\,
       \frac{t_i}{J_{i,i^\vee}\overline{\beta_{i^\vee}}\beta'_i}.
\]
It is integral by the support formula, since
\(B'^{-1}R' L R^{-1}\widetilde B\) is integral.
The occurrence of \(J_{i,i^\vee}=-N\) at the odd source middle
cancels the factor \(-N\) in \(t_i\). Writing \(A_w=\operatorname{ord}_w a\)
and \(C_w=\operatorname{ord}_w c=A_w+A_{\bar w}\), the coefficient
\(t_i/J_{i,i^\vee}\) has valuation \(0\) on positive odd
source grades and on negative even source grades, and \(C_w\)
on the remaining grades. Inserting the standard profile
shows that its change from source to target is exactly that
valuation minus \(A_w\): \(n\) stays the same for odd to even
and decreases by one for even to odd. Accordingly the
deviations \(e_i(w)=\operatorname{ord}_w(\beta_i/\beta_i^0)\)
satisfy%

\[
               e'_i(w)\le -e_{i^\vee}(\bar w)+{\bf1}_{\bar w\in Q}.
\]

The integral Gram of the adapted target frame gives
\(e'_i(w)+e'_{i^\vee}(\bar w)\ge0\)
whenever the target Gram pairing is a unit. At a target odd
middle and \(w\mid N\) it yields the lower bound \(-1\)
instead. To exclude equality \(-1\), name the place in the
conjugate pair dividing \(\pi\) as \(w\),
and put \(i=(s'-1)/2\) for this target length \(s'\).
At \(w\) replace the target lattice by a diagonal lattice with
core part standard, string diagonals \(\beta'_t(w)\) for
\(t\le i\), and \(1/\overline{\beta'_{t^\vee}}(w)\) for
\(t>i\). Its component at \(\bar w\) is its Gram dual in
the split factors. This defines a finite group point, since
at a split place the factor at \(w\) may be changed freely
and determines the factor at \(\bar w\). The initial half
valuations are unchanged at \(w\) and \(\bar w\):
for \(t<i\) use the opposite diagonal entries, and at
\(i\) use
\(\operatorname{ord}_w\beta'_i+\operatorname{ord}_{\bar w}\beta'_i=-1\).
Outside \(w,\bar w\) the lattice point is unchanged. The
integral half-frame orbit calculation therefore permits a
finite Bessel move of the target point \(x'\) to this split
lattice, up to its integral lattice stabilizer. Some such
move \(x''=d_Bx'\) then satisfies
\[
     (x'')^{-1}\jmath_j(\nu_w I)x''\in J_j ,
\]
where \(j\) is the target stage and \(\nu_w\) is the
norm-one scalar of the ramification operator. It is integral,
supported on \(w,\bar w\), and preserves the split lattice.
The level at these places is maximal because \(N\) is prime
to the chosen and twist moduli.

The stage \(j\) of this odd-string target is even. For a nonzero value
at that stage, use the preceding paired definite chain. At \(x''\), write
the inverse Bessel move as a product of a unipotent element and a core
element. The unipotent gives only the
prescribed generic phase, since all its grades are even. Fix
the real variables and use the even-stage coefficient formula
at \(x''\) and at the associated core point. Simultaneous
translation by \(\nu_w I\) on all definite vertices fixes
each of the edge data, because it acts trivially on the Hom
space and the two determinant characters are unramified
on these units. Equivariance of the class sum therefore
transfers the scalar translate of the input column to the
same scalar translate of the final coefficient. By the
finite triple equivariance, translating at the final
vertex alone is the action induced by replacing \(x''\)
by \(\jmath_j(\nu_w I)x''\). The displayed level inclusion
makes the finite tensor invariant under this change, since
both edge data descend to the prescribed finite level cosets.
The paired chain hence has the same final value on
\(\psi\) and \(R(\nu_w I)\psi\). Every ramified column is the
difference of two such columns at this \(w\), so the original
stage value vanishes. This contradiction rules out the exceptional
Gram bound \(-1\).

Start with the standard profile at stage zero, where finite
support lies in \(B_0(\mathbb A_{F,f})J_g\). At each nonzero
stage value the defining integral has a nonzero integrand at
some preceding Bessel point, giving both a nonzero stage
value and a nonzero edge constant term. Induction with the
upper inequality therefore bounds every \(e'_i(w)\) from above
by \(j\) on \(Q\cup\bar Q\) and zero elsewhere. The Gram
inequality and its ramified middle correction at the opposite
index give the corresponding lower bound.

\teamanchor{proof.weighted-seesaw-cuts}%
\paragraph{Cutting and integrating the outer variables.}
Take \(A_0=J_g\) and \(A_j=K_j^0\) for \(j>0\), and set
\(S_j=B_j(\mathbb A_{F,f})\), \(U_j=S_j\cap A_j\). The first
support calculation gives a compact set \(D_{j,\vartheta}\) whose
left \(S_j\)-saturation covers all the finite support in stage
\(j>0\). Indeed the valuation differences take only finitely
many values. Choose a representative for each occurring profile,
keeping its components at the twist places and their conjugates and
setting the other components to one, which has the standard profile
there. Let \(D_{j,\vartheta}\) be the union of \(yK_j^0\) over these
representatives. Set \(D_{0,\vartheta}=J_g\).

For each \(S_j\)-orbit on \(G_j(\mathbb A_{F,f})/J_j\) meeting
\(D_{j,\vartheta}/J_j\), choose one of its points there and form its
\(U_j\)-orbit. Denote the union of these finite orbits by
\(\mathcal F_j\). Compactness of \(D_{j,\vartheta}\) and \(U_j\)
gives finitely many initial points in the discrete quotient and
finitely many points in each \(U_j\)-orbit.
Writing \(s_t=S_j\cap yJ_jy^{-1}\) for the stabilizer of \(t=yJ_j\),
the number of cosets of \(U_j\) whose translates of \(\mathcal F_j\)
contain \(t\) equals
\begin{equation}
\label{eq:weighted-seesaw-multiplicity}
  m_j(t)=[s_t:s_t\cap U_j].
\end{equation}
In fact, in the orbit of \(t\in\mathcal F_j\), the part of the cut
is \(U_jt\). The elements \(s\) with \(s^{-1}t\in U_jt\) are
precisely \(s_t U_j\). This also shows that the multiplicity is
constant under left \(U_j\)-translation.

The representatives \(y\) of the cut are integral off the twist
primes. At a twist prime over \(\ell\), the component
of \(J_j\) lies in the principal congruence subgroup, a pro-\(\ell\)
group. For any fixed \(y\), a common \(q_\vartheta\)-power of all
elements in \(yJ_jy^{-1}\) belongs to \(K_j^0\). To see this at a
twist prime, take the normal core of the open intersection with the
lattice stabilizer inside the conjugated pro-\(\ell\) subgroup.
Its quotient is a finite \(\ell\)-group. Away from these primes the
conjugation is by an integral matrix, so it preserves the lattice
stabilizer. The same exponent works in the restrictions to \(s_t\)
and to all conjugates there of \(s_t\cap U_j\). Cauchy's theorem
for the finite quotient by the normal core then shows that
\(m_j(t)\mid q_\vartheta^a\) for some \(a\ge 0\). At stage zero
\(s_t\subset U_0\), since \(y\in J_g\) and \(J_0\subset J_g\), so
\(m_0(t)=1\). Also \(\mathcal F_0=J_g/J_0\), since two points of
\(J_g/J_0\) in the same \(S_0\)-orbit are in the same \(U_0\)-orbit.
For the trivial twist all the multiplicities are one,
and every \(\mathcal F_j\) has at most
\begin{equation}
\label{eq:weighted-seesaw-cut-count}
  C_g=g^{f n_m^2},\qquad n_m=\dim_E X_m,
\end{equation}
points, by reduction at the chosen places from the integral level
in rank at most \(n_m\).

Normalize Haar measure on \(S_j\) by \(\operatorname{vol}(U_j)=1\),
and take the complementary real Haar factor to give the fixed
measure on \([B_j]\). The Bessel subgroup here is a unitary group
acting on a unipotent group. The determinant of its action on the
unipotent Lie algebra is an \(F\)-rational character of the unitary
group, hence trivial. The Bessel subgroup and its finite and real
factors are unimodular. For a function \(f_j\) left invariant under
\(B_j(F)\), integrate first over \([B_j]\) and then over
\(B_j(\mathbb A_F)\backslash G_j(\mathbb A_F)\). The latter
quotient has separate real and finite factors. On the finite orbit
\(S_jyJ_j\) its mass is \(\operatorname{vol}(J_j)/\operatorname{vol}_{S_j}(s_t)\).
Indeed the left \(S_j\)-average of the indicator of \(yJ_j\) is
\(\operatorname{vol}_{S_j}(s_t)\) on that orbit. Since the cut has
\([U_j:U_j\cap s_t]\) points in this orbit, the mass is exactly
the sum of \(\operatorname{vol}(J_j)/m_j(t)\) over those points.
It follows that when the inner period at \((\xi_j,t)\) is
\([K_j^0:J_j]a(\xi_j)b(t)\), the outer integral is
\begin{equation}
\label{eq:weighted-seesaw-cut-integral}
  \left(\int_{B_j(F_\infty)\backslash G_j(F_\infty)}
                   a(\xi_j)\,d\xi_j\right)
                 \sum_{t\in\mathcal F_j}\frac{b(t)}{m_j(t)} .
\end{equation}
Here \(F_\infty=F\otimes_{\mathbf Q}\mathbf R\) and the real
measure is independent of the twist. The equality uses
\([K_j^0:J_j]\operatorname{vol}(J_j)=1\). When a finite factor
\(b(t)\) is nonzero, the inner period and absolute integrability
ensure that \(a\) is left invariant and integrable on the real
quotient. Assign the real integration functional the value zero
on functions outside this domain. This convention only affects
terms with zero finite factor and gives a functional defined
using the fixed real measure for all other outer variables.

\paragraph{The real coefficient of the last double lift.}
\teamanchor{proof.weighted-terminal-double-lift}%
Assume the incoming coefficient on \(U(X_{m-2})\) has been obtained.
The two compact integrals for the
\hyperlink{proof.weighted-last-seesaw-arrows}{last arrows} now take
place on \([U(X_{m-2})]\) and \([U(X_{m-1})]\).
The remaining string vector \(z\) has norm \(+N\) in the flipped
source. Since \(\pi\bar\pi=N\), send the extra unit vector of \(X_m\)
to \(z/\pi\) and act by the identity on \(Y_m\). This isometry embeds
the retained \(U(Y_m)\) for the last evaluation. All grades and both
string maps are zero on these arrows.

Fix the real outer variables \(\xi\) before varying the finite tensor,
twist or column. For a product of edge polynomials and a decomposable
finite pair, the Schr\"odinger model of the orthogonal sum factors
the function and its rational theta sum. Adjoint and flip give a
bijection on rational vectors of the first factor, and the change of
polarization contributes a fixed scalar. In the
\hyperlink{proof.weighted-middle-double-lift}{three splitting exponents}
of a paired arrow, the outer exponents depend only on the middle
rank \(d'\). The new ranks are \(d-1,d',d''+1\), where
\(d=n_{m-2}+1\) and \(d''=n_m-1\) differ by \(2t\).
Their equal parity leaves the middle exponent
\(\lfloor d/2\rfloor-\lfloor d''/2\rfloor-d\) unchanged.
The block embedding preserves the three determinants and
hence the two base characters on them.
This identifies the action used in the thick pair with the product
of the two normalized edge actions. The two resulting compact
integrals are successive definite lifts. Apply
\hyperlink{proof.weighted-definite-edge-coefficient}{the compact
edge calculation} to their actual kernels. Evaluating the incoming
functional on the first integral gives a functional on the
intermediate type. Applying the second gives one on the last
type, uniform over finite tensors, columns, twists and output
arguments.

The same
\hyperlink{proof.weighted-middle-double-lift}{two-edge Hermite approximation}
gives one linear form \(l_\xi\) on the last coefficient space for
the real Schwartz vector, uniformly in those tests.

\paragraph{The terminal pairing and the common scalar.}
Let \(\mathscr L_\vartheta(v)\phi\) denote the definite chain on
the tensor \(v\). Denote by \(R_m\) the block restriction followed
by the fixed branching map of the weighted datum and the factor
\(\prod_{\tau\in\Phi}\tau(\bar\pi)^{-b_\tau}\), where \(b_\tau\)
is the prescribed branch exponent, then converted to an automorphic
form by the inverse of the terminal algebraic realization. To pair
the stage-\(m\) matrix coefficient against a conjugate form, integrate over the
compact real group \(U(Y_m)(F_\infty)\). If \(v_0\) is the fixed
highest vector of the test type, the average of
\(v_0\otimes l_\xi\) under the two coefficient representations
is an intertwiner from the restricted coefficient representation on
\(X_m\) to the one on \(Y_m\). The standard interlacing branching
rule for \(U(n_m)\downarrow U(n_m-1)\) has multiplicity one, so the
intertwiner is a scalar multiple of the fixed branching map.
The Petersson pairing of the corresponding forms gives the same
finite class integral, with a fixed constant by Schur orthogonality.
The inverse of the displayed branching factor and this Petersson
constant depend only on \(D\). Thus for every final test form \(z\)
the terminal period is
\[
   a_m(\xi)\,\langle z,R_m\mathscr L_\vartheta(E_\vartheta(y))\phi\rangle,
\]
for a scalar function \(a_m\) independent of \(z,\phi,\vartheta,y\).
The Petersson pairing is linear in the second argument.

Apply \eqref{eq:weighted-seesaw-step} and
\eqref{eq:weighted-seesaw-cut-integral} successively, starting at
\(j=m-1\) and ending at \(j=0\). At each step transpose the last
arrow in the pairing, holding the previous variables fixed. Its
local period has the form in \eqref{eq:weighted-seesaw-cut-integral},
with the real factor given by the preceding real integration and
the finite factor given by the preceding finite sum. The finite
support required for each such integration was uniform in the
previous variables. At the bottom use the integral of the
Poincar\'e series against the transposed test. The result, on
testing against \(z\), is the definite chain on the finite tensor
\begin{equation}
\label{eq:weighted-seesaw-cut-tensor}
  \mathscr Z_\vartheta=\sum_{t_j\in\mathcal F_j\ (0\le j<m)}
                    \left(\prod_{j<m}m_j(t_j)^{-1}\right)
                        E_\vartheta(t_0,\ldots,t_{m-1},1)
\end{equation}
followed by \(R_m\), times one scalar \(a_*\) from the real
integrals. It is independent of \(z,\phi,\vartheta\). All summands
are defined on the cosets. The chosen inclusion data are fixed by
the two principal levels of each edge, and so changing the finite
representatives leaves each translated datum unchanged. Taking all
final tests identifies the forms, with the same conversion to
algebraic forms on both sides.

For level elements \(b_j\) of the definite groups, the inclusions
of the grade-zero cores carry \(b_0\) into \(J_g\) and
\(b_j\) into \(K_j^0\) for \(0<j<m\), by the lattice calculation
in Section~\ref{sec:weighted-chains}. The stage-zero inclusion has
the same image in the transported filling frame since it commutes
with \(\eta\). For \(b_m=1\),
the paired intertwining property makes simultaneous left
translation of the \(t_j\) by these inclusions act on the kernel
tensor by the joint action on its edges. The cuts and their
multiplicities are invariant under these translations. Therefore
\(\mathscr Z_\vartheta\) has the required joint invariance.

\teamanchor{proof.weighted-seesaw-finite-datum}%
\paragraph{Admissible finite tensors.}
Use the normalized integral vacuum on each definite edge. For
\(y_j\) integral off \(q_\vartheta\), the calculation below writes
\(E_\vartheta(y)\) as a scalar \(C_*\), depending only on \(D\),
times a combination of tensors \(V_t^{\rm pair}\) of paired
vacuum translates. The tuples \(t\) are admissible for
\(q_\vartheta\) before adding \(N\) to the modulus. The
coefficients become integral at every coefficient place away
from \(q_\vartheta\) after multiplication by \(d_*=C_g^{2m}\),
and at the trivial twist the sum of their absolute values under
each conjugate is at most one.

\paragraph{Finite zero terms on the two graded frames.}
\teamanchor{proof.weighted-paired-vacuum-calculation}%
Use the normalized finite oscillator operations for the given
mixed polarization. The mixed zero-term covariance sends
translations on the isotropic and retained frame to their
retained component. In Lemma~\ref{lem:finite-vacuum-overlap}
take \(L\) to be the vacuum lattice in the mixed frame.
The unitary move \(g\) gives the coset sum over \(gL/(L\cap gL)\)
with coefficient \(\Delta_f(g)/|\Delta_f(g)|^2\).
On the split side use the Schr\"odinger integral-box indicator
and the adjoint flip.

Write \(L\) for
the corresponding self-dual lattice, \(\rho(t)\) for its
vacuum-normalized Heisenberg translations, and \({\bf v}\) for the
plain vacuum. We first compute the zero term \(Z\) for an isotropic
frame \(k_0\) with retained isometric embedding \(i_0\).
Suppose \(B=i_0g+k_0 C\) is integral, where \(g\) is unitary on the
retained space. Then, for one scalar \(C_0\) independent of \(t\),
\[
 Z(\rho(t){\bf v})=\zeta_t C_0\,\omega(g)\rho(B^*t){\bf v}_0,
 \qquad \zeta_t=0\ \text{or a root of unity}.
\]
Indeed translation by \(Bv\), for \(v\) integral, fixes the
vacuum. Under \(Z\) the isotropic component disappears and the
retained component translates by \(gv\). The jointly fixed line
for \(gL_0\) is \(\mathbf C\omega(g){\bf v}_0\), by conjugating the
standard vacuum projector. If a translated zero term is nonzero,
its commutators with translations by integral vectors of
\(K=\operatorname{im}k_0\) have trivial character. Hence
\(t\in L+K^\perp\) by Lemma~\ref{lem:finite-lattice-annihilator}
and \(L^\vee=L\). Write \(t-l=i_0w+k_0b\) with \(l\in L\).
Then \(w=gB^*(t-l)\) and \(B^*l\) is integral. Commuting the
translations and removing the integral parameters gives the displayed
formula, since all the finite additive character values have finite
order. This reasoning also applies when \(C_0=0\).

Put \(\beta=\overline{\pi_G}\), \(C=\) the chosen idele generating
\((\beta)\), \(\delta=C/\bar C\), and \(a=\alpha/\bar C\), for the
Weil idele \(\alpha\). Let \(\epsilon\) be the finite integral unit
of norm \(-1\) in the flip, and put
\[
 \lambda=\bar\epsilon\,\bar\alpha/\alpha,\qquad
 u_j=(a/\bar a)^{\lfloor(m-j+1)/2\rfloor}.
\]
Thus \(\lambda u_j=\bar\epsilon\delta u_{j+2}\) for the even source
indices \(j<m\), and \(u_m=1\). Let \(e,e''\) be the last definite
source and target coordinate in the pair. Put \(D_\delta=1\) for a
middle pair. In the last pair it is diagonal with \(\delta\) at
\(e''\) and one elsewhere. It is one above \(N\).

Let \(p,\bar p\) be the two idempotents of the chosen half of the
places over \(N\) and its conjugate. With row vectors understood as
columns when forming \(\rho_0\rho_0^*\), put
\[
 \rho_0=e+\bar\epsilon\bar p\,e'',\quad
 A=p(\pi-1)+\bar p(\bar\pi^{-1}-1),\quad
 \gamma=1+A\rho_0\rho_0^*,\quad
 g=(D_\delta\gamma)\otimes 1.
\]
Here \(\rho_0^*\rho_0=1\) and \(1+A\) has norm one. For column
\(x=\gamma_\ell\) put
\(c=A\pi^{-1}(\bar p\,1_{\ell=e}+\epsilon p\,1_{\ell=e''})\).
It is supported above \(N\), so \(\delta c=c\).
The entries of \(x\) off \(e,e''\) and those of \(\bar\pi x\) are
integral. Multiplication on the three idempotent
pieces \(p,\bar p,1-p-\bar p\) gives
\[
 c-\pi^{-1}x_e=-\varpi_0\,1_{\ell=e},\qquad
 \bar\epsilon c-\pi^{-1}x_{e''}=-\varpi_0\,1_{\ell=e''},
 \qquad \varpi_0=p+(1-p)\pi^{-1}\in\widehat{\mathcal O}_E .
\]

In an odd string with middle vector \(z\), the two pertinent
lattice columns are \(e/\bar\pi+u_jz/N\) and \(u_jz\).
Thus a core vector \(x\) with additional component \(u_j H z\)
is integral when \(\bar\pi x_e\), its other core coordinates, and
\(H-x_e/\pi\) are integral. In a middle pair the vectors
\(z,z''\) have norms \(+N,-N\) in the flipped sum. The isotropic
vector \(z+z''\) is paired with \((z-z'')/(2N)\). Append
\(\lambda u_j c(z+z'')\) to the embedded column. Removing the
source flip gives \(H=c\) there, and on the target
\(H=\bar\epsilon c\). Both required differences are integral by
the two congruences. In the last pair the extra vector embeds as
\(z/\pi\). Its coefficient is \(\delta x_{e''}/\pi\), which after
removing the flip and dividing by \(u_j\) is
\(-\epsilon x_{e''}/\pi\). The required difference
\(-\epsilon x_{e''}/\pi-x_e/\pi\) is integral, by adding the first
congruence to \(\epsilon\) times the second. The other target
coordinates lie in its standard lattice. Tensor these columns with
the dual core projection of the odd-index intermediate space. Its
string has even length, so its core is an integral direct summand.
This gives the desired integral \(B\) on the Hom space. For the
specified stacked shift \(t_0=\alpha^{-1}(T^*,T')\) in oscillator
coordinates, \(B^*t_0=0\): both string maps in this column vanish
on the intermediate core. Removing the shift therefore changes at
most the phase and the zero indicator.

We compute the coefficient and support of the resulting finite
expansion. At \(\bar p\) use the Schr\"odinger coordinate \(v\)
column by column. Put
\[
 n(y)=\epsilon\overline{y/N}\,e-\overline{y/N}\,e'',
\]
where \(y/N\) denotes the selected residue lift supported on \(p\).
The \(e\)-entry of \(\gamma v+n(y)\) on \(\bar p\) is
\(\bar\pi^{-1}v_e+\epsilon\overline{y/N}\).
For integral \(v_e\) exactly one residue class \(y\) in each
column makes this entry integral. Existence of such a residue
forces \(v_e\) integral, on multiplying by \(\bar\pi\).
Every other change in this column is \(\rho_{0,i}\) times the
change in the \(e\)-entry. Thus \(\gamma v+n(y)\) belongs to the
integral box for exactly one \(y\) when \(v\) belongs to the
integral box, and for no \(y\) otherwise. This proves the finite
indicator identity. All translations \(n(y)\) are supported on
one split isotropic side, on which the semicharacter and all
mutual commutators are one. The first component after inverse
adjoint and flip is \(-y/N\), by
\(\epsilon\bar\epsilon=-1\); the second is \(-\bar y/N\).
The parameters already present are integral over \(N\), since
\(\beta\) is a unit there and the twist modulus \(q\) is coprime
to \(N\). Remove these integral components on the original vacuum
before applying the box identity. The remaining parameters
commute with every \(n(y)\). Consequently the residue sum has
equal coefficients in each pair; its overall scalar is independent
of the residue.

Away from \(N\) the column correction \(c\) is zero and
\(\gamma=1\). Give the source block of a stacked translation
denominator \(\beta\) and the target block \(\bar\beta\):
multiplication by that denominator is required to give an
integral parameter away from \(q\). On the retained components
the integral adjoint \(B^*\) preserves this condition with the
new denominators \(d_b(D_\delta)_{bb}\), where \(d_b\) is \(\beta\)
or \(\bar\beta\) according to that block. Indeed every nonzero
block of the embedding retains its side and its valuation except
for the terminal extra coordinate. That coordinate comes from
the source and has
\(v(\bar\beta\delta)=v(\beta)\) at every finite place.
More explicitly, a nonzero entry of \(B^*\) at a place \(w\)
uses a conjugated embedding entry at \(\bar w\). The respective
denominators at \(w\) have equal valuations as just computed,
so integrality follows termwise. Above \(N\) all denominators
are units. Applying \(D_\delta\) itself to the parameter then
gives \(d_b\) as the denominator. Under the inverse adjoint and
flip the source parameter is conjugated and multiplied by an
integral unit, so both ordinary edge parameters have denominator
\(\bar\beta=\pi_G\).

For the retained vacuum on \(L_0\) use
Lemma~\ref{lem:finite-vacuum-overlap} with the unitary move
\(D_\delta\), which preserves both the Hermitian pairing and the
trace-one normalization. For \(H=L_0\cap D_\delta L_0\) the
probability average over \(D_\delta L_0/H\) has nonzero vacuum
pairing \(\|v_0\|^2/h\), with \(h=[D_\delta L_0:H]\).
Absorb the fixed multiplier into \(C_0\). Composing with the
previous translation changes the coefficients \(1/h\) only by
finite Heisenberg phases, which are roots of unity.

The quotient maps injectively into \(\bar\beta^{-1}L_0/L_0\).
Each diagonal factor satisfies
\(\bar\beta(D_\delta)_{bb}\in\widehat{\mathcal O}_E\) and also
\(d_b(D_\delta)_{bb}\in\widehat{\mathcal O}_E\). This shows that
\[
 h\mid |\mathcal O_E/(\beta)|^{(n_j+n_{j+2})n_{j+1}}
\]
and that the averaged translations preserve the required
denominators. The sum of the conjugated absolute coefficients of
the average is at most one, including when the zero term vanishes.

Finally the finite inclusion datum on each lower edge is the
characteristic function of its specified residue matrix. Finite
additive inversion in the
\hyperlink{proof.shared-cm-residue-transport}{integral matrix box}
expresses it by the dual-half vacuum translations, with
coefficients of conjugate modulus \(1/|D|\) on its matrix
module \(D\). Its local pieces away from \(q\)
are the ones over the chosen divisor of \((\beta)\), with one
matrix entry for each source and target index. Thus the part of
the denominator prime to \(q\) divides
\(|\mathcal O_E/(\beta)|^{\dim Y_j\dim Y_{j+1}}\).
The conjugated absolute coefficient sum is one. The moving
level element is integral away from \(q\). Its moved-vacuum
formula has a finite-index denominator supported over \(q\).
Its Weil multiplier is \(\chi_{\rm fin}(\det b)\) for the
saturating lattice \(bL=L\cap g^{-1}L\).
At every \(\ell\nmid q\), \(\det b\) and the determinant for the
additional splitting characters are units at every place over
\(\ell\). The algebraic character values are then \(\ell\)-adic
units under every coefficient embedding: pass to a power with
principal ideal, write its generator times a finite integral
unit, and evaluate its infinity type on the generator, all of
whose conjugates are \(\ell\)-units. The finite norm factor uses
only residue cardinalities over \(q\). At the trivial twist the
moving elements are integral everywhere. Their vacuum multipliers
are one and the extra smooth character on the compact determinant
group has finite image.

On each pair the two lower matrix exponents are
\((\dim_E Y_j+\dim_E Y_{j+2})\dim_E Y_{j+1}\) in sum. Each
\(\dim_E Y_k\) and each \(n_k\), for \(0\le k\le m\), is at most
\(n_m\). Adding the retained exponent \((n_j+n_{j+2})n_{j+1}\)
therefore gives at most \(4n_m^2\). Thus the combined denominator
divides \(C_g^4\), where
\(C_g=|\mathcal O_E/(\beta)|^{n_m^2}=g^{f n_m^2}\).
Tensoring \(m/2\) pairs gives \(C_g^{2m}\), uniformly in the
twist and finite cut points, and conjugated coefficient sum at
most one at the trivial twist. Replacing the plain vacua by the
chosen nonzero integral vacua divides the common scalar by their
fixed product of normalization factors. All the other scalars
absorbed above are attached to the fixed pair, its frame or its
polarization. This gives the single \(C_*\) needed before the
outer cut sum.

By \eqref{eq:weighted-seesaw-multiplicity}, the cut coefficients
are integral away from \(q_\vartheta\). At the trivial twist the
cut has total mass at most \(C_g^m\) by
\eqref{eq:weighted-seesaw-cut-count}. Multiplying the finite
expansions by the cut coefficients and summing consequently gives
\(\mathscr Z_\vartheta=C_*\sum_t r_t V_t^{\rm pair}\), with
\(d_*r_t\) integral away from \(q_\vartheta\) and
\(\sum_t|\sigma(r_t)|\le C_g^m\) at the trivial twist. Choose
\(c_*=d_* /(a_*C_*)\) if \(a_*C_*\ne0\). Then the tensor for
\(\iota_\vartheta\mathcal P(c_*\phi)\) has coefficients
\(d_*r_t\) in these paired vacua. If \(a_*C_*=0\), the unfolded
pairing vanishes for every column and twist, so one can take
\(c_*=1\) and the zero finite datum.

In each pair the operator used in \(V_t^{\rm pair}\) sums over
residue vectors at the chosen places over \(N\). It adds
\(-y/N\) on the last column of the first edge and
\(-\bar y/N\) on the last row of the second. Composition of
Heisenberg translations contributes a root of unity and adds the
translation parameters. Thus expanding the pairs gives a linear
combination of ordinary edge vacuum tensors whose translations
are admissible for \(Nq_\vartheta\), still with coefficients
integral away from \(q_\vartheta\). Each pair has at most
\(N^{f n_m}\) summands. After collecting identical tuples the
conjugated coefficient sum is at most
\[
   C_g^{3m} N^{f n_m m/2}\le e^{x^{60}} .
\]
For the inequality, \(f=O(x^{11}\log x)\), \(n_m=O(x^{11/2})\),
\(m=O(\sqrt{x})\), \(\log g=O(\log b)\), and
\(\log N=O(m\log b)\) by the level window. The expansion is an
identity of the joint tensor, which retains its invariance.

Finally let \(P_N\) be the projector onto the vacuum at all the
places above \(N\), for each edge. The original paired translations
have integral starting parameters there. On a translate of a
vacuum, the projector multiplies the translate by the indicator
of integrality of its parameter at those places. This follows by
averaging the Heisenberg commutator character over the standard
self-dual lattice. In a translated pair only the zero residue
vector can survive both projections, since \(N\) is split and the
chosen places contain one from each conjugate pair. Thus projecting
each edge of a paired tensor and applying the same residue sum to
each pair returns that tensor. Apply this to the sum and use the
linearity in the joint tensor of the definite chain. This gives
exactly the required paired-chain expression at \(N\) for the
ordinary coefficient function \(\Psi_\vartheta\) obtained above.
This proves \eqref{eq:weighted-seesaw} from the fixed-data inputs.

\teamanchor{proof.weighted-projection-transfer}%
\paragraph{Projection at the chosen types.}
For \(s_0\in\mathcal G\) put
\[
   A_{s_0}\phi=|\mathcal G|\,\rho(e_0)\rho(s_0)\mathcal P(c_*\phi)
       \qquad(\phi\in\mathcal C_{\rm ram}).
\]
The following transfer applies to any principal-level form \(u\)
on \(Y_0\), including the auxiliary rows in the height comparison.
Choose a lift of \(s\in\mathcal G\) to integral matrices in the
split charts. At every stage use the block diagonal lift with that
same first block, the identity on later blocks and the identity at
the twist places. The inclusion matrix \(I_j:Y_j\hookrightarrow
Y_{j+1}\) in the finite inclusion datum is fixed by
\(M\mapsto \widetilde s_{j+1}^{-1}M\widetilde s_j\). On the split
lattice model this is the change of arguments in the finite Weil
action. The modulus factors have absolute determinant one. The
tame scalar at a selected place is the ratio of the two values of
the edge residue character on the determinants. Both determinants
are those of the same first block, so the ratio is one for
\(\mu_{j+1}^0\vartheta^{j+1}\). The factors at the other places are
unchanged. Thus the pair of lifts fixes the lower edge datum.
Changing the source variable in the theta integral commutes with
right translation by these simultaneous lifts. This proves
\(\iota_\vartheta(\rho(s)u)(h)=\iota_\vartheta(u)(h\widetilde s_m)\).
Conversion to algebraic forms at the last stage commutes with
finite right translation.

For each approved irreducible character \(\chi\) of \(\mathcal G\),
Schur orthogonality gives its central projector. Consequently,
writing \(a_t=|\mathcal G|e_0(t)\),
\[
       a_t=\sum_{\chi\ {\rm approved}}\chi(1)\chi(t^{-1}) .
\]
Each character value is a sum of roots of unity, hence \(a_t\)
is an algebraic integer. For any field automorphism \(\sigma\) of
\(\mathbf C\), applying \(\sigma\) to matrices of the irreducible
representations permutes the irreducible characters and preserves
their degrees. Therefore
\begin{equation}
\label{eq:weighted-projection-coefficients}
 \sum_t|\sigma(a_t)|^2
    =|\mathcal G|\sum_{\chi\ {\rm approved}}\chi(1)^2
    \le |\mathcal G|^2,
 \qquad \sum_t|\sigma(a_t)|\le|\mathcal G|^{3/2} .
\end{equation}
The last bound is Cauchy--Schwarz. Convolution and covariance give
\begin{equation}
\label{eq:weighted-seesaw-evaluated}
 (\Theta_\vartheta A_{s_0}\phi)(h)
     =\sum_{t\in\mathcal G} a_t\,
      B^\mu_{\vartheta,\Psi_\vartheta}(\phi)(h\widetilde{(ts_0)}_m).
\end{equation}
It has the same scalar \(c_*\) before projection for every translate
and twist. More generally, for any principal-level \(u\),
\[
 \iota_\vartheta(|\mathcal G|\rho(e_0)\rho(s_0)u)(h)
    =\sum_{t\in\mathcal G} a_t\,\iota_\vartheta(u)(h\widetilde{(ts_0)}_m).
\]

At any coefficient place the Weyl unit ball at \(h\) is a module
over its valuation ring. The gauge uses the action of \(h^{-1}\)
on the coefficient vector at the induced local places. Each
\(\widetilde{(ts_0)}_m\) and its inverse are integral at every
finite place. The corresponding Weyl operators preserve the
integral Weyl lattice, so the gauge of a given vector is the same
at \(h\) and at \(h\widetilde{(ts_0)}_m\). If all values of a scalar
multiple of the unprojected lift have gauge at most one at their
arguments, their translates and the combination with coefficients
\(a_t\) have gauge at most one at \(h\). This works with the same
scalar and coefficient place. At the trivial
twist, if all the conjugated unprojected values have squared Weyl
norm at most \(e^B\), the triangle inequality in the Weyl norm
and \eqref{eq:weighted-projection-coefficients} give an upper bound
\(|\mathcal G|^3 e^B\) for every squared projected value. In the
class sum the weight of any class is the reciprocal of its finite
stabilizer order. With \(H_m\) the number of classes of the final
trivial-twist level, the logarithmic loss is at most
\begin{equation}
\label{eq:weighted-projection-norm-loss}
                  3\log|\mathcal G|+\log H_m\le x^{99}.
\end{equation}

The \hyperlink{proof.weighted-short-class-sum}{definite class count}
below gives \(\log H_m\le x^{36}\). Since \(\log|\mathcal G|\le fr^2\log g\),
this proves the last inequality at all sufficiently large \(x\).

\section{Short integral forms}\label{sec:weighted-short}

\teamanchor{proof.weighted-short}%
Throughout this step, \(D\), the Poincar\'e maps \(A_s\) with their common
seesaw scalar \(c_*\), and the level prime \(N\) are fixed. Put
\(n_j=\kappa+j(t+1)\), the rank of \(X_j\), and \(C=\dim_{\mathbf C}\mathcal C\).
We use \(\|v\|_{\mathrm W}\) for the positive Weyl norm of a value and
\(\|\Theta_\vartheta y\|_\sigma\) for the class-sum norm of a lifted row
after applying \(\sigma\) to its coefficients. At a coefficient embedding
\(j:\mathbf C\hookrightarrow\mathbf C_p\) we write \(\mathcal O_j\) for the
valuation ring pulled back to \(\mathbf C\) and \(v_j(p)=1\).
Integrality of a form at \(j\) means that its Weyl gauge is at most one
at every adelic argument, with the lattice transported at that argument.

\begin{theorem}[Short integral forms]\label{thm:short-integral-forms}
For every sufficiently large integer square \(x\) with \(d,\varepsilon\) fixed,
there are a positive rational \(q\), a family \(S\) of integral columns
spanning \(\mathcal C_{\rm ram}\), and nonnegative
allowances \(e_p\) of finite support with
\(\sum_p e_p\log p\le\mathcal B\). Put \(B_s=q A_s\) for
\(s\in\mathcal G\). Then for every \(s\in\mathcal G\), \(\phi\in S\)
and complex coefficient automorphism \(\sigma\),
\[
 \|\Theta_1 B_s\phi\|_\sigma^2
    \le e^{h_{\rm sh}}.
\]
Fix a finite row family and an expression \(B_{s_i}\phi_i\) for
each row, with \(\phi_i\) an integral ramified column. Let
\(\mathcal S=\{s_i\}\). For any prime \(p\), any coefficient
embedding \(\iota:\mathbf C\hookrightarrow\mathbf C_p\), and any
\(m\)-fold twist \(\vartheta\) of level norm prime to \(p\),
at \(\iota\) and \(\iota\circ\operatorname{conj}\) there are
integral matrices recombining the same lifted row family
for \(\vartheta\) into integral forms. The sum of the two
negative logarithmic determinant norms is at most
\(F_p=2|\mathcal S|Ce_p\log p\), with
\(\sum_p F_p\le 2|\mathcal S|C\mathcal B\).
Here \(C\) is the dimension of the full column space and
the maps and allowances depend only on the fixed datum.
\end{theorem}

\paragraph{A spanning family of short integral columns.}
\teamanchor{proof.weighted-short-spanning}%
At stage zero there are \(a\) columns of height one at each
\(\tau\in\mathcal T\) in the weight diagram. All other columns of the
diagram have height at least \(\kappa\). Thus the coefficient representation
on \(X_0\) has one symmetric-power factor of degree \(a\) for each top
and a trivial factor at every other place, with determinant exponent zero.
In the degree-\(a\) factor write \(v(z)=(z^\alpha)_{|\alpha|=a}\) for the
Weyl evaluation vector. The positive Weyl norm is unitary invariant
and gives \(v(e_1)\) squared norm one. Transitivity on the unit sphere
and homogeneity give
\[
   \|v(z)\|_{\mathrm W}^2=\Big(\sum_i |z_i|^2\Big)^a .
\]
It follows by comparing coefficients in \(z,\bar z\) that the Gram
matrix in these coordinates has diagonal entries \(a!/\alpha!\).
In products of factors the squared norms multiply.

The definite class lattices \(L_g=E^\kappa\cap g\widehat{\mathcal
O}_E^\kappa\) are self-dual for the standard Hermitian form.
The \hyperlink{proof.weighted-free-level}{freeness of the level}
identifies the columns with a direct sum of coefficient spaces
by evaluation on class representatives.

Write \(Q=dN_1\). In the
\hyperlink{proof.weighted-datum-characters}{absolute different}
\(\mathfrak D_{E/\mathbf Q}=(\delta\sqrt{-d})\), the generator divides
\(Q\) since \(\delta\mid N_1\) and \(\sqrt{-d}\mid d\).

Endow the real embedding of \(L_g\) into \(\mathbf C^{f\kappa}\) with
the Euclidean norm, using one embedding from each conjugate pair.
Its Euclidean dual is \(2\mathfrak D_E^{-1}L_g\) in the same coordinates
because the Euclidean pairing is half the Hermitian trace pairing.
Every nonzero \(v\in L_g\) has \(\|v\|\ge1\). Indeed its squared length
is the sum of the conjugates of the nonzero totally positive integer
given by its Hermitian square. Thus every nonzero vector of the
Euclidean dual has length at least \(2/Q\).

\teamanchor{proof.euclidean-covering-transference}%
For a full lattice \(L\) in a Euclidean space of dimension \(D_0\),
apply Banaszczyk's transference theorem
\cite[Theorem~(2.2), p.~632]{depth-banaszczyk} to \(L^*\).
This gives \(\mu(L)\lambda_1(L^*)\le D_0/2\), where \(\mu\) is the
covering radius.
Here \(D_0=2f\kappa\), so \(\mu(L_g)\le D_0Q/4\) and we may take
the covering radius bound \(R_{\rm tr}=D_0^2Q/2\).
To extend the frame, take a target of Euclidean length \(2R_{\rm tr}\)
orthogonal to the real span of the archimedean image of the preceding
\(E\)-span. A point of \(L_g\) within \(R_{\rm tr}\) of this target lies
outside the preceding span and has length at most \(3R_{\rm tr}\).
The resulting frame
\(Y_g\in\mathrm{GL}_\kappa(E)\) satisfies
\[
     g^{-1}Y_g\in M_\kappa(\widehat{\mathcal O}_E),\qquad
     |\tau((Y_g)_{hi})|\le P_{\rm frame}=6Q(f\kappa)^2
\]
at all complex embeddings. The same proof works for \(n_j\) in place
of \(\kappa\).

\teamanchor{proof.weighted-classwise-evaluation}%
Use a standard positive definite group of rank \(q\) with self-dual
class lattices. At a free class represented by \(h\), the level
preserves the transported integral gauge. Let \(v_\tau(X)\) be the
vector of Weyl coordinate polynomials of the diagram at \(\tau\),
with the determinant character treated separately.
Choose \(Y_h\) by the same frame construction in rank \(q\).
For a nonzero determinant exponent \(a_\tau\), choose also the frame
\(Y_{h^{a_\tau}}\) for \(h^{a_\tau}\). Use the class values
\[
 \bigotimes_\tau v_\tau\bigl(\Phi_\tau(\overline{Y_h})X_\tau\bigr)
                 \prod_{\tau:a_\tau\ne0}
                     \Phi_\tau(\overline{\det Y_{h^{a_\tau}}}).
\]
Here the entries of \(X_\tau\) run over \(D+1\) distinct roots of unity,
where \(D\) is any bound for the number of boxes of the diagram
at each \(\tau\). For the symmetric-power evaluation one can take
\(X_\tau\) to be a single column. Extend each value by automorphy on
its class and put zero elsewhere. Freeness makes this extension
well-defined.

In the transported gauge at \(h\), the conjugate on the frame matches
the coefficient reading \(\Phi_\tau\circ\operatorname{conj}\).
The polynomial arguments use \(h^{-1}Y_h\), and the extra factors
use \(\det(h^{-a_\tau}Y_{h^{a_\tau}})\) at their respective embeddings.
Both are integral in these frames. The class transport preserves
integrality. The Weyl coordinate polynomials remain linearly independent
after substitution by \(Y_h\). Successive univariate interpolation makes
evaluation on the roots-of-unity grid injective in degree at most \(D\)
in each entry, so the values span. The determinant factors are nonzero
scalars.
Conjugate norm bounds on the representatives hold on their whole
classes since rational unitary transport remains unitary at every
complex embedding.

For the stage-zero space take the single-column evaluation at each
top, of degree \(a\) and determinant exponent zero. The symmetric-power
norm formula above bounds the squared norms uniformly by
\((\kappa^3P_{\rm frame}^2)^{aT}\). Apply the ramifying product
\(\mathcal R\) to this spanning family. Each \(1-z_v\) preserves integrality and multiplies a
squared uniform norm bound by at most \(4\), by the triangle inequality
and compactness of the finite translation in the adelic lattice.
The number of factors is \(f\), as in the
\hyperlink{proof.weighted-central-orbits}{central-orbit calculation}.
The resulting family \(S\) spans \(\mathcal C_{\rm ram}\), is integral
at every coefficient embedding, and satisfies
\begin{equation}
\label{eq:weighted-A-short-column}
    \|\sigma\phi(g)\|_{\mathrm W}^2\le
          4^f(\kappa^3P_{\rm frame}^2)^{aT}\le e^{\mathcal B}
          \quad(\phi\in S,\ \sigma\in\operatorname{Aut}(\mathbf C)).
\end{equation}
For the last inequality use \(T\le f\), \(\log P_{\rm frame}=O(\log x)\) and
\(\log x=o((\log b)^3)\).

\paragraph{Class sums, conjugate bounds and the signed height.}
\teamanchor{proof.weighted-short-class-sum}%
In the chain integral, moving the independent right level actions
through the kernels cancels the intermediate actions. Joint invariance
of \(\Psi_\vartheta\) then makes the summed integrand invariant at
each of the \(m\) stages. Each tuple of classes has weight one by
freeness and the mass-one level measures. With integral coefficients
the ultrametric inequality propagates the pointwise Weyl gauge bound
to the class sum. For complex norms the triangle inequality introduces
the number of class tuples and the absolute coefficient sum.
The bounds also apply to kernel changes commuting with the source
and target levels.

\teamanchor{proof.unitary-compact-dual-mass}%
Write \(U_q\) for the standard positive definite rank-\(q\) unitary
group and \(K_q^0\) for its full finite lattice stabilizer. Let
\(\operatorname{mass}_q=\sum_u|\Gamma_u|^{-1}\), where \(u\) ranges over
its adelic classes and \(\Gamma_u=u^{-1}U_q(F)u\cap K_q^0\).
The finite local isometries of the
\hyperlink{proof.weighted-datum-characters}{chosen Hermitian spaces}
identify the standard levels also in the transported definite frames.
By the \hyperlink{proof.definite-class-mass}{definite class formula},
\(\operatorname{mass}_q\) is the quotient volume when the full real
group and finite lattice stabilizer have mass one.
The self-dual lattice is maximal for integral norms. To see this, polarize
against all integral scalar multiples of each lattice vector. The perfect
local trace pairing at split and unramified places then puts any vector
in an integral-norm enlargement in the Hermitian dual.
The mass formula of Gan, Hanke and Yu
\cite[(2.2), (4.1)--(4.3) and Propositions~4.4--4.5,
pp.~103 and~109--110]{ar4-shimura-mass}
applies to a maximal lattice in a totally definite Hermitian space. In odd rank the
corrections occur at ramified places and nonsplit unramified places of
nonnorm determinant, and in even rank at nonsplit places of nonnorm
determinant. Our extension is unramified at the finite places, and the
standard determinant is a unit norm at each nonsplit place. The correction
product is therefore one, giving
\begin{equation}
 \label{eq:unitary-self-dual-mass}
 \operatorname{mass}_q=2\,2^{-qf}\prod_{s=1}^q
               |L_F(1-s,\epsilon_{E/F}^{\,s})|
\end{equation}

For \(s\ge2\), the real character \(\chi=\epsilon_{E/F}^{\,s}\) has
finite conductor one and parity \(a=s\bmod2\) at every real place.
Use \(\Gamma_{\mathbf R}(z)=\pi^{-z/2}\Gamma(z/2)\).
Tate's functional equation for
\(|D_F|^{z/2}\Gamma_{\mathbf R}(z+a)^f L_F(z,\chi)\) relates \(z\) and
\(1-z\) by a factor of modulus one
\cite[1950 thesis, Main Theorem~4.4.1 and \S4.5]{tate-thesis}.
Reflection and duplication give
\(\Gamma_{\mathbf R}(s+a)/|\Gamma_{\mathbf R}(1-s+a)|
=2(s-1)!/(2\pi)^s\). Since
\(|D_F|=\operatorname{rd}_E^f\), the consecutive mass ratio for \(q\ge1\) is
\begin{equation}
 \label{eq:weighted-mass-ratio}
 \frac{\operatorname{mass}_{q+1}}{\operatorname{mass}_q}
   =\left(\frac{\operatorname{rd}_E^{q+1/2}q!}{(2\pi)^{q+1}}\right)^f
      L_F(q+1,\epsilon_{E/F}^{\,q+1}).
\end{equation}

\teamanchor{proof.weighted-definite-class-count}%
For an open subgroup \(K'\subseteq K_q^0\) with trivial rational class
stabilizers, the classes over \(u\) are \(\Gamma_u\backslash K_q^0/K'\).
The \(\Gamma_u\)-action on \(K_q^0/K'\) is free because the stabilizer of
\(kK'\) is conjugate to the rational stabilizer at \(uk\). Hence the
number of refined classes is
\begin{equation}
 \label{eq:weighted-definite-fine-count}
       [K_q^0:K']\operatorname{mass}_q .
\end{equation}
At rank one the real group and the full finite lattice stabilizer
are the compact subgroups used in the
\hyperlink{proof.norm-one-ideal-class-quotient}{ideal class quotient}.
The surjection from \(\mathrm{Cl}(E)\) gives at most \(h_E\) classes.
By Minkowski's bound
\cite[v3.08, Theorem~4.3, p.~70]{fitting-milne-ant}, each ideal class has an
integral representative of norm at most \(X_E=(4/\pi)^f\sqrt{|D_E|}\).
It follows that \(\operatorname{mass}_1\le h_E\le X_E^2\zeta_E(2)\).
By \eqref{eq:weighted-mass-ratio}, \(L_F(s,\epsilon_{E/F}^{\,s})\le\zeta(2)^f\)
for \(s\ge2\), and \(\log(q!)\le q\log(q+1)\), the log mass is bounded
above by a constant depending on \(d\) times \(fq^2\log x\) for
\(q\le2n_m\). Here \(\log\operatorname{rd}_E=O_d(\log x)\) and
\(\zeta_E(2)\le\zeta(2)^{2f}\).

If an integral level contains the principal subgroup of \(K_q^0\)
modulo the rational integer \(M\), refine it to the principal subgroup
of modulus \(M'=\operatorname{lcm}(M,g_0)\). The refinement has trivial
stabilizers by the \hyperlink{proof.weighted-free-level}{torsion-free
split level} at \(g_0\). Matrix reduction bounds its index in \(K_q^0\)
by \((M')^{2fq^2}\). Its classes surject onto those at the original level,
so their logarithmic count is bounded above by
\(O_d(fq^2(\log x+\log M'))\). In the applications below \(g_0\mid M\),
so \(M'=M\).
For the definite stages of Theorem~\ref{thm:short-integral-forms} take
\(M=gN\), including the final class-sum level on \(Y_m\) at the trivial
twist. Since \(f=O(x^{11}\log x)\), \(q\le n_m=O(x^{11/2})\) and
\(\log(gN)=O(m\log b)\), the logarithmic count is at most \(x^{36}\)
for large \(x\).

\subsection{Gaussian jet pairing and the archimedean height}
\teamanchor{proof.shared-gaussian-jet-pairing}%
Let \(Z_\rho\) be complex rectangular matrix variables, grouped into
blocks \(Z_b\) of \(D_b\) complex entries. Write \(s_{\rho,i}\) for
the singular values of \(Z_\rho\), in decreasing order. Let \(P\) be
a polynomial homogeneous of degree \(d_b\) in each block \(Z_b\), and
suppose
\[
 |P(Z)|^2\le A\prod_{\rho,i}s_{\rho,i}^{2\lambda_{\rho,i}},
 \qquad d_b=\sum_{\rho\in b,i}\lambda_{\rho,i},
 \qquad \lambda_{\rho,i}\ge0 .
\]
Let \(H\) be entire, with \(|H(Z)|\le M e^{\|Z\|^2/2}\), where the
norm is the Hilbert--Schmidt norm on all entries. With
\(P=\sum p_I Z^I\), \(H=\sum h_I Z^I\), and
\(\phi(u)=u\log u-u\) for \(u>0\), \(\phi(0)=0\), one has
\begin{equation}
\label{eq:shared-gaussian-jet-pairing}
 \left|\sum_I p_I I!h_I\right|^2
 \le A M^2 e^{\sum_{\rho,i}\phi(\lambda_{\rho,i})}
        \prod_{b:\,d_b>0} e(2d_b+2)^{2D_b}.
\end{equation}
Conjugating the coefficients of \(P\) preserves its bound, because
\(Z\) and \(\bar Z\) have the same singular values. Thus the same
estimate holds with \(\overline{p_I}\) in the pairing.

The factorial pairing is also the Gaussian integral
\[
 \sum_I p_I I!h_I=\pi^{-D}\int_{\mathbf C^D}
                  P(\bar Z)H(Z)e^{-\|Z\|^2}\,dZ ,
                  \qquad D=\sum_b D_b .
\]
The majorant makes the integral absolute. Angular integration in
each entry selects the Taylor monomial paired with each term of
\(P\), and radial integration gives the factorial.

Evaluate \(H\) at zero in each block of degree zero. In every
other block use \(\epsilon_b=(2d_b+1)^{-1}\) and the Gaussian
measure \(\pi^{-D_b}e^{-(1+\epsilon_b)\|Z_b\|^2}\,dZ_b\).
The squared norm of a monomial of degree \(d_b\) in this measure
is its factorial times \((1+\epsilon_b)^{-D_b-d_b}\).
Monomial orthogonality, Cauchy--Schwarz and the bound for \(H\)
give \(M^2\prod_b(1+\epsilon_b)^{D_b+d_b}\epsilon_b^{-D_b}\)
times the squared norm of \(P\) in the Gaussian measure of
parameter one. In its integral, the identity
\(\|Z_b\|^2=\sum_{\rho\in b,i}s_{\rho,i}^2\) leaves the factor
\(e^{-\epsilon_b\|Z_b\|^2}\) after bounding
\(r^\lambda e^{-(1-\epsilon_b)r}\) by
\((1-\epsilon_b)^{-\lambda}e^{\phi(\lambda)}\).
The residual integral gives \(\epsilon_b^{-D_b}\).
Since \((1+\epsilon_b)/\epsilon_b^2\le(2d_b+2)^2\) and
\(((1+\epsilon_b)/(1-\epsilon_b))^{d_b}\le e\), this proves
\eqref{eq:shared-gaussian-jet-pairing}.

\teamanchor{proof.shared-gaussian-jet-factorial}%
When the \(\lambda_{\rho,i}\) are integers, the same Gaussian
integral gives the bound
\begin{equation}\label{eq:shared-gaussian-factorial-bound}
 \left|\sum_I p_I I!h_I\right|
 \le M\sqrt A\,4^D 2^{d/2}
              \prod_{\rho,i}\sqrt{\lambda_{\rho,i}!},
             \qquad d=\sum_b d_b .
\end{equation}
For each singular value, the \(\lambda\)-th term of \(e^{s^2/2}\)
gives \(s^\lambda\le(2^\lambda\lambda!)^{1/2}e^{s^2/4}\).
After multiplication by the entire majorant, the remaining
Gaussian is \(e^{-\|Z\|^2/4}\), with integral \(4^D\) in the
normalization above. If \(P\) is constant the pairing reduces
to \(P H(0)\).

For a rectangular Schur substitution in unitary norms with
normalized highest vectors, the scalar matrix coefficient between
unit vectors has the bound in this estimate with \(A=1\) and
\(\lambda_{\rho,i}\) the row lengths. In fact in the exterior-power
column model, diagonal substitution contributes at most the product
of the first \(h\) singular values in each column of height \(h\).
A coordinate inclusion is isometric since it is unitary-equivariant
and preserves the normalized highest vector. Singular value
decomposition reduces a rectangular matrix to this diagonal and
inclusion. Scaling a block variable by a scalar \(c_\rho\) contributes
\(|c_\rho|^{2\sum_i\lambda_{\rho,i}}\) to \(A\).

\paragraph{The archimedean estimate for a definite edge.}
\teamanchor{proof.weighted-cm-jet-length}%
Put \(r_0=n_j n_{j+1}\), \(D_j=fr_0\), and
\(u=\log(g/\Omega)\).
\hyperlink{proof.weighted-cm-jet-transport}{Taylor transport}
at scale \(\overline{\pi_G}\mathrm{per}\) expresses the pairing of a
moved, normalized vacuum with a Schur matrix coefficient as the Taylor
pairing of the entire function \(H(Z)\) with the conjugate polynomial after permuting the
places. The polynomial argument is scaled by
\(c_\sigma'=\sigma(\overline{\pi_G})t_\sigma\), with
\(|c_\sigma'|^2=g/\Omega\).
The function \(H\) has the majorant \(M_j e^{\|Z\|^2/2}\),
\(M_j=\exp(C_d(\nu r_0+1)^2)\), by
\eqref{eq:weighted-cm-envelope}.

Choose unit input and dual test vectors in the conjugate Weyl
spaces, and use their coefficientwise preimages, with the place
permutation, for the scalar test on the original jet. The Hermitian
dual is taken in the actual conjugate metric. The test polynomial
has Schur row lengths \(\lambda_{j,\tau,i}\) and includes the
scale \(c_\sigma'\) above at each place.
In \eqref{eq:shared-gaussian-jet-pairing} use one block of \(D_j\)
entries and degree \(d_j=\sum_{\tau,i}\lambda_{j,\tau,i}\).
The squared scale factor is \(A=e^{u d_j}\). Thus for \(d_j>0\)
the squared operator norm is at most
\[
 M_j^2(2d_j+2)^{2D_j}
    \exp\left(1+\sum_{\tau,i}
        [\phi(\lambda_{j,\tau,i})+u\lambda_{j,\tau,i}]\right).
\]
For \(d_j=0\) use \(H(0)\). Since
\(\phi(\lambda)\le\log(\lambda!)\), the principal exponent
is bounded by \(\sum_{\tau,i}S(\lambda_{j,\tau,i})\).
The weight at height \(\kappa\) is
\(w_1(\tau)-\lfloor(\kappa+t+1)/2\rfloor\).
The other heights \(h> \kappa\), separated by \(t+1\), have
multiplicity at most \(2r^8\). There are at most \(m\) of them
in each diagram. It follows that the row lengths are at most
\[
  a\,1_{\{\tau\in\mathcal T,\ i=0\}}
       +w_0(\tau)1_{\{i<\kappa\}}+O(mr^8).
\]
At a top \(w_0(\tau)=a/x_1+O(N_1+r^8)\).
Since \(g/\Omega>1\) eventually, the increment
\(S(v+1)-S(v)=\log(v+1)+\log(g/\Omega)\) is positive
and \(O(\log b)\) for \(v\le2a\).
All the displayed lengths are at most \(2a\). Summing the
increments, the first row at each top costs an extra
\(O(a\log b/x_1)\), and the other increases have polynomial
size. In total,
\[
 \sum_{j,\tau,i} S(\lambda_{j,\tau,i})
   \le m\bigl(T S(a)+\kappa\sum_\tau S(w_0(\tau))\bigr)
        +O\bigl(mfa\log b/x_1+x^{O(1)}\bigr).
\]
The \(m f n_m\) row positions, \(\log b\), and
\(N_1,n_m\) have polynomial growth in \(x\).
The additional Gaussian logarithmic costs also sum to a polynomial
bound, since \(d_j\le 2afn_j\) gives
\(\log(2d_j+2)=O(\log b)\). The class counts over \(m\) stages,
the squared-norm loss from \(\Psi_1\), and the
\hyperlink{proof.weighted-projection-transfer}{projection and final
class-sum cost} all have polynomial bounds in the logarithm.
The \hyperlink{proof.weighted-terminal-branching}{terminal restriction}
adds \(-Ta\log N+2fb\log N+O(x^{70})\) to the logarithm.
Since \(m/x_1\to0\), \(m b/a\to0\), and \(\log N=O(m\log b)\),
the combined error is \(O_{d,\varepsilon}(fa\log b)\).
Thus if \(A\) bounds the logarithms of the squared norms of the input
values, the squared class-sum norm of \(\Theta_1 A_s\phi\) has logarithm
at most
\[
 A+m\bigl(T S(a)+\kappa\sum_\tau S(w_0(\tau))\bigr)
                -Ta\log N+O_{d,\varepsilon}(fa\log b)
\]
at every complex coefficient automorphism.

Write the prime-power contributions to the height as
\begin{align*}
   \operatorname{Ask}_p(v,\tau)
   &=\frac{1-\chi_d(p)}{2}
      \sum_{\substack{e\ge1\\e\text{ odd or }p=d}}
          (v/p^e-w([-p^e]\tau))_+,\\
   \gamma_p
   &= m\Bigl(\sum_{\tau\in\mathcal T}\operatorname{Ask}_p(a,\tau)
       +\kappa\sum_\tau\operatorname{Ask}_p(w(\tau),\tau)\Bigr).
\end{align*}
The term \(\operatorname{Ask}_p(v,\tau)\) vanishes at split primes.
For \(v\le a\) it also vanishes at \(p\ge x_1\). Since \(w(\tau)\le a\),
\(\gamma_p\) vanishes in both cases.
For \(v\le a\), summation of \(2\operatorname{Ask}_p(v,\tau)\log p\)
gives \(\operatorname{Ask}(v,\tau)\) by the weights of prime powers.
Insert the definitions of \(h_{\rm main}\) and \(\mathrm{rem}\).
The part left after subtracting
\(h_{\rm main}-m\,\mathrm{rem}+2\sum_p\gamma_p\log p\)
from the displayed main terms is
\(T\bigl(m(S(a)-\operatorname{MainAsk})-a\log N\bigr)\).
Since \(\log(a!)=a\log a-a+O(\log a)\),
\(S(a)-\operatorname{MainAsk}=a(\bar w+G)+O(\log a)\).
The lower endpoint of the window for \(\log N\) cancels the term
\(ma(\bar w+G)\), leaving an upper bound \(O_{d,\varepsilon}(fa\log b)\)
because \(G=O(\log b)\), \(T\le f\), and \(m\le a\).
All these errors fit in \(\mathcal B=fa(\log b)^3\) for large \(x\).
The logarithm of the squared class-sum norm therefore satisfies
\begin{equation}
\label{eq:weighted-A-chain-bound}
 \log\|\Theta_1 A_s\phi\|_\sigma^2
 \le A+h_{\rm main}-m\,\mathrm{rem}
             +2\sum_p\gamma_p\log p+\mathcal B .
\end{equation}

\paragraph{Collision counts and the loss budget.}
\teamanchor{proof.weighted-local-collisions}%
Call \(p\) small non-split when \(p<x_1\) and \(\chi_d(p)\ne1\).
At such a prime write \(c_p=\lceil\log_p m\rceil\) and
\begin{align*}
 \ell_p&=\frac{fa(\log b)^2}{p}
            \begin{cases}
                 m & (p\equiv \pm1\bmod m),\\
                 1 & (\text{otherwise}).
            \end{cases}\\
 e_p&=
 \begin{cases}
   3\ell_p & (p\text{ small non-split}),\\
   4mfb & (p=N),\\
   0 & (\text{otherwise}).
 \end{cases}
\end{align*}
These cases are disjoint. In the two residue classes \(p\equiv\pm1\bmod m\),
write \(p=mc\pm1\) with \(1\le c\le2x_1\), so \(m/p\le2/c\).
At the other small primes use the harmonic sum up to \(x_1\).
Multiplying each harmonic bound by \(\log x_1\) gives
\[
 \sum_{p<x_1} e_p\log p=O\bigl(fa(\log b)^2(1+\log x_1)^2\bigr).
\]
Also \(4mfb\log N=O(m^2fb\log b)\). Since
\((\log x_1)^2=(\log b)^{1/3}\) and \(m^2b\le4a\), these errors
total \(o(\mathcal B)\), in particular
\begin{equation}
\label{eq:weighted-A-loss}
                  \sum_p e_p\log p\le\mathcal B .
\end{equation}

For \(p\) small non-split, \(p\) is a unit modulo \(N_1\). To see this,
the primes dividing \(M\) are \(2,3,5,7,11\). For each of the odd
ones, \(d\equiv-1\pmod p\) and \(\chi_d(p)=(-d/p)=1\).
For \(2\) use \(d\equiv7\pmod8\). At \(p=d\) we have
\(d\equiv-1+M/2\pmod M\), so \(d^2\equiv1\pmod M\) and
\(-d^e\) is never \(1\bmod M\) for positive \(e\).

For an inert \(p\), write \(u_p=[-p]\in(\mathbf Z/N_1\mathbf Z)^\times\)
and let \(o_p\) be the order of its reduction modulo \(M\).
When \(e\) is odd, a top \(\sigma\) has \([-p^e]\sigma\) a top
exactly when \(o_p\mid e\).
We call an inert \(p\) served when \(p\not\equiv\pm1\bmod m\)
and \(o_p\) is odd and at most \(c_p\).
For any set \(I\) of infinite places, define
\(\operatorname{coll}_p(I)\) as the sum of \(a/p^e\) over the live
pairs \(e\ge1\) and \(\sigma\) for which both \(\sigma\) and
\([-p^e]\sigma\) are tops outside \(I\).
Here live means that \(e\) is odd or \(p=d\).
If all such \(e\) are at least \(e_0\), the sum is at most
\(2fa/p^{e_0}\) by the geometric series.
At an unserved prime this gives
\[
        m\operatorname{coll}_p(\varnothing)\le\ell_p .
\]
Indeed there is no collision for \(p=d\) or for even \(o_p\).
For \(p\equiv\pm1\bmod m\) use the bound with \(e_0=1\) and the
extra \(m\) in \(\ell_p\). In the remaining unserved case
use \(e_0=c_p+1\) and \(p^{c_p}\ge m\).

For a served \(p\), consider the finite places induced by the tops
at the given coefficient embedding \(j\). Write \(\lambda(\sigma)\)
for the place induced by \(j\circ\Phi_\sigma\).
Decomposition in the compositum \(E\) gives
\[
 \lambda(\sigma')\in
 \{\lambda(\sigma),\overline{\lambda(\sigma)}\}
   \quad\Longleftrightarrow\quad
      \sigma'\in\langle u_p\rangle\sigma .
\]
In fact the Frobenius generator, in the product Galois group of \(K\)
and the cyclotomic factor, is \((\operatorname{conj}_K,[p])\),
and complex conjugation is \((\operatorname{conj}_K,[-1])\).
Their product acts as \(u_p\) on the cyclotomic label. Its odd
powers interchange the two conjugate places, and its even powers
fix each. The places in a pair are distinct. Indeed the order of \(u_p\)
is divisible by \(m\), by reduction modulo \(2^s\). To see the
divisibility, put \(v=v_2(p^2-1)\). Since \(p\not\equiv\pm1\bmod m\)
and exactly one of \(p-1,p+1\) has \(2\)-valuation one,
\(v\le\log_2 m\). Applying \eqref{eq:weighted-short-orbit-valuation}
with \(h=2^{k-1}\) gives
\(v_2(p^{2^k}-1)=v+k-1\) for \(k\ge1\), so the order modulo \(2^s\)
is divisible by \(2^{s-v+1}\), hence by \(m\). In particular the
cyclotomic order of \(p\) is even and the Frobenius decomposition
group cannot contain complex conjugation: if \([p]^k=[-1]\)
for odd \(k\), then \(u_p^k=1\), contradicting the even order.

Since \(o_p\) is odd, multiplication by \(u_p^{o_p}\) pairs top
places inducing conjugate primes. Choose one prime from each
such pair, giving the marked set \(\Lambda\).
Let \(I=\{\sigma:\lambda(\sigma)\in\Lambda\}\).
For every live collision, one of the two places belongs to \(I\),
so \(\operatorname{coll}_p(I)=0\).
An orbit through a top reduces modulo \(M\) to a cyclic group
of odd order. It cannot contain \(-1\), so it contains no thick
place. Thus multiplication by \(u_p\) bijects the two halves of
each marked pair, preserving every \(w_j(\sigma)\).
If \(p\ge m\), then \(c_p=1\) and \(o_p=1\), so the entire marked
orbit consists of tops. These facts apply for each coefficient
embedding, including its composition with complex conjugation.

\paragraph{The lower exponent in one step.}
\teamanchor{proof.weighted-local-jet-count}%
Write \(B_{j,\sigma}\) for the number of boxes in columns of heights
different from \(1\) and less than \(n_{j+1}\) at step \(j\), and
\(r_{j,\sigma}\) for their number of columns.
The height-\(\kappa\) term and the polynomial bounds on higher
multiplicities give, uniformly in \(j<m\) and \(\sigma\),
\[
  \kappa w(\sigma)\le B_{j,\sigma}\le\kappa w(\sigma)+x^{60},
       \qquad r_{j,\sigma}\le w(\sigma)+x^{60}.
\]
For the lower bound, \(w_1(\sigma)\) includes \(3r^8\) in addition
to the rounded-up nominal weight, exceeding the term
\(\lfloor(\kappa+t+1)/2\rfloor\) subtracted at height \(\kappa\).
For the upper bounds all added boxes come from rounding by at
most \(N_1\), the stage-one gap, and \(O(m)\) polynomial-sized
columns of height at most \(n_m\).

For a prescribed \(I\), put \(t_\sigma=a1_{\sigma\in\mathcal
T\setminus I}\) and write \(\sigma'=[-p^e]\sigma\) for a live exponent.
The coupling count in the Schur jet estimate at \((\sigma,e)\) is
\[
 K_{\sigma,e}
  =\min(t_\sigma/p^e,r_{j,\sigma'}+t_{\sigma'})
     + r_{j,\sigma}/p^e+\min(B_{j,\sigma}/p^e,B_{j,\sigma'}).
\]
Let \(B_j=Ta+\sum_\sigma B_{j,\sigma}\), \(H_p=\lfloor\log_p B_j\rfloor\),
and \(\omega_p=(1-\chi_d(p))/2\). Put
\(\mathscr E_p=\{e\ge0:e\text{ odd or }p=d\}\).
The Schur jet exponent before the charges is
\[
 J_{p,j}(I)=\omega_p B_j
          \sum_{\substack{e\in\mathscr E_p\\e>0}}p^{-e}
      -\omega_p\!\sum_{\substack{e\in\mathscr E_p\\e\le H_p}}
                    \sum_\sigma K_{\sigma,e}
      -fn_{j+1}^3(H_p+1).
\]
Here \(K_{\sigma,0}\) uses \(\sigma'=[-1]\sigma\). The ramified
normal form admits a quadratic term and equal Frobenius powers,
so the coupling set includes zero when \(p=d\). The positive live
exponents give the factorial gain less the CM contribution per box.

\subsection{Integral theta germs and jet divisibility}
\teamanchor{proof.weighted-local-cm-germs}%
Use the marked model of \(\theta\) above, over the valuation ring
\(\mathcal O\) of \(\mathbf C_p\), with \(v_p(p)=1\).
Let \(X_0(z)=\wp(z+t_0)-\wp(t_0)\) and
\(Y_0(z)=(\wp'(z+t_0)-a_1X_0(z))/2\).
In the invariant differential coordinate \(z\) we have
\(Y_0=z+O(z^2)\) and \(X_0=z^2+O(z^3)\). The cubic and its derivative give
\[
 X_0\in\mathcal O[[Y_0]],\qquad
 Y_0'=1+3X_0^2-a_1Y_0 .
\]
The cubic solves for \(X_0\) because its derivative in \(X_0\) is a
unit at the marked point. The formula for \(Y_0'\) shows that \(d/dz\)
preserves \(\mathcal O[[Y_0]]\).

\teamanchor{proof.shared-marked-formal-height}%
Write \(K_\lambda\) for the completion selected by the coefficient
embedding. Translation by \(t_0\) identifies the marked chart with
the formal group at the origin. Work over a finite extension of
\(K_\lambda\) defining the good model, the marked point and the CM
action. For \(a\in\mathcal O_K\), the endomorphism extends over the
good model and is \(z\mapsto az\) in the invariant coordinate.
Each coefficient in \(Y_0(a z(Y_0))\) is polynomial in \(a\), so
coefficientwise limits extend this integral action to
\(\mathcal O_{K_\lambda}\), using the selected component at a split
prime.

This formal \(\mathcal O_{K_\lambda}\)-module has height one,
so a uniformizer acts in initial degree \(q_\lambda\) on
reduction, where \(q_\lambda\) is the residue cardinality.
Specialization preserves isogeny degree by constancy of the degree
of the pullback of the origin line bundle. At a split or
ramified prime, choose an integral CM element of valuation one
at \(\lambda\), and of valuation zero at its conjugate if split.
Its isogeny has degree with \(p\)-valuation one and reduces with
zero differential. Its inseparable degree is therefore \(p\),
which is its initial degree in the formal parameter on reduction.
At an inert prime an ordinary reduction would give a unital
action of \(\mathbf F_{p^2}\) on the one-dimensional geometric
\'etale \(p\)-torsion over \(\mathbf F_p\). This is impossible,
so \([p]\) has purely inseparable reduction of degree \(p^2\).
Any other local uniformizer differs by a unit, which acts
invertibly on the formal group. For the split, inert and ramified
cases the pairs of ramification index and residue cardinality are
\((1,p),(1,p^2),(2,p)\), respectively.

For \(0\ne\delta\in\mathcal O_K\) and \(\delta y\in\Lambda\), put
\(n_\delta=\delta\bar\delta\). Then
\begin{equation}
\label{eq:weighted-local-theta-isogeny}
 (U_y\theta)(\bar\delta z)=\theta(z)^{n_\delta}G_{\delta,y}(z),
 \qquad G_{\delta,y}\in\mathcal O[[Y_0]] .
\end{equation}
The two sides have the multiplier of a degree-\(n_\delta\) section.
The canonical multiplier
\(\exp(\pi i E_\Lambda(\bar\omega l,l))\) pulls back under
\(\bar\delta\) to its \(n_\delta\)-th power. The translation
phase is one since \(E_\Lambda(\bar\delta l,y)=E_\Lambda(l,\delta y)\)
is integral. The isogeny height ratio
\(H(\bar\delta z)/H(z)^{n_\delta}\) is bounded. This follows from the
section basis of the marked cubic, applied to the pullbacks of
\(\theta\) and \(s_\Lambda^2\), of degrees \(n_\delta\) and
\(2n_\delta\). Under doubling the ratio becomes its fourth power.
Since doubling on the complex uniformizing line is onto, its finite
positive supremum is one. The torsion-translation height calculation
above then gives
\(\lvert(U_y\theta)(\bar\delta z)\rvert_p\le H(z)^{n_\delta}\).

To read this bound in the formal ring, write the quotient by
\(\theta^{n_\delta}\) as \(P(X_0)+Y_0Q(X_0)\) in the section basis.
For any integral \(x\) whose reduction avoids the roots of
\(4x^3+a_1^2x^2+4x\), the two points above \(x\) have integral
\(Y_0\) values with unit difference. The discriminant polynomial
has nonzero reduction, including at \(p=2\) where \(a_1\) is a unit.
At these two points \(H/\lvert\theta\rvert_p=1\), so the two
quotient values give \(P(x),Q(x)\in\mathcal O\). If a polynomial had
a coefficient of negative valuation, divide by a coefficient of
least valuation and choose a residue outside the finite excluded
set and the roots of the resulting nonzero polynomial. This proves
that \(P,Q\) have integral coefficients and gives
\eqref{eq:weighted-local-theta-isogeny}. The same argument for an
even section of degree \(n_\delta\) gives a polynomial in \(X_0\)
alone of degree at most \(\lfloor n_\delta/2\rfloor\).

Put \(L=-\log\theta\) as a formal series, with \(L(0)=L'(0)=0\).
Logarithmic differentiation of the translated sigma function gives
\(L''=L_2+X_0\) for a constant \(L_2\).
The logarithmic derivative of \(G_{\bar a,0}\) is integral in
\(\mathcal O[[Y_0]]\) for \(0\ne a\in\mathcal O_K\), since
its constant term is one. Applying \(d/dz\) and evaluating at zero
gives \((a\bar a-a^2)L_2\in\mathcal O\). Subtract the readings for
\(a=\omega,\bar\omega\). As \(\omega+\bar\omega=1\), this proves
\(\sqrt{-d}\,L_2\in\mathcal O\).

For the nonsplit normal form take any prime \(p\) with \(\chi_d(p)\ne1\).
The congruence for \(d\) gives \(p\ge13\), since \(2,3,5,7,11\) split.
Put \(\omega_p=(1-\chi_d(p))/2\), and use \(k_p=2\) and \(\pi_0=p\)
at an inert prime, or \(k_p=1\) and \(\pi_0=\sqrt{-d}\) at \(p=d\).
Then \(q_0=p^{k_p}=\pi_0\bar\pi_0\) and \(v_p(\pi_0)=\omega_p\).
The \(Q\)-th roots of unity for \(Q=q_0-1\) are in \(K_p\)
with norm \(\zeta^{p+1}\).
The \hyperlink{proof.shared-marked-formal-height}{integral formal
action} allows the rotation-equivariant parameter
\[
 T_0(z)=\frac1Q\sum_{\zeta^Q=1}\zeta^{-1}Y_0(\zeta z)
          =z+O(z^{q_0}).
\]
This is an integral change of formal coordinate, and it and its
inverse \(Z(T_0)\) have only degrees \(1\bmod Q\).
The same height calculation gives initial degree \(q_0\) for the
uniformizer \(\pi_0\), also in the reduced \(T_0\) parameter.
If \(Z_{q_0}=[T_0^{q_0}]Z\), this says that
\((\pi_0-\pi_0^{q_0})Z_{q_0}\) is a unit.

Choose \(\varpi^Q=-1/Z_{q_0}\) and put \(\xi=\varpi^Q\).
We have \(v_p(\xi)=\omega_p\). Also \(Z'\) is integral since
\(dT_0/dz\) is an integral unit in the \(T_0\) parameter.
For \(j\ge2\), the coefficient in degree \(1+jQ\) of
\(\varpi^{-1}Z(\varpi X)\) has valuation at least
\(j\omega_p-v_p(1+jQ)\ge\omega_p\).
For \(2\le j\le4\), \(1+jQ\) is prime to \(p\). For \(j\ge5\),
\(1+jQ<p^{(j-1)\omega_p}\) follows at \(j=5\) from \(p\ge13\)
and then by induction. Thus this series is integral and is
\(X-X^{q_0}\) modulo \(\xi\). Its compositional inverse
\(S(X)=T_0(\varpi X)/\varpi\) is integral and satisfies
\[
          S(0)=0,\qquad S-S^{q_0}=X\pmod{\xi}.
\]

Let \(L^\flat\) be the part of \(L\) in degrees \(p+1\bmod Q\).
The same rotation average proves \(W_0=\exp(L^\flat-L)\in
\mathcal O[[T_0]]\). In fact
\(\exp(a\bar a L(z)-L(az))\) is an integral unit of constant term
one by \eqref{eq:weighted-local-theta-isogeny}, and this persists
under the coefficientwise limit \(a\to\zeta\).
Taking the \(-\zeta^{-(p+1)}\)-th power preserves integrality
by the integral binomial series, since the exponent is in
\(\mathbf Z_p\). Multiplying these powers over all rotations
and taking the \(1/Q\)-th power proves the assertion.

For the exponent, first use
\eqref{eq:weighted-local-theta-isogeny} for \(\pi_0\) and the
even section \(\theta(\pi_0 z)\). The quotient is \(R(X_0)\),
where \(\deg R<q_0/2\), and it equals
\(\exp(q_0 L-L(\pi_0 z))\). In degrees \(n<q_0\) all
coefficients of \(q_0 L-L(\pi_0 z)\) have valuation at least
\(\omega_p\). Indeed \(X_0\) in these degrees has integral
coefficients, since \(T_0=z\bmod z^{q_0}\). For \(3\le n<q_0\),
\(v_p(n(n-1))\le\omega_p\), and the degree two uses the integral
bound on \(\sqrt{-d}L_2\). The factor \(q_0-\pi_0^n\) for \(n\ge2\)
has valuation at least \(2\omega_p\). The exponential in the same
range is one modulo \(\pi_0\), by
\(v_p(r!)\le (r-1)/(p-1)\). Because \(X_0=z^2+\cdots\),
successively reading the coefficients of degrees \(2j<q_0\)
shows that \(R-1\) has all coefficients divisible by \(\pi_0\).
Its logarithm is then in \(\pi_0\mathcal O[[T_0]]\), again by
the factorial bound, since \(R(0)=1\).
Taking degrees \(p+1\bmod Q\) gives
\[
  q_0 L^\flat-L^\flat(\pi_0 z)
   =\pi_0 T_0^g(\lambda+T_0^Q H_0(T_0)),\qquad
  g=\begin{cases}p+1 & (k_p=2),\\2 & (k_p=1),\end{cases}
\]
where \(\lambda\in\mathcal O\) and \(H_0\in\mathcal O[[T_0]]\).
Rotation equivariance \(T_0(\zeta z)=\zeta T_0(z)\) preserves the
congruence classes of degrees.

Write \(c_\varpi=\varpi^{p+1}/p\) and
\(\Xi(X)=-c_\varpi^{-1}L^\flat(\varpi X)\).
Dividing the last identity by \(-q_0 c_\varpi\) shows that
\((1-\pi_0^n/q_0)[X^n]\Xi\) is integral and congruent to
\(\lambda_p[X^n]S^g\) modulo \(\xi\), with
\(\lambda_p=-\pi_0\varpi^g\lambda/(q_0c_\varpi)\in\mathcal O\).
The factor multiplying \(\lambda\) has valuation zero.
For \(n\ge3\), \(1-\pi_0^n/q_0\) is one modulo \(\xi\).
\teamanchor{proof.generator-valuation-discriminant}

Degrees zero and one vanish, and degree two vanishes in the inert
case. At the ramified prime \(1-\pi_0^2/q_0=2\) and
\([X^2]S^2=1\). Therefore \(\Xi\) is integral and
\begin{equation}
\label{eq:weighted-local-cm-germ}
 \Xi\equiv
 \begin{cases}
   \lambda_p S^{p+1} & (k_p=2),\\
   \lambda_p(S^2-X^2/2) & (k_p=1)
 \end{cases}
 \pmod{\xi}.
\end{equation}
In the inert case \(\lambda_p\) is a unit. For this, set
\(h_j=[z^{p-1}]X_0^j\) and reduce modulo the maximal ideal
of \(\mathcal O\). The coefficients in degree \(p-1\) of
\((X_0^jX_0')'\) vanish, since
\([z^p](X_0^jX_0')\) is integral. The cubic gives
\[
 (X_0^j X_0')'=(4j+6)X_0^{j+2}
                +(j+1)a_1^2 X_0^{j+1}+(4j+2)X_0^j .
\]
If \(h_1\) vanished on reduction, then \(h_0=0\) and the
recurrence would force \(h_{(p-1)/2}=0\), since \(4j+6\) is prime
to \(p\) for \(0\le j\le(p-5)/2\). But \(h_{(p-1)/2}=1\).
Now \([X^{p+1}]\Xi=-h_1/(p+1)\).

For a torsion class \(y\bmod\Lambda\) of order prime to \(p\), choose a
positive integer \(n\) prime to \(p\) with \(ny\in\Lambda\).
Apply \eqref{eq:weighted-local-theta-isogeny} at
\(z=\varpi X/n\), using \(\delta=n\). This gives
\[
 (U_y\theta)(\varpi X)
    =V_y(X/n)\exp\!\bigl(n^2c_\varpi\Xi(X/n)\bigr),
 \qquad V_y\in\mathcal O[[X]] .
\]
The factor \(V_y\) is the product of the rescaled \(G_{n,y}\)
and \(W_0^{n^2}\); both are integral after scaling because
\(T_0(\varpi X)=\varpi S(X)\). The unit variable rescaling
and the exponent scalar depend only on \(n\).
We have \(v_p(n^2c_\varpi)=1/(p-1)-\omega_p\) in both cases.
At a ramified prime \(X=S-S^p\) modulo \(\xi\), so
\(\lambda_p(S^2-X^2/2)=
\lambda_p(2S^{p+1}-S^{2p}+X^2/2)\) modulo \(\xi\).
This is the ramified shape used in the tensor calculation, with
\(2p=p+p^{k_p}\).

\begin{lemma}[Weak approximation in the unitary group]
\label{lem:unitary-weak-approximation}
\teamanchor{proof.unitary-weak-approximation}%
Let \(E/F\) be a quadratic extension of number fields and \(U\)
the unitary group of a nondegenerate Hermitian form. Then
\(U(F)\) is dense in \(\prod_{v\in S}U(F_v)\) for every finite set
\(S\) of places of \(F\).
\end{lemma}

\begin{proof}
The Cayley map \(A\mapsto(1+A)(1-A)^{-1}\) on the
\(F\)-vector space of skew-Hermitian matrices has inverse
\(g\mapsto(g-1)(g+1)^{-1}\) when \(1+g\) is invertible.
Such \(g\) are dense at each place. Indeed multiply a given
\(g\) by central norm-one scalars tending to one and avoid the
finitely many forbidden scalar values in each field factor.
There are infinitely many choices near one, given by the same
Cayley map on small skew-Hermitian scalars. This also works in the
two factors of a split algebra. Pull nonempty local open
conditions back to this chart, and use weak approximation in
the skew-Hermitian vector space to meet them simultaneously.
\end{proof}

\paragraph{The normalized products and the source gauge.}
\teamanchor{proof.weighted-local-source-gauge}%
The same one-variable model applies to the standard-data module
in the placed Weyl coordinates. Write \(\nu=N_1\), \(s_1=s_0/u_0\),
\(\mathfrak a_0=E\cap\alpha\widehat{\mathcal O}_E\), and use
\(L=r_\infty(\mathfrak a_0)\) and \(\eta\) from the vacuum construction.
We first construct a tight frame with frame constant \(M_p'^2\)
in \(\mathfrak a_0\), where \(M_p'\) is an integer prime to \(p\).
List each vector with its multiplicity. For \(p\nmid\nu\) use
\(M_p'=\nu\) and the powers of \(\zeta\), each repeated \(\nu\)
times, as in the original vacuum calculation.

For \(p\mid\nu\) write \(A_0=(d+1)/4\), \(\nu'= \nu/p^{v_p(\nu)}\),
\(r_0=\nu/p\), \(\zeta_p=\zeta^{r_0}\). All primes dividing
\(\nu\) divide \(A_0\). There is an integer \(z_0\) with
\(A_0z_0^2+z_0+1\equiv0\bmod\nu\). Indeed
\(u\mapsto A_0u^2+u\) is injective modulo \(\nu\), since the
difference at \(u,v\) is \((u-v)(1+A_0(u+v))\) with the second
factor a unit. Put \(t_1=\bar\omega+A_0z_0\) and
\(c_1=t_1\nu'/\nu\). Use the list
\[
  w_{jkh}=\zeta^j\bigl(1_{k=0}\zeta_p^h
                   +c_1(\zeta_p^h-\zeta_p^k)\bigr),
      \qquad 0\le j<r_0,\quad 0\le k,h<p.
\]
These vectors lie in \(\mathfrak a_0\). On the denominator
side of \(\alpha\) at a prime over \(p\), this uses
\[
  v_p\bigl(\Phi_\nu'(\zeta)\bigr)+v_p(\zeta_p-1)
       =v_p(\nu).
\]
In fact the prime-to-\(p\) cyclotomic factor is unramified and
the different of the \(p^u\)-part is generated by
\(\Phi_{p^u}'(\zeta_{p^u})\), of valuation \(u-1/(p-1)\),
by differentiating
\((X^{p^u}-1)/(X^{p^{u-1}}-1)\).
On the opposite side \(\bar\omega\) vanishes modulo the prime
and \(\bar t_1\) is a unit. Since
\(t_1\bar t_1=A_0(A_0z_0^2+z_0+1)\), \(t_1\) is divisible
by \(p^{v_p(\nu)}\) there. At every other prime
\(\nu'/\nu\) is a unit.

For two embeddings \(\sigma,\tau\), the sum over \(h,k\) of
\(\Phi_\sigma(w_{jkh})\overline{\Phi_\tau(w_{jkh})}\)
vanishes if their \(\zeta_p\) values differ, by geometric sums.
If the values agree, that sum is
\[
 p(1+c_1+\bar c_1+2p c_1\bar c_1)
      \Phi_\sigma(\zeta)^j\overline{\Phi_\tau(\zeta)^j}.
\]
The sum over \(j\) then vanishes unless \(\sigma=\tau\).
The common diagonal value is
\[
 M_p'=\nu(1+c_1+\bar c_1+2p c_1\bar c_1)
     =\nu+\nu'(1+2A_0z_0)
           +2p(\nu')^2 t_1\bar t_1/\nu .
\]
It is a positive integer congruent to \(\nu'\) modulo \(p\).
Repeating this list \(M_p'\) times gives the desired identity
\(\sum_i \Phi_\sigma(w_i)\overline{\Phi_\tau(w_i)}
=(M_p')^2\delta_{\sigma\tau}\).

Use the forms
\[
   L_{i,c}(Z)=\frac{\Omega_0}{M_p'\eta}
         \sum_\tau\overline{\Phi_\tau(w_i)}Z_{\tau,c}
\]
in each matrix coordinate \(c\). With \(\prod_{i,c}\theta(L_{i,c})\),
the trace-dual identity \(\mathfrak a_0\bar{\mathfrak a}_0
=\mathfrak D_{E/K}^{-1}\), the frame identity and the canonical
multiplier give the same construction on \(M_p' L\) as the
\hyperlink{proof.weighted-vacuum-projection}{original vacuum construction}
on \(\nu L\). Let \(F\) be its finite Weil vector. Its evaluation
at zero is one. This product recovers the previously normalized
vacuum with integral coefficients, as follows. Expand \(F\) in the
translates of the normalized vacuum indexed by
\((M_p')^{-1}L/L\) in each coordinate, and for each translate
apply the inverse translation followed by the projection to the
vacuum. This projection averages the multiplier-normalized
translations from \(L/M_p'L\). Multiply its output by the value
at zero of the corresponding translated vacuum and sum. The
result is \(F(0)\) times the normalized vacuum. Each value used
as coefficient is integral by the established vacuum bound, and
the averaging denominator is a power of \(M_p'\).
Every phase is a root of unity, and each shift in the formula
is integral after multiplication by \(M_p'\) in the raw finite
coordinates. This also proves the expansion with the density of
rational finite translations used in the original construction.

A datum in \(\mathrm{Std}_\delta\) is an integral linear combination
of finite translates of this normalized vacuum whose vectors become
integral above \(p\) after multiplication by \(\delta\).
For each term of the vacuum recovery choose a rational finite
translation \(\alpha^{-1}\gamma\) with the same value as the
actual translating operator on \(F\). This is possible by smoothness
and weak approximation, while retaining integrality above \(p\)
after multiplication by \(M_p'\delta\).
After multiplication by some integer \(n'\) prime to \(p\),
\(n'M_p'\delta\gamma\) belongs to \(\mathfrak a_0\).
Under the rational Heisenberg formula the elliptic torsion argument
is \(-\Omega_0\operatorname{Tr}_{E/K}(\gamma\bar w_i)/M_p'\).
Thus \(n\delta y_{i,c}\in\Lambda\) with \(n=n'(M_p')^2\)
prime to \(p\). Take a common multiple of these \(n\)'s in each finite
sum. In the normalized jet of scale \(c_0\,\mathrm{per}\), the
linear coefficients after reading by \(j_p\) are
\begin{equation}
\label{eq:weighted-local-frame-coefficients}
 z_{\tau i}=j_p\!\left(\frac{c_0s_1}{M_p'}
                               \overline{\Phi_\tau(w_i)}\right).
\end{equation}
In the short lifts the kernel scale has scalar \(c_0=\bar\pi_G\).
At a small nonsplit \(p\) prime to the twist take \(\delta=1\).
Such \(p\) is prime to \(\nu\) and to \(g_0g_1N\).
Consequently \(s_1,c_0,M_p'\) are all \(p\)-adic units and
\eqref{eq:weighted-local-cm-germ} gives the elliptic factors of
each standard-data summand a common exponent. Use
\(\beta=j_p(c_0s_1/M_p')\) in the tensor calculation, absorbing
the common unit \(1/n\) from the germ into \(\beta\).

For every \(p\), \(j_p(s_1\overline{\Phi_\tau(w_i)})\) is integral.
To see this, the finite splitting-character valuation formula on
\(\alpha\) reads the product of the local absolute values of
\(\alpha\) through \(j_p\Phi_\tau\operatorname{conj}\). This
formula follows by taking a power of the ideal of \(\alpha\)
which is principal and using the infinity type on its generator.
The absolute values of \(\alpha\) in the product are all equal.
They are one for \(p\nmid\nu\), and for \(p\mid\nu\) every
weight reading lies on the same chosen quadratic side and the
relative different valuation is constant there.
Since \(s_0^f=\chi_{\mathrm{fin}}(\alpha)^{-1}\) and \(u_0\)
is a unit, \(|j_p(s_1)|_p\) is the inverse of that common value.
Now \(w_i\in\mathfrak a_0\) proves the claim.

For the ordinary source-gauge bound, the operator \(d(d/dz)\), with
\(d\) the fixed prime, preserves \(\mathcal O[[Y_0]][L',\theta]\).
It sends \(L'\) to \(d(L_2+X_0)\) and \(\theta\) to
\(-dL'\theta\), with \(dL_2\in\mathcal O\) by the logarithmic
derivative calculation. Every member of the algebra has integral
constant term. It follows from \eqref{eq:weighted-local-theta-isogeny}
that all derivatives of \((U_y\theta)(\bar\delta dz)\) at zero
are integral when \(\delta y\in\Lambda\). Replace \(\delta\) by
\(n\delta\) for each product above, which changes no absolute
value. The multivariable chain rule and
\eqref{eq:weighted-local-frame-coefficients} show that a homogeneous
differential polynomial of degree \(B\) with integral coefficients
has value bounded by
\[
               \left|j_p\!\left(\frac{c_0}{\bar\delta d}\right)\right|_p^B .
\]
The integral Schur jet polynomials have this degree with \(B\)
equal to the number of boxes below the target rank. This gives the
bound on coefficient vectors at the identity.

For arbitrary source and target arguments, use rational unitary
changes to make both arguments integral at all places above \(p\).
Apply Lemma~\ref{lem:unitary-weak-approximation} to the open
conditions that the new arguments lie in the local lattice
stabilizers. Rational equivariance transports the two Weyl
gauges exactly. Integral unitary changes preserve
\(\mathrm{Std}_\delta\). In Lemma~\ref{lem:finite-vacuum-overlap}
take the standard finite lattice of the Hom space. Above \(p\)
the move preserves it, so the translating cosets are integral
there, the index is prime to \(p\), and the determinant of the
intersection basis is a unit at all places over \(p\). Its
algebraic Weil character is therefore a \(p\)-adic unit.
The two additional character values in the paired action are units
for the same reason. Heisenberg covariance carries the integral
condition on \(\delta x\) through these changes.
With a marked diagonal inserted on the target, the same calculation
leaves the diagonal action on the target tableau and determinant
character. Each tableau entry then contributes the absolute value
of its diagonal coordinate, which is the charge calculation in
the marked chain.

Away from \(N\), the good datum \(\Psi_\vartheta\) for a twist
of level norm prime to \(p\) gives
standard data with \(\delta=\pi_G\) and \(c_0=\bar\pi_G\).
The ratio per box is \(\lvert j_p(1/d)\rvert_p\).
At \(N\), the last-column cut uses the same source-gauge
calculation after clearing the last-column translation at the
places over the quadratic place induced by \(j_N\).
Take \(\delta=\omega-c\), where \(c\in\mathbf Z\) has the same
residue as \(\omega\) at that place. This clears the simple poles
there, and \(\bar\delta\) is a unit at \(j_N\) because
\(\omega-\bar\omega=\sqrt{-d}\) and \(N\nmid d\).
Also \(\bar\pi_G\) is a unit at \(j_N\), so the derivative gauge
has unit bound per box. Before that derivative bound, the
residue-modulus averaging is cleared by \(N^{2f n_j n_{j+1}}\).
This contributes at most \(N^{fb}\) per lift.

\paragraph{Frobenius on a marked frame.}
\teamanchor{proof.weighted-local-frame-frobenius}%
For any nonsplit prime \(p\), take a coefficient embedding
\(j_p:\mathbf C\hookrightarrow\mathbf C_p\) and an element
\(\xi\) of valuation \(\omega_p=(1-\chi_d(p))/2\).
Use the live exponents \(\mathscr E_p\), the odd positive
integers for inert \(p\) and all nonnegative integers for \(p=d\).
Let \(w_i\in E\) be integral at the places above \(p\) and let
\(c_i\) be integer multiplicities with
\(\sum_i c_i\Phi_\tau(w_i)\overline{\Phi_{\sigma'}(w_i)}
=l\,1_{\tau=\sigma'}\).
Put \(z_{\sigma i}=\beta j_p(\overline{\Phi_\sigma(w_i)})\)
for a common integral scalar \(\beta\).
For \(e\in\mathscr E_p\), raising the conjugate embedding
to the \(p^e\)-th power modulo \(\xi\) gives the embedding
\(\Phi_{[-p^e]\sigma}\) at the same reading. On \(K\), odd
Frobenius cancels conjugation for inert \(p\), and at \(p=d\)
the two embeddings agree modulo \(\xi\) since
\(v_p(\sqrt{-d})=v_p(\xi)=1/2\). On the cyclotomic factor
Frobenius acts on the \(N_1\)-th roots of unity, with \(p\nmid N_1\).
The two integer rings give the full local tensor product, so
these checks apply to every \(w_i\). The frame identity gives
\begin{equation}\label{eq:weighted-local-frame-frobenius}
 \sum_i c_i z_{\sigma i}^{p^e}z_{\tau i}
 \equiv l\beta^{p^e+1}1_{\tau=[-p^e]\sigma}\pmod{\xi}.
\end{equation}
In the same notation the geometric sums give
\begin{equation}\label{eq:weighted-live-prime-powers}
 \frac{1}{p-1}-\rho_p
   =\omega_p\sum_{\substack{e>0\\ e\in\mathscr E_p}}p^{-e},
 \qquad
 \rho_p=\frac{\omega_p}{p^{k_p}-1}.
\end{equation}
For inert \(p\) the sum is \(p/(p^2-1)\) and \(\omega_p=1\).
For \(p=d\) all positive powers occur and \(\omega_p=1/2\).

\paragraph{The tensor and Schur calculations for the charged jets.}
\teamanchor{proof.weighted-local-jet-algebra}%
At each small nonsplit prime use the normalized elliptic factors
of \eqref{eq:weighted-local-cm-germ}, with
\(v_p(\varpi)=\rho_p\), \(v_p(\xi)=\omega_p\), and
\(v_p(\alpha_p)=1/(p-1)-\omega_p\).
The \hyperlink{proof.weighted-local-source-gauge}{placed product}
gives \eqref{eq:weighted-local-frame-coefficients}, with the common
unit rescaling included in \(\beta\).
Apply \eqref{eq:weighted-local-frame-frobenius} with \(c_i=1\)
on the frame with repetitions. Its cyclotomic denominators
are units at \(p\).
For \(L_{i,c}=\sum_\sigma z_{\sigma i}X_{\sigma,c}\), where
\(c\) is a matrix coordinate, the identity gives modulo \(\xi\)
\[
 \sum_{i,c} L_{i,c}^{p^e}L_{i,c}
      = l\beta^{p^e+1}\sum_{\sigma,c}
               X_{\sigma,c}^{p^e}X_{[-p^e]\sigma,c}.
\]
In particular the matrix coordinate \(c\) agrees at both ends of a
coupling. Substitutions with zero constant term that kill the
couplings on the right through degree \(B_j\) also kill the exponent
of the product modulo \(\xi\) in these degrees. To see this,
iterate \(S=X+S^{p^k}\) in the truncated ring to write
\(S(L)=\sum_{r\ge0} L^{p^{kr}}\). Each term in the sums of
\(S(L)^{p+1}\) and \(S(L)^{p+p^k}\) is a Frobenius power of
\(\sum_{i,c}L_{i,c}^{p^e}L_{i,c}\) with a live \(e\).
When \(k=2\) the two indices of its Frobenius powers differ by
an odd integer. When \(k=1\) their difference can be zero, and
the quadratic term of the ramified germ also uses \(e=0\). Terms with \(e>H_p\)
have degree greater than \(B_j\). Because
\(v_p(\alpha_p\xi)=1/(p-1)\) and
\(v_p(r!)\le r/(p-1)\), the exponential after any such
substitution has integral coefficients through degree \(B_j\).
The integral factors and their common unit rescaling preserve this
property. It passes to the expansion of a standard datum by the
ultrametric inequality.

For the Schur calculation use \(n=n_j\), \(n'=n_{j+1}\), and let
\(\kappa_{\sigma,h}\) be the number of columns of height \(h<n'\) in
the jet. Fix a target tableau \(\eta\) and integral \(n\)-row matrices
\(Y_\sigma\). The flag test is the product \(P_Y(Z)\) of the minors of
\(Z_\sigma Y_\sigma\) on the rows of the target columns and
the first \(h\) columns. The coefficient of a source tableau in the
expansion of this product in the source flag basis is the
corresponding Schur polynomial. This expansion also includes the
common determinant power at the source when full source columns occur.
Its coefficient estimates follow from the estimates of
\(P_Y(\partial)\Theta(0)\) for all integral \(Y\). Indeed, the flag
basis polynomials reduce to linearly independent polynomials over
the residue field. With a diagonal leading-term order their leading
monomials record the multiset in each row of the standard tableau,
which determines its filling. Multiplying by a common determinant
power preserves independence. If a coefficient had smaller valuation
than the claimed bound, division by a coefficient of minimal
valuation would give a nonzero polynomial over the infinite residue
field, with a nonzero value at the reduction of some integral \(Y\).
This would contradict the bound for that flag test.

Write \(y_{\sigma,a}\in\mathcal O^n\) for column \(a\) of \(Y_\sigma\).
We can change the first \(h\) directions at \((\sigma,h)\)
by an integral \(h\)-by-\(h\) matrix \(M_{\sigma,h}\) at controlled
determinant cost. A congruence on each changed row of a matrix,
given by a linear form on that row with modulus \(q_0\in\mathcal O\),
costs at most \(v_p(q_0)\). For one form pick a row with a
nonzero value of minimal valuation, subtract multiples of it from
the other rows, then multiply the chosen row by \(q_0\). If all
values vanish the identity suffices. Previously imposed congruences
survive integral row operations.

For a live \(e\), the desired pairing of directions \(u,v\) at
\(\sigma,\sigma'=[-p^e]\sigma\) is
\(\sum_a u_a^{p^e}v_a\equiv0\pmod{\xi}\).
When the restrictions are put on \(u\), use linear forms with
\(p^e\)-th roots of the coefficients and modulus
\(\xi^{1/p^e}\). Taking the \(p^e\)-th power modulo \(\xi\)
recovers the pairing. When the restrictions are put on \(v\),
use modulus \(\xi\). The following choices cover every
pair of heights except those with first height one and either
\(\sigma\in I\) or both second height one and \(\sigma'\in I\).
\begin{itemize}
\item For first height one outside \(I\), either require its sole
change coefficient to be a multiple of \(\xi^{1/p^e}\) or impose
one pairing congruence on each relevant partner height against
the initial height-one source direction. The two costs are
\(t_\sigma/p^e\) and \(r_{j,\sigma'}+t_{\sigma'}\).
\item For first height different from one and second height one,
put one congruence on the first height against the initial
height-one direction of the partner. This costs \(r_{j,\sigma}/p^e\).
\item For both heights different from one, clear all the
coefficients in each row of the change matrix on one side. Take
the smaller of the two costs \(B_{j,\sigma}/p^e\) and \(B_{j,\sigma'}\).
\end{itemize}
The costs in this list are in units of \(v_p(\xi)=\omega_p\)
and count each change matrix once for every column of its height.
In the last case clearing the coefficients means requiring each
entry of the matrix row to be divisible by the relevant modulus.
In the other cases where a pairing is imposed, the opposite
height-one change is a scalar times its initial direction.
All these congruences can be imposed together using the same
matrices, so that
\[
  \sum_{\sigma,h}\kappa_{\sigma,h}\,v_p(\det M_{\sigma,h})
     \le \omega_p\sum_{\substack{e\in\mathscr E_p\\e\le H_p}}
                     \sum_\sigma K_{\sigma,e}.
\]

For an exempt pair, use the prescribed charges \(g_{\sigma,h}(b)\)
with a positive charge at one end for each common matrix row \(b\).
In that row take independent variables for the changed directions
at all heights, multiplying the direction from height \(h\) by
\(p^{g_{\sigma,h}(b)}\). The substitution made from these rows kills
the live couplings modulo \(\xi\). For a nonexempt pair the
direction pairing vanishes modulo \(\xi\). For an exempt pair it
is multiplied by at least one factor of \(p\). Apply the preceding
product-integrality argument to this substitution and the common
factor \(\varpi\). Applying the product of determinant derivatives
in the new variables multiplies the original flag test by
\(\varpi^{B_j}p^{c(\eta)}
  \prod_{\sigma,h}\det(M_{\sigma,h})^{\kappa_{\sigma,h}}\),
where \(c(\eta)\) is the sum of charges in the target tableau.
This follows by the chain rule and multilinearity of each determinant
in the \(h\) direction slots. The number of variables is at most
\(fn'^3\), since it is the sum over \(\sigma,h<n'\) of \(n'h\).
Every derivative monomial has degree \(B_j\). Its factorial
multiplier has valuation at least
\(B_j/(p-1)-fn'^3(H_p+1)\), by the base-\(p\) digit formula
for each factorial. Subtracting the valuations of the scaling
factors proves that every jet entry has valuation at least
\[
 (1/(p-1)-\rho_p)B_j
    -\omega_p\!\sum_{\substack{e\in\mathscr E_p\\ e\le H_p}}
                 \sum_\sigma K_{\sigma,e}
    -fn'^3(H_p+1)-c(\eta)=J_{p,j}(I)-c(\eta).
\]
The last equality uses \eqref{eq:weighted-live-prime-powers}.

For the nonheight-one part of the exponent, the difference
\(B_{j,\sigma}/p^e-\min(B_{j,\sigma}/p^e,B_{j,\sigma'})\)
is bounded below by
\(\kappa(w(\sigma)/p^e-w(\sigma'))_+-x^{60}\).
If \(\sigma\in\mathcal T\setminus I\) and \(\sigma'\notin\mathcal
T\setminus I\), the first minimum in \(K_{\sigma,e}\) similarly
costs at most \(x^{60}\) beyond the ask for these height-one boxes.
If both are tops outside \(I\), charging \(a/p^e\) covers the
whole shortfall from this ask. If \(\sigma\in\mathcal T\cap I\),
the first minimum is zero and the height-one part contributes
all of \(a/p^e\). For \(e=1\), its excess over
\((a/p-w(\sigma'))_+\) is at least \(a/x_1\).
Outside the tops the height-one part is zero.

The remaining term \(r_{j,\sigma}/p^e\) in the coupling count
is at most \((a/x+x^{60})/p\). For \(e>H_p\) we have \(p^e>B_j\ge a\)
and \(w(\sigma')\ge a/x_1>1\), so the asks vanish. The corresponding
terms in the first sum in \(J_{p,j}(I)\) are nonnegative.
Finally \(H_p+1=O(\log b)\) uniformly in \(p\),
since \(\log B_j=O(\log b)\) and \(p\ge2\).
The per-place error per exponent, including the factorial
rounding penalty, is bounded by
\[
  2x^{60}+(a/x+x^{60})/p+n_{j+1}^3=O(a/(pm))
\]
uniformly for \(p<x_1\). Here \(x_1=b^{o(1)}\) and \(a\ge xb\).
At \(p=d\), the quadratic term of
\eqref{eq:weighted-local-cm-germ} contributes the zeroth coupling.
For its partner \(\sigma'=[-1]\sigma\), at most one place is thick and at most
one is a top, since their respective classes are \(-1\) and \(1\)
modulo \(M\). The first minimum is at most \(r_{j,\sigma'}\) if
\(t_\sigma\ne0\), and the last minimum is bounded by the number
of boxes at the thin place. It follows that
\[
   K_{\sigma,0}
       \le 2(a/x+x^{60})+\kappa a/x_1+x^{60}
       = o(a/(dm)).
\]
Here \(d\) is fixed, \(m\le2\sqrt{x}\), and \(x_1\) dominates every
fixed power of \(x\).
Summing over \(e\le H_p\) absorbs this error in
\(fa(\log b)^2/(pm)\) for large \(x\).
We obtain
\begin{equation}
\label{eq:weighted-A-jet-count}
 J_{p,j}(I)\ \ge\
 \frac{\gamma_p}{m}-\operatorname{coll}_p(I)
       +\omega_p\#(\mathcal T\cap I)\frac a{x_1}
       -\frac{fa(\log b)^2}{pm}.
\end{equation}

\subsection{The marked operators and relative index}
\teamanchor{proof.weighted-local-hecke-chain}%
Fix a coefficient embedding \(j_p:\mathbf C\hookrightarrow\mathbf C_p\), a
twist of level norm prime to \(p\), and the good datum of the same
seesaw. Use \(M_p\) for the module of columns integral at \(j_p\).
For \(p\ne N\), use the
\hyperlink{proof.weighted-local-source-gauge}{source gauge
calculation} on the translations allowed in \(\Psi_\vartheta\).
It gives the factor \(|j_p(1/d)|_p\) per box, which is one
when \(p\ne d\).
Off \(N\), the final restriction preserves the integral gauge
because the branching matrix is integral and its extra scalar is a
unit. Since \(d<x_1\) for large \(x\), this proves the required
bound outside \(\{N\}\cup\{p<x_1:\chi_d(p)\ne1\}\).

At a small non-split prime, using \(I=\varnothing\) in
\eqref{eq:weighted-A-jet-count} and the plain class sum gives
\[
 v_{j_p}\big(B^\mu_{\vartheta,\Psi}(\phi)\big)
 \ \ge\ \gamma_p-\ell_p-m\operatorname{coll}_p(\varnothing)
             \qquad(\phi\in M_p\cap\mathcal C_{\rm ram}).
\]
For a form, a lower bound on \(v_{j_p}\) means the same lower bound on
every coordinate in the transported Weyl lattice at every argument.
At an unserved prime this is at least \(\gamma_p-2\ell_p\),
with no index cost. At any small non-split prime the trivial
scalar correction \(p^{s_p}\), where
\(s_p=\lceil2mfa/p\rceil\), gives valuation at least
\(\gamma_p-\ell_p\) on the image of \(p^{s_p}M_p\), by the
geometric-series bound for unrestricted collisions.
Before restricting to \(Y_m\), the estimates hold on all of
\(M_p\). We can therefore add the two source images before restriction.

For \(p\) served, use the marked set chosen above and put
\[
 A_\lambda=a\#\{\tau\in\mathcal T:\lambda(\tau)=\lambda\},\qquad
 \Delta_p=c_p f(n_m+c_p),\qquad
 Y_\lambda=p^{A_\lambda}T_{\lambda,c_p}.
\]
Here \(T_{\lambda,i}\) is the spherical operator for the double coset
of \(\operatorname{diag}(pI_i,I)\) at \(\lambda\).
It acts at a split place of \(E\) over \(p\), away from the
chosen and level places. The marked place is spherical for each
stage kernel because its vacuum and characters are unramified,
and it lies away from the twist primes.

\begin{lemma}[A product over finite subspaces]
\label{lem:finite-subspace-product}
\teamanchor{proof.finite-subspace-product}%
For a vector space \(\mathcal K\) of dimension \(D\) over
\(\mathbf F_q\),
\begin{equation}\label{eq:finite-subspace-product}
 \sum_{U\subseteq\mathcal K}(-Y)^{\dim U}q^{\binom{\dim U}{2}}
                       =\prod_{i=0}^{D-1}(1-q^iY).
\end{equation}
\end{lemma}

\begin{proof}
Fix a hyperplane. An \(i\)-plane lies in it or meets it in an
\((i-1)\)-plane, with \(q^{D-i}\) extensions for each such
\((i-1)\)-plane. Including the factor \(q^{\binom i2}\) makes
the recurrence multiplication by \(1-q^{D-1}Y\). At \(D=0\)
both sides equal one.
\end{proof}

\paragraph{The split Hecke polynomial on the spherical kernel.}
\teamanchor{proof.weighted-local-hecke-vacuum}%
Let \(w=\lambda\) be the marked split
place with residue order \(q=q_\lambda\), and let \(n<n+k\) be the
source and target ranks. Give each maximal compact subgroup volume
one. For rank \(v\), write
\[
  P_{v,w}(X)=\sum_{i=0}^v(-X)^i q^{\binom i2}T_{w,i}.
\]
The double coset for \(T_{w,i}\) consists of the minuscule
modifications of index \(q^i\). A representative \(g_U\) can be
chosen integral with valuation of determinant \(i\) and reduction
kernel \(U\), as \(U\) runs through the \(i\)-planes of the
residue vector space. To see the coset parametrization, lift a basis
adapted to \(U\) and multiply the \(U\)-coordinates by a uniformizer.
The lattice \(g_U^{-1}\mathcal O_w^v\) is the inverse image of \(U\)
in \(\varpi_w^{-1}\mathcal O_w^v/\mathcal O_w^v\).
It determines the left compact coset, and \(g_U^{\mathsf t}\)
gives the corresponding right compact coset.

Use the split matrix realization of the same local Weil kernel,
with matrix variable \(A\) of size \((n+k)\)-by-\(n\).
The vacuum has integral support in this matrix variable.
The action on the target replaces \(A^{\mathsf t}\) by
\(A^{\mathsf t}g_U^{-1}\) and multiplies the integral-box
indicator by \(\alpha^{\dim U}\). On the source at the
conjugate place it replaces \(A\) by \(Ag_U^{-1}\) and
multiplies by \(\zeta^{\dim U}\).
Here \(\alpha=q^{n/2}\chi_S(\varpi_w)\) and
\(\zeta=q^{(n+k)/2}\chi_T(\varpi_w)\).
These scalars are the splitting characters times
\(|\det g_U|^{-n/2}\) and \(|\det g_U|^{-(n+k)/2}\),
respectively. In each case the translated indicator is supported on
integral \(A\) with \(U\) in the kernel of the corresponding residue
matrix. This follows by testing the linear map on
\(g_U^{-1}\mathcal O_w^v\).

For a residue matrix of rank \(r\), summing the two Hecke polynomials
therefore gives \(\prod_{i<n+k-r}(1-q^i\alpha X)\) on the target
and \(\prod_{i<n-r}(1-q^i\zeta X)\) on the conjugate source.
Here \eqref{eq:finite-subspace-product} is applied to the two
residue kernels with \(Y=\alpha X\) and \(Y=\zeta X\).
Factoring the first \(k\) terms separates the two polynomials
at each residue matrix. In the theta pairing,
change variables by each source representative to move its
inverse action on the kernel to the source vector. The source
double coset at the conjugate place is the inverse double coset
at \(w\), since the two actions on the split unitary group are
inverse transpose. In the resulting paired terms \(g_U\) can be
replaced by \(g_U^{\mathsf t}\): they lie in the same double coset,
the source vector is fixed by the compact subgroup on the right,
and the lift is invariant under its action on the left by the
source vacuum. The resulting equality for the actual stage lift
\(L\) and every spherical vector \(u\) is
\[
 P_{n+k,w}(X)Lu
 =\prod_{i<k}(1-q^i\alpha X)\,
       L\big(P_{n,w}(q^k\alpha\zeta^{-1}X)u\big).
\]
The unramified characters give the required compact invariance of
the datum and the lift.

On arrow \(e\) the rank twists put the same base-change character
\(\chi_{e+1}\) on both sides, so \(q^k\alpha/\zeta=q^{k/2}\).
The common character value at a uniformizer is a \(p\)-adic unit.
To see this, raise the prime to a power principal in the ray
class group for the character conductor. The character identity on
its generator computes the valuation, divided by that power, as
the signed sum of its weight over the two halves of the marked
pair. The bijection by \(u_p\) preserves the weights and gives zero.
Finite-order factors also have valuation zero.
For the chain \(C_{j+1}\) of the first \(j+1\) lifts use the
variable \(X=-Uq^{(n_{j+1}-n_e)/2}\) at stage \(e\).
The coefficient of \(U^i\) at that stage is
\[
  y_e(i)T_{\lambda,i},\qquad
  y_e(i)=q^{(n_{j+1}-n_e)i/2+\binom i2}.
\]
Iterating the polynomial equality gives
\(P_{n_{j+1},w}(-U)C_{j+1}
 =G(U)C_{j+1}P_{n_0,w}(-Uq^{(n_{j+1}-n_0)/2})\).
The product \(G\) contains the factors
\[
  1+Uq^{i+(n_e+n_{j+1}-n_{e+1})/2}\chi_{e+1}(\varpi_w),
  \qquad 0\le e\le j,\quad 0\le i<n_{e+1}-n_e .
\]
It has integral coefficients and constant term one. The recurrence
for its reciprocal gives integral coefficients. Extracting degree
\(c_p\) from \(G(U)^{-1}P_{n_{j+1},w}(-U)\) transfers the
operator \(y_0(c_p)T_{\lambda,c_p}\) across the chain.
With \(q=p^{2h_\lambda}\), one has \(h_\lambda\le f\) by
\([E:\mathbf Q]=2f\), and
\[
 v_p(y_0(c_p))=
    h_\lambda\bigl((n_{j+1}-n_0)c_p+c_p(c_p-1)\bigr)
 \le\Delta_p .
\]
Multiplying the extracted identity by \(p^{\Delta_p}/y_0(c_p)\)
keeps the coefficients integral. They depend on the ranks and
the chain characters at \(\lambda\), which agree for every term
of \(\Psi_\vartheta\).

Before moving the operators across the chain, consider a Hecke
translate of a stage datum at each \(\lambda\in\Lambda\), of index
at most \(c_p\). Its diagonal representative has \(p\) in a set
\(J_\lambda\) of at most \(c_p\) coordinates and \(1\) in the
others. Right and left compact factors preserve the gauges.
In the transported gauge the two corresponding powers are
reciprocal at paired embeddings. For \(\sigma\in I\), charge each
height-one box whose index is outside \(J_{\lambda(\sigma)}\).
At the conjugate half charge every box with index in the same
\(J_{\lambda(\sigma)}\). These charges cover each exempted
coupling in the jet estimate since live partners induce
conjugate primes. At the marked half, the diagonal change of
gauge pays one power of \(p\) for each box in \(J_\lambda\).
For height one this fills the complement of the charged boxes,
costing a total of \(A_\lambda\) at that prime. For the other
columns it costs at most \(c_p\) per column because a tableau
column has distinct entries. At the conjugate half the reciprocal
gauge cancels the charges in \(J_\lambda\). The determinant
exponents cancel between the two halves by the same balancing
of stage weights. Thus a single step increases the gauge by
at most
\[
     p^{\,\sum_{\lambda\in\Lambda}A_\lambda+
              c_p\sum_{\sigma\in I}r_{j,\sigma}-J_{p,j}(I)}.
\]
This uses the local covariance of the normalized Schur kernel in
the transported Weyl gauge.

The coefficient extraction permits the operator \(Y_\lambda\)
to be moved from the initial column across the first \(j+1\)
lifts to a modification of the \(j\)-th datum. In that modification
replace the \(\lambda\)-translate by a finite linear combination
of translates of index at most \(c_p\) and multiply by
\(p^{A_\lambda-\Delta_p}\). Its coefficients are integral.
Thus the gauge cost \(A_\lambda\) in the last display is replaced
by \(\Delta_p\). For distinct marked primes, the operators commute
with each other and the modifications off their own places.
Their target Hecke operators commute with the level actions on
the vacuum data, so the modified joint sum still has the plain
class-sum estimate. Equivariance of the lift moves the modified
target action from the kernel into the target form. With
\(Y=\prod_{\lambda\in\Lambda}Y_\lambda\), induction on the chain
length now shows that applying all the modifications, one per
stage, gives the original chain applied to \(Y^m\phi\).
The resulting total exponent of the gauge is at most
\[
        \sum_{j<m}\left(
          \#\Lambda\,\Delta_p+c_p\sum_{\sigma\in I}r_{j,\sigma}
                                        -J_{p,j}(I)\right).
\]

The sign estimate uses that every \(\sigma\in I\) is thin.
If \(p<m\), then \(c_p(a/x_1+x^{60})=O(a/(pm))\)
uniformly because \(x_1\) dominates every fixed power of \(x\).
If \(p\ge m\), then \(c_p=1\) and these \(\sigma\) are tops.
In both cases \(\#\Lambda\,\Delta_p=O(fa/(pm))\) uniformly, by
the polynomial bounds on \(f,n_m,c_p\) and \(x_1=b^{o(1)}\).
Therefore
\[
 \#\Lambda\,\Delta_p+c_p\sum_{\sigma\in I}r_{j,\sigma}
 \ \le\ \frac{\ell_p}{m}+\#(\mathcal T\cap I)\frac{a}{x_1}
\]
for all large \(x\).
Here \(\omega_p=1\) and \(\operatorname{coll}_p(I)=0\).
Substituting \eqref{eq:weighted-A-jet-count} proves that
the output on \(Y^m M_p\) has valuation at least
\(\gamma_p-2\ell_p\).

\paragraph{Recombination and the served-prime index.}
\teamanchor{proof.weighted-local-index-dispatch}%
Over a valuation ring, a recombination of a tuple is a matrix
with entries in the ring acting on the tuple, with cost
\(v_p(\det)\). If \(M\) is a finite free module and \(A\)
is an integral square matrix invertible over the fraction field,
any tuple in \(M\) can be recombined into \(AM\) at cost at most
\(v_p(\det A)\). To see this, put the tuple in the columns of
\(X\). Perform elementary row and column operations over the
valuation ring to diagonalize \(A^{-1}X\), after initially
multiplying by a common denominator. Such diagonalization
follows by moving an entry of least finite valuation to the
first position, using it to clear its column and row, and
inducting. Scale the columns at each negative-valuation
diagonal entry by its inverse. The sum of the negative
valuations in absolute value equals the negative valuation of
the corresponding maximal minor in the diagonal form. All
minors of the original matrix have valuation at least
\(-v_p(\det A)\), by complementary minors for \(A^{-1}\)
and Cauchy--Binet. The same holds after integral row and column
operations. This proves the cost bound.
The argument uses only finite matrices, including when
\(\mathcal O_{j_p}\) is nondiscrete.

If \(X\) and \(Y\) preserve \(M\), costs for recombining into
\(XM+p^s M\) and \(YM+p^s M\) add for \(XYM+p^s M\).
Indeed first recombine into \(x_i=Xu_i+p^s v_i\).
Next perform the second recombination on the tuple \(u_i\)
and apply that same matrix to the tuple \(x_i\).
The new error is in \(p^s M\), and the determinants multiply.
Similarly one can pull back a recombination by evaluating a
linear map on a tuple and using its recombination matrix on
the original tuple.

\paragraph{The marked operator in the actual column coordinates.}
\teamanchor{proof.weighted-local-marked-edges}%
Fix a served \(p\), a coefficient embedding \(j_p\), and its
marked set \(\Lambda\). Use \(k=\kappa\), \(r_p=c_p\),
and \(C=\dim_{\mathbf C}\mathcal C\). For \(\lambda\in\Lambda\),
let \(L_\lambda\) be the length of the top cycle in
\(\{\lambda,\bar\lambda\}\). This length is the order of \(u_p^{o_p}\),
where \(u_p=[-p]\), so \(\operatorname{ord}(u_p)=o_p L_\lambda\).
It is even, since \(m\) is a power of two, \(m\mid
\operatorname{ord}(u_p)\) and \(o_p\) is odd. Write
\(\tau_i=u_p^{o_pi}\tau_0\), with \(\tau_0\) inducing \(\lambda\).
Read \(W_\lambda=\mathcal O_{E,\lambda}\) through
\[
 g_i=j_p\Phi_{\tau_i}\quad (i\text{ even}),\qquad
 g_i=j_p\Phi_{\tau_i}\operatorname{conj}\quad (i\text{ odd}).
\]
The arithmetic Frobenius \(\Phi_{u_p}\circ\operatorname{conj}\)
acts by \([p]\) on the cyclotomic factor and by conjugation on \(K\).
Since \(o_p\) is odd, its \(o_p\)-th power takes \(g_i\) to \(g_{i+1}\).
Put \(P=p^{o_p}\) and \(q_\lambda=P^{L_\lambda}\).
Unramifiedness gives \(g_{i+1}(a)\equiv g_i(a)^P\bmod p\mathcal O_{j_p}\)
for \(a\in W_\lambda\) by reducing first modulo \(pW_\lambda\).
Since \(4\mid\operatorname{ord}(u_p)\), this is also the order of
\(\Phi_{u_p}\circ\operatorname{conj}\), and
\(\#(W_\lambda/pW_\lambda)=q_\lambda\). The two marked halves have
\(L_\lambda/2\) letters each, so \(A_\lambda=aL_\lambda/2\).

Let \(X\) be the definite class set at the stage-zero level and
\(K_\lambda=\mathrm{GL}_k(W_\lambda)\). The group
\(K_\lambda\) may be used to choose representatives of the finite
parahoric cosets in the completed local group. Put
\[
 d_\lambda=\operatorname{diag}(pI_{r_p},I),\qquad
 \mathscr P=K_\lambda\cap d_\lambda K_\lambda d_\lambda^{-1}.
\]
Choose the class representatives \(\rho_x\) integral above \(p\),
using rational unitary changes as in the source-gauge calculation.
Their components at \(\lambda,\bar\lambda\) can be made the
identity by a right level element supported on this split pair.
They give \(M_p\) by arbitrary integral Weyl values on \(X\),
since the class stabilizers are trivial and the level is integral
above \(p\). The level contains the supported maximal compact
at \(\lambda,\bar\lambda\), as \(p\) is away from the chosen
and level primes. Haar mass one gives the Hecke action as a sum
over the right compact cosets of \(K_\lambda d_\lambda K_\lambda\),
indexed by \(b\in K_\lambda/\mathscr P\).

An edge \(e=(x,b)\) replaces the \(\lambda\)-component of \(\rho_x\)
by \(b d_\lambda\), with conjugate inverse transpose at
\(\bar\lambda\) and no change elsewhere. Let this new adele be
\(\gamma_e\rho_{o(e)}u_e\), with \(\gamma_e\) rational unitary and
\(u_e\) in the stage-zero level. At \(\lambda\) this gives
\(\gamma_e^{-1}=h_e d_\lambda^{-1}b^{-1}\) for
\(h_e\in K_\lambda\). At the other places over \(p\) outside
the paired places, the rational part is integral invertible.
Both edge parametrizations used below are bijective. One is the
original \((x,b)\). For the other, suppose two edges have the
same \(o(e)\) and the same coset
\((h_e^{\mathsf t})^{-1}\mathscr P\).
Then \(d_\lambda h_e^{-1}h_{e'}d_\lambda^{-1}\) is integral
invertible, by the definition of \(\mathscr P\) and transposition.
Hence \(\gamma_e\gamma_{e'}^{-1}\) is integral invertible at
the split pair. Away from the pair its comparison between
\(\rho_x\) and \(\rho_{x'}\) is in the level because the origins
are equal. The supported maximal compact puts the comparison
in the level everywhere. Thus \(x=x'\), and freeness gives
\(\gamma_e\gamma_{e'}^{-1}=1\). The equation at the split pair
then gives \(b^{-1}b'\in\mathscr P\). The second parametrization is
injective, and the two finite sets have equal size.

Let \(J\) index the degree-\(a\) monomials in \(k\) variables in
each letter, and let \(H\) index the Weyl tableaux outside the
cycle. The integral stage-zero Weyl basis consists of these
\(J\times H\) indices. For the letters define the polynomial
substitution action \(\rho\) by the symmetric powers of \(g_i(h)\)
at even \(i\) and of \(g_i(h)^{-\mathsf t}\) at odd \(i\).
In the monomial substitution matrix the entry at
\((\alpha,\beta)\) is the coefficient of \(z^\alpha\) in the
substitution of \(z^\beta\) by the columns of the base matrix.
Thus the coefficient action on the Weyl evaluation vector is
the transpose of the substitution matrix for the transposed
base matrix. The height-one columns identify the tableau and monomial
indices on the original integral Weyl basis.

Let \(\mathrm{dep}(\beta)\) be the degree in the variables
outside the first \(r_p\) at even letters and in the first \(r_p\)
at odd letters. Set \(D_p=\operatorname{diag}(p^{\mathrm{dep}(\beta)})\).
The summand of \(Y_\lambda=p^{A_\lambda}T_{\lambda,c_p}\)
along \(e\), on the cycle and the other tableaux respectively, is
\[
                 \bigl(\rho(h_e)D_p\rho(b^{-1})\bigr)^{\mathsf t}
                              \otimes U_e,\qquad
                 U_e\in \mathrm{GL}_{|H|}(\mathcal O_{j_p}).
\]
Indeed at an even letter, transpose followed by conjugation of
\(\gamma_e\) gives \(\gamma_e^{-1}\). The \(p\) per box changes
\(d_\lambda^{-1}\) to \(p d_\lambda^{-1}\).
At an odd letter the transpose reads
\(\gamma_e^{\mathsf t}\) through the redirected embedding and keeps
\(d_\lambda\). The off-cycle factors are integral invertible
because their top readings see only places outside the pair,
and the other stage-zero factors are trivial.
The formula proves that \(Y_\lambda M_p\subseteq M_p\) and
identifies the marked operator on all the columns.

\paragraph{The truncated colength of the marked operator.}
\teamanchor{proof.weighted-local-marked-colength}%
Put
\[
 \mathfrak c=L_\lambda a\left(P^{-2r_p}+\frac{r_p^2}{kP}\right),
 \qquad c_0=k^2 o_p L_\lambda,\qquad A_0'=L_\lambda c_0 .
\]
Write \(\mathcal O=\mathcal O_{j_p}\) in this paragraph, choose
\(w\in\mathcal O\) with \(w^2=p\), and put
\(\Delta=\operatorname{diag}(w^{\mathrm{dep}(\beta)})\).
Let \(M_*\) be the integral space of edge coefficients \(v\) for
which \(\Delta\rho(g)\Delta^{-1}v\) is integral for every
\(g\in K_\lambda\). Over the residue field, let \(\mathcal D_j\)
be the space of polynomials in the specified degrees all of whose
\(\rho(g)\)-translates have zero coefficients in depths below \(j\).

\paragraph{The depth sum for the marked residue cycle.}
\teamanchor{proof.weighted-local-depth-sum}%
For the served cycle \(0<2r_p\le k\). Use the residue field \(\mathbb F\) of \(\mathcal O_{j_p}\) and
the marked residue field \(\mathbf F_{q_\lambda}\), with embeddings
\(\sigma_i=\overline{g_i}\) and \(\sigma_{i+1}=\sigma_i^P\).
Here and below the latter notation means raising each output to
the \(P\)-th power. Write \(R=r_p\) within this paragraph, and
\(\ell=L_\lambda\), so \(q_\lambda=P^\ell\) and \(\ell\) is even.
Use variable indices \(0\le b<k\) in each letter \(i\bmod\ell\).
Call \(v=(b,i)\) deep if \(b\ge R\) at even \(i\) or \(b<R\)
at odd \(i\). Give a deep variable the weight \(1/\kappa_v\), where
\[
                  \kappa_v=
       \begin{cases}P & (b<2R),\\ P^{2R} & (b\ge2R),\end{cases}
\]
and give every other variable weight zero. Denote the set of
degree-\(a\)-in-each-letter monomials by \(J\).
We prove that if \(0\ne F\in\mathcal D_j\), then \(F\) contains
a monomial of weight at least \(j\).

Replace all shallow variables by independent indeterminates
\(u_{b,i}\). The resulting polynomial \(f\) in the deep variables
is nonzero over \(L=\mathbb F(u_{b,i})\).
Let a matrix \(A(y)\) over \(\mathbf F_{q_\lambda}\) have arbitrary
entries \(y_{cb}\) in the positions
\[
       (c,c+R),\quad (c,b)\text{ with }2R\le b<k,
                                \qquad 0\le c<R,
\]
and zero entries elsewhere. Choose lifts with this same support
over \(W_\lambda\), so their squares vanish and \(g=I+A(y)\)
is invertible there. The corresponding action of \(g^{-1}\)
on a deep variable, after specializing the shallow variables,
is \(Z_v\mapsto Z_v-z_v(y)\) with
\[
 \begin{aligned}
 z_{b,i}(y)&=\sum_{c<R}u_{c,i}\sigma_i(y_{cb})
                       &&(i\text{ even},\ b\ge R),\\
 z_{c,i}(y)&=-\sum_{b\ge R}u_{b,i}\sigma_i(y_{cb})
                       &&(i\text{ odd},\ c<R).
 \end{aligned}
\]
Unspecified \(y_{cb}\) in the sums are zero.
Indeed the base matrix of \(g^{-1}\) in the substitution
is \(I-A(y)\) at even letters and \(I+A(y)^{\mathsf t}\)
at odd letters. All the shifted coefficients involve only
shallow variables. Since \(gF\) has depth at least \(j\) and
\(F=g^{-1}(gF)\), the polynomial \(f\) belongs to the \(j\)-th
power of the point ideal of \(z(y)\) in \(L[Z_v]\) for every
such \(y\).

For each letter \(i\) and distant column \(b\ge2R\) use the
\(R\) integers \(0\le h<2R\) for which \(i-h\) is even.
Frobenius gives the simultaneous equations
\[
  z_{b,i-h}(y)^{P^h}
              =\sum_{c<R}u_{c,i-h}^{P^h}\sigma_i(y_{cb}).
\]
Their coefficient matrix is invertible over \(L\). A monomial
in its determinant has for each \(c\) exactly one factor
\(u_{c,i-h}^{P^h}\) and therefore determines \(h\) from its
exponent, even if some \(i-h\) coincide modulo \(\ell\).
Distinct permutations give distinct monomials. For the paired
position \((c,c+R)\) at even \(i\), divide \(z_{c+R,i}(y)\)
by \(u_{c,i}\). At odd \(i\), subtract the already recovered
distant entries from the equation for \(z_{c,i}(y)\) and divide
by \(-u_{c+R,i}\). In both cases the coefficient is nonzero.
It follows that every \(\sigma_i(y_{cb})\) is the evaluation at
\(z(y)\) of a polynomial with coefficients in \(L\) and all
monomial weights below one. The powers used for distant
columns have weight \(P^h/P^{2R}<1\), and for the paired
positions the degree-one terms have weight \(1/P\).
In particular the points \(z(y)\) are distinct, since the
entries of \(y\) can be read at any fixed \(i\).

For each deep variable \(v=(b,i)\), raising \(z_v(y)\)
to the power \(\kappa_v=P^h\) gives a linear combination of
the entries at letter \(i+h\), with coefficients in \(L\).
Therefore for each \(v\) there is a polynomial \(H_v\) all of
whose monomials have weight below one such that
\[
                 G_v=Z_v^{\kappa_v}-H_v(Z)
\]
vanishes at all these points. There are
\(q_\lambda^{R(k-2R+1)}\) points. The product of the
\(\kappa_v\) is exactly this number. In each even letter there
are \(R\) near and \(k-2R\) distant deep variables, and in
each odd letter there are \(R\) near and no distant deep
variables. Their product thus has exponent
\(\ell R(k-2R+1)\) in \(P\).

For \(j>0\), impose the jets of order below \(j\) at all these
points. The Chinese remainder theorem gives a surjective
jet map, because the \(j\)-th powers of distinct point ideals
are comaximal. Reduce products \(Z^\alpha G^\gamma\)
by substituting \(Z_v^{\kappa_v}=G_v+H_v\) whenever
\(\alpha_v\ge\kappa_v\). In each expanded term the weight of
the part \(Z^\alpha\) strictly decreases, and
\(\lvert\gamma\rvert+\sum_v\alpha_v/\kappa_v\) never increases.
The reduction terminates because the weights are rational
with fixed denominators. Modulo the common jet kernel the
products with \(0\le\alpha_v<\kappa_v\) and
\(\lvert\gamma\rvert<j\) therefore span. Their number is
\(\prod_v\kappa_v\) times the number of monomials of degree
below \(j\) in the deep variables, exactly the dimension
of the jet target. Thus they are independent there.
If every monomial of \(f\) had weight below \(j\), reduction
would express \(f\) itself as a linear combination of those
products. Since its jets vanish, every coefficient in that
expression would be zero, which contradicts \(f\ne0\).
The case \(j=0\) is automatic. Specializing the shallow variables
preserves the weights of the deep parts. Hence a monomial of weight
at least \(j\) in \(f\) comes from one of the same weight in \(F\).

For each \(j\), projection to the coefficients of monomials of
weight at least \(j\) is therefore injective on \(\mathcal D_j\).
After summing these dimension bounds for \(1\le j\le M\),
each monomial is counted at most its weight. The mean exponent
in any variable is \(a/k\) by symmetry within its letter.
Thus
\[
 \sum_{j=1}^M\dim_{\mathbb F}\mathcal D_j
    \le |J|\frac{a}{k}
       \left(\frac{\ell R}{P}
                  +\frac{\ell(k-2R)}{2P^{2R}}\right)
    \le |J|\,\ell a\left(P^{-2R}+\frac{R^2}{kP}\right).
\]
The last bound is \(\mathfrak c |J|\).

For the adjoint pairing take the diagonal matrix
\(B_{\beta\beta}=p^{A_0'}/\prod_i\binom a{\beta_i}\)
on \(\mathcal O^J\), where
\(\binom a{\beta_i}=a!/\prod_b\beta_{bi}!\).
It has integral complementary diagonal
\(B'\) with \(BB'=p^{A_0'}I\).
Indeed \(a<q_\lambda\) and Legendre's formula give
\(v_p(\binom a{\beta_i})\le k\log_p q_\lambda\le c_0\),
by bounding the carry at each power of \(p\) by \(k\).
The tensor symmetric pairing gives
\(B\rho(g^{\mathsf t})=\rho(g)^{\mathsf t}B\),
by realizing polynomials in each letter as symmetric tensors
with the induced bilinear form. The monomials in that form have
squared weights \(\binom a{\beta_i}^{-1}\).

\paragraph{The edge average at the served prime.}
\teamanchor{proof.weighted-local-edge-average}%
In the marked cycle put
\[
 \begin{gathered}
 L=L_\lambda,\quad n=a,\quad r=r_p,\quad \ell_0=L/2,\quad
 F=o_pL,\quad P=p^{o_p},\quad q=P^L=p^F,\\
 A_0'=Lc_0,\quad c_0=k^2F,\quad c=5A_0',\quad T_0=3kc .
 \end{gathered}
\]
Write \(\iota_s\) for the embedding \(g_s\) of \(W_\lambda\) into
\(\mathcal O\), and \(\mathbf k\) for the residue field of \(\mathcal O\).
The marked action \(\rho\) uses the Frobenius cycle
\(\iota_{s+1}\equiv\iota_s^P\bmod p\mathcal O\).
Let \(G\) be the block diagonal subgroup of \(K_\lambda\) with blocks
of sizes \(r,k-r\).
We use the integral pairing
\(\langle v',v\rangle=v'^{\mathsf t}Bv\) of that calculation,
so \(\rho(g^{\mathsf t})\) is adjoint to \(\rho(g)\).

For an adjacent root \((b,b+1)\) and a letter \(i\) define the linear
defect on real exponent vectors by
\[
 d_{i,b}(\beta)=\beta_{u_i,i}
   +\frac{\sum_s P^{[s-i]_L}\epsilon_s
        (\beta_{b+1,s}-\beta_{b,s})}{q-1},
 \qquad
 \epsilon_s=(-1)^s,\qquad
 u_i=\begin{cases}b+1&i\text{ even},\\ b&i\text{ odd}.\end{cases}
\]
The notation \([s-i]_L\) uses the representative in \([0,L-1]\).
Put \(d_i=d_{i,r-1}\). Define \(\mathscr C\) by requiring all
coefficients of \(\rho(g)v\) at \(d_i(\beta)>3T_0\), for all
\(g\in G\) and \(i\), to lie in \((w^c)\).
Define \(\mathscr D\) over \(\mathbf k\) by the same requirements
with zero as the coefficient ideal. We construct an integral
matrix \(V\) satisfying
\[
 \begin{gathered}
     M_*+w^c\mathcal O^J\subseteq\mathscr C,\qquad
     V\mathcal O^J\subseteq\mathscr C,\\
     \langle v',Vv\rangle\equiv p^{A_0'}\langle v',v\rangle
                   \pmod{w^c}\quad(v'\in M_*,\ v\in\mathcal O^J),\\
     w^{c-1}v\in\mathscr C\ \Longrightarrow\ \bar v\in\mathscr D,\qquad
     [K_\lambda:\mathscr P]\dim_{\mathbf k}\mathscr D\le(1+\theta_0)|J|.
 \end{gathered}
\]
The size bounds used below are
\[
 Lkn(\ell_0+2)+n+k<P^{\ell_0},\qquad
 2(k+1)\le T_0,\qquad 8LkT_0P^{2r}\le\theta_0 n .
\]
For the served primes, \(P^{\ell_0}=q^{1/2}\ge13^{m/2}\)
dominates \(a\) times the polynomial factors in \(x\).
Also \(T_0\) is polynomial in \(x\), \(P^{2r}=b^{o(1)}\),
\(\theta_0^{-1}=m^2 f\) is polynomial in \(x\), and \(a\ge xb\).
These give the displayed bounds uniformly using the same scale as
the marked-colength calculation.

\paragraph{The root filtration on the marked columns.}
\teamanchor{proof.weighted-local-root-filtration}%
Use \(P\ge5\) and the Frobenius congruences modulo \(p\mathcal O\).
For coefficients in \(\mathcal O\)
write \(\operatorname{ord}_w(c)\) for the greatest integer \(e\) for
which \(c\in(w^e)\), with order \(+\infty\) at zero. Equivalently
\(\operatorname{ord}_w(c)=\lfloor2v_p(c)\rfloor\) for \(c\ne0\).
For the residue-field argument take the same substitutions reduced
to \(\mathbf k\), set \(w=0\), and give each nonzero coefficient
order zero. For variable weights \(h(z)\), a polynomial has
level at least \(B\) if each coefficient at \(z^\alpha\) has order
at least \(B-h\cdot\alpha\). Sums preserve a common lower level
and products add the levels. In particular a substitution sending
each variable to a polynomial of at least its weight preserves
levels. If a second such substitution differs on each variable
by terms of strictly greater weight, its difference on a
polynomial of level \(B\) has level strictly greater than \(B\).
For this last assertion, expand the difference of each monomial
as a sum with at least one changed factor. All sums are finite.

Fix a root \((b,b+1)\) and letter \(i\). Denote the two variables
at \(s\) by \(X_s,Y_s\), in that order by increasing row at even
letters and by decreasing row at odd letters. Put
\(P_s=P^{[s-i]_L}\). For an exponent array \(\alpha\) write
\[
 A_\infty(\alpha)=q\sum_s P_s\alpha_{X_s},\qquad
 A_0(\alpha)=q\alpha_{Y_i}+\sum_{s\ne i}P_s\alpha_{Y_s}.
\]
The defect \(d_{i,b}(\alpha)\) of the marked edge is
\((A_0(\alpha)-A_\infty(\alpha)/q)/(q-1)\). Suppose the increments
\(\delta_s=h(Y_s)-h(X_s)\) are in \([1/2,1]\). Suppose also that every
translate of \(F\) by the \(\mathrm{SL}_2(W_\lambda)\) on this root
has level at least \(e+h\cdot\alpha\), where \(e\) is a nonnegative integer and
\(F_\alpha\notin(w^{e+1})\). We show \(d_{i,b}(\alpha)\le0\).

Put \(\zeta=\delta_i/q>0\) and \(\eta_s=-1\) when \(s\) has the
parity of \(i\), and \(+1\) otherwise. Make the substitution
\(\mathscr L\) over \(\mathcal O[t]\), as follows:
\[
 \begin{array}{ll}
 X_i\mapsto t^qX_i,\quad Y_i\mapsto X_i,&\\
 X_s\mapsto t^{qP_s}X_s-\eta_s t^{P_s}Y_s,\quad
 Y_s\mapsto Y_s-\eta_s X_s &(s\ne i).
 \end{array}
\]
The other variables are fixed. In \(\mathscr L F\) take the
coefficient of the monomial obtained from \(z^\alpha\) by merging
\(Y_i\) into \(X_i\); reduce this polynomial in \(t\) modulo
\(w^{e+1}\) and denote it by \(\Phi(t)\).

For the expansion at infinity give \(t\) weight \(-\zeta\)
and \(X_s\) weight \(h(X_s)+qP_s\zeta\), keeping the other
weights. The terms \(t^{qP_s}X_s\) and the unaltered variables,
with \(Y_i\mapsto X_i\), preserve the original weights. The
two cross terms at \(s\ne i\) have excesses respectively
\(\delta_s-P_s\zeta\ge1/2-1/P>0\) and
\(qP_s\zeta-\delta_s\ge P/2-1>0\).
At the merged monomial, the weight of the term with \(t\)-degree
\(j\) is \(h\cdot\alpha+\zeta(A_\infty(\alpha)-j)\), because the
new weights of \(X_i,Y_i\) agree. The level lower bound
\(e+h\cdot\alpha\) kills coefficients with \(j>A_\infty(\alpha)\)
modulo \(w^{e+1}\). At \(j=A_\infty(\alpha)\) the cross terms also
vanish modulo \(w^{e+1}\). The merged exponent and this \(t\)-degree
uniquely recover \(\alpha\) in the substitution keeping only
the weight-preserving terms. Indeed the only forgotten exponents
were the division between \(X_i\) and \(Y_i\), and the exponent
of \(X_i\) is recovered from the \(t\)-degree after subtracting
the already fixed contributions from \(s\ne i\).
The leading coefficient is therefore \(F_\alpha\bmod w^{e+1}\)
and \(\deg\Phi=A_\infty(\alpha)\).

For the expansion at a finite point take \(x\in W_\lambda\),
\(u=\iota_i(x)\) and \(u_s=\iota_s(x)\). Give \(t\) weight
\(\zeta\), keep the weights of \(X_s\), and subtract
\(q\zeta\) from \(h(Y_i)\) and \(P_s\zeta\) from \(h(Y_s)\) at
\(s\ne i\). In the root rows take
\(\left(\begin{smallmatrix}0&1\\-1&x'\end{smallmatrix}\right)\),
with \(x'=-x\) for even \(i\) and \(x'=x\) for odd \(i\).
It sends \(X_s\) to \(Y_s\) and \(Y_s\) to
\(X_s+\eta_s u_sY_s\), up to the sign \(-1\) on each input
variable with row index \(b\). This follows by taking the
columns of the matrix in the even letters and of the inverse
transpose in the odd letters. Apply \(\mathscr L\) after this
root action and shift \(t\) to \(t+u\). For \(X_s\) the result is
the signed \(\mathscr L(Y_s)\). For \(Y_s\) at \(s\ne i\) it is
the signed \(\mathscr L(X_s)\) plus the two signed errors
\[
 \big((t+u)^{qP_s}-t^{qP_s}-u_s\big)X_s,\qquad
 -\eta_s\big((t+u)^{P_s}-t^{P_s}-u_s\big)Y_s .
\]
At \(i\) only the first error occurs, with \(P_i=1\) and \(u_i=u\).
The two errors follow by expanding
\(\mathscr L(X_s)(t+u)+\eta_s u_s\mathscr L(Y_s)(t+u)\);
the constant terms cancel with these signs.
Every parenthesis has coefficients in \((p)\) by the Frobenius
congruences, including for the exponent \(qP_s\) since the cycle
returns after \(L\) steps.

In these finite-point weights \(\mathscr L(Y_s)\) has weight at
least \(h(X_s)\), since \(\delta_s-P_s\zeta>0\) for \(s\ne i\),
and \(\mathscr L(X_s)\) has weight at least \(h(Y_s)\) by
\(qP_s\zeta\ge\delta_s\) for \(s\ne i\). At \(i\) the two weights
are exact. Each error has coefficient order at least two,
while the finite-point \(t\)-weight is nonnegative. For the
\(X_s\)-error use \(h(X_s)+2\ge h(Y_s)\), and for the \(Y_s\)-error
use \(2\ge P_s\zeta\). Thus acting, substituting and shifting is
level-preserving. Apply this to the inverse root translate of
\(F\), whose level is at least \(e+h\cdot\alpha\) by hypothesis.
It gives that level for \((\mathscr L F)(t+u)\). At the merged
monomial the term of \(t\)-degree \(j\) weighs
\(h\cdot\alpha+\zeta(j-A_0(\alpha))\), since the adjusted
weights of \(X_i,Y_i\) again agree. The coefficients with
\(j<A_0(\alpha)\) vanish modulo \(w^{e+1}\). Hence
\((t-u)^{A_0(\alpha)}\) divides \(\Phi\).

Choose one \(x\) from each of the \(q\) residue classes of
\(W_\lambda\). Differences of distinct \(u\)'s are units and
remain units in the coefficient quotient. These powers of
linear polynomials are pairwise comaximal, so their product
divides \(\Phi\). The divisor is monic, so \(q A_0(\alpha)\le
\deg\Phi=A_\infty(\alpha)\), including over the possibly
nonreduced quotient. This proves the required extreme-term
inequality for the original exponent and either coefficient ring.

For the between-block root, the depth weight rises by one
from \(X_s\) to \(Y_s\). For each \(i\) replace it by
\(\mathrm{dep}-d_{i,r-1}/3\), with \(d_{i,r-1}\) here viewed
as a weight on individual variables. The rise of the defect
weight on this pair is \(1+2/(q-1)\) at \(i\) and
\(2P_s/(q-1)\) at \(s\ne i\). Both lie in \([0,3/2]\), so the
new increments lie in \([1/2,1]\). If all root translates have
original depth level at least \(u\), they also have new level
at least \(u\). Otherwise choose a term of least new level
below \(u\) over the root orbit. The minimum exists because
support degrees are bounded and finite coefficient orders are
nonnegative integers. Its defect is nonpositive by the
extreme-term inequality, so its original depth level is at
most its new level, a contradiction. In particular,
\(d_{i,r-1}(\beta)\ge3j\) forces the depth-scaled coefficient
into \((w^{u+j})\) for integers \(u,j\ge0\), with the same
integer exponent when \(\mathcal O\) is nondiscrete.
For a within-block root in the residue field, the signed
height rises by one from \(X_s\) to \(Y_s\). The same
extreme-term inequality with \(e=0\) applies to a term of
least signed height over the root orbit.

\paragraph{Halfway divisibility.}
For the root \((r-1,r)\), the deep indicator rises by one in
the root direction at each letter. Use the
\hyperlink{proof.weighted-local-root-filtration}{root filtration}
on this marked action.%

For \(v'\in M_*\) choose an integer \(u\) large enough that
\(H=w^u\Delta^{-1}v'\) is integral. For every \(g\in K_\lambda\),
the coefficients of \(\Delta\rho(g)H\) are divisible by \(w^u\).
Apply the estimate to \(\rho(g)H\) and all its root-group
translates. Since \(\Delta\) commutes with \(\rho(g)\) for \(g\in G\),
cancelling \(w^u\) gives
\[
 d_i(\beta)\ge 3c\quad\Longrightarrow\quad
                 (\rho(g)v')_\beta\in(w^c)\qquad(g\in G).
\]
In particular \(M_*\subseteq\mathscr C\). For \(g\in G\), the
adjoint relation and \(g^{\mathsf t}\in G\) give
\[
 d_i(\beta)> T_0\quad\Longrightarrow\quad
 \langle v',\rho(g)e_\beta\rangle
          =B_{\beta\beta}(\rho(g^{\mathsf t})v')_\beta\in(w^c).
\]
The first containment for \(w^c\mathcal O^J\) follows from the
definition of \(\mathscr C\). If \(w^{c-1}v\in\mathscr C\), then
cancelling \(w^{c-1}\) puts each tested coefficient of \(v\) in
\((w)\), which reduces to zero in \(\mathbf k\).
This gives the claimed implication to \(\mathscr D\).

\paragraph{An integral functional for one matrix.}
Let \(\xi=e_r-e_{r-1}\) on the row indices and put
\[
 D=Lkn(\ell_0+2)P^{\ell_0},\qquad H_0=2T_0P^{\ell_0}.
\]
Then \(D+k<q\). In the \(j\)-th copy of a generic matrix \(X\),
let \(g\in G\) act by \(X\mapsto X^g=\iota_j(g^{-1})X\iota_j(g)\).
The row and column weights of \(X^\alpha\) are
\(\sum_{b,d}\alpha_{bd}\xi_b\) and \(\sum_{b,d}\alpha_{bd}\xi_d\).
Construct a \(G\)-invariant functional \(I_j\) on polynomials of
degree at most \(D\). It vanishes on monomials of row weight \(>H_0\).
It agrees with \(E_j=p^{c_0}\operatorname{ev}_1\) modulo \((w^c)\) if
every translate has its coefficients at those monomials in \((w^c)\).

Fix a homogeneous polynomial \(\psi\) of degree \(d\le D\).
The diagonal monomial pairing
on the entries of \(X\) has coefficient
\(\eta_\alpha=p^{c_0}/\binom{d}{\alpha}\) at \(X^\alpha\).
It is integral. For \(d<p^F\), Legendre's formula bounds each
floor-function contribution to the valuation of the multinomial
by \(k^2-1\), and the contributions at powers at least \(p^F\)
vanish. Units in the denominator are invertible in \(\mathcal O\).
After restricting \(X\) to the two diagonal blocks, form an
operator \(D_d(\psi)\) on \(U_d=(\mathcal O^k)^{\otimes d}\)
by pairing \(\psi\) with the entries of \((X^{\mathsf t})^{\otimes d}\).
Polynomials with an off-block variable contribute zero.
The diagonal pairing in degree \(d\) is proportional over the
fraction field to the factorial pairing
\((X^\alpha,X^\alpha)=\prod_{b,e}\alpha_{be}!\).
Applying a linear substitution to the first argument therefore
applies its transpose to the second, as follows by the
constant-coefficient differential operator pairing at zero.
For \(X\mapsto\iota_j(g^{-1})X\iota_j(g)\) the transpose substitution
is \(X\mapsto\iota_j(g)^{-\mathsf t}X\iota_j(g)^{\mathsf t}\).
Consequently, writing \(g_j=\iota_j(g)\), we have
\[
 D_d(\psi(X^g))=
          g_j^{\otimes d}D_d(\psi)(g_j^{-1})^{\otimes d},
 \qquad
 \operatorname{tr}_{U_d}D_d(\psi)=p^{c_0}\psi(1).
\]
For the trace, a diagonal monomial in \(X\) of degree \(d\)
occurs on \(\binom d\alpha\) diagonal tensor entries, giving the
stated scalar.

The coefficient matrices of the block-restricted tensor polynomial
\(X^{\otimes d}\) lie in the \(\mathcal O\)-span of
\(g_j^{\otimes d}\) for \(g\in G\). Indeed, evaluation vectors
of the degree-\(d\) block monomials at the invertible block matrices
over \(\mathbf F_q\) span over \(\mathbf k\). An annihilator would
give a polynomial vanishing on those invertible matrices.
Multiplying by the product of the two determinants gives a
polynomial vanishing on the entire \(\mathbf F_q\) grid, of degree
at most \(d+k<q\). Interpolation one variable at a time
makes that polynomial zero, and cancellation gives a zero
annihilator. Choosing a residue evaluation basis and lifting its
points to \(G\) yields a matrix with unit determinant over
\(\mathcal O\). Inverting this matrix expresses the tensor
coefficient matrices in the indicated span. The same span
contains the coefficients of \((X^{\mathsf t})^{\otimes d}\), by
transposing the matrices used for evaluation.

Let \(U_{d,+}\) be generated by the \(G\)-translates of those
basis tensors \(e_{\mathbf b}\) with
\(\sum_{\nu=1}^d \xi_{b_\nu}>H_0\).
The span result shows finite generation, since all translates
are linear combinations of the finitely many applications
of coefficient matrices to these tensors. It also shows that
\(D_d(\psi)\) preserves \(U_{d,+}\).
A finitely generated torsion-free module over a valuation
domain is free. In the generator matrix, use a nonzero entry
dividing all entries to clear its row and column, and repeat
on the remaining block.
Use the trace difference
\[
 I_j(\psi)=\sum_{0\le d\le D}
   \left(\operatorname{tr}_{U_d}D_d(\psi_d)
                  -\operatorname{tr}_{U_{d,+}}D_d(\psi_d)\right),
\]
where \(\psi_d\) is the homogeneous part of \(\psi\).
Conjugation invariance follows from the operator conjugation
identity and stability of \(U_{d,+}\).
For a monomial of row weight \(>H_0\) the operator is zero
on every low-weight basis tensor. The transpose makes each
matrix input index of \((X^{\mathsf t})^{\otimes d}\) a row
index of the corresponding monomial in \(X\).
The nonzero columns map to \(U_{d,+}\) since their inputs
are among its generators and the operator preserves it.
The two traces are equal by trace cyclicity for the maps
through \(U_{d,+}\).

Suppose next that all conjugates of \(\psi\) have high-row
coefficients in \((w^c)\).
On a high-weight basis tensor \(D_d(\psi_d(X^g))\) uses only
the high-row part of \(\psi_d(X^g)\). Dividing that part by
\(w^c\) gives a polynomial whose operator preserves \(U_{d,+}\).
The conjugation identity, with \(g\) or \(g^{-1}\), now gives
\(D_d(\psi_d)U_{d,+}\subseteq w^c U_{d,+}\) on the generating
translates. This proves divisibility of the restricted trace
even if the lattice \(U_{d,+}\) is unsaturated.
It proves \(I_j(\psi)\equiv E_j(\psi)\pmod{w^c}\).
Conjugation by the diagonal \(\big((1+p)^{\xi_b}\big)_b\in G\)
multiplies a monomial by \(1+p\) to the power of its column weight
minus its row weight. Since \(1+p\) has infinite multiplicative order,
both invariant functionals kill monomials of unequal weights.

\paragraph{Contraction at the marked precision.}
Take \(L\) matrices \(X_s\) with independent entries. The
substitution matrix \(U(X)\) on the monomial indices is the tensor
product of the symmetric powers of the following letter matrices.
In letter \(s\) form the products of
\(X_{s-d}^{[P^d]}\), \(0\le d<m_s\), in descending order of \(d\),
where brackets denote entrywise powers. Take the row at \(b\)
from the product of length \(m_s=\ell_0+\mathrm{deep}(b,s)\).
For odd \(s\), take this row from the transposed adjugate of
the product of that length. Thus \(U(1,\ldots,1)=1\). Each
entry has degree at most \(D\) in each copy. A factor has
degree at most \(P^{\ell_0}\), there are at most \(\ell_0+1\)
factors in a row product and an adjugate entry multiplies at
most \(k-1\) entries. The symmetric powers and tensor product
then give the degree bound.

For \(g\in G\) write \(X^g=(X_j^g)_j\).
The matrix
\[
                    U_g(X)=\rho(g)\,U(X^g)\,\rho(g^{-1})
\]
has the same description by generic factors, with each factor
replaced by
\(\iota_s(g)(X_{s-d}^g)^{[P^d]}\iota_s(g^{-1})\).
For the verification, conjugate the full row-length products
and use that the two row-length projectors commute with the
block diagonal matrices. At odd letters the transposed
adjugate changes the conjugating matrix to its inverse
transpose. This follows from the polynomial adjugate identity,
so it holds for generic factors.

\teamanchor{proof.weighted-local-signed-frobenius}%
Fix a copy \(j\) and use the row vector \(\xi=e_r-e_{r-1}\).
For an exponent \(\nu\) in the copies \(X_s\), write \(R(\nu_s)\)
and \(C(\nu_s)\) for its row and column weights against \(\xi\).
Assign the entry \((b,b')\) of \(X_u\) the weight
\[
 \omega_{u,b,b'}=\frac{\epsilon}{P^{\ell_0}}
 \begin{cases}
  \xi_b, & u=j,\\
  P^{[u-j]_L}(\xi_b-\xi_{b'})/q, & u\ne j,
 \end{cases}
 \qquad \epsilon\in\left\{\tfrac12,-\tfrac12\right\}.
\]
Use the coefficient order \(\operatorname{ord}_w\) above.
The weight of \(X^\nu\) is \(\epsilon W_j(\nu)\), where
\[
 W_j(\nu)=P^{-\ell_0}\left(R(\nu_j)
        +\sum_{u\ne j}\frac{P^{[u-j]_L}}{q}
                               (R(\nu_u)-C(\nu_u))\right).
\]

Consider the generic factor
\(\iota_s(g)(X_{s-d}^g)^{[P^d]}\iota_s(g)^{-1}\)
at letter \(s\), with \(0\le d\le\ell_0\). Entrywise
\(P^d\)-th power is a ring map modulo \(p\), and it carries
the readings of \(g\) and \(g^{-1}\) at \(s-d\) to those at \(s\).
The two conjugations therefore cancel modulo \(p\). The entry
\((b,b')\) is congruent to \(X_{s-d,b,b'}^{P^d}\) modulo \(p\)
as a polynomial, and all its monomials have degree \(P^d\).
Since every \(\lvert\omega_{u,b,b'}\rvert\le P^{-\ell_0}\),
their weights lie in \([-1,1]\). The error coefficients have
order at least two, so the entry has level at least
\(P^d\omega_{s-d,b,b'}\), the level of the pure power.

Put \(u_0=1/(2P^{\ell_0})\), and define the real numbers
\[
 \lambda_s(d,b)=\frac{\epsilon \xi_b}{P^{\ell_0}}\,
                             \frac{P^{d+[s-d-j]_L}}q .
\]
For any \(s,d\) these sum to zero over \(b\), and
\(\lvert\lambda_s(0,b)\rvert\le u_0\).
The difference
\(\lambda_s(d+1,b)-\lambda_s(d,b')\) agrees with
\(P^d\omega_{s-d,b,b'}\) unless \(s-d=j\). In fact if
\([s-d-j]_L>0\), decrementing that representative by one
leaves the exponent \(d+[s-d-j]_L\) unchanged. If \(s-d=j\),
advancing \(d\) replaces the representative zero by \(L-1\).
The difference then equals \(P^d\omega_{j,b,b'}\) minus
\(\epsilon\xi_{b'}P^d/(P^{\ell_0}q)\), whose absolute value
as an error is at most \(u_0\). Thus the factor entry has level
at least \(\lambda_s(d+1,b)-\lambda_s(d,b')-u_0\).

Use any fixed allowable length \(m_s\le\ell_0+1\) for a
letter product. Along each matrix product summand these
potential differences telescope. Every entry in row \(b\)
has level at least
\(\lambda_s(m_s,b)-(m_s+1)u_0\).
A transposed adjugate entry in row \(b\) is a signed sum of
products taking one entry from every row other than \(b\).
The sum of their potentials is \(-\lambda_s(m_s,b)\).
The lower level for a row chosen from either the ordinary
product or the transposed adjugate is consequently
\[
 (-1)^s\lambda_s(m_s,b)-k(\ell_0+2)u_0 .
\]

For the prescribed length \(m_s=\ell_0+\mathrm{deep}(b,s)\),
the first term of this level is the variable weight in
\(\epsilon(1-1/q)d_{j+\ell_0}\). To see this, both are zero
off the two root rows. On the shallow row the exponent
contributes \(P^{[s-j-\ell_0]_L}/q\) with a negative sign.
On the deep row the power in the numerator is
\(P^{1+[s-j-\ell_0-1]_L}\): it equals
\(P^{[s-j-\ell_0]_L}\) off letter \(j+\ell_0\), and \(q\)
at that letter. This is exactly the extra term in the
defect formula.

In the degree-\(n\) symmetric power, each coefficient at
a row exponent uses the row levels with the multiplicities
of that exponent. This follows by expanding the substitution
of each input monomial as a product of linear forms in the
output variables. Multiplying over the letters gives
\[
 \operatorname{ord}_w\big([X^\nu](U_g)_{\beta\gamma}\big)
       +\epsilon W_j(\nu)
 \ \ge\
 \epsilon(1-1/q)d_{j+\ell_0}(\beta)
       -\frac{Lnk(\ell_0+2)}{2P^{\ell_0}}.
\]
The scale condition bounds the last quotient by \(1/2\).
If the coefficient survives modulo \(w^c\), its order is less
than \(c\). Use both signs of \(\epsilon\) to get
\(\lvert(1-1/q)d_{j+\ell_0}(\beta)-W_j(\nu)\rvert\le2c+1\).
There are \(n\) variables counted with multiplicity in each
letter, so \(\lvert d_{j+\ell_0}(\beta)\rvert\le2n\) by the
geometric sum in the defect formula. Since \(2n\le q\),
this proves
\[
 [X^\nu](U_g)_{\beta\gamma}\notin(w^c)
      \quad\Longrightarrow\quad
 \big|d_{j+\ell_0}(\beta)-W_j(\nu)\big|\le 2c+2\le T_0=3kc .
\]

Contract each copy of \(U(X)\) by \(I_j\) to obtain \(V\).
For the range and pairing, choose a copy \(j\).
Contract the other copies by \(L_u\in\{I_u,E_u\}\) and denote
by \(F_{j,g}(X_j)\) the vector obtained from \(U_g(X)\rho(g)v\).
The invariance of the other \(L_u\) gives
\[
 F_{j,1}(X_j^g)=\rho(g^{-1})F_{j,g}(X_j).
\]
If \([X_j^\alpha]F_{j,g,\beta}\) survives modulo \(w^c\),
at least one contributing monomial of \(U_g\) survives
and has \(R(\nu_u)=C(\nu_u)\) for every contracted copy \(u\ne j\).
The coefficient estimate therefore reads
\[
          \big|d_{j+\ell_0}(\beta)-P^{-\ell_0}R(\alpha)\big|
                       \le T_0.
\]
With all other \(L_u=I_u\), the coefficient
\((\rho(g)Vv)_\beta\) is \(I_j(F_{j,g,\beta})\).
If \(d_{j+\ell_0}(\beta)>3T_0\), \(I_j\) kills all surviving
monomials, since their row weights exceed \(2T_0P^{\ell_0}=H_0\).
This proves \(V\mathcal O^J\subseteq\mathscr C\).

For the pairing put \(\psi=\langle v',F_{j,1}\rangle\).
In \(\psi(X_j^g)\), the coefficient at a monomial of row weight
\(>H_0\) is the sum over \(\beta\) of
\([X_j^\alpha]F_{j,g,\beta}\langle v',\rho(g^{-1})e_\beta\rangle\).
Each summand whose first factor survives has
\(d_{j+\ell_0}(\beta)>T_0\). Its second factor is divisible by
\(w^c\) by halfway divisibility. Thus
\(I_j(\psi)\equiv E_j(\psi)\pmod{w^c}\).
Replace the \(E_j\)'s by \(I_j\)'s one copy at a time. The
initial all-\(E_j\) contraction is \(p^{Lc_0}I\), which proves
the pairing congruence with the stated \(p^{A_0'}\).

\paragraph{Packing the small-defect residue space.}
Work over \(\mathbf k\). Let \(M=q^j\) for a positive integer \(j\).
For each array \(u\) of residues in \([0,M-1]^{kL}\), take a form
\(f_u\in\mathscr D\).
Choose a nonnegative \(\eta(u)\equiv u\bmod M\) in each coordinate
by adding
\(M(k-\lfloor\sum_b u_{b,s}/M\rfloor)\) at row \(r-1\) in
letter \(s\). Its degree in that letter lies in
\([Mk,M(k+1))\). Form the polynomial
\[
                        f(z)=\sum_u z^{\eta(u)} f_u(z^M).
\]
Packing is injective by the disjoint exponent classes modulo \(M\).
The reduced substitutions commute with \(z\mapsto z^M\),
since the entries of the substitution matrices lie in the
embedded \(\mathbf F_q\). A nonzero term of any Levi translate of
\(f\) therefore has exponent \(\alpha=M\beta+\gamma\), where
\(\beta\) occurs in a Levi translate of some \(f_u\) and \(\gamma\)
is a nonnegative exponent in the translate of a tag
\(z^{\eta(u)}\). Those tags retain their degrees in each letter.
The defect formula gives
\(\lvert d_i(\gamma)\rvert\le2M(k+1)\), by summing the geometric
weights in the second term. Thus%

\[
 d_i(\alpha/M)\le3T_0+2(k+1)\le4T_0,\qquad
             n+k\le\sum_b\alpha_{b,s}/M\le n+k+1.
\]

For a nonzero \(f\), choose a nonzero term of least signed height
among all Levi translates. The variable \(z_{b,s}\) has height
\(b\) at even letters and \(-b\) at odd letters.
Let \(\mathscr I\) be the inverse image of the lower triangular
subgroup modulo \(p\).
We can find this coefficient in a representative of
\((G\cap\mathscr I)\backslash G\).
Indeed \(y\in G\cap\mathscr I\) substitutes a diagonal unit
times each variable plus variables of strictly higher height.
Writing the chosen translate as \(yx\) with \(x\) a coset
representative, the coefficient of least height can only come
from the same term in the translate by \(x\), with a nonzero
diagonal multiplier. In the translate by \(x\), for any adjacent
root inside a block, all translates by its root-\(\mathrm{SL}_2\)
have no coefficient at smaller height.
The signed height rises by one along the root at each letter.
The \hyperlink{proof.weighted-local-root-filtration}{residue root
estimate} for a term of least height gives
\(d_{i,b}(\alpha)\le0\) for every within-block root and all \(i\).
The between-block root already has \(d_i(\alpha/M)\le4T_0\).

Define the cyclic linear map
\[
               (A_1v)_{b,s}=\epsilon_s(Pv_{b,s+1}-v_{b,s})
\]
on real arrays. Substituting in the defect formula gives
\(d_{i,b}(A_1v)=(A_1v)_{u_i,i}+v_{b+1,i}-v_{b,i}\).
Indeed the geometric sum of successive differences telescopes
with the wraparound factor \(q-1\).
Let \(\mu_b=P^{2(r-1-b)}\) for \(b<r\), and \(\mu_b=0\)
for \(b\ge r\).
Apply \(A_1\) to the array which equals \(\mu\) at even letters
and \(P\mu\) at odd letters. The resulting vector \(\sigma\) is
\((P^2-1)\mu\) at even letters and zero at odd letters,
so is nonnegative integral with degrees at most \(P^{2r}-1\)
in each letter. The displayed defect identity gives
\(d_{i,b}(\sigma)\le0\) for every root. For \(b=r-1\) it gives
\(-1\) at even letters and \(-P\) at odd letters.
For \(b<r-1\), the even defect is zero since
\(\mu_b=P^2\mu_{b+1}\), and the odd defect is nonpositive.
Both defects vanish when \(b\ge r\).

Put
\[
 \begin{split}
   D_s&=n+k+1+4T_0\sum_b\sigma_{b,s},\qquad
   E_0=4T_0P^{2r},\\
   \Omega&=\{\beta\ge0:d_{i,b}(\beta)\le0\text{ for all }i,b\},\\
   \mathcal B&=\{\beta\ge0:D_s-1\le\sum_b\beta_{b,s}\le D_s
                                    \text{ for all }s\}.
 \end{split}
\]
All \(D_s\le n+E_0\), and \(\alpha/M+4T_0\sigma\)
belongs to \(\Omega\cap\mathcal B\).
For each of the chosen Levi flag representatives and each
point of this intersection on \(M^{-1}\mathbf Z^{kL}\),
record the coefficient of the translated packed polynomial
at the exponent \(M(\beta-4T_0\sigma)\). Use zero if this
array has a negative coordinate. The least-height argument
proves injectivity of this linear coefficient map.
The domain has dimension \(M^{kL}\dim_{\mathbf k}\mathscr D\).
As \(M=q^j\to\infty\), the grid count divided by \(M^{kL}\)
converges to the volume, since the region is a bounded
polytope and its boundary has measure zero. Consequently%

\[
        \dim_{\mathbf k}\mathscr D
        \le [G:G\cap\mathscr I]\operatorname{vol}
                                      (\Omega\cap\mathcal B).
\]

\paragraph{The flag factor in the volume.}
\teamanchor{proof.weighted-local-defect-volume}%
Let
\(\mathcal F_{k,q}=\prod_{j=1}^k\frac{q^j-1}{q-1}\).
We show \(\mathcal F_{k,q}\operatorname{vol}(\Omega\cap\mathcal B)
=\operatorname{vol}(\mathcal B)\).
From the defect identity, \(A_1v\in\Omega\) is equivalent
to interlacing at every link. At even \(s\), the arrays
\(x_b=Pv_{b,s+1}\) and \(y_b=v_{b,s}\) satisfy
\(x_b\ge y_b\) and \(y_b\ge x_{b+1}\) for consecutive indices.
At odd \(s\) use \(x_b=v_{b,s}\) and \(y_b=Pv_{b,s+1}\)
with the same inequalities. Either link forces its two
arrays to be in decreasing order.

Away from the finitely many tie hyperplanes, define
\(M_s(b,d)=\mathbf 1_{\epsilon_s(Pv_{b,s+1}-v_{d,s})>0}\).
For decreasing arrays \(x,y\), the matrix with entries
\(\mathbf 1_{x_b>y_d}\) has determinant one exactly when
\(x_b>y_b>x_{b+1}\), with only \(x_b>y_b\) at the last row,
and determinant zero otherwise. To see this, each row is a
suffix of ones and the suffixes are nested. A nonzero
determinant forces their \(k\) lengths to be distinct and
nonzero, hence \(k,k-1,\ldots,1\), and then the matrix is
upper triangular with diagonal one. This applies by
transposition to an odd link.
When the rows of \(v\) are independently reordered in
each letter, the sign from that reordering occurs once
as a row sign and once as a column sign in \(\prod_s\det M_s\),
so cancels. After sorting, the product is the indicator
that all interlacings hold.
There is precisely one ordering giving interlacing when
that indicator is one. Therefore \(\prod_s\det M_s\)
equals the sum of the indicators that \(A_1v\) satisfies
the interlacing after the independent letter reorderings.

For a tuple of permutations \(\tau=(\tau_s)_s\), set
\[
             (A_\tau v)_{b,s}
                 =\epsilon_s(Pv_{b,s+1}-v_{\tau_s(b),s}).
\]
Expanding the determinant product expresses it as the signed
sum of \(\mathbf 1_{A_\tau v>0}\) over all \(\tau\), with
sign \(\prod_s\operatorname{sgn}(\tau_s)\).
The bounds on the sums of the letters are the same for
every \(\tau\) and for every reordering of the rows within
letters. Multiply by the indicator of these bounds and
integrate. The interlacing interpretation gives
\((k!)^L\operatorname{vol}(\Omega\cap\mathcal B)/|\det A_1|\),
whereas the expanded determinants give
\(\sum_\tau\operatorname{sgn}(\tau)\operatorname{vol}(\mathcal B)/
|\det A_\tau|\).

To compute these Jacobians, let \(D_\epsilon\) multiply by
\(\epsilon_s\) in letter \(s\), let \((Sv)_{b,s}=v_{b,s+1}\),
and let \((R_\tau v)_{b,s}=v_{\tau_s(b),s}\). Then
\[
 A_\tau=P D_\epsilon S(I-P^{-1}H),\qquad H=S^{-1}R_\tau .
\]
The unsigned permutation \(H\) shifts around the cycle and
permutes the rows. Its return
permutation on one letter is a product \(\pi\) of the
\(\tau_s\), up to the convention for representing
permutation matrices. A cycle of length \(j\) of \(\pi\)
corresponds to a cycle of length \(Lj\) of \(H\).
Thus
\[
            |\det A_\tau|=P^{kL}|\det(I-q^{-1}\pi)| .
\]
The signs of the tuples equal the signs of their return
permutations. Each \(\pi\) occurs \((k!)^{L-1}\) times.
The two integrals show that the ratio
\(\operatorname{vol}(\Omega\cap\mathcal B)/
\operatorname{vol}(\mathcal B)\) depends only on \(k,q\)
and is the same as for one even letter with step \(q\).

In that one-letter calculation the cone condition on
\(\beta=A_1v\) is \(\beta_b\ge q\beta_{b+1}\).
The triangular linear map
\[
    y_b=(1+q+\cdots+q^b)(\beta_b-q\beta_{b+1}),
    \qquad \beta_k=0
\]
maps the cone bijectively to the nonnegative orthant and
preserves the sum of the coordinates by telescoping.
Its determinant is \(\mathcal F_{k,q}\). It therefore
gives the asserted volume ratio on a slab of unit width.

Modulo \(p\), \(\mathscr P\) is the lower two-block parabolic
and \(\mathscr I\) the lower Borel. The quotient of the
two-block parabolic by its full unipotent radical is the
product of the two general linear groups. Hence choices
of a parabolic flag and of the full flags within the two
blocks give a full flag, so
\([K_\lambda:\mathscr P][G:G\cap\mathscr I]=\mathcal F_{k,q}\).
The slab volume is at most
\(\prod_s\bigl(D_s^{k-1}/(k-1)!\bigr)\),
by the volumes of the positive simplices with degree bounds
\(D_s\) and \(D_s-1\).
Since \(2LkE_0\le\theta_0 n\), it follows that
\[
 \begin{split}
 [K_\lambda:\mathscr P]\dim_{\mathbf k}\mathscr D
 &\le\operatorname{vol}(\mathcal B)\\
 &\le \exp\!\left(L(k-1)E_0/n\right)
                               \left(\frac{n^{k-1}}{(k-1)!}\right)^L\\
 &\le (1+\theta_0)\binom{n+k-1}{k-1}^{L}=(1+\theta_0)|J|.
 \end{split}
\]
Here \(e^u\le1+2u\) for \(0\le u\le1/2\).
On \(\mathcal O^{H\times X\times J}\), form the two
restriction matrices \(J_1,J_2\). They send the value at the
origin to \(\Delta\rho(h_e^{\mathsf t})\) times that value
on the forward edge, and the value at the terminus to
\(\Delta\rho(b^{-1})\) times that value on the reverse edge.
They have full column rank. Write \(J_i=Q_i d_i\) by Smith
reduction, with \(Q_i\) having an integral left inverse and
\(d_i\) square. Smith reduction here uses a least-valuation
entry at each finite step. This works over the
nondiscrete coefficient valuation ring.

For either end, every source and parahoric coset occurs. If
\(u\in\mathscr P\), then \(\Delta\rho(u)\Delta^{-1}\) is integral
invertible. Indeed the entries from a deep variable to a shallow
variable are divisible by \(p=w^2\) in each letter, balancing the
one power of \(w\) in the half-depth scale. This is true for \(u^{-1}\)
as well. Consequently a vector in the saturation of \(J_i\)
has values in \(M_*\) in every edge coordinate. For the same
reason, if \(t_\nu\) is a Smith divisor of \(J_i\), the corresponding
primitive source column has all normalized translated coefficients
divisible by \(t_\nu\). If \(v_p(t_\nu)>(j-1)/2\), its reduction
lies in \(\mathcal D_j\) at each source. These columns are independent
on reduction. Thus for each \(j\) their number is at most
\(|H||X|\dim\mathcal D_j\). Their valuations are bounded by half the
maximum depth, by testing the identity translate on the primitive
source column. Summing over \(j\) gives
\[
                 v_p(\det d_i)\le\frac12\mathfrak c C,
                              \qquad C=|H||X||J|.
\]

On the edge coordinates let \(D_U\) act by \(U_e\) on \(H\)
and by the identity on \(J\). Extend \(B,B',V\) diagonally
over the edges and the \(H\)-coordinates, and let \(R_2\)
be a left inverse of \(Q_2\). The actual paired middle
matrix and its near inverse on the edge module are obtained from
\[
     A=Q_2^{\mathsf t}D_U B,\qquad
     K_1=V B'D_U^{-1}R_2^{\mathsf t}.
\]
The image of \(K_1\) has every value in \(\mathscr C\).
Since values of \(Q_2\) lie in \(M_*\), the averaging congruence
gives \(AK_1\equiv p^{2A_0'}I\bmod w^c\). Here the \(U_e\)
cancel because they act in \(H\) and commute with the
operators on \(J\).

Let \(R_1Q_1=I\), put \(\epsilon=w^{c-1}\), and apply Smith
reduction to \((I-Q_1R_1)K_1\) in the free complement of \(Q_1\).
Keep the primitive column for each divisor of valuation at
most \(v_p(\epsilon)\). Each such column multiplied by \(\epsilon\)
belongs to \(\mathscr C\) edge by edge, by dividing the corresponding
column image and using that the original image is in
\(\mathscr C\). The columns of \(Q_1\) have the same property.
All these primitive columns are independent modulo the maximal
ideal. The residue-dimension bound shows that the number \(h\)
of kept columns satisfies
\[
                 C+h\le |H||X|[K_\lambda:\mathscr P]\dim\mathscr D
                       \le (1+\theta_0)C .
\]
The other terms in the complementary image are divisible
by \(\epsilon\). Apply \(A\) to the decomposition of \(K_1\)
into its projection on \(Q_1\), the kept terms and the discarded
terms. Since \(v_p(\epsilon)>2A_0'\), the result is
\[
 p^{2A_0'}\mathcal O^C\subset (AQ_1)\mathcal O^C+
               \operatorname{span}_{\mathcal O}\{\text{\(h\) vectors}\}.
\]
The inclusion follows because the matrix on the left after moving
the error is \(p^{2A_0'}\) times a matrix congruent to the identity
modulo the maximal ideal.

If \(p^u\mathcal O^C\subset B_0\mathcal O^C+\operatorname{span}(h
\text{ vectors})\), at most \(h\) Smith divisors of \(B_0\) have
valuation greater than \(u\). To see this, diagonalize \(B_0\)
and project to those coordinates. In this block the inclusion,
applied to each column of \(p^u I\), gives
\(p^u I=D_0L_0+U_0S_0\), with \(D_0\) the diagonal block
and \(U_0\) the \(h\)-column generator matrix.
The equality \(p^{-u}U_0S_0=I-p^{-u}D_0L_0\) makes the
left side an integral invertible matrix, because
\(p^{-u}D_0\) is zero modulo the maximal ideal. Therefore
the rank of \(U_0\) is at least the size of the block.
It follows that the
truncated determinant cost of \(AQ_1\) at any cutoff \(s\) is at
most \(2A_0'C+\theta_0sC\). The costs of \(d_1\) and \(d_2\)
add to it under multiplication, with the same \(s\). The truncated
valuation of each diagonal divisor \(t_\nu\) is
\(\min(v_p(t_\nu),s)\), because the lattice is enlarged by
\(p^s\mathcal O^C\). The tuple recombination rule gives
subadditivity.

Finally \(d_2^{\mathsf t}AQ_1d_1=J_2^{\mathsf t}D_U BJ_1\)
is the actual edge matrix of \(Y_\lambda\) multiplied at the
source by \(B\). This follows edge by edge from the adjoint
identity and \(\Delta B\Delta=D_pB\). Its image is therefore
contained in \(Y_\lambda M_p\). We conclude that any integral
tuple can be recombined into \(Y_\lambda M_p+p^sM_p\)
at determinant valuation at most
\[
                      C(\mathfrak c+2A_0'+\theta_0s).
\]

\paragraph{Uniform sizes and the served-prime budget.}
\teamanchor{proof.weighted-local-marked-budget}%
Take \(\theta_0=1/(m^2 f)\). The size conditions in the averaging
estimate hold uniformly for served \(p\).
We have \(L_\lambda\le f=O(x^{11}\log x)\),
\(k\asymp x^5\), \(1\le o_p\le r_p=O(\log x)\), and \(2r_p\le k\).
Also \(p<x_1\), so
\[
 \log(P^{3r_p})=O\bigl((\log x)^2\log x_1\bigr)=o(\log b).
\]
All the other factors of the degree lower bound are at most
polynomial in \(x\), including \(\log q_\lambda\).
Thus the required degree is \(b^{o(1)}\), and \(a\ge xb\).
On the other side, \(m\mid o_p L_\lambda\) gives
\(q_\lambda\ge13^m\), which exceeds \(a^4\) eventually.
In particular \(A_0'\), which is bounded by a polynomial in \(x\),
is at most \(L_\lambda aP^{-2r_p}\le\mathfrak c\) for large \(x\).
Since \(p^{r_p}\ge\max(m,p)\), \(P\ge p\) and
\(m r_p^2/k=o(1)\), we get
\[
          3\mathfrak c\le \frac{6L_\lambda a}{mp}
                              =\frac{12A_\lambda}{mp}.
\]
The determinant cost for one operator on any tuple is at most
\(C(12 A_\lambda/(mp)+s/(m^2 f))\).

At \(s=s_p=\lceil2mfa/p\rceil\), recombination with products
of the integral operators adds the costs. For \(Y=\prod_{\lambda\in\Lambda}
Y_\lambda\) there are \(m\) occurrences of every operator in
\(Y^m\). Since \(\sum_\lambda A_\lambda\le fa\) and
\(\#\Lambda\le f\), the resulting cost at the original cutoff
is no more than
\[
                 C\left(\frac{12fa}{p}+\frac{s_p}{m}\right)
                 \le C\left(\frac{14fa}{p}+\frac1m\right)
                 \le C e_p .
\]
Here \(e_p=3 fa(\log b)^2/p\) at a served prime.
The marked chain bounds the output on \(Y^mM_p\) and the
scalar correction bounds the output on \(p^{s_p}M_p\).
As the bound holds for every tuple, we may apply it to each
assigned translate block of integral ramified columns and use
linearity to retain ramification of the recombined vectors.
Use the marked set of each coefficient embedding separately.

\paragraph{The index at the level prime.}
\teamanchor{proof.weighted-local-fourier-index}%
Use \(p=N\) and a fixed coefficient embedding \(j_N\).
Write \(\lambda(\tau)\) for the place induced by \(j_N\Phi_\tau\)
and let \(P_N=\{\overline{\lambda(\tau)}:\tau\in\Phi\}\).
Since \(N\) splits completely, \(P_N\) contains exactly one place
of each conjugate pair. These are the places used to measure the
coefficient action in the Weyl gauge, which is taken through
\(j_N\Phi_\tau\operatorname{conj}\).
Embed the local general linear groups at \(P_N\) in the unitary
group using inverse transpose at their conjugates.
For \(S\subseteq P_N\), let \(d_S\) be the resulting adelic
diagonal with last entry \(N\) at \(S\), all other entries \(1\).
Put \(d_0=d_{\{w\in P_N:w\mid\pi\}}\) and
\(u_0=d_{P_N}^{-1}\).

For an adelic diagonal \(d'\), let \(M(d')\) consist of the
columns whose Weyl gauge in the lattice at \(g d'\) is at most
one for every \(g\). Thus \(M(1)=M_N\).
After conjugation by \(d_0\), the local column level at \(P_N\)
becomes the group of integral invertible matrices with last
column congruent to the last standard basis vector.
At \(w\mid\pi\) the original condition is on the last row;
conjugating by the last-coordinate diagonal with entry \(N\)
converts it to the last-column condition. At \(\bar w\mid\pi\)
the condition is on the last row of the inverse transpose, which
already says that the original matrix fixes this last column
modulo \(N\). The same block calculation shows that
\((d_0d_S^{-1})^{-1}K_0(d_0d_S^{-1})\) is integral above \(N\)
for \(S=P_N\) and for \(S=\{w\in P_N:w\mid\pi\}\), where \(K_0\)
is the stage-zero column level.

For each fixed \(S\) use weak approximation to move every class
representative \(c\) by a rational unitary matrix so that
\(l=c d_0d_S^{-1}\) and \(d_S^{-1} l d_S\) are both integral
invertible above \(N\). The condition on \(l\) is open and
contains the identity, so Lemma~\ref{lem:unitary-weak-approximation}
applies after translation by the given class representative
and the prescribed diagonal.
Now \(M(d_0d_S^{-1})\) is determined by ordinary integral values
at these representatives, because the shifted arguments there
are the integral points \(l\). The gauge for \(M(d_0)\) is the
gauge at \(c d_0=l d_S=d_S(d_S^{-1}l d_S)\), hence agrees with
the gauge at \(d_S\) on each representative. Testing only the
representatives suffices since the rational actions cancel in
transported gauges and \(d'^{-1}k d'\) is integral invertible
for \(k\in K_0\). Thus in the same representative coordinates
the two lattices are related by the rational diagonal action
of \(d_S\) at the given coefficient embedding \(j_N\).
In the symmetric-power factors its exponents
are the powers of the last coordinate in the monomials at
tops measured in \(S\). Permuting the \(\kappa\) coordinates
shows that their mean is \(a/\kappa\) in each factor.
The inclusion \(M(d_0)\subset M(d_0d_S^{-1})\) has
determinant valuation at most
\[
                              C T a/\kappa .
\]
The finite-matrix argument above supplies the same bound for
recombining any tuple from the larger lattice into \(M(d_0)\).

In the conjugated local representation let \(R_0(k)\) denote
translation by \(d_0 k d_0^{-1}\), using the indicated embedding
of the local product group. The actual finite Fourier operator is
\[
  F=R_0(u_0)\!
    \sum_{\substack{y\in((\mathbf Z/N)^{P_N})^\kappa\\
                    y_{\mathrm{last}}\text{ a unit}}}
          \psi_N(y_{\mathrm{last}})\,R_0(k_y),
\]
where \(k_y\) is integral invertible and has last column and
last row congruent to \(y\).
The coefficients \(\psi_N\) are roots of unity.
To see that \(F\) preserves the column level, take \(k\) in the
conjugated last-column stabilizer. Then \(u_0^{-1} k u_0\)
is integral invertible with last row congruent to the last
standard basis row. It acts bijectively on the indexing vectors
\(y\), preserving their last coordinate. The matrix formed by
multiplying \(k_y\) by \(u_0^{-1} k u_0\) on the left has
the same last column modulo \(N\) as the representative of the
new index. Their quotient on the right fixes the input column.
Thus left multiplication by \(k\) permutes the sum defining \(F\).
Away from \(N\) the column level commutes with the sum.

If \(\phi\in M(d_0)\), evaluate the \(y\)-summand at \(g\).
Its input argument is \(g d_0u_0 k_y d_0^{-1}\), and the lattice
after the \(d_0\) shift is the one at \(g d_0u_0 k_y\).
This agrees with the transported lattice at \(g d_0u_0\)
because \(k_y\) is integral invertible. The ultrametric
inequality gives \(F M(d_0)\subset M(d_0u_0)\).
Start with a tuple in \(M(1)\) and recombine into \(M(d_0)\).
Each of the subsequent \(m/2\) applications of \(F\)
lands in \(M(d_0u_0)\) and allows another recombination
back into \(M(d_0)\). Pull the matrices back to the input
tuple by linearity. We obtain an integral recombination whose
columns have \(F^{m/2}\)-images in \(M(d_0)\) and whose determinant
valuation is at most
\[
         (m/2+1) C T a/\kappa \ \le\ 4mfb C=e_N C
\]
for large \(x\), since \(T\le f\) and \(a/(\kappa b)=O(x^{-4})\).

\subsection{Divisibility at the level prime}
\teamanchor{proof.near-reference-kernel}%
\teamanchor{proof.residue-additive-fourier}%
Let \(k\) be a finite field of cardinality \(q\), with a
nontrivial additive character \(\mathbf e\).
In the \hyperlink{proof.shared-cm-residue-transport}{integral-box
expansion}, take \(D\) to be the \(u\)-entry matrix space over \(k\),
with its perfect trace pairing with the opposite rectangle.
The coefficient of \(\mathbf e(\operatorname{tr}(YX))\) is then
\(q^{-u}\sum_X f(X)\mathbf e(-\operatorname{tr}(YX))\).
If \(f\) takes integral values, multiplying its Fourier coefficients
by \(q^u\) makes them integral. The dual-half translations of the split
oscillator restrict to these characters on its integral matrix box.

\teamanchor{proof.residue-determinant-fourier}%
For \(l\ge1\) and a nontrivial multiplicative character \(\xi\) of
\(k^\times\), extend \(A\mapsto\xi(\det A)^{-1}\) by zero on
singular \(l\times l\) matrices. Its counting transform with
positive additive sign is
\[
 S_\xi(B)=\sum_{A\in\mathrm{GL}_l(k)}
        \xi(\det A)^{-1}\mathbf e(\operatorname{tr}(BA)),\qquad
 G_\xi=S_\xi(I_l).
\]
For \(B=0\), the determinant has fibres of equal size over
\(k^\times\), so multiplicative orthogonality gives \(S_\xi(0)=0\).
For \(B\ne0\), Li and Hu's counting transform
\cite[arXiv v1, (2.1), (2.13) and Theorem~2.1]{period-li-hu-gauss}
with \(U=B^{\mathsf t}\), \(\chi=\xi^{-1}\) and \(\lambda=\mathbf e\)
gives zero for singular \(B\) and \(\xi(\det B)G_\xi\) for invertible
\(B\), where
\[
 G_\xi=q^{l(l-1)/2}g(\xi^{-1},\mathbf e)^l,\qquad
 g(\chi,\mathbf e)=\sum_{a\in k^\times}\chi(a)\mathbf e(a).
\]
In \(g(\xi,\mathbf e)g(\xi^{-1},\mathbf e)\) put the second
summation variable equal to \(v\) times the first. The inner sum
\(\sum_{a\ne0}\mathbf e((1+v)a)=q1_{\{v=-1\}}-1\) gives
\(g(\xi,\mathbf e)g(\xi^{-1},\mathbf e)=q\xi(-1)^{-1}\).
Thus \(G_\xi G_{\xi^{-1}}=q^{l^2}\xi((-1)^l)^{-1}\).
Conjugating the counting sum and replacing \(A\) by \(-A\) gives
\(\overline{G_\xi}=\xi((-1)^l)G_{\xi^{-1}}\), so
\(|G_\xi|^2=q^{l^2}\).
Both Gauss factors are sums of roots of unity. Their product is
\(q^{l^2}\) times a root of unity, so \(G_\xi\) is a unit away from
the residue characteristic. Over a product
\(R\) of finite fields, with nontrivial additive and multiplicative
characters in each factor, the sums factor. The transform vanishes
when any component of \(B\) is singular, and the squared modulus of
its value at \(I_l\) is \(|R|^{l^2}\). For \(l=0\) or an empty
product of fields the Gauss factor is one.

For the rectangular function supported on \(X=\binom{A}{0}\)
with value \(\xi(\det A)^{-1}\) on invertible \(A\), the coefficient
at \(-Y\) is \(q^{-u}S_\xi(B)\), with \(B\) the leading square
block of \(Y\) and \(u\) the full number of entries of \(X\).
The scalar \(q^{-u}G_\xi\) and its inverse are integral away from
the residue characteristic.

\paragraph{The paired residue calculation.}
\teamanchor{proof.weighted-local-fourier-weil}%
Use \(R_N=(\mathbf F_N)^{P_N}\) and \(e\) for the last basis
vector in each rank. In rank \(n_j\), take \(d_j\) with last
entry \(N\) at \(P_N\cap\{w:w\mid\pi\}\) and last entry \(1\)
elsewhere, as for \(d_0\). Write \(b_y\) for the indicator that the
last column of an integral matrix is \(y\) modulo \(N\),
\(a_y\) for the corresponding last-row indicator, and
\(c_y(S)=\psi_N(e^{\mathsf t} S y)\) on integral matrices.
All are extended by zero outside the integral matrices.
In the split Schr\"odinger model the \(N\)-part of the glued
pair is a sum of translates by \(-y/N\) in the last column on
the \(\pi\)-half and by its conjugate in the last row.
At \(w\in P_N\) over \(\pi\), the translated first box tests
integrality of the other columns and \(T_{\rm last}-y/N\).
Equivalently it tests \(b_y(Td_{j})\). The other translate
multiplies the second box by \(\psi_N\) of its last row
against \(y\). At \(w\in P_N\) over \(\bar\pi\), the second
box instead tests \(S_{\rm last}-y^{\mathsf t}/N\),
using conjugation to identify the two \(\mathbf F_N\) coordinates,
and the first box gives the character of its last column
against \(y\). On this support the phase is
\(\psi_N((N S_{\rm last}\bmod N)\cdot(T_{\rm last}\bmod N))\).
In each integral first box on this half, \(z\) is its last
column and the phase is the same dot product. The product
over all places thus gives
\[
                     \sum_z b_z(Td_j)c_z(d'_{j+2}S),
\]
where \(d'_{j+2}\) has last entry \(N\) on
\(P_N\setminus\{w:w\mid\pi\}\). The other matrix coordinates
have the same integral tests in both expressions. In the
Schr\"odinger formula the self-pairing in the phase vanishes
for a translate supported on one split half. The remaining
linear term is the character \(\psi_N\) of the original
translation. It is unchanged by integral changes of the
lift of \(y/N\).

Write \(L_j^{\rm raw}[f]\) and \(R_j^{\rm raw}(g)\) for the lift and
right translation in the unshifted coordinates at \(P_N\).
With \(C_s(g)=\chi_{j,n_{j+1}}(g)\) and
\(C_t(k)=\chi_{j,n_j}(k)\), the local Weil action of \((g,k)\)
on the residue function is \(C_s(g)^{-1} C_t(k) f(k^{-1}Sg)\).
Here \(\chi_{j,r}\) is the base-change character for arrow \(j\)
at the determinant times \(|\det|^{-r/2}\) at \(P_N\).
Its character is unramified there because the chosen places and
the twist conductor are prime to \(N\).
Thus equivariance gives
\[
 L_j^{\rm raw}[f(k^{-1}\,\cdot\,g)]
   = C_s(g) C_t(k)^{-1}
      R_{j+1}^{\rm raw}(k)L_j^{\rm raw}[f]R_j^{\rm raw}(g^{-1}).
\]
Applying the lift to the Weil translate by \((d_j,d_{j+1})\)
defines the placed map
\[
 L_j[f]=R_{j+1}^{\rm raw}(d_{j+1})
            L_j^{\rm raw}[f]R_j^{\rm raw}(d_j^{-1}).
\]
Write \(R_j(g)=R_j^{\rm raw}(d_j g d_j^{-1})\).
Put \(B_j'=L_j[b_e]\) and \(u_j=d_{P_N}^{-1}\) in rank \(n_j\).
For integral invertible \(A,B\), split Weil covariance says
\[
   R_{j+1}(B)L_j[f(B\,\cdot\, A)]R_j(A)=L_j[f].
\]
Both determinant characters on the compact groups are one.
For \(u_{j+1}^{-1}S u_j\), write \(S\) in blocks with its
last row and column separated. Conjugation divides the
top part of the last column by \(N\), multiplies the
left part of the last row by \(N\), and fixes the bottom
right entry. Hence \(a_e(u_{j+1}^{-1}S u_j)=b_e(S)\),
including their support conditions. The full covariance gives
\[
   R_{j+1}(u_{j+1}) L_j[a_e]=\gamma_j B_j' R_j(u_j),
   \qquad
   \gamma_j=\prod_{w\in P_N}N^{(n_{j+1}-n_j)/2}.
\]
At each place the unramified character values at the two
last-coordinate determinants cancel, leaving the displayed
absolute-value power.
In particular \(|j_N(\gamma_j)|_N\le1\).

When a component of \(y_{\rm last}\in R_N\) vanishes, the
sum testing that last entry is invariant under a source
central unit at that place. Its lift kills a vector in the
image of \(1\) minus this unit's translation. The ramifying
differences give this condition separately at every \(w\in P_N\).
Expanding \(c_e\) along its last column and last row, respectively,
therefore gives for ramified \(\phi\)
\[
  R_{j+1}(u_{j+1})L_j[c_e]\phi
       =F_{j+1}B_j'\phi
       =\gamma_j B_j'F_j\phi ,
\]
where \(F_j=R_j(u_j)\sum_{y_{\rm last}\in R_N^\times}
 \psi_N(y_{\rm last})R_j(k_y)\).
In the last-column expansion use \(k_y e=y\), and in the
last-row expansion use \(e^{\mathsf t}k_y=y^{\mathsf t}\).
If \(y=(v,t)\) with \(t\) a unit, one such residue matrix is
\[
        k_y=\begin{pmatrix}I+t^{-1}vv^{\mathsf t}&v\\
                             v^{\mathsf t}&t\end{pmatrix}.
\]
Its determinant is \(t\), by the Schur complement.
The operators \(F_j\) commute with the central translations.
The maps \(B_j'\) intertwine them, since simultaneous
multiplication by a central unit on both sides fixes the
residue argument. These two maps thus preserve the
ramifying-image conditions.

In the first arrow of a pair use \((g,k)=(d_{2i},1)\) in the
unshifted covariance formula. In the second use
\((g,k)=(1,(d'_{2i+2})^{-1})\). This removes the two
complementary diagonals from the matrix arguments and gives the
scalar
\[
 \chi_{2i,n_{2i+1}}(d_{2i})\
 \chi_{2i+1,n_{2i+1}}(d'_{2i+2}).
\]
Indeed the source determinant factor in the first arrow is
read in rank \(n_{2i+1}\), and the target factor in the second
arrow in rank \(n_{2i+1}\). The intermediate translations
by \(d_{2i+1}\) cancel when the maps are written in placed
coordinates. At the exterior stages there are the \(d_{2i}\)
and \(d_{2i+2}\) shifts of the placed maps, with the last
factor \(R_{2i+2}(u_{2i+2})\) since
\(d_{2i+2}d'_{2i+2}=u_{2i+2}^{-1}\).
Each \(w\in P_N\) contributes to exactly one of the two
determinants. The \(N\)-valuation of its character value there
is the signed infinity weight at the matching place, by the
same ray-class argument as in the marked transfer. Its absolute
value as an exponent is at most \(2b\) by the stage weight bound.
The absolute-value
power in \(\chi_{j,r}\) has \(N\)-adic size at most one for
these diagonals. Thus the scalar for this pair has \(N\)-adic
size at most \(N^{2fb}\).

In the remaining composition
\(R_{2i+2}(u_{2i+2})\sum_y L_{2i+1}[c_y]L_{2i}[b_y]\),
the terms with \(y_w=0\) at any \(w\) kill the ramified input.
Every other \(y\) is \(ke\) for some integral invertible \(k\).
Covariance gives \(L_{2i}[b_y]=R_{2i+1}(k)B'_{2i}\) and
\(L_{2i+1}[c_y]R_{2i+1}(k)=L_{2i+1}[c_e]\).
The sum is therefore the number of these vectors times
\(F_{2i+2} B'_{2i+1} B'_{2i}\) on the input.
Move the \(F\) through all preceding \(B'_j\) using the
same commutation identity. Induction over the pairs gives
a single scalar times
\[
                       B'_{m-1}\cdots B'_0 F_0^{m/2}\phi .
\]
The counts of residue vectors are integers and every \(\gamma_j\)
is \(N\)-adically bounded by one. The scalar is shared by all
terms of the good datum
and has \(N\)-adic size at most \(N^{mfb}\), which suffices for
the allowance \(N^{2mfb}\).

The gauge bound for \(B'_j\) follows from
\hyperlink{proof.weighted-local-source-gauge}{the placed source
gauge at \(N\)} and
\hyperlink{proof.near-reference-kernel}{the finite Fourier
calculation for residue functions}.
Additive inversion of the last-column indicator uses the order
\(N^{f n_j n_{j+1}}\) of the residue matrix group as denominator.
The numerators are sums of roots of unity, so
\(N^{2f n_j n_{j+1}}\) clears the coefficients. Project each translated datum at \(N\)
onto the integral-box vacuum. The projection vanishes when the
translation vector fails the integral-box test at \(N\).
Each additive character on the
box is then a Heisenberg translation of the projected vacuum, with
possible simple poles only at \(\overline{P_N}\).
Choose \(\delta\in\mathcal O_K\)
zero modulo the prime of \(K\) induced by \(j_N\) and
one modulo its conjugate. All places of \(\overline{P_N}\)
are over the first prime, and hence multiplication by
\(\delta\) clears the poles. The conjugate \(\bar\delta d\)
is a unit at \(j_N\). In the normalized standard-data
estimate the per-box ratio
\(|j_N(\bar\pi_G)/j_N(\bar\delta d)|_N\) is one.
After removing the Fourier denominator the gauge cost is
at most \(N^{2f n_j n_{j+1}}\le N^{fb}\).
The last-column indicator is stable under the two conjugated
stabilizers. For \(A,B\) fixing the respective last vectors
modulo \(N\), \(B^{-1}S A e=e\) in the residue field exactly
when \(S e=e\), and integral invertibility preserves the
integral box. Thus the shifted lattices and the class-sum
calculation use the same levels and gauges.

For the final restriction the \(d_m\)-shift contributes
\(N^{-b_\tau}\) in the last-coordinate action at embeddings with
\(\overline{\lambda(\tau)}\mid\pi\).
By the branching identity these factors match, in the valuation,
the scalar \(\prod_\tau\Phi_\tau(\bar\pi)^{-b_\tau}\) in the
restriction. The integer branching map is integral in the
remaining rank. Consequently the usual output Weyl gauge is
at most \(N^{3mfb}\) on the columns passing the test, and the
index bound just proved pays for the required local submodule.

\subsection{A common scalar and the paired index}
\teamanchor{proof.weighted-short-paired-index}%
Define \(\beta_p\) and the common scalar \(q\) by
\[
  \beta_p=\lceil\gamma_p-e_p\rceil,\qquad
  q=\prod_p p^{-\beta_p}>0,\qquad B_s=qA_s .
\]
The product has finite support. At an embedding above \(p\) the
factor \(q/p^{-\beta_p}\) is a unit. At a small non-split prime,
\(\beta_p\le\gamma_p-2\ell_p\) for large \(x\) because \(\ell_p\ge1\)
uniformly. At \(N\) we have
\(\beta_N=\lceil-4mfb\rceil\le-3mfb\).
At the remaining primes \(\beta_p=0\).
Thus the local estimates give, for every finite tuple of integral
ramified columns and every twist of level norm prime to \(p\),
an integral coefficient matrix of determinant valuation at most
\(C e_p\) for which the recombined definite lifts multiplied by
\(q\) are integral at the specified embedding. By the common
seesaw and the integral projection this also holds for the
corresponding \(\Theta_\vartheta B_s\)-images at any fixed \(s\).

At the archimedean embeddings the same \(q\) satisfies
\[
       2\log q+2\sum_p\gamma_p\log p
       \ \le\ 2\sum_p e_p\log p\ \le\ 2\mathcal B .
\]
Use the spanning set \(S\) from \eqref{eq:weighted-A-short-column}
in \eqref{eq:weighted-A-chain-bound} with \(A=\mathcal B\).
Since \(4\mathcal B\le L\) for large \(x\), we obtain
\begin{equation}
\label{eq:weighted-short-forms}
   \|\Theta_1 B_s\phi\|_\sigma^2\le e^{h_{\rm sh}},\qquad
              h_{\rm sh}=h_{\rm main}-m\,\mathrm{rem}+L
       \quad(\phi\in S,\ s\in\mathcal G,\
                 \sigma\in\operatorname{Aut}(\mathbf C)).
\end{equation}

Fix a finite family of rows with assigned expressions
\(y_i=B_{s_i}\phi_i\) on integral ramified columns and put
\(\mathcal S=\{s_i\}\).
For a prescribed \(\iota=(p,j_\iota)\), take a twist \(\theta\) with
level norm prime to \(p\). At each of \(j_\iota\) and
\(j_\iota\circ\operatorname{conj}\), group the rows by \(s_i\),
recombine each block of columns, and put its matrix on the
diagonal in the given row order. The resulting matrices \(U_+\) and \(U_-\) have entries in the
respective valuation rings. They make the lifts of the assigned rows
for the same twist \(\theta\) integral at the two embeddings. The
determinant valuation of each matrix is at most
\(|\mathcal S|C e_p\). Put
\[
    E_p=|\mathcal S|C e_p\log p,\qquad
    \delta=|\mathcal S|C\mathcal B .
\]
The paired index bound is
\begin{equation}
\label{eq:weighted-A-paired-index}
 -\log|j_\iota(\det U_+)|_p
 -\log|(j_\iota\circ\operatorname{conj})(\det U_-)|_p\le F_p,
       \qquad F_p=2E_p .
\end{equation}
The summed allowance for \(e_p\) gives \(\sum_p F_p\le2\delta\).
The maps, assigned row expressions and \(F_p\) are fixed before the
coefficient place is chosen. This proves
Theorem~\ref{thm:short-integral-forms}.

\section{Relative trace and selection of short rows}
\label{sec:trace-rows}

\leavevmode\teamanchor{proof.weighted-rank}%
Let \(W=\operatorname{im}\rho(e_0)\) be the good row space and
\(R=\dim_{\mathbf C}W\). Use the scaled maps \(B_s\) and the short
spanning set of integral ramified columns from
Section~\ref{sec:weighted-short}, with squared norm bound
\(e^{h_{\rm sh}}\) and finite allowances \(e_p\).

\begin{theorem}[Short rows of nearly full rank]
\label{thm:weighted-short-rows}
For every sufficiently large integer square \(x\), \(R>0\). There is a set of
translates \(\mathcal S\) and a fixed \(n\)-tuple of independent rows
\(y_i=B_{s_i}\phi_i\), with \(s_i\in\mathcal S\) and \(\phi_i\) in the
short spanning set, such that, for \(\eta_0=b^{-3/2}\),
\[
 n\ge(1-4\eta_0)R,\qquad
 |\mathcal S|C\le5R\log(1+b^2),\qquad
 \operatorname{covol}_{\sigma}^2(\Theta_1 y)\le e^{nh_{\rm sh}}
 \quad(\sigma\in\operatorname{Aut}(\mathbf C)).
\]
For every coefficient prime \(p\), embedding \(j\) over \(p\), and
twist \(\theta\) of level norm prime to \(p\), the same tuple of rows has
the integral recombinations in \eqref{eq:weighted-A-paired-index} at
\(j\) and \(j\circ\operatorname{conj}\).
Their combined logarithmic determinant cost is at most
\(F_p=2|\mathcal S|C e_p\log p\), with
\(\sum_p F_p\le 2|\mathcal S|C\mathcal B\). The translates, preimages,
untwisted norm bounds and allowances are fixed before \(p,j,\theta\).
\end{theorem}

\subsection{Normalization of the relative trace}
\label{sec:trace-normalization}
Write $G=\mathcal G=G_0\times G_1$, where
$G_i$ is the product at the chosen places over $g_i$. Let $K(g)$ be the row
principal level in the common finite adelic unitary group of rank $r$ and
$K_r$ its full lattice stabilizer. Thus $K_r/K(g)=G$. Let $S=U\rtimes H_0$
be the Bessel subgroup on $Y_0$, with $U$ unipotent and $H_0=U(X_0)$ fixing
the frame. Use the class representatives $h_c$ in $H_0(\mathbf A_f)$ and
the Bessel coordinates of the filling datum. The column coordinate
isomorphism first translates by the central lattice-scale element and then
takes the Weyl-to-Bessel coordinates of the class values. Equip this space
with the Euclidean inner product for the basis $e_{c,i}$ indexed by
a class $c$ and a tuple $i$ of Bessel-coordinate indices. Both index sets
are nonempty, so $C>0$.

\subsubsection{Unfolding the normalized pairings}
\leavevmode\teamanchor{proof.gram-unfolding}%
For a discrete subgroup \(\Gamma\) of a second-countable unimodular
group \(D\), let \(\Phi_i\) be left \(\Delta_i\)-invariant seeds,
\(\Delta_i\subseteq\Gamma\). Use Haar on \(D\) and counting measure on
the discrete subgroups. If the product of the two periodizations
of \(|\Phi_i|\) is integrable on \(\Gamma\backslash D\), then
\begin{equation}
 \label{eq:relative-gram-unfolding}
 \begin{aligned}
  \langle \operatorname{Per}_1\Phi_1,\operatorname{Per}_2\Phi_2\rangle
  &=\int_{\Delta_1\backslash D}\overline{\Phi_1(y)}
                              \operatorname{Per}_2\Phi_2(y)\,dy\\
  &=\sum_{\gamma\in\Delta_1\backslash\Gamma/\Delta_2}
        \int_{\Delta_\gamma\backslash D}
                       \overline{\Phi_1(y)}\Phi_2(\gamma^{-1}y)\,dy,
 \end{aligned}
\end{equation}
where \(\operatorname{Per}_i\Phi_i(y)=
\sum_{\alpha\in\Delta_i\backslash\Gamma}\Phi_i(\alpha y)\)
and \(\Delta_\gamma=\Delta_1\cap\gamma\Delta_2\gamma^{-1}\).
The inner product is linear in its second entry. Unfolding the first
periodization gives the first integral. The left \(\Delta_2\)-cosets
in the double coset of \(\gamma^{-1}\) have representatives
\(\gamma^{-1}\alpha\) for \(\alpha\in\Delta_\gamma\backslash\Delta_1\).
Joining the corresponding translates of the fundamental domain gives
the last integral. Tonelli for the absolute-value seeds justifies the regrouping.

\teamanchor{proof.weighted-bessel-unfolding}%
Use the product of the filling Haar measures at infinity and the common
finite Haar measure $d\mu_f$ on the row group. The quotient by rational
points uses counting measure. At infinity write $dy$ as the disintegration
along $U_\infty$, with the filling Haar measure $du$ on $U_\infty$ and
quotient measure $d\dot y$ on $U_\infty\backslash G_\infty$. The product
of full Bessel vectors is $W(y)$, with
$\int W_i(y)\overline{W_j(y)}\,d\dot y=\delta_{ij}$. It transforms on
$U_\infty$ by its Bessel character and on $H_{0,\infty}$ by the unitary
Bessel-coordinate representation. The unipotent cutoff $\beta_c$ satisfies
$\sum_{u\in U_c}\beta_c(uy)=1$ for
$U_c=U(F)\cap h_c K(g)h_c^{-1}$, where $F=E^+$. Its integral along each
$U_\infty$ orbit is $\operatorname{vol}(U_c\backslash U_\infty)=\nu$, the
same number for each $c$. Use the quantitative partition of
Section~\ref{sec:trace-frame-bounds}. Replacing the partition leaves the
periodized map unchanged by the cutoff independence in the
\hyperlink{proof.weighted-poincare-realization}{periodization argument}.
Take the signed frame scales \(s_{va}\)
from the \hyperlink{proof.weighted-real-bessel-vectors}{real Bessel frame}.
Put $\varrho=m/2-1$, $k=\kappa$, $d_U=\varrho(\varrho+k)$ and
\begin{equation*}
 \begin{aligned}
   D_U&=\prod_{v\in\Phi}\prod_{a=0}^{\varrho}
                     (s_{va}^2)^{k+2(\varrho-a)},\\
   \nu&=\frac{(g^{2d_U+\varrho}/N^k)^f\,|\operatorname{disc}E|^{\varrho/4}}
              {\operatorname{vol}(\widehat{\mathcal O}_E)^{d_U}D_U},
   &\operatorname{vol}(\widehat{\mathcal O}_E)&=
                2^f|\operatorname{disc}E|^{-1/2}.
 \end{aligned}
\end{equation*}
Here $g=g_0g_1$ and $\varpi$ is the chosen generator of the different
with $\bar\varpi=-\varpi$. Write $\sigma_U(u)$ for the sum of the
entries just above the diagonal of the frame block. For the standard
additive character \(\psi=\psi_\infty\psi_f\) of \(\mathbb A_E/E\), put
\[
 \chi_\infty(u)=\psi_\infty\bigl(-\sigma_U(u)/(g\varpi)\bigr),
 \qquad \chi_f(u)=\psi_f\bigl(-\sigma_U(u)/(g\varpi)\bigr).
\]
The real Bessel law is \(W(uy)=\chi_\infty(u)W(y)\) in rational
coordinates. The character \(\chi_f\) is trivial on the principal
congruence subgroup of \(U\), and \(\chi_f(u)\chi_\infty(u)=1\)
for \(u\in U(F)\).

\paragraph{Covolume of each unipotent fibre.}
\teamanchor{proof.weighted-unipotent-covolume}%
Use the rational frame \(e_0,\ldots,e_{\varrho-1},z\) and its dual
isotropic vectors \(e_0^*,\ldots,e_{\varrho-1}^*\).
The finite class basis matrix \(B_c\) is the product of the Bessel
lattice change and the class representative in \(H_0\). It fixes
the hyperbolic pairs. In the filling lattice the Bessel change
replaces the last core vector \(e\) by \(e/\bar\pi+z/N\).
Since \(\pi\bar\pi=N\), we have \(|\bar\pi|_f^2=|N|_f=N^{-2f}\). The class representative is an
isometry, so the determinant of \(B_c\) on the middle block has
finite modulus \(N^f\). The class lattice is self-dual since the
Gram matrix in the two changed coordinates is
\(\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)\), which
has determinant \(-1\).

At row \(a\) remove the outer hyperbolic plane from the subspace
remaining after rows \(0,\ldots,a-1\). Write \(J_a\) for the form on
the space \(Y_a\) after this removal, of dimension
\(d_a=k+1+2(\varrho-1-a)\) over \(E\). The row subgroup is formed
by the matrices
\[
 n_a(l,t)=
 \begin{pmatrix}1&l&t\\0&I&-J_a^{-1}l^*\\0&0&1\end{pmatrix},
 \qquad t+\bar t=-lJ_a^{-1}l^* .
\]
Here \(l\) is a row on \(Y_a\). Projection to \(Y_a\) gives the next
unipotent group. This projection splits both over the reals and on
the class lattice at principal level since its basis respects the
decomposition into the outer pair and \(Y_a\).
Let \(B_{c,a}\) be the restriction of the class basis matrix to
\(Y_a\). In this basis the conditions on the row and its conjugate
column are equivalent to
\((l/g)B_{c,a}\in\widehat{\mathcal O}_E^{\,d_a}\), by self-duality.
For such an \(l\), the scalar \(lJ_a^{-1}l^*/g^2\) is in \(\mathcal O_F\).
Take \(\omega=-\zeta_3\in\mathcal O_E\), which has trace one since
the field contains the \(5040\)-th roots of unity. Thus
\(t=-\omega lJ_a^{-1}l^*\) satisfies the equation and lies in
\(g\mathcal O_E\).
All other admissible \(t\) differ from it by \(gi\mathcal O_F\), since
the datum contains \(i\) and \(\mathcal O_E\cap F=\mathcal O_F\).
Consequently every row in the displayed lattice occurs, and its
central fibre is a translate of the same skew lattice.

In a row subgroup multiplication translates the free complex row
and shears \(\operatorname{Im}t\), so their Lebesgue measure is Haar.
In the product \(n_a(l,t)\operatorname{diag}(1,h,1)\) the free row
is \((lh,t)\), giving Jacobian one at fixed \(h\) since \(|\det h|=1\).
Successive disintegration therefore gives the product measure in the
free entries. This is also the Haar measure used for
the Bessel quotient. On the group fixing the frame, the free complex
entries in \(X_0\) and the independent real entries of the skew
matrix are the defining coordinates of that Haar measure.
The quadratic correction translates each skew fibre, and right
multiplication by the upper unitriangular lift at fixed frame entries
is triangular with diagonal one on the remaining free entries.

The standard \(\mathcal O_E\)-lattice in the complex embeddings has
covolume \(2^{-f}\sqrt{|\operatorname{disc}E|}\).
For the row lattice cut out by \(lB_{c,a}\in\widehat{\mathcal O}_E^{\,d_a}\)
the covolume is this quantity to the power \(d_a\) times
\(|\det B_{c,a}|_f=N^f\). The determinant factor follows by elementary
divisors at the finite places. The imaginary lattice
\(i\mathcal O_F\) has covolume
\(\sqrt{|\operatorname{disc}F|}=|\operatorname{disc}E|^{1/4}\),
since \(E/F\) is
\hyperlink{proof.weighted-datum-characters}{unramified at every finite place}.
In rescaled real coordinates the complex entry in column \(j\) is
multiplied by the scale of \(j\) divided by that of \(e_a\), and the
central entry by \(s_{va}^{-2}\). The two scales at an inner
hyperbolic pair are inverses. The complex entries in \(X_0\) have
column scale one and the entry in column \(z\) has squared column
scale \(s_{v\varrho}^2=1/N\). Hence the real Jacobian at \(v\) on
row \(a\), including the level factor \(g\), is
\[
 g^{2d_a+1}s_{v\varrho}^2\,
       (s_{va}^2)^{-k-2(\varrho-a)} .
\]
In multiplying over the rows, \(N^{f\varrho}\) from the finite
determinants cancels the factor
\(\prod_v s_{v\varrho}^{2\varrho}=N^{-f\varrho}\).
The extra factor for \(a=\varrho\) in \(D_U\) contributes
\(\prod_v s_{v\varrho}^{2k}=N^{-kf}\) when the remaining product is
written over \(D_U\). As \(\sum_a d_a=d_U\), this gives the displayed
\(\nu\) on each class. Integration of the partition of unity on a
fundamental domain gives the same number on each unipotent fibre.

For a set $T$ of rational terms define the blocks
\begin{equation*}
 A_T(c,s,c')_{ij}=\sum_{\substack{\gamma\in T\\
            h_c^{-1}\gamma_f h_{c'}\in K_r\\
            \overline{h_c^{-1}\gamma_f h_{c'}}=s}}
    \int\beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)
          W_i(y)\overline{W_j(\gamma_\infty^{-1}y)}\,dy.
\end{equation*}
The bar denotes reduction in the filling lattice frame. Apply the
\hyperlink{proof.gram-unfolding}{Petersson unfolding}
\eqref{eq:relative-gram-unfolding} with both \(\Delta_i=\{1\}\).
The first seed is \(s_{(c,i)}\). Represent \(s\) by \(k\in K_r\)
in the filling frame. In the ambient coordinates the right level
is \(\eta K(g)\eta^{-1}\) and the second seed \(s_{(c',j)}\) is
right-translated by \(\eta k\eta^{-1}\), as in the
\hyperlink{proof.weighted-stage-zero-lattice-chart}{stage-zero lattice chart}.
Absolute integrability follows from the uniform absolute sum and
\(L^1\) seed bound in the
\hyperlink{proof.weighted-poincare-realization}{weighted periodization}.
Taking the conjugate gives the order of factors in \(A_T\).
Write a point of the first seed's finite support as
\(x_f=h_c k_1\eta^{-1}\), with \(k_1\in K(g)\). The shifted second
seed has finite support there precisely when
\[
 \gamma_f^{-1}x_f(\eta k\eta^{-1})
   =\gamma_f^{-1}h_c k_1 k\eta^{-1}\in h_{c'}K(g)\eta^{-1}.
\]
Since \(K(g)\) is normal in \(K_r\), this is equivalent to
\(h_c^{-1}\gamma_f h_{c'}\in kK(g)\), independently of \(k_1\).
The finite integral then has the full coset volume \(\mu_f(K(g))\)
by unimodularity.
Write \(\mathcal Q\) for the unscaled Poincar\'e map
\(\mathcal P\) in the Euclidean column coordinates, and
\(P=(\mu_f(K(g))\nu)^{-1/2}\mathcal Q\). Then
\begin{equation*}
 \langle\rho(s)Pe_{c',j},Pe_{c,i}\rangle=A_{\rm all}(c,s,c')_{ij}/\nu.
\end{equation*}
Hence the \(ij\)-entry of this block of \(K(s)=P^*\rho(s)P\)
is \(\overline{A_{\rm all}(c,s,c')_{ij}}/\nu\).
If \(i_{c_*}\) takes the coordinates of \(c_*\phi\) on
\(\mathcal C_{\rm ram}\), the same projection as in
\eqref{eq:weighted-seesaw-evaluated} gives
\[
 B_s=q|\mathcal G|\,\rho(e_0)\rho(s)\mathcal Q i_{c_*}.
\]
The coordinate isomorphism and the nonzero scalars preserve preimage
dimensions for the rank calculation.

\leavevmode\teamanchor{proof.weighted-class-freeness}%
Let \(\eta\in S(F)\) have principal position
\(h_c^{-1}\eta_f h_{c'}\in K(g)\), and write \(h_\eta\) for the
\(H_0\) component of \(\eta\). The
\hyperlink{proof.weighted-stage-zero-lattice-chart}{glued middle quotient}
extracts the \(H_0\) component \(h_c^{-1}(h_\eta)_f h_{c'}\) of
this principal position at the column level \(K_0^X\).
The class representatives and freeness at that level give \(c=c'\)
and \(h_\eta=1\).
Consequently \(\eta\in U_c\). If it fixes the augmented frame,
it belongs to the frame-fixing subgroup \(U_c^0\).
If it also fixes the dual hyperbolic frame, it lies in \(H_0(F)\)
and equals one.

At \(s=1\), every term in \(S(F)\) therefore has \(c=c'\) and
\(\gamma\in U_c\). The rational unipotent phase at
infinity is trivial on $U_c$ by the finite congruence and the product
formula for the additive character. The sum of the second cutoff over
$U_c$ is one. Integration of the first cutoff along $U_\infty$ then gives
$\nu I_C$ for this block matrix. More generally, write $J$ for the image
of the integral points of $S$ in $G$, and $T_S(s)$ for the normalized
matrix obtained from the $S(F)$ terms. For $t\in J$, each class $c$ has
exactly one class $c'$ with an $S(F)$ term over $(c,t,c')$ modulo the
unipotent actions. The existence follows by decomposing the $H_0$ part
using the column classes and approximating the unipotent part by a
rational unipotent in its prescribed finite open coset. Multiplying one
term by the inverse of another reduces uniqueness to the case $s=1$.
It follows that $T_S(t)$ permutes the class fibres by unitary operators.
It vanishes outside $J$ and $T_S(1)=I_C$. Translating a rational term by
one such $S(F)$ element permutes the rational terms over the corresponding
class and residue labels. To see that this transport preserves the
cutoff normalization, group the absolutely summable terms into
$U_c$--$U_{c'}$ double orbits. In an orbit represented by $\gamma$,
summing the second cutoff over $U_{c'}$ gives one and summing the
first cutoff over $U_c$ modulo
$U_c\cap\gamma U_{c'}\gamma^{-1}$ unfolds the first integral to the
quotient by that intersection. The two Bessel factors have trivial
phase under the respective class unipotents. Thus the orbit integral
is independent of the choices of the two partitions. Applying the
Bessel transformation law to the transported orbit gives
\begin{equation*}
  K(ts)=T_S(t)K(s),\qquad T_S(ts)=T_S(t)T_S(s)\quad(t\in J).
\end{equation*}
For $s$ supported in $G_i$, only the fixed class fibres contribute to
$\operatorname{tr}T_S(s)$. A term in such a fibre has its $H_0$ part
integral and congruent to one above $g_{1-i}$, so freeness at that single
level forces this part to be one. Conversely an integral unipotent
reduction acts on all fibres by its phase, by rational unipotent
approximation. A lift \(u\) gives phase \(\chi_\infty(u)\) in the
unfolded block \(A_{S(F)}\), from conjugating \(W_j(u^{-1}y)\).
The matrix \(T_S(s)\) conjugates that block, so its phase is
\(\chi_f(u)\). Thus $\operatorname{tr}T_S(s)=C\chi_U(s)$ for these $s$,
where $\chi_U$ is the reduction of \(\chi_f\) on integral $U$,
extended by zero.

\subsection{Finite types, transfer and the row-space dimension}
\label{sec:trace-dimension}

\subsubsection{The share of allowed finite types}
\teamanchor{proof.weighted-good-share}%
The good idempotent $e_0$ is the product of two central orthogonal
idempotents $e^{(i)}\in\mathbf C[G_i]$. At a chosen place $w$ above
$g_i$, an allowed label is a monic squarefree polynomial of degree $r$
with nonzero constant term and no root $x\in k_w$ satisfying
$x^{M_\omega}=1$, where $M_\omega=(Md)^{s+6}$. A good tuple uses allowed
labels at every place and includes an irreducible label whose root generates
$\mathbf F_{q^r}^{\times}$, where $q=g_i$. Take the Green irreducible
representations for these labels with the characters fixed in the datum.
For a label with irreducible-factor degrees \(d_1,\ldots,d_l\),
the \hyperlink{proof.green-unipotent-criterion}{squarefree degree formula}
\eqref{eq:squarefree-green-degree} gives
\[
 \frac{\dim(\tau_c)^2}{|\mathrm{GL}_r(k_w)|}
   = q^{-r}\frac{\prod_{j=1}^r(1-q^{-j})}
                  {\prod_{h=1}^{l}(1-q^{-d_h})^2}
   \ge q^{-r}(1-r/q),
\]
since \(\sum_h d_h=r\) and each numerator factor is at least \(1-1/q\).
The corresponding idempotent
has coefficient $\dim(\tau_c)\chi_{\tau_c}(u^{-1})/|\mathrm{GL}_r(k_w)|$
at $u$. Its identity coefficient is its share in the regular
representation.

At most $(1+M_\omega)q^{r-1}$ monic degree-$r$ polynomials have
a forbidden linear factor, including $X$. At most
$\sum_{1\le j\le r/2}q^{r-j}\le2q^{r-1}$ are divisible by a
nonconstant monic square. The regular share of all allowed labels
is therefore at least $1-(M_\omega+3+r)/q$. The number of primitive
labels is $\varphi(q^r-1)/r$, since a primitive root lies in no proper
subfield. If $n$ has $a$ distinct prime factors, its $j$-th prime factor
is at least $j+1$, so $\varphi(n)/n\ge1/(a+1)\ge1/(1+\log_2 n)$.
Consequently the primitive share is at least $c_0/(r^2\log q)$ for an
absolute $c_0>0$ at these scales. There are $f$ factors in $G_i$, with
$f\asymp x^{11}\log x$, $r\asymp x^5$, $M_\omega=x^{O_d(1)}$ and
$b^{10}\le q\le b^{11}$. For $x$ sufficiently large the union bound
for forbidden factors and the product bound for missing all primitive
factors give
\begin{equation}
 \label{eq:weighted-bad-share}
  \beta_i:=(1-e^{(i)})(1)\le
   \frac{f(M_\omega+3+r)}{q}+\exp\!\left(-\frac{c_0 f}{r^2\log q}\right)
   \le b^{-8}/2.
\end{equation}
The first term is $b^{-10+o(1)}$, and $f/(r^2\log q)$ is at least a fixed
positive multiple of $x^{1-\varepsilon}\log x$.

\subsubsection{Transfer of traces on the good types}
\teamanchor{proof.weighted-good-transfer}%
Work over $F=E^+$ with base field $\mathbf Q$ for restriction of scalars.
The Hermitian space $W_j$ has diagonal entries consisting of
$\kappa+j-1$ copies of $1$ and $m-j$ copies of $-1$.
The finite adelic frames on $Y_0$ and on each $W_j$ identify their finite
groups, compact subgroups, and reduction maps with the same $G_f,K_r,K(g)$
and $G$. At each real place take one discrete-series representation for
the given signature, with the same regular Harish--Chandra parameter up
to permutation.
For its specified unit vector \(v_\pi\) and formal degree \(d_\pi\), take
the convolution kernel \(e_\pi(u)=d_\pi\overline{\langle v_\pi,\pi(u)v_\pi\rangle}\).
The parameter gaps give \(e_\pi\in L^1\). By the
\hyperlink{proof.bessel-real-projector}{formal-degree projection}
\eqref{eq:formal-degree-projector}, evaluation at \(v_\pi\)
identifies the multiplicity space and the \(e_\pi\)-fixed space as
modules for the commuting finite Hecke action.
Let $p$ be a common level-preserving Hecke operator away from the chosen
places and their conjugates. Its realizing element is a finite linear
combination of translations which are trivial there. Sandwich each
translate by the averaging idempotent of the fixed compact subgroup away
from the chosen places. This gives a finite-away convolution operator with
the same action on principal-level forms. Use Haar probability on this
compact subgroup and the same finite test function on every inner form.

For each good tuple, insert the tensor product of its finite type
idempotents. At a primitive factor over \(g_i\) the group is
\(\mathrm{GL}_r(F_v)\), and the Green label gives an irreducible cuspidal
type \(\tau\) of \(\mathrm{GL}_r(k_v)\). Inflate \(\tau\) to the maximal
parahoric \(K_v=\mathrm{GL}_r(\mathcal O_v)\) and extend it to its
normalizer \(F_v^\times K_v\) by extending the scalar-unit character
unitarily to \(F_v^\times\). Compact induction of this extension is
irreducible supercuspidal by Moy and Prasad
\cite[Proposition~6.6, pp.~114--115]{trace-moy-prasad}.
The diagonal coefficients of vectors supported on the inducing
subgroup are supported there and restrict on \(K_v\) to coefficients
of \(\tau\). Conjugate and sum the coefficients of an
orthonormal basis, and truncate by \(1_{\mathcal O_v^\times}(\det u)\),
which cuts the support down to \(K_v\). With \(K_v\) of Haar mass one
the idempotent \(\dim\tau\,1_{K_v}(u)\chi_\tau(u^{-1})\) is thus
\(\dim\tau\) times a sum of truncated diagonal coefficients of the
contragredient supercuspidal representation.

For a supercuspidal \(\pi\) of \(\mathrm{GL}_r(F_v)\), multiplying a
normalized diagonal coefficient by a smooth compactly supported
function of the determinant gives a strongly cuspidal test. Its
nonelliptic orbital integrals vanish, and a nonzero trace on an
irreducible unitary representation requires it to be
\(\pi^\vee\otimes(\xi\circ\det)\) for some character \(\xi\) of \(F_v^\times\)
\cite[\S1.9 and Lemma~1.9.1, pp.~667--668]{trace-harris-labesse}.
The tests above therefore force supercuspidality at the two distinct
split places over \(g_0\) and \(g_1\).

Every good tuple has a primitive split factor. The
\hyperlink{proof.finite-type-constant-term}{local constant-term test}
applies on each inner form using its identified finite lattice,
so the good space is cuspidal.
The real center after restriction of scalars to \(\mathbf Q\)
is the compact product \(\prod_{v\mid\infty}U(1)\).
Smooth vectors of a cuspidal automorphic representation have rapid
decay on generalized Siegel sets
\cite[(2.1), Lemma~2.21 and Theorem~2.24, arXiv:1106.2149v1, pp.~6 and~11--12]{p2miller-schmid-decay}.
At the fixed finite level, reduction theory covers the finitely many
arithmetic quotients by such sets. Thus the smooth cuspidal vectors
of the chosen discrete-series types belong to the bounded model,
and the cuspidal trace is the trace on the full good space.

At a real place the group \(U(p,q)\) has compact center.
With \(K_v\) a maximal compact subgroup, Clozel and Delorme give a
compactly supported smooth \(K_v\)-finite
pseudo-coefficient for its discrete series \(\pi_v\), with trace one
on \(\pi_v\) and zero on every other basic representation in the
chosen Haar measure. The basic-character expansion preserves
infinitesimal character, so a nonzero trace against this test
requires the infinitesimal character of \(\pi_v\)
\cite[\S5.2, discussion before Lemma~6 and the Corollary after
Proposition~4, pp.~212--213]{trace-clozel-delorme}.
For the decreasing regular Harish--Chandra parameter $\lambda_v$, the
differences and parity of its coordinates make
$\lambda_v-\rho_{\rm roots}$ dominant integral. This is the highest
weight of the finite-dimensional algebraic coefficient system with
infinitesimal character $\lambda_v$. For $p,q>0$, restriction to
$SU(p,q)$ preserves irreducibility because the central circle acts
by scalars and together they generate \(U(p,q)\).
By Salamanca Riba, an irreducible unitary Harish--Chandra module of
\(SU(p,q)\) with regular integral infinitesimal character is
\(A_{\mathfrak q}(\lambda)\), induced from an admissible character of
the Levi of a \(\theta\)-stable parabolic \(\mathfrak q=\mathfrak l+\mathfrak u\)
\cite[Theorem~1.2, p.~253, and \S4, pp.~257--259]{rank-salamanca}.
The inducing weight vanishes on Levi roots and is nonnegative on
the nilradical roots, hence is dominant for a compatible positive
system. In that order its shift by half the positive roots is the
dominant representative of the given infinitesimal character, so
\(\lambda\) is the coefficient system's highest weight in that order.
Vogan and Zuckerman give one-dimensional cohomology in degree
\(\dim(\mathfrak u\cap\mathfrak p)\) with the coefficient module of
lowest weight \(-\lambda\), where \(\mathfrak p\) is the noncompact part
\cite[Theorem~5.5, p.~74]{trace-vogan-zuckerman}.
This is the dual coefficient system. Its central character cancels
that of the original representation, so the cohomology on the finite
central cover descends to \(U(p,q)\). At a compact signature the
matching cohomology is in degree zero.

Harris and Labesse lift a cuspidal representation of the restriction
of scalars of the unitary group to a cuspidal representation of its
rational similitude group, whose restriction contains the original
representation \cite[Proposition~1.8.1, p.~667]{trace-harris-labesse}.
Their discrete-series theorem applies to such a lift when the
unitary factors are cohomological at every real place and their
Jacquet--Langlands transfers are supercuspidal at two distinct split
finite places
\cite[condition (B), p.~678, and Theorem~3.1.5, pp.~679--680]{trace-harris-labesse}.
The local transfers are the identity on the two split
\(\mathrm{GL}_r\) groups. The contributing real factors are therefore
discrete series, and the pseudo-coefficient and the formal-degree
projector both count the designated member once per copy.

The normalized real pseudo-coefficients are cuspidal, with vanishing
orbital integrals on nonelliptic regular classes
\cite[\S1.9, p.~668]{trace-harris-labesse}.
Use the transported group densities and matching Haar measures on
corresponding compact Cartans. The stable tempered characters are
sums of basic characters, so the test has total trace one on its
discrete-series packet and zero on the other tempered packets.
Shelstad's stable character comparison and its duality with
elliptic orbital integrals give the relative sign
\((-1)^{pq-p'q'}\) for the matching parameters in signatures
\((p,q)\) and \((p',q')\)
\cite[\S\S3--4, Lemma~5.3, p.~40, and Theorem~6.3 and Corollary~6.7,
pp.~42--44]{trace-shelstad}
\cite[proof of Theorem~3.1.6, pp.~680--681]{trace-harris-labesse}.
Both products \(pq\) and \(p'q'\) are even because \(r\) is odd, so
the two tests have the same stable orbital integrals.

The inner-form trace identity equates the cuspidal traces of compactly
supported smooth tests with common quasi-split transfer when one split
finite factor is a truncated coefficient of a supercuspidal
representation with supercuspidal Jacquet--Langlands transfer, a second
factor is cuspidal, and the factors are cuspidal at every place where
the groups differ
\cite[Proposition~1.10.6(a.1), (b.1), (c), pp.~671--672]{trace-harris-labesse}.
Apply this to each summand with the two primitive factors. The common
finite frames and measures identify the finite tests, and the normalized
real pseudo-coefficients supply the remaining cuspidal tests and the real
transfer. Summing over the diagonal coefficients and good tuples gives
equality of traces for each nonnegative power of the common Hecke
operator. Newton's identities give the common characteristic polynomial.

\subsubsection{The dimension bound from the definite inner form}
\teamanchor{proof.weighted-good-mass}%
The trace of the identity identifies \(R\) with the good dimension
on the definite \(W_m\), bounded by its full principal-level dimension.
The refinement from \(K_r\) to \(K(g)\) has index \(|G|\) and trivial
rational stabilizers by \hyperlink{proof.weighted-free-level}{freeness
at the split level}. The definite class count
\eqref{eq:weighted-definite-fine-count} gives
\(|G|\operatorname{mass}_r\) classes. At each class the local value space is the
compact \(U(r)\) representation of highest weight
\(\mu_i=\lambda_{v,i}-(r+1-2i)/2\) for the decreasing, unscaled
Harish--Chandra parameter \(\lambda_v\). Its algebraic extension to
\(\mathrm{GL}_r(\mathbf C)\) has the same dimension after twisting
by \(\det^{-\mu_r}\), which makes the highest weight a partition.
The \(\mathrm{GL}_r\) Weyl dimension product
\cite[Theorem~3.3, p.~1607]{trace-biswas-dimension} has numerators
\(\mu_a-\mu_b+b-a=\lambda_{v,a}-\lambda_{v,b}\) and denominators
\(b-a\). The dimension is
\[
  \frac{\prod_{a<b}(\lambda_{v,a}-\lambda_{v,b})}
       {\prod_{a=0}^{r-1}a!}.
\]
\subsubsection{Compact-dual Haar and formal degree}
\leavevmode\teamanchor{proof.compact-unitary-coordinate-volume}%
On \(U(j)\) use the invariant density given at the identity by real
Lebesgue in the independent imaginary diagonal entries and complex
strict lower entries of a skew Hermitian matrix. The first-column map
to the unit sphere in \(\mathbf C^j\) takes the independent first-column
coordinates to the sphere density, with the remaining coordinates
giving this same invariant density on \(U(j-1)\). Thus the compact
volume satisfies
\[
  \operatorname{vol}U(j)=
       \frac{2\pi^j}{(j-1)!}\operatorname{vol}U(j-1),\qquad
  \operatorname{vol}U(0)=1 .
\]
The sphere area follows by integrating the Euclidean Gaussian in polar
coordinates. At \(U(p,q)\) the analogous coordinates are those of \(JX\),
where \(J=\operatorname{diag}(I_p,-I_q)\) and \(X\) is the tangent matrix.
The compact-dual identification keeps the diagonal blocks of \(X\) and
multiplies the off-diagonal blocks by \(i\). In the independent entries
of \(JX\) this changes a sign on one diagonal block and rotates the
off-diagonal complex coordinates, preserving the absolute density.

\teamanchor{proof.weighted-compact-dual-degree}%
At a real place write the group as
\(U(J)\) with \(J=\operatorname{diag}(I_p,-I_q)\), \(p+q=r\).
The differential of the Cayley chart
\(Y\mapsto(1+J^{-1}Y/2)(1-J^{-1}Y/2)^{-1}\)
identifies the filling Haar with independent-entry Lebesgue density
on \(JX\) divided by \(\operatorname{vol}U(r)\). The preceding calculation
identifies its compact dual with probability Haar. In the compact case
Schur orthogonality gives the formal degree equal to the representation
dimension.

For \(p,q>0\), let \(S=SU(p,q)\), \(K_S=S(U(p)\times U(q))\) and
\(X^c=SU(r)/K_S\). Start with invariant metric volume on \(S/K_S\)
and its dual metric volume on \(X^c\), disintegrating both group
measures with probability Haar on \(K_S\). The group \(S\) is
connected, linear and semisimple without compact factors, and its
diagonal torus is a compact Cartan. In these measures Olbrich gives
the formal degree
\(\dim\tau/\operatorname{vol}(X^c)\) for a discrete series with the
infinitesimal character of a finite-dimensional irreducible \(\tau\)
\cite[pp.~221 and~226, and Corollary~5.2, p.~234]{trace-olbrich}.
The algebraic representation extending the definite \(U(r)\) type
of highest weight \(\lambda_v-\rho_{\rm roots}\) restricts to this \(\tau\).
Dividing both group measures by \(\operatorname{vol}(X^c)\) gives
probability Haar on \(SU(r)\) and formal degree \(\dim\tau\) on \(S\).

The maps \(SU(p,q)\times U(1)\to U(p,q)\) and
\(SU(r)\times U(1)\to U(r)\) by scalar multiplication have the
same kernel \(\{(\zeta^{-1}I_r,\zeta):\zeta^r=1\}\).
Push forward the measures just compared, using probability Haar
on each central circle. Both maps have the same local determinant
under the tangent identification and have \(r\) sheets, so the
comparison gives the filling Haar on \(U(p,q)\). The central circle
acts by scalars, so the squared matrix coefficient integral on
\(U(p,q)\) equals that on \(S\). Thus the formal degree \(\deg_v\)
in the orbital energy equals the Weyl dimension at \(v\) in the
definite row count.

Thus, with $\deg_{\rm Bes}=\prod_v\deg_v$,
\begin{equation}
 \label{eq:weighted-row-mass}
    R\le |G|\deg_{\rm Bes}\operatorname{mass}_r.
\end{equation}

\leavevmode\teamanchor{proof.weighted-weyl-degree-bounds}%
The local Weyl factors give
\begin{equation}
 \label{eq:weighted-weyl-degree-bounds}
 \frac{w(v)^{m(k-1)}}{\prod_{l=k-1}^{r-1}l!}
 \le \deg_v
 \le \frac{(w(v)e^{1/x})^{mr}}{\prod_{l=k-1}^{r-1}l!}.
\end{equation}
In zero-based indices the first \(k-1\) parameters are
\(\lambda_i=k/2-1-i\), so all factors confined to these
parameters cancel. For \(l\ge k-1\) put \(j=l+2-k\);
then \(\lambda_l=h_2-w_j(v)\). For \(i<k-1\),
\(\lambda_i-\lambda_l\ge w(v)+2h_2+1-k/2\ge w(v)\).
There are \(m(k-1)\) such factors. All remaining differences
are positive integers and are at most \(w(v)+N_1+2mh_2+k\),
by the rounding and spacing of the \hyperlink{proof.weighted-signed-asks}{weights}.
The polynomial error is at most \(w(v)/x\) for large \(x\),
since \(w(v)\ge xb/x_1\). Each last index \(l\) has \(l\)
factors and denominator \(l!\), and their total count is at most \(mr\).

\subsection{Orbital energies and local coordinate bounds}
\label{sec:trace-local-bounds}

\subsubsection{Orbital energy and the fixing sets}
\teamanchor{proof.weighted-orbital-energies}%
For a set $\Omega\subseteq G$ and a set $T$ of rational terms stable
under rational unipotents on both sides,
write $\mathscr E_T(\Omega)=\nu^{-2}\sum_{s\in\Omega,c,c'}
\|A_T(c,s,c')\|_{\rm HS}^2$. This is a sum in counting measure. In
particular $\mathscr E_{\rm all}(\Omega)=\sum_{s\in\Omega}\|K(s)\|_{\rm HS}^2$.
Put $\mathscr M=C^2/(\deg_{\rm Bes}\operatorname{mass}_r)$,
$\mathscr D=|J|C$ and $\tau=b^{kf/4}$. Write
\(A^{\rm cut}_T=A_T^\flat\) for the same blocks with the cut
Bessel vectors in place of the full vectors. The link sum uses
these cut vectors, and \(\mathscr E\) uses the full vectors. The
field contains the $5040$-th roots of unity since $5040\mid N_1$.
Admissibility uses the size ratios of the filling datum attached to $D$.

For a subset $A$ of the chosen places above $g_0$, prescribe at each
$w\in A$ a nonzero vector of the Bessel frame span, in either the
standard module at $w$ or the contragredient module at $\bar w$.
Write $F_A\subseteq G$ for the subgroup fixing the prescribed vectors
and $\Omega_A$ for the portion of $F_A$ having all leading frame minors
of sizes $1,\ldots,\varrho+1$ nonzero at one and the same chosen
place above $g_0$. The minor of order $\varrho+1$ is the determinant
of the augmented frame pairing. Its nonvanishing gives the terminal
pivot in the open-orbit parametrization. When $A$ is the full set,
take $\Omega_A=F_A$. Define
$\mathscr M_A=b^{-6k|A|}\mathscr M$. For \(X\) the span of the
isotropic frame, the link of \(\gamma\) is the image of
\(X^\perp\cap(\gamma X)^\perp\) in \((X^\perp/X)^2\) under
\(y\mapsto([y],[\gamma^{-1}y])\). Let \(Z\) be the cross-pairing
matrix of the two augmented frames and \(Z_\varrho\) its leading
block. Their joint Gram matrix has diagonal blocks \(-N ee^*\),
where \(e\) is the last coordinate vector, and off-diagonal blocks
\(Z,Z^*\). Swapping the block columns and taking the Schur
complement of \(Z\) gives the frame discriminant
\begin{equation}
 \label{eq:trace-augmented-gram}
 (-1)^{\varrho+1}\det
   \begin{pmatrix}-N ee^*&Z\\ Z^*&-N ee^*\end{pmatrix}
   =|\det Z|^2-N^2|\det Z_\varrho|^2 .
\end{equation}
For invertible \(Z\) the rank-one determinant formula in the
Schur complement gives the second term, using the last cofactor
of \(Z\). The polynomial identity then holds for every \(Z\).
For the link energy, square the sum within each link at fixed
\((c,s,c')\) and then sum over the labels and links.

\paragraph{Summing the finite denominator shells.}
\teamanchor{proof.weighted-finite-denominator-shells}%
Enlarge the finite set of places to a conjugation-stable set containing
the support of \(g\) and the denominators of the finite packet under
consideration. Let \(A\) be the product of these completions and \(R\)
its ring of integers. Use the restriction
\(\psi_T(x)=\psi_f(-x/\varpi)\) to these places. The annihilator of
\(R\) for \(\psi_T\) is \(R\).
Thus the normalization \(\operatorname{vol}(R)=1\) is self-dual,
and the finite Plancherel constant is one. Write
\(\operatorname{md}(c)\) for the modulus of multiplication by \(c\).
Put \(n=\varrho+1\). Write \(M\) for the group Haar measure of the
unitary level, \(K\) for its integral group, \(K(g)\) for its
principal congruence group and \(Z\) for the intermediate subgroup
imposing the prescribed residue conditions. Put
\[
 v_U=\operatorname{vol}_U(U\cap K(g)),\qquad
 M_Z=M(Z)M(K(g))/v_U^2 .
\]
Here the measures on the successive unipotent coordinates are those
of the finite unfolding. Give \(Q=K(g)\backslash Z\) counting
measure and put \(W_Z(y)_a=\chi_g(ya^{-1})\) for \(a\in Q\), where
\(\chi_g(uk)=\psi_T(\sigma_U(u)/g)\) for \(u\in U,\ k\in K(g)\),
with zero value off \(UK(g)\). The sum \(\sigma_U\) is additive
on \(U\) and lies in \(gR\) on \(U\cap K(g)\), so the phase is
well defined. Right \(K(g)\)-invariance of \(\chi_g\) makes
each coordinate independent of the representative. Since
\(K(g)\) is normal in \(K\) and \(a\in Z\subset K\), the vector
is right \(K(g)\)-invariant as well. It is locally constant,
bounded by \(\sqrt{|Q|}\), and \(W_Z(y)\ne0\) implies \(Uy\cap K\ne\varnothing\).
Each \(uy\in Z\) lies in one coset, and each nonempty fibre of
the coset coordinate in \(u\) has measure \(v_U\). The two
characters then give
\[
 v_U\langle W_Z(y),W_Z(yx)\rangle
   =\int_U 1_Z(uy)\chi_g\bigl((uy)x(uy)^{-1}\bigr)\,du .
\]
The sign here uses the inner product linear in its second argument.

Let \(dM_0^+\) be the upper measure at floor zero. The ordered
factorization is \(dM=du*dM_0^+\), with \(du\) the unipotent
Haar. At a point \(y\) put \(B(y)=\int_U1_Z(uy)\,du\). Whenever
this fibre is nonempty, its translate in \(U\) is contained in
\(U\cap K\), whose volume is one in the integral unipotent
coordinates. Thus \(0\le B(y)\le1\) and
\(\int B(y)\,dM_0^+(y)=M(Z)\).
The coset formula bounds the pairing by \(B(y)/v_U\).
If it pairs nontrivially with \(W_Z(y')\), then \(y'\in U zK(g)\)
for any chosen \(z\in Uy\cap Z\). Indeed the common nonzero
coset coordinate gives two representatives differing on the right
by \(K(g)\), which is normal in \(K\). Unfolding \(M(zK(g))\)
makes the measure of \(U zK(g)\) in \(M_0^+\) equal to
\(M(K(g))/v_U\). Since \(B(y)^2\le B(y)\), the pairing norm is
\[
 \mathcal N(W_Z,W_Z)=
 \iint|\langle W_Z(y),W_Z(y')\rangle|^2\,dM_0^+(y')\,dM_0^+(y)
 \le \frac{M(Z)M(K(g))}{v_U^3}.
\]
Consequently the common restricted integral uses
\(v_U\mathcal N(W_Z,W_Z)\le M_Z\).

\leavevmode\teamanchor{proof.weighted-position-shell-inputs}%
The cap, dual-coordinate reconstruction and
\hyperlink{proof.weighted-restricted-position-integral}{restricted
integral} use the same local floors and two gauges.

\paragraph{The absolute orbital majorant with a capped coordinate volume.}
\teamanchor{proof.weighted-capped-orbital-majorant}%
Use the local level at the finite product or at \(\mathbf C\), with
level scalar \(g\), box \(K\), vector ball \(\mathcal B\), gauge
constant \(\Lambda\ge2\), and volume exponent \(s\). Write \(n=\varrho+1\).
Number the hyperbolic floors from \(0\) to \(\varrho-1\).
For \(l\le\varrho\), \(H_l\) fixes the first \(l\) hyperbolic pairs.
After the marked floor the remaining group is the core group
\(H_{\varrho+1}\), and \(H_{\varrho+2}=\{1\}\).
The group \(Q_l\) acts upper unitriangularly on the first \(l\)
frame vectors, with \(Q_{\varrho+2}=U\). The
earlier unipotent radical is \(\mathcal N_{<l}\), with
\(Q_l=H_l\mathcal N_{<l}\). Nearness at \(l\) means \(Q_l y\cap K\ne
\varnothing\), and is left \(Q_l\)-invariant. The groups \(Q_l\) and
\(H_l\) decrease with \(l\), and \(U,H_l\subseteq Q_l\).
The Weyl elements \(w_p,w_q\) of two heads of length \(j\le\varrho\)
commute with \(H_j\). The ratio \(d=w_q^{-1}w_p\) is diagonal on
the earlier hyperbolic pairs and normalizes \(U\).

Fix an allowed position \(x\), in the full group at a real place and
in the open position set \(\mathscr X_f\) defined in the
\hyperlink{proof.weighted-triangular-finite}{finite common-coset test}
at the finite places. For \(a<\varrho\) let \(L_a(y,x)\)
be the scalar values of the dual coordinate \(h(e_a,w)\) on the
vectors \(w\) with \(h(e_b,w)=0\) for \(b<a\) and
\[
 y^{-1}w\in\mathcal B,\qquad
 (y^{-1}w-(yx)^{-1}w)/g\in\mathcal B .
\]
Use the local additive Haar on these scalar sets. Put
\(r_a(y,x)=\operatorname{vol}L_a(y,x)\) and
\(P_l(y)=\prod_{a<l}r_a(y,x)^s\). Each scalar set contains a
neighbourhood of zero by openness of the balls and the scalar projection,
and lies in the image of \(y\overline{\mathcal B}\). The projection also
makes membership open in \((y,x,c)\), so \(r_a\) is measurable.
The first \(a\) dual-zero conditions and the \(a\)-th
dual coordinate are preserved by \(Q_{a+1}\) on that subspace.
Changing \(w\) by this group element preserves the two pullbacks
after changing \(y\) by the same left multiplication. Thus \(r_a\)
is left \(Q_{a+1}\)-invariant, \(0<P_l<\infty\), and
\[
 P_l(\tau y)=P_l(y)\quad(\tau\in Q_l),\qquad
 P_{l+1}(y)=P_l(y)r_l(y,x)^s\quad(l<\varrho).
\]

Write \(\theta_l\) for the actual floor measure, supported on \(H_l\),
and \(M_j=(\eta_{j-1}*\theta_{j-1})*\cdots*(\eta_0*\theta_0)\)
for the preceding stack, where \(\eta_l\) is the Heisenberg measure.
Convolutions are read with the highest floor on the left.
Let \(W\) be a bounded measurable cut Bessel vector of frequency
\(1/g\), so \(W(y)\ne0\) implies \(Uy\cap K\ne\varnothing\).
Let \(W'\) be bounded and measurable with the same character on
\(U\), supported where \(y\) is near at \(j\). Use the two kernels
\[
 k(y,z)=\langle W(y),W(z)\rangle,\qquad
 k'(y,z)=\langle W(y),W'(dz)\rangle .
\]
For either kernel \(b\) put
\[
 \begin{aligned}
 b_l(y,z)&=\int b(\tau y,\tau z)\,
             d(\theta_{\varrho+1}*\cdots *\theta_l)(\tau),\\
 m_l^b(y)&=\int |b_{l+1}(\tau y,\tau yx)|\,d\theta_l(\tau).
 \end{aligned}
\]
The empty convolution has unit mass at \(1\). For the weighted square sums put
\(A_l^b(y)=P_l(y)|b_{l+1}(y,yx)|^2\),
\(B_l^b(y)=\int(A_l^b+B_{l+1}^b)(\tau y)\,d\theta_l(\tau)\)
for \(l\le\varrho\), and \(B_n^b=0\). Let \(Z_l^b\) integrate
\(B_l^b\) against \(\theta_{l-1}*\cdots*\theta_0\).
With \(C_\Gamma=\Lambda^{10^6n^3}\) and
\(J_j=\prod_{a<j}\operatorname{fl}_a(p_a^{-1})\), the square
product is \(\mathcal D_j(x)=C_\Gamma^3 J_j^2 Z_0^k Z_j^{k'}\).
The positive majorant and the active set at \(x\) are
\[
 \begin{split}
 \mathcal F_j^+(x)&=\int m_j^k(y)m_j^{k'}(w_p^{-1}y)\,dM_j(y),\\
 \mathcal U_j(x)&=\{y:k(y,yx)\ne0,\ w_p^{-1}y\text{ near at }j,\
                                w_q^{-1}(yx)\text{ near at }j\}.
 \end{split}
\]
For the weighted floor form with multiplier
\(\omega(\sigma\tau^{-1})\) of modulus at most one, use \(W'=W\).
At fixed \(y,x\) the two integrations against
\(\theta_j\) have upper arguments \(\sigma y,\sigma yx\) and
\(\tau w_p^{-1}y,\tau w_p^{-1}yx\), because the heads commute
with \(H_j\). The triangle inequality and Tonelli bound the modulus
by \(m_j^k(y)m_j^{k'}(w_p^{-1}y)\). The absolute integral over
\(dM_j\,dM\), times the head density \(\kappa_j\), therefore
majorizes the form whenever the exterior integral is finite.
The real mixed application uses the displayed positive majorant
directly with its choice of \(W'\).

Suppose that for each \(y\) the \(\theta_j\)-mass of
\(\{\tau:\tau y\text{ is near at }j+1\}\) is at most \(V\ge1\).
The size-seven estimate below gives a finite \(V\) at both types of
local level.
For \(0\le\sigma<1\), assume every \(y\in\mathcal U_j(x)\)
has an \(a\) with \(j\le a<\varrho\) and \(r_a(y,x)\le\sigma\).
For \(\sigma\ge1\), allow all active pairs. Then
\begin{equation}
 \label{eq:weighted-capped-position}
 \mathcal F_j^+(x)^2\le \sigma^s V^2\mathcal D_j(x).
\end{equation}
The majorant vanishes whenever \(\mathcal U_j(x)=\varnothing\).
Under the hypothesis for \(0\le\sigma<1\), this occurs if
\(\sigma=0\) or \(j=\varrho\).

\smallskip
\noindent\textit{The measured one-floor bounds.}
\leavevmode\teamanchor{proof.weighted-shell-floor-mass}%
The map \(\tau\mapsto\tau^{-1}e_l\) takes \(\theta_l\) to the
quadric measure at floor \(l\le\varrho\) used in the measured
floor coordinates. Here \(e_\varrho\) denotes the last marked
vector. On a lower floor the Weyl parameter \(c\) gives the
last hyperbolic coordinate and scales the \(d_l\) horizontal
coordinates by \(c\) up to conjugation and signs. Its density
\(\operatorname{md}(c)^{d_l}dc\) is the Jacobian of this change.
The skew coordinate has the translated skew Haar of the quadric
chart. The terminal floor measure has this pushforward by its
definition. The \(H_l\)-action preserves both the ambient additive
Haar and the Hermitian value. It therefore takes the continuous
family of quadric measures to another disintegration for the
same norm. Uniqueness almost everywhere, continuity against
compactly supported tests and full support of the skew measure
give equality at the fixed Gram value, including zero. The stabilizer of \(e_l\) in
\(H_l\) is \(H_l\cap Q_{l+1}\).
The quotient by this closed stabilizer is standard Borel and
admits a Borel section. The injective Borel map from the quotient
to the orbit has Borel inverse on its image, so invariant Borel
functions of \(\tau\) descend to Borel functions of the orbit point.
In particular, if a measurable function is invariant on the left
by \(Q_{l+1}\), its integral at \(\tau y\) against \(\theta_l\)
is invariant when \(y\) is replaced by \(\zeta y\) with
\(\zeta\in Q_l\). To see this, factor \(\zeta\) in
\(H_l\mathcal N_{<l}\), conjugate the unipotent factor to the
left, and use that \(\mathcal N_{<l}\subset Q_{l+1}\) is
normalized by \(H_l\). The \(H_l\) factor on the right changes
the orbit point by its inverse action and preserves its measure.
The same argument works with invariance under \(Q_{l+1}\cap H_b\)
and \(\zeta\in Q_l\cap H_b\) for \(b\le l\), using the factorization
within \(H_b\). At \(l=\varrho+1\) it is the invariance of the
core-group measure. These identities apply to integrable complex
functions by taking their real and imaginary parts.

For \(l<\varrho\) the inverse moment needed at one floor is
\begin{equation}
 \label{eq:weighted-shell-one-floor-inverse}
 \int_{\{\tau:\tau y\ {\rm near\ at}\ l+1\}}
        r_l(\tau y,x)^{-s}\,d\theta_l(\tau)
 \le \Lambda^{10^4 n}.
\end{equation}
If \(y\) is not near at \(l\), the integration set has zero
measure. Otherwise take \(\zeta y=y_0\in K\) with \(\zeta\in Q_l\)
and use the preceding invariance, since the near indicator and
the reciprocal volume are left \(Q_{l+1}\)-invariant. If
\(\xi\tau y_0\in K\) with \(\xi\in Q_{l+1}\), the projection of
\(y_0(\xi\tau y_0)^{-1}e_l\) to the remaining floor space is
\(\tau^{-1}e_l\). Indeed \(\xi^{-1}e_l-e_l\) lies in the earlier
frame span and \(\tau\in H_l\) fixes that span. Both box
matrices have size one. Inversion adds four and multiplication
adds the two sizes and one, putting the orbit point in size seven.

Use the
\hyperlink{proof.weighted-inverse-weight}{inverse-volume moment}
at \(y_0\) with no extra row equations. Its set \(D\) consists of
orthonormal coordinates \(v\) for which the pullbacks of
\(E_0v\) at \(y_0,y_0x\) are a close pair, where \(E_0\) embeds
the orthonormal part. The finite position condition holds for \(x\)
independently of the choice of \(y_0\). If \(J\) is the split Gram matrix, set
\(u=E_0^*J\tau^{-1}e_l\), the orthonormal projection of the
orbit point. The vector \(\tau E_0v\) has the required earlier
dual coordinates zero and its two pullbacks are unchanged.
Its \(l\)-th dual coordinate is \(h(\tau^{-1}e_l,E_0v)=u^*v\).
Therefore
\(\{u^*v:v\in D\}\subset L_l(\tau y_0,x)\).
The inverse volume to the power \(s\) is bounded by
\(\phi(u)^s\), with a measurable inverse-volume majorant
\(\phi\) supplied by that moment. On the size-seven quadric the
paired-coordinate fibre integral costs \(\Lambda^{1287n}\) and
the orthonormal coordinate has size at most eleven. Integrating
\(\phi(u)^s\) costs at most \(\Lambda^{1188n}\). Their product is
at most \(\Lambda^{10^4n}\), proving
\eqref{eq:weighted-shell-one-floor-inverse}.
The same size-seven argument with integrand one, including
the terminal floor, bounds the \(\theta_l\)-mass of a translated
near set by \(\Lambda^{1287n}\operatorname{vol}(\text{size }11)^{d_{\rm orth}}\).
Here \(d_{\rm orth}\) is the number of orthonormal coordinates.

\smallskip
\noindent\textit{Support and covariance of the upper averages.}
\leavevmode\teamanchor{proof.weighted-upper-averages}%
The last mass bound extends to the core factor with mass at most one
over the cut support. At infinity its Haar is a probability.
At the finite product, if \(a_0,a\) in the core are active at \(y\),
choose \(u_0,u\in U\) with \(u_0a_0y,uay\in K\).
Their quotient is in \(K\) and has core block \(aa_0^{-1}\) on
the glued middle quotient. Thus the active \(a\)'s lie in one
right coset of the integral core group, of mass one.
These bounds give absolutely convergent, measurable averages
for \(b_l(h,y)\) with arbitrary arguments \(h,y\).
For the first argument of a raw pairing to enter \(UK\), the
partial product through floor \(l\) must put it in the near set
at \(l+1\), since the remaining factors lie in \(H_{l+1}\subset Q_{l+1}\).
Successive integration bounds the contributing measure by the
product of the floor mass bounds. Thus \(b_l\) vanishes unless
its first argument is near at \(l\). A nonzero average or pivot
also gives a raw nonzero pairing on the corresponding \(H_l\)-orbit.

For \(l\ge j\), \(b_l\) is invariant under simultaneous left
multiplication of its arguments by \(Q_l\cap H_j\). For the
self pairing use \(j=0\) in this invariance statement. At the
unaveraged top the Bessel phases cancel because the ratio \(d\)
commutes with \(H_j\). Descend using the right-translation
identity for invariant observables of \(\theta_l\) proved above.
In particular the two-argument observable
\(\sigma\mapsto b_{l+1}(\sigma h,\sigma y)\) for \(\sigma\in H_l\)
is invariant under the left action of \(H_l\cap Q_{l+1}\).
It descends measurably to the orbit of \(\sigma^{-1}e_l\).

Left translation of either argument by \(\nu\in\mathcal N_{<l}\)
changes \(b_{l+1}\) by a factor of modulus one. In the upper
average conjugate \(\nu\) by the averaging element of \(H_{l+1}\).
This preserves the earlier radical and its simple-root entries,
since \(H_{l+1}\) fixes the frame through index \(l\) and the
later simple-root entries of the radical vanish. In the twisted
second argument the further conjugation by the diagonal \(d\)
scales each simple-root entry by its fixed ratio. These phases
are independent of the averaging element.

\smallskip
\noindent\textit{Weighted squares and the downward induction.}
Factoring \(Q_{l+1}\) inside \(H_l\mathcal N_{<l}\) and using
the two invariance statements gives left \(Q_{l+1}\)-invariance
of \(A_l^b\). It vanishes off the near set at \(l+1\).
The recursion for \(B_l^b\) and the floor measure identity
give left \(Q_l\)-invariance and near-\(l\) support. Since
\(P_l(\tau y)=P_l(y)\) for \(\tau\in H_l\),
\[
 \int |b_{l+1}(\tau y,\tau yx)|^2 d\theta_l(\tau)
       \le B_l^b(y)/P_l(y).
\]
Cauchy--Schwarz on the near set at \(j+1\) now gives
\((m_j^b(y))^2\le V B_j^b(y)/P_j(y)\).

Put \(C_1=\Lambda^{10^4n}\). Suppose some \(l\ge j\) and some
base \(y\) have the following property. For each
\(\tau\in H_l\) with \(k(\tau y,\tau yx)\ne0\), a coordinate
at an index \(a\) with \(l\le a<\varrho\) has volume at
most \(\sigma\). For \(0<\sigma<1\) we claim
\begin{equation}
 \label{eq:weighted-capped-pivot}
 m_l^k(y)^2
   \le \sigma^s C_1^{\varrho-l} B_l^k(y)/P_l(y).
\end{equation}
At \(l=\varrho\) the hypothesis makes the raw kernel zero on
the whole \(H_\varrho\)-orbit. Thus its pivot is zero.
Suppose \(l<\varrho\) and write \(z=\tau y\) for
\(\tau\in H_l\). When \(r_l(z,x)\le\sigma\),
\[
 |k_{l+1}(z,zx)|^2
      \le \sigma^s A_l^k(z)/P_{l+1}(z).
\]
When \(r_l(z,x)>\sigma\), that volume is unchanged along
the \(H_{l+1}\)-orbit of \(z\). The cap hypothesis on the
\(H_l\)-orbit therefore forces a later small coordinate whenever
the raw kernel is nonzero on this smaller orbit. The triangle
inequality \(|k_{l+1}(z,zx)|\le m_{l+1}^k(z)\) and the induction
hypothesis bound the square by
\(\sigma^s C_1^{\varrho-l-1} B_{l+1}^k(z)/P_{l+1}(z)\).
In both cases it is bounded by
\[
 r_l(z,x)^{-s}\,
 \frac{\sigma^s C_1^{\varrho-l-1}}{P_l(y)}
                  \bigl(A_l^k(z)+B_{l+1}^k(z)\bigr).
\]
Cauchy--Schwarz on the near-\((l+1)\) set uses
\eqref{eq:weighted-shell-one-floor-inverse} in its first factor
and the defining integral of \(B_l^k(y)\) in its second.
This proves \eqref{eq:weighted-capped-pivot}.

For the product of the two pivots, take a \(y\) where it is
nonzero. The second pivot gives \(\tau\in H_j\) with
\(W(\tau w_p^{-1}y)\) and \(W'(\tau w_q^{-1}yx)\) both nonzero.
The cut condition for \(W\) and the near-\(j\) support of \(W'\)
imply both translated near conditions. Since the Weyl elements
commute with \(H_j\), they hold also with any \(\rho_0\in H_j\)
in place of \(\tau\), by multiplying on the left by
\(\tau\rho_0^{-1}\in Q_j\). A nonzero first pivot then gives
an active point by its raw kernel witness. This proves the
vanishing assertion, including the case \(\sigma=0\).
If \(0<\sigma<1\), the first pivot satisfies
\eqref{eq:weighted-capped-pivot}, with
\(C_1^{\varrho-j}\le C_\Gamma\). The second pivot costs \(V\).
For \(\sigma\ge1\) use the bound \(V\) on each pivot.
In both branches, using \(V\ge1\), the square of the product is
bounded by
\[
 \sigma^s V^2 C_\Gamma\,
       \frac{B_j^k(y)}{P_j(y)}
       \frac{B_j^{k'}(w_p^{-1}y)}{P_j(w_p^{-1}y)} .
\]

\smallskip
\noindent\textit{Cauchy--Schwarz in the two Weyl coordinates.}
\leavevmode\teamanchor{proof.weighted-shell-two-weyl}%
Write \(I_j(y)=1/P_j(y)\) on the near set and zero elsewhere.
On the supports of the two weighted square sums the last
product is unchanged on replacing its reciprocals by \(I_j\).
Cross the reciprocal weights in Cauchy--Schwarz with \(dM_j\).
The resulting two integrals are
\[
  \int B_j^k(y)I_j(w_p^{-1}y)\,dM_j(y),\qquad
  \int B_j^{k'}(w_p^{-1}y)I_j(y)\,dM_j(y).
\]
Their estimates use \(M_j=\eta_{<j}*(\theta_{j-1}*\cdots*\theta_0)\),
by moving each new floor measure past the earlier Heisenberg
convolution, which is invariant under conjugation by that floor
group. The first integral uses the written
\hyperlink{proof.weighted-inverse-weight}{preceding inverse-weight bound}
with the head \(\bar p\), since \(w_p^{-1}=w_{\bar p}\) and
conjugation preserves all local moduli. The cost is
\(C_\Gamma J_j Z_j^k\).

In the second integral set \(y=w_p z\). The function
\(B_j^{k'}(z) I_j(w_p z)\) is left \(H_j\)-invariant.
Write the full Haar as \(M=S_j*M_j\) with the upper stack
\(S_j\) on \(H_j\).
That stack is right \(H_j\)-invariant. Induct from the core
group. At a lower floor the higher stack convolved with the
current Heisenberg measure is right invariant under the stabilizer
\(Q_{l+1}\cap H_l=H_{l+1}\mathcal N_l\), by conjugation invariance
of the Heisenberg Haar under \(H_{l+1}\). The right-invariance
identity for \(\theta_l\) now gives the assertion on \(H_l\).
At the marked floor the stabilizer is just \(H_{\varrho+1}\).

\leavevmode\teamanchor{proof.weighted-ordered-quotient}%
For a factorization \(M=\lambda*\mu\) with right Haar \(\lambda\)
on a closed subgroup \(L\), let \(a>0\) be integrable on \(M\) and
put \(A(z)=\int_L a(hz)\,d\lambda(h)\). Then \(A\) is left
\(L\)-invariant, positive and finite \(\mu\)-almost everywhere.
For every nonnegative left \(L\)-invariant \(\Phi\),
\begin{equation}
 \label{eq:weighted-ordered-quotient}
 \int \Phi\,d\mu=\int\Phi\,\frac aA\,dM.
\end{equation}
Indeed integration first against \(\lambda\) gives a factor
\(A(z)/A(z)=1\), with \(a/A\) set to zero where \(A\) is infinite.
Thus \(M\) and \(\lambda\) determine the integral of each such
\(\Phi\). When \(M\) is left Haar, any \(w\) normalizing \(L\)
and preserving \(\lambda\) by conjugation gives the same
factorization after left translation of \(\mu\) by \(w\).

Here the Weyl change commutes with \(H_j\), so applying
\eqref{eq:weighted-ordered-quotient} with \(\lambda=S_j\)
justifies the change on the product of the invariant factors.
The inverse-weight estimate
on the second integral now costs \(C_\Gamma J_j Z_j^{k'}\)
with head \(p\). Finally \(Z_j^k\le Z_0^k\): integrating the
recursion for \(B_l^k\) against the preceding \(\theta\)-stack
gives \(Z_l^k\) as \(Z_{l+1}^k\) plus a nonnegative piece.
The two costs and the pointwise factor give
\eqref{eq:weighted-capped-position}.

\smallskip
\noindent\textit{Coincident pivots at the bottom.}
\leavevmode\teamanchor{proof.weighted-bottom-cap}%
At \(j=0\) with \(W'=W\), both heads are empty and \(M_0\)
is the point mass at \(1\). Thus \(\mathcal F_0^+(x)=m_0^k(1)^2\),
\(P_0(1)=1\), \(Z_0^k=B_0^k(1)\) and
\(\mathcal D_0=C_\Gamma^3 B_0^k(1)^2\).
Here all points are near at \(0\), since \(H_0=Q_0\) is the
whole group and the box is nonempty. If every raw nonzero
pair at position \(x\) has a coordinate of volume at most
\(e<1\), apply \eqref{eq:weighted-capped-pivot} once to their
common pivot and square the bound. This gives
\begin{equation}
 \label{eq:weighted-coincident-pivot-cap}
 \mathcal F_0^+(x)^2
 \le e^{2s}\Lambda^{2\cdot 10^4n\varrho} B_0^k(1)^2
 \le e^{2s}\mathcal D_0(x).
\end{equation}
At \(e=0\) the raw support is empty.

\paragraph{Reconstruction from the dual coordinates.}
\leavevmode\teamanchor{proof.weighted-triangular-reconstruction}%
Work over the local coefficient ring \(A\) with its involution. Order the
split basis as \(e_0,\ldots,e_{\varrho-1}\), the middle block, and
\(e^*_{\varrho-1},\ldots,e^*_0\). The Gram matrix \(J\) pairs each
\(e_a\) with \(e_a^*\) with value one and has no other entries on these
rows. Write \(n=\varrho+1\) and \(r=\dim_A V\). The Bessel group \(U\)
is block upper unitriangular in this order. The group \(Q_j\) sends
each \(e_a\), \(a<j\), to itself plus a combination of earlier \(e_b\)'s.
It contains \(U\). For \(h\in Q_j\) the row at \(e_a^*\), \(a<j\), of
\(h\) differs from the identity row only in the columns \(e_b^*\),
\(b<a\). Indeed \(Jh=(h^{-1})^*J\), and \(h^{-1}e_a\) has the
stated upper-triangular form. Consequently \(h\) preserves the
\(a\)-th dual coordinate of a vector whose earlier dual coordinates
vanish.

In a gauge, products add sizes, a sum of at most \(r+1\) entries
of size \(i\) has size \(i+1\), and negation and conjugation preserve
size. The elements \(0,1\) belong to every scalar size set.
Multiplication by \(1\) gives monotonicity in the size.
All matrix and vector sizes below are entrywise. Thus a matrix
product or matrix--vector product costs one additional size beyond
the sum of the two sizes. Since \(J,J^{-1}\) have size one,
\(K^{-1}=J^{-1}K^*J\) has size at most \(i+4\) when \(K\) is a
unitary matrix of size \(i\).

First consider a head \(p\) of length \(j\le\varrho\) in a gauge \(S\).
This means \(p_a\in A^\times\) for \(a<j\) and the inverse of
\(P_l=\prod_{a<l}p_a\) has size one for each \(l\le j\).
The Weyl element \(w_p\) sends \(e_a\) to \(p_a e_a^*\) and
\(e_a^*\) to \(\bar p_a^{-1}e_a\) on these pairs.
Suppose that \(s z\) and \(h w_p^{-1}z\) lie in the box, with
\(s,h\in Q_j\). Their quotient \(s w_p h^{-1}\) has size seven in \(S\).
In its first \(a+1\) primal columns, for \(a<j\), right multiplication
by \(h^{-1}\) changes the columns \(p_b s e_b^*\), \(0\le b\le a\),
by an upper unitriangular matrix. Take the minor on the rows
\(e_0^*,\ldots,e_{a-1}^*,i\) and these columns. Its determinant is
\[
             P_{a+1}(s e_a^*)_i .
\]
In the unchanged columns the first \(a\) rows form a lower-triangular
block with diagonal \(p_0,\ldots,p_{a-1}\) and have zero last entries.
Expansion in the last column gives the identity, also when a row
is repeated. Expansion by one row at a time puts a \(t\times t\)
determinant with size-seven entries in size \(8t\), starting
with the empty determinant \(1\). At \(i=e_a^*\) the minor is
\(P_{a+1}\), so all \(P_l\), \(l\le j\), have size at most \(9n\).
Using the inverse partial products gives size \(10n\) for
\(s e_a^*\), \(p_a=P_{a+1}/P_a\) and \(p_a^{-1}=P_a/P_{a+1}\).

For the matrix estimate let \(0\le\ell\le\varrho\), and let \(\nu\) be
unitary and block upper unitriangular for the first \(\ell\) split
pairs, with the remaining coordinates treated as one middle block.
Let \(g=\bar g\) be a unit of size one in the estimating gauge
\(\Gamma\), and set
\[
                  D_\nu=(I-\nu)/g,\qquad
                  \widetilde D_\nu=(I-\nu^{-1})/g.
\]
Suppose for each \(a<\ell\) that \(f_a(e_b^*)=\delta_{ab}\) for
\(b\le a\), and both \(f_a\) and \(D_\nu f_a\) have size \(c\).
Consider any matrix row for which the entries on the nondual columns
of the \(\ell\) pairs (the primal columns and the entire middle block)
are known to have size \(d\), and whose evaluations at all \(f_a\)
also have size \(d\). It suffices to recover the dual columns in
decreasing \(a\). To find the column at \(e_a^*\), subtract the
evaluation at \(f_a-e_a^*\) from the evaluation at \(f_a\). The vector
\(f_a-e_a^*\) has size \(c+1\) and vanishes in the as yet unknown
columns \(e_b^*\) for \(b\le a\). If the current size bound is \(d'\),
the product costs at most \(d'+c+2\) and the subtraction gives
\(d'+c+3\). All entries of the row have size \(d+(c+3)\ell\).

Apply this rule to the rows of \(D_\nu\) in the middle block and at
the dual vectors of the first \(\ell\) pairs. The upper-triangular
pattern gives zero in all their nondual columns. These rows have
size \(c+(c+3)\ell\). Since
\(J\widetilde D_\nu=D_\nu^*J\), the nondual columns of
\(\widetilde D_\nu\) have size \(c+4+(c+3)\ell\). For such a column
of \(J\), only the rows of \(D_\nu\) just bounded can contribute to
\(D_\nu^*J\). The two multiplications by Gram matrices cost four.
Now use \(\nu f_a=f_a-gD_\nu f_a\) as test vectors for
\(\widetilde D_\nu\). Their initial dual coordinates are still
\(\delta_{ab}\), their size is at most \(c+2\), and
\(\widetilde D_\nu(\nu f_a)=-D_\nu f_a\) has size \(c\).
A second application of the rule gives
\begin{equation}\label{eq:weighted-triangular-inverse}
        \widetilde D_\nu\quad\text{of size}\quad c+4+(2c+8)\ell .
\end{equation}

For the relative position \(x\), use the pair \((z,zx)\).
Let \(p,q\) be heads of length \(j\le\varrho\) in \(S\).
Assume \(w_p^{-1}z\) and \(w_q^{-1}zx\) are near at \(j\), so their
left \(Q_j\)-cosets meet the box. Choose \(u,v\in U\) so that
\(K_1=u z\), \(K_2=vzx\) lie in the box and
\(\Delta=(K_2-K_1)/g\) has size two in \(\Gamma\).
When \(j>0\), assume every scalar of size \(10n\) in \(S\), divided
by \(g\), has size one in \(\Gamma\).
For every \(j\le a<\varrho\), assume that \(L_a(z,x)\) contains a unit
\(c_a\) of \(A\) with \(c_a^{-1}\) of size one in \(\Gamma\).

Take \(\nu=v u^{-1}\) and \(\ell=\varrho\) in
\eqref{eq:weighted-triangular-inverse}. For \(a<j\), set \(f_a=u e_a^*\).
The head calculation at the two box points gives size \(10n\) in \(S\)
for \(u e_a^*\) and \(v e_a^*\). Hence \(f_a\) has size at most two
in \(\Gamma\) and \(D_\nu f_a=(u-v)e_a^*/g\) has size at most two there.
For \(a\ge j\), take a vector \(w\) realizing \(c_a\) in \(L_a(z,x)\).
Write \(b=z^{-1}w\), \(b'=(zx)^{-1}w\) and \(e=(b-b')/g\).
Both \(b\) and \(e\) are in the level ball and have size one.
Set \(f_a=c_a^{-1}u w=c_a^{-1}K_1 b\). It has the required initial
dual coordinates and has size at most four. Moreover
\[
     D_\nu f_a=c_a^{-1}(K_2e-\Delta b).
\]
The two terms inside the parentheses have sizes at most three
and four. Subtraction and multiplication by \(c_a^{-1}\) give
size at most six. All the test vectors therefore work with \(c=6\).
Equation~\eqref{eq:weighted-triangular-inverse} gives size
\(10+20\varrho\) for \(\widetilde D_\nu\). Since \(K_1^{-1}\nu^{-1}K_2=x\),
\begin{equation}\label{eq:weighted-triangular-relative}
              (x-I)/g=K_1^{-1}(\Delta-\widetilde D_\nu K_2).
\end{equation}
The right side has size at most \(19+20\varrho\le99n\). This
includes \(\varrho=0\), when \(U\) is trivial and both test ranges
are empty.

For the finite test use \(W=W'=W_Z\), the preceding unipotent
factor \(v_U\), and Plancherel constant \(c=1\).
Fix \(0\le j\le\varrho\) and let \(p,q\) be heads for the gauge
\(\alpha\), with \(\alpha/g\in R\) when \(j>0\). Put
\(\Lambda=2/\operatorname{md}(\alpha)\).
The orthonormal part has \(d_{\rm orth}=k-6\varrho-13\) coordinates
and the level has \(3\varrho+6\) additional hyperbolic pairs, so
the volume exponent is \(s_{\rm f}=k-12\varrho-23\).
\teamanchor{proof.weighted-finite-hyperbolic-frame}%
Put \(\tau=-\zeta_3\in R\), so \(\tau+\bar\tau=1\).
In the marked integral block with Gram matrix
\(\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)\),
take \(u=-e_o\), \(v=z-N\tau e_o\). They have norm zero and pairing
one, and \(z=v-N\tau u\). For two remaining norm-one slots \(a,b\),
take a unit \(c\) with \(c\bar c=-1\), using the split or
unramified norm on units. Then \(a+cb\) and
\(\tau a-\bar\tau cb\) have norm zero and pairing one.
Their change-of-basis determinant is \(-c\). The marked
pair has determinant \(-1\). Applying the construction on
\(3\varrho+6\) disjoint pairs leaves the stated number of
orthonormal coordinates and preserves the integer-box measures.
Put \(m_0=3\varrho+5\). There are at most \(2f\) local factors
above any rational prime, so the elementary ideal product gives
\(\zeta_R(m_0)^n\le\zeta(m_0)^{2fn}\le1+2^{-n}\) for sufficiently
large \(x\). This also bounds the ideal sums with larger
exponents needed in the finite shell calculation.
For floor mass use the integral gauge \(\alpha=1\), whose constant
is two. The size-seven quadric fibre is bounded by
\(2^{99n(7+6)}=2^{1287n}\). Size eleven is still \(R\), of
additive volume one. Hence the floor mass bound is
\(V_{\rm f}=2^{1287n}\le\Lambda^{9999n}\) in any head gauge.
On the shell \(I_x=cR\), with
\(I_x=\{c\in R:c(x-I)/g\text{ is integral}\}\) and
\(h=[R:I_x]\), the gauge of depth \(\beta=\bar c c\) makes
\((x-I)/g\) of size one. Its constant is \(2h^2\).

In the self-dual integral coordinates each unipotent fibre at the
principal level has volume \(v_U=\prod_{a<\varrho}{\rm fl}_a(g)\).
Indeed the dilation by \(g\) has modulus \({\rm fl}_a(g)\) on
the horizontal and skew coordinates at floor \(a\).
Write \(\mathcal D=\mathcal D_j(x)\) for the square product in the
\hyperlink{proof.weighted-capped-orbital-majorant}{capped majorant},
on this same pair of finite coset vectors.

\leavevmode\teamanchor{proof.weighted-triangular-finite}%
On the finite product \(A=\prod_w E_w\) with \(R=\prod_w\mathcal O_w\),
the box is \(K\) and the level ball is \(R^r\). A nonzero inner product
of \(W_Z(z)\) and \(W_Z(zx)\) gives a common nonzero coset coordinate
\(K(g)b\). By the definition of the phase there are \(u,v\in U\) with
\(K_1b^{-1},K_2b^{-1}\in K(g)\), where \(K_1=uz\) and \(K_2=vzx\).
Thus \(K_1,K_2\in K\) and \(K_1^{-1}K_2\in K(g)\), since \(b\in Z\)
normalizes \(K(g)\). Consequently
\(\Delta=K_1(K_1^{-1}K_2-I)/g\) has integral entries.
In particular \(x=z^{-1}v^{-1}uz k_0\) with \(k_0=K_1^{-1}K_2\in K(g)\).
We use the open position set
\[
   \mathscr X_f=\bigcup_{z\in G}z^{-1}UzK(g),
\]
where \(G\) is the finite local product group. Each set in the union
is a union of open translates \(wK(g)\). All nonzero raw
self-pairings have their position in \(\mathscr X_f\), as do the
nonzero first pivots by the support argument for the upper averages.

For \(L_a(z,x)\), put \(w'=u w\). The earlier zero dual coordinates
and the \(a\)-th value are preserved in both directions by the
triangular action of \(U\). The condition \(z^{-1}w\in R^r\) is
equivalent to \(w'\in R^r\), since \(K_1\in\mathrm{GL}_r(R)\).
The second ball condition is the integrality of
\(g^{-1}(z^{-1}-(zx)^{-1})u^{-1}w'\). The permissible \(w'\)'s
form an \(R\)-submodule of \(R^r\). Taking \(w'\) to be a sufficiently
divisible multiple of \(e_a^*\) clears all the coefficients in the
second condition at each place and gives an \(a\)-th coordinate in
\(A^\times\). The image under the \(a\)-th coordinate is therefore an
ideal of \(R\) with a nonzero component at every place. Write it
\(d_aR\) with \(d_a\in A^\times\cap R\) by choosing a uniformizer
power in each component. In the normalization \(\operatorname{vol}(R)=1\),
\(\operatorname{vol}L_a(z,x)=\operatorname{md}(d_a)\).

Let \(d=\prod_{j\le a<\varrho}d_a\). For the head gauge of depth
\(\alpha\), size \(i\) means \(\alpha^i c\in R\) and
\(\Lambda=2/\operatorname{md}(\alpha)\). Use the estimating gauge of
depth \(\alpha'=\alpha^{10n+1}\bar d d\).
This is integral, invertible in \(A\) and self-conjugate. For each
remaining coordinate \(\alpha'/d_a\in R\). When \(j>0\),
\(\alpha g^{-1}\in R\) in the head gauge. If \(c\) has size \(10n\)
there, \(\alpha'c/g=(\bar d d)(\alpha g^{-1})(\alpha^{10n}c)\)
is integral. These facts and the integral \(\Delta\) give all the
hypotheses of the \hyperlink{proof.weighted-triangular-reconstruction}
{reconstruction at the same active pair}. Hence
\((\alpha')^{99n}\in I_x\), the denominator ideal of \((x-I)/g\).
If \(h=[R:I_x]\), taking moduli gives
\[
 \operatorname{md}(d)^{198n}
 \le h^{-1}\operatorname{md}(\alpha)^{-99n(10n+1)}
 \le h^{-1}\Lambda^{99n(10n+1)} .
\]
For \(\sigma^{400n^2}=h^{-1}\Lambda^{99n(10n+1)}<1\), all the
remaining volumes being greater than \(\sigma^2\) would contradict
this inequality. Indeed there are at most \(\varrho<n\) factors,
and their product to power \(198n\) would exceed
\(\sigma^{400n^2}\). For the empty product the left side is one.

Take \(e\ge0\) and a nonnegative integer \(t\).
Let \(0\le f\) be bounded by the absolute majorant, and suppose
that when \(e<1\) it satisfies \(f^2\le e^{2s_{\rm f}}\mathcal D\)
on the positions. The common-coset test gives this support.
Put \(e_0=\min(1,e)\),
\(B=99n(10n+1)\), and use the threshold
\(\sigma^{400n^2}=h^{-1}\Lambda^B\) of the
\hyperlink{proof.weighted-triangular-finite}{finite reconstruction}.
Its small-coordinate conclusion gives cap \(\sigma^2\) if
\(\sigma<1\), including an empty active locus at \(j=\varrho\).
With cap one for \(\sigma\ge1\),
\eqref{eq:weighted-capped-position} now supplies the
pointwise factor \(E=\Lambda^{9999n}\min(e_0,\sigma)^{s_{\rm f}}\).
For \(t+10^8n^4\le k\), we have
\(s_{\rm f}\ge t+400n^2(200000n^2)\). Putting \(t\) powers
on \(e_0\) and \(400n^2(200000n^2)\) powers on \(\sigma\) gives
\[
 \min(e_0,\sigma)^{s_{\rm f}}
 \le e_0^t h^{-200000n^2}\Lambda^{200000n^2 B}.
\]
This includes \(\sigma\ge1\). If \(e_0=0\), the hypothesis
gives a zero integral on each shell since the weighted
self-pairings are finite there almost everywhere.
The \hyperlink{proof.weighted-restricted-position-integral}{restricted
integral} contributes factors \(M_Z\) and \((2h^2)^{50000n^2}\).
The latter reduces the shell decay from \(h^{-200000n^2}\)
to \(h^{-100000n^2}\).
The actual level has \(\sum_I[R:I]^{-\mu}\le2\)
for some \(\mu<9n\), so the residual sum is at most two.
Using \(\Lambda\ge2\), all factors beyond \(e_0^tM_Z\) are bounded
by \(\Lambda^{B_{\rm f}}\), where
\[
 B_{\rm f}=200000n^2 B+1500000n^3+9999n+50000n^2+2
    \le10^9n^4.
\]
Consequently
\[
 \kappa_j\int f\,dM\le\min(1,e)^t M_Z\Lambda^{10^9n^4}.
\]
Taking \(e=1\) proves absolute integrability of the finite majorant.

\paragraph{Plancherel on one floor.}
\teamanchor{proof.weighted-one-floor-plancherel}%
Let \(A\) be \(\mathbf C\) at a real place of the base field, or
\(\prod_{w\in T}E_w\) at the finite places, with the involution of \(E\).
Let \(\psi_A\) denote \(z\mapsto\exp(z-\bar z)\) on \(\mathbf C\)
and \(\psi_T\) on the finite product.
Write \(d\) for the number of orthonormal coordinates of the local
floor basis, and \(h(v,v')=v^*Jv'\). In that basis write a vector
as \((p,w,z_0)\), where \(p\) consists of one coordinate from each
hyperbolic plane, \(z_0\) of its partners and \(w\in A^d\). Thus
\[
   h(v',v)=(z'_0)^*p+(w')^*w+(p')^*z_0 .
\]
The order in \(p\) pairs the second coordinate of the distinguished
hyperbolic plane with its first. Write \(B_i\) for the vectors all
of whose ambient entries have gauge size \(i\), and \(n=\varrho+1\).

Use the following measure condition at size \(i\). In floor coordinates
the measure \(q\) is the image of \(dp\,dw\,d\zeta(z)\) by a map
\((p,w,z)\mapsto(p,w,z_0(p,w,z))\). The \(\zeta\)-mass of the
points in the coordinate box of size \(i+4\) is at most \(\mu_i(p)\)
for every \(p,w\), and \(\int\mu_i(p)\,dp\le M_i(q)\). The increase
by four covers passage from ambient to floor coordinates.
For the floor quadric measure and for the additive volume of the
floor one may use
\[
                         M_i(q)=\Lambda^{99n(i+6)} .
\]
Indeed in the distinguished plane the quadric chart has coordinates
\((\bar t^{-1}\tau(\gamma-h(v,v))+t\beta,t)\), where
\(\tau+\bar\tau=1,\ \bar\beta=-\beta\). Its measure is
\(dt\,dv\,d\beta\), with the normalized skew Haar \(d\beta\).
Fix \(p,w\) and subtract one admissible set of residual coordinates
from all the others. The terms \(\gamma\) and \(w^*w\) cancel.
The resulting residual parameters belong to the homogeneous
hyperbolic cone chart at the same \(p\), with coordinates of size
\(i+5\). Translation preserves their measure. The integral in \(p\)
is therefore bounded by the mass of this cone box. For additive volume the ordinary
product box in the paired coordinates gives the same upper bound.

Let \(e\) be the
number of hyperbolic planes including the distinguished plane.
Over \(\mathbf C\) the box radius is \(M=L^{i+5}\), \(\tau=1/2\)
and \(\beta\) is purely imaginary. Since \(h(v,v)\) is real,
the bound on the first coordinate forces
\(|\beta||t|\le M\). Its skew length is at most \(2M/|t|\).
The integral of \(|t|^{-1}\) over \(|t|\le M\) is \(2\pi M\).
The other \(2(e-1)\) coordinates contribute at most
\((\pi M^2)^{2(e-1)}\). This fits \(M_i\) with
\(\Lambda=L^2,\ e\le n,\ L\ge4\).

At a finite product put \(R=\prod_{w\in T}\mathcal O_w\), with
\(\operatorname{vol}(R)=\nu(R^-)=1\). In the unit box write the
hyperbolic form as \(\operatorname{Tr}(x^*y)\), \(x,y\in R^e\),
where \(\operatorname{Tr}(z)=z+\bar z\). For almost every \(x\)
the ideal generated by the entries of \(x^*\) is \(tR\) for a unit
of \(A\). At fixed \(x\), the image of \(dy\) under
\(\delta\operatorname{Tr}(x^*y)\) is normalized Haar on
\(\delta\operatorname{Tr}(tR)\), with \(\delta\) the skew unit.
This image contains \(t\bar t R^-\), since
\(\tau+\bar\tau=1\), \(\tau\in R\) and \(\delta\in R^\times\).
Its density relative to the skew Haar is at most
\(\operatorname{md}(t)^{-1}=N(tR)\). Indeed multiplication by
\(t\bar t\) has modulus \(\operatorname{md}(t)\) on skew elements.
Averaging the quadratic level over a neighborhood of zero gives
this same upper bound at fixed \(x\). On integrating in \(x\), bound
the content index by
\(\sum_{I\subset R}N(I){\bf1}_{x^*\in I^e}\), over open integral
ideals. This gives \(\zeta_R(e-1)\le2\) by the rank of the finite
chart. Shrinking the neighborhood yields the unit-box mass on the
zero quadric by continuity on compact open tests. For the box
\(\alpha^{-(i+5)}R\) in each coordinate, \(\alpha\) self-conjugate,
dilation multiplies this bound by
\(\operatorname{md}(\alpha)^{-(i+5)(2e-1)}\). The rescaling back
to the unit box acts on the \(2e\) ambient variables by
\(\alpha^{i+5}\) and on the skew level variable by
\(\alpha^{2(i+5)}\). Here \(e\le 1+9n+\varrho\) and
\(\Lambda=2/\operatorname{md}(\alpha)\), which gives \(M_i\).

Suppose \(q_1,q_2\) satisfy this condition at sizes \(i_1,i_2\).
For \(f\) integrable and square integrable on \(q_1\), supported in
\(B_{i_1}\), a unit \(\lambda\in A^\times\), and a fixed shift \(y_0\),
one has
\[
 \int_{B_{i_2}}\left|\int\psi_A(\lambda h(v'+y_0,v))f(v)\,dq_1(v)\right|^2
   dq_2(v')
 \le M_{i_1}(q_1)M_{i_2}(q_2)
        \left(\frac c{\operatorname{md}(\lambda)}\right)^d
        \|f\|_{L^2(q_1)}^2 .                                      \tag{F}
\]
To see this, fix both bases \(p,p'\). In the input residual variables
integrate \(f\) against the character of
\(\lambda((p')^*z_0+h(y_0,v))\), calling the result \(a_{p,p'}(w)\).
By Cauchy--Schwarz,
\[
 \int |a_{p,p'}(w)|^2dw
 \le \mu_{i_1}(p)\iint |f(p,w,z_0(p,w,z))|^2dw\,d\zeta(z).
\]
The output residual variables contribute the character of
\(\lambda(z'_0)^*p\), of modulus one. At fixed \(p'\), the absolute
output is bounded by the integral in \(p\) of the absolute Fourier
transforms of \(a_{p,p'}\) in the \(w\) variables. Minkowski's
inequality, ordinary Plancherel in \(w\), and Cauchy--Schwarz in
\(p\) bound its squared \(L^2(dw')\) norm by
\(M_{i_1}(q_1)(c/\operatorname{md}(\lambda))^d\|f\|_2^2\),
uniformly in \(p'\). Integrating the output residual bound and then
\(\mu_{i_2}(p')\) proves (F).

Over \(\mathbf C\), \(d=k-1\) and the character is
\(\exp(2\mathrm i\operatorname{Im}z)\). Relative to the ordinary
\(2\pi\) Fourier transform on the real plane, the dual-variable
Jacobian in one coordinate is \(|\lambda|^2/\pi^2\).
Thus \(c=\pi^2,\ \operatorname{md}(\lambda)=|\lambda|^2\).
Over the finite product \(d=k-6\varrho-13\). The
\hyperlink{proof.weighted-finite-denominator-shells}{self-dual normalization}
for \(\psi_T\) and invariance under conjugation give \(c=1\) and
\(\operatorname{md}(\lambda)=\prod_{w\in T}|\lambda_w|_w\).%

Number the frame \((f_1,\ldots,f_n)=(e_0,\ldots,e_{\varrho-1},z)\)
in order. For the inserted character take both measures in (F) to be the
quadric measure on floor \(j\le\varrho\). At a given position
and preceding translate, the two upper kernels \(K_{j+1},K'_{j+1}\)
occur with one factor on each of the two orbits. The orbit map
\(\sigma\mapsto t\sigma^{-1}f_{j+1}\) takes \(d\theta_j\) to the
quadric measure for every \(t\in H_j\). The upper kernel descends
to this orbit, by invariance under its stabilizer.
\teamanchor{proof.weighted-local-plancherel-support}%
When both kernels contribute, \(y\) and \(w_p^{-1}y\) are near at \(j\).
Choose \(tu\in H_j\mathcal N_{<j}\) with \(tuy\in K\), and put
\(y_0=ty\), \(\nu=tut^{-1}\). Then \(\nu y_0\in K\), and
\(w_p^{-1}y_0\) is still near. The head minors give size \(10n\)
for the \(\nu e_a^*\) and \(p_a^{\pm1}\). The triangular inverse
estimate with level scalar one and \(c=10n+1\) bounds
\(I-\nu^{-1}\) by size \(c+4+(2c+8)j\). Adding the identity and
multiplying by \(\nu y_0\) gives size \(60n^2\) for \(y_0\).
Multiplication by \(w_p^{-1}\) gives size \(99n^2\).
The empty head uses the box representative itself. For active
\(\sigma\in H_j\), choose \(\xi'\in Q_{j+1}\) with \(\xi'\sigma y\in K\).
Project \((ty)(\xi'\sigma y)^{-1}f_{j+1}=t\sigma^{-1}
(\xi')^{-1}f_{j+1}\) onto the remaining floor. This gives
\(t\sigma^{-1}f_{j+1}\) because \((\xi')^{-1}f_{j+1}-f_{j+1}\)
lies in the earlier frame fixed by \(t,\sigma\). The two orbit
supports therefore have sizes \(60n^2+6,99n^2+6\).
The inserted entry is the pairing of these two
points and has size at most \(200n^2\). Replacing \(\lambda\) by a
frequency with the same character on that box preserves the insertion.
Apply Cauchy--Schwarz to the first orbit and (F) to the
second, using \(-\lambda\) when moving the complex conjugation.
The squared double integral is bounded by
\((c/\operatorname{md}(\lambda))^d\) times the product of the two
squared \(L^2(d\theta_j)\) norms and \(\Lambda^{10^6n^3}\).

\paragraph{The volume of a Heisenberg slice.}
\leavevmode\teamanchor{proof.weighted-skew-slice}%
At \(a<\varrho\) the Heisenberg coordinates \(n(v,\beta)\) have
measure \(dv\,d\nu(\beta)\), with \(v\in V_{a+1}\) of dimension
\(d_a=k-1+2(\varrho-a)\) over \(A\), and \(\beta\) skew.
The map \((\beta,\beta')\mapsto\tau\delta^{-1}\beta+\beta'\)
identifies \(\nu\otimes\nu\) with additive Haar on \(A\).
Over \(\mathbf C\), \(\tau=1/2\), \(\delta=\mathrm i/2\) and \(\nu\)
is imaginary-coordinate Lebesgue measure, so this map sends
\((\mathrm i s,\mathrm i t)\) to \(s+\mathrm i t\).
At the finite product take \(\tau=-\zeta_3\), \(\delta=\mathrm i\).
For \(x\in R\) its inverse is
\((\delta(x+\bar x),\,x-\tau(x+\bar x))\).
Thus the map identifies the square of the integral skew module
with \(R\), and their Haar measures give both sets mass one.
In both gauges \(\tau\delta^{-1}\) has size one.

Let \(u\in A^\times\) and \(h\ge1\). Suppose the nonnegative measurable
integrand \(b_1(n(v,\beta))\) is supported where \(v/u\in B_h\)
and the differences in each skew slice, divided by \(u\),
have size at most \(h+1\). For a nonempty slice \(S\) subtract
one point in \(S\times S\) from its image under the split map.
The image is then in \(u\) times a scalar box of size \(h+3\),
whose unscaled volume is at most \(\Lambda^{h+4}\).
It follows that \(\nu(S)^2\le\operatorname{md}(u)\Lambda^{h+4}\).
Changing \(v=uv'\), for any measurable bound \(G(v')\) on \(b_1\)
along the slice we get
\begin{equation}
 \label{eq:weighted-skew-slice}
 \int b_1(n')\,d\eta_a(n')
 \le \operatorname{fl}_a(u)\Lambda^{h+2}\int_{B_h}G(v')\,dv',
 \qquad \operatorname{fl}_a(u)=\operatorname{md}(u)^{d_a+1/2}.
\end{equation}
Here \(\Lambda^{(h+4)/2}\le\Lambda^{h+2}\).

For unequal last pivots put \(j=a+1\le\varrho\) and assume that
\(\xi=(p_a^{-1}-q_a^{-1})/g\) is a unit of \(A\).
For \(\sigma\in H_{a+1}\), the only possible
nonzero term of the simple-root sum of
\(\sigma n(v,\beta)\sigma^{-1}\) is
\(-h(v,\sigma^{-1}f_{a+2})\). The Weyl ratio \(w_q^{-1}w_p\)
multiplies that simple-root entry by \(p_a/q_a\).
The translated kernel law at level \(g\) therefore inserts the
frequency \(\xi'=(p_a/q_a-1)/g=-p_a\xi\) on this root sum.

Choose an active translate as origin. After translation and
conjugation by the floor isometry from the support estimate, the
active difference, modulo the preceding unipotent group, has its
dual-frame column divided by \(u=p_a^{-1}\) of size \(h_1\).
If the centered input translate has size \(h_0\), the orbit point
support has size \(h_0+6\). The same column bounds \(v/u\) by
size \(h_1\), and subtracting its central entries at fixed \(v\)
gives size \(h_1+1\) for the skew differences divided by \(u\).
Thus \eqref{eq:weighted-skew-slice} applies with \(h=h_1\).

Expand the translated \(K'_j\) as the \(\theta_j\)-integral of
\(K'_{j+1}\). Moving \(n\) through \(\sigma\) supplies the character
just computed. Translation of the origin gives a fixed shift \(y_0\)
in (F) and the horizontal change supplies frequency
\(-\xi'\bar u\). Apply (F) with the input floor quadric and output
ordinary volume of \(V_{a+1}\). Since
\(\operatorname{md}(\xi'\bar u)=\operatorname{md}(\xi)\), its
contribution to the squared integral, relative to the next
\(L^2(d\theta_j)\) norm, is at most
\[
    \left(\frac c{\operatorname{md}(\xi)}\right)^d
      \operatorname{fl}_a(p_a^{-1})\,
      \Lambda^{100n(h_0+h_1+31)} .
\]
Both \(u'y\) and \(w_{p,j}u'y\) are near at \(j=a+1\) on the
active support. Apply the common-center calculation to the
second point with transform \(w_{p,j}^{-1}\). It gives
\(t_{u'}\in H_j\) with \(t_{u'}u'y\) of size \(99n^2\).
For a fixed active \(u_0\), the \(e_a^*\)-column of
\((t_{u_0}u_0y)(t_{u'}u'y)^{-1}\) is that of
\(t_{u_0}u_0(u')^{-1}t_{u_0}^{-1}\) because the centering
isometries fix \(e_a^*\). Inversion and multiplication give
size \(198n^2+5\). Subtracting the identity costs one, and
division by \(p_a^{-1}\) costs \(10n\). Thus \(h_0=99n^2\)
and \(h_1=198n^2+10n+6\) suffice. Translations of the origin
and conjugation preserve the Heisenberg Haar. The sets of
active points are the measurable near sets of the integral.
These choices put the last gauge power below
\(\Lambda^{10^6n^3}\).

For either kernel use \(P_l,A_l,B_l,Z_l,C_\Gamma,J_l\) from the
\hyperlink{proof.weighted-capped-orbital-majorant}{capped majorant},
writing \(K_{l+1}\) for \(b_{l+1}\). Left \(H_l\)-invariance of \(P_l\)
bounds the squared orbit norm by \(B_l/P_l\). On the near support
the \hyperlink{proof.weighted-inverse-weight}{inverse-weight estimate}
bounds the weighted integral of an invariant amplitude by
\(C_\Gamma J_l\) times its integral against the remaining measure.
The weight against the preceding Heisenberg measures is \(1/P_l(w_{p,l}g)\).

For the inserted entry, apply Cauchy--Schwarz to the two factors
\((B_j/P_j)^{1/2}\) in the preceding translate. Applying the
inverse-weight estimate in the two Weyl coordinates and using
\(Z_j\le Z_0\) gives \(C_\Gamma^3J_j^2 Z_0Z'_j\) times the
Fourier factor. For unequal pivots, write \(h=w_{p,j}^{-1}g\).
Before Cauchy--Schwarz the squared integrand on its support factors as
\[
  \frac{A_a(g)}{P_j(h)}
       \ \frac{P_j(h)}{P_a(w_{p,a}h)}\,|K'_j(h)|^2 .
\]
Here \(P_a(w_{p,a}h)=P_a(g)\) by floor invariance.
Retain the indicators that \(g,h\) are near at \(j\).
The first integral costs \(C_\Gamma J_j\) and uses the \(A_a\)
summand of \(Z_0\). In the second, the function of \(h\), with its
near-point indicator, is left \(H_j\)-invariant. Left transport
by \(w_{p,j}^{-1}\) therefore preserves its integral against
the ordered stack measure \((\eta_{j-1}*\theta_{j-1})*
\cdots*(\eta_0*\theta_0)\), where \(\eta_l\) is the Heisenberg
measure at \(l\). In this integral isolate the last
Heisenberg measure. The quotient of weights is constant along
this integration. The horizontal estimate above costs
\((c/\operatorname{md}(\xi))^d C_\Gamma\operatorname{fl}_a(p_a^{-1})\).
The ensuing \(B'_j/P_j\) cancels the numerator \(P_j\).
The inverse-weight estimate at length \(a\) costs \(C_\Gamma J_a\)
and leaves \(Z'_j\). Thus both bounds for the squared integral of
the floor modulus have the required normalization
\[
   (c/\operatorname{md}(\lambda))^d\,\mathcal D_j(x),
   \qquad \mathcal D_j(x)=C_\Gamma^3J_j^2 Z_0Z'_j ,
\]
with \(\lambda=\xi\) for unequal pivots. At the real places the
level in this difference is \(g=1\). For finite places all measures
and weights refer to the same subgroup and local cut.

\paragraph{Integration against the preceding inverse weights.}
\teamanchor{proof.weighted-inverse-weight}%
Fix an allowed position \(x\) in \(\mathscr X_f\) at the finite
places or in the full group at a real place. Let \(I_l(h)\) be \(1/P_l(h)\) when
\(Q_lh\) meets the box \(K\), and zero otherwise. Here \(P_l\)
is the product of the first \(l\) floor-value volumes to the power
\(s\). Write \(\omega_{<l}\) for the convolution of the first \(l\)
Heisenberg measures. For a head \(p\) with all inverse initial
products of size one, we prove, for \(l\le\varrho\),
\[
 \int \Phi(h) I_l(w_{p,l}h)\,d(\omega_{<l}*\mu)(h)
 \le \Lambda^{10^6 n^3}\prod_{a<l}\operatorname{fl}_a(p_a^{-1})
                    \int\Phi\,d\mu .
\]
Here \(\Phi\ge0\) is measurable, invariant on the left by \(Q_b\)
and supported where \(Q_bh\) meets \(K\), for some \(b\ge l\).
The measure \(\mu\) may be any countable sum of finite measures.
The preceding unipotents lie in \(Q_b\), so \(\Phi\) passes
through their integration. For each remaining \(h\), some element
of \(Q_b\subset Q_l\) takes \(h\) to \(g_0\in K\). Factor that
element in \(H_l\mathcal N_{<l}\). The measure \(\omega_{<l}\)
is invariant under translations by \(\mathcal N_{<l}\) and under
conjugation by \(H_l\). Also \(H_l\) commutes with \(w_{p,l}\) and
preserves \(I_l\) on the left. Thus it suffices to bound
\(\int I_l(w_{p,l}\nu g_0)\,d\omega_{<l}(\nu)\) uniformly on the
box. The paired arguments have relative position \(x\) after the
change of center and the Weyl translation. At length zero the bound
is one.

The Heisenberg convolution has the factorization
\(\omega_{<a+1}=\eta_a*\omega_{<a}\) by invariance of the earlier
measure under the new floor group. Fix \(\nu\in\mathcal N_{<a}\)
and put \(n_v=n(v,\beta)\) for the
new Heisenberg element at \(a<l\). The points \(w_{p,a+1}n_v\nu g_0\)
and \(w_{p,a}\nu g_0\) differ by left multiplication by an element
of \(H_a\). Their first \(a\) weights agree, and nearness at
\(a+1\) for the first implies nearness at \(a\) for the second.
On the active set \((n_v\nu)^{-1}\) returns \(n_v\nu g_0\) to
\(K\). Apply the head-column bound with the head \(\bar p\), whose
Weyl element is \(w_{p,a+1}^{-1}\). The scalar \(\bar p_a\) and
the column \((\nu^{-1}n_v^{-1})e_a^*\) both have size \(10n\).
For \(u=(-\bar p_a)^{-1}\), the column of
\((\nu^{-1}n_v^{-1}-1)/u\) therefore has size \(j_0=20n+1\).
Thus \(v/u\) lies in the additive floor box of size \(j_0\). At
fixed \(v\), differences of admissible skew coordinates divided by \(u\)
have size at most \(j_0+1\). Apply \eqref{eq:weighted-skew-slice}
with \(h=j_0\), using
\(\operatorname{fl}_a(u)=\operatorname{fl}_a(p_a^{-1})\).

Let \(E_0\) embed the \(d\) orthonormal coordinates. Define \(D\)
by the \(\varrho\) row constraints \((\nu E_0w)_{e_i}=0\) and
the condition that \((g_0^{-1}E_0w,(g_0x)^{-1}E_0w)\) is a
close pair. The latter requires the first vector and the
difference of the two divided by the level \(g\) to be in the
level ball. In fact \(\nu E_0w=E_0w\) on \(D\). A preceding
unipotent fixes all the other coordinates of a vector with zero
earlier dual coordinates. The Heisenberg and Weyl formulas now give
\[
   w_{p,a+1}n_v\nu E_0w
       =E_0w-p_a h(v,E_0w)e_a^* .
\]
This vector has zero earlier dual coordinates and its pullbacks
at the two translated points give the prescribed close pair.
Its \(e_a^*\)-coordinate is \(h(v/u,E_0w)\). The new floor-value
set thus contains \(z^*D\), where \(z=E_0^*J(v/u)\).

We need a measurable \(\phi\ge\operatorname{vol}(z^*D)^{-1}\) with
\(\int_{B_t^d}\phi(z)^s\,dz\le\Lambda^{99n(t+1)}\) at every size
\(t\). Over \(\mathbf C\), \(d=s+1+3n,\ s=k-3n-2\). Add the row
constraints forcing the negative projections of \(g_0^{-1}E_0w\)
and \((g_0x)^{-1}E_0w\) to vanish. The negative space has dimension
\(n\), so there are at most \(3n\) rows altogether. Choose \(s+1\)
orthonormal columns \(O\) in their common kernel. On their image both
pullbacks preserve Hilbert norm, since they preserve the Hermitian
form and take values in the positive eigenspace. Thus
\(O\{v:\|v\|\le1/9\}\subset D\), since the difference has norm
at most \(2/9\), the level is \(g=1\), and the ball has radius
\(1/4\). The image \(z^*D\) contains the disk of
radius \(\|O^*z\|/9\). Take \(\phi(z)=36/\|O^*z\|^2\).
After unitary completion of \(O\), enclose the size-\(t\) box in
the ball of radius \(S=\sqrt d\,L^t\). In \(s+1\) complex
dimensions the integral of \(\|v\|^{-2s}\) over that ball is
\(\pi^{s+1}S^2/s!\). The other \(3n\) coordinates contribute at
most \((\pi S^2)^{3n}\). The resulting moment is bounded by
\(\pi e^{36\pi}(\pi d)^{3n}d\,L^{2t(3n+1)}\), which is at most
\(\Lambda^{99n(t+1)}\) for \(\Lambda=L^2,\ 4\le L,\ d\le L\).

At the finite places \(d=k-6\varrho-13,\ s=k-12\varrho-23\).
For \(x\in\mathscr X_f\), fix a decomposition \(x=z_*^{-1}u_*z_* k_0\)
with \(u_*\in U\) and \(k_0\in K(g)\). The point \(z_*\) in this
decomposition is independent of the box center \(g_0\). Put
\(C=z_*g_0^{-1}E_0\). In addition to the at most \(\varrho\) existing
row equations impose \((u_*^{-1}-I)Cw=0\). Relative to the three blocks
of sizes \((\varrho,k+1,\varrho)\), the unipotent is block upper
triangular with identity middle block. Thus \(u_*^{-1}-I\) maps the
sum of the first two blocks into the first block, and the last block
adds at most \(\varrho\) to its rank. In every field factor of the
finite algebra, including both halves at a split place, the additional
equations have rank at most \(2\varrho\).

After clearing denominators in each factor, the common kernel in
the integer module is saturated, since its quotient embeds in a
vector space over the local field. It is a direct summand of rank
at least \(d-3\varrho\) over each discrete valuation ring. Combine
local direct-summand bases to get a matrix in \(\mathrm{GL}_d(R)\)
whose last \(h_f=d-3\varrho=s+3\varrho+10\) columns \(Y\) belong
to the kernel. For \(w\in YR^{h_f}\), the first pullback
\(g_0^{-1}E_0w\) is integral, and the second is
\((g_0x)^{-1}E_0w=k_0^{-1}g_0^{-1}E_0w\). The entries of
\((I-k_0^{-1})/g\) are integral in the lattice chart of the
principal level. The two vectors therefore form a close pair,
proving \(YR^{h_f}\subset D\).

Take \(\phi(z)=\operatorname{vol}\{c:cY^*z\in R^{h_f}\}\).
For almost all \(z\) the entries of \(Y^*z\) generate a
fractional ideal \(tR\). Thus \(\phi(z)=\operatorname{md}(t)^{-1}\)
because \(z^*YR^{h_f}=\bar t R\). Its inclusion in \(z^*D\)
gives the required majorization.
On \(R^d\), integral changes of coordinates preserve volume.
Summing over the possible content ideals bounds the moment by
\(\sum_{I\subset R}N(I)^{s-h_f}=\zeta_R(h_f-s)\le2\).
On \(\alpha^{-t_0}R^d\) the cost of scaling is
\(\operatorname{md}(\alpha)^{-t_0(d-s)}\). Since
\(d-s\le10n\), this fits the desired power of the finite \(\Lambda\).

In either case use the volume-preserving floor basis for \(v/u\).
The box of ambient size \(j_0\) has all floor coordinates of size
\(j_0+4\). The paired coordinates have total volume at most
\(\Lambda^{99n(j_0+6)}\), since each scalar box costs at most
\(\Lambda^{j_0+5}\) and there are at most \(2(1+9n+\varrho)\)
such coordinates. On the orthonormal coordinates use the moment
at size \(j_0+4\). Together with the skew and horizontal factors
this costs, in one step, at most
\[
 \operatorname{fl}_a(p_a^{-1})
       \Lambda^{\,j_0+2+99n(2j_0+11)}
 \le \operatorname{fl}_a(p_a^{-1})\Lambda^{10^4n^2}.
\]
Integrate the earlier weight and iterate for the \(l\le n\)
floors. This proves the asserted inverse-weight inequality on both
local levels.

\paragraph{The scalar volume in the position shells.}
\teamanchor{proof.weighted-scalar-volume}%
The same disks and integral columns also bound the positive floor
weight. In the construction of \(D\), allow any system of at most
\(\varrho\) homogeneous row equations in \(w\). Their number is the
only property used to construct \(O\) and \(Y\). For fixed \(z\), let
\(C_z\) consist of the scalars \(c\) for which each \(w\in D\) admits
two close pairs \((a,a-ge),(b',b'-gf')\) with
\[
  (cz)^*w
     =g^{-1}\bigl(h(a,b')-h(a-ge,b'-gf')\bigr)
     =h(e,b')+h(a,f')-g h(e,f').
\]
Here \(g=\bar g\), and \(a,b',e,f'\) lie in the level ball.
At the finite places the last expression lies in \(R\), since the
Gram matrix and \(g\) are integral. Testing each column of \(Y\) and
conjugating gives \(cY^*z\in R^{h_f}\). The latter scalar set has
volume \(\phi(z)\), so \(\operatorname{vol}(C_z)\le\phi(z)\).

Over \(\mathbf C\), \(g=1\) and the Gram matrix has operator norm one.
The three terms have total absolute value at most \(3/16\).
If \(r_z=\|O^*z\|>0\), the disk in \(z^*D\) contains \(r_z/9\).
Testing this value gives \(|c|\le 27/(16r_z)\le3/r_z\), whence
\(\operatorname{vol}(C_z)\le9\pi/r_z^2\le36/r_z^2=\phi(z)\).
When \(r_z=0\) the majorant is infinite. Thus the same
\(s\)-th moment controls the inverse floor volume and this
scalar volume. The positive-weight integral uses the case of zero
row constraints before integration over the positions.

\paragraph{Integration on a restricted set of positions.}
\leavevmode\teamanchor{proof.weighted-restricted-position-integral}%
The two gauges use the same level, scalar \(g=\bar g\), box \(K\),
close pairs, floor measures and Haar measure \(M\). The position set is
\(\mathscr X_f\) at the finite places and the full group at a real place.
Write
\(\mathcal P=\{x\in{\rm positions}:(x-I)/g\text{ has size }1
\text{ in the second gauge}\}\). All sizes in the proof up to the
final head calculation refer to this gauge, of constant \(\Lambda'\).
Put \(d=d_{\rm orth}\), \(d_a=k-1+2(\varrho-a)\), \(n=\varrho+1\),
and
\[
 C_a={\rm fl}_a(g)c^d(\Lambda')^{4600n}\quad (a<\varrho),
 \qquad C_\varrho=1 .
\]
Here \({\rm fl}_a(g)=\operatorname{md}(g)^{d_a+1/2}\). Define \(P_l(h,y)\)
as the product of the first \(l\) dual-coordinate volumes of the
\hyperlink{proof.weighted-capped-orbital-majorant}{capped majorant},
each raised to \(s\), using \(h^{-1}\zeta,y^{-1}\zeta\) in the close-pair test.
The same scalar projection gives measurable, positive and finite
volumes for every pair.

Write \(\eta_a\) for the Haar measure of the Heisenberg group
\(\mathcal N_a\), with \(\eta_\varrho=\delta_1\), and
\(\omega_l=\eta_0*\cdots *\eta_{l-1}\), the measure of
\(\mathcal N_{<l}\). The coordinates \(n(v,\beta)\) give
\(d\eta_a=dv\,d\beta\). Translation shears the scalar coordinate
and translates the vector coordinate. Conjugation by \(H_{a+1}\)
acts on \(v\) by an isometry of additive modulus one and fixes
\(\beta\). Using the factorization
\(\mathcal N_{<a+1}=\mathcal N_{<a}\mathcal N_a\) and
\(\mathcal N_a\subset H_a\), induction shows that \(\omega_l\)
is invariant on both sides by
\(\mathcal N_{<l}\) and under conjugation by \(H_l\).

\emph{The positive weight.}
For \(Q_lh\cap K\ne\varnothing\) and \(l\le\varrho\) we claim
\[
 \int {\bf1}_{\mathcal P}(h^{-1}\nu y)P_l(h,\nu y)\,d\omega_l(\nu)
 \le \prod_{a<l}C_a .                                             \tag{1}
\]
Factor a transporter taking \(h\) into \(K\) as \(\gamma u\)
with \(\gamma\in H_l,\ u\in\mathcal N_{<l}\).
Replace \(h,y\) by \(\gamma u h,\gamma y\), and change
\(\nu\) to \(\gamma u\nu\gamma^{-1}\). The position is unchanged.
Both points of the transported pair are multiplied by \(\gamma u\).
This preserves the first \(l\) value sets, since \(Q_l\) preserves
each successive dual coordinate on the subspace where the earlier
ones vanish. It suffices to prove (1) for \(h\in K\), by induction
on \(l\). For \(l=0\) its left side is an indicator.

In the step \(a\longmapsto a+1\), a nonzero integral allows us to
choose an element \(u_0\in\mathcal N_{<a+1}\) with
\(h^{-1}u_0y\in\mathcal P\). Right invariance permits replacement
of \(y\) by \(u_0y\), so write \(x_0=h^{-1}y\in\mathcal P\).
Factor \(\omega_{a+1}=\omega_a*\eta_a\). Whenever
\(x_1=h^{-1}\nu n(v,\beta)y\in\mathcal P\), the matrix
\[
 \frac{(hx_0)(hx_1)^{-1}-I}{g}
 =h\left(\frac{x_0-I}{g}-\frac{x_1-I}{g}\right)(hx_1)^{-1}
\]
has size \(14\). Indeed \(x_1=I+g((x_1-I)/g)\) has size \(3\),
products add the sizes plus one, and \(X^{-1}=J^{-1}X^*J\) costs
four. Thus the two factors after the first multiplication have sizes
\(4\) and \(9\). The element \((hx_0)(hx_1)^{-1}=n^{-1}\nu^{-1}\)
is an earlier unipotent times \(n^{-1}\). Its \(e_a^*\)-column
gives the horizontal coordinates of \(n^{-1}\) and its \(e_a\)-entry
unchanged by that earlier factor. Consequently \(v/g\) has size
\(14\). At fixed \(v\), differences of admissible \(\beta\)'s divided
by \(g\) have size \(15\), by subtraction of the two central entries.
For a nonnegative measurable function \(b_1\) supported on these
slices with measurable bound \(B(v/g)\), \eqref{eq:weighted-skew-slice}
at \(h=14\) in the second gauge gives
\[
 \int b_1(n')\,d\eta_a(n')
 \le {\rm fl}_a(g)(\Lambda')^{16}
       \int_{B_{14}} B(v')\,dv'.                                   \tag{2}
\]

Apply the \hyperlink{proof.weighted-scalar-volume}{scalar-volume bound}
at \(h,x_0\) with no row constraints. Thus \(w\in D\) when
\((h^{-1}E_0w,y^{-1}E_0w)\) is a close pair. At the finite places
\(x_0=h^{-1}y\) belongs to \(\mathscr X_f\) by the choice \(x_0\in\mathcal P\).
Set
\(z=E_0^*J(v/g)\). For every value \(b=\zeta_{e_a^*}\) at
\((h,\nu n y)\) and every \(w\in D\), unitarity gives
\[
 \begin{split}
  g^{-1}\!\left(h_J(h^{-1}\zeta,h^{-1}E_0w)
          -h_J((\nu n y)^{-1}\zeta,y^{-1}E_0w)\right)
   &=g^{-1}h_J(\zeta,E_0w-\nu n E_0w)\\
   &=(b z)^*w ,
 \end{split}
\]
where \(h_J(v,v')=v^*Jv'\). Indeed \(n E_0w=E_0w-h_J(v,E_0w)e_a\),
and the earlier unipotent adds only earlier frame vectors, orthogonal
to \(\zeta\). The two pairs on the left are close. Hence the volume
of the new value set is at most the same \(\phi(z)\) for every
such \(\nu\). Integrating the earlier \(P_a\) with its position
indicator costs at most \(\prod_{b<a}C_b\) by induction, with \(ny\)
as second point. Apply (2) to the resulting majorant \(\phi^s\)
on the remaining active slices. The additive floor box has paired
coordinate fibre mass at most \((\Lambda')^{99n(14+6)}\).
Its orthonormal coordinates have size \(14+4\), where the moment
of \(\phi\) costs at most \((\Lambda')^{99n(14+5)}\).
Since \(16+99n(20+19)\le4600n\) and \(c\ge1\), this proves (1).

\emph{One integral of a squared pairing.}
Let \(\Theta=\theta_n*\cdots *\theta_0\),
\(\lambda_l=\theta_l*\cdots *\theta_0\), and let \(k\) denote
either raw pairing \(b\) used above, with starting floor \(j\)
for the translated pairing and \(0\) for the self pairing.
Write \(K_l=b_l\) for its diagonal average. The
\hyperlink{proof.weighted-upper-averages}{upper-average calculation}
gives the near-\(l\) support, absolute convergence and the recursion
\(K_l=\int K_{l+1}(\sigma\,\cdot,\sigma\,\cdot)\,d\theta_l(\sigma)\).
For the square on a skew slice, \(\lvert K_{l+1}(h,\nu y)\rvert
=\lvert K_{l+1}(h,y)\rvert\) for \(\nu\in\mathcal N_{<l}\).
The same calculation descends
\(\sigma\mapsto K_{b+1}(\sigma h,\sigma y)\) to a measurable
function on the floor-\(b\) quadric, as required in (F).

For \(0\le l\le n\) use the measurable functions
\[
 m_l(h,y)=\int {\bf1}_{\mathcal P}(h^{-1}\nu y)\,d\omega_l(\nu),
 \qquad A_l(h,y)={\bf1}_{\{m_l(h,y)>0\}}\,|K_{l+1}(h,y)|^2 .
\]
The cut by positive mass avoids choosing a representative in a
projected support. We prove for \(j\le a\le\varrho\) that
\[
 \int A_a(h,n'y)\,d\eta_a(n')
 \le C_a\int A_{a+1}(\sigma h,\sigma y)\,d\theta_{a+1}(\sigma).
                                                                    \tag{3}
\]
If \(m_{a+1}(h,y)=0\), the left side vanishes by Tonelli and
\(\omega_{a+1}=\omega_a*\eta_a\).
Otherwise \(m_{a+1}(\sigma h,\sigma y)=m_{a+1}(h,y)>0\)
on \(H_{a+1}\) by conjugation invariance. Thus the right side
uses the full square. At \(a=\varrho\) the left integral is at
the identity and (3) follows by Cauchy--Schwarz against
\(\theta_n\) on the part of its support meeting the cut, of mass
at most one.

Suppose \(a<\varrho\) and the left integral is positive. Choose
one active \(n_0\in\mathcal N_a\) with
\(h^{-1}\nu_0 n_0y\in\mathcal P\), \(\nu_0\in\mathcal N_{<a}\).
Nonvanishing implies that \(h\) is near \(a+1\). Factor a
transporter taking \(h\) into \(K\) as
\(\xi=R u_*\), where \(u_*\in\mathcal N_{<a}\) and
\(R\in H_a\cap Q_{a+1}\), and factor \(R=t r\) with
\(t\in H_{a+1}\), \(r\in\mathcal N_a\).
For any active \(n'\) choose \(\nu\) with
\(h^{-1}\nu n'y\in\mathcal P\). Compare these two positions
at the center \(\xi h\) by the size-\(14\) calculation above.
In the variable \(m=R n'n_0^{-1}R^{-1}\) their quotient is
\[
 (\xi\nu_0 n_0y)(\xi\nu n'y)^{-1}=\nu' m^{-1},
 \qquad \nu'\in\mathcal N_{<a},
\]
since \(H_a\) normalizes the earlier unipotents. Therefore (2)
holds for the active \(m=n(v,\beta)\). This change of variables
preserves \(d\eta_a\). Its horizontal coordinate in \(n'\) is
\(t^{-1}v+v_0\), where \(v_0\) is that of \(n_0\).

Expand \(K_{a+1}(h,n'y)\) at the next floor. Moving \(n'\)
past \(\sigma\in H_{a+1}\) inserts
\(\psi_A(-g^{-1}h_J(t^{-1}v+v_0,\sigma^{-1}f_{a+2}))\).
Indeed the conjugated simple-root entry is the negative of this
pairing before division by \(g\). The twist acts trivially on
\(\mathcal N_a\) since \(a\ge j\), and only the second argument
was translated. Thus with \(v=g v'\) the frequency in (F) is
\(-1\), its shift is \(t v_0/g\), and its input orbit variable is
\(t\sigma^{-1}f_{a+2}\). This orbit carries the floor quadric
measure. Where \(K_{a+2}(\sigma h,\sigma y)\ne0\), that variable
has size \(7\). In detail \(t^{-1}\xi\in\mathcal N_{<a+1}\), and
conjugating this element by \(\sigma\) preserves that subgroup.
Consequently \((\sigma t^{-1})(\xi h)\) is near \(a+2\).
Its translate into the box and the size-one matrix \(\xi h\)
give the column of \((\sigma t^{-1})^{-1}\) on \(f_{a+2}\)
of size \(1+5+1=7\) after projecting off the earlier frame
vectors fixed by \(H_{a+1}\).
Applying (2) and then (F) with quadric input at size \(7\) and
additive output at size \(14\) bounds the left side of (3) by
\[
 {\rm fl}_a(g)c^d
   (\Lambda')^{16+99n(7+6)+99n(14+6)}
     \int |K_{a+2}(\sigma h,\sigma y)|^2\,d\theta_{a+1}(\sigma).
\]
The exponent is at most \(4600n\). This proves (3), including
the case of a null active slice.

Set \(\mu_n=\Theta\) and \(\mu_l=\eta_l*\mu_{l+1}\) downwards.
In the ordered stack move the earlier Heisenberg measures past
the higher floor factors using their conjugation invariance.
Since \(\eta_\varrho=\eta_n=\delta_1\), this gives
\(M=\omega_l*\mu_l\) for each \(l\).
The quotient calculation \eqref{eq:weighted-ordered-quotient}
with \(\lambda=\omega_l\) shows that left translation of \(\mu_l\)
by \(H_l\) preserves its integrals against left \(\mathcal N_{<l}\)-
invariant functions, since \(H_l\) preserves that Haar by conjugation.

Write \(T_l=\iint A_l(h,y)\,d\mu_l(y)\,d\lambda_l(h)\).
Integrate (3) against \(d\lambda_a(h)\,d\mu_{a+1}(y)\).
For fixed \(\sigma h\), \(A_{a+1}(\sigma h,\cdot)\) is invariant
under \(\mathcal N_{<a+1}\), by right invariance of \(\omega_{a+1}\)
and the character law for \(K_{a+2}\). The preceding identity
allows the simultaneous translate \(\sigma y\) to be replaced by
\(y\) in its integral. It follows that \(T_a\le C_a T_{a+1}\),
and \(T_n\le\iint |k(h,y)|^2\,d\Theta(y)\,d\Theta(h)\).

Expanding the finite sum defining \(Z_j(k;x)\) gives one term for
each \(j\le l\le\varrho\), namely the \(\lambda_l\)-integral of
\(P_l(h,hx)|K_{l+1}(h,hx)|^2\). In its integral over
\(x\in\mathcal P\), put \(hx=\nu y\) using \(M=\omega_l*\mu_l\)
and Haar invariance. The square is constant as \(\nu\) varies.
Only \(m_l>0\) and a nonzero square contribute.
A nonzero square puts \(h\) near at \(l+1\) and therefore near at \(l\), so (1)
bounds the term by \((\prod_{a<l} C_a)T_l\).
Iterating (3) and summing at most \(n\) terms gives
\[
 \int_{\mathcal P} Z_j(k;x)\,dM(x)
 \le n\left(\prod_{a<\varrho} C_a\right)
          \iint |k(h,y)|^2\,d\Theta(y)\,d\Theta(h).                 \tag{4}
\]
The centers in (1) and (3) are chosen pointwise, and the integrated
quantities \(m_l,A_l\) are measurable.

\emph{The head factors.}
Put \(\mathcal N(V,V')=\iint|\langle V(h),V'(y)\rangle|^2
\,d\Theta(y)\,d\Theta(h)\). The raw self pairing in (4) has squared
integral \(\mathcal N(W,W)\). For the second pairing it is
\[
 J\,\mathcal N(W,W'),\qquad
 J=\prod_{a<j}\operatorname{md}(p_a/q_a)^{d_a+1}.
\]
Indeed the \(a\)-th Weyl parameter in \(\Theta\) has density
\(\operatorname{md}(b)^{d_a}\,db\), and its Weyl factor commutes
with all higher floors. Write \(D_a=w_{q,a}^{-1}w_{p,a}\) and
\(r_a=p_a/q_a\). In that factor
\(D_{a+1}w_a(r_ab)^{-1}=D_aw_a(b)^{-1}\) by the two-by-two
hyperbolic block. Substituting \(r_ab\) contributes
\(\operatorname{md}(r_a)^{d_a+1}\). Iterating proves the formula.

Let \(N_0^2\ge\mathcal N(W,W)\mathcal N(W,W')\).
With \(S\subset\mathcal P\), \(f\) nonnegative measurable and
\(f^2\le E^2\mathcal D_j\) there, apply Cauchy--Schwarz in \(x\)
to the two square roots in \(\mathcal D_j\), extending their squared
integrals to \(\mathcal P\). Formula (4) bounds \(\kappa_j\int_S f\)
by
\[
 E N_0\, n\left(\prod_{a<\varrho} C_a\right)
    \Lambda^{1500000 n^3}
    \kappa_j\left(\prod_{a<j}{\rm fl}_a(p_a^{-1})\right)J^{1/2}.
\]
Since \(\kappa_j=\prod_{a<j}\operatorname{md}(p_aq_a)^{d_a/2}\),
the last three factors starting with \(\kappa_j\) multiply to
\(\operatorname{md}((\prod_{a<j}q_a)^{-1})^{1/2}\).
The inverse prefix has head-gauge size one, hence size two and
modulus at most \(\Lambda^2\). The argument requires only \(q\)
to be a head. As \(n\le2^n\le(\Lambda')^n\) and
\(4600n\varrho+n\le 50000n^2\), the resulting estimate is
\[
 \kappa_j\int_S f\,dM
 \le E N_0\,c^{d\varrho}
        \left(\prod_{a<\varrho}{\rm fl}_a(g)\right)
        \Lambda^{1500000n^3+1}(\Lambda')^{50000n^2}.
\]
This includes \(j=0\) with empty head product. For the finite
pairing norms in the applications, a zero norm makes the
corresponding square integral vanish by (4), and \(E=0\)
already gives \(f=0\) almost everywhere on \(S\).
The proof also bounds the upper integral of \({\bf1}_S f\)
for an arbitrary subset \(S\subset\mathcal P\) and arbitrary
nonnegative \(f\) satisfying the pointwise comparison, since
\({\bf1}_{\mathcal P} E\sqrt{\mathcal D_j}\) is its measurable
majorant in the same Cauchy--Schwarz calculation.

\subsubsection{Which finite frequency survives the summation}
\teamanchor{proof.weighted-finite-frequency}%
For the same \(A,R,Z\) and \(j\), write \(D_l(p)=p_0\cdots p_{l-1}\).
On a nonzero finite orbital majorant all \(D_l(p),D_l(q)\),
\(1\le l\le j\), are integral: they are the leading minors of
the two frames in integral representatives of the active cell.
Let \(u=\prod_{1\le l\le j}D_l(p)\) and
\(v=\prod_{1\le l\le j}D_l(q)\). Their quotients by any of the
respective partial products or by any single pivot are integral.
For example \(u/p_i=(u/D_{i+1}(p))D_i(p)\).
Thus \(\alpha=g\overline{uv}\,uv\) is an integral self-conjugate
scale clearing both heads, \(1/g\), and all \(1/p_i-1/q_i\).
For an exponent \(K_1\) define
\(\Phi_{K_1}(p)=\operatorname{md}(u)^{-K_1/2}\) on this support.
Set \(\Phi_{K_1}(p)=0\) when any required partial product is nonintegral.
For \(4E_1\le K_1\), multiplicativity and
\(\operatorname{md}(g),\operatorname{md}(uv)\le1\) give
\[
 \Lambda^{E_1}\le
  (2/\operatorname{md}(g))^{K_1}\Phi_{K_1}(p)\Phi_{K_1}(q).
\]

Let \(\xi\in A^\times\). The two local tests needed for the sieve
are the additive character of \(\xi\) times the next diagonal
Gram entry, and, at \(j=i+1\), the constant weight with
\(\xi=(1/p_i-1/q_i)/g\).
Write \(\beta=\alpha^{200n^2}\). For the character test choose
\(\eta\) componentwise to be either \(\xi\) or \(\beta\), taking
one of smaller valuation at each component. Then
\(\xi/\eta,\beta/\eta\in R\) and \(\eta-\xi\in\beta R\).
On the arguments \(z\) with \(\beta z\in R\) the characters of
\(\xi z\) and \(\eta z\) agree. Put \(w=\beta/\eta\).
For the other test take \(\eta=\xi,\ w=\beta\). Then both
\(\alpha/g\) and \(\alpha(1/p_i-1/q_i)\) are integral.
In both cases \(w,\xi w,\xi/\eta\in R\), and, with
\(a_0=\min(1,\operatorname{md}(\eta)^{-1/2})\),
\[
 a_0^2\le \operatorname{md}(w)/\operatorname{md}(\beta).
\]
The \hyperlink{proof.weighted-one-floor-plancherel}{one-floor
Plancherel bounds} for these tests show that their
absolute pivot integrand squared is at most
\(\operatorname{md}(\eta)^{-|\iota|}\mathcal D(x)\), where
\(|\iota|\) is the number of orthonormal coordinates. For the first
test the Fourier transform is taken in the next frame coordinate, on
which frequencies agreeing on \(\beta^{-1}R\) give the same character.
For the second it is taken in the Heisenberg coordinate, whose two
translated characters differ by \((1/p_i-1/q_i)/g\).
Since \(s_{\rm f}\le|\iota|\), these are exactly the gains required by
the shell bound whenever \(\operatorname{md}(\eta)^{-1/2}<1\).

Put \(d(\xi)=[R:R\cap\xi^{-1}R]\). Since \(wR\subset
R\cap\xi^{-1}R\) and \(\xi/\eta\in R\), we have
\(\operatorname{md}(w)\le d(\xi)^{-1}\) and
\(a_0\le\operatorname{md}(\xi)^{-1/2}\).
Use the shell estimate at \(t+12\), keeping \(t\) powers for
the frequency and six pairs for its denominator. It gives
for the floor integral \(I_j\) with either of these weights
\[
 \frac{|I_j|}{M_Z}\le
 \operatorname{md}(\xi)^{-t/2}d(\xi)^{-6}
 (2/\operatorname{md}(g))^{K_1}\Phi_{K_1}(p)\Phi_{K_1}(q).
\]
Indeed the residual power of \(\Lambda\) is at most
\(E_1=10^9 n^4+1200n^2\), including the six factors of
\(\operatorname{md}(\beta)^{-1}\). The assumptions
\(t+10^{10}n^4\le k,\ K_1\ge10^{10}n^4\) give \(4E_1\le K_1\)
and the required shell range. In the sieve \(t=k-n^7,\ K_1=n^6\)
satisfy these inequalities for sufficiently large \(n\). The finite
set contains all places over the rational level \(g=g_0g_1\), so
\(\operatorname{md}(g)=g^{-2f}\). From \(g\le b^{22}\) we obtain
\((2/\operatorname{md}(g))^{n^6}\le b^{45fn^6}\le b^{fn^9}\).

\paragraph{The contribution of the principal level.}
\teamanchor{proof.weighted-finite-bottom}%
Put \(\delta_R=\operatorname{vol}(R\setminus R^\times)\) and write
the floor-zero form as
\[
 \mathcal B(Z)=\int\left|\int_Z\chi_g(yxy^{-1})\,dM(y)\right|^2\,dM(x).
\]
On \(K(g)\) each conjugated character equals one, since \(K(g)\)
is normal in \(K\). The contribution of this coset is exactly
\(M(Z)^2M(K(g))\).

\leavevmode\teamanchor{proof.weighted-triangular-principal}%
For the finite bottom use \(j=0\) and the depth-one gauge in which
every size set is \(R\). The Weyl elements are the identity and
\(Q_0\) is the whole isometry group, so both points are near at zero.
The head scaling is empty. A nonzero coset-vector pairing supplies
the integral box representatives and integral divided difference
as above. If every \(L_a(z,x)\) contained a unit of \(R\), those
inverses would also be integral, and the
\hyperlink{proof.weighted-triangular-reconstruction}{reconstruction}
would give integral \((x-I)/g\). Since \(g\in R\), this makes \(x\)
integral and its unitary inverse is integral as well. This would put
\(x\) in \(K(g)\).

For a position outside \(K(g)\), therefore, every active pair has
some \(L_a(z,x)\) with no unit of \(R\). By the
\hyperlink{proof.weighted-triangular-finite}{finite ideal calculation},
it is an integral ideal \(d_aR\) disjoint from \(R^\times\), with
\([R:d_aR]\ge2\). Thus the cap on its additive volume is
\(\min(\operatorname{vol}(R\setminus R^\times),1/2)\).

In the integral gauge take \(j=0,\ p=q=1\). Outside \(K(g)\)
the cap is \(e=\min(\delta_R,1/2)\). The
\hyperlink{proof.weighted-bottom-cap}{coincident-pivot bound}
\eqref{eq:weighted-coincident-pivot-cap} then gives
\(f_0^2\le e^{2s_{\rm f}}\mathcal D\) for the floor-zero majorant.
The modulus of the phase integral is \(v_U\) times the modulus of the
floor-zero upper pairing, so its square is at most \(v_U^2 f_0\).
Apply the shell bound to \(1_{K(g)^c}f_0\) with
\(t'=t+1+n+10^9n^4\). If \(t+10^{10}n^4\le k\), then
\(t'+10^8n^4\le k\) and
\(2^{10^9n^4}e^{t'}\le2^{-n}\delta_R^{t+1}\).
Restoring \(v_U^2M_Z=M(Z)M(K(g))\) yields
\[
 \mathcal B(Z)\le M(Z)M(K(g))
                 \bigl(M(Z)+2^{-n}\delta_R^{t+1}\bigr).
\]
The zero cap also gives this estimate when \(\delta_R=0\).

\subsection{Real correlations and their Haar measures}
\label{sec:trace-real-correlations}

\subsubsection{The real correlation forms for the open term}
\teamanchor{proof.weighted-real-correlation-forms}%
Work at one real place and write \(F_\flat=W^\flat\). For
\(p\in(\mathbf C^\times)^{\varrho+1}\), let \(w_p\) be the Weyl element
which sends \(e_a\) to \(p_a e_a^*\) and \(e_a^*\) to
\(\bar p_a^{-1}e_a\) for \(a<\varrho\).
Let \(\sigma_c\) fix the hyperbolic pairs and act on the plane
of a specified positive unit vector and \(z\) by
\[
 \begin{pmatrix}\bar u&\sqrt{|u|^2-1}\\-\sqrt{|u|^2-1}&-u\end{pmatrix},
 \qquad u=c/\min(1,|c|) .
\]
It is the identity on the other positive coordinates.
For \(\gamma=w_p\sigma\) with \(\sigma\in U(X_0\oplus\mathbf C z)\),
write
\[
 J_F(\gamma)=\int_{G_1} F_\flat(y)F_\flat(\gamma^{-1}y)^*dy .
\]
Use the filling Haar.

\leavevmode\teamanchor{proof.weighted-terminal-correlation-support}%
At either local level, consider a nonzero pair of cut vectors at
\(y\) and \(y'=l w_p^{-1}y\), with \(l\) in the terminal group
\(H_\varrho\). Choose \(u\in U\) with \(uy\) in the cut box.
The second vector makes \(w_p^{-1}y\) near at \(\varrho\),
since \(H_\varrho\subseteq Q_\varrho\). The
\hyperlink{proof.weighted-triangular-reconstruction}{head minor
calculation} bounds the columns \(u e_a^*\), \(a<\varrho\).
Using auxiliary scalar \(1\) and test vectors \(e_a^*\) in
\eqref{eq:weighted-triangular-inverse} bounds \(u^{-1}\), hence
\(y=u^{-1}(uy)\), in a compact matrix box. One gauge works in
a neighbourhood of a finite list of invertible heads, since the finitely
many inverse partial products stay bounded there.
The terminal group commutes with the Weyl factors. The identities
\(w_{\bar p}=w_p^{-1}\) and
\(y=l^{-1}w_{\bar p}^{-1}y'\) give the same bound for \(y'\)
with the conjugate heads. Thus \(l=y'y^{-1}w_p\) is also restricted
to a compact box when the pair is nonzero.
For the real correlation the common compact support gives absolute
convergence. Continuity of the cut vector gives continuity of \(J_F\)
by dominated convergence.

Define
\[
 \begin{aligned}
 c_G&=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}
                   \frac{2\pi^k}{(k-1)!},&
 \Theta&=\pi^{(2\varrho+1)k}
            \frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)},\\
 d_a&=k-1+2(\varrho-a)\quad (a<\varrho),&
 \Xi(p)&=\frac{\sqrt{c_G}}{d}
 (|p_\varrho|^2-1)_+^{(k-1)/2}
 \prod_{a<\varrho}|p_a|^{d_a}\,J_F(w_p\sigma_{p_\varrho}).
 \end{aligned}
\]
The inner product \(J_n(p,q)=\langle\Xi(p),\Xi(q)\rangle_{\rm HS}\),
linear in the second variable, is a continuous positive semidefinite
kernel. At a common terminal entry we may use the same terminal
isometry in both arguments by the
\hyperlink{proof.weighted-real-terminal-gram}{terminal Gram calculation}.

For a rational packet with lower pivots \(p_a\) and terminal pairing
\(t=h(z,\sigma z)\) in the rational frame of norm \(-N\), the input
to this real form is the list
\[
 p'_{va}=s_{va}^2\Phi_v(p_a)\quad(a<\varrho),\qquad
 p'_{v\varrho}=\Phi_v(t)/N .
\]
Indeed the basis change conjugates each Weyl block by
\(\operatorname{diag}(s_{va},s_{va}^{-1})\), with the inverse on the
left, and scales the terminal pairing by \(s_{v\varrho}^2\).
Equivalently the leading minor of order \(j\) is multiplied by
\(\prod_{a<j}s_{va}^2\) under \(\Phi_v\).
The condition \(|\Phi_v(t)|>N\) makes the real terminal modulus larger
than one. These substitutions apply to both members of each pair
at the same \(t\), with the same \(F_\flat\).

For \(i\le\varrho\), let \(G_i\) denote the group fixing the earlier
hyperbolic pairs. At a lower floor \(i<\varrho\), its measure
\(\theta_i\) is the law of \(w_i(c)^{-1}u\), with
\(|c|^{2d_i}dc\) and Lebesgue Haar \(d\eta_i(u)\) on the corresponding
Heisenberg unipotent. At the terminal floor use the law of
\(\sigma_c^{-1}h\) with
\(2\pi^k(|c|^2-1)_+^{k-1}dc/(k-1)!\) and probability Haar on \(H\).
At floor \(n\) use probability Haar on \(H\).
Write \(M_i\) for the ordered convolution of \(\eta_a*\theta_a\) for
\(a<i\), highest floor on the left, and \(\mathcal M=M_{n+1}\).
Take \(\eta_\varrho=\eta_n=\delta_1\).
Also write \(B_i^D(z,z')\) for the average of
\(\langle F_\flat(vz),F_\flat(Dvz')\rangle\) against the convolution
of \(\theta_n,\ldots,\theta_i\), in that order.
For truncated Weyl products \(w_p^{(i)},w_q^{(i)}\) of length \(i\),
put \(D=(w_q^{(i)})^{-1}w_p^{(i)}\). Define
\[
 \begin{split}
 \mathcal I_i(p,q;\omega)=&
 \prod_{a<i}|p_a q_a|^{d_a}
 \int_{x,g}\int_{\sigma,\tau}
 \omega(\sigma\tau^{-1})
 B_{i+1}^{1}(\sigma g,\sigma gx)
 \\[-2pt]
 &\hspace{9mm}\cdot
 \overline{B_{i+1}^{D}\bigl(\tau(w_p^{(i)})^{-1}g,
                           \tau(w_p^{(i)})^{-1}gx\bigr)}
 \,d\theta_i(\sigma)d\theta_i(\tau)\,dM_i(g)d\mathcal M(x).
 \end{split}
\]
The superscript \(1\) means the identity operator.

\paragraph{The real Gram cell and its Haar measure.}
\leavevmode\teamanchor{proof.weighted-real-gram-measure}%
Write \(m=\varrho\), \(n=m+1\), \(W=X_0\simeq\mathbf C^k\)
and \(r=2m+k+1\). Use the Euclidean-orthonormal split basis
in the order \((E,W,\mathbf C z,D)\), with \(E=(e_a)_{a=1}^m\),
\(D=(e_a^*)_{a=1}^m\), and take \(x_0\) to be the designated basis
vector of \(W\). The Hermitian involution \(J\) interchanges \(E,D\),
acts by \(1\) on \(W\) and by \(-1\) on \(z\).
Let \(F=(E,z)\), \(F'=(D,x_0)\), \(p=\operatorname{diag}(0_m,1)\),
and \(p_0=1-p\). The mixed Gram map is \(Z(y)=F^*JyF\).
Write \(D_m(Z)\) for the leading principal minor of order \(m\).
The cofactor formula gives, for invertible \(Z\),
\[
 \mathfrak g(Z)=|\det Z|^2-|D_m(Z)|^2=|\det Z|^2\delta(Z),
 \qquad \delta(Z)=1-| (Z^{-1})_{nn}|^2 .
\]
Thus the open Gram cell \(\Omega_{\rm Gr}=\{\mathfrak g>0\}\) is the
domain on which \(Z\) is invertible and \(\delta>0\). Write
\(\Omega_G=\{y\in G_1:Z(y)\in\Omega_{\rm Gr}\}\).

\paragraph{The section and its stabilizer.}
\teamanchor{proof.weighted-real-gram-section}%
For \(Z\in\Omega_{\rm Gr}\), put
\[
 K_Z=(Z^{-1})^*pZ^{-1},\qquad
 T_Z=-p-\tfrac12 p_0K_Z(1+p),\qquad
 \Lambda=p_0+\sqrt{\delta(Z)}\,p .
\]
The section \(\gamma_Z\) used below sends \(F,F'\) to
\[
 X_Z=(F T_Z+F'\Lambda)Z,\qquad
 X'_Z=\bigl(F(Z^{-1})^*-X_Z T_{Z^*}\bigr)\Lambda^{-1},
\]
and fixes \(W\ominus\mathbf C x_0\) pointwise.
Indeed \(F^*JF=-p,\ (F')^*JF'=p,\ F^*JF'=p_0\).
Consequently \(F^*JX_Z=Z\). The Gram of \(X_ZZ^{-1}\)
has blocks \(- (K_Z)_{11},-(K_Z)_{1n},-(K_Z)_{n1}\)
and \(\delta(Z)-1=-(K_Z)_{nn}\), so \(X_Z^*JX_Z=-p\).
Using \(pT_{Z^*}=-p\) gives \(X_Z^*JX'_Z=p_0\). For the
last block, \(T_{Z^*}+T_{Z^*}^*=-2p-K_{Z^*}+pK_{Z^*}p\)
gives
\[
 (X'_Z)^*JX'_Z=\Lambda^{-1}(p-pK_{Z^*}p)\Lambda^{-1}=p .
\]
The form on the span of \(F,F'\) is nondegenerate, so the
Gram identities give \(\gamma_Z\in G_1\). The displayed formulas
are smooth on \(\Omega_{\rm Gr}\).

The pointwise stabilizer of \(F\) is \(S=U^0H\), with unique
factorization \(u(B,A)h\), where \(H=U(W)\) acts trivially on the
other blocks and
\[
 u(B,A)=
 \begin{pmatrix}
   1&-B^*&0&A-\tfrac12 B^*B\\
   0&1&0&B\\
   0&0&1&0\\
   0&0&0&1
 \end{pmatrix},\qquad
 B\in M_{k,m}(\mathbf C),\quad A^*=-A .
\]
In fact the fixed frame forces the \(D\) and \(z\) rows
to agree with the identity. Pairings of the remaining columns
force the \(W\)-block \(h\) to be unitary, the \(E,W\)-block to
be \(-B^*h\), and the Hermitian part of the \(E,D\)-block to be
\(-B^*B/2\). The free entries of \(u(B,A)\) in the \(E,W\)-block
are \(-B^*\), and those in the \(E,D\)-block are the strictly
upper entries and the imaginary diagonal. At fixed \(B\) the
upper entries differ from those of \(A\) by a translation,
and the imaginary diagonal is the same as in \(A\).
Thus \(du=dB\,dA\) is the prescribed free-entry measure.
The \(U^0\) product adds the two \(B\)'s and adds the two \(A\)'s
with a skew Hermitian shear. Left and right multiplication
therefore preserve \(du\), as does conjugation by \(h\), which
sends \(B\) to \(hB\) and fixes \(A\). This also gives the
bi-invariant product Haar on \(S\).

\paragraph{The normalized frame density.}
Write \(d\omega_G,d\omega_H\) for the Haar densities given at the
identity by independent-entry Lebesgue measure on the skew Hermitian
matrices \(JY,Y\), respectively. The
\hyperlink{proof.weighted-compact-dual-degree}{filling normalization}
gives \(dy=d\omega_G/\operatorname{vol}U(r)\) also in the split
orthonormal basis, since unitary conjugation preserves this density.
By the \hyperlink{proof.compact-unitary-coordinate-volume}{compact
column disintegration}, \(dh=d\omega_H/\operatorname{vol}U(k)\)
pushes forward under \(h\mapsto hx_0\) to probability on the unit
sphere of \(W\), whose area is \(s_k=2\pi^k/(k-1)!\).

On full-rank \(r\times n\) complex matrices \(X\), the map
\(q(X)=X^*JX\) is a submersion onto its image in the space of
Hermitian matrices. In its differential \(X^*J\,dX\) can be
arbitrary. On that Hermitian space use the density \(d\lambda(q)\)
in the independent complex off-diagonal entries and the real
diagonal entries \(q_{ii}/2\). Disintegrating ambient Lebesgue
\(dX\) against this density gives a smooth density \(d\mu\) on the
fibre \(q=-p\). The action of \(G_1\) preserves \(q\) and \(dX\),
since \(|\det y|=1\), and therefore preserves \(d\mu\).

At the base frame \(F\), put \(P=F^*J\,dX\). Then
\(dq=P+P^*\). For \(i<j\), passage from
\((P_{ij},\overline{P_{ji}})\) to the \(ij\) entries of
\((P-P^*)/2\) and \(dq\) has complex determinant \(1\).
On the diagonal the real part of \(P_{ii}\) gives \(dq_{ii}/2\)
and the imaginary part gives the independent skew entry.
Hence \(d\mu\) at \(F\) is Lebesgue on these skew entries together
with all entries of the \(F^\perp\)-block of \(J\,dX\), where
\(F^\perp\) denotes the Euclidean orthogonal complement.
The differential of \(y\mapsto yF\) reads just these entries
in the \(F\)-columns of \(JY\). Its kernel is the remaining
skew Hermitian block on \(F^\perp=(D,W)\).
On the tangent of \(u(B,A)h\) this remaining block is
\(\begin{psmallmatrix}A&-B^*\\ B&Y_H\end{psmallmatrix}\).
Its independent entries have density \(du\,d\omega_H\).

It follows that \(d\omega_G\) disintegrates over the frame orbit
with quotient density \(d\mu\) and right stabilizer density
\(du\,d\omega_H\). In detail, the differential just computed makes
the orbit open in the full-rank fibre and supplies smooth local
lifts \(y_X\) with \(y_XF=X\). Integrating a test on \(y_X S\)
against the raw stabilizer Haar and then \(d\mu(X)\) defines
a left-invariant smooth density. The two tangent densities at the
identity give \(d\omega_G\), fixing its scale. Inversion on \(S\)
preserves its Haar, so the right factor can be written
\((vh)^{-1}\) with density \(\operatorname{vol}U(k)\,dv\,dh\).

\paragraph{The density on the positive-discriminant cell.}
For \(X=yF\), use \(Z=F^*JX\) as part of the ambient coordinates.
It records the \(D\)-rows and the negative of the \(z\)-row.
At fixed \(Z\), right-multiply \(X\) by \(Z^{-1}\).
Write the \(E\)- and \(W\)-blocks of \(XZ^{-1}\) as
\((L,a)\) and \((B,x)\), with \(a\in\mathbf C^m\) and
\(x\in W\) the last columns. The other two blocks are fixed,
and the constraint is
\[
 q'=Z^{-*}q(X)Z^{-1}=
 \begin{pmatrix}
 L+L^*+B^*B & a+B^*x\\
 a^*+x^*B & \|x\|^2-1
 \end{pmatrix}=-K_Z .
\]
Returning to \(X\) has ambient Jacobian \(|\det Z|^{2(m+k)}\)
on the \(m+k\) free complex rows. The congruence \(q=Z^*q'Z\)
has Jacobian \(|\det Z|^{2n}\). Its unitary factors preserve
Hermitian volume, while the singular values \(s_i\) give \(s_i^2\)
on each real diagonal and \((s_is_j)^2\) on each complex off-diagonal.
Both changes fix \(Z\), so their ratio is also the Jacobian in
the joint coordinates with \(dZ\).
In the upper-left block the change from \(L\) to its skew part
\(A=(L-L^*)/2\) and \(L+L^*\) has the same determinant as
at \(F\). The off-block \(a\) is translated by \(B^*x\).
For the last real coordinate use \(q'_{nn}/2=(\|x\|^2-1)/2\).
Polar integration at \(\|x\|^2=\delta(Z)>0\) leaves
\(\delta(Z)^{k-1}d\sigma(\xi)\), where \(x=\sqrt{\delta(Z)}\,\xi\)
and \(d\sigma\) is unit sphere area. Therefore the frame density
in these coordinates is
\[
 d\mu(X)=|\det Z|^{2(k-1)}\delta(Z)^{k-1}\,
         dZ\,dB\,dA\,d\sigma(\xi)
       =\mathfrak g(Z)^{k-1}\,dZ\,du\,d\sigma(\xi).
\]
All coordinates of \(X\) are recovered since
\[
 L=-\tfrac12\bigl((K_Z)_{11}+B^*B\bigr)+A,\qquad
 a=-(K_Z)_{1n}-B^*x.
\]
For a lift \(k_\xi\in H\) of the column \(\xi=k_\xi x_0\),
the frame \(u(B,A)k_\xi\gamma_ZF\) has exactly these blocks.
Thus the coordinates cover the whole positive-discriminant
part of the fibre. Two lifts differ by right multiplication by
\(H_0=U(W\ominus\mathbf C x_0)\), which commutes with \(\gamma_Z\).
For \(y=u k_\xi\gamma_Z s^{-1}\), the simultaneous change
\((k_\xi,s)\mapsto(k_\xi\ell,s\ell)\), \(\ell\in H_0\),
is precisely the redundancy: the frame determines \(Z,u,\xi\),
and for a fixed lift the right factor is unique.

The two disintegrations, with sphere probability supplied by
probability Haar \(dk_0\) on the left \(H\), now give
\[
\begin{aligned}
 \int_{\Omega_G} f(y)\,dy
   &=\int_H \mathcal I(k_0)\,dk_0,\\
 \mathcal I(k_0)
   &=\int_{\Omega_{\rm Gr}} c_G\,\mathfrak g(Z)^{k-1}
       \int_H\int_{U^0}\int_{U^0}
       f\bigl(u k_0\gamma_Z(vh)^{-1}\bigr)\,du\,dv\,dh\,dZ,\\
 c_G&=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}
                  \frac{2\pi^k}{(k-1)!}.
\end{aligned}
\]
Right invariance on \(S\) makes the right-factor integral independent
of the lift. Tonelli permits the extended integrals for nonnegative
Borel \(f\). The probability average bounds
\(\inf_{k_0\in H}\mathcal I(k_0)\) by \(\int_{G_1} f\,dy\), with
the single compact variable \(k_0\) outside the Gram and stabilizer
integrals as used in the
\hyperlink{proof.weighted-real-cell-contraction}{real cell contraction}.

\paragraph{The ordered Haar measure and its quotient.}
\leavevmode\teamanchor{proof.weighted-ordered-haar}%
Write \(V_i\) for the space after removing the preceding Witt
pairs and \(G_i^{\rm fl}=U(V_i)\), so \(G_0^{\rm fl}=G_1\)
in the filling notation. Write \(d\omega_i\) for the Haar
density whose value at the identity is independent-entry
Lebesgue measure on the skew Hermitian matrix \(J_iX\),
\(X\in\mathfrak u(V_i)\). The split frame has
\(J_i^2=1\). The Cayley chart used in the
\hyperlink{proof.weighted-compact-dual-degree}{filling measure}
identifies \(dy=d\omega_0/\operatorname{vol}U(r)\).
At the final compact group \(H=U(X_0)\), the prescribed
probability Haar is \(d\omega_n/\operatorname{vol}U(k)\).
These densities are both left and right invariant. For example,
the conjugation action on the Lie algebra has absolute real
determinant one since its complexification is conjugation
on the full matrix algebra.

At a Witt floor write the fixed frame vector as \(e\), its
opposite as \(f\), with \(h(e,f)=1\), and identify
\(V_i=\mathbf C e\oplus V_{i+1}\oplus\mathbf C f\).
The stabilizer \(S_i\) of \(e\) in \(G_i^{\rm fl}\) is
\(G_{i+1}^{\rm fl}N_i\), where \(N_i\) is the Heisenberg group
of that floor. Indeed \(g\in S_i\) has \(f\)-coefficient one
in \(gf\), and \(h(gf,gf)=0\) gives
\[
 gf=f+a+(it-h(a,a)/2)e
 \qquad(a\in V_{i+1},\ t\in\mathbf R).
\]
There is exactly one \(n(a,t)\in N_i\) with this value at \(f\).
Then \(n(a,t)^{-1}g\) fixes the pair. The compact or indefinite
unitary action of \(G_{i+1}^{\rm fl}\) on \(a\) preserves
Lebesgue measure and fixes \(t\). The group law in \(N_i\)
is translation in \(a\) and translation plus a linear shear
in \(t\). Thus \(d\omega_{i+1}*d\eta_i\) is bi-invariant
Haar on \(S_i\).

The orbit map \(g\mapsto g^{-1}e\) identifies \(S_i\backslash
G_i^{\rm fl}\) with the nonzero isotropic quadric. Use the
invariant measure on this quadric obtained by disintegrating
complex Lebesgue measure against \(d(h(v,v)/2)\). This is the
real place's skew coordinate \(\beta=(i/2)h(v,v)\), with
Lebesgue measure on \(\operatorname{Im}\beta\).
In the chart \(v=c(f+a+(u+it)e)\), \(c\ne0\), one has
\(h(v,v)/2=|c|^2(u+h(a,a)/2)\). The ambient Jacobian is
\(|c|^{2d_i+2}\), since \(d_i=\dim_{\mathbf C}V_{i+1}\).
Dividing by \(|c|^2\) gives
\(|c|^{2d_i}dc\,da\,dt\) on the quadric. The omitted
complex hyperplane has real dimension smaller than the smooth
quadric and hence has zero quadric measure. For
\(g=w_i(c)^{-1}n(a,t)\) its orbit value is
\(c n(a,t)^{-1}f\). Inversion in these Heisenberg coordinates
sends \((a,t)\) to \((-a,-t)\), which preserves the density.
Thus this invariant quadric measure is exactly the image
of the specified \(\theta_i\). At the point \(e\), use the
chart with \(e,f\) exchanged. Its quadric density at
\(c=1,a=t=0\) is one.

Integrating over the stabilizer on the left and this quotient
on the right gives a Haar measure. For right invariance, a
right translation takes the quotient to itself by its
unitary action and changes a chosen lift by left
multiplication in \(S_i\). The inner integral is unchanged
by right translation within \(S_i\). The measure has a
smooth positive local density, by a smooth local section.
To determine that density at the identity, put \(Y=J_iX\).
The differential of the orbit map there is \(-J_iYe\).
The complex entries in the \(e\)-column of \(Y\) and the
imaginary diagonal entry give the quotient coordinates
\((c,a,t)\) at \(e\) with absolute real determinant one.
Indeed \(J_i\) interchanges \(e,f\) and is unitary on
\(V_{i+1}\), and the \(e\)-diagonal is sent to the imaginary
\(f\)-coordinate. The kernel has this column zero.
Its remaining independent entries are exactly those of
the middle skew Hermitian block, the column coupling the
middle block to \(f\), and the imaginary \(f\)-diagonal.
These give the stabilizer density
\(d\omega_{i+1}*d\eta_i\), with absolute determinant one.
The infinitesimal action of \(n(a,t)\) on \(f\) is
\(a+it e\), so its last column in \(Y\) reads
\(J_{i+1}a+it f\). Hence
\[
                  d\omega_{i+1}*d\eta_i*d\theta_i=d\omega_i
                  \qquad(i<\varrho).
\]

At the terminal floor use \(V_\varrho=X_0\oplus\mathbf C z\),
\(h(z,z)=-1\) and the stabilizer of \(z\) is \(H\).
On \(h(a+cz,a+cz)=-1\), disintegration against \(d(h/2)\)
and ordinary polar integration in \(a\in\mathbf C^k\)
give the density
\(2\pi^k(|c|^2-1)_+^{k-1}dc/(k-1)!\) and the uniform
sphere probability in \(a\) of squared length \(|c|^2-1\).
That sphere probability is the image of the right compact
factor of \(\theta_\varrho\). The terminal boost sends \(z\)
to a vector with \(z\)-coordinate \(-c\) and first component
of squared length \(|c|^2-1\). The change \(c\mapsto-c\)
preserves the density, so this is precisely the orbit law. Near \(z\), write
\(c=e^{i\phi}\sqrt{1+\|a\|^2}\). The ambient polar
factor \(|c|\,d|c|\,d\phi\) in the last coordinate
becomes \(d(h/2)\,d\phi\) in absolute density, giving
\(da\,d\phi\) on the hyperboloid. The differential
\(-J_\varrho Yz\) identifies these coordinates at \(z\)
with the off-diagonal \(z\)-column and the imaginary
\(z\)-diagonal with absolute determinant one. The remaining
middle entries are the stabilizer density \(d\omega_n\).
This gives \(d\omega_n*d\theta_\varrho=d\omega_\varrho\) with the
probability compact factors. Iterating the two floor formulas yields
\[
 \mathcal M=\frac{d\omega_0}{\operatorname{vol}U(k)}
     =\lambda_0\,dy,\qquad
 \lambda_0=\frac{\operatorname{vol}U(r)}{\operatorname{vol}U(k)}>0,
 \qquad
 \lambda_0\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}\le1.
\]

For the quotient formula, each later floor group fixes the
preceding pair and conjugates \(n(a,t)\) by a unitary change
of \(a\) with \(t\) fixed. Therefore \(\eta_i\) commutes
under convolution with the measures supported in the later
floor groups. Moving these factors to the left in increasing
order gives
\[
 \mathcal M=(\eta_0*\cdots *\eta_{\varrho-1})*
                            (\theta_n*\cdots *\theta_0).
\]
The first factor is Haar on \(U\). Successively fixing
the opposite Witt vectors writes each \(u\in U\) uniquely
in these ordered factors, with each later group acting on the
preceding Heisenberg group by the same measure preserving
conjugation. To fix the scale, the prescribed free entries
are in the row of \(e_i\), in the columns of the middle block
and the later Witt pairs, together with the imaginary part in
the column of \(f_i\). At the identity the \(i\)-th
Heisenberg factor gives the row \(-a^*J_{i+1}\) in those
complex entries and \(t\) in the real entry, with all other
free rows zero. The real determinant has absolute value one,
so the first factor is \(du\). Put \(\Theta_0=\theta_n*\cdots *\theta_0\).
The same Haar \(du\) occurs in \(\mathcal M=du*\Theta_0=\lambda_0\,dy\)
and \(dy=du\,d\dot y\). By \eqref{eq:weighted-ordered-quotient}, the
pushforward of \(\Theta_0\) to \(U\backslash G_1\) is \(\lambda_0\,d\dot y\).

Set
\[
 a_H=\operatorname{vol}U(k)/\operatorname{vol}U(r),\qquad
 J_i(p,q)=\frac{a_H}{(\lambda_0d)^2}\mathcal I_i(p,q;1).
\]

\paragraph{Common-entry descent.}
\leavevmode\teamanchor{proof.weighted-real-common-entry}%
For \(i<\varrho\), use either the real form above or the finite form
of Section~\ref{sec:trace-open-packets}, each with its own pairings
and ordered measures.
Use the local additive modulus \(\operatorname{md}(c)\), which equals
\(|c|^2\) over \(\mathbf C\). At \(i=\varrho\) use the real level here.
Let \(G_i^{\rm fl}=U(V_i)\) fix the first \(i\) hyperbolic pairs and
let \(f_i\) be the next vector, \(e_i\) for \(i<\varrho\) and \(z\)
at \(i=\varrho\). Its stabilizer in \(G_i^{\rm fl}\) is
\(S_i=G_i^{\rm fl}\cap Q_{i+1}\).
Let \(D=w_q^{-1}w_p\), with both Weyl products truncated at \(i\).
These products and \(D\) commute with \(G_i^{\rm fl}\).
The \hyperlink{proof.weighted-upper-averages}{upper-average calculation}
gives simultaneous left \(S_i\)-invariance of both
\(B_{i+1}^{1}\) and \(B_{i+1}^{D}\).

By the \hyperlink{proof.weighted-shell-floor-mass}{invariant quadric pushforward},
a left \(S_i\)-invariant observable descends to the quadric through
\(\tau\mapsto\tau^{-1}f_i\). Right translation by \(s\in G_i^{\rm fl}\)
acts there by \(s^{-1}\) and preserves the integral.
The entry \(Z_i(v)=h(f_i,v f_i)\) is invariant under both left
and right multiplication by \(S_i\), since \(S_i\) fixes \(f_i\).
Write the ordered disintegration
\[
 d\theta_i
   =\bigl(c\mapsto v_i(c)^{-1}\bigr)_*
         \bigl(\rho_i(c)\,dc\bigr)*d\zeta_i .
\]
For \(i<\varrho\), \(v_i(c)\) is the Weyl element on the next
pair with entry \(c\), \(\zeta_i=\eta_i\) is its Heisenberg
measure, and \(\rho_i(c)=\operatorname{md}(c)^{d_i}\) with
\(d_i=k-1+2(\varrho-i)\). At \(i=\varrho\), \(v_i(c)\) is
the terminal boost and \(\zeta_i=\theta_n\) is probability Haar
on \(H=U(X_0)\). The density from the skew-coordinate polar
calculation in the ordered Haar comparison is
\[
 \rho_\varrho(c)
   =\frac{2\pi^k}{(k-1)!}(|c|^2-1)_+^{k-1}.
\]
The skew base measure is \(d(\beta/2)\) for the Hermitian level
\(\beta=h(v,v)\). On the support
of \(\rho_i\) we have \(Z_i(v_i(c))=c\) almost everywhere.
In both cases \(\zeta_i\) is carried by \(S_i\).

Put \(\omega(v)=\omega_0(Z_i(v))\), with the local character
\(\omega_0(c)=\operatorname{wave}(\xi c)\) on \(\mathbf C\) or
\(\omega_0(c)=\psi_T(\xi c)\) at the finite product.
For fixed \(x,y,\sigma\), the \(\tau\)-integrand of
\(\mathcal I_i(p,q;\omega)\) is left \(S_i\)-invariant by right
invariance of \(Z_i\) and simultaneous left invariance of the mixed pairing.
Use the orbit change above
to replace \(\tau\) by \(\tau_0\sigma\) inside the integral
and then put \(\tau_0=v_i(c)^{-1}u\), \(u\in S_i\), using the
displayed disintegration. The phase argument becomes
\(\sigma\tau^{-1}=u^{-1}v_i(c)\), hence its entry is \(c\).
Put \(y'=u\sigma y\). The first pairing is unchanged when
\(\sigma y,\sigma yx\) are replaced by \(y',y'x\).
Since both \(u\) and \(\sigma\) lie in \(G_i^{\rm fl}\),
\[
 \tau w_p^{-1}y
    =v_i(c)^{-1}u\sigma w_p^{-1}y
    =(w_pv_i(c))^{-1}y' .
\]
The same change gives \((w_pv_i(c))^{-1}y'x\) in the
other argument. The phase is \(\omega_0(c)\).
The new measure of \(y'\) is precisely
\(d(\zeta_i*\theta_i*M_i)\).

Apply the change first to the product of the absolute values
of the two pairings, using nonnegative integrals. Its initial
integral against \(\mathcal M\), \(M_i\) and the two copies of \(\theta_i\)
is the integral of the absolute majorant \(\mathcal F_i^+\).
The \hyperlink{proof.weighted-real-shell-adapter}{real shell estimate}
at \(t_1=1\) and the
\hyperlink{proof.weighted-finite-denominator-shells}{finite shell estimate}
with unit gain give convergence at the respective levels. Thus Fubini
applies with the complex phase. Below the terminal floor the new
measure is \(M_{i+1}=\eta_i*\theta_i*M_i\).
Appending the same \(c\) to the two heads changes the Weyl
products to \(w_pv_i(c),w_qv_i(c)\), keeps the ratio \(D\),
and multiplies the head density by \(\rho_i(c)\).
Write \(p\oplus c\) for replacing the entry at \(i\) by \(c\),
with the suffix ignored at level \(i+1\). For a lower floor and
each unit \(c\), the shell bound at \(i+1\le\varrho\)
justifies expanding the two upper pairings into their successive
averages. The inner integral is the next-floor form at weight one.
In the measures of either level this gives
\[
 \mathcal I_i(p,q;\omega_0\circ Z_i)
    =\int\omega_0(c)\mathcal I_{i+1}(p\oplus c,q\oplus c;1)\,dc
       \qquad (i<\varrho).
\]
After normalization at the real level the identity is
\begin{equation}\label{eq:weighted-real-common-entry}
 \int_{\mathbb C}J_{i+1}(p\oplus c,q\oplus c)
           \operatorname{wave}(\xi c)\,dc
 =\frac{a_H}{(\lambda_0 d)^2}
        \mathcal I_i(p,q;\operatorname{wave}(\xi Z_i)).
\end{equation}
In a lower head we can substitute the unit \(1\) at the null set
where \(c\) has a zero component, evaluating the phase at the given \(c\).

\paragraph{The terminal Gram identity.}
\leavevmode\teamanchor{proof.shared-terminal-gram}%
Over either local coefficient algebra let \(G_*\) be the terminal
group and \(H\) the stabilizer of \(z\) in \(G_*\). Use right Haar
\(d\nu=dh*d\theta\) on \(G_*\) and bi-invariant Haar \(d\mu=d\nu*dM\)
on the ambient group. Here \(\theta\) is the terminal floor measure
and \(M\) the preceding stack. Write \(t(l)=h(z,l^{-1}z)\),
\(Z_\varrho(v)=h(z,vz)\), and use the local head factors \(\kappa_p\).
For the cut vector \(F_*\), put
\[
 \mathcal C_p(l)=\kappa_p\int F_*(y)F_*(lw_p^{-1}y)^*\,d\mu(y).
\]
For a bounded measurable multiplier \(\omega\) on the terminal Gram coordinate,
\begin{equation}\label{eq:shared-terminal-gram}
 \int_{G_*}\omega(t(l))\langle\mathcal C_p(l),\mathcal C_q(l)\rangle_{\rm HS}
       \,d\nu(l)=\mathcal I_\varrho(p,q;\omega\circ Z_\varrho).
\end{equation}
The \hyperlink{proof.weighted-terminal-correlation-support}{compact
support of the correlations} permits Fubini in \(l,y_1,y_2\).
Expand the Gram pairing, put \(y_2=y_1x\) by left Haar, and disintegrate
\(y_1=h_1\sigma y\). Right Haar in \(l\) and the terminal disintegration
then give \(l=h_2\tau(h_1\sigma)^{-1}\).
Since \(h_1,h_2\) fix \(z\), \(t(l)=Z_\varrho(\sigma\tau^{-1})\).
The heads commute with \(G_*\), so the two tensor pairings become
\[
 \langle F_*(h_1\sigma y),F_*(h_1\sigma yx)\rangle,\qquad
 \langle F_*(h_2\tau w_p^{-1}y),
         F_*(D h_2\tau w_p^{-1}yx)\rangle,
 \quad D=w_q^{-1}w_p .
\]
Conjugate the second pairing and integrate in \(h_1,h_2\) to obtain the
two upper averages. The factor \(\kappa_p\kappa_q\) and the two
\(\theta\)-integrals give the terminal form.

\paragraph{The real terminal Gram.}
\leavevmode\teamanchor{proof.weighted-real-terminal-gram}%
In the ordered real Haar, \(d\mu=\lambda_0\,dy\) and
\(d\nu=dh*d\theta_\varrho\) with \(dh\) of mass one.
For \(|c|>1\), the positive component of \(l^{-1}z\) over \(t(l)=c\)
has squared length \(|c|^2-1\). Sphere transitivity and the
stabilizer of \(z\) give \(l^{-1}\in H\sigma_c H\).
Changing variables in \(J_F\) gives
\(J_F(a\gamma b)=\pi_H(a)J_F(\gamma)\pi_H(b^{-1})^*\)
for \(a,b\in H\). The heads commute with \(H\), so the same unitary
action on both tensors preserves their Gram pairing throughout the
double orbit.
At \(l=\sigma_c^{-1}\) we have
\(\mathcal C_p(l)=\lambda_0\kappa_p J_F(w_p\sigma_c)\), with
\(\kappa_p=\prod_{a<\varrho}|p_a|^{d_a}\).
The terminal density is \(s_k(|c|^2-1)_+^{k-1}\,dc\), where
\(s_k=2\pi^k/(k-1)!\). As \(a_Hs_k=c_G\), multiplying
\eqref{eq:shared-terminal-gram} by \(a_H/(\lambda_0d)^2\)
gives the \(\Xi\)-pairing and proves
\eqref{eq:weighted-real-common-entry} at \(i=\varrho\).
The density and the top vectors vanish on \(|c|\le1\) since \(k>1\).

\leavevmode\teamanchor{proof.weighted-real-shell-adapter}%
Put \(\rho=R=b^{6n+2}\) and \(L=L_1\ge\rho\). The real level
has \(g=1\), with \(k-1\) orthonormal coordinates and exponent
\(s_0=k-3n-2\). Use the ordered measure comparison above,
\(dM=\lambda_0\,dy\) and \(dM_0^+=\lambda_0\,d\dot y\) on
left \(U\)-invariant integrands, with \(a_H\lambda_0\le1\).
For the first vector use \(F_\flat\). For the second take a
Bessel vector \(W'\) with the same character, supported near
floor \(j\), with squared quotient norm at most \(\epsilon_1^2d\).
The pointwise inner-product inequality gives
\[
 \mathcal N(F_\flat,F_\flat)\le(\lambda_0d)^2,\qquad
 \mathcal N(F_\flat,W')\le \epsilon_1^2(\lambda_0d)^2,
\]
since the squared quotient norm of \(F_\flat\) is at most \(d\).
Thus the factor \(N_0=\epsilon_1(\lambda_0d)^2\) becomes
\(a_H\epsilon_1\) after multiplication by the form constant.

Since \(\operatorname{wave}(\xi z)=\exp(2\mathrm i\operatorname{Im}(\xi z))\),
the \hyperlink{proof.weighted-one-floor-plancherel}{one-floor estimates}
give the squared factor \((\pi^2/|\xi|^2)^{k-1}\) for the
inserted diagonal frequency and, when \(j=i+1\le\varrho\),
for the Heisenberg frequency \(\xi=p_i^{-1}-q_i^{-1}\).
The floor-modulus product is one at \(g=1\).

Fix \(t_1\ge1\) and \(0\le f\le\mathcal F_j^+\). When \(t_1>1\)
assume in addition \(f^2\le((\pi\rho^{24})^k/t_1^{s_0})^2\mathcal D\).
Put \(T_i=t_1L^{11ni}\) and let \(B_i\) be the positions where
every entry of \(x-I\) has absolute value at most \(T_{i+1}^{99n}\).
The sets \(B_i\) increase to the whole position set. In the annulus
\(A_i=B_i\setminus B_{i-1}\), with \(B_{-1}=\varnothing\),
the restricted integral uses a second gauge of base \(T_{i+1}^{99n}\)
and constant \(T_{i+1}^{198n}\).
\leavevmode\teamanchor{proof.weighted-triangular-real}%
Here \(A=\mathbf C\), \(g=1\), and the cut box is the operator-norm
ball of radius \(R\). In the head gauge of base \(L\ge R\), scalar
size \(i\) means \(|c|\le L^i\). For \(i\ge1\), an entry of \(x-I\)
on \(A_i\) exceeds \(T_i^{99n}\) in modulus. The reconstruction gauge
has base \(T_i\). When \(j>0\), the head scaling holds because
\(L^{10n}\le T_i\). At an active pair both values of the cut vector
are nonzero, so the two \(U\)-translates into the cut box exist.
Their difference has size two. The required Weyl translates are
near by the active-pair condition.

If each \(L_a(z,x)\), \(j\le a<\varrho\), had area greater than
\(\pi/T_i^2\), then in each there would be \(c_a\) outside the open
disk of radius \(1/T_i\). This is a nonzero complex number, with
\(|c_a^{-1}|\le T_i\). The
\hyperlink{proof.weighted-triangular-reconstruction}{reconstruction}
would give \(|(x-I)_{bc}|\le T_i^{99n}\) at every entry, contradicting
the annulus condition. The same implication rules out an active pair
on that annulus when \(j=\varrho\).

On \(A_i\) with \(i\ge1\), we can therefore use \(\pi/T_i^2\)
in the capped estimate. On \(A_0\), use the assumed bound on \(f^2\)
when \(t_1>1\) and the bound with cap one when \(t_1=1\).

The cut gauge \(\Gamma_\rho\) supplies the current floor mass.
Its size-seven fibre and the \(k-1\) size-eleven coordinates give
\[
 V\le \rho^{2574n}(\pi\rho^{22})^{k-1}
   \le\rho^{2574n+24(k-1)}.
\]
The constant of the cut gauge is \(\rho^2\), and
\(\rho\ge4\) gives the last inequality. With cap
\(\pi/T_i^2\) the pointwise factor from
\eqref{eq:weighted-capped-position} is bounded by
\(\pi^{s_0/2}T_i^{-s_0}\rho^{2574n+24(k-1)}\).
All three cases therefore allow
\(E_i=(\pi\rho^{24})^k\rho^{9999n}T_i^{-s_0}\).
In the restricted integral the head constant is \(L^2\), and
\(T_{i+1}^{198n\cdot50000n^2}
=T_i^{9900000n^3}L^{108900000n^4}\).
The normalized bound on \(A_i\) is thus
\[
 \Theta\epsilon_1\rho^{24k+9999n}
 L^{108900000n^4+3000000n^3+2}
 T_i^{9900000n^3-s_0},
 \qquad\Theta=a_H\pi^{(2\varrho+1)k}.
\]
The power of \(\pi\) uses \(k+2(k-1)\varrho\le(2\varrho+1)k\).
The compact sphere volume factors give
\(\Theta\le\prod_{l=k}^{r-1}l!\), since \(2\varrho+1=r-k\)
and \(\sum_{l=k}^{r-1}(l+1)\ge (r-k)k\).
As \(s_0>10^9n^3\), summing the last power of \(T_i\)
costs at most \(2t_1^{9900000n^3-s_0}\).
Use \(\rho\le L\), \(L\ge2\), and
\(108900000n^4+3000000n^3+9999n+3\le10^9n^4\).
This gives the bound, including convergence at \(t_1=1\),%

\begin{equation}\label{eq:weighted-real-shell-integral}
 \frac{a_H}{(\lambda_0d)^2}\kappa_j\int f\,dM
 \le \Theta L_1^{10^9n^4}R^{24k}t_1^{9900000n^3-s_0}\epsilon_1 .
\end{equation}

Let \(\ell_K(u)=u^K\min(1,u)^6\), and put
\[
 H_j(p)=\prod_{a<j}\ell_{n^6}(|p_0\cdots p_a|^{-1}),\qquad
 \mathfrak b(\xi)=\Theta b^{2000n^9}\ell_{k-n^7}(|\xi|^{-1}).
\]
Here \(\xi\ne0\). In the chosen real data \(n\ge10^8\),
\(k\ge n^7\), and \(s_0>10^9n^3\).
Take \(t_1=\max(1,\rho^{24}|\xi|)\) and \(\epsilon_1=1\).
For \(t_1>1\), \((\pi/|\xi|)^{k-1}\le
(\pi\rho^{24})^k/t_1^{s_0}\), since \(k-1\ge s_0\).
If there is no active pair anywhere, the absolute majorant
vanishes, so the desired bound holds. Otherwise an active pair
passes both near-frame tests, and each direct partial product is a
leading minor in the
\hyperlink{proof.weighted-triangular-reconstruction}{head calculation}
and has modulus at most
\(R_*=\rho^{9n}\). The common head radius is the maximum
of \(\rho\) and the inverse moduli of the partial products.
For \(0<a\le R_*\), \(R_*^{n^6+6}\ell_{n^6}(1/a)\)
dominates both \(1\) and \(a^{-n^6}\). Applying this to each
partial product gives
\[
 L^{10^9n^4}\le L^{n^6}
   \le R_*^{(n^6+6)(2j+1)}H_j(p)H_j(q).
\]
Now \(s_0-9900000n^3\ge k-n^7+6\) and
\(\rho^{24}/t_1\le|\xi|^{-1}\), \(t_1^{-1}\le\min(1,|\xi|^{-1})\).
Therefore \(\rho^{24k}t_1^{9900000n^3-s_0}\) is at most
\(\rho^{24n^7}\ell_{k-n^7}(|\xi|^{-1})\).
With \(\rho=b^{6n+2}\), the resulting power is bounded by
\(b^{2000n^9}\). This proves \(\mathfrak b(\xi)H_j(p)H_j(q)\)
for the inserted integral at floor \(j\) and for the
unequal-head test at \(j=i+1\le\varrho\).

At the empty head write
\(Q_{A,B}(x)=\int_{U\backslash G_1}
\langle A(y),B(yx)\rangle\,d\dot y\), and
\(E_\flat=F_\flat-W\) for the full vector \(W\).
Both upper averages give \(\lambda_0\), and the position
measure supplies a third factor. Hence
\[
 J_0=\frac{a_H\lambda_0}{d^2}
         \int |Q_{F_\flat,F_\flat}(x)|^2\,dx .
\]
For a compactly supported scalar test \(h\), the Schur estimate
of \(W\) yields
\[
 \left|\int h(x)Q_{F_\flat,W}(x)\,dx\right|
 \le \|F_\flat\|_{L^2(d\dot y)}(d/\delta)^{1/2}\|h\|_{L^2(dx)}
 \le d\delta^{-1/2}\|h\|_{L^2(dx)},
\]
where \(\delta=\deg_v\). Fubini on this support follows by
Cauchy--Schwarz in the quotient and right invariance. Thus
\(L^2\) duality, together with \(a_H\lambda_0\le1\), bounds
the normalized integral of \(|Q_{F_\flat,W}|^2\)
by \(1/\delta\). The inequality
\[
 |Q_{F_\flat,F_\flat}|^2
 \le |Q_{F_\flat,W}|^2+
        2|Q_{F_\flat,F_\flat}Q_{F_\flat,E_\flat}|
\]
leaves the mixed absolute majorant. The difference \(E_\flat\)
is bounded and has the same Bessel character. At floor zero
every point is near, by translating to the identity in the box.
In \eqref{eq:weighted-real-shell-integral} take \(L_1=R\),
\(t_1=1\) and \(\epsilon_1=b^{-5r^2}\) from the squared cut norm.
The mixed contribution is at most
\(2\Theta R^{10^9n^4+24k}b^{-5r^2}\).
Using \eqref{eq:weighted-weyl-degree-bounds} and the bound on
\(\Theta\), the factorials of indices \(k\) through \(r-1\) cancel.
Since \(w(v)\le b^2\) and \(m\le r\), we get \(\delta\Theta\le b^{4r^2}\).
In the actual parameters \(10^9n^4<nk\),
\((6n+2)(n+24)<7n^2\), and \(7n^2k+11\le r^2\).
As \(b\ge2\), the mixed term is at most \(b^{-10}/\delta\).
This proves \(J_0\le(1+b^{-10})/\deg_v\) for the same forms
whose highest member is the normalized top Gram.

\subsection{Finite packets and the open orbital sum}
\label{sec:trace-open-packets}

\subsubsection{Rational open orbits and their finite packets}

\paragraph{The finite orbital tensors and their terminal fibres.}
\leavevmode\teamanchor{proof.weighted-open-packets}%
\teamanchor{proof.weighted-finite-packet-fibre}%
For a finite conjugation-stable set \(T\), write
\(A_T=\prod_{w\in T}E_w\), \(R_T=\prod_{w\in T}\mathcal O_w\),
and \(z\) for the marked vector in the filling lattice basis.
Use \(h(v,w)=v^*Jw\), so \(h(z,z)=-N\).
Take \(K_0=K(g)_T\),
\(K=K(1)_T\), and \(K_0\subseteq Z\subseteq K\).
Use the \hyperlink{proof.weighted-finite-denominator-shells}{finite
coset vector} \(W=W_Z\) on \(Q=K_0\backslash Z\), with the same
counting measure and the self-dual additive Haar of \(R_T\)-mass one.
In particular \(W\) is right \(K_0\)-invariant, and
\(W(y)\ne0\) implies \(Uy\cap K\ne\varnothing\).

Let \(G\) be the isometry group over \(A_T\), let \(G_i\subset G\)
fix the first \(i\) hyperbolic pairs for \(0\le i\le\varrho\), and
let \(H\subset G_\varrho\) fix \(z\).
Put \(t(l)=h(z,l^{-1}z)\), \(e(l)=l^{-1}z\) on \(G_\varrho\).
The terminal floor measure \(\theta_\varrho\) pushes forward by
\(e\) to the norm-\(-N\) quadric measure \(\delta\).
Let \(dh\) be right Haar on \(H\) with \(H\cap K\) of mass one.
The terminal group measure and the full group measure are
\[
 \nu_T=dh*\theta_\varrho,\qquad
 \mu=\nu_T*M_\varrho,\qquad
 M_i=(\eta_{i-1}*\theta_{i-1})*\cdots*(\eta_0*\theta_0),
 \quad M_0=\delta_1 .
\]
Here \(\eta_i\) is the Heisenberg measure and \(\theta_i\)
the next-vector floor measure. Two elements \(l,l'\) over \(e\)
differ by a left factor of \(H\).
For a nonnegative test \(F\), the fibre integral
\(\int_H F(hl)\,dh\) is independent of \(l\) by right invariance.
Right multiplication of \(l\) by \(s\in G_\varrho\) acts by
\(s^{-1}\) on \(e\), preserving \(\delta\). This proves the right
invariance of \(\nu_T\). For compact \(C\subset G_\varrho\), any
nonempty fibre in \(C\) has Haar mass at most
\(\operatorname{vol}_H(H\cap CC^{-1})\), and its image lies
in the compact set \(e(C)\). The quadric measure is locally finite
there by the regular norm chart. Hence \(\nu_T(C)<\infty\).

At each lower floor, the stabilizer of the next isotropic vector
in \(G_i\) is generated by the Heisenberg group at \(i\)
and \(G_{i+1}\). The latter preserves horizontal volume by its
isometry action and fixes the skew centre. Its right Haar followed
by \(\eta_i\) is therefore right invariant on this stabilizer.
Integrating that Haar along \(\theta_i\) gives right Haar on \(G_i\)
by the invariant quadric pushforward. Compact sets project to
compact sets of regular orbit points. The same fibre bound as
above gives local finiteness, and an open set meeting the group
has positive measure by the local quadric chart.
The full group is unimodular. Indeed its adjoint action preserves
the trace pairing \(\operatorname{tr}(XY)\) on its skew-adjoint
Lie algebra over the local fixed field. This pairing is
nondegenerate, as extension to a splitting field gives the trace
pairing on all matrices. Thus the absolute adjoint determinant
is one, also in a split pair. The left translate of a right
invariant volume has this same density, so \(\mu\) is left Haar
as well.

For heads \(p\) with entries in \(A_T^\times\), let \(w_p\) use the
first \(\varrho\) entries, set \(d_i=k-1+2(\varrho-i)\) for
\(i<\varrho\), and put
\[
 \kappa_p=\prod_{i<\varrho}\operatorname{md}_T(p_i)^{d_i/2},
 \qquad
 C_p(l)_{ab}=\kappa_p\int_G W_a(y)
             \overline{W_b(lw_p^{-1}y)}\,d\mu(y).
\]
For this tensor use the
\hyperlink{proof.weighted-terminal-correlation-support}{common
cut support bound} in the finite frame, with \(K\) as the box.
The conjugation-stable finite gauge controls both components of
each split pair in the conjugate head.

The integrand for \(\langle C_p(l),C_q(l)\rangle\) is bounded and has
common compact support in \(l,y_1,y_2\) for nearby \(p,q\). For \(p'\) near \(p\)
the head modulus is unchanged.
For \(s\in G_\varrho\) sufficiently near \(1\),
\(y^{-1}w_p s w_{p'}^{-1}y\in K_0\) throughout the compact set
just obtained. This follows from continuity and compactness, since
\(K_0\) is open. The right \(K_0\)-invariance of \(W\) now gives
\(C_{p'}(ls)=C_p(l)\) for every \(l\in G_\varrho\). Outside that
compact \(y\)-set both integrands vanish whenever their first
vector is nonzero. For \(a\in H\cap K_0\) we also have
\(W(ay)=W(y)\), since \(a\) normalizes \(U\) and fixes the
simple-root character. Consequently
\[
                     C_p(al)=C_p(l)=C_p(la).
\]
For the second equality change the integration variable by left
multiplication by \(a^{-1}\) and commute \(a\) with \(w_p\).

For a finite family \(p\) with a common last entry \(t\), let
\(R\) be any positive semidefinite matrix on its index set.
For \(d=(a,b)\in Q^2\), write \(v_d(l)_p=C_p(l)_{ab}\).
With the inner product linear in its second argument,
\[
       \sum_{p,q}R_{pq}\langle C_p(l),C_q(l)\rangle
                  =\sum_{d\in Q^2}v_d(l)^*R\,v_d(l)\ \ge 0 .
\]
Integrate this expression on \(t(l)-t\in L\) for a compact open
additive subgroup \(L\subset A_T\). For arbitrary heads set
\[
 \mathcal K_L(p,q)
   =\int_{t(l)-p_\varrho\in L}
         \langle C_p(l),C_q(l)\rangle\,d\nu_T(l).
\]
The integral of the positive form is
\(\Re\sum_{p,q}R_{pq}\mathcal K_L(p,q)\). At a common last entry,
\(\mathcal K_L\) is the Gram matrix of
\(1_{t+L}(t(l))C_p(l)\) in \(L^2(d\nu_T;\mathbf C^{Q^2})\).
The integral is jointly locally constant in the two unit heads,
since the tensors agree uniformly for nearby heads and changing
\(p_\varrho\) inside the same coset of \(L\) preserves the aperture.

On a terminal fibre put
\[
 E_R(e)=\inf_{l^{-1}z=e}\int_H
           \sum_d v_d(hl)^*R\,v_d(hl)\,dh .
\]
The infimum ranges over \(G_\varrho\), with value \(+\infty\) for
an empty fibre. On the orbit its value equals every displayed
integral by right invariance of \(dh\). The function on that orbit
is measurable by the existence of continuous local sections.
At a fixed point \(e_0\), for \(v\) on its quadric near \(e_0\),
put \(a=e_0+v\), \(D=h(a,e_0)\), and
\[
       r_v x=x-a\,h(a,x)/D,\qquad s(v)=r_v r_{e_0}^{-1}
                       \quad (x\in V_\varrho).
\]
The element \(D\) is a unit of \(A_T\) near \(2h(e_0,e_0)=-2N\).
Since \(D+\bar D=h(a,a)\), direct expansion shows that \(r_v\)
preserves \(h\). It sends \(e_0\) to \(-v\), so \(s(v)e_0=v\)
and \(s(e_0)=1\). Extend by the identity on the hyperbolic
pairs. The same construction works about any point of the
norm quadric, so each orbit is open in the quadric.
Integration along a section and then against \(\delta\) now gives
\[
  \int_{h(z,e)-t\in L}E_R(e)\,d\delta(e)
                =\Re\sum_{p,q}R_{pq}\mathcal K_L(p,q).
\]
The pushforward description of \(\delta\) gives full measure to
the orbit in this identity.

Let \((l_j,d_j)\) be a finite list over \(e_0\) such that
\(l_jl_{j'}^{-1}\in K_0\) and \(d_j=d_{j'}\) together imply \(j=j'\).
For \(v\) near \(e_0\) on the quadric, \(v=a_0y\) with
\(a_0\in H\cap K_0\), take \(s=s(v)^{-1}\). The elements
\(l_jsa_0\) lie over \(y\) and have exactly the original
\(C_p(l_j)\) for every head on the list. This uses the uniform
constancy for right multiplication by \(s\), followed by the
right \(H\cap K_0\)-invariance. For any \(l\) over \(y\) put
\(h_j=l_jsa_0l^{-1}\in H\). In the integral over \(H\), retain
coordinate \(d_j\) on \((H\cap K_0)h_j\). It is constant there by
left invariance of the tensor under \(H\cap K_0\). For a given
coordinate these cosets are disjoint, since
\(h_jh_{j'}^{-1}=l_jl_{j'}^{-1}\). Positivity on every coordinate
gives throughout this neighbourhood
\[
 E_R(y)\ \ge\ \operatorname{vol}_H(H\cap K_0)
             \sum_j v_{d_j}(l_j)^*R\,v_{d_j}(l_j).
\]

\paragraph{The Fourier multiplier of the finite terminal aperture.}
\leavevmode\teamanchor{proof.weighted-finite-terminal-aperture}%
Set \(\mu_0=\mu(K_0)\), \(v_U=\operatorname{vol}_U(U\cap K_0)\), and
\(m_Z=\mu(Z)\mu_0/v_U^2\).
With the filling modulus,
\(v_U=\prod_{i<\varrho}\operatorname{md}_T(g)^{d_i+1/2}\) and
\(\operatorname{md}_T(g)=g^{-2f}\). Thus
\(v_U^{-1}=g^{f\varrho(2k+2\varrho+1)}=U_0\).
Write \(\mathcal I_i(p,q;\omega)\) for the finite floor form,
including its head density \(\kappa_i(p,q)=
\prod_{a<i}\operatorname{md}_T(p_aq_a)^{d_a/2}\).
Write \(Z_i(x)=h(f_i,x f_i)\), with \(f_i=e_i\) for \(i<\varrho\)
and \(f_\varrho=z\). In \eqref{eq:shared-terminal-gram} take the finite
vector \(W_Z\), the measures \(\mu,\nu_T\), the head factors
\(\kappa_p=\prod_{a<\varrho}\operatorname{md}_T(p_a)^{d_a/2}\), and
\(\omega(c)=\psi_T(\xi c)\). Here \(dh\) gives \(H\cap K\) mass one.
This yields
\begin{equation}\label{eq:weighted-finite-terminal-form}
 \int_{G_\varrho}\psi_T(\xi t(l))\,
          \langle C_p(l),C_q(l)\rangle\,d\nu_T(l)
       =\mathcal I_\varrho(p,q;\psi_T(\xi Z_\varrho)).
\end{equation}

Use \(p\oplus_i c\) for replacing the entry at \(i\) by \(c\).
In a unit head use \(1\) when \(c\) has a zero component. Such
\(c\)'s form a null set for \(dc\), being a finite union of
coordinate hyperplanes in \(A_T\). For the terminal form put
\(J_{\varrho+1}=\mathcal K_L/(|L|m_Z)\), where \(|L|=\operatorname{vol}(L)\).
Integrating the absolute majorant
\(1_L(t(l)-c)|\langle C_p(l),C_q(l)\rangle|\) in \(c\) multiplies
the integrable function \(|\langle C_p(l),C_q(l)\rangle|\) by \(|L|\).
Apply Fubini and substitute \(u=t(l)-c\) to obtain
\begin{align}
 &\int_{A_T}\psi_T(\xi c)\,
       J_{\varrho+1}(p\oplus_\varrho c,q\oplus_\varrho c)\,dc
       \notag\\[-2pt]
 &\hspace{15mm}
   =\frac{\mathcal I_\varrho(p,q;\psi_T(\xi Z_\varrho))}{m_Z}\,
          \frac{1}{|L|}\int_L\psi_T(-\xi u)\,du .
 \label{eq:weighted-finite-aperture}
\end{align}
The last factor is \(1_{L^\perp}(\xi)\), where
\(L^\perp=\{\xi:\psi_T(\xi L)=1\}\). If the character is
nontrivial on \(L\), translation by a point where it differs
from one forces the integral to vanish.

\paragraph{Descent of the finite common entry.}
\leavevmode\teamanchor{proof.weighted-finite-common-entry}%
For \(i\le\varrho\) put \(J_i(p,q)=\mathcal I_i(p,q;1)/m_Z\).
For \(i<\varrho\) apply the
\hyperlink{proof.weighted-real-common-entry}{common-entry change of
variables} with \(\omega_0(c)=\psi_T(\xi c)\). The finite quadric
law uses \(dc\) of integer-box mass one, weight
\(\operatorname{md}_T(c)^{d_i}\) and \(\eta_i\) on the stabilizer.
The appended heads therefore have density
\(\kappa_{i+1}=\kappa_i\operatorname{md}_T(c)^{d_i}\).
Dividing by \(m_Z\) gives
\begin{equation}\label{eq:weighted-finite-common-entry}
  \int_{A_T}\psi_T(\xi c)\,J_{i+1}(p\oplus_i c,q\oplus_i c)\,dc
       =\frac{\mathcal I_i(p,q;\psi_T(\xi Z_i))}{m_Z}
                  \qquad (i<\varrho).
\end{equation}
At the bottom the Weyl elements are \(1\), the preceding stack
is \(\delta_1\), and the two upper pairings coincide.
The \hyperlink{proof.weighted-finite-bottom}{unfolded phase
pairing} gives
\[
 J_0=\frac{1}{v_U^2m_Z}
       \int_G\left|\int_Z\chi_g(yxy^{-1})\,d\mu(y)\right|^2d\mu(x)
     =\frac{\mathcal B(Z)}{\mu(Z)\mu_0}.
\]
In \eqref{eq:weighted-finite-common-entry} and
\eqref{eq:weighted-finite-aperture} the right side at \(\xi=0\)
is \(J_i\). At a unit frequency \(\xi\) the
\hyperlink{proof.weighted-finite-frequency}{inserted-character
bound} applies, with the two head weights at \(i\).
For \(i<\varrho\) the unequal-pivot bound applies directly to
\(J_{i+1}(p,q)\) when \(g^{-1}(p_i^{-1}-q_i^{-1})\in A_T^\times\),
with both head weights at \(i+1\).

\paragraph{The residue conditions and their finite levels.}
\leavevmode\teamanchor{proof.weighted-finite-residue-stabilizers}%
Use \(n=\varrho+1\) and \(r=k+2\varrho+1\) on the given filling
datum. Let \(h\) be the number of column classes and \(d_B\) the
number of product Bessel coordinates, so \(C=h d_B\). For proper \(A\), a residue in \(\Omega_A\) fixes the prescribed
vectors and has all leading frame minors of orders \(1,\ldots,n\)
nonzero at one chosen place above \(g_0\). The class representatives
fix the frame, and taking a minor of the integral term position
\(h_c^{-1}\gamma_f h_{c'}\) commutes with reduction in the filling
lattice basis. Hence every term over this residue has all these minors
nonzero over \(E\). The last minor includes the marked anisotropic
column. The full fixing set and the two complementary residue sets
use the empty choice of retained links in the crude comparison.

For a finite calculation take a conjugation-stable set \(T\) containing
the places of \(g\) and \(N\) and the supports of the denominators of
the filling basis, the finitely many term positions, and their inverses.
Enlarge \(T\) so that the selected pivot values, terminal entries
and their inverses are integral off \(T\).
Write \(K\) for the integral group at \(T\) and \(K_0=K(g)_T\) for its
principal level. Membership in the global principal level means
membership in \(K_0\) at \(T\) and integrality with integral inverse
off \(T\). At a split pair \(\{w,\bar w\}\) the unitary isometry is
determined by its first matrix. In dual coordinates its other
component is the inverse adjoint. The reduction of the first matrix
is onto \(\mathrm{GL}_r(\mathbf F_q)\), since entrywise lifts of an
invertible residue matrix have unit determinant. At a prescribed
pair \(q=g_0\), let \(Z_w\) be the inverse image of the specified
vector stabilizer. The frame is injective on residue vectors and
both actions are transitive on nonzero vectors. Thus
\([K_w:Z_w]=q^r-1\). Take \(Z=\prod_{w\in A} Z_w\times K_{\rm rem}\)
over the distinct pairs and the remaining conjugation-stable
factor. We have \(K_0\subseteq Z\subseteq K\), and the components
at \(T\) of all lifts of residues in \(\Omega_A\) belong to \(Z\).

Write \(H_T\) for the terminal stabilizer \(H\) in the local
packet measure. Use the
\hyperlink{proof.weighted-finite-common-entry}{normalized
finite bottom}
\[
 J_0^T=\frac{\mathcal B(Z)}{\mu(Z)\mu_0},\qquad \mu_0=\mu(K_0),
 \qquad
 \mathcal B(Z)=\int\left|\int_Z\chi_g(yxy^{-1})\,d\mu(y)\right|^2d\mu(x).
\]
For \(x\in K_0\) the phase in the inner integral is one by
normality. Its contribution to \(\mathcal B(Z)\) is
\(\mu(Z)^2\mu_0\). On a prescribed split pair, the unit-pivot charts
have integral horizontal and skew coordinates of volume one.
At the last floor use the marked pair above and the unit
coordinate \(a=h(u,e)\) on the norm-\(-N\) fibre. Scale \(v\) by
\(a\) and \(u\) by \(\bar a^{-1}\), then apply the Heisenberg
translation fixing \(u\). Division by the unit \(a\) keeps the
horizontal coordinates integral, and the norm equation leaves
an integral skew coordinate. The same integral chart therefore
has mass at least \((1-q^{-1})^2\) on each of the \(n\) floors.
The integral terminal stabilizer has mass one. It follows that
\(\mu(K_w)\ge(1-q^{-1})^{2n}\ge2^{-n}\) for the chosen \(q\).
The nonunits of the split ring
have additive measure \(\delta_w\le 2/q\le b^{-9}\).
Apply the \hyperlink{proof.weighted-finite-bottom}{finite bottom
estimate} with \(t_0=k-10^{10}n^4\) to \(Z_w\) and the principal
lower bound to \(K_w\). This gives
\[
 \frac{\mathcal B(Z_w)/\mu(Z_w)}{\mathcal B(K_w)/\mu(K_w)}
 \le\frac1{q^r-1}+\frac{2^{-n}}{\mu(K_w)}\delta_w^{\,t_0+1}
 \le 2b^{-10r}+b^{-8k}\le b^{-6k}.
\]
Here \(t_0+1\ge8k/9\) for sufficiently large \(x\).
The split pairs and complementary factor give a direct product
of groups, and the phase is a product. Rescaling the product
Haar by a positive scalar rescales \(\mathcal B\) by its cube
and each subgroup mass by that scalar. Thus the quotient of
the two ratios is unchanged, and Fubini multiplies the individual
bounds. On the whole semilocal group the finite bottom estimate
at exterior exponent zero uses \(\delta\le1\) and
\(\mu(K)\le1+2^{-n}\). For this upper bound integrate out the preceding
integral unipotents, which have volume one. At each orbit choose box
representatives at that floor and the next. The indicated
column of their quotient modulo the earlier frames is integral,
so the translated orbit vector remains in the unit box. The
finite cone calculation with \(e\) split planes bounds this
fibre by \(\zeta_R(e-1)\) uniformly in its norm level. Indeed
the content divisor bound uses trace one in the skew coordinate
after the orthonormal coordinates are fixed. There are at least
\(m_0+1\) planes at each floor, including the auxiliary terminal
planes, and the orthonormal boxes have mass one. The flag
disintegration therefore gives \(\mu(K)\le\zeta_R(m_0)^n\)
with \(\mu_H(H\cap K)=1\). This is at most \(1+2^{-n}\).
Since \(2^{1-n}\le b^{-6}\), this yields
\[
 0\le J_0^T\le e_T=(1+b^{-6})b^{-6k|A|}.
\]
This bound is uniform as \(T\) enlarges.

\paragraph{Unfolding on the labelled cosets.}
\leavevmode\teamanchor{proof.weighted-finite-labelled-packets}%
For the rational open-cell parametrization write \(F=E^+\),
\(\gamma_p=w_p\sigma\), \(t=h(z,\sigma z)\) and
\(y=(\sigma z)_{X_0}\). The nonzero leading minors provide the
successive pivots. At each floor the middle and skew coordinates
of the image of the pivot vector, divided by its nonzero opposite
coefficient, specify the first Eichler translation. The opposite
column and the unit pairing specify the second. The link in the Weyl
position is the graph of \(\sigma^{-1}\) on \(X^\perp/X\).
For a fixed rational open term and its terminal representative
\(\sigma\), this elimination determines the two unipotents and
all the pivots uniquely. The block fixes \(\sigma\) and can have
many heads. The block labels \((c,s,c',\Lambda)\) inject into
\((c,c',s,\sigma)\). The identities
\(\sigma z=y-(t/N)z\), \(Ny^*y=t\bar t-N^2\) and
\(\operatorname{disc}(\gamma_p)=|\prod_{a<\varrho}p_a|^2
(t\bar t-N^2)\) give \(|t_v|>N\) at every real place on the
open links. We keep the sum over heads inside each block and group
the block labels by \(t\).

For a block choose a lift \(\tilde s\in K_r\), put
\(D_\gamma=h_c^{-1}\gamma_f h_{c'}\), and let
\(l=(D_\sigma|_T)^{-1}\). The class representatives commute
with the Weyl operators, giving \(D_{\gamma_p}|_T=w_pl^{-1}\).
In the filling basis \(l^{-1}z\) is the lattice-coordinate vector
of \(h_c^{-1}y-(t/N)z\). Use the finite correlation \(C_p(l)\) of
the \hyperlink{proof.weighted-finite-packet-fibre}{actual vector
\(W_Z\)}, with factor
\(\varkappa(p)=\prod_{a<\varrho}\operatorname{md}_T(p_a)^{e_a/2}\),
\(e_a=k-1+2(\varrho-a)\). For each \(b\in Q=K_0\backslash Z\)
choose \(a=K_0\tilde s_T b\), the unique coset with
\(\tilde s_T^{-1}ab^{-1}\in K_0\). Right multiplication of the
integration variable by \(a\) in the \((a,b)\) entry gives
\(\chi_g(x_T)\overline{\chi_g((D_{\gamma_p}^{-1}x\tilde s)_T)}\).
Here \(x\) can be taken to equal one off \(T\). Write
\(\zeta=D_{\gamma_p}^{-1}x\tilde s\), which is integral off \(T\)
with integral inverse.

The two finite phase factors are supported precisely where the
corresponding rational unipotent equations
\[
 (h_c^{-1}u_fh_c)x\in K(g),\qquad
 (h_{c'}^{-1}u'_fh_{c'})\zeta\in K(g)
\]
are solvable, and their solutions form left cosets of \(U_c\) and
\(U_{c'}\), respectively. The local support gives finite adelic unipotent solutions,
taking the identity off \(T\). The rational points of \(U\) are
dense in its finite adeles by the affine unipotent coordinates
and approximation with denominators supported at finitely many
places. The conditions are open and the ratio of two solutions
is in the respective class unipotent. The two finite arguments lie
in the inverse unipotent cosets, so their respective \(\chi_g\) values are
\(\chi_f(u)^{-1}\) and \(\chi_f(u')^{-1}\). This uses triviality on
the principal level, invariance of the simple roots under the middle
stabilizer and triviality on the indicated integral positions off
\(T\). The product formula gives
\[
 \chi_g(x_T)\overline{\chi_g(\zeta_T)}
      =\chi_\infty(u)\overline{\chi_\infty(u')} .
\]

In the cut real correlation \(B_\infty(\gamma_p)\) insert the
partitions \(\sum_u\beta_c(uY)=1\) and
\(\sum_{u'}\beta_{c'}(u'\gamma_p^{-1}Y)=1\) on these two cosets.
Multiplying the real integrand by the displayed phase replaces its
two Bessel factors by the values at \(uY\) and \(u'\gamma_p^{-1}Y\).
With \(Y_1=uY\) this is the amplitude of \(\delta=u\gamma_pu'^{-1}\),
since \(\delta^{-1}Y_1=u'\gamma_p^{-1}Y\). For fixed \(u,u'\)
the two finite conditions say that \(D_\delta\in K_r\) has
residue \(s\), \(h_c^{-1}u_fh_c\) is integral off \(T\), and
\(x_T\in(h_c^{-1}u_fh_c)_T^{-1}K_0\). In fact if \(k_1,k_2\)
are the products in the two conditions then
\(D_\delta=k_1\tilde s k_2^{-1}\). Conversely the condition on
\(x_T\) defines \(k_1\in K(g)\), and
\(k_2=D_\delta^{-1}k_1\tilde s\in K(g)\) by its reduction.
The finite coset contributes \(\mu_0\). Open-cell uniqueness and
the \hyperlink{proof.weighted-poincare-realization}{absolute
integral majorant for amplitudes} justify the interchange of the
sum and the two integrals, since the absolute integrals sum to
at most \(\mu_0\) times that majorant. Thus
\[
 C_p(l)_{ab}B_\infty(\gamma_p)
       =\varkappa(p)\mu_0\mathcal A_{p,T}(c,s,c',\sigma),
\]
where \(\mathcal A_{p,T}\) is the indicated restricted sum of
rational cut amplitudes. This holds for every \(b\in Q\) with
its specified \(a\).

\paragraph{The labelled multiplicity at the terminal quadric.}
\leavevmode\teamanchor{proof.weighted-finite-labelled-mass}%
For fixed \((c,y,t)\) the terminal vector \(e\) is common to the
corresponding labels. The pairs \((K_0l,(a,b))\) are distinct
as the label and \(b\in Q\) vary. Indeed equality of the cosets for
labels \(i,j\) gives \(h_{c'_i}^{-1}\sigma_i^{-1}\sigma_j h_{c'_j}\)
in \(K_0\) at \(T\). The two term positions are integral off \(T\),
so this element is in the global principal level. Equality of the
terminal vector and of the fixed frames places \(\sigma_i^{-1}\sigma_j\)
in \(H_0(F)\). The \hyperlink{proof.weighted-class-freeness}{class
freeness argument} gives \(c'_i=c'_j\) and \(\sigma_i=\sigma_j\).
Equality of \((a,b)\) also identifies the two residues, both reductions
of \(ab^{-1}\). Each block contributes \(|Q|\) distinct labelled cosets.

Use \(\ell_{va}=|\kappa_v|^{2(\varrho-a)}/N\), \(d_B\) the number
of product Bessel coordinates, and \(G_t=\prod_v(|t_v|^2-N^2)^{k-1}\).
The \hyperlink{proof.weighted-real-correlation-forms}{real terminal
Gram formula} on the scaled head and entry \(t_v/N\)
gives the same Gram matrix \(R\) for all labels with that \(t\).
Its vectors are \(\eta_p B_\infty(\gamma_p)\), where
\[
 \lambda_0=\frac{c_G^{f/2}}{d_B}\prod_v\prod_{a=0}^{\varrho}\ell_{va}^{e_a},
 \qquad
 \eta_p=\lambda_0\sqrt{G_t}\prod_v\prod_{a<\varrho}|\Phi_v(p_a)|^{e_a}.
\]
The terminal scale is \(\ell_{v\varrho}=1/N\) and contributes
\(N^{-(k-1)}\) at each \(v\). The product formula for each
\(T\)-unit gives \(\varkappa(p)\eta_p=\lambda_0\sqrt{G_t}\).
Thus at the labelled coordinate \(v_p=C_p(l)_{ab}\) the form
\(v^*Rv\) equals \(\mu_0^2G_t\lambda_0^2\|\sum_p\mathcal A_{p,T}\|^2\).

\paragraph{The one-vector count on the marked terminal quadric.}
\teamanchor{proof.weighted-open-quadric-count}%
Write \(V=\operatorname{vol}(\widehat{\mathcal O}_E)\) for the
global finite additive measure. The constant of the marked
quadric in these coordinates is
\[
 c_{\rm quad} = |D_E|^{1/4} V^k
            \left(\frac{\pi^k}{(k-1)!\,N^k}\right)^f .
\]
For a finite list of distinct \((c,y)\) with
\(Ny^*y=t\bar t-N^2\) and \(h_c^{-1}y\) integral off \(T\), let
\(a_{c,y}\ge0\) be lower bounds for a nonnegative function \(F_0\)
on \(H_T\cap K_0\)-orbits of a neighbourhood of the corresponding
terminal points. For all sufficiently small \(L\),
\[
  |L|\sum_{(c,y)}a_{c,y}
   \ \le\ (1+b^{-6})h c_{\rm quad}G_t
     \int_{h(z,e)-t_T\in L} F_0(e)\,d\delta_{-N}(e).
 \tag{*}
\]
Choose a test bounded by \(F_0\) by taking the maximum of the
finitely many \(a_{c,y}\) on sufficiently small compact open neighbourhoods
saturated under the compact open subgroup \(H_T\cap K_0\).
Weil's one-vector formula for a unitary space of dimension \(k>2\)
requires absolute convergence of the integrated Schwartz theta sum.
At one place the full-rank null fibre must be nonempty and the local
unitary group must act transitively on each full-rank fibre there.
For \(\alpha\in F^\times\), disintegrate covolume-one additive Haar
on \(X_0(\mathbf A_F)\) over covolume-one additive Haar on the norm
coordinate \(\mathbf A_F\), writing \(d\mu_\alpha\) for the fibre
measure. For an adelic Schwartz test \(f_0\), probability quotient
Haar gives
\[
  \int_{H_0(F)\backslash H_0(\mathbf A_F)}
       \sum_{\substack{y\in X_0(F)\\q_X(y)=\alpha}}
          f_0(h^{-1}y)\,dh
    = \int_{q_X(y)=\alpha}f_0(y)\,d\mu_\alpha(y) .
\]
The stable range is \(k>2\) because the algebra has type
(I\({}_2\)), \(\epsilon=\tfrac12\), and there is one input vector
\cite[\S27, pp.~40--41, \S44, Theorem~2, pp.~62--63,
and \S52, Theorem~5 and (41), pp.~76--77]{trace-weil-one-vector}.

Here \(q_X(y)=y^*y\) on the definite space \(X_0\). At a split
place over \(g_0\) the full-rank points are pairs of a nonzero vector
and a nonzero covector. For zero contraction, extend the vector to
a basis of the covector's kernel and add a vector on which the
covector takes value one. Such pairs exist for \(k\ge2\).
For nonzero contraction use the vector and a basis of the kernel.
In both cases the resulting basis shows transitivity of
\(\mathrm{GL}_k\) on the fibre. The definite quotient is compact
and the finite class decomposition bounds the Schwartz theta sum
by the lattice theta sums.
The compact-level test is the saturated finite test at \(T\)
times the integral boxes outside \(T\). At infinity take a
Schwartz test equal to one on the compact spheres of norm
\(\alpha_v=(|t_v|^2-N^2)/N>0\). In probability quotient Haar
\cite[\S53, p.~81]{trace-weil-one-vector}, the \(h\) classes
have mass \(1/h\) each because their rational column stabilizers
are trivial.

In the fibre gauge in (41), take real Lebesgue in the chosen
coordinates. The finite integer boxes then have covolume-one
additive measures \(V=2^f|D_E|^{-1/2}\) over \(E\) and
\(|D_F|^{-1/2}\) over \(F\). The ratio for the norm fibre is
\(V^k\sqrt{|D_F|}=V^k |D_E|^{1/4}\), using finite unramifiedness
of \(E/F\). At each real place polar integration against
\(d\alpha\) gives \(\pi^k\alpha_v^{k-1}/(k-1)!\). The class sum
thus has scalar \(hV^k|D_E|^{1/4}\) times the real fibre masses
and the finite fibre integral whose integer boxes have mass one.
Off \(T\), Fourier inversion can first be performed on a congruence
slab around \(\alpha\). At a place of \(F\) of residue size \(Q\),
square the absolute integral for a character of conductor \(Q^a\)
and subtract the two variables. The perfect unramified or split
trace pairing, including above \(2\), forces the difference into
the \(a\)-th prime-power lattice. The squared integral is at most
\(Q^{-2ak}\) with the integer box of mass one. Since there are at
most \(Q^a\) frequency classes of this level, absolute summation
bounds the density by \((1-Q^{1-k})^{-1}\), uniformly in \(\alpha\).
Their product is at most \(\zeta_F(k-1)\le\zeta_E(k/2-1)\), and
\(\zeta_E(s)\le\zeta(s)^{2f}\) makes its relative error
\(o(b^{-6})\) on these data. Let \(B_{\rm lat}\) have the class
lattice columns in the rational middle space. The chart
\((y,\tau)\mapsto B_{\rm lat}^{-1}(y-\tau z/N)\) has determinant
\(\bar\pi/N=1/\pi\) up to sign, of absolute modulus \(N^f\).
In volume-one finite coordinates the ambient chart measure is
therefore \(N^f\,dy\,d\tau\). Dividing by the unchanged fixed-field
norm measure for \(q_X(y)-\tau\bar\tau/N\) gives
\(d\tau\,dy|_{q_X=\tau\bar\tau/N-N}=N^{-f}\,d\delta_{-N}\).
The skew coordinate is changed by an integral skew unit and keeps
the integer-lattice measure. Together with
the \(N^{-(k-1)f}\) from \(\alpha\) this gives precisely \(c_{\rm quad}\).
For a compact locally constant minorant the slab integrals at
the regular norm fibre tend to its quadric integral. Indeed a
finite partition of the compact support into local norm-coordinate
charts shows that the minorant's fibre integral is locally constant
as \(\tau\) varies near \(t_T\). The outside-density bound is
uniform in this perturbation. Its slack within \(1+b^{-6}\)
gives \((*)\) on all sufficiently small slabs for the finite list.

\paragraph{The normalized packet comparison on the common fibre.}
For fixed \(t\), group the labels by \((c,y)\). The
\hyperlink{proof.weighted-finite-packet-fibre}{fibre bound} contributes
\(\mu_H(H_T\cap K_0)\) for each occupied coset. The
\hyperlink{proof.weighted-open-quadric-count}{one-vector count} applies
because the rational open cell gives the norm and strict positivity
conditions, and \(h_c^{-1}y\) is integral off \(T\). Indeed in rational
coordinates \(D_\sigma z=h_c^{-1}y-(t/N)z\), and
\(D_\sigma\), the basis change and its inverse, and \(t/N\) are integral
off \(T\). For \(F_0=E_R\), the terminal disintegration evaluates the
fibre integral as \(\Re\sum_{p,q}R_{pq}\mathcal K_L(p,q)\). Take a compact
open additive subgroup \(L\) small enough for all the finitely many
selected \(t\).

Normalize \(\mu_H(H_T\cap K)=1\) as in the local terminal measure.
Identity extension outside \(T\) identifies \(\bar H\) with
\((H_T\cap K)/(H_T\cap K_0)\). Thus \(\mu_H(H_T\cap K_0)=|\bar H|^{-1}\).
At the level primes the integral Bessel subgroup has integral
unipotent and middle factors in the flag basis. Their reductions
intersect trivially by their action on the diagonal frame blocks.
The local factors extend integrally by the identity off those
primes, so \(|J|=|\bar H|U_0\), with the unipotent index
\(U_0=v_U^{-1}=g^{f\varrho(2k+2\varrho+1)}\) in the local
normalization. Also \(\mu(Z)=\mu_0|Q|\). These identities give
\[
 m_Z=\mu(Z)\mu_0 U_0^2
     =|J|U_0\,\mu_H(H_T\cap K_0)\mu_0^2|Q|.
\]
In the one-vector inequality divide by \(|L|\), cancel \(G_t>0\)
and apply this identity. The result for the chosen labels is
\[
 \lambda_0^2\sum_{\rm labels}\Big\|\sum_p\mathcal A_{p,T}\Big\|^2
 \le (1+b^{-6})\Pi\,
      \Re\sum_{p,q}R_{pq}\frac{\mathcal K_L(p,q)}{|L|m_Z},
 \qquad \Pi=|J|U_0h c_{\rm quad}.
\]

\paragraph{The rational heads and the frequency budget.}
\teamanchor{proof.weighted-open-sieve}%
\teamanchor{proof.weighted-open-poisson-budget}%
Put \(c_i=V/\prod_v\ell_{vi}^2\). Let \(O_T=\prod_{w\in T}\mathcal O_w\),
\([y]_T=\prod_{w\in T}|y|_w^{-1}\), and
\(D_T(y)=[O_T:O_T\cap y^{-1}O_T]\). Put
\(L_h(s)=s^h\min(1,s)^6\).
For frequencies \(y\in\mathcal O_{E,T}\), integral away from \(T\),
the required estimate is
\[
 \sum_{0\ne y\in\mathcal O_{E,T}}
  \frac{[y]_T^{h/2}}{D_T(y)^6}
     \prod_v L_h(|c_vy_v|^{-1})
       \ \le\ C_1^f B^{6f}\prod_v X_v^h
       \qquad(|c_v|^{-1}\le X_v\le B,\ B\ge1).
\]
Here \(C_1\) is absolute. The product formula cancels the first
\(h\) powers, since \([y]_T^{1/2}\le\prod_v|y_v|\).
The remaining real factors are at most
\(B^{6f}\prod_v\max(1,|y_v|)^{-6}\).
Write \(\mathfrak d(y)\) for the denominator ideal. Its norm is
at most \(D_T(y)\). For a fixed denominator \(\mathfrak d\),
its elements lie in at most \(N\mathfrak d\) cosets of
\(\mathcal O_E\). In each coset a product of complex squares of
side \(1/2\) contains at most one element, since every conjugate
of a nonzero integral difference would otherwise have modulus less
than one. Summing the real weights over the grid costs at most an
absolute constant per place. Summing the remaining denominator
weights costs at most \(\zeta_E(2)\le\zeta(2)^{2f}\). This also
proves the bound for all finite subsums uniformly in \(T\).

At a nonzero real frequency the bound has two head weights and
the frequency factor
\[
      \Theta_\infty b^{2000n^9} L_{k-n^7}(|\xi_v|^{-1}),
        \qquad
      \Theta_\infty=\pi^{(2\varrho+1)k}
          \frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)} .
\]
At the finite places the
\hyperlink{proof.weighted-finite-frequency}{two local Fourier bounds}
use the next diagonal Gram entry and the difference of two last
pivots, respectively. With their
\hyperlink{proof.weighted-finite-denominator-shells}{denominator summation},
the finite frequency factor is bounded by
\[
   b^{n^9 f}[y]_T^{(k-n^7)/2}/D_T(y)^6.
\]
Here the frequency exponent is \(k-n^7\), the head exponent is \(n^6\),
and \((2/\operatorname{md}_T(g))^{n^6}=(2g^{2f})^{n^6}
\le b^{n^9 f}\) since \(g\le b^{23}\).
For distinct last rational pivots \(p,q\), the same bound uses
\(y=(p^{-1}-q^{-1})/g\) and the real frequency \(g y_v/\ell_{vi}\).
In both cases the inverse real frequency scale is at most
\[
       X_v=\frac{|\kappa_v|^{2\varrho+1}}{gN},
       \qquad \max(1,X_v)\le b^{O(n)}.
\]
Indeed \(|\kappa_v|=g|\Phi_v(\varpi)|/(2\pi)\ge1\).
Packing gives an upper bound for the sum of the frequency factors,
and for each off-diagonal factor, of
\(\epsilon_*=\Theta_\infty^f\prod_v X_v^{\,k-n^7}b^{O(fn^9)}\).
All implied constants here are absolute.

For a head of length \(i\), its successive cumulative products
\(d_j=p_0\cdots p_j\), \(j<i\), determine the head. The finite head
weight is zero unless every \(d_j\) is integral at \(T\), and equals
\(\prod_j[d_j]_T^{n^6/2}\) otherwise. Away from \(T\) these \(d_j\)
are units. For each \(j\) apply the packing bound with \(h=n^6\),
\(c_v=\prod_{a\le j}\ell_{va}\) and \(X_v=B=N^i\). These choices
are valid since \(\ell_{va}\ge N^{-1}\). The real head weights are
exactly the corresponding products of \(L_{n^6}\). As \(N\le b^{60n}\),
summing the heads independently via the \(d_j\)'s costs
\(b^{O(fn^9)}\), also after squaring. Moreover
\(\ell_{vi}\le b^{46n}\) and \(V=(2/\operatorname{rd}_E)^f\).
Consequently the squared sum of head weights divided by
\(\prod_{a<i}c_a\) is bounded by a common
\(\Gamma=b^{O(fn^9)}\).

Write \(\bar w=f^{-1}\sum_v\log w(v)\) and put
\(G_*=\log(g\operatorname{rd}_E/(2\pi))\).
The different generator has \(\prod_v|\Phi_v(\varpi)|
=\operatorname{rd}_E^f\). Since \(m=2\varrho+2\), the specified
window for \(N\) yields
\[
 A_*=\frac1f\sum_v\log X_v
    =(m-1)G_*-\log(gN)
    \le -m\bar w-\tfrac{25}{2}\log b,\qquad
 |A_*|=O(m\log b).
\]
Here \(g\ge b^{20}\). The upper bound of
\eqref{eq:weighted-weyl-degree-bounds} gives
\[
   f^{-1}\log\deg_{\rm Bes}
       \le mr(\bar w+1/x)-\sum_{l=k-1}^{r-1}\log(l!).
\]
Since \(\Theta_\infty\) is the same \(\Theta\) from the real shell
estimate, \(\log\Theta_\infty\le\sum_{l=k}^{r-1}\log(l!)\). Hence
\[
 \frac1f\log\!\left(\deg_{\rm Bes}\Theta_\infty^f
                         \prod_v X_v^{k-n^7}\right)
 \le -\tfrac{25}{2}k\log b
         +O\!\left(m^2\log b+mr/x+n^7m\log b\right)
 \le -10 k\log b
\]
for all sufficiently large \(x\).
Indeed \(m\asymp\sqrt{x}\), \(k\asymp x^5\) and
\(0\le\bar w\le2\log b\). Also \(n^9=o(k)\). Hence
\((2\varrho+1)\Gamma\epsilon_*\le b^{-6kf-10}/\deg_{\rm Bes}\).

\paragraph{Ordered Poisson summation on the actual heads.}
\leavevmode\teamanchor{proof.weighted-finite-ordered-poisson}%
Multiply the normalized finite forms by the real forms on the scaled
heads. Denote the product forms by \(J_i\), \(0\le i\le n\).
At the top with common terminal value the finite form is
\(\mathcal K_L/(|L|m_Z)\) and the real form is \(R\). Their entrywise
product is positive semidefinite. Descent integrates one common
coordinate at frequency zero by
\eqref{eq:weighted-finite-aperture} and
\eqref{eq:weighted-finite-common-entry} and the real descent.
The multiplier \(1_{L^\perp}\) is one at zero and has modulus
at most one at all frequencies.

Let \(\mathcal P\subset E^\times\) be a finite set of \(T\)-units
including the terminal values. Use the factors \(c_i\)
defined in the frequency budget. Let \(\Lambda_i(p)\) be the product of the finite and real
head weights for \(p\in\mathcal P^i\) with the real scales applied.
Write \(H_i=\sum_{p\in\mathcal P^i}\Lambda_i(p)\). Use the bounds
from the \hyperlink{proof.weighted-open-poisson-budget}{denominator
packing and frequency budget},
\(H_i^2\le\Gamma\prod_{a<i}c_a\) and a common \(\epsilon_*\) for
the sum of nonzero frequency gains and for each unequal-last-entry
gain. These are uniform in \(T\) and \(L\).

For each \(i\) let \(F_i(z)\) be the sum of
\(J_{i+1}(p\oplus z,q\oplus z)\) over the two length-\(i\) heads,
with the real scalings on those heads. This function is real
nonnegative by the top Gram and successive zero-frequency
integrations. It is integrable by the common-entry identities.
At a rational sample the heads and varied entry are units in the
product of fields. Continuity at the top and Fatou's lemma at each
descent give lower semicontinuity at each such sample. The
zero-coordinate sets in the integrating variables have measure zero.

Pull \(F_i\) back to the adeles using the real scalings \(\ell_{vi}\)
and projection at \(T\), extending by zero outside those adeles
integral off \(T\). The complex scaling has real determinant
\(\prod_v\ell_{vi}^2\). The finite box off \(T\) in the product
adelic measure has volume \(V\), since the local measures used at
\(T\) give the local integers mass one. The pullback has integral
\(c_i\int F_i\). The adelic quotient by \(E\) has volume one because
the real covolume of \(\mathcal O_E\) is \(2^{-f}\sqrt{|D_E|}\)
and the finite integral box has measure \(V=2^f/\sqrt{|D_E|}\).
Index the Fourier coefficients by the characters
\(c\mapsto\psi(yc/\varpi)\), for \(y\in E\), so their integrals use
\(\psi(-yc/\varpi)\). The surviving frequencies have
\(y\in\mathcal O_{E,T}\) and occur at
\[
 \xi_T=y_T,\qquad \xi_v=\frac{2\pi\mathrm i\,\Phi_v(y)}
                                  {\Phi_v(\varpi)\ell_{vi}} .
\]
The finite factor is \(\psi_T(\xi_T c_T)\) at \(T\). At the scaled
complex coordinate \(c_v\), the negative argument of \(\psi_\infty\)
gives exponent \(4\pi\mathrm i\,\Re(\Phi_v(y)c_v/
(\Phi_v(\varpi)\ell_{vi}))\), the exponent of
\(\operatorname{wave}(\xi_v c_v)\).
If \(y\) fails integrality off \(T\), an integral translation at
those places leaves the pullback invariant and acts by a nontrivial
character, so its coefficient vanishes. At nonzero surviving \(y\)
the product frequency is a unit in the product of local fields.
The absolute coefficients sum to at most \(c_i\epsilon_*H_i^2\)
by the product bounds.

Periodize the nonnegative pullback on \(\mathbb A_E/E\).
Tonelli's theorem gives an \(L^1\) function with these Fourier
coefficients. Their absolute convergence gives a continuous
function agreeing with the periodization almost everywhere by
uniqueness of Fourier coefficients. Near zero each finite sum over
the translates at the sampled rationals is bounded by the
periodization. Lower semicontinuity of this sum at zero and
density of the full-measure equality set show that its value at
zero is at most the continuous value at zero. For \(V_i\subseteq
\mathcal P\) this gives
\[
 \sum_{t\in V_i}F_i(t)
 \le c_i\left(\Re\sum_{p,q\in\mathcal P^i}J_i(p,q)+\epsilon_*H_i^2\right),
\]
where \(F_i(t)\) is evaluated at the scaled rational point.
At \(i=0\) the zeroth coefficient uses the bottom
\(E_0=e_T(1+b^{-10})^f/\deg_{\rm Bes}\). At \(i>0\) the summands
of \(J_i\) with equal last pivots give the preceding sum with
common entry set \(\mathcal P\). Unequal last pivots \(u,u'\)
use \(y=(u^{-1}-u'^{-1})/g\), nonzero and integral off \(T\).
The real frequencies are \(g\Phi_v(y)/\ell_{v,i-1}\) and the
finite frequency is \(y_T\). Their bound costs a further
\(\epsilon_*H_i^2\). Induction now gives
\[
 \sum_{t\in V_i}F_i(t)
 \le \left(\prod_{a=0}^{i}c_a\right)
                  \bigl(E_0+(2i+1)\Gamma\epsilon_*\bigr).
\]
The \hyperlink{proof.weighted-open-poisson-budget}{numerical budget}
on this datum gives
\((2\varrho+1)\Gamma\epsilon_*\le b^{-6kf-10}/\deg_{\rm Bes}\).
At \(i=\varrho\) the left side is
\(\Re\sum_{t,p,q}R_{pq}\mathcal K_L(p,q)/(|L|m_Z)\).

\subsubsection{The packet constant and the row mass}
\teamanchor{proof.weighted-open-mass}%
Set \(s_U=\varrho(k+\varrho)\) and
\(F_{\rm sc}=\prod_{v,a}\ell_{va}^{k+2(\varrho-a)}\).
For the column class count and the class-unipotent covolume,
\[
 h=|\bar H|(N^k-1)^f\operatorname{mass}_k,\qquad
 \nu F_{\rm sc}=U_0 N^{-kf} V^{-s_U}|D_E|^{\varrho/4}.
\]
Let \(K^0\) be the standard definite lattice stabilizer in rank \(k\),
\(o\) the marked coordinate, and \(K_H=K_0^X\) the column level.
By the \hyperlink{proof.weighted-stage-zero-lattice-chart}{middle
lattice test}, the intermediate stabilizer \(K_\pi\) is given in
\(K^0\) by \(e_o^*h\equiv e_o^*\bmod\pi\). At each of the \(f\)
split pairs above \(N\), reduction on the \(\pi\)-half gives
\(\mathrm{GL}_k(\mathbf F_N)\), with the conjugate half given by
inverse adjunction. Its transitive action on nonzero dual vectors
gives \([K^0:K_\pi]=(N^k-1)^f\). The principal refinement at the
distinct level primes gives \([K_\pi:K_H]=|\bar H|\).
The formula for \(h\) now follows from
\eqref{eq:weighted-definite-fine-count} and
\hyperlink{proof.weighted-free-level}{freeness at the column level}.
The formula for \(\nu F_{\rm sc}\) is the
\hyperlink{proof.weighted-unipotent-covolume}{class-unipotent
covolume} in the real frame coordinates used for \(P\).

With \(\mathscr M=C^2/(\deg_{\rm Bes}\operatorname{mass}_r)\), the
normalized packet allowance is
\[
 \frac{\Pi V^n}
      {\mathscr M\deg_{\rm Bes}\,c_G^f(\nu F_{\rm sc}/d_B)^2}
 =(1-N^{-k})^{-f}\frac{\operatorname{mass}_r}{\operatorname{mass}_k}
   \prod_{j=k}^{r-1}
       \left(\frac{(2\pi)^{j+1}}{\operatorname{rd}_E^{\,j+1/2}j!}\right)^f .
\]
Indeed \(C=h d_B\), \(\Pi=|\bar H|U_0^2h c_{\rm quad}\), and the powers of
\(N\) reduce to \((1-N^{-k})^{-f}\).
The remaining factor before the unitary volumes is
\(|D_E|^{1/4-\varrho/2}V^{2s_U+n+k}\).
Substitute \(V=(2/\operatorname{rd}_E)^f\) and
\(|D_E|=\operatorname{rd}_E^{2f}\). The power of the root
discriminant is \(-f(r^2-k^2)/2\). The powers of \(2\) before
the sphere product use \(2s_U+n+k-1=\sum_{j=k}^{r-1}j\).
Finally \(\operatorname{vol}U(r)/\operatorname{vol}U(k)
=\prod_{j=k}^{r-1}2\pi^{j+1}/j!\), giving the displayed identity.

In the consecutive mass ratio \eqref{eq:weighted-mass-ratio},
the absolute logarithm of the \(L\)-factor is at most
\(f\log\zeta(j+1)\), by the absolutely convergent Euler product.
For \(j\ge1\), bounding the zeta tail beyond its first term by the
integral from \(2\) gives
\begin{equation}
 \label{eq:weighted-consecutive-mass}
 \left|\log\frac{\operatorname{mass}_{j+1}}{\operatorname{mass}_j}
    - f\log\frac{\operatorname{rd}_E^{j+1/2}j!}{(2\pi)^{j+1}}\right|
       \ll f2^{-j}.
\end{equation}
Sum over \(k\le j<r\). The geometric series and
\(-f\log(1-N^{-k})\ll fN^{-k}\) bound the logarithm of the
packet ratio above by \(O(f(2^{-k}+N^{-k}))=o(b^{-9})\).
Here \(f\) is polynomially bounded, \(k\asymp x^5\) and
\(\log N\ge m\log b\). Hence the ratio is at most \(1+b^{-9}\)
for sufficiently large \(x\).

The scale factors in the packet and sieve bounds satisfy
\[
 \frac{1}{\lambda_0^2}\prod_{a=0}^{\varrho}c_a
      =\frac{V^n d_B^2}{c_G^f F_{\rm sc}^2}.
\]
This uses the exponent \(k-1+2(\varrho-a)\) in \(\lambda_0\)
at every \(a\), including the terminal index. The mass comparison
now bounds the finite packet sum, divided by
\(\nu^2\mathscr M b^{-6k|A|}\), by
\[
 (1+b^{-6})(1+b^{-9})
    \bigl((1+b^{-10})^f(1+b^{-6})
                    +b^{-6k(f-|A|)-10}\bigr)\le 1+b^{-4}.
\]
Indeed \(f\le b/1000\), \(b\ge1000\), and \(|A|\le f\).

\paragraph{The comparison on the original column space.}
\leavevmode\teamanchor{proof.weighted-finite-bessel-comparison}%
For fixed labels and heads, the off-\(T\) indicator in
\(\mathcal A_{p,T}\) tends to one. Absolute summability of the rational
amplitudes allows this limit and then the exhaustion of the pivot
values under the uniform packet bound. Squaring within each link and
taking the supremum over finite lists of blocks gives
\[
 \sum_{s\in\Omega_A,\,c,c',\,\Lambda}
  \bigl\|A^{\rm cut}_{\{\operatorname{disc}\ne0,\,
                         \operatorname{link}=\Lambda\}}
                         (c,s,c')\bigr\|_{\rm HS}^{\,2}
        \le(1+b^{-4})\nu^2 b^{-6k|A|}\mathscr M.
\]

On the \(C\) original column coordinates, the Petersson unfolding
and its complementary amplitude give
\[
 \begin{aligned}
 (T_S(s))_{(c,i),(c',j)}
   &=\nu^{-1}\overline{A_{S(F)}(c,s,c')_{ij}},\\
 (K(s)-T_S(s))_{(c,i),(c',j)}
   &=\nu^{-1}\overline{A_{S(F)^c}(c,s,c')_{ij}}.
 \end{aligned}
\]
The finite row condition contributes the principal
coset volume \(\mu_f(K(g))\), which cancels the same scalar in
\(P=(\mu_f(K(g))\nu)^{-1/2}\mathcal Q\) for the Poincar\'e map
\(\mathcal Q\). The \hyperlink{proof.weighted-bessel-unfolding}{same
Petersson unfolding} gives the identity block on \(S(F)\) and
the unitary transport matrices \(T_S(t)\) for \(t\in J\).
The \hyperlink{proof.weighted-complement-crude}{complementary
energy comparison} uses these same coordinates to bound
\(\Delta_i=\mathscr E_{S(F)^c}(JG_i)/(|J|C)\).

\paragraph{The two energy ratios on the datum.}
\teamanchor{proof.weighted-energy-ratios}%
Here \(r=k+m-1\) and \(\bar w=f^{-1}\sum_v\log w(v)\).
Use \(U_0=g^{f\varrho(2k+2\varrho+1)}\)
for the order of the reduced unipotent group and \(d_B\) for the
number of Bessel coordinates per column class.
The \hyperlink{proof.weighted-open-mass}{class count} and
\(|J|=|\bar H|U_0\) give the exact ratio
\[
 \frac{\mathscr M}{\mathscr D}
   = \frac{(N^k-1)^f\operatorname{mass}_k\,d_B}
      {U_0\,\deg_{\rm Bes}\operatorname{mass}_r}.
\]
For the real Bessel coordinates at \(v\), the \(U(X_0)\)-type
in the construction is \(\operatorname{Sym}^{\ell_v}\mathbf C^k\)
with \(0\le\ell_v\le a\). Thus its dimension multiplied by
\((k-1)!\) is \(\prod_{j=1}^{k-1}(\ell_v+j)\le(a+k)^{k-1}\).
Here \(a+k\le 2xb\le b^{5/4}\) for sufficiently large \(x\), using
\(a<xb+N_1\) and the polynomial sizes of \(N_1,k\).
Consequently%

\[
 0\le f^{-1}\log d_B+\log((k-1)!)\le \tfrac54 k\log b .
\]

Taking logarithms in \eqref{eq:weighted-weyl-degree-bounds} and
averaging over \(v\) gives
\[
 f^{-1}\log\deg_{\rm Bes}
 = mk\bar w-\sum_{j=k-1}^{r-1}\log(j!)
          +O(m^2\log b+mr/x).
\]
Sum the consecutive mass estimate \eqref{eq:weighted-consecutive-mass}
over \(k\le j<r\). The exponents of
\(\operatorname{rd}_E\) and \(2\pi\) in its logarithm are both
\((m-1)k+O(m^2)\), with opposite signs. Hence
\[
 f^{-1}\log\frac{\operatorname{mass}_r}{\operatorname{mass}_k}
 =(m-1)k\log\frac{\operatorname{rd}_E}{2\pi}
   +\sum_{j=k}^{r-1}\log(j!)+O(m^2\log b+2^{-k}).
\]
Also \(f^{-1}\log U_0=(m-2)k\log g+O(m^2\log b)\).
Insert these expressions in the exact ratio, using
\(\log N=\lambda+O(1)\) from the prime window. The weight terms
cancel and the factorial sums leave \(\log((k-1)!)\). Thus
\[
 f^{-1}\log(\mathscr M/\mathscr D)
 =k\bigl(\log g-\tfrac{15}{2}\log b\bigr)
   + f^{-1}\log d_B +\log((k-1)!)+O(k).
\]
Indeed \(m^2\log b+mr/x=o(k)\), and replacing \(\log(N^k-1)\)
by \(k\log N\) costs \(O(N^{-k})\).
The total error is at most \(\tfrac18 k\log b\) in absolute value
for sufficiently large \(x\).
The lower bound \(g\ge b^{20}\) and the Bessel dimension estimate
therefore give
\[
     b^{11kf}\le\frac{\mathscr M}{\mathscr D}
       \le (g/b^{49/8})^{kf}\le \tfrac12(g/b^6)^{kf}.
\]
The last comparison uses \(b^{kf/8}\ge2\). This proves
\(\tau^{44}\mathscr D\le\mathscr M\) and
\(2(b^6/g)^{kf}\mathscr M\le\mathscr D\), with
\(\tau=b^{kf/4}\) on the same datum. The auxiliary factors used
in the crude bound also satisfy \(2\tau^2(b/g)^{kf}\le1\),
\(N^f\le\tau\), and \(\tau\ge b^{n+31}\), where \(n=\varrho+1\).
For these use \(g\ge b^{20}\), \(N\le b^{60n}\) and
\(k\ge1000(2n)^9\).

\subsection{Compatible orbits, cutoff and real frame bounds}
\label{sec:trace-frame-bounds}

\subsubsection{Compatible frame orbits}
\teamanchor{proof.weighted-compatible-orbits}%
\leavevmode\teamanchor{proof.gram-orbit-expansion}%
For a rational term
\(\gamma\) over \((c,s,c')\), put
\(B=U\cap\gamma U\gamma^{-1}\) and
\(\Lambda=U_c\cap\gamma U_{c'}\gamma^{-1}\).
After joining the cutoff integrals in its class-unipotent double
orbit, the quotient of integration is
\(\Lambda\backslash G_\infty\).
The intersection \(B\) is a unipotent group over \(F\). Since
\(\Lambda\) is its rational intersection with a compact open subgroup
at the finite places, it is arithmetic after restriction of scalars.
An arithmetic subgroup of a unipotent group is cocompact
\cite[\S2, before (2.19), arXiv:1106.2149v1, p.~10]{p2miller-schmid-decay}.
Thus \(\Lambda\backslash B_\infty\) is compact. The left \(B_\infty\)
action on the integrand gives the ratio of the two Bessel characters.
This character is trivial on \(\Lambda\). If the two finite
characters disagree on any rational element of \(B\), the product
formula gives a nontrivial ratio on \(B_\infty\).
Disintegrating the absolutely convergent integral over
\(\Lambda\backslash B_\infty\) then gives zero by translation on
this compact quotient. We can therefore restrict the rational
orbits to the pairs with agreeing characters.

For such a pair let \(f_0,\ldots,f_{\varrho}\) be \(e_0,\ldots,
e_{\varrho-1},z\), and write \(f'_i=\gamma f_i\).
Let \(X_i,X_i'\) be their spans through index \(i-1\).
Suppose that a common vector has leading coefficients
\(c,c'\ne0\) at indices \(i,i'<\varrho\). Denote the vector by \(u\).
For \(y\) perpendicular to \(X_{i+1}+X_{i'+1}'\), the isometry
\[
 v\longmapsto v+h(v,y)u-h(v,u)y+\ell\, h(v,u)u,
 \qquad \ell+\bar\ell=-h(y,y),
\]
belongs to both flag unipotents. Here \(h\) is linear in its first
argument. The sum of its simple entries for the first flag is
\(c\,h(f_{i+1},y)\). Earlier simple entries vanish by the
orthogonality imposed on \(y\), and later entries vanish by the level
of \(u\). The second flag gives \(c'\,h(f'_{i'+1},y)\).
The common finite character is \(\chi_f\). The character equality holds
on replacing \(y\) by every \(E\)-multiple of \(y\). The field
\(E\) is dense in its finite adeles, so a nonzero difference of the
two simple-entry sums would contradict the nontriviality of this
additive character. Thus
\[
 c f_{i+1}-c'f'_{i'+1}\in X_{i+1}+X'_{i'+1}.
\]
The common vector at the next pair of levels has the same leading
coefficients. Iterating reaches the terminal index on both sides
at once, since reaching it on just one side would make the same
vector both negative and isotropic. At that index equality of the
norms \(-Nc\bar c\) and \(-Nc'\bar c'\) gives \(c\bar c=c'\bar c'\).

Write \(X=X_{\varrho}\), \(X'=X_{\varrho}'\) and \(I=X\cap X'\).
At a real place \((X'+Ez')^\perp\) is positive semidefinite with
radical \(X'\), where \(z'=\gamma z\).
If a common vector occurs, let \(j\) be the first level with
one. The lifted common vectors from \(j\) through \(\varrho-1\)
are independent, and the intersection \(I\) meets \(X_j\) and
\(X'_j\) trivially. Hence \(X=X_j\oplus I\) and
\(X'=X'_j\oplus I\). The terminal common vector gives
\(z'-\zeta z\in X+X'\) with \(\zeta\bar\zeta=1\).
A vector of \(X_j\) perpendicular to \(X'_j\) is also perpendicular
to \(I\) and hence to \(X'\). The terminal relation makes it
perpendicular to \(z'\). Its isotropy then puts it in \(X'\), by
the positive semidefinite description. Thus it is zero and the
leading frame minor of size \(j\) is nonzero. The convention for
size zero is \(1\).

If \(X+Ez\) and \(X'+Ez'\) have zero intersection, their cross
pairing \(Z\) is nonsingular. A vector in its left kernel has
nonpositive norm as an element of \(X+Ez\). Since it is in
\((X'+Ez')^\perp\), it must have zero norm and belong to \(X'\).
It also belongs to \(X\), and hence is zero. For a pair with
zero discriminant the equation
\(|\det Z|^2=N^2|\det Z_{\varrho}|^2\) now gives a nonsingular
pairing between \(X\) and \(X'\). Their joint span is hyperbolic.
Project \(z,z'\) orthogonally onto its complement. We subtract
only an element of \(X\) from \(z\) and an element of \(X'\) from
\(z'\), so the projections have norm \(-N\).
The vanishing discriminant makes their joint Gram matrix singular
by \eqref{eq:trace-augmented-gram}. The complement has negative
index one. Subtracting a
multiple of the first projected vector from the second then gives
an isotropic vector in a positive definite space, so the two
projections are proportional. This gives a nonzero intersection of
the augmented spans. Consequently every compatible pair with
zero discriminant has a first common level \(j\le\varrho\),
with common leading coefficients \((\zeta,1)\) at every
level from \(j\) on and with the leading minor of size \(j\) nonzero.

At depth zero the relations make \(\gamma\) upper triangular on the
entire augmented frame, with constant frame diagonal \(\zeta\).
The class representatives fix the frame, and the lattice change
preserves its lines with the same scale on both sides of a term
position. Thus the multiplier on its first vector is still
\(\zeta\). Integrality of the position gives
\(\zeta\in\mathcal O_E\). For a position in \(JG_i\), its component
away from \(G_i\) fixes that first vector, so \(\zeta\) reduces to
one at a chosen place above \(g_{1-i}\). At this split place the
completion is \(\mathbf Q_{g_{1-i}}\) and its principal units are
torsion-free since \(g_{1-i}\) is odd. The norm-one algebraic
integer \(\zeta\) is a root of unity, so it equals one.
The upper unitriangular frame condition then puts \(\gamma\) in
the Bessel subgroup \(S(F)\).

\paragraph{The class cutoffs in the frame box.}
\teamanchor{proof.weighted-box-cutoff}%
Write \(a=\varrho\), \(n=a+1\), \(B=b^{2n^2}\), and
\(\theta=b^{6n+2}\). Let \(\Gamma_c=U_c\) be the rational class-unipotent
group at level \(g\), and \(\Gamma_c^0=U_c^0\) its subgroup fixing the
frame \(\mathbf f=(e_0,\ldots,e_{a-1},z)\) pointwise. At the real places
use the normalized frame with scales \(s_{vh}=\kappa_v^{a-h}/\sqrt N\)
for \(0\le h\le a\). The set \(\mathrm{Box}\) consists of the points \(y\)
whose inverse frame vectors have length at most \(B\) at every place
and for which the local size is at most \(\theta\). Both conditions
are left invariant under \(U_\infty^0 H_{0,\infty}\).

The rectangular coordinates in the
\hyperlink{proof.weighted-unipotent-covolume}{class-unipotent fibre}
give an element of \(\Gamma_c\) with rational frame action
\(1+gN x E_{ih}\) for every \(i<h\le a\) and \(x\in\mathcal O_E\),
using the single free entry \(gN x\) in row \(i\) of column \(f_h\).
The hyperbolic coordinates are integral in the class basis and the
marked coordinate has denominator dividing \(N\), so the row
divided by \(g\) is integral in that basis. The skew entry can be
chosen as in the fibre computation.
In the real frame the same entry is multiplied by \(s_{vh}/s_{vi}\),
of absolute value at most one. In the ordinary Euclidean norm on
\(\mathbf C^f\), the trace dual of \(\mathcal O_E\) is
\(2\mathfrak D_E^{-1}\). Its shortest length is at least \(2/b\),
since \(\mathfrak D_E=(\varpi)\), \(|\Phi_v(\varpi)|\le b\), and a
nonzero algebraic integer has some conjugate of absolute value at
least one. In real dimension \(2f\), the
\hyperlink{proof.euclidean-covering-transference}{transference bound}
therefore gives \(\mu(\mathcal O_E)\le fb/2\le b^3\).

At an arbitrary \(y\), choose \(u_v\in U_v\) with
\(\|u_vy_v\|_{\rm op}\le\operatorname{size}(y_v)\), by the definition
of the size with the additive one. Starting with the frame matrices
of \(u_v\), multiply on the right by the preceding rational shears,
processing row indices from largest to smallest. A shear at \((i,h)\)
changes that entry by \(gN(s_{vh}/s_{vi})\Phi_v(x)\), and changes no
entries in lower rows. Approximation in \(\mathcal O_E\) at once over
all \(v\) leaves absolute value at most \(gN b^3\le b^{60n+26}\) in
each processed entry. For the resulting \(q\in\Gamma_c\), the inverse
frames of \(q^{-1}y\) have lengths at most
\(b^{60n+27}\operatorname{size}(y_v)\) at \(v\). This follows by
applying \((u_vy_v)^{-1}\), whose operator norm equals that of
\(u_vy_v\), to the columns of the frame matrix of \(u_vq_v\).

Let \(\mathcal F_c(y)\) be the left \(\Gamma_c^0\)-cosets of
\(t\in\Gamma_c\) for which \((ty)_v^{-1}\mathbf f\) obeys these last
length bounds. This is a finite nonempty set. Finiteness follows by
applying \(y_v\) to the bounded columns. The resulting matrices have
bounded frame coefficients at every embedding, and the rational
coefficients along the isotropic rows are integral in the class
chart, which fixes those rows and the frame. Equal frame matrices
give the same coset. Put
\[
 \omega_c(y)=\frac{{\bf1}_{[1]\in\mathcal F_c(y)}}{|\mathcal F_c(y)|}.
\]
This measurable weight lies in \([0,1]\).
Left translation by \(U_\infty^0H_{0,\infty}\) preserves the
inverse frame used in the test and preserves size.
For \(t\in\Gamma_c\) the cosets counted at \(ty\) are the cosets
counted at \(y\) right translated by \(t^{-1}\). Thus
\(\sum_{t\in\Gamma_c^0\backslash\Gamma_c}\omega_c(ty)=1\).
When \(\omega_c(y)>0\) and the cut holds at \(v\), the inverse frame
lengths at that place are at most \(b^{66n+29}\le B\).
Choose a measurable partition cutoff \(p_c\) for the discrete left
action of \(\Gamma_c^0\) on \(G_\infty\). For example, the indicator
of a measurable fundamental section is such a cutoff. Take
\(\beta_c=p_c\omega_c\). Summing first within the left cosets shows
\(\sum_{t\in\Gamma_c}\beta_c(ty)=1\). Thus \(\beta_c\) gives the
periodization and fibre integral \(\nu\) of the Poincar\'e unfolding.

\paragraph{Separation of the rational frames in the cutoff.}
\teamanchor{proof.weighted-cut-frame-packing}%
Let \(n=\varrho+1\), \(B=b^{2n^2}\), and write \(f_0,\ldots,f_{\varrho}\)
for the augmented frame, with \(f_{\varrho}=z\).
Consider two rational terms in the same residue count after their
class-unipotent reductions into the cutoff box. Write \(\gamma\)
for their relative rational isometry, and \(y_v\) for the real
coordinates of the first reduced term. Use the supremum, over \(v,a\),
of Euclidean distance between corresponding vectors
\(y_v^{-1}f_a\) and \(y_v^{-1}\gamma_v f_a\). If this distance is
less than \((NB)^{-1}\), the two rational frames coincide.

Indeed the class representatives preserve the frame. The relative
integral term position consequently makes every frame pairing
\(h(f_b,\gamma f_a)\) an algebraic integer: in the class lattice
chart these are entries of the product of its integral Gram matrix
and an integral isometry. The entries of \(\gamma f_a\) along the
first \(\varrho\) coordinate rows are integral as well, since the
class change acts on the middle block and fixes those coordinate
rows and the marked frame. In the normalized real frame,
the scale at \(f_a\) is \(s_{va}=\kappa_v^{\varrho-a}/\sqrt N\),
with \(1\le|\kappa_v|\le b^{23}\).
The real Gram matrix has operator norm one. Pairing the difference
of the two vectors with \(y_v^{-1}f_b\), of length at most \(B\),
bounds each conjugate of
\(h(f_b,\gamma f_a)-h(f_b,f_a)\) by \(NB\) times their distance.
The factor \(N\) covers \(1/|s_{va}s_{vb}|\).
An algebraic integer whose absolute values at all embeddings are
less than one vanishes, by its norm. All these pairings agree.

The pairings with the isotropic frame and with \(z\) fix the dual
frame coordinates and the \(z\)-coordinate. Unitarity now makes
the component of \(\gamma f_a-f_a\) in the definite middle space
have norm zero. Thus this difference lies in the isotropic span.
For fixed \(a\), recover its coordinates there starting with the
last one. In the normalized frame the coefficient at \(e_i\) is
\((s_{va}/s_{vi})\Phi_v((\gamma-I)_{i,a})\), where the index \(a\)
on the right denotes the frame column. As \(y_v\) is in the cut,
choose \(u_v\in U_v\) with
\(\|u_v y_v\|_{\mathrm{op}}\le b^{6n+2}\). The \(i\)-th row of
the upper unitriangular action of \(u_v\) reads precisely that
coefficient once the later coefficients vanish. Hence
\[
 |\Phi_v((\gamma-I)_{i,a})|
 \le b^{23\varrho+6n+2}
       \,\|y_v^{-1}\gamma_v f_a-y_v^{-1}f_a\|
 <1 .
\]
Here \(b^{23\varrho+6n+2}\le NB\) for sufficiently large \(x\).
The norm argument and integrality finish the descending induction.

Translate one frame to the origin in the real subspace containing
the differences, of dimension \(D\le2rnf\) in the unrestricted
count. The resulting centres lie in a norm ball of radius \(2B\).
Their open balls of radius \(1/(2NB)\) are disjoint, so comparison
of Lebesgue volumes bounds their number by
\((1+4NB^2)^D\le b^{6n^2D}\), since \(N\le b^{60n}\) and \(n\)
tends to infinity. For two reduced terms with the same source
class and residue, the relative finite position is the quotient
of their two integral positions and belongs to \(K(g)\). When
their frames coincide, the relative term fixes the augmented frame.
The \hyperlink{proof.weighted-class-freeness}{class freeness argument}
gives the same target class and puts that term in \(U_{c'}^0\).
The boxing corrections are themselves class unipotents.

For the version with a right translate \(x\in G_\infty\), fix the
source class, residue and \(t\). Group the eligible rational terms
by right multiplication by \(U_{c'}\) for each target class \(c'\).
This leaves the finite position modulo \(K(g)\) fixed and leaves the
test \(\gamma^{-1}tx\in\mathrm{InCut}\) invariant. Within each such
orbit the weights \(\beta_{c'}(\gamma^{-1}t)\), evaluated at the
unshifted arguments, sum to one, or at most one for a restricted
term set. Choose a representative of the full orbit with
\(\omega_{c'}(\gamma^{-1}tx)>0\), using the partition at the shifted
argument. Its inverse frame \((tx)^{-1}\gamma\mathbf f\) lies in the
box. Distinct orbits have distinct boxed frames by the class freeness
and the relative-position argument above. The separation and volume
comparison on these frames bounds the total weight by \(b^{12rn^3 f}\)
for every \(x\).

\paragraph{The full and cut relative traces.}
\teamanchor{proof.weighted-cut-energy}%
For the normalized unfolding write $a=\varrho$, $n=a+1$, $r=k+2a+1$, and
$d_W=\prod_v |I_v|$, so $C=|\mathrm{Cl}|d_W$. For a family $B$ of
matrix blocks put
\[
 \|B\|_\Omega=\nu^{-1}
     \biggl(\sum_{s\in\Omega,c,c'}\|B(c,s,c')\|_{\rm HS}^2\biggr)^{1/2}.
\]
All the residue sums use counting measure. The norm of the tensor
formed from two product Bessel vectors is the product of their norms.
For the cut pair \(W_v,W_v^\flat\) use the
\hyperlink{proof.weighted-bessel-tail-truncation}{real majorant and decay}
\eqref{eq:weighted-bessel-cut-majorant}--\eqref{eq:weighted-bessel-cut-decay}.
Write \(M_v=A_v\) and \(m_v=\mu_v\) for the \(U_v\)-invariant
majorant of the full and cut vector norms and its finite positive
measure in the prescribed quotient Haar at \(v\).
Here \(\mathrm{InCut}_v=\{\operatorname{size}\le R\}\) as in the
\hyperlink{proof.weighted-poincare-realization}{absolute periodization}.

Write $M(t)=\prod_v M_v(t_v)$ and let $K_\gamma(t)$ and
$K_\gamma^\flat(t)$ be the full and cut integrands before their two
class cutoffs. If the two tensors differ, some local vector differs
at $t_v$ or at $(\gamma^{-1}t)_v$. Hence
\[
 \|K_\gamma(t)-K_\gamma^\flat(t)\|_{\rm HS}
 \le 2b^{-3r^3 f}M(t)M(\gamma^{-1}t).
\]
At fixed $c,s,t$ and right translate $x\in G_\infty$, the sum of
$\beta_{c'}(\gamma^{-1}t)$ over $(c',\gamma)$ with
$\gamma^{-1}tx\in\mathrm{InCut}$ is at most $b^{12rn^3 f}$ by the
\hyperlink{proof.weighted-cut-frame-packing}{weighted frame count}.
Integrate this count against $\prod_v m_v$ using the majorant of
$M(\gamma^{-1}t)$. The integral of $\beta_c(t)M(t)$ is
$\nu\prod_v\int_{U_v\backslash G_v}M_v$ by the class cutoff partition
and the unipotent covolume. Thus for every $c,s$ and any term set $T$,
\[
 \sum_{c'}\|A_T(c,s,c')-A_T^\flat(c,s,c')\|_{\rm HS}
 \le 2\nu d_W b^{(12rn^3-r^3)f}
 \le \tfrac12\nu b^{-k^3 f}.
\]
For the last inequality use $d_W\le b^{2kf}$ and $r^3-k^3\ge r^2$.
On the large squares $12rn^3+2k+2=o(r^2)$ since $n=O(\sqrt x)$.
The square of the sum in $c'$ bounds the sum of the squares. Since
$|G|\le g^{r^2 f}\le b^{23r^2 f}$ and
$|\mathrm{Cl}|\le \mathscr D=|J|C$, we get
\begin{equation}
 \label{eq:weighted-cut-energy-error}
 \|A_T-A_T^\flat\|_\Omega^2\le b^{-40}\mathscr D.
\end{equation}
Here $2k^3-23r^2\ge 2k^2(k-46)\ge40$ by $r\le 2k$ and $k\ge47$.
The bound also proves convergence of the difference with these
weights. Absolute convergence of the two amplitude sums permits
their use on every term set in the unfolding.

\paragraph{The Haar measures on the two real unipotent groups.}
Work at a fixed infinite place in the normalized frame. Write \(m=\varrho\),
\(n=m+1\), \(k=\dim X_0\), and \(r=k+2m+1\), and order the blocks as
\((e,X_0,z,e^*)\). Use the Euclidean operator norm, so \(g^{-1}=Jg^*J\) gives
\(\|g^{-1}\|=\|g\|\). Write \(F=(e_0,\ldots,e_{m-1},z)\) for the
frame matrix. In the \hyperlink{proof.weighted-real-gram-section}{Gram
section coordinates} the frame stabilizer is \(U^0H\), with
\(H=U(X_0)\) and \(U^0\) parametrized there by \((B,A_{\rm Gr})\).
For the tube write \(A=-B^*\) and \(S=A_{\rm Gr}\). This linear
change has absolute real determinant one, and the \(e,e^*\)
block is \(S-AA^*/2\).

Multiplication of \(u(A,S)\) and \(u(B,V)\) adds \(A,B\) and replaces the
second coordinate by \(S+V+(BA^*-AB^*)/2\). Inversion negates \(A,S\).
Use Lebesgue measure \(dS\) in the entries \(S_{ab}\in\mathbf C\) for
\(a<b\) and \(\operatorname{Im}S_{aa}\in\mathbf R\). The change from
real skew coordinates is
\[
 (c_{ab},c_{ba})\longmapsto
 \bigl((c_{ab}-c_{ba})/\sqrt2,\ (c_{ab}+c_{ba})/\sqrt2\bigr)
 \quad(a<b),\qquad c_{aa}\longmapsto\operatorname{Im}S_{aa}.
\]
All these maps have absolute determinant one. At fixed \(A\) the free
entries of \(S-AA^*/2\) differ from those of \(S\) by a translation.
The prescribed Haar measure \(du_0=dA\,dS\) is therefore invariant
under the displayed left and right multiplications.

The frame action \(uF=FQ(u)\) of \(U\) has kernel \(U^0\) and image the
upper unitriangular \(n\)-by-\(n\) group. For
\(Q=\left(\begin{smallmatrix}a&v\\0&1\end{smallmatrix}\right)\)
use the frame lift \eqref{eq:weighted-split-frame-lift}
fixing \(X_0\), taking \(e\) to \(ea\), \(z\) to \(z+ev\),
and \(e^*\) to \((e^*+zv^*+evv^*/2)a^{-*}\). Here \(C^{-*}=(C^*)^{-1}\)
for any invertible matrix \(C\). Its conjugation action on \(U^0\) sends
\((A,S)\) to \((aA,aSa^*)\). Both maps preserve the displayed Lebesgue
measures since \(a\) is unipotent and the corresponding linear maps
are unipotent. Multiplication on either side in the upper unitriangular
group is triangular in the entries ordered by superdiagonal distance
and has diagonal one. The product \(dQ\,du_0\) under
\((Q,u_0)\mapsto u_0\widetilde Q\) is therefore Haar on \(U\)
and agrees with the prescribed product measure. It also gives
Lebesgue in the full free entries. In fact the \(e,e^*\) block of
\(u(A,S)\widetilde Q\) is
\((S-AA^*/2+vv^*/2)a^{-*}\). For fixed \(A,Q\), right multiplication
by \(a^{-*}\) is a shear, triangular in descending column order in
each free upper row, with coefficient one on each complex entry
and on the imaginary diagonal.
The remaining free entries are \(A\) and the strict upper entries of \(Q\).
Here \(dQ\) is \(d\Re\,d\Im\) in each free complex entry.

Write \(dy,dh,c_G\) for the filling Haar, the probability Haar
on \(H\), and the constant in the
\hyperlink{proof.weighted-real-gram-measure}{Gram density formula}.
Write \(d\dot y\) for the quotient disintegration of \(dy\) by the
just computed \(du\) on \(U\).
The local data are read after the diagonal basis change. At place \(v\)
the frame scales are \(s_{va}=\kappa_v^{m-a}/\sqrt N\), with the
reciprocal scales on \(e_a^*\) and the unscaled \(X_0\). The integral
coordinates and rational term are transported before taking operator
norms, free entries, and Gram pairings. In particular the term
\(\gamma\) of the real calculation is the rescaled image of the
rational term. Each leading principal Gram determinant of order \(j\) gains
\(\prod_{a<j}|s_{va}|^2\) from row and column scaling. The last scale is
\(1/\sqrt N\), so the rational discriminant
\(|D_n|^2-N^2|D_m|^2\) has common factor
\((\prod_{a<n}|s_{va}|^2)^2\) in the rescaled real discriminant.
This is also the frame and Haar used by the full vector in the normalized
Poincaré map.

\paragraph{A compact tube with a bound on its fibres.}
\teamanchor{proof.weighted-real-cell-tube}%
For \(u=u(A,S)\) set \(L(u)=\max(\|A\|,\|S\|^{1/2})\).
The group law gives \(L(uu')\le L(u)+L(u')\), since the central
correction has norm at most \(\|A\|\|B\|\). Also \(L(u^{-1})=L(u)\).
The dilations \((A,S)\mapsto (\lambda A,\lambda^2 S)\) multiply \(du_0\)
by \(\lambda^{D_0}\), \(D_0=2m(k+m)\le r^2\), and multiply \(L\) by
\(\lambda\). This includes \(m=0\), when \(U^0=\{1\}\) with mass one.

For \(T\ge8r\), put \(R=r^2T^2\), \(\Omega=\{L\le R\}\) and
\(A_T=\Omega B(T)\), where \(B(T)=\{y\in G_1:\|y\|\le T\}\).
The closed coordinate box \(\Omega\) and the closed norm ball \(B(T)\)
are compact. The box has finite positive \(du_0\)-measure. On it,
\(\|u\|\le1+2R+3R^2/2\le5R^2\), so
\[
 A_T\subset B(5r^4T^5)\subset B(T^9)\subset B(T^{20n}).
\]
If the fibre over \(y\) is nonempty, fix \(u_0y=\omega_0z_0\) with
\(\omega_0\in\Omega\) and \(z_0\in B(T)\), and set \(q=\omega_0^{-1}u_0\).
For another \(uy=\omega z\) in the fibre, \(uq^{-1}=\omega zz_0^{-1}\).
Here \(zz_0^{-1}\in U^0\) and its norm is at most \(T^2\).
For any \(u(A,S)\) of norm at most \(T^2\), its \(A\)-block and the
skew part \(S\) of its \(e,e^*\)-block have norms at most \(T^2\),
so \(L(u)\le T^2\). Right translation by \(q^{-1}\), followed by
homogeneous scaling of the box, gives
\[
 \int_{U^0}{\bf1}_{A_T}(uy)\,du_0
 \le (1+1/r^2)^{D_0}\operatorname{vol}_{U^0}(\Omega)
 \le e\,\operatorname{vol}_{U^0}(\Omega)
 \le T\,\operatorname{vol}_{U^0}(\Omega).
\]
An empty fibre has mass zero.

\paragraph{Geometry of the real frame box.}
\teamanchor{proof.weighted-real-cell-contraction}%
Fix \(\gamma\) with \(Z=F^*J\gamma F\) and
\(\mathfrak g=|\det Z|^2-|D_m(Z)|^2>0\). Use the notation
\(\operatorname{Box}(\rho)=\{y:\|y^{-1}f_a\|\le\rho\text{ for all }a\}\)
and \(\operatorname{size}(y)=\inf_{s\in UH}(\|sy\|+1)\). Suppose
\(\operatorname{Box}(\rho)\cap\gamma\operatorname{Box}(\rho)\ne\emptyset\),
with \(\rho\ge b\ge8r\). This gives \(|Z_{ab}|\le\rho^2\) by taking the
pairings after a common isometry. The determinant bound
\(\mathfrak g\le(n\rho^2)^{2n}\) implies \(M_2\ge\rho\) for
\[
 M_2=\rho^{9n}/\mathfrak g,\quad P_2=M_2^{9n},\quad T_2=P_2^5,
 \quad P=P_3=T_2^n,\quad c_2=c_G(\mathfrak g/2)^{k-1}.
\]
Also \(M_2^{-1}\le\mathfrak g\) and \(P\ge b^5\). The sign condition
holds at each real place of a rational term of nonzero discriminant.
Indeed \eqref{eq:trace-augmented-gram} in the normalized frame
with \(N=1\) gives determinant \((-1)^n\mathfrak g\) on
\((F,\gamma F)\).
When the pair Gram is nonsingular its negative index is \(n\): the
ambient negative index is \(n\), and inside the pair span the negative
vector \(z\) and the \(m\)-dimensional totally isotropic subspace in
\(z^\perp\) force at least \(n\).

More generally, let \(M\ge8n\), \(|Z_{ab}|\le M^2\),
\(\mathfrak g(Z)\ge M^{-1}\) and \(L_*\ge M^{9n}\). For
\(\|Z'-Z\|<L_*^{-6}\), the two matrix norms are at most \(M^3\).
By column multilinearity the determinant of a principal block of order
\(j\ge1\) changes by at most \(j M^{3(j-1)}\|Z'-Z\|\).
The total change in \(\mathfrak g\) is at most
\(4nM^{6n-3}L_*^{-6}\le M^{-1}/2\) (the order-zero minor is constant).
Hence \(\mathfrak g(Z')\ge\mathfrak g(Z)/2\).
The singular values and the last cofactor now show that
\[
 \|Z'\|,\quad\|(Z')^{-1}\|,\quad
 \bigl(1-|((Z')^{-1})_{nn}|^2\bigr)^{-1/2}
 \ \le\ L_* .
\]
Indeed \(|\det Z'|\ge(2M)^{-1/2}\), which bounds the inverse norm
by \(\sqrt{2M}\,M^{3n-3}\). The last quantity is
\(|\det Z'|/\sqrt{\mathfrak g(Z')}\), at most \(\sqrt{2M}\,M^{3n}\).
The inverse estimate also applies directly to a matrix whose entries
and discriminant satisfy the original bounds with \(M\).

Use the \hyperlink{proof.weighted-real-gram-section}{explicit
Gram section}, with \(E=p,\ D=p_0,\ Q=Z^{-1},\ \Delta=\Lambda\),
\(A=T_Z,\ A'=T_{Z^*}\), and \(S_Z=X_Z=\gamma_ZF\). Its column
identities give
\[
 \gamma_ZF'=(FQ^*-S_ZA')\Delta^{-1},\qquad
 \gamma_Z^{-1}F(Z^*)^{-1}=FA'+F'\Delta .
\]
On a region where the three displayed bounds hold with \(L_*=P\ge8\),
we have \(\|A\|,\|A'\|\le2P^2\), \(\|S_Z\|\le3P^3\), and
\(\|\gamma_Z\|\le 11P^6\le P^{12}\). For a real matrix coordinate
direction, \(dQ=-Q(dZ)Q\) has norm at most \(P^2\). Differentiation
gives \(\|dA\|,\|dA'\|\le2P^3\), \(|ds|\le P^3\),
\(|d(s^{-1})|\le P^5\), and \(\|dS_Z\|\le6P^4\).
In the formula for \(\gamma_ZF'\), the derivative before differentiating
\(\Delta^{-1}\) has norm at most \((P^2+18P^6)P\), and differentiation
of \(\Delta^{-1}\) costs at most \((P+6P^5)P^5\).
Thus the derivative of \(\gamma_Z\) itself is at most
\(32P^{10}\le4P^{18}\) in each real coordinate.

The pair \((F,\gamma F)\) has the same Gram as \((F,\gamma_ZF)\).
Their Gram is nonsingular and has signature \((n,n)\). The isometry
matching the two pairs extends by a unitary map between the positive
orthogonal complements. It thus gives \(s_1\in U^0H\) with
\(s_1\gamma_ZF=\gamma F\), and \(s_2=\gamma^{-1}s_1\gamma_Z\)
also fixes the frame. Hence \(\gamma=s_1\gamma_Zs_2^{-1}\).
Choose \(h,v\) independently with laws \(dh\) and
\(\left.du_0\right|_\Omega/\operatorname{vol}_{U^0}(\Omega)\),
where \(\Omega\) is the tube box for \(T=T_2\).
Set \(t=s_2(vh)^{-1}\) and \(A_2=A_{T_2}\).

For these choices, suppose \(y\in\operatorname{Box}(\rho)\) and
\(\operatorname{size}(\gamma t y)\le\rho\). Put \(y_0=(vh)^{-1}y\).
Then \(y_0^{-1}F=y^{-1}F\), and
\(\operatorname{size}(\gamma_Zy_0)=\operatorname{size}(\gamma t y)\)
by the left \(UH\)-invariance of size. By its definition, some
\(u\in U\) satisfies \(\|u\gamma_Zy_0\|\le\rho\): approximate the
infimum of \(\|s\gamma_Zy_0\|+1\) to get \(\|s\gamma_Zy_0\|<\rho\),
then remove the Euclidean-unitary left \(H\)-factor. If
\(u^{-1}F=F C'\), then \(Z'=F^*J u\gamma_Z F=(C')^*Z\).
Since \(C'\) is upper unitriangular, left multiplication by \((C')^*\)
preserves every leading principal determinant. By the two frame bounds,
\(|Z'_{ab}|\le M_2^2\), and therefore \(\|(Z')^{-1}\|\le P_2\).
We have
\[
 y_0^{-1}\gamma_Z^{-1}F(Z^*)^{-1}
   =(u\gamma_Zy_0)^{-1}F((Z')^*)^{-1}.
\]
The right side has norm at most \(M_2P_2\) because \(F\) is an orthonormal
column inclusion. By the inverse section formula and \(\|A'\|\le2P_2^2\),
each \(\|y_0^{-1}e_a^*\|\) is at most
\(M_2P_2+2\sqrt n M_2P_2^2\le P_2^3\).
In the negative eigenspace of \(J\) the orthonormal basis
\((e_a-e_a^*)/\sqrt2,z\) gives
\(\|y_0^{-1}|_{J=-1}\|\le \sqrt{2n}P_2^3\).
The negative-projection identity \eqref{eq:weighted-unitary-negative-projection},
with \(P_-\) the projection onto
this eigenspace, bounds \(\|X\|^2\) by \(1+2\|X|_{J=-1}\|^2\).
It follows that
\(\|v^{-1}y\|=\|hy_0\|=\|y_0^{-1}\|\le5\sqrt{2n}P_2^3\le T_2\).
In particular \(y\in A_2\).

\paragraph{Evaluation at the section and the full-vector contraction.}
Use the full normalized \(W\), \(d=|I_v|\), and \(\delta=\deg_v\).
The input from the Bessel estimates is
\(\int_{U\backslash G_1}\|W\|^2d\dot y=d\), with the unitary left
\(UH\)-law for \(W\) and its right derivative words \(W_w\).
For \(P\ge b^5\) their Schur estimate, in the same Haar, is
\[
 \int_{U\backslash G_1}\Big\|\int_{G_1}\psi(y)W_w(gy)dy\Big\|^2 d\dot g
 \le P^{2|w|}(d/\delta)\int_{G_1}|\psi|^2\,dy,\qquad |w|\le2n^2.
\]
Use the \hyperlink{proof.weighted-real-gram-measure}{Gram inequality}
with a single left compact variable outside all integrations.
The density on the open cell is
\(c_G\mathfrak g(Z')^{k-1}dZ'\,dh\,dv_0\,du_0\), where \(dv_0=du_0(v)\)
and \(dZ'\) is coordinate Lebesgue measure.

Let \(\Phi\ge0\) be Borel, with
\(\int_{U^0}\Phi(ug)du_0\le K\) for each \(g\). Suppose that whenever
\(\Phi(g)\) and \(\Phi(sg)\) are nonzero, with \(s\in U\), every
free entry of \(Q(s)\) has modulus at most \(R_*\ge1\). For any
nonnegative left-\(U\)-invariant \(w\) one has
\[
 \int_{G_1}\Phi(g)w(g)\,dg
    \le K(2R_*)^{2n^2}\int_{U\backslash G_1}w(g)\,d\dot g.
\]
On each orbit meeting the support, use a point in the support as origin
by right translation in its \(U\)-integral. In the decomposition
\(s=u_0\widetilde Q\) the \(U^0\)-fiber has integral at most \(K\) and
the upper entries range over discs of radius \(R_*\). Their product
volume is \((\pi R_*^2)^{n(n-1)/2}\le(2R_*)^{2n^2}\).
Integrate on the quotient with \(d\dot g\).

Let \(\psi\) be integrable and supported in \(B(P^{20})\).
For \(v\in V_P=U^0\cap B(P^{20})\), \(h\in H\), evaluate the convolution
at \(g=\gamma_{Z'}(vh)^{-1}\). The cube
\(Z+[0,P^{-8}]^{2n^2}\) in the real and imaginary entries lies in
\(\mathcal Q=\{Z':\|Z'-Z\|<P^{-6}\}\), since its operator radius is at
most \(2nP^{-8}\). The discriminant throughout this region is at least
\(\mathfrak g/2\). In a cube direction \(X=g^{-1}\partial g\) has norm
at most \(4P^{70}\) from the section bounds and \(\|vh\|\le P^{20}\).
The derivative of \(W_w(gy)\) uses \(y^{-1}Xy\). For each term in
\((y^{-1}Xy)_{ab}\), absorb
\((y^{-1})_{ac}y_{db}/P^{40}\) in \(\psi\) and retain the coefficient
\(P^{40}X_{cd}\), of modulus at most \(P^{112}\). The absorbed factor
has modulus at most one on the support.

Include the modified tests and derivative words in the convolution
family. Differentiation under the integral is valid by continuity of
the derivatives on the compact domains and integrability of the test.
Each first derivative is a sum of at most \(r^4\) members of one higher
word length, with the stated coefficient bound.
For a one-dimensional interval of length \(\varepsilon=P^{-8}\),
the fundamental theorem of calculus and Cauchy--Schwarz give
\[
 \|f(0)\|^2\le \tfrac{2}{\varepsilon}\int_0^\varepsilon\|f(x)\|^2 dx
                +2\varepsilon\int_0^\varepsilon\|f'(x)\|^2 dx .
\]
Integrate in \(h,v\) and the other current coordinates, and at each
step bound the resulting integrals by their maximum over the permitted
members. This costs at most
\(2P^8(1+r^8P^{224})\le P^{241}\) per coordinate, and uses only first
derivatives of family members and words of length at most \(2n^2\).

To bound each resulting cube integral, insert a nonnegative Borel
factor \(\beta(g)\) with \(\int_{U^0}\beta(ug)du_0=1\).
For instance take \(e^{-\|g\|^2}\) divided by its \(U^0\)-orbital
integral. This denominator is positive and finite, since
\(\|ug\|\ge\|u\|/\|g^{-1}\|\) and \(L(u)\le\|u\|\), with the polynomial
volume growth proved above. It is constant on the left \(U^0\)-orbit.
Multiply by \({\bf1}_{\{g:F^*JgF\in\mathcal Q\}}\) to define \(\Phi\).
The Gram and the squared norm of each convolution are left
\(U^0H\)-invariant. Thus the \(u\)-integral in the Gram lower bound
removes \(\beta\). Every chart integral for fixed \(h_0\) is at
least \(c_2\) times the corresponding cube integral over
\(H\times V_P\), so the same lower bound holds for its infimum and
therefore for the Haar integral.

For the reverse estimate on this Haar integral, the unfolding bound
applies with \(K=1\) and \(R_*=P^2\). Indeed, for \(s\in U\) and two
Gram matrices from \(\mathcal Q\),
\[
 F^*JgF=Q(s)^*F^*JsgF .
\]
The Gram norm and inverse norm bounds give \(\|Q(s)\|\le P^2\).
Hence unfolding and Schur bound the Haar integral by
\((2P^2)^{2n^2}P^{4n^2}(d/\delta)\int|\psi|^2\).
With the coordinate evaluation cost this is bounded by the power
\(P^{2000n^2}\). We obtain
\[
 c_2\int_H\int_{V_P}
 \Big\|\int\psi(y)W(\gamma_Z(vh)^{-1}y)dy\Big\|^2\,dv_0\,dh
 \le P^{2000n^2}(d/\delta)\int|\psi|^2\,dy .
\]

Now \(A_2\subset B(P^{20})\) and \(\Omega\subset V_P\).
For a bounded measurable \(\phi\), apply the section estimate to
\(\psi_j(y)={\bf1}_{A_2}(y)\phi(y)\overline{W_j(y)}\) and sum
over the \(d\) columns. The left Bessel actions of \(s_1\) and \(t\)
are unitary and independent of \(y\), so
\[
 \begin{aligned}
 \mathbf E_{h,v}
 \left\|\int_{A_2}\phi(y)W(\gamma t y)W(t y)^*dy\right\|_{\rm HS}^{2}
 &\le \int |\phi|^2\,d\nu_2,\\
 d\nu_2 &=
 \frac{P^{2000n^2}d}{\delta c_2\operatorname{vol}_{U^0}(\Omega)}
             {\bf1}_{A_2}(y)\|W(y)\|^2dy .
 \end{aligned}
\]
Use the same unfolding bound with \(\Phi={\bf1}_{A_2}\).
Now \(K=T_2\operatorname{vol}_{U^0}(\Omega)\) by the tube estimate,
and \(R_*=P^{40}\) since \(\|s\|\le\|sy\|\|y^{-1}\|\) for two points in
\(A_2\). Thus
\(\int_{A_2}\|W(y)\|^2dy\le
 T_2\operatorname{vol}_{U^0}(\Omega)(2P^{40})^{2n^2}d\).
The tube volume cancels. Using \(P=M_2^{45n^2}\) and \(M_2\ge2\) gives
\[
 \nu_2(G_1)
 \le M_2^{93600n^4+2n^2+45n}\frac{d^2}{\delta c_2}
 \le \left(\frac{\rho^{9n}}{\mathfrak g}\right)^{10^5n^4}
        \frac{|I_v|^2}{\deg_v c_G(\mathfrak g/2)^{k-1}} .
\]

In the classwise application below \(\gamma\) is read in its
normalized frame at every infinite place. The radius is
\(\rho=b^{2n^2}\), which is at least the analytic cutoff radius
\(b^{6n+2}\) since \(\varrho\ge 10^5\). Use the local tubes and
sampling laws above in the
\hyperlink{proof.weighted-large-discriminant-unfolding}{class
unfolding with a large discriminant}.

\subsection{Bounds on the cut orbital sums}
\label{sec:trace-cut-sums}

\subsubsection{The sizes of cut blocks}
\teamanchor{proof.weighted-cut-block-sizes}%
At fixed $(c,s,c')$ choose a representative of each
$U_c^0\gamma U_{c'}^0$ class, where $U_c^0$ fixes the whole frame.
Only classes with both real arguments in the frame box contribute.
Write $j$ for the level, so $0\le j\le n$, and set
$d_j=\min(j,a)$. For the position $\kappa=h_c^{-1}\gamma h_{c'}$ in
the adelic lattice chart, let $I_j(\kappa)$ be the index of the
$\widehat{\mathcal O}_E$-span of the adjoints of the first $d_j$ rows
of the frame pairing in the corresponding span for the first $a$ rows.
Write
\[
 \begin{split}
 D_j(\gamma)&=|N_{E/\mathbf Q}\det Z_j(\gamma)|/N^{2f(j-a)_+},\\
 x(\gamma)&=\prod_{v\mid\infty}|\delta(\gamma)|_v,\\
 B_j(\gamma)&=\frac{\max(x(\gamma),N^f D_j(\gamma))}
                         {I_j(\kappa) I_j(\kappa^{-1})},\\
 M_0&=|J|\,|\mathrm{Cl}|\,N^{-kf},\\
 \mathcal D_j&=\begin{cases}
            \tau^{13-32j}\mathscr D&j\le a,\\
            \mathscr M&j=n.
          \end{cases}
 \end{split}
\]
Here $\delta$ is the frame discriminant and a leading minor of
size zero is one. The indices are finite and positive. For a stable
set of level $j$, the cut amplitude norm of its block is bounded by
the sum, over its retained near representatives in the block, of
$\nu u_j(\gamma)$, where
\begin{equation}
 \label{eq:weighted-class-size}
 u_j(\gamma)=\tau^2\left(
 \frac{\mathcal D_j}{M_0 g^{2fd_j k}B_j(\gamma)^{k+1}}
 \right)^{1/2}.
\end{equation}
Only compatible residues are included in this sum. This means that
the reduced unipotent phase takes equal values at $\bar u,\bar u'$
whenever $\bar u s=s\bar u'$. The two-sided covariance multiplies
the block by the ratio of these values and gives zero when they differ.
This is a condition on the residue in addition to the character test
on a rational stabilizer.

\paragraph{Integral frame translations within a class.}
\teamanchor{proof.weighted-thin-class-lattice}%
Use \(Z=Z(\gamma)=(h(f_i,\gamma f_h))_{i,h}\) in the rational frame, and
let \(Y\) have the first \(j\) rows of \(Z\) followed by the corresponding
rows of the identity. It is invertible since its determinant is the
leading minor of order \(j\). For \(h\ge j\), the shared flag vectors in
the level condition can be combined so that the coefficients on the
moved frame from index \(j\) onward are exactly those of \(e_h\) in the
coordinate space of the frame. Indeed these trailing coefficient
vectors are unitriangular. The resulting vector belongs to the
original frame span, so its first \(j\) pairings vanish, since these
first \(j\) frame vectors are isotropic. Its moved-frame coefficients
are therefore \(Y^{-1}e_h\). In particular \(\gamma\mathbf f Y^{-1}e_h\)
has zero positive middle and dual-isotropic components. If \(j=n\)
and \(h=a\), the dual component still vanishes and the \(z\) component
is \(-1/N\), by the equation \(Z Y^{-1}e_a=e_a\). Its positive middle
component has squared length at most \(1/N\) at every embedding.
In fact, preservation of the Hermitian square gives that length
as \(1/N-N|\Phi_v((Y^{-1}e_a)_a)|^2\).

Let \(C_{c,0}\) be the finite coordinate map from \(X_0\) into the
middle block of the class lattice of \(c\). The intersection lattice
\(L_c=\{x\in X_0(E):C_{c,0}x\in\widehat{\mathcal O}_E^{k+1}\}\)
has integral Hermitian squares because the full class lattice is
self-dual. A vector of \(L_c\) whose squared length is strictly less
than one at every infinite place must be zero by the norm of its
Hermitian square.

Let \(p,p_0\) be terms of level \(j\) with the same
\(Z\) and source class \(c\), and let \(D_{\rm mid}\) be the positive middle
block of \((p-p_0)\mathbf f\). Choose isotropic row indices \(J_0\)
containing all indices less than \(d_j=\min(a,j)\), and write
\(\xi=Z_{J_0,:}\). Suppose that in the finite chart
\(C_{c,0}D_{\rm mid}=g(A_0\xi+B_0Y)\) with \(A_0,B_0\) integral. In each finite
valuation ring the intersection of the image of \(C_{c,0}\) with the
integral middle module is saturated, hence admits an integral
projection onto it. Apply this projection to the two coefficient
matrices. By density of \(E\) in its finite adeles, choose a rational
matrix \(L_0\) close enough to the preimage of the projected \(A_0\)
that \(L_0\) and all columns of
\(Q=g^{-1}(D_{\rm mid}-gL_0\xi)Y^{-1}\) belong to \(L_c\). The two integrality
conditions define an open neighbourhood of that preimage.
For \(h\ge j\) the column of \(Q\) vanishes, since both shared vectors
have zero positive middle block and \(\xi Y^{-1}e_h=0\) by their
dual-isotropic blocks. The omitted index below \(j\) can only be
\(h=a\) when \(j=n\), and then \(\xi Y^{-1}e_a=0\) as well. Its column
is integral with squared length at most
\(4/(g^2N)<1\) at every place, by the two bounds just proved, and is
zero as well. Since \(Y_{h,:}=\xi_{h,:}\) for the selected rows \(h<j\),
we obtain \(D_{\rm mid}=gL\xi\) with columns of \(L\) in \(L_c\). All the other
rows below the isotropic block in \((p-p_0)\mathbf f\) vanish since
the frame pairings give its dual-isotropic and marked rows.

For the thin class \(\mathcal C=\Gamma_c^0\gamma\Gamma_{c'}^0\), both
unipotent factors fix the frame, so every term has the same level,
\(Z\) and residue. The right factor fixes the moved columns before
applying the left factor. In the finite class chart, the change in
each middle row of a moved frame is a linear combination of the
dual-isotropic rows of the original moved frame, with coefficients
in \(g\widehat{\mathcal O}_E\). These are the rows of the isotropic
frame pairing. Let \(R_a\) and \(R_j\) be the finite spans of the
adjoints of the first \(a\) and \(d_j\) rows of \(Z\), respectively.
They have rank \(d_j\). For \(j\le a\) the shared vectors give zero
columns from \(j\) onward after multiplying the isotropic rows by
\(Y^{-1}\). At \(j=n\) this rank follows from the invertible full
pairing. In either case the first \(d_j\) rows are independent.
The quotient \(gR_a/gR_j\) has order \(I_j(\kappa)\). Colour the
terms by the differences of their \(k+1\) adjoint middle rows in
this quotient, giving at most \(I_j(\kappa)^{k+1}\) colours. In one
colour choose a base term \(p_0\). The translation calculation with
\(J_0=\{0,\ldots,d_j-1\}\) and \(B_0=0\) gives
\(D_{\rm mid}=gL(p)Z_{J_0,:}\). For equal \(L(p)\) the moved frames therefore
differ only in the isotropic rows.

\paragraph{The real volume integral.}
\teamanchor{proof.weighted-thin-volume-kernel}%
At a fixed real place write \(J_1\) for the Hermitian involution
defining the normalized form, and use \(\mathbf f\) for the normalized
frame matrix. The columns of \(F_-=(1-J_1)\mathbf f\) span the maximal
negative space. Put \(\Delta(y)=|\det(F_-^*y^{-1}\mathbf f)|\).
It is positive. A vector in \(y^{-1}\operatorname{span}(\mathbf f)\)
has nonpositive Hermitian square, whereas a nonzero vector whose
projection to the negative space is zero has positive square.
Moreover \(\Delta\) is left invariant under \(U^0_v\), which fixes
\(\mathbf f\).

Fix \(y\) of size at most \(\theta\), and let \(\zeta\) be an
isometry with the given normalized pairing matrix \(Z_v\) and level
\(j\) normal form. In the following calculation \(\iota\) includes
the first \(j\) frame coordinates, \(F_j=\mathbf f\iota\), and
\(z_j=\iota^*Z_v\iota\). Define
\[
 B_0=(F_-^*y^{-1}\mathbf f)^{-1}F_-^*y^{-1},\qquad
 t=\zeta F_j z_j^{-1},\qquad p=Z_v\iota z_j^{-1}.
\]
Then \(B_0\mathbf f=1\), \(p=\mathbf f^*J_1t\) and \(\iota^*p=1\).
Write \(M=B_0t z_j-\iota\). For the first \(j\) standard columns,
\(B_0\zeta\mathbf f\) and \(1+Mp^*\) have equal values.
For every remaining index, the shared flag vector takes the form
\(\mathbf f x=\zeta\mathbf f x'\) with both coefficient vectors
supported through that index and last coefficients of modulus one.
Here \(p^*x=t^*J_1\zeta\mathbf f x'=z_j^{-*}F_j^*J_1\mathbf f x'=0\),
because the first \(j\) vectors are isotropic when there are
remaining indices. Thus \(B_0\zeta\mathbf f x'=(1+Mp^*)x=x\).
The two triangular change-of-columns matrices have determinant of
modulus one. The identity \(\det(1+Mp^*)=\det(1+p^*M)\) now gives
\[
 \frac{\Delta(\zeta^{-1}y)}{\Delta(y)}
    =|\det B_0\zeta\mathbf f|=|\det z_j|\,|\det(p^*B_0t)|.
\]
At \(j=0\) this is one, with empty determinants.

Choose \(u\in U_v\) with \(\|uy\|_{\rm op}\le\theta\). Let \(T\) be
\(\theta\) times the first \(j\) square block of its frame matrix,
and set
\[
 C=T p^*B_0,\qquad
 D=Cy,\qquad
 Y_1=J_1tT^*-C^*,\qquad
 W_1=\operatorname{pr}_{X_0}Y_1,\qquad
 \Theta=-CtT^*.
\]
Since \(\mathbf f^*Y_1=0\), we have \(Y_1^*J_1Y_1=W_1^*W_1\).
The rows of \(D\) lie in the negative subspace, so
\(C J_1 C^*=D J_1D^*=-DD^*\). Also
\(Q=\theta^{-1}(uy)^{-1}F_j\) is a contraction and
\(QT=y^{-1}F_j\), whence \(DQ=1\). Thus \(DD^*\succeq1\).
Expansion gives
\[
 \Theta+\Theta^*=W_1^*W_1+DD^*-Tt^*J_1tT^*\succeq 1+W_1^*W_1,
\]
as \(t^*J_1t=z_j^{-*}F_j^*J_1F_j z_j^{-1}\preceq0\).
If \(H=(\Theta+\Theta^*)/2\), conjugating \(\Theta\) by \(H^{-1/2}\)
gives the identity plus \(i\) times a Hermitian matrix. Its determinant
has modulus at least one, so \(|\det\Theta|\ge\det H\).
For an inclusion \(e:\mathbf C^d\to\mathbf C^j\) of coordinate columns,
\(W_1W_1^*\succeq (W_1e)(W_1e)^*\). The preceding determinant identity
and \(|\det T|=\theta^j\) give
\[
 \frac{\Delta(y)}{\Delta(\zeta^{-1}y)}
 \le \frac{(2\theta^2)^j}
 {|\det z_j|\det(1+(W_1e)^*(W_1e))}.
\]

Suppose the positive middle block of \(\zeta F_j\) has the
form \(V_0+A R e^*z_j\), where \(V_0\) is fixed and \(R\) is an
invertible \(d\)-by-\(d\) matrix. Then \(W_1e=A R(e^*T^*e)+C_0\) for a
fixed \(C_0\), since \(J_1\) is the identity on \(X_0\). The affine map
on each row has real Jacobian \(|\det R|^2\theta^{2d}\).
For \(d>0\), use entrywise complex Lebesgue measure with unit disk
area \(\pi\). For a matrix \(A_0\) with \(d\) columns, put
\(H_0=I_d+A_0^*A_0\). Bufetov's row integration
\cite[Proposition~C.1 and its proof, pp.~1152--1153]{trace-bufetov-pickrell}
gives for \(q>d\)
\[
 \int_{\mathbf C^{1\times d}}\det(H_0+w^*w)^{-q}\,dw
    =\pi^d\frac{\Gamma(q-d)}{\Gamma(q)}\det(H_0)^{1-q}.
\]
The radial calculation also covers \(H_0=I_d\) for an empty \(A_0\).
Here the \(k\) successive exponents \(q=k+n,\ldots,n+1\) are
integers with \(q\ge d+1\), so each row factor is at most \(\pi^d/d!\).
Together with the affine Jacobian this gives a measurable majorant
\(K_v(A)\) for
\((\Delta(y)/\Delta(\zeta^{-1}y))^{k+n}\) with
\begin{equation}
 \label{eq:weighted-thin-local-volume}
 \int K_v(A)\,dA\le
 \left(\frac{(2\theta^2)^j}{|\det z_j|}\right)^{k+n}
 \left(\frac{\pi^d}{d!\theta^{2d}|\det R|^2}\right)^k .
\end{equation}
For \(d=0\) the row parameter space has unit mass.

\paragraph{The one-sided Schur estimate.}
\teamanchor{proof.weighted-thin-schur}%
For cut vectors put \(\beta_c^0={\bf1}_{\mathrm{Box}}\beta_c\) and
\(V(y,z)=\prod_v(\Delta(y_v)/\Delta(z_v))^{k+n}\).
For the class \(\mathcal C=\Gamma_c^0\gamma\Gamma_{c'}^0\) define
\[
 F(y)=\sum_{p\in\mathcal C}\beta_{c'}^0(p^{-1}y)V(y,p^{-1}y),\qquad
 \sum_{p\in\mathcal C} S(c,c',p)
    =\int\beta_c^0(y)\|W^\flat(y)\|^2 F(y)\,dy.
\]
Here \(S(c,c',p)\) denotes the integral with the single summand of
\(F\). All rational arguments in real integrals mean their normalized
real images. The function \(F\) is invariant under left
\(\Gamma_c^0\), by reindexing \(p\) and the invariance of \(\Delta\).
In the last integral use \(\beta_c^0={\bf1}_{\mathrm{Box}}p_c\omega_c\)
and disintegrate along \(U_\infty^0\). At a section point \(y\), all
factors except \(p_c\) and \(F\) are constant on the fibre.
The cutoff \(p_c\) unfolds that fibre to
\(\Gamma_c^0\backslash U_\infty^0\). Right translation by any
\(s\in U_\infty^0\) preserves its quotient Haar, since a unipotent
group is unimodular. Consequently, if for every boxed \(y\) and every
\(u\in U_\infty^0\) one has \(\int_{\mathcal X} F(u s(x)y)\,dx\le M_*\),
where \(s(x)\in U_\infty^0\) and \(\operatorname{vol}\mathcal X\ge1\),
Tonelli bounds the last displayed integral by
\(M_*\int\beta_c(y)\|W^\flat(y)\|^2\,dy\le M_*\nu d_W\).
This uses the full class partition on \(U_\infty\) and the cut squared
norms \(\int_{U_v\backslash G_v}\|W_v^\flat\|^2\le |I_v|\).

Take \(d=d_j\), \(\mathcal X=\prod_v\{x_v\in\mathbf C^{k\times d}:
\max|x_{v,ih}|<1\}\), of volume \(\pi^{kdf}\). In the \(v\)-factor put
\[
 R_v=\operatorname{diag}_{h<d}\frac{\pi g}{b s_{vh}}.
\]
Let \(s_v(x_v)\) fix \(z\) and have blocks on \(X\oplus X_0\oplus X^*\)
\[
 \begin{pmatrix}1&Q_v&-Q_vQ_v^*/2\\0&1&-Q_v^*\\0&0&1\end{pmatrix},
 \qquad Q_v=\iota_{a,d}(x_vR_v)^*,
\]
where \(\iota_{a,d}\) includes the first \(d\) indices of the isotropic
block. The matrix preserves the split form and fixes the frame.
Its inverse adds \(Q_v^*\) times the dual-isotropic block to the
positive middle block. For a colour with base term \(p_0\), the
isometry \(s_v(x_v)^{-1}u_v^{-1}p_v\) has pairing \(Z_v\) and the
same shared flag relations. On its first \(j\) frame columns the
positive middle block is \(V_0+(x_v+\lambda_v(p))R_v e^*z_j\), with
\[
 V_0=\operatorname{pr}_{X_0}(u_v^{-1}p_{0,v}F_j),\qquad
 \lambda_v(p)=(b/\pi)\Phi_v(L(p)),\qquad e=\iota_{j,d}.
\]
Indeed the rational translation \(gL(p)Z_{J_0,:}\) is rescaled on its
frame columns by \(s_{vh}\), and the corresponding row of \(Z_v\)
has the additional factor \(s_{vi}\) at row \(i\). Hence its coefficient
after rescaling is \(g\Phi_v(L(p))\operatorname{diag}(s_{vi}^{-1})\).
This is \(\lambda_v(p)R_v\). Also \(u_v^{-1}\) does not change the
positive middle block of the difference, whose dual-isotropic
coordinates are zero. The volume ratio at \(u s(x)y\) is therefore
bounded by \(\prod_v K_v(x_v+\lambda_v(p))\) with the same kernels
throughout the colour.

Translate the integration variable for the summand indexed by \(p\)
by \(\lambda(p)\). At a fixed translated argument, at most one
matrix \(L(p)\) can occur with a nonzero boxed weight. In fact an
intersection of two translated unit boxes would imply that every
coordinate of \(\Phi_v(L(p)-L(q))\) has modulus less than \(2\pi/b\).
In each column the squared length would be less than
\(64k/b^2\le 64/b<1\) at every place. The lattice norm argument above
then gives equality of the matrices. For that fixed matrix all
nonzero summands have the same original \(x\), and their boxed
inverse frame tuples differ in \(\prod_v(y_v^{-1}X_v)^n\), of real
dimension at most \(2anf\). This follows from the isotropic row
difference and the fact that \(u s(x)\) fixes \(X\) pointwise.
The \hyperlink{proof.weighted-cut-frame-packing}{weighted frame count}
bounds the sum of their \(\beta_{c'}^0\) weights by
\(b^{12an^3 f}\le\tau\). Equal frames give relative elements in
\(\Gamma_{c'}^0\) by class freeness at the same residue, so this count
uses the partition weights on one class lattice. Now integrate the
common product kernel and sum over the colours. The required estimate
for \(M_*\) is at most \(I_j(\kappa)^{k+1}\tau\prod_v\int K_v\).

Write \(\epsilon=j-d\), \(D_v=|\Phi_v(\det Z_j(\gamma))|\),
\(P_0=\prod_v D_v\), and \(w_v=\prod_{h<d}|\kappa_v|^{a-h}\).
We have \(\epsilon\in\{0,1\}\), \(w_v\ge1\) and \(P_0\ge1\)
because the nonzero rational leading minor is an algebraic integer.
The normalized local block satisfies
\[
 |\det z_j|=w_v^2N^{-j}D_v,
 \qquad |\det R_v|=(\pi g/b)^d N^{d/2}/w_v,
 \qquad \sqrt{D_j(\gamma)}=P_0/N^{\epsilon f}.
\]
Thus \eqref{eq:weighted-thin-local-volume} is a product of the factor
\(((2\theta^2)^j/|\det z_j|)^n\) and the \(k\)-th power of
\[
 \frac{2^j\theta^{2\epsilon}}{\pi^d d!}
       \frac{b^{2d}N^\epsilon}{g^{2d}D_v}.
\]
The first fraction is at most \((g/b^6)^d\). If \(\epsilon=0\), use
\(2\le\pi\) and \(g\ge b^{19}\). If \(\epsilon=1\), then \(d=a\),
and \(2\theta^2\le b^{12a+17}\le b^{13a}\le(g/b^6)^a\).
The \(n\)-th power factors have product at most
\[
 \frac{N^{\epsilon f}}{P_0}
 \,(2\theta^2)^{jnf}N^{(jn-\epsilon)f}
 \le \frac{\tau}{\sqrt{D_j(\gamma)}}.
\]
For the last inequality the leftover exponent of \(b\) is at most
\((72n+5)n^2f\) by \(N\le b^{60n}\) and \(j\le n\), below
\(kf/4\) since \(k\ge1000(2n)^9\). Packing and disintegration now give
\begin{equation}
 \label{eq:weighted-thin-schur}
 \sum_{p\in\mathcal C}S(c,c',p)
 \le \nu d_W\tau^2(b^4g)^{-d_j k f}
      \left(\frac{I_j(\kappa)}{\sqrt{D_j(\gamma)}}\right)^{k+1} .
\end{equation}
All the estimates also hold for the zero level with the empty
minor and the zero-dimensional shift.

\paragraph{The cut amplitude in the small discriminant range.}
Both arguments of a nonzero cut integrand with nonzero cutoff
belong to \(\mathrm{Box}\). For a single term \(p\), insert the
reciprocal weights \(V(y,p^{-1}y)\) and \(V(p^{-1}y,y)\) in
Cauchy--Schwarz and change variables by \(p^{-1}\) in the second
integral. This bounds the square of its absolute cut amplitude by
\(S(c,c',p)S(c',c,p^{-1})\). Apply Cauchy--Schwarz to the sum over
\(p\), and then use \eqref{eq:weighted-thin-schur} for the two
orientations. Inversion sends \(Z\) to \(Z^*\), so it preserves
\(j,D_j\), and the finite position becomes \(\kappa^{-1}\).
If \(x(\gamma)\le N^fD_j(\gamma)\), divide the resulting squared
bound by \(\nu^2u_j(\gamma)^2\) from \eqref{eq:weighted-class-size}.
With \(M_0=|J|\,|\mathrm{Cl}|\,N^{-kf}\) and
\(\mathscr D=|J|\,|\mathrm{Cl}|d_W\), the ratio is at most
\[
 \frac{d_W\mathscr D\,N^f b^{-8d_j k f}}{\mathcal D_j}\le1.
\]
Use \(d_W\le\tau^8\), \(N^f\le\tau\), and
\(b^{-8d_j k f}=\tau^{-32d_j}\). For \(j\le a\) take
\(\mathcal D_j=\tau^{13-32j}\mathscr D\), and at \(j=n\) take
\(\mathcal D_n=\mathscr M\ge\tau^{44}\mathscr D\).
A nonzero cut amplitude requires a near term. Both frame-fixing
class-unipotent factors preserve nearness, so the bound sums over
near representatives.

\paragraph{The real cell mass on a top-level class.}
\leavevmode\teamanchor{proof.weighted-cell-mass-budget}%
Let \(\gamma\) belong to the large range \(x(\gamma)>N^fD_j(\gamma)\)
of the fixed block. Its rational frame discriminant \(\delta\)
is nonzero. Put
\(a=\varrho,\ n=a+1,\ B=b^{2n^2},\ s_0=10^5n^4\).
Write \(x=\prod_v|\Phi_v(\delta)|\) and
\(L_v=\prod_{i=0}^a\ell_{vi}\), \(L=\prod_vL_v\), where
\(\ell_{vi}=|\kappa_v|^{2(a-i)}/N\).
The two frame-row indices at level \(n\) are one. Put
\(u=u_n(\gamma)\) from \eqref{eq:weighted-class-size} in the large
range \(B_n(\gamma)=x\).

Put \(y=\operatorname{adj}(Z)e_n\), where \(e_n\) is the last
coordinate vector. Then \(Zy=(\det Z)e_n\), and the last entry
of \(y\) is the leading minor \(D_a\).
In the isometric image of the frame combination \(Fy\), all dual
isotropic coordinates therefore vanish, and its terminal coordinate
is \(-\det Z/N\). Equality of its norms in the two frames gives
\(\Phi_v(\delta)=N\|(\gamma Fy)_{X_0,v}\|^2\).
The frame products on the retained finite coset are integral, so \(x\)
is the absolute norm of the nonzero algebraic integer \(\delta\) in
the totally real field, and \(x\ge1\).
Scaling each row and column of \(Z\) to the real frame gives
\(\mathfrak g_v=L_v^2|\Phi_v(\delta)|\). In this calculation the
last scale satisfies \(\ell_{va}=1/N\), which accounts for the
\(N^2\) on the rational minor \(D_a\).

For a retained near representative \(\gamma\), the
\hyperlink{proof.weighted-real-cell-contraction}{local contraction}
at \(\gamma_v\) gives a measure of mass at most
\[
 M_v=\left(\frac{B^{9n}}{\mathfrak g_v}\right)^{s_0}
       \frac{d_v^2}{\deg_v c_G(\mathfrak g_v/2)^{k-1}} .
\]
Here \(\deg_v\) is the local formal degree and \(d_v=|I_v|\) has
product \(d_B\). Use the
\hyperlink{proof.weighted-open-mass}{packet normalization inequality}
for \(\Pi,V,F_{\rm sc},\nu,\mathscr M\).
Substitution of \(\prod_v\mathfrak g_v=L^2x\) gives
\[
 \frac{4\prod_vM_v}{\nu^2u^2}
 \le \frac{4(1+b^{-9})}{\tau^4}\,
 x^{2-s_0} B^{9nf s_0}\,
 \frac{F_{\rm sc}^{\,2}}{L^{2(k-1+s_0)}}\,
 \frac{2^{(k-1)f}M_0g^{2fak}}{\Pi V^n}.
\]
Here \(M_0=|J|hN^{-kf}\) and
\(\Pi=|J|g^{fa(2k+2a+1)}h\,c_{\rm quad}\).
The last fraction is
\[
  g^{-fa(2a+1)}
  \left(\frac{(k-1)!\operatorname{rd}_E^{\,k+n-1/2}}
                   {2^{n+1}\pi^k}\right)^f .
\]
It is at most \(b^{(k+n)f/1000}\), by
\((200fk\operatorname{rd}_E)^{1000}\le b\).
The quotient containing \(F_{\rm sc}\) is the product of
\(\ell_{vi}^{\,2(2(a-i)+1-s_0)}\). All these exponents are
negative and \(\ell_{vi}\ge N^{-1}\), so the quotient is at most
\(N^{2nf s_0}\). By \(N\le b^{60n}\) and \(x\ge1\), the exponent
of \(b^f\) contributed by these factors and \(B^{9nf s_0}\)
is at most \((120n^2+18n^3)s_0\). This is at most \(k/2\)
for \(n\ge10\) and \(k\ge1000(2n)^9\), as on the chosen
scales. Since \(\tau^4=b^{kf}\), the displayed ratio is at most one.

For the cutoff on the same representative, the two boxed frames
give real pairings of modulus at most \(B^2\) by Cauchy--Schwarz.
Passing to the rational frame multiplies an entry by at most
\(N\), since \(|\kappa_v|\ge1\). Thus each entry is at most
\(NB^2\le b^{5n^2}\) on the chosen scales.
The determinant expansion, \(n\le b\), and
\(0\le\Phi_v(\delta)\le|\Phi_v(\det Z)|^2\) give
\(x\le b^{11n^3f}\). Using
\(\mathscr M\ge\tau^{44}|J|h d_B\) in the same class size now yields
\[
  u^2\ge
   \frac{\tau^{48}N^{kf}d_B}{g^{2fak}x^{k+1}}
   \ge b^{-2k^3f}.
\]
Indeed \(g\le b^{22}\) and \(44ak+11n^3(k+1)\le2k^3\).
Consequently \(\sqrt{\prod_v M_v}\le \nu u/2\) and
\(\nu b^{-k^3f}/2\le\nu u/2\).

\paragraph{The cut amplitude in the large discriminant range.}
\teamanchor{proof.weighted-large-discriminant-unfolding}%
For \(x(\gamma)>N^f D_j(\gamma)\), the discriminant is nonzero and
\(j=n\). Both row indices at \(n\) are one, so \(B_n(\gamma)=x(\gamma)\).
The \hyperlink{proof.weighted-cell-mass-budget}{discriminant calculation}
gives \(\mathfrak g_v>0\) and \(x(\gamma)\ge1\) before imposing
nearness. In particular \(Z\) is invertible.

Fix a block \((c,s,c')\) and a stable set of its terms in this
range. The restriction to the range is stable because the two
leading determinants and the discriminant are invariant under the
left and right upper unitriangular frame actions. For each double
class under \(\Gamma_c\) on the left and \(\Gamma_{c'}^0\) on the
right, choose \(\rho\) from the previously fixed representatives
for \(\Gamma_c^0\), preferring a near representative whenever one exists.
The larger left group acts freely on these right cosets. To see
this, if \(u\in U\) fixes \(\gamma\mathbf f\), it fixes the first
\(a\) columns of \(\gamma\mathbf f Z^{-1}\), whose dual-isotropic
block is the identity. In \(X\oplus (X_0\oplus Ez)\oplus X^*\)
an element of \(U\) is upper block triangular, acts trivially on
\(X^\perp/X\), and has contragredient diagonal blocks on \(X,X^*\).
Fixing these columns forces both those diagonal blocks to be one
and the block from \(X^*\) to the middle to vanish. Preservation of
the form then makes the middle-to-\(X\) block vanish. Fixing the
columns now also makes the \(X^*\)-to-\(X\) block vanish. This proves
\(\Gamma_c\cap\gamma\Gamma_{c'}^0\gamma^{-1}=\{1\}\).

On the pair \((\gamma,y)\) let \((u,v)\in\Gamma_c\times\Gamma_{c'}\)
act by \((u\gamma v^{-1},uy)\). Counting measure in the terms and
real Haar in \(y\) are preserved. The weight
\[
 \phi(\gamma,y)={\bf1}_{\gamma\text{ chosen}}\,
                       \omega_{c'}(\gamma^{-1}y)
\]
sums to one along the action. For each left \(\Gamma_{c'}^0\)-coset
of \(v\) there is exactly one pair mapping \(\gamma\) to the chosen
representative, by the preceding freeness. Its weight is
\(\omega_{c'}(v\gamma^{-1}y)\), constant on that coset, and their
sum is one. The original cutoff product also sums to one under
the action. Both kernels are invariant by their class-level
Bessel characters. Inserting the sum of either weight into the
other weighted integral, using Tonelli for absolute values, and
changing variables by the action proves equality of the two
integrals for each invariant absolutely integrable integrand.
This applies to the full and cut kernels and to the norm of their
difference. The sum of absolute errors with the new weights is
at most \(\nu b^{-k^3 f}/2\) by the integrated majorant from the
\hyperlink{proof.weighted-cut-energy}{full-to-cut estimate}, prior
to the triangle inequality for each block.

If a chosen representative has a nonzero cut integrand, its
right argument is boxed by the property of \(\omega_{c'}\), and the
left argument is in the cut. The left partition gives a
\(u\in\Gamma_c\) moving that left argument into \(\mathrm{Box}\).
Thus the larger double class contains a near term \(u\rho\), and
its smaller double class has a near representative. By the choice
rule the selected representative is near.

For a near selected \(\gamma\) apply the
\hyperlink{proof.weighted-real-cell-contraction}{real cell contraction}
at every place with frame bound \(B\) and \(\mathfrak g_v>0\). It gives
compact sets \(A_v\), probability laws on the permitted translates
\(t_v\in U_v^0H_{0,v}\), and positive measures of masses at most
\(M_v\) from the \hyperlink{proof.weighted-cell-mass-budget}{cell mass comparison}.
For a product translate change
variables to the left argument \(\gamma t y\). The weight is
now \(\omega_{c'}(t y)=\omega_{c'}(y)\). If the cut integrand is
nonzero, \(y_v\) has inverse frame of size at most \(B\) and
\(\operatorname{size}(\gamma_vt_vy_v)\le\theta\le B\), hence
\(y_v\in A_v\). The cut integral is therefore the integral on
\(A=\prod_v A_v\). Tensoring the local contractions and applying
them to \(\omega_{c'}|_A\) shows that the average squared norm of
the full-vector integral on \(A\) is at most
\(\prod_v M_v\), since \(0\le\omega_{c'}\le1\).
To tensor, first use finite sums of simple tensors. Approximate
the bounded weight in \(L^2\) for the product of the local sums of
cell measure and restricted Haar. This gives approximation in both
product measures separately. Convergence in restricted Haar identifies
the displayed integral for each fixed translate by continuity of the
full vectors on the compact domain. The product contraction gives
convergence in the averaged \(L^2\) norm and hence the claimed bound.
Choose a translate satisfying the support assertion and this
squared norm bound. The change from the full vector to the cut
on \(A\) costs at most the absolute error for this representative
under \(\phi\), since the latter integrates the norm on the whole
group. By the \hyperlink{proof.weighted-cell-mass-budget}{cell mass
comparison}, the full integral on \(A\) has norm at most
\(\nu u_n(\gamma)/2\) and the error at most
\(\nu b^{-k^3 f}/2\le \nu u_n(\gamma)/2\). This proves the large-range
bound by summing over the selected near representatives, which
are a subset of the representatives for the smaller double
classes in \eqref{eq:weighted-class-size}. Together with the
small-range bound and the residue test, it gives the cut block
estimate on every stable term set of a fixed level.

\paragraph{A finite-module count for inverse indices.}
Write \(\widehat O=\widehat{\mathcal O}_E\), and for an integral
finite idele \(d\) write \([d]=|\widehat O/d\widehat O|\).
For a finite adelic lattice \(M\) and a submodule \(K\) put
\(I_K(M)=[M:M\cap K]\) when the index is finite.
Let \(Y_\alpha\) be integral matrices of size \(\sigma\times(r_0+s)\),
and let \(m\) be an integral matrix whose \(r_0\) columns span a
primitive direct summand of \(\widehat O^{r_0+s}\).
Suppose \(K\) contains \(d\widehat O^\sigma\).
For each \(\alpha\) let \(u_\alpha\) be a nonnegative integer
divisible by \(I_K(Y_\alpha m\widehat O^{r_0})\).
If at most \(x\) indices \(\alpha\) have any one matrix of column
classes modulo \(K\), then for \(p_0\ge r_0\)
\begin{equation}
 \label{eq:weighted-finite-inverse-index}
 \sum_\alpha u_\alpha^{-p_0}\le [d]^{\sigma(\sigma+s)}x .
\end{equation}
The weight at \(u_\alpha=0\) is zero.

Complete \(m\) to a basis of \(\widehat O^{r_0+s}\) and express
the columns in this basis. Put
\(Q=\widehat O^\sigma/(\widehat O^\sigma\cap K)\), of order at
most \([d]^\sigma\). Group the matrices by the submodule
\(A\subset Q\) generated by their first \(r_0\) column classes
and by the ordered last \(s\) column classes. Each submodule of
\(Q\) can be generated by \(\sigma\) elements. Indeed, over
each discrete valuation ring in the finite support of \(Q\),
lift the submodule to the free module of rank \(\sigma\), use
elementary divisors, and project a basis back to the submodule.
Combining the local generators gives the desired \(\sigma\)
generators. There are therefore at most
\(|Q|^{\sigma+s}\) groups. In a group the index
\(I_K(Y_\alpha m\widehat O^{r_0})\) is \(|A|\).
There are at most \(|A|^{r_0}\) ordered first-column classes.
Each occurs at most \(x\) times, and its summands have weight at
most \(|A|^{-p_0}\). This proves \eqref{eq:weighted-finite-inverse-index}.

\paragraph{The sum of inverse discriminants on the marked class lattices.}
\teamanchor{proof.weighted-marked-disc-sum}%
Put \(a=\varrho\), \(n=a+1\), \(k=\dim_E X_0\), and
\(f=[E:\mathbf Q]/2\). Use one complex embedding at each of the \(f\)
infinite places and the usual complex Euclidean norm in the
orthonormal coordinates of \(X_0=E^k\). For a finite adelic lattice
\(\Lambda\) in \(X_0\otimes_E\mathbb A_{E,f}\) and an \(E\)-subspace \(V\)
of \(X_0\), let \(d_\Lambda(V)\) be
\(\lvert\det(m_V^*m_V)\rvert_f^{-1/2}\), where \(m_V\) is a basis of
\(\Lambda\cap V_{\mathbb A_f}\), \(*\) is conjugate transpose, and the
finite absolute value is the product of the normalized local
absolute values. A change of basis over \(\widehat O\) leaves this
quantity unchanged. With \(r_0=\dim_E V\), the covolume of
\(V\cap\Lambda\) in its real span in the \(f\) complex embeddings is
\[
       (2^{-f}\sqrt{|D_E|})^{r_0}d_\Lambda(V).
\]
To see this, write \(m_V=xA\) with \(x\) an \(E\)-basis of \(V\)
and \(A\) invertible over the finite adeles. Finite elementary
divisors multiply the covolume of \(\mathcal O_E^{r_0}\) in
the coefficient space by \(|\det A|_f^{-1}\).
At a complex embedding the real volume multiplier of \(x\) is
\(\det(x_v^*x_v)\). The product formula gives
\(\prod_v\det(x_v^*x_v)=|\det(x^*x)|_f^{-1/2}\).
The normalized discriminant is their product with \(|\det A|_f^{-1}\).
In particular passing to a sublattice of finite index \(I\)
in the same subspace multiplies the discriminant by \(I\).

First let \(\Lambda=u\widehat O^k\) with \(u\) a finite adelic
isometry of \(X_0\). This lattice is self-dual. For the primitive
lattice \(M=\Lambda\cap V_{\mathbb A_f}\), projection from
\(\Lambda\) to \(V_{\mathbb A_f}\) has image \(M^\vee\), where the
dual is taken for the Hermitian form. Indeed a functional on \(M\)
extends to \(\Lambda\) by a finite adelic integral complement,
and self-duality realizes that functional by a member of \(\Lambda\).
The projection has kernel \(\Lambda\cap V^\perp_{\mathbb A_f}\).
It follows that the index of
\((\Lambda\cap V_{\mathbb A_f})\oplus(\Lambda\cap V^\perp_{\mathbb A_f})\)
in \(\Lambda\) is \([M^\vee:M]=d_\Lambda(V)^2\).
Interchanging \(V,V^\perp\) gives \(d_\Lambda(V)=d_\Lambda(V^\perp)\).

Let \(s=\operatorname{codim}_E V\). For \(s>0\) write \(\lambda_h\)
for the Euclidean successive minima of \(L=V^\perp\cap\Lambda\) in
its real span of dimension \(D=2fs\). Choose
independent \(E\)-vectors \(x_1,\ldots,x_s\) there with
\(\|x_i\|\le\lambda_{2f(i-1)+1}\), where \(\|\cdot\|\) is the
Euclidean norm summed over the complex embeddings. At step \(i\)
the preceding \(E\)-span has real dimension \(2f(i-1)\), so one
of the \(2f(i-1)+1\) independent lattice vectors at that minimum
lies outside it. Minkowski's second theorem for the full lattice
\(L\) in its real span and the Euclidean unit ball \(B_D\) gives
\(\operatorname{vol}(B_D)\prod_h\lambda_h\le 2^D\operatorname{covol}L\)
\cite[Theorem~1.3, arXiv:math/0204158v1, p.~2]{trace-henk-minima}.
The ball contains the cube of side \(2/\sqrt D\). Substituting the
covolume above and writing \(\operatorname{rd}_E=|D_E|^{1/(2f)}\) gives
\[
    \left(\prod_{i=1}^s\|x_i\|\right)^{2f}
      \le \prod_{h=1}^{2fs}\lambda_h
      \le (fs\operatorname{rd}_E)^{fs}d_\Lambda(V).
\]
For \(s=0\) the empty product has value one.

Every nonzero \(x\in X_0\cap\Lambda\) has
\(\|x\|\ge1\), since its squared Hermitian length is a nonzero
totally positive algebraic integer. The same bound for differences
gives unit spacing. Packing half-unit balls yields at most
\((1+2R)^{2fk}\) points of norm at most \(R\).
Integration of this count for \(R\ge1\) gives
\[
  \sum_{0\ne x\in X_0\cap\Lambda}\|x\|^{-2f(k+1)}
       \le 3^{2fk}(k+1)\le 5^{2f(k+1)} .
\]
The ordered tuple chosen for \(V\) determines \(V^\perp\) and
hence \(V\). Raising the minima bound to \(k+1\) and summing the
products of inverse vector lengths over all tuples now gives
\begin{equation}
 \label{eq:weighted-unmarked-disc-sum}
 \sum_{\operatorname{codim}_E V=s}d_{u\widehat O^k}(V)^{-k-1}
       \le (200fk\operatorname{rd}_E)^{f(k+1)s}.
\end{equation}
Here \(s\le k\). For \(s>k\) the sum is empty.

Let \(p=\pi\) be the integral finite idele of the marked class basis,
so \(p\bar p=N\) and \([p]=N^f\).
Use the marked coordinate \(o\) and the levels
\(K_H\subseteq K_\pi\subseteq K^0\) from the
\hyperlink{proof.weighted-open-mass}{column class count}.
The \hyperlink{proof.weighted-glued-core-lattice}{core intersection
of the glued lattice} gives the definite part at the class \(h_c\):
\[
   \Lambda_c^+
     =h_c\{v\in\widehat O^k:v_o\in p\widehat O\}.
\]
Thus \(d_c(V)=d_{\Lambda_c^+}(V)\).
The index \([K^0:K_\pi]=(N^k-1)^f\) is at least \((N^k/b)^f\).

Fix a representative \(u\) at level \(K^0\), and write
\(y_\phi\) for representatives of \(K^0/K_\pi\).
On \(u\widehat O^k\) the row defining the marked lattice of
\(uy_\phi\) is \(v\mapsto e_o^*y_\phi^{-1}u^{-1}v\bmod p\).
These rows are distinct modulo \(p\) in the \(u\)-basis.
Equality of the rows for \(\phi,\phi'\), followed by right
multiplication by \(y_{\phi'}\), would give
\(y_\phi^{-1}y_{\phi'}\in K_\pi\).
For a fixed \(V\) of codimension \(s\), its primitive lattice
in \(u\widehat O^k\) has \(k-s\) basis vectors. The index
\(I_\phi(V)\) of the marked lattice in this primitive lattice
is the order of the image of the row on it modulo \(p\).
Apply \eqref{eq:weighted-finite-inverse-index} with one output
coordinate, modulus \(p\), \(x=1\), and \(p_0=k+1\). It gives
\(\sum_\phi I_\phi(V)^{-k-1}\le N^{f(s+1)}\).
Since \(d_{uy_\phi}^+(V)=d_{u\widehat O^k}(V)I_\phi(V)\),
\eqref{eq:weighted-unmarked-disc-sum} and the index bound give
\[
 \frac{1}{[K^0:K_\pi]}
      \sum_\phi\sum_{\operatorname{codim}_E V=s}d_{uy_\phi}^+(V)^{-k-1}
 \le N^{-kf} b^f N^{f(s+1)}
                          (200fk\operatorname{rd}_E)^{f(k+1)s}.
\]
The sum over subspaces is invariant under rational transport.
The fibres of \(K^0/K_H\to K^0/K_\pi\) all have size
\([K_\pi:K_H]\), and the \(\Gamma_u\)-orbits on \(K^0/K_H\)
have equal size by the class count. Hence the same uniform
average holds over column classes above \(u\).

Use \(N\le b^{60n}\),
\((200fk\operatorname{rd}_E)^{1000}\le b\), and
\(k\ge1000(2n)^9\). The extra exponent of \(b\) divided by \(f\)
is at most \(1+60n(s+1)+(k+1)s/1000\le k(s+1)/4\).
With \(\tau=b^{kf/4}\), summing over the column-level classes gives
\begin{equation}
 \label{eq:weighted-marked-disc-sum}
  \sum_c\sum_{\operatorname{codim}_E V=s}d_c(V)^{-k-1}
       \le |\mathrm{Cl}|\,N^{-kf}\tau^{s+1}.
\end{equation}

\paragraph{The inverse frame-value sum on a fixed label.}
\teamanchor{proof.weighted-frame-index-sum}%
Fix a source class \(c\), a level \(j\) with \(0\le j\le a+1\),
and the \(J\)-coordinate \(t\) in the fixed set bijection
\(G\simeq G/J\times J\). Take any set \(\mathcal A\) of pairs
\((c',\gamma)\) of this label represented by near terms of level \(j\)
chosen in their \(U_c^0\)-\(U_{c'}^0\) double cosets.
Write \(\mathsf F=(e_0,\ldots,e_{a-1},z)\) as a column matrix
and \(Z=\mathsf F^*h\gamma\mathsf F\). For a fixed \(V\subset X_0\)
of codimension at most \(s\), let
\[
  M_\gamma(V)=
       \{((\gamma\mathsf F)^*h)v:v\in\Lambda_c^+\cap V_{\mathbb A_f}\},
 \qquad R_\gamma=\langle Z_{0,:}^*,\ldots,Z_{a-1,:}^*\rangle_{\widehat O}.
\]
For each pair in \(\mathcal A\), take a nonnegative integer \(u_\gamma\)
divisible by \(I_{gR_\gamma}(M_\gamma(V))\) when this index is finite
and zero when it is infinite. Then
\begin{equation}
 \label{eq:weighted-frame-index-sum}
  \sum_{(c',\gamma)\in\mathcal A} u_\gamma^{-k}
       \le b^{2000n^6(s+1)f}.
\end{equation}
The zero convention for the weight is as in
\eqref{eq:weighted-finite-inverse-index}.

In the class chart the paired frames are integral and
the class basis preserves the frame vectors. Consequently \(Z\)
has algebraic integer entries. At a near witness \(y_v\), both
\(y_v\) and \(\gamma_v^{-1}y_v\) are in the real frame box,
with \(\|y_v^{-1}f_h\|\) and
\(\|(\gamma_v^{-1}y_v)^{-1}f_h\|\le B=b^{2n^2}\).
The signed frame scales are \(s_{vh}=\kappa_v^{a-h}/\sqrt N\)
with \(1\le|\kappa_v|\le b^{23}\).
After undoing the two scales the Gram pairing at \(v\) is bounded
by \(NB^2\le b^{5n^2}\). Two distinct integral \(Z\)'s differ
by an algebraic integer with absolute value at least one at
some complex embedding and coordinate. Packing in the product
of the entry disks thus bounds the number of \(Z\)'s by
\((1+2b^{5n^2})^{2fn^2}\le b^{12fn^4}\).

Fix one such \(Z\). Let \(P\) be its first \(a\) rows and \(Y\)
its first \(j\) rows padded with the remaining rows of the
identity. Put \(\delta=\det Y\ne0\), \(M=g_0^{n^4}\), and
\[
         d=M g\delta\bar\delta,\qquad
         K=gR_\gamma+gY^*\widehat O^n .
\]
These objects are constant in the fixed \(Z\) family.
Multiplication by the adjugate of \(Y^*\) shows
\(d\widehat O^n\subset gY^*\widehat O^n\).
Also \(I_K(M_\gamma(V))\) divides \(u_\gamma\), because
\(gR_\gamma\subset K\) and the index modulo \(K\) is finite.
The weight is zero in the infinite-index case of the
original \(gR_\gamma\) index.
The Leibniz bound at the real places gives
\(\lvert\delta\rvert_v^2\le b^{11n^3}\).
Using \(g\le b^{23}\), \(g_0\le b^{11}\), \(n\ge10^5\), and
the absolute norm of a principal integral idele gives
\begin{equation}
 \label{eq:weighted-frame-modulus}
            [d]=\prod_v|\Phi_v(d)|^2\le b^{24fn^4}.
\end{equation}

For the application of \eqref{eq:weighted-finite-inverse-index},
use the adjoint of the middle part of the moved frame in the
class chart as the matrix \(Y_\gamma\), of size \(n\times(k+1)\).
Use the chart's integral unimodular middle Gram matrix times an
integral basis of \(\Lambda_c^+\cap V_{\mathbb A_f}\), in that
chart, as the matrix \(m\). Its columns generate a primitive
direct summand. Their ambient codimension is at most \(s+1\),
and \(Y_\gamma m\) generates precisely \(M_\gamma(V)\).

Fix a comparison term in a nonempty set whose matrices
\(Y_\gamma\) have the same columns modulo \(K\). The
\hyperlink{proof.weighted-thin-class-lattice}{integral
translation calculation} with \(\xi=P\) writes the change
needed in the positive middle rows as \(gLP\), with the columns of
\(L\) in the definite class lattice. Its congruence hypothesis is
agreement modulo \(gR_\gamma+gY^*\widehat O^n\).
Extend \(L\) by zero on the \(z\)-row. If \(h_M\) is the middle
Gram matrix and \(\omega=-\zeta_3\) has trace one, the rational
unipotent matrix
\[
 \begin{pmatrix}
 I&-gL^*h_M&-\omega g^2 L^*h_ML\\
 0&I&gL\\ 0&0&I
 \end{pmatrix}
\]
is unitary because \(\omega+\bar\omega=1\). It fixes the isotropic
frame by its first block column. Since \(L^*h_Mz=0\),
it fixes \(z\) as well. Self-duality of the class lattice
makes the three off-diagonal blocks integral multiples of \(g\)
in its chart. Thus the matrix gives a left translate in \(U_c^0\).
It adds \(gLP\) in the middle and leaves the dual rows fixed.
The marked row is fixed by the pairings, so after this translate
the moved frame agrees below the \(e\)-rows with the comparison
frame.
Both \(Z\) and the vectors
\(\gamma\mathsf F\operatorname{adj}(Y)e_h\) for \(h\ge j\)
are unchanged by any such translate, since the latter vectors
belong to the standard augmented frame span.

To count the remaining \(a\)-by-\(n\) integral \(e\)-rows, take
their residues modulo \(d\) after the middle shears. For \(h\ge j\),
write the shared vectors as
\(\gamma\mathsf F\operatorname{adj}(Y)e_h=\mathsf F w_h\),
where \(w_h\in E^n\). At the witness \(y_v\) we have
\[
 y_v^{-1}\mathsf F(\Phi_v(w_h)/s_v)
  =(\gamma_v^{-1}y_v)^{-1}\mathsf F
    (\Phi_v(\operatorname{adj}(Y)e_h)/s_v),
\]
where division by \(s_v\) is entry by entry.
The right side has length at most
\(nB\sqrt N\,b^{5n^3}\) by the adjugate bound and the box.
Choose a left unipotent \(v_0\) with
\(\|v_0y_v\|_{\rm op}\le b^{7n}\), using the cutoff radius
\(b^{6n+2}\). Its action on the augmented frame is upper
unitriangular with entries of size at most \(b^{7n}B\), since
\(\|v_0f_h\|\le\|v_0y_v\|_{\rm op}\|y_v^{-1}f_h\|\).
The inverse on this span has entries bounded by
\((n-1)!(b^{7n}B)^{n-1}\le b^{3n^3}\).
Multiplying by \(v_0y_v\) and this inverse, then undoing
the scales \(|s_{vh}|\le b^{23n}\), gives
\(\lvert\Phi_v((w_h)_e)\rvert\le b^{10n^3}\) in every
\(e\)-coordinate. In particular twice this bound is strictly
less than \(M\), since \(g_0\ge b^{10}\).

Suppose two aligned frames of the same \(e\)-row residue
differ in their \(e\)-rows by \(dX_1\) with \(X_1\) integral.
For \(h\ge j\) the difference of the two shared vectors
in the \(e\)-rows is \(dX_1\operatorname{adj}(Y)e_h\).
Its quotient by \(M\) is integral and has absolute value
strictly less than one at every infinite place. Hence
\(X_1\operatorname{adj}(Y)e_h=0\).
The frames have equal internal Gram matrix and agree below
the \(e\)-rows, including the \(e^*\)-block \(P\).
As \(d=\bar d\), the equality of the internal Gram matrices gives
\(X_1^*P=-P^*X_1\).
Let \(\alpha\) consist of the first \(a\) columns of
\(\operatorname{adj}(Y)\) and put \(A_1=X_1\alpha\).
For \(j\le a\), the vanishing of the other columns
and \(\operatorname{adj}(Y)Y=\delta I\) give \(A_1P=\delta X_1\).
For \(j=a+1\), let \(\beta\) be the last column of the
adjugate. Then \(P\beta=0\), so \(P^*X_1\beta=0\) by the Gram
relation. Since \(P\) has full row rank, \(X_1\beta=0\).
This gives \(A_1P=\delta X_1\) also at the top level.
The integral matrix
\[
 S_1=\bar\delta A_1-\delta A_1^*-(P\alpha)^*A_1
\]
is skew Hermitian by the Gram relation. Using \(A_1P=\delta X_1\)
and \(A_1^*P=-(P\alpha)^*X_1\) gives \(S_1P=\delta\bar\delta X_1\).
The unipotent shear adding \(MgS_1\) times the \(e^*\)-rows to
the \(e\)-rows therefore matches the two frames. It fixes the
standard frame, and is integral and congruent to one modulo
\(g\) on the class lattice, since the class chart is the
identity on these hyperbolic pairs. This puts it in \(U_c^0\).
For the resulting equal frames, the relative position
\(\kappa^{-1}\kappa'\) of the two integral positions fixes the
standard frame. Its residue is in \(J\), so the \(G/J\)-coordinates
of the two residues agree. Their fixed \(t\) gives equal exact
residues, hence \(\kappa^{-1}\kappa'\in K(g)\).
Apply the \hyperlink{proof.weighted-class-freeness}{class freeness
argument} to the frame-fixing rational relative term and this
principal position. The target classes agree and the relative term
belongs to \(U_{c'}^0\). Thus the two pairs have the same chosen
double-coset representative.

There are at most \([d]^{an}\) \(e\)-row residue matrices.
Thus in the application of \eqref{eq:weighted-finite-inverse-index}
we can take \(x=[d]^{an}\), \(\sigma=n\), \(p_0=k\), and
complementary rank at most \(s+1\). Summing over \(Z\), the
exponent of \(b\) is at most
\[
        f\{12n^4+24n^4[n(n+s+1)+an]\}
                \le 2000n^6(s+1)f .
\]
This proves \eqref{eq:weighted-frame-index-sum}.

\subsection{Summing over pairs of frame terms}
\label{sec:trace-pair-sums}

\subsubsection{Pair weights for the congruent frame terms}
\teamanchor{proof.weighted-pair-count}%
For two near terms $\gamma,\gamma'$ of level $j$ in the same
block let $L$ be the intersection of their links. Each link is a
maximal isotropic for $h_M\oplus(-h_M)$ on $M^2$ with
$M=X_0\oplus Ez$. Put $i=k+1-\dim_E L$. Let $V$ be the first
projection of $L\cap X_0^2$ and put $l=k-\dim_E V$. The first
projection is injective on $L\cap X_0^2$ by positivity of $X_0$.
The terminal pairings on either link have rank at most one in the
degenerate levels and at most two in the top level. Thus
$l\le i+(j-a)_+$, and $i=0$ means that the two links coincide.

Use $d_c(V)$ for the \hyperlink{proof.weighted-marked-disc-sum}{marked
Hermitian discriminant} and set
$F_\gamma(V)=[M_\gamma(V):M_\gamma(V)\cap R_\gamma]$ with the
\hyperlink{proof.weighted-frame-index-sum}{frame-value modules} above.
Let $d_\gamma$ be the index of the lattice generated by the two
integral isotropic frames in its saturation. Define $F_{\gamma'}(V)$
and $d_{\gamma'}$ on the other term position in the same class lattices.
The two ordered weights are $\omega(\gamma,\gamma')$ and its
transpose, with
\[
 \omega(\gamma,\gamma')=
 \frac{d_c(V)^{-k-1}
       (g^{2fd_j} F_\gamma(V))^{-k}d_{\gamma'}^{-k}}
      {M_0(2\tau^2)^l}.
\]
Use zero weight off the congruent near pairs of level $j$.

\paragraph{Summing the ordered pair weights.}
\teamanchor{proof.weighted-pair-index-assembly}%
For a congruent pair in the same block \((c,s,c')\), use the
\hyperlink{proof.weighted-pair-count}{definite projection \(V\) of the common link}
and write \(l=\operatorname{codim}_E V\).
For either link and \(y\in V\), its lift in \(X^\perp\cap(\gamma X)^\perp\)
can be written \(y+x\), with \(x\in X=\langle e_0,\ldots,e_{a-1}\rangle\),
and its pullback lies in \(y'+X\) for \(y'\in X_0\).
Both projections have zero \(z\)-coordinate. Thus the lift is
orthogonal to \(\gamma\mathsf F\), including its terminal vector.
It follows that \(M_\gamma(V)\) takes values in the adelic
span of \(R_\gamma\), so
\(F_\gamma(V)=I_{R_\gamma}(M_\gamma(V))\) is finite and positive.
The rank of \(R_\gamma\) is \(d_j=\min(j,a)\). The nonzero leading
minor gives the lower bound, and for \(j\le a\) the shared
columns give \(PY^{-1}e_h=0\) for \(h\ge j\).
Therefore \([R_\gamma:gR_\gamma]=g^{2fd_j}\), and
\[
       I_{gR_\gamma}(M_\gamma(V))\mid g^{2fd_j}F_\gamma(V).
\]

For the second sum, keep \(\gamma\) fixed and restrict to
\(V_0=V\cap(\gamma\operatorname{span}\mathsf F)^\perp\),
of codimension at most \(l+n\). If \(y\in V_0\), then for the
lift \(y+x\) just used, \(\gamma^{-1}x\) is isotropic and
orthogonal to \(\mathsf F\). Its image in the positive definite
quotient \(X^\perp\cap z^\perp/X\) must therefore be zero.
It follows that \(\gamma^{-1}y\in y'+X\). The second link has
a lift of the same pair \((y,y')\), so
\((\gamma'\gamma^{-1}-1)y\in X+\gamma'X\).
For integral \(y\) in the source chart, equality of the exact
residues makes \(g^{-1}(\gamma'\gamma^{-1}-1)y\) integral.
Pairing it with the moved augmented frame gives
\(-g^{-1}(\gamma'\mathsf F)^*hy\) by the defining orthogonality
of \(V_0\).
The unsaturated two-frame lattice has image precisely
\(R_{\gamma'}\) under this pairing. Its saturated quotient has
order \(d_{\gamma'}\). Thus
\[
      I_{gR_{\gamma'}}(M_{\gamma'}(V_0))\mid d_{\gamma'} .
\]
The assertions hold on the finite adelic lattices by extending
the rational subspaces and using the same congruence there.

For fixed \(c,V,t,\gamma\), use \eqref{eq:weighted-frame-index-sum}
with \(V_0\) and the divisibility for \(d_{\gamma'}\) to sum
over \(\gamma'\). Then use the same estimate with \(V\) and the
divisibility for \(g^{2fd_j}F_\gamma(V)\) to sum over \(\gamma\).
The product of bounds is
\[
 b^{2000n^6(2l+n+2)f}\le \tau^{l+1}.
\]
The inequality follows from \(k\ge1000(2n)^9\) and
\(2l+n+2\le3n(l+1)\). There are \(|J|\) labels \(t\). Count
each ordered pair once, with the label of its block and its
associated \(V\).
With \(M_0=|J|\,|\mathrm{Cl}|\,N^{-kf}\), insertion of
\eqref{eq:weighted-marked-disc-sum} bounds the sum of the ordered
weights at codimension \(l\) by
\[
   \frac{|J|}{M_0(2\tau^2)^l}
     \tau^{l+1} |\mathrm{Cl}|N^{-kf}\tau^{l+1}
       =2^{-l}\tau^2 .
\]
Summing \(l\ge0\) gives, at each level \(j\),
\begin{equation}
 \label{eq:weighted-pair-weight-sum}
 \sum_{c,c',\gamma,\gamma'}\omega(\gamma,\gamma')\le2\tau^2 .
\end{equation}
The weights are nonnegative, so the bound also holds after
restricting the residues.

\paragraph{The bordered Gram determinant on the class lattice.}
\teamanchor{proof.weighted-bordered-link-lattice}%
Let all residues in \(\Omega\) fix nonzero frame vectors at places
with total norm at least \(L_*\ge1\), counting chosen and conjugate
places separately. Keep the notation of the pair count. Let \(X\) be the isotropic
frame span, \(M=X_0\oplus Ez\) the middle space, \(h\) the ambient
Hermitian Gram matrix, and \(\Lambda_c\) the self-dual adelic
class lattice. Gram entries are written \(v^*h w\). Intersections
of a rational subspace with an adelic lattice use its adelic span.
For a term \(\gamma\) of level \(j\), put \(d=\min(j,a)\),
\(t=a-d\), \(A=X+\gamma X\), and \(I=X\cap\gamma X\). The
columns of
\[
 F=(e_0,\ldots,e_{a-1},\gamma e_0,\ldots,\gamma e_{d-1})
\]
are a basis of \(A\). For \(j\le a\), the leading minor of size
\(j\) implies that the first \(j\) isotropic vectors are
independent modulo \(I\). The shared vectors at positions
\(j,\ldots,a-1\) give an independent family in \(I\) with
unit triangular last \(t\) coordinates. The same holds in
the moved frame after rescaling the common leading coefficient.
For \(j=a+1\), invertibility of the full frame pairing gives
\(I=0\), since a vector in \(I\) would pair to zero with the entire
moved frame. Thus \(\dim I=t\) in both cases. The map
\[
 \ell_\gamma:A^\perp\longrightarrow M^2,\qquad
 v\longmapsto ([v],[\gamma^{-1}v])
\]
has kernel \(I\) and image \(L_\gamma=\operatorname{link}(\gamma)\).
Its image is isotropic for \(h_M\oplus(-h_M)\) and has
dimension \(k+1\), so it equals its orthogonal complement for that
form.

Write \(S_0=(e_d^*,\ldots,e_{a-1}^*)\), \(p=(z,\gamma z)\)
and \(P_0=(S_0,p)\). The bordered matrix is
\[
 B_\gamma=(F,P_0)^*h(F,P_0)+\operatorname{diag}(0,N1_{t+2}).
\]
The notation \([u]\) for a nonzero finite idele means its inverse
finite modulus, so \([u]=|\mathrm{Nm}_{E/\mathbf Q}(u)|\) on \(E^\times\).
Group the columns as \((\gamma e_{<d},S_0,\gamma z)\) and
\((e_{<a},z)\). The second diagonal block is zero, since the
added \(N\) cancels \(h(z,z)=-N\). The cross block \(R\) has the
first \(d\) rows of \(Z(\gamma^{-1})\), the last \(t\) isotropic
identity rows and the last row of \(Z(\gamma^{-1})\).
Hence \([\det B_\gamma]=[\det R]^2\).
For \(j=a+1\), \(R=Z(\gamma^{-1})\). Otherwise replace the
last row of \(R\) by the last identity row to obtain \(Y\).
Then \(\det Y=\det Z_j(\gamma^{-1})\). A shared terminal vector
can be given terminal coordinate one in the first frame and zero
in its last \(t\) isotropic coordinates by subtracting shared
isotropic vectors. Its leading coefficient in the other frame
has absolute value one at every complex place. Its first-frame
coordinate vector is \(Y^{-1}e_{\mathrm{last}}\), because it is
orthogonal to \(\gamma e_{<d}\). The row replacement therefore
multiplies \(\det Y\) by \(-N\) times a scalar of norm one.
In the notation of the cut block sizes, this gives%

\begin{equation}
 \label{eq:weighted-bordered-det}
 [\det B_\gamma]=(N^{2f}D_j(\gamma))^2 .
\end{equation}

Let \(Q=\tfrac12\operatorname{diag}(1_k,N,1_k,N)\) on \(M^2\),
and let \(\mathcal L_\gamma=\ell_\gamma(\Lambda_c\cap A^\perp)\).
For an adelic basis \(v\) of a lattice in this positive form write
\(\operatorname{disc}_Q(v)=[\det(v^*Qv)]^{1/2}\).
Choose a rational basis \((u_I,u_L)\) of \(A^\perp\) with
\(u_I\) a basis of \(I\), \(S_0^*h u_I=1_t\) and
\(S_0^*h u_L=0\). The projection on the last \(t\) isotropic
coordinates of \(I\) is invertible by the shared vectors, so
this choice is possible. The columns \(\ell_\gamma(u_L)=v\)
are a basis of the link. In the flag \(I\subset A^\perp\),
choose an integral adelic basis of the saturated intersection
with \(\Lambda_c\), of the form
\(\mathcal U=(u_I,u_L)\left(\begin{smallmatrix}A_0&B_0\\0&E_0\end{smallmatrix}\right)\).
Choose the basis over each valuation ring by extending a basis of
the primitive first lattice. The associated changes are unimodular
outside a finite set. The columns \(vE_0\) are a basis of
\(\mathcal L_\gamma\).

Let \(\iota=[\Lambda_c\cap A:\langle F\rangle]\), with the spans
taken over \(\widehat{\mathcal O}_E\). The complementary-minor
identity on this lattice gives
\[
 [\det B_\gamma]=[N]^{t+2}\iota^2
  [\det(\mathcal U^*(h+N^{-1}hP_0P_0^*h)\mathcal U)].
\]
To see the identity, first replace \(F\) by a primitive basis
\(F_{\rm sat}\), extracting \(\iota^2\). Primitivity and
self-duality make \(F_{\rm sat}^*h\) a surjection on the integral
ambient lattice. In the unimodular basis \((T,\mathcal U)\)
provided by a section \(F_{\rm sat}^*hT=1\), let \(J_0\) be
the ambient Gram matrix and \(B\) the coordinates of \(P_0\).
The bordered Gram matrix for \(F_{\rm sat}\) is the principal
minor deleting the \(\mathcal U\)-indices of
\[
 \begin{pmatrix}
  J_0^{-1}&B\\ B^*&B^*J_0B+N1
 \end{pmatrix}.
\]
The Schur complement gives the full determinant and upper
inverse block, respectively,
\[
 \frac{N^{t+2}}{\det J_0},\qquad J_0+N^{-1}J_0BB^*J_0.
\]
Jacobi's identity gives the formula since \([\det J_0]=1\).

In the rational basis \((u_I,u_L)\) the last Gram matrix before
the adelic basis change is \(\operatorname{diag}(N^{-1}1_t,v^*Qv)\).
Indeed the \(S_0\)-pairings give the first block. The two middle
components of \(\ell_\gamma\) have the same \(h_M\)-pairing on
the link, and the \(z,\gamma z\) terms change their negative
coordinates to positive ones. The factor
\([N]^{t+2}[N^{-1}]^t=[N]^2\) cancels \(N^{4f}\) in
\eqref{eq:weighted-bordered-det}, giving
\[
 \operatorname{disc}_Q(\mathcal L_\gamma)[\det A_0]\iota
     =D_j(\gamma).
\]

The class chart fixes \(e_i,z,e_i^*\). Its other columns use the
middle lattice basis with its marked coordinate. The map
\(x\mapsto(\gamma f)^*h x\) on the integral unmoved isotropic
lattice has image \(R_\gamma\) and kernel \(I\cap\Lambda_c\).
For the kernel, \(\gamma^{-1}x\) is isotropic and orthogonal to the
unmoved augmented frame. Its class in the
positive definite quotient of \(X^\perp\cap z^\perp\) by \(X\)
is zero. This proves the kernel identity over \(E\) and hence
in the adelic chart. Modulo the image of the first \(d\)
unmoved isotropic vectors, the quotient is the last \(t\)
coordinates modulo \(A_0\widehat{\mathcal O}_E^t\). Its index
is \(I_j(\kappa)=[\det A_0]\). In the other direction, insert
the whole two-frame lattice between \(\langle F\rangle\) and
\(\Lambda_c\cap A\), extracting its saturation index \(d_\gamma\).
Pairing with the unmoved augmented frame kills \(X\), and maps
the remaining index onto the quotient of the columns for all
\(\gamma e_i\) by those for \(i<d\). Those columns are the
adjoints of the isotropic rows at \(\kappa^{-1}\). Thus
\(I_j(\kappa^{-1})d_\gamma\) divides \(\iota\), and%

\begin{equation}
 \label{eq:weighted-bordered-lifts}
 \operatorname{disc}_Q(\mathcal L_\gamma)
       I_j(\kappa)I_j(\kappa^{-1})d_\gamma\le D_j(\gamma).
\end{equation}

\paragraph{Separating the common-link and terminal factors.}
Let \(L=L_\gamma\cap L_{\gamma'}\), \(L_0=L\cap X_0^2\), and
let \(V\) be its first projection. Use \(Q\)-orthogonal
complements for the rational flag \(L_0\subset L\subset L_\gamma\).
An adapted adelic basis of \(\mathcal L_\gamma\) is upper triangular
in this flag. Its discriminant is the product of the discriminants
of the three diagonal lattices. The first projection identifies
the form on \(L_0\) with the definite form on \(V\). An integral
lift of a vector of \(L_0\) has the form \(x+x_0\), with
\(x\in\Lambda_c\cap V\), \(x_0\) in the integral isotropic
lattice, and is orthogonal to the entire moved frame. Hence
\((\gamma f)^*h x=-(\gamma f)^*h x_0\in R_\gamma\). The first
diagonal lattice therefore has discriminant at least
\(d_c(V)F_\gamma(V)\), by the finite index of this frame-value
condition on \(\Lambda_c\cap V\).

Let \(z_0\) take pairings with \(z\) on the two components of
the link. On \(L_\gamma\) it is represented for \(Q\) by two
vectors \(\epsilon_1=(u-z,yz)\), \(\epsilon_2=(\bar y z,u'-z)\)
in \(L_\gamma\). At top level obtain \(\epsilon_1\) by applying
\(\gamma f\) to \(NZ(\gamma)^{-1}e_{\mathrm{last}}\) and taking
its link image. Then \(y=N\det Z_a/\det Z\) and
\(\delta(\gamma)=\det Z\,\overline{\det Z}(1-y\bar y)\). At lower levels use
a shared terminal vector, giving \(y\bar y=1\). The inverse
construction gives the other vector with terminal multiplier
\(\bar y\), by isotropy for the difference form. This isotropy
also gives \(\epsilon^*Q=z_0\) on the link. Their Gram is
\(N\left(\begin{smallmatrix}1&-\bar y\\-y&1\end{smallmatrix}\right)\).
By positivity its rank is the rank of \(z_0\) on the link, one
below the top level and two at the top.

For the middle diagonal lattice, of rank \(r_0=\dim(L/L_0)\),
this shows that \(l=k-\dim V=i-1+r_0\le i+(j-a)_+\). Its
terminal pairings agree with those of the full integral lifts.
Thus they are integral and have a nonzero minor of
size \(r_0\). Let \(L'=L_*\) when \(j=a+1\) and \(L=L_\gamma\),
and \(L'=1\) otherwise. In the first case \(r_0=2\), and the
terminal determinant has index at least \(L_*\) by the
fixed-vector determinant test below. In the other cases the
nonzero integral minor has index at least one. Gram
Cauchy--Schwarz on the corresponding \(r_0\) columns of
\(\epsilon\) bounds that index by their discriminant times
the discriminant of the middle diagonal lattice. The former
factor is \(1\) for \(r_0=0\), \(N^f\) for \(r_0=1\), and
\(x(\gamma)/D_j(\gamma)\) for \(r_0=2\). The last equality
uses \(r_0=2\) only at top level and the factor \(N^{2f}\)
in \(D_j(\gamma)\).

For the determinant test, work at one of the specified split
places and use the reduction of the lattice chart. If the
terminal determinant were a unit, the two forms defined by the
integral lifts, which vanish on \(X\) and \(\kappa X\), would
force both terminal coefficients of every common vector of the
two augmented frames to be zero. Suppose a nonzero common vector
has last nonzero isotropic coefficients \(x_b,y_{b'}\) on the
two sides. For any linear form \(\lambda\) vanishing on
the first \(b+1\) and moved first \(b'+1\) isotropic vectors,
the rank-one translation \(1+u\,v\lambda\), \(u\) in the
residue field, belongs to both flag unipotents. At the conjugate
place the corresponding inverse adjoint fixes the augmented
frame, so its simple-root sum is zero. Lift the two translations
separately, using the corresponding flag vectors and linear
forms in their respective coordinates. The lifts can be supported
on this one split pair. The reductions intertwine at both places
by inverse adjoint, including when the fixed vector is on the
conjugate side. The locally self-dual phase has conductor
\(\mathcal O_{E,w}\) at the working place \(w\), where \(g\) has
valuation one. Division by \(g\) therefore gives a nontrivial
additive character of its residue field. Comparing the phases
for all \(u\) gives
\(x_b\lambda(f_{b+1})=y_{b'}\lambda(\kappa f_{b'+1})\).
The annihilator relation gives a common vector with these same
leading coefficients at the next indices. Iterating reaches
a nonzero terminal coefficient. This contradicts the unit
determinant since a fixed nonzero frame vector is already a
common vector. This applies at each chosen or conjugate place
separately, so the product of their norms divides the ideal
index of the determinant.

Write \(\mathcal Y_\gamma\) for the third diagonal lattice
in the complement of \(L\) in \(L_\gamma\). Combining the first
and the middle factors with \eqref{eq:weighted-bordered-lifts}
gives exactly
\[
 L' d_c(V)F_\gamma(V)d_\gamma
               \operatorname{disc}_Q(\mathcal Y_\gamma)
       \le B_j(\gamma).
\]
The pairing for \(h_M\oplus(-h_M)\) between the complements of
\(L\) on the two sides is nondegenerate. It equals the pairing
of the integral lifts by \(h(1-\gamma\gamma'^{-1})\), since
components in the common link pair to zero. Congruence of the
two term positions makes this pairing divisible by \(g\).
The difference form is twice a \(Q\)-unitary change, so the
nonzero pairing determinant in codimension \(i\) gives
\(\operatorname{disc}_Q(\mathcal Y_\gamma)
\operatorname{disc}_Q(\mathcal Y_{\gamma'})\ge(g/2)^{2if}\)
by Gram Cauchy--Schwarz. Multiplication and taking square roots
give the pair charge%

\begin{equation}
 \label{eq:weighted-pair-gauge}
 \sqrt{B_j(\gamma)B_j(\gamma')}
 \ge (g/2)^{if} L' d_c(V)
        \sqrt{F_\gamma(V)F_{\gamma'}(V)d_\gamma d_{\gamma'}} .
\end{equation}

\paragraph{The charge for a pair of cut terms.}
\teamanchor{proof.weighted-crude-energy}%
Retain the top-level diagonal squares for links in $\mathcal R$.
The omitted terms consist of all lower-level pairs and the top-level
pairs with distinct links or a common link outside $\mathcal R$. Inserting
\eqref{eq:weighted-pair-gauge} into \eqref{eq:weighted-class-size}
and keeping the extra factor $d_c(V)^{-1}$ gives, for an omitted pair,
\[
 u_j(\gamma)u_j(\gamma')\le
 \frac{\tau^4\mathcal D_j(2\tau^2)^l(2/g)^{ikf}}{(L')^k}
 \sqrt{\omega(\gamma,\gamma')\omega(\gamma',\gamma)} .
\]
The extra powers of the positive integer indices and of
$(g/2)^{if} L'$ can be dropped because these quantities are at
least one. Put \(\eta=2\tau^2(b/g)^{kf}\). The
\hyperlink{proof.weighted-energy-ratios}{energy ratios on this datum}
give \(\eta\le1\) and
\(\tau^{18}\eta\mathscr M=2(b^6/g)^{kf}\mathscr M\le\mathscr D\).
Fix
$C_*\ge\mathscr D$, with $C_*\ge\tau^{20}\mathscr D$ if depth zero
occurs, and with $C_*\ge\tau^{12}\mathscr M/L_*^k$ if top links
are omitted. Then the coefficient of the geometric mean is at
most $C_*/\tau^3$ in every omitted pair.

For $j=0$ the bound follows from $\tau^{17}\mathscr D\le C_*/\tau^3$.
For $1\le j\le a$, the factor $\eta^i\le1$ leaves at most
$\tau^{17-32j}\mathscr D$. For $j=n,i\ge1$, use $l\le i+1$
and $2\tau^6\eta\mathscr M\le 2\tau^{-12}\mathscr D$.
For $j=n,i=0$ use $2\tau^6\mathscr M/L_*^k\le 2\tau^{-6} C_*$.
The inequalities use $b\ge1000$ and $\tau\ge2$.

At fixed $(c,s,c')$, sum the amplitudes within each link before
expanding the squared norm. Keep the retained diagonal link squares
and bound the remaining inner products by products of norms, using
\eqref{eq:weighted-class-size} and the bound for omitted pairs.
A pair with fixed $c,c'$ determines its
residue $s$, so it enters the sum over $\Omega$ once. By AM--GM and
\eqref{eq:weighted-pair-weight-sum}, the total omitted energy at
level $j$ is at most
\[
 \frac{C_*}{2\tau^3}\sum_{c,c',\gamma,\gamma'}
       \bigl(\omega(\gamma,\gamma')+\omega(\gamma',\gamma)\bigr)
 \le\frac{2C_*}{\tau}
 \le \frac{b^{-30} C_*}{4^{n-j}}.
\]
Here $\tau\ge b^{n+31}$ on the datum.

For a stable set $T$, partition the degenerate terms with agreeing
rational characters by their least level $j<n$. The least-level
sets are stable because each level and the character-agreement
condition are invariant under the two rational unipotent actions.
Terms with disagreeing rational characters have zero amplitude.
The norm of the entire cut degenerate part is at most
$b^{-15}\sqrt{C_*}\sum_{j=0}^{n-1}2^{-(n-j)}\le b^{-15}\sqrt{C_*}$.
If the retained cut link squares at the top level sum to at most
$\nu^2 w_*$, the top norm is at most $\sqrt{w_*+b^{-30}C_*}$.
The triangle inequality and \eqref{eq:weighted-cut-energy-error}
therefore give
\begin{equation}
 \label{eq:weighted-crude-norm}
 \|A_T\|_\Omega\le \sqrt{w_*}+3b^{-15}\sqrt{C_*}.
\end{equation}
Young's inequality with parameter $b^{-4}$ gives the stated full
energy bound $(1+b^{-4})^2w_*+b^{-12}C_*$. Indeed the two
coefficients supplied by Young are $1+b^{-4}$ and
$9(1+b^4)b^{-30}$, which are no larger than the stated bounds.

\subsubsection{The full energy on the required residue sets}
On \(\Omega_A\) take \(C_*=\mathscr M_A\), using
\(\tau^{44}\mathscr D\le\mathscr M\) from the
\hyperlink{proof.weighted-energy-ratios}{datum ratios} and \(|A|\le f\).
For proper \(A\) retain all top links and set
\(w_*=(1+b^{-4})\mathscr M_A\) by the
\hyperlink{proof.weighted-finite-bessel-comparison}{cut open-link estimate}.
When \(A\) is the full set, retain no links, take \(w_*=0\)
and use \(L_*\ge g_0^f\), which gives
\(\tau^{12}\mathscr M/L_*^k\le\mathscr M_A\).
The crude estimate with these constants gives
\begin{equation}
 \label{eq:weighted-open-energy}
    \mathscr E_{\rm all}(\Omega_A)\le(1+4b^{-4})\mathscr M_A.
\end{equation}
The constant follows from \((1+z)^3+z^3\le1+4z\)
at \(z=b^{-4}\).

\paragraph{The complement on the two required residue sets.}
\teamanchor{proof.weighted-complement-crude}%
Set \(\Omega_i^\perp=JG_i\) and \(T=S(F)^c\), and retain no links.
The coordinate away from $G_i$ reduces to a Bessel-subgroup
element. It fixes the first isotropic frame vector at every chosen
place and its conjugate over $g_{1-i}$, so $L_*=g_{1-i}^{2f}$.
By the \hyperlink{proof.weighted-compatible-orbits}{depth-zero calculation},
a term of depth zero with agreeing rational characters lies in \(S(F)\).

The ratio of the two level primes is at most $b$. Thus
\[
 \frac{\tau^{12}\mathscr M}{L_*^k}
 \le (b^4/g)^{kf}\mathscr M
 \le \tfrac12 b^{-2kf}\mathscr D\le\mathscr D,
\]
The middle inequality uses
\(2(b^6/g)^{kf}\mathscr M\le\mathscr D\) from the
\hyperlink{proof.weighted-energy-ratios}{datum ratios}. Take $C_*=\mathscr D$ and
$w_*=0$ in \eqref{eq:weighted-crude-norm}. The normalized unfolding
identifies the complementary amplitude with \(P^*\rho(s)P-T_S(s)\).
Thus
\begin{equation}
 \label{eq:weighted-complement-energy}
    \mathscr E_{S(F)^c}(\Omega_i^\perp)
       \le9b^{-30}\mathscr D\le b^{-12}|J|C .
\end{equation}

\subsection{The two projected trace moments}
\label{sec:trace-projected-moments}

\subsubsection{The finite Bessel phase}
\teamanchor{proof.weighted-finite-bessel-phase}%
Write \(\chi_U^\natural(s)=|G|^{-1}\sum_{u\in G}\chi_U(usu^{-1})\)
and use counting measure. At a chosen place
above \(g_i\), put \(q=g_i\), \(a=\varrho\ge1\), \(n=k+2a+1\), and
\(V=\mathbf F_q^n\). At the split place the residual group is
\(\mathrm{GL}(V)\). Order the frame and its dual as
\[
 e_1,\ldots,e_a,\quad [z,X_0'],\quad e_a^*,\ldots,e_1^* .
\]
Here \(X_0'\) is the orthogonal complement of \(z\) in the middle
block over the residue field. The lattice change preserves \(z\),
of norm \(-N\), and \(N\) is a unit at this place.
The image of the integral unipotents is \(1+\mathfrak u\), with
\(\mathfrak u\) the strictly block upper triangular matrices for
block sizes \((1^a,k+1,1^a)\). To lift a residue, lift the strictly
upper blocks in the chosen split component. At its conjugate component
use the inverse transpose transported by the lattice Gram matrix.
These integral lifts are block unitriangular and can be set to the
identity away from the chosen pairs of places.

The unipotent character has the simple entries joining
\(e_1,\ldots,e_a,z\) at the chosen place. At the conjugate place the
inverse transpose moves those entries to the successive links joining
\(z,e_a^*,\ldots,e_1^*\). In fact the adjacent block of the inverse is
the negative of the original adjacent block. The inverse Gram matrix
interchanges the paired isotropic vectors, and the middle boundary
uses the covector \(h(z,\cdot)\), which takes the nonzero value
\(-N\) on \(z\). At both places the local integers are their own
annihilator for \(\psi_f(-x/\varpi)\). Dividing by the level prime of
valuation one gives nontrivial residue characters. Relative to one fixed nontrivial
additive character \(\psi\) of \(\mathbf F_q\), each link has a
nonzero coefficient. Conjugating by a diagonal change of basis along
the chain makes them all one. Such a change preserves
\(\mathfrak u\) and the squared norm of the conjugacy average.
With \(J_0\) the resulting lower shift along this chain, the phase is
\(\psi(\operatorname{tr}(J_0X))\) at \(1+X\), \(X\in\mathfrak u\),
and zero elsewhere.

\leavevmode\teamanchor{proof.quadratic-row-contraction}%
Let \(\mathfrak p\) be the block upper triangular algebra including
its diagonal blocks, and let \(\chi^\natural\) denote the local
conjugacy average. For
\(F(X)=1_{\mathfrak u}(X)\psi(\operatorname{tr}(J_0X))\) on
\(\operatorname{End}(V)\), use the counting transform
\(\widehat F(A)=\sum_X F(X)\psi(-\operatorname{tr}(AX))\).
An entry in a strict upper block of \(X\) pairs with the transposed
entry of \(A\), so \(\mathfrak u^\perp=\mathfrak p\) for the trace
pairing. Thus \(\widehat F=|\mathfrak u|1_{J_0+\mathfrak p}\).
Fourier transform commutes with conjugacy averaging. The average
of \(F\) is supported on nilpotents, and \(X\mapsto 1+X\) identifies
it there with \(\chi^\natural\), with \(\chi^\natural(1)=F(0)=1\).
Plancherel, with \(A\) uniform in \(\operatorname{End}(V)\), gives
\[
 \|\chi^\natural\|_{\ell^2(\mathrm{GL}(V))}^2
   =|\mathfrak u|^2\,\mathbb E_A p(A)^2,\qquad
 p(A)=\mathbb P_{g\in\mathrm{GL}(V)}(g^{-1}Ag\in J_0+\mathfrak p).
\]

In an ordered basis \((b_1,\ldots,b_a,z,x_1,\ldots,x_k,t_1,\ldots,t_a)\)
write \(b_{a+1}=z\), \(c_i=t_{a+1-i}^*\) for \(1\le i\le a\),
and \(c_{a+1}=z^*\), using the dual basis. The lower blocks of
\(J_0+\mathfrak p\) prescribe the first \(a\) columns and last \(a\)
rows below the diagonal blocks. Equivalently,
\[
 A b_i-b_{i+1}\in\langle b_1,\ldots,b_i\rangle,\qquad
 c_i A-c_{i+1}\in\langle c_1,\ldots,c_i\rangle
 \quad(1\le i\le a).
\]
Starting at \(v=b_1\) and \(\lambda=c_1\), the two lists are unit
triangular changes of \(v,Av,\ldots,A^av\) and
\(\lambda,\lambda A,\ldots,\lambda A^a\). Such changes preserve the
evaluation matrix with only its last diagonal entry equal to one.
Hence the dual-basis conditions \(c_i(b_j)=0\) except for
\(c_{a+1}(b_{a+1})=1\) are equivalent to
\[
 \lambda A^h v=0\quad(0\le h<2a),\qquad \lambda A^{2a}v=1 .
\]
These moments force independence of both sequences through power
\(2a\). A dependence with highest index \(h\) would give a
contradiction after multiplying by \(A^{2a-h}\) and evaluating
against the other initial vector or covector. For each \(v\) with
independent sequence there are \(q^k\) choices of \(\lambda\), since
the moments prescribe \(2a+1\) independent evaluations.
Each pair gives \(q^{a(a+1)}\) choices of the two unit triangular
changes. The \(x_i\) lift an ordered basis of
\(\bigl(\bigcap_{j=1}^{a+1}\ker c_j\bigr)/\langle b_1,\ldots,b_a\rangle\),
which has dimension \(k\), with \(q^a\) choices of lift per vector.
Each \(t_i\) can be any vector in its prescribed affine
\(c_j\)-evaluation fibre of size \(q^{n-a-1}\). These choices complete
the basis and their counts are constant. It follows that \(p(A)\) is
proportional to the fraction \(d(A)\) of vectors with independent
sequence through power \(2a\). The affine codimension gives
\(\mathbb E_A p(A)=|\mathfrak u|^{-1}\).
For a uniform \(A\) and
uniform \(v\), expose \(v,Av,\ldots,A^{2a}v\) in order. After
independence up to any given step, the next vector is the image of a
new independent input to the uniform linear map, and hence is
uniform in \(V\). Thus
\[
 \mathbb E_A d(A)=\prod_{j=0}^{2a}(1-q^{j-n}),
 \qquad
 \|\chi^\natural\|_{\ell^2(\mathrm{GL}(V))}^2
 =\frac{\mathbb E_A d(A)^2}{(\mathbb E_A d(A))^2}
 \le \prod_{j=0}^{2a}(1-q^{j-n})^{-1}.
\]
The phase and its conjugacy average factor over the \(2f\) split
factors of \(G\). The denominator product is at least
\(1-2f/(q_{\min}^k(q_{\min}-1))>1/2\), using
\(q_{\min}=\min(g_0,g_1)\ge b^{10}\) and \(f\le b\) for large \(x\).
Consequently
\[
 \sum_{s\in G}|\chi_U^\natural(s)|^2\le2 .
\]

\paragraph{The projected covariance.}
\teamanchor{proof.weighted-projected-moment}%
Put $\Theta(s)=\|K(s)\|_{\rm HS}^2$.
It is nonnegative and of positive type since it is the Hilbert--Schmidt
pairing of $PP^*$ with $\rho(s)PP^*\rho(s)^*$. Choose $A$ and fixed
vectors to maximize $b^{6k|A|}\sum_{s\in F_A}\Theta(s)$.
Write $M_A=\sum_{s\in F_A}\Theta(s)$. We claim that $\Omega_A$ has
mass at least $(1-b^{-4})M_A$. For full $A$ this holds because
$\Omega_A=F_A$. For proper $A$ take a missing place with residue
field $\mathbf F_q$. Maximality bounds the $\Theta$-mass of
the stabilizer in $F_A$ of any prescribed nonzero vector of the frame
or dual frame there by $Y=b^{-6k}M_A$.

For a leading $l$-by-$l$ frame block of $s$ at this place, write it
as $A_1^\mathsf{t}\pi(s)A_0$, where $\pi$ acts on $\mathbf F_q^r$ and
$A_0,A_1$ are the frame and paired-frame inclusions of $\mathbf F_q^l$.
For a nontrivial additive character $\psi$ of $\mathbf F_q$, the left
kernel size equals $\sum_y\mathbb E_z\psi(y^\mathsf{t}A_1^\mathsf{t}\pi(s)A_0z)$
and is at least $q$ for a singular block. The two axes of this character
sum cost at most $2M_A$ after multiplying by $\Theta$ and summing.
For $y,z\ne0$, use the delta basis for $\pi(s)A_0z$ and the orthonormal
Fourier basis for the contragredient orbit of $A_1y$. Tensor each with
vectors $u_s$ having $\langle u_a,u_b\rangle=\Theta(a^{-1}b)$.
The squared norm of either sum of tensor vectors over $s\in F_A$ equals
$|F_A|$ times the $\Theta$-mass of the corresponding stabilizer, by expanding
the squared norm and grouping by $a^{-1}b$. The mixed pairing of the two
sums equals $|F_A|q^{-r/2}$ times the corresponding phase sum.
Cauchy--Schwarz therefore bounds that sum by $q^{r/2}Y$. Summing in
$y$ and averaging in $z$ gives
\begin{equation*}
 q\sum_{\substack{s\in F_A\\\det(A_1^\mathsf{t}\pi(s)A_0)=0}}\Theta(s)
       \le 2 M_A + q^{l+r/2}Y\le 3M_A .
\end{equation*}
The last bound uses $l\le\varrho+1$, $r=k+2\varrho+1$, $q\le b^{11}$
and $k\ge1000(2\varrho+2)$, which gives
$11(l+r/2)\le 6k$ through $l=\varrho+1$. The union bound over all
these minors costs at most $3(\varrho+1)/q\le b^{-4}$ of $M_A$,
since $\varrho+1\le k\le b$ and $q\ge b^{10}$. Each residue in
$F_A\setminus\Omega_A$ has a singular leading block at the missing
place. This proves the claim for proper $A$.
For every $A$ chosen by maximality, \eqref{eq:weighted-open-energy}
now gives $(1-b^{-4})M_A\le(1+4b^{-4})\mathscr M_A$. Comparing
with the empty choice yields
$\sum_s\Theta(s)\le b^{6k|A|}M_A\le(1+9b^{-4})\mathscr M$.

For the rank argument use the projected covariance
\begin{equation*}
   H=|G|^{-1}\sum_s P_W\rho(s)PP^*\rho(s)^*P_W .
\end{equation*}
\teamanchor{proof.weighted-covariance-identity}%
\leavevmode\teamanchor{proof.full-trace-identity}%
For a finite family of maps \(L_s\) into the same Hilbert space,
cyclicity of trace gives
\[
 \operatorname{tr}\Big(\big(\textstyle\sum_s L_sL_s^*\big)^2\Big)
   =\sum_{s,t}\operatorname{tr}(L_t^*L_sL_s^*L_t)
   =\sum_{s,t}\|L_s^*L_t\|_{\rm HS}^2.
\]
Here \(L_s=\rho(s)P\), so \(L_s^*L_t=K(s^{-1}t)\).
Each relative translate occurs \(|G|\) times, so the squared
Hilbert--Schmidt norm of the ambient covariance is
\(|G|^{-1}\sum_s\Theta(s)\). Multiplication on both sides by the
orthogonal projection \(P_W\) decreases this norm. Applying
\eqref{eq:weighted-row-mass} to the same \(W\) gives
\begin{equation}
 \label{eq:weighted-projected-covariance}
  \frac{R\operatorname{tr}(H^2)}{C^2}\le 1+9b^{-4}.
\end{equation}

\paragraph{The two complementary estimates needed for rank.}
\teamanchor{proof.weighted-induced-bad-trace}%
Fix \(i\in\{0,1\}\). Write \(D_i=J\cap G_i\), \(\tau_i=T_S|_{D_i}\) and
\(E(s)=K(s)-T_S(s)\). On \(G_i\), \(T_S\) is the unitary
representation \(\tau_i\) extended by zero. Both \(K\) and \(T_S|_{G_i}\)
take inversion to adjunction. Applying this to the left covariance under
\(J\) from Section~\ref{sec:trace-normalization} gives
\(E(hd)=E(h)\tau_i(d)\) for \(h\in G_i\), \(d\in D_i\).
Choose a representative \(h\) of each coset \(hD_i\) in \(G_i\).
The map \(J\times G_i\to JG_i\) has \(|D_i|\) preimages at each
point. By the two covariance identities and unitarity,
\[
 \sum_h\|E(h)\|_{\rm HS}^2
   =\frac1{|D_i|}\sum_{g\in G_i}\|E(g)\|_{\rm HS}^2
   =C\Delta_i,\qquad
 \Delta_i=\frac1{|J|C}\sum_{s\in JG_i}\|E(s)\|_{\rm HS}^2 .
\]
Realize \(\operatorname{Ind}_{D_i}^{G_i}\tau_i\) on the functions
\(f(hd)=\tau_i(d)^{-1}f(h)\), with the norm summed over the cosets \(hD_i\).
Let \(\iota v\) be the function supported on \(D_i\) with value \(v\)
at \(1\). This is an isometric inclusion of the column space.
For \(a=\sum_{g\in G_i}a(g)g\) a self-adjoint central idempotent, let
\(\Pi_a\) be its orthogonal projection in this left-translation action.
Then \((\Pi_a\iota v)(h)=\sum_{d\in D_i}a(hd)\tau_i(d)v\) and
\(\iota^*\Pi_a\iota=U_a:=\sum_{d\in D_i}a(d)\tau_i(d)\).
The block row \(Tf=\sum_h E(h)f(h)\) has squared Hilbert--Schmidt norm
\(C\Delta_i\). Right covariance gives
\(X_a=\sum_{g\in G_i}a(g)E(g)=T\Pi_a\iota\).
Since \(\|\Pi_a\iota\|_{\rm op}\le1\) and
\(\|\Pi_a\iota\|_{\rm HS}^2=\operatorname{tr}U_a\), the norm and trace
bounds are
\[
 \|X_a\|_{\rm HS}^2\le C\Delta_i,\qquad
 |\operatorname{tr}X_a|\le\sqrt{C\Delta_i\,\operatorname{tr}U_a}.
\]
For \(a_i=1-e^{(i)}\), put \(p_i=C^{-1}\operatorname{tr}U_{a_i}\).
Since \(U_{a_i}=\sum_{g\in G_i}a_i(g)T_S(g)\), the trace bound reads
\[
 \left|\frac{\operatorname{tr}(P^*\rho(a_i)P)}{C}-p_i\right|
 \le\sqrt{p_i\Delta_i}.
\]

\paragraph{The contribution of the excluded types.}
\teamanchor{proof.weighted-phase-share}%
The one-factor trace formula and centrality of \(a_i\) give
\(p_i=\sum_{g\in G_i}a_i(g)\chi_i^\natural(g)\), where
\(\chi_i^\natural\) is the conjugacy average of the phase on \(G_i\).
The full phase average factors over \(G_0\times G_1\), and each factor
equals one at the identity. The
\hyperlink{proof.weighted-finite-bessel-phase}{finite phase bound}
therefore gives \(\|\chi_i^\natural\|_2^2\le2\) in counting measure.
Since \(\|a_i\|_2^2=(a_i^*a_i)(1)=\beta_i\), Cauchy--Schwarz
and \eqref{eq:weighted-bad-share} give
\[
 0\le p_i\le\sqrt{2\beta_i}\le b^{-4}.
\]

\paragraph{The projected diagonal bound.}
\teamanchor{proof.weighted-diagonal-bad}%
Taking \(a\) to be the identity of \(\mathbf C[G_i]\) gives
\(X_a=P^*P-I_C\), so \(\|P^*P-I_C\|_{\rm HS}^2\le C\min_i\Delta_i\).
The two commuting bad projections dominate \(I-P_W\) in sum.
The positive-part trace is the supremum of the trace against
\(0\le Q\le I\), and the trace norm of \(I_C-P^*P\) is at most
\(\sqrt C\|I_C-P^*P\|_{\rm HS}\). Hence
\begin{equation}
 \label{eq:weighted-projected-deficit}
 d_+:=\frac{\operatorname{tr}((I_C-P^*P_WP)_+)}{C}
 \le \min_i\sqrt{\Delta_i}
      +\sum_{i=0}^1\bigl(p_i+\sqrt{p_i\Delta_i}\bigr)
  \le 5b^{-4}.
\end{equation}
By \eqref{eq:weighted-complement-energy}, \(\Delta_i\le b^{-12}\) for
both factors. Thus the middle expression is at most
\(b^{-6}+2b^{-4}+2b^{-8}\le5b^{-4}\).

\subsection{Selection of a common family of rows}
\label{sec:trace-row-selection}

\subsubsection{Selection using the projected maps}
\leavevmode\teamanchor{proof.cut-frame-energy}%
Let \(L_j:V_j\to\mathcal H\) be a finite family of maps between
finite-dimensional Hilbert spaces, and let \(Q_j\) be orthogonal
projections with \(L_j(\operatorname{im}Q_j)\subseteq Z\).
Put \(A=\sum_j L_jL_j^*\), \(A_Q=\sum_j L_jQ_jL_j^*\), and
\(n_j=\operatorname{tr}((I-L_j^*L_j)_+)\).
If \(P_Z\) projects orthogonally onto \(Z\), then
\begin{equation}
 \label{eq:positive-trace-compression}
 \sum_j(\operatorname{rank}Q_j-n_j)
   \le\operatorname{tr} A_Q
   \le\operatorname{tr}(P_Z A)
   \le\sqrt{\dim Z\,\operatorname{tr}(A^2)} .
\end{equation}
For the first inequality, take the trace of \(I-L_j^*L_j\)
against \(Q_j\) and bound it by the trace of its positive part.
For the second, \(A_Q\le A\) and
\(\operatorname{tr} A_Q=\operatorname{tr}(P_Z A_Q)\) by the range
condition. The last is Hilbert--Schmidt Cauchy--Schwarz.

\teamanchor{proof.weighted-frame-compression}%
By \eqref{eq:weighted-projected-deficit},
\(\operatorname{tr}(P^*P_WP)\ge C(1-d_+)>0\) for sufficiently large \(x\),
so \(R>0\).
Put \(\epsilon=(R\operatorname{tr}(H^2)/C^2-1)_+\).
Let \(T_s=P_W\rho(s)P\). For a subspace \(F\subseteq W\), let \(Q_s\)
project onto \(S_s=T_s^{-1}F\). In the
\hyperlink{proof.cut-frame-energy}{positive trace compression estimate}
\eqref{eq:positive-trace-compression}, take \(L_j=T_s\), \(Z=F\)
and \(A=|G|H\). Centrality of \(P_W\) gives
\(T_s^*T_s=P^*P_WP\) for each \(s\), so \(n_j=Cd_+\). Dividing by
\(|G|\) and using the arithmetic--geometric mean gives
\[
 |G|^{-1}\sum_s\dim S_s-Cd_+
 \le \sqrt{\dim F\,\operatorname{tr}(H^2)}
 \le C\sqrt{(1+\epsilon)\frac{\dim F}{R}}
 \le\frac C2\left(1+\epsilon+\frac{\dim F}{R}\right).
\]
If $k_{\rm ram}=C^{-1}\dim\ker\mathcal R$, then
$\dim \mathcal R^{-1}S_s\le \dim S_s+Ck_{\rm ram}$ by rank--nullity.
With $\eta_0=b^{-3/2}$, the bound $d_++\epsilon/2+k_{\rm ram}\le\eta_0$
follows from \eqref{eq:weighted-projected-deficit},
\eqref{eq:weighted-projected-covariance} and the \hyperlink{proof.weighted-central-orbits}{central orbit bound}
$k_{\rm ram}\le f/(N-1)$, since $N-1\ge b^9$ and $x$ is sufficiently
large. On the ramified columns the nonzero scalars from
normalization, the seesaw and the integral scaling of
Section~\ref{sec:weighted-short} preserve these preimages.
Consequently for every $F\subset W$ there is a translate with
\begin{equation}
 \label{eq:weighted-preimage}
  \dim(B_s\mathcal R)^{-1}F
              \le C\left(\frac{1+\dim F/R}{2}+\eta_0\right).
\end{equation}

Start with $F=0$. While the codimension $D_F=R-\dim F$ exceeds
$4\eta_0R$, add the image of the selected translate. The rank gain
is $\Delta\ge C(D_F/(2R)-\eta_0)>0$. The potential
$5R\log(1+D_F/(\eta_0R))$ decreases by at least
$5R\Delta/(D_F+\eta_0R)\ge C$. Thus a set of translates $\mathcal S$
has $|\mathcal S|C\le5R\log(1+1/\eta_0)$ and images spanning a space
of dimension at least $(1-4\eta_0)R$. Since $\eta_0=b^{-3/2}$,
we have $|\mathcal S|C\le5R\log(1+b^2)$.

\paragraph{The common family of rows.}
\teamanchor{proof.weighted-rows}%
From the vectors \(B_s\phi\) with \(s\in\mathcal S\) and \(\phi\)
in the fixed short spanning set, choose a basis \(y=(y_1,\ldots,y_n)\)
of their span. Fix the corresponding presentation \(y_i=B_{s_i}\phi_i\)
for each row and apply Theorem~\ref{thm:short-integral-forms}.
For any coefficient prime \(p\),
embedding \(j\) over \(p\), and twist \(\theta\) of level norm prime
to \(p\), \eqref{eq:weighted-A-paired-index} gives recombinations
\(U_+,U_-\) making these lifted rows integral at \(j\) and
\(j\circ\operatorname{conj}\) for the same \(\theta\), with
\begin{equation}
 \label{eq:weighted-paired-row-allowance}
 \begin{gathered}
  -\log|j(\det U_+)|_p
  -\log|(j\circ\operatorname{conj})(\det U_-)|_p
  \le F_p,\qquad F_p=2|\mathcal S|C e_p\log p,\\
  \sum_p F_p\le 2\delta,\qquad \delta=|\mathcal S|C\mathcal B .
 \end{gathered}
\end{equation}
At infinity \eqref{eq:weighted-short-forms} gives
\(\|\Theta_1 y_i\|_\sigma^2\le e^{h_{\rm sh}}\) at every \(\sigma\).
Applying Hadamard to the Gram matrix of these lifted rows gives
\begin{equation}
 \label{eq:weighted-selected-rows}
  n\ge (1-4\eta_0)R,\qquad
  \delta\le5R\log(1+b^2)\mathcal B,\qquad
  \operatorname{covol}_\sigma^2(\Theta_1y)\le e^V
    \quad\text{for every }\sigma,\qquad V=nh_{\rm sh} .
\end{equation}

\section{Theta maps on the two grids}
\label{sec:weighted-theta-maps}

A trial stage character \(\psi\) is a norm-one Hecke character of
weight zero. Its tame conductor \(Q_\psi\) is a squarefree product
of chosen halves of split pairs of norm prime to \(gN\). It has
nontrivial residue characters on this support and is unramified
off these pairs. Empty support includes the trivial character.
A trial chain character \(\vartheta\) is a stage character for
which \(\vartheta^j\) has the same conductor for \(1\le j\le m\).
The arithmetic datum fixes the levels at the chosen primes,
the base spaces, the real types and the trivial-character lifts.
Write \(\upsilon_E\) for the splitting character of the arithmetic
datum and \(\upsilon\) for its restriction \(\upsilon_{U(1)}\)
to the norm-one torus.

\subsection{The triangles and their first arrows}

\teamanchor{proof.weighted-volume}%
On the good row space \(W\), write \(\Theta_\vartheta\) for the
weighted chain on the \(V\)-column, read in the terminal class-sum
metric, and put \(Z_\vartheta=\det(\Theta_\vartheta^*\Theta_\vartheta)\).
The determinant uses the fixed Petersson metric on \(W\).

\paragraph{The determinant along the triangle.}
\teamanchor{proof.weighted-chain-determinant}%
For a fixed \(m\)-fold twist consider the source triangle. Write
\(a_{i,n}:F_{i,n}\to F_{i,n+1}\) for the lifts,
\(d_{i,n}:F_{i,n+1}\to F_{i+1,n}\) for the descents, and \(e_i\)
for the isometric inclusions of principal-level forms in \(F_{i,0}\).
Denote the positive triangle weights by \(q_n\) and the successive
weighted lifts in row \(i\) by \(M_{i,n}\), with \(M_{i,0}=I\) and
\(M_{i,n+1}=q_n a_{i,n}M_{i,n}\).

\paragraph{The arrows on the two triangles.}
\teamanchor{proof.weighted-realized-triangle}%
Let \(z=0\) for the grid \(V\) and \(z=1\) for \(Z\). At \((a,b)\)
use the stem of rank \(r+z\), followed by \(a\) blocks of size \(t+z\)
and \(b\) blocks of size \(t-z\), in the same index order in both
grids. An interval of length \(n\) starting at offset \(i\) uses the
node \((0,n)\) with blocks numbered \(i+1,\ldots,i+n\), of rank
\(r+z+n(t-z)\). At length zero the space is the \(i\)-fold opposite
of the original space. The isometry \(e_i\) on base-level forms is
pullback by this identification of the unitary groups, with their
quotient measures. The base level is the chosen principal level for
\(V\), and the principal level of \(\mathfrak b=(\bar\pi_G)^{b_1}\)
for \(Z\). Write \(\mathfrak M=(\bar\pi_G)\). The finite ring is
\(\mathcal O_E/(\mathfrak M Q_\vartheta)\) in the \(V\) triangle and
\(\mathcal O_E/\mathfrak b\) in the untwisted \(Z\) triangle.
At the node of length \(n\), the general linear group order \(q_n\)
weights the outgoing lift so that its source principal level has
volume one.

At each real place use the row entries
\[
 \lambda_s=\begin{cases}
 \kappa/2-1-s,&0\le s<\kappa-1,\\
 h_2-w_{s+2-\kappa},&s\ge\kappa-1.
 \end{cases}
\]
The stem uses \(0\le s<r+z\). If \(o\) is the offset, the doubled parameter has stem entries
\(2\lambda_s+z\), blocks centered at \(2w_1,\ldots,2w_a\) of length
\(t+z\), and blocks centered at \(-2w_{o+1},\ldots,-2w_{o+b}\) of
length \(t-z\). A block of length \(d\) has displacements
\(d-1,d-3,\ldots,1-d\). Lower every entry by one in \(V\) if \(a+b\)
is odd. On the stem the sign at position \(s\) is
\((-1)^{o+A+\min((A-o)_+,b)}\), where \(A=(s+1-\kappa)_+\). All
block signs are positive. In \(V\) a step increasing \(b\) across
the \(l\)-th block uses \(\mu_l^0\vartheta^l\upsilon^{\lfloor N/2\rfloor}\)
at a space of rank \(N\). A step increasing \(a\) uses
\(\mu_l^0\upsilon^{\lceil N/2\rceil}\). In \(Z\) the twist is on the
step increasing \(a\), and both roundings equal \(N/2\).

On an edge increasing \(b\), subtract the opposite-end character
weight in each parameter. In doubled coordinates
the half-rank terms cancel the lowering, and the common coordinates
are translated by \(2w_l\). The new block is consequently centered
at zero. Among existing stem coordinates the signs flip precisely for
\(A\ge l\), namely the coordinates below \(-2w_l\). All earlier
blocks in this column are above that center. For an edge increasing
\(a\), use the negative of the parameters. The ceiling cancels the
lowering and the common coordinates become \(2w_l-\widetilde\lambda\),
where \(\widetilde\lambda\) is a doubled entry before lowering. They
are all positive, and their signs agree at the two ends. For the
triangle edge deleting its first block, compare the negative parameters
at \((i+1,n)\) and \((i,n+1)\), with character
\(b_i(N)=\alpha_{i,0}(N)^{-1}\upsilon^N\), where \(\alpha_{i,0}(N)\)
is the character of the first upward arrow at rank \(N\).
The shifted common entries are \(-\widetilde\lambda-2w_{i+1}\).
The signs at offsets \(i+1\) and \(i\) are opposite on the stem for
\(A\le i\), where this entry is negative. For \(A\ge i+1\) use
\(\min(A-i,n+1)=1+\min(A-i-1,n)\) to see that they agree. The
surviving blocks lie below \(-2w_{i+1}\), so their shifted entries
are positive. This argument is symmetric in the ends of that edge.
The gaps between opposite signs exceed \(500(N+N')^3\), since a
sign change separates stem positions with different \(A\), or occurs
across distinct block centers. The minimum separation in either case
is bounded below using \(h-t-2\) with \(h=2r^8\), and
\(N,N'\le 2n_m\). Use the
\hyperlink{proof.weighted-seesaw-signed-types}{relative Fock weight
calculation} with the actual excess \(d=|N-N'|\) on the edge.
The entries of the central string \(d-1,d-3,\ldots,1-d\)
have relative weight zero. The centered entries are opposite on
each matched row and column, with signs giving opposite relative
Fock weights. The product of the corresponding minors
has these weights, is killed by the mixed-sign Laplacians, and
is nonzero on the matching matrix. It spans the prescribed joint
highest line, which depends only on the infinite types and weights.

The finite datum of every upward arrow \(a_{i,n}\) is the indicator
of the standard inclusion \(\binom{I}{0}\) in the triangle ring.
Choose the polynomial for a left edge once for each \((i,n)\).
At \(n=0\), conjugating the upward kernel and changing its source to
the opposite space changes its characters to \(b_i\). On the residue
datum this sends \(p(x)\) to \(\overline{p(\epsilon^{-1}x)}\), up to a
scalar, with \(\epsilon\) the integral unit used in the opposite-space
identification. In the Petersson pairing, convolution onto the
chosen left-edge type replaces the conjugate polynomial by its
left-edge harmonic up to a scalar independent of the forms.
Substitute the conjugate kernel, interchange the two integrations
on the matched joint type, and absorb the scalar into \(p_{i,0}\)
to obtain
\(\langle x,a_{i,0}e_i y\rangle=\langle d_{i,0}x,e_{i+1}y\rangle\).

\teamanchor{proof.split-primitive-support}
\paragraph{Compact support of a split matrix coefficient.}
At a split place write the source group as \(\mathrm{GL}_r(F_v)\)
in the chosen polarization. Its action on the matrix argument is
right substitution, up to the scalar in the Weil action. Suppose
that a finite Schwartz vector \(\varphi\) is supported on integral
\(n\)-by-\(r\) matrices \(X\), with
\(LX\bmod\varpi^e\in H\subseteq\mathrm{GL}_r(\mathcal O_v/\varpi^e)\)
for a fixed integral row projection \(L\), an integer \(e\ge1\)
and a subgroup \(H\). If \(X\) and \(Xg\) both lie in the support,
then \(LX\) and \((LX)g\) are invertible integral matrices.
Consequently \(g=(LX)^{-1}((LX)g)\) is integral invertible and
reduces to an element of \(H\). Thus the oscillator matrix
coefficient of \(\varphi\) vanishes outside the inverse image
\(J_H\) of \(H\) in \(\mathrm{GL}_r(\mathcal O_v)\). The same
argument applies when the substitution uses \(g^{-1}\).
If \(\varphi\) transforms on \(J_H\) by a unitary character, write
its coefficient there as \(\xi(g)\|\varphi\|^2\), with \(\xi\)
accounting for the conjugation in the pairing convention.
If another coefficient \(m\) satisfies \(m(g)=\xi(g)^{-1}m(1)\)
on \(J_H\), integration of the product gives
\(\operatorname{vol}(J_H)\|\varphi\|^2m(1)\).

\paragraph{The point datum of the first arrows.}
\teamanchor{proof.weighted-triangle-point-kernel}%
In either triangle let \(q\) be the base rank and \(D'\) the residue
ring of the first arrow. Thus \(q=r\) and \(D'=\mathcal O_E/
(\mathfrak M Q_\vartheta)\) in \(V\), while \(q=r+1\) and
\(D'=\mathcal O_E/\mathfrak b\) in \(Z\). The finite point datum is
the indicator of the inclusion \(J=\binom{I_q}{0}\) in this ring.
At each of its split places the marked-row projection reads \(I_q\)
on the residue support. The \hyperlink{proof.split-primitive-support}
{split support calculation}
with the identity subgroup at this congruence depth shows that the
coefficient vanishes outside the principal subgroup. On that subgroup
the residue indicator is fixed and the tame phase is one. The
coefficient there equals the squared norm of the indicator. With probability Haar on the compact
source its integral is the squared norm divided by
\(|{\rm GL}_q(D')|\). Off the ramified places the datum is the vacuum.

A compact element \(k\) of the base level can be matched on the target
by lifting the block diagonal matrix with blocks \(k\bmod D'\) and
\(I_{r+t-q}\). This follows by inserting \(J\) in the residue action on
both sides. The resulting intertwining of translations is up to a
unitary Weil phase, which cancels in the Gram pairing. Testing the Gram
image of a \(k\)-fixed vector against all translated vectors shows that
the Gram operator preserves the base level.

\subsection{The doubling pairing for the fixed section}
\teamanchor{proof.unitary-doubling-identity}
Let \(A\) have rank \(n\) and let \(B\) have rank \(M>n\) and
global Witt index \(q\). Use \(a,b\) for the two characters of
the original pair, acting by \(a(\det h)b(\det g)^{-1}\)
at \((g,h)\in U(A)\times U(B)\) in the fixed oscillator model.
The doubled source is \(A^\square=A\oplus(-A)\). Its Siegel
parabolic stabilizes the diagonal isotropic subspace of dimension
\(n\). In the neutral doubled model the two characters are
\(\upsilon^n,1\). If a Siegel Levi element acts on the stabilized
isotropic subspace by the matrix \(D\), its Weil action at zero
has factor \(\upsilon_E(\det D)^M|\det D|_{\mathbb A_E}^{M/2}\).
Indeed, the source action on the mixed-model term uses the inverse
of the source splitting character \(\upsilon_E^{-M}\).
The normalized induced section thus uses
\(\chi_\square=\upsilon_E^M\) on this Levi coordinate, and
\(\chi_\square|_{\mathbb A_F^\times}=\epsilon_{E/F}^{M}\).
The original \(b\) enters through \(g_1\) in the unconjugated
kernel and \(g_2\) in the conjugated kernel. Restoring \(b\)
in both original kernels multiplies their product by
\[
   b(\det g_1)^{-1}\overline{b(\det g_2)^{-1}}
      =b(\det(g_2^{-1}g_1))^{-1}.
\]
The two original \(a\)-factors at \(h\) cancel. In forming the
doubled tensor, opposite-source conjugation changes the first
splitting character in the conjugate factor to
\(a^{-1}\upsilon^n\), producing \(\upsilon^n\) on the \(B\)-side
of the doubled oscillator. For a Schwartz test
\(\Phi\) in the doubled Weil representation \(\omega^\square\) that
is a polynomial Fock vector at infinity, let \(\Phi_s\) be the
standard Siegel section with value
\(\Phi_{s_0}(g)=(\omega^\square(g)\Phi)(0)\) at \(s_0=(M-n)/2\),
in the normalized induction by
\(\chi_\square\circ\det\,|\det|^s\).
If \(M-q>n\), the convergent case of Yamana's Siegel--Weil formula
gives the identity below at \(s_0\), where the Eisenstein series is
holomorphic and the theta integral converges absolutely
\cite[Theorem~2, p.~237]{tr3yamana}.
\[
 E_{\rm Sieg}(g,s_0;\Phi_{s_0})
 = I(g,\Phi),\qquad
 I(g,\Phi)=\int_{[U(B)]}\theta^\square(g,h;\Phi)\,dh_1 .
\]
Here \(dh_1\) gives the quotient volume one. In the
range \(M>2n\) used below, Liu's volume-one formula gives
absolute convergence of the defining Siegel series at \(s_0\)
\cite[Theorem~2.1(1), p.~859]{tr3liu}.

For lifts with tests \(\varphi_1,\varphi_2\) use the diagonal
and anti-diagonal polarization change \(\delta\) of
Gan--Qiu--Takeda \cite[\S11.3, p.~52 in arXiv v3]{gqt}.
With the pairing linear in the second entry,
\(\delta(\varphi_2\otimes\overline{\varphi_1})(0)
=\langle\varphi_1,\varphi_2\rangle\).
Write \(\omega_0(g)\) for
the neutral one-copy action \(\omega^{1,1}(g,1)\). Under \(\delta\),
the doubled action at the block embedding \(\iota_\square(g_1,g_2)\)
corresponds to
\[
 \omega_0(g_1)\otimes
       \bigl(\chi_\square(\det g_2)\overline{\omega_0(g_2)}\bigr).
\]
In the opposite-source model, conjugating the neutral one-copy
action gives the characters \((\upsilon^n,\upsilon^M)\).
For the doubled action, the second block carries
\((\upsilon^n,1)\), so it acquires the factor
\(\upsilon(\det g_2)^M=\chi_\square(\det g_2)\).
Writing \(G=U(A)\), insert the inverse of this second-factor
character and the two \(b\)-factors in the pairing. Its value is
\[
\begin{aligned}
 \operatorname{vol}[U(B)]\int_{[G]^2}
  &E_{\rm Sieg}(\iota_\square(g_1,g_2),s_0;\Phi_{s_0})
       \chi_\square(\det g_2)^{-1} \\[-2pt]
  &\quad\cdot b(\det(g_2^{-1}g_1))^{-1}
        f_2(g_1)\overline{f_1(g_2)}\,dg_1\,dg_2 .
\end{aligned}
\]
The volume factor converts the volume-one integral in the
Siegel--Weil formula to the target Petersson measure.

Liu's cuspidal unfolding for a quasi-split source uses the
intersections of a maximal isotropic plane with the two source
summands \cite[(2-2)--(2-3), pp.~861--862]{tr3liu}. For a maximal
isotropic subspace \(L\) of \(A^\square\)
write \(X=L\cap A\) and \(X'=L\cap(-A)\). Projection to the first
copy gives \(\operatorname{pr}_A L\subseteq X^\perp\) and has
dimension \(n-\dim X'\). Projection to the second gives the reverse
inequality for \(\dim X,\dim X'\). Thus both intersections have
dimension \(d\) and \(\operatorname{pr}_A L=X^\perp\).
When \(d>0\), the unipotent radical \(N_X\) of the parabolic
fixing \(X\) acts trivially on \(X^\perp/X\).
Consequently \(N_X\times 1\) preserves \(L\). It is normal in the
stabilizer of \(L\) in \(U(A)\times U(A)\) because that stabilizer
preserves \(X\) in the first factor. Its action on \(L\) has
determinant one, so the Siegel section is invariant under this
radical in the unfolded orbit. The integral on
\(N_X(F)\backslash N_X(\mathbb A_F)\) is the cusp constant term
of the first source form and vanishes. If \(A\) is definite, every
rational isotropic intersection is zero.

We also use the unfolding with arbitrary rapidly decreasing
source vectors and a primitive finite test in the unconjugated kernel.
In the polarization attached to \(L\), the action of
\(B\otimes_E L\) multiplies the test by phases equal to one
at the origin and thus fixes the zero-term functional. For
\(0\ne x\in X\), take the part of \(B\otimes_E Ex\) supported
at the chosen split place in the summand dual to the retained
matrix variable. It acts on that test by
\(\psi_v(\ell(Yx_v))\) on the matrix \(Y\), with
\(\ell\) ranging over all linear forms on the target vector space.
A source translate replaces
\(x_v\) by an invertible translate of it. Thus \(Yx_v\ne0\)
throughout the compact support, by injectivity. The invariant
zero-term functional vanishes on this test by
Lemma~\ref{lem:finite-modulation-support}. The conjugated test
may have a different finite restriction.

For \(d=0\), \(L\) is a graph of a rational isometry of \(A\).
Unfold the graph orbit by the diagonal copy of \(U(A)\). The
inverse \(\chi_\square\) factor cancels the Levi character on
the diagonal and is one at the representative \((g,1)\).
With \(R(g)\) denoting right translation and
\(\omega^{1,1}\) the oscillator action with the two determinant
twists removed, the resulting pairing is
\[
 \operatorname{vol}[U(B)]
 \int_{U(A)(\mathbb A_F)}
 b(\det g)^{-1}
 \langle\varphi_1,\omega^{1,1}(g,1)\varphi_2\rangle
 \langle f_1,R(g)f_2\rangle\,dg .
\]
The oscillator coefficient is evaluation in the doubled polarization
at \((g,1)\). Absolute convergence of the Siegel series at
\(s_0>n/2\) and rapid decrease justify the unfolded pairings.

\paragraph{The real pairing of a vanishing lift.}
\teamanchor{proof.weighted-sharp-real-convolution}%
Use a rank-\(s\) source \(G=U(A)\) and a target \(B\) of rank
\(M>2s\). The test \(\varphi=\varphi_2\) has a polynomial Fock
vector at infinity, the inclusion indicator at the marked split
pairs and the unit vacuum at all other finite places.
Away from the marked pairs take signed standard target lattices.
Write \(K_f\) for the product of the principal source levels at
the marked pairs and the integral compacts elsewhere.
The determinant phase in the graph pairing is trivial on
these subgroups. Assume either that \(A\) is rationally
anisotropic or that there is a marked pair. If a rapid
\(K_f\)-fixed form \(v\) has zero lift with this test, then
for every rapid \(K_f\)-fixed form \(u\),
\[
  \int_{G(F_\infty)}
       c_\varphi(g)\langle u,R(g)v\rangle\,dg=0,\qquad
  c_\varphi(g)=
    b_\infty(\det g)^{-1}
    \langle\varphi_\infty,\omega^{1,1}(g,1)\varphi_\infty\rangle .
\]
Pair the zero lift against the lift of \(u\) and vary \(\varphi_1\)
at a finite set of unmarked places, keeping \(\varphi_1=\varphi\)
at the other places. The inclusion test in \(\varphi_2\) kills any
boundary orbits when the source is isotropic.
At a place where the test for \(u\) is varied, split off \(s\)
integral hyperbolic planes in the target lattice by applying the
\hyperlink{proof.weighted-finite-hyperbolic-frame}{change of basis
on orthonormal pairs with determinant a unit}. The standard finite frame has at
least \(s\) disjoint pairs because \(M>2s\).

Use the \hyperlink{proof.weighted-seesaw-zero-term}{adapted
finite vacuum in the hyperbolic polarization}. On the
square position block it is the integral-box indicator.
Take the normalized indicator of \({\rm GL}_s(\mathcal O_E)\)
in this block of the other test, locally in the full
quadratic algebra, and keep the vacuum on the complement.
The source acts on this position block by \(X\mapsto Xg^{-1}\).
Its Haar Jacobian is one, since the norm of \(\det g\) is one.
For integral invertible \(X\), the condition \(Xg^{-1}\) integral
is equivalent to \(g^{-1}\) integral. The Hermitian unitary
relation then gives integral \(g\) as well. On the integral
compact the original vacuum is fixed, so normalizing the
indicator by its mass recovers exactly its original pairing,
including the splitting phase. Thus each mixed test multiplies
the original graph integrand by the indicator of the integral
compact at that place.

Exhaust the unmarked places by finite sets. The resulting zero
integrals converge to the integral over the full unmarked compact
by domination by the absolute original graph integrand. At the marked
places the inclusion coefficient already restricts the
integral to the principal subgroup. The marked masses are
the squared indicator norms times the principal compact masses,
as in the point-datum calculation. The unmarked vacuum masses
are one in the volume-one compacts. Both inputs are \(K_f\)-fixed,
so dividing by the positive finite mass and the target quotient
volume gives the real pairing. If \(c_\varphi\) is integrable,
the real convolution of \(v\) by \(c_\varphi\) is continuous
by dominated convergence. The identity tests it against
all smooth compactly supported functions of the same
finite level, and therefore it vanishes pointwise.

\paragraph{Injectivity of the sharp-point lift.}
\teamanchor{proof.weighted-sharp-base-injectivity}%
Write \(a=r+t=6r\) for the target rank in this calculation and
\(n\in\{r,r+1\}\) for the source rank, so \(a>2n\).
The first-arrow section has the required inclusion indicator
and vacuum for the preceding calculation. For a zero lift
of \(v\), take \(u=v\) in the real pairing. Its matrix coefficient
on the prescribed highest lines is \(\|v\|^2\) times the product of
the unit highest coefficients, with the real splitting used below.

\teamanchor{proof.weighted-sharp-real-pairing}%
At a real place let \(h\) be the actual nonzero joint harmonic and put
\(f(g)=\langle h,\omega(g)h\rangle\). Let \(m\) be the corresponding
unit highest coefficient of the oscillator-side discrete series.
This series is contragredient to the bilinear automorphic input,
so the compression to its lowest-\(K\) highest line pairs \(f\)
against \(\overline m\). Its restriction
\(m_K\) to the maximal compact has
\(c=\int_K|m_K|^2>0\) with probability Haar.
For positive Hermitian \(z\) in the Cartan decomposition,
combine compact Schur orthogonality with the normalized
coefficient formula \eqref{eq:weighted-row-coefficient-polar}.
The \(K\times K\) average of \(f\overline m\) is then
\[
 c\int_K M_{-\mu}(u^*zu)^{-1} f(u^{-1}zu)\,du .
\]
Indeed substitute \(p_1u,p_2u\) for the two compact variables in
\eqref{eq:weighted-row-coefficient-polar}. The two compact integrals
project onto the respective copies of the highest line of \(h\),
each with factor \(c\).
The polar formula carries the normalization \(1/c\), so the
total factor is \(c^2/c=c\). The real integral is absolutely
convergent by the gap on these edges and boundedness of \(f\).
For such \(z\),
\(H=I_a\otimes z^{-\mathsf t}\) is positive Hermitian and
\(\det z=1\). In the normally ordered Fock Gaussian, each pure
quadratic contraction couples opposite signs in the same row. It
therefore kills the chosen harmonic polynomial \(P\) on either side.
The remaining coefficient is the positive scalar
\(\det(H_{--})^{-1}\) times the Fock pairing of
\(P(C^{-1}\,\cdot)\) with \(P\), where
\(C=P_+HP_++P_-\overline H P_-\) and \(P_\pm\) project onto the two
signs. This pairing is the squared norm obtained by substituting
the positive square root of \(C^{-1}\) into \(P\). It is positive
because the substitution is invertible. The same argument applies
to \(u^{-1}zu\).

The real pairing equals a positive scalar times \(\|v\|^2\),
so its vanishing gives \(v=0\) on the full base level of either
arrow, including the deep core in \(Z\). First-arrow adjunction
and base-level covariance now give
\(d_{i,0}a_{i,0}e_i=e_{i+1}B_i\) with \(B_i\) injective.

\subsection{The actual auxiliary stage lift}
\paragraph{The stage lift and its coefficient space.}
\teamanchor{proof.weighted-single-compression}%
At stage \(j\), \(W_j\) is the rank-\(r\) signed space whose first
\(\kappa+j-1\) stem positions are positive and whose other \(m-j\)
positions are negative. It has the row Harish--Chandra entries
\(\lambda_s\). The target is the definite space \(I_{6r}\).
The two Weil characters are \(\upsilon^{m-j}\) and
\(\mu_j^0\psi\upsilon^{3r}\).
Number the marked source columns by decreasing \(\lambda_s\) on
the positive block and increasing \(\lambda_s\) on the negative
block. The centered target parameter is obtained from the
centered source entries \(\lambda_s+w_j\) by inserting
\((t-1)/2,(t-3)/2,\ldots,(1-t)/2\) between the two sign blocks.
The common entries have the signs of \(W_j\) and absolute values
at least \(r^8\), so both blocks on the target carry positive
labels. The highest harmonic uses the initial minors on the
positive block and the initial minors in conjugate variables on
the oppositely ordered negative block. These minors give the
positive and negative column diagrams of the Weyl coefficient
space. The step at height \(h\) is the adjacent weight difference
minus one for the centered parameter, including the adjacent end
of the inserted string at the end of each block.

Let \(C_\psi\) be the theta descent from the definite coefficient
space \(V_\psi\) at the auxiliary level to the full principal-level
space on \(W_j\) with that harmonic. The finite section fixes the
inclusion at \(\mathfrak M\). At each new split place the marked
source submatrix is invertible and contributes its inverse
determinant character. The unmarked rows are free. Outside these
places the section is the vacuum. The target compact level fixes
the inclusion columns at \(\mathfrak M\) and preserves the marked
coordinate subspace at the twist places with the corresponding
determinant character. The adjoint \(u_\psi=C_\psi^*\) uses
Petersson on \(W_j\) and the class sum of the compact coefficient
Gram pairing weighted by \(1/|\operatorname{Aut}|\) on \(V_\psi\).
On the good source space \(U_j\) of dimension \(R\) put
\(L_\psi=u_\psi U_j\) and \(\lambda_j(\psi)=\det(u_\psi^*u_\psi|_{U_j})\).

\paragraph{The first-arrow pairings on the two inner forms.}
\teamanchor{proof.weighted-first-arrow-rallis}%
\teamanchor{proof.stage-petersson}%
Put \(j=i+1\), \(\psi=\vartheta^j\), and
\(D_\psi=\mathcal O_E/(\mathfrak M Q_\psi)\). The support of
\(Q_\psi\) is that of \(Q_\vartheta\) for \(1\le j\le m\).
Both first-arrow pairs in the comparison have ranks \(r\) and
\(r+t=6r\). The target dimension minus its global Witt index is
at least \(3r>r\) on the grid, and the auxiliary target is definite.
With the fixed polynomial Fock tensor at the corresponding real
edge and cuspidal source vectors, the
\hyperlink{proof.unitary-doubling-identity}{convergent doubling pairing}
uses the section with \(\chi_\square=\upsilon_E^{6r}\) at
\(s_0=(6r-r)/2=5r/2\).
On the surviving graph the actual character
\(b=\mu_j^0\psi\upsilon^{3r}\) contributes
\(b(\det\gamma')^{-1}\) to the source matrix coefficient. Multiply
the positive scalar on the joint harmonic from the
\hyperlink{proof.weighted-sharp-real-pairing}{same-vector real
calculation} by the target quotient volume. The opposite-space
identification of the source is isometric and intertwines
finite translations.

For the first arrow in \(V\) use the
\hyperlink{proof.weighted-triangle-point-kernel}{principal support
and covariance just proved} with \(D'=D_\psi\) and \(q=r\).
Its point indicator has squared norm \(|D_\psi|^{-(r+t)r}\) in
the residue measure. The corresponding integral over the compact
source is \(q_0^{-1}|D_\psi|^{-(r+t)r}\), where
\(q_0=|{\rm GL}_r(D_\psi)|\).

For the auxiliary lift \(u_\psi\), Petersson adjunction with
the definite class-sum metric realizes its values by the
highest-vector theta lift.

\teamanchor{proof.weighted-auxiliary-local-mass}%
At a new split place let the source rank be \(s\) and the
target rank \(s+d\), and write \(G_u(q)=|{\rm GL}_u(k_v)|\)
for \(q=|k_v|\). The twist section has character on the
determinant of its invertible marked \(s\)-row block. It is
a sum of \(G_s(q)\) source translates of the indicator
\(\varphi_I\) with that block equal to \(1\) and the other
\(d\) rows free. Index the translates in the matrix coordinates
by their marked residues \(k\). The translated test
\(\chi(\det k)^{-1}\varphi_I(Xk^{-1})\) gives exactly the
section on the marked block \(k\), with the phase from the
twisted Weil action.
Moving these translates to the integral compact-fixed
source vector gives \(G_s(q)\) times the lift
with the identity-block indicator. Its squared residue norm
is \(q^{sd}/q^{(s+d)s}\). The
\hyperlink{proof.split-primitive-support}{split support calculation}
restricts the source integral to the principal subgroup of
mass \(G_s(q)^{-1}\), on which the twist phase is one.
The target level preserves the ordered two-block flag, of
index \(G_{s+d}(q)/(G_s(q)G_d(q)q^{sd})\).
Including this index, the local class-normalized Gram factor is
\[
 \frac{G_{s+d}(q)}{G_d(q)q^{(s+d)s}}
     = q^{sd}\prod_{h=d+1}^{s+d}(1-q^{-h}).
\]
Before division by the residue-matrix denominator
\(q^{(s+d)s}\), the factor is \(G_{s+d}(q)/G_d(q)\).

In the stage calculation \(s=r,\ d=t\). The integral lifts
of the source translates are the identity at \(\mathfrak M\)
and fix the chosen-level source forms. Put
\(\gamma=\prod_{v\in Q_\psi}G_r(q_v)\). The same squared
projection, free residues and source Haar mass give
\[
 \frac{\gamma^2\,\operatorname N(Q_\psi)^{rt}}
 {q_0|D_\psi|^{(r+t)r}}.
\]
The \hyperlink{proof.definite-class-mass}{definite class formula}
multiplies by the auxiliary level index, and compact
Schur orthogonality supplies the fixed coefficient dimension.
The factor is \(A_j\Delta_\vartheta |D_\psi|^{-(r+t)r}\), where
\(A_j\ne0\) is fixed and
\(\Delta_\vartheta=[K_{\rm full}:J_{\rm aux}]
\gamma^2\operatorname N(Q_\psi)^{rt}/q_0\).
With the residue-matrix denominator outside the common Hecke sum,
the local factors give
\[
 \Delta_\vartheta |D_\psi|^{-(r+t)r}=
 C_{\mathfrak M}\operatorname N(Q_\psi)^{rt}
 \prod_{v\in Q_\psi}\prod_{h=t+1}^{t+r}(1-q_v^{-h}),
\]
with \(C_{\mathfrak M}\) from the fixed places.
The character of the \(r+t\) side in both lifts is
\(\mu_j^0\psi\,\upsilon^{(r+t)/2}\), since \(r+t\) is
even. At the places away from the modulus and its conjugate,
the vacuum matrix coefficient for a source element \(\gamma'\)
is consequently the same scalar
\[
 \rho_{j,\psi}(\gamma')=
 \left((\mu_j^0\psi\upsilon^{(r+t)/2})(\det\gamma')\,
                    \Delta_f(\gamma')^{r+t}\right)^{-1}.
\]
Here \(\Delta_f\) is the finite Weil multiplier in the original
vacuum convention. The change from the realized level-\(J_m\)
chain to a definite class-sum metric occurs after this
comparison.

Let \(K\) be the chosen level on either rank-\(r\) group and
\(P_K\) its probability-Haar projection. On \(K\)-fixed
vectors, \(P_K\rho(\gamma')P_K\) has the same matrix entries as
\(\rho(\gamma')\). Its average over \(k\gamma'K\) uses exactly
\([K:K\cap\gamma'K(\gamma')^{-1}]\) distinct cosets, all of
equal measure. It is thus the normalized double-coset operator.
The common finite adelic identification uses \(\gamma'\)
supported off the chosen places and the twist places. The
coefficients \(\rho_{j,\psi}(\gamma')/|D_\psi|^{(r+t)r}\)
of the normalized double cosets agree in the two expressions.
The unfolded integrals converge absolutely on each matrix
entry. Since both base spaces are finite dimensional, the
series lies in the closed paired image of the off-level
Hecke algebra. Its operator \(P_{j,\psi}\) commutes with the
chosen finite group and preserves both good spaces. The two Gram
forms \(q_0\langle a_{i,0}e_i x,a_{i,0}e_i y\rangle\) and
\(\langle u_\psi x,u_\psi y\rangle\) are the actions of
\(P_{j,\psi}\) with scalars \(C_i\) and \(A_j\Delta_\vartheta\),
respectively, for \(C_i\ne0\) independent of \(\vartheta\).
The \hyperlink{proof.weighted-good-transfer}{good trace transfer}
gives equal determinants of \(P_{j,\psi}\) on the two good
spaces. In particular, if \(S_i\) is the good first-arrow Gram
operator with the factor \(q_0\) included, then \(S_i=q_0B_i\)
on that good base and
\[
 \det S_i=(C_i/(A_j\Delta_\vartheta))^R\lambda_j(\psi).
\]

\teamanchor{proof.weighted-auxiliary-injection}%
At the trivial twist, Petersson adjunction for \(W_j\to I_{6r}\)
uses the single inclusion indicator modulo \(\mathfrak M\), the
vacuum elsewhere and the joint harmonic of this edge. With
source rank \(r\) the
\hyperlink{proof.weighted-sharp-base-injectivity}{first-arrow
injectivity argument} applies to the full principal-level source,
which supplies the descent of a good form in the
\hyperlink{proof.weighted-comparison-carrier-approximation}{holomorphic
peak argument}.

\subsection{The auxiliary lifts from the norm-one torus}
\paragraph{The rank-one norm at a twist place.}
\teamanchor{proof.weighted-rank-one-norm}%
For a rank-one pair \(p\) of point \(z_p\), denote the lift of
the constant source form on \(U(1)\) by \(F_\psi\). It has the
compact jet and vacuum scales of this pair. The definite target
has rank \(n_p=2z_p\ge4\). The splitting characters are \(1\)
and \(\mu_p(\psi)\upsilon^{z_p}\), with the point character
\(\mu_p(\psi)\) in the signed catalogue. The source \(U(1)\) is compact
modulo rational points, the constant source form is cuspidal,
and \(n_p>2\), so the convergent doubling norm formula applies
to the prescribed finite section and compact Fock vector.
At a new split place apply the
\hyperlink{proof.weighted-auxiliary-local-mass}{local Gram calculation}
with \(s=1,\ d=n_p-1\), the first-coordinate indicator,
the constant source, and the level preserving the hyperplane
of unmarked coordinates. Its class-normalized factor is
\(q^{n_p-1}(1-q^{-n_p})\).

Off the chosen places and the twist, a source translation of
valuation \(a\in\mathbb Z\) scales the two conjugate halves
by \(\varpi^a,\varpi^{-a}\) on \(n_p\) coordinates. Its
intersection index is \(q^{n_p|a|}\). The
\hyperlink{proof.finite-vacuum-overlap}{moved-vacuum formula}
gives the vacuum overlap \(q^{-n_p|a|/2}\). With the character
factor \(u^a\) from the unitary parameter \(u\) in the local
Rallis splitting, the two geometric series give
\[
  \sum_{a\in\mathbb Z}u^a q^{-n_p|a|/2}
    =\frac{1-q^{-n_p}}
      {(1-uq^{-z_p})(1-u^{-1}q^{-z_p})}.
\]
The denominator is the product of the two Euler denominators for
the inverse base change of the rank-one weight character
\(\mu_p(\psi)\). At an unmarked nonsplit place the unramified vacuum
coefficient is one on the compact norm-one group, so the normalized
local factor is one. At a fixed chosen place the section has all \(n_p\)
residues prescribed, the target index is the number \(q^{n_p}-1\)
of nonzero vectors, and the coefficient has support in source
units reducing to one. Changing the source integral to its
principal-level class sum multiplies the lift by \(q-1\).
The fixed place thus contributes \((q-1)(1-q^{-n_p})\).

The product of the spherical numerators, the compact real
volume and the real harmonic norm gives a common nonzero
factor. In the unscaled kernel normalization the real harmonic
factor is the hook number times the coefficient dimension.
The jet and vacuum scales multiply it by the same positive
quantity for every twist. The relative norm consequently has
the ratio of the incomplete Hecke values of
\(\mu_p(\psi)^{-1}\), with the factor \(q^{n_p-1}\) at each new
conductor place. The Hecke products converge absolutely to
nonzero values at \(z_p>1\), so \(F_\psi\ne0\) and
\[
 \rho_p(\psi)^{-1}=
    \frac{\|F_1\|^2}{\|F_\psi\|^2}\operatorname N(Q_\psi)^{\,n_p-1}.
\]
The same calculation applies to the flat pairs of ranks \(4\)
and \(2z_p-20\) used for the rank-one test.

\subsection{The spherical polynomial on the auxiliary lifts}
\teamanchor{proof.weighted-fit-stage-hecke-transfer}%
\teamanchor{proof.weighted-genuine-theta-kernels}%
The stage lift has source \(W_j\) of rank \(r'=r\), target
\(I_n\) with \(n=r+t\), and \(\mu=\mu_j^0\vartheta\) for a
trial finite-order norm-one character \(\vartheta\) of the
allowed added conductor. The sharp line lifts the constant
function on \(I_1\), with \(r'=1\), to \(I_n\) with \(n=2z\)
and takes \(\mu\) to be the point character times the trial character.
In both cases write \(t'=n-r'\), let \(r_-\) count the negative
source signs, and take
\[
 a=\upsilon_{U(1)}^{r_-},\qquad b=\mu\,\upsilon_{U(1)}^{n/2}.
\]
In the \hyperlink{proof.weighted-first-arrow-rallis}{stage adjoint},
the source Petersson integral against \(K(g,h)^*\) is the
bilinear theta pairing with the transposed conjugate coefficient
and the stage highest vector. The
\hyperlink{proof.weighted-rank-one-norm}{sharp kernel} uses the
one-row jet coefficient. At a split pair \(w,\bar w\) off the
finite tests and character conductors, both kernels have the
integral-box vacuum and the volume-one spherical compacts of the
\hyperlink{proof.weighted-local-hecke-vacuum}{rectangular vacuum identity}.

\teamanchor{proof.weighted-genuine-theta-annihilator}%
Put \(q=q_w\) at such a place. The two splitting scalars and the
argument change for the source polynomial are
\[
 A_w=q^{r'/2}\upsilon_E(\varpi_w)^{2r_--r'},\qquad
 B_w=q^{n/2}\mu^{\rm bc}(\varpi_w),\qquad
 C_w=q^{t'}A_w/B_w.
\]
Here \((\upsilon_{U(1)})^{\rm bc}=\upsilon_E^2\), since base change
evaluates at \(x/\bar x\) and
\(\upsilon_E(\bar x)=\upsilon_E(x)^{-1}\).
For the monic spherical source and target polynomials \(P_w,Q_w\),
write \(\check P_w(T)=T^{r'}P_w(1/T)\) and
\(\check Q_w(T)=T^nQ_w(1/T)\). On a nonzero lift of a spherical
source eigenvector the rectangular identity gives
\[
 \check Q_w(T)=\prod_{i=0}^{t'-1}(1-A_wq^iT)\,\check P_w(C_wT).
\]
For the constant source \(\check P_w(T)=1-T\). Both sides of the
operator identity acquire the same scalar in the class-sum
realization. Evaluate it at \(\xi_w=(A_wq^{t'-1})^{-1}\) before
taking a Hecke eigenbasis. The last factor of the product vanishes,
so the target reciprocal Hecke operator \(H_w(\xi_w)\) kills the
whole stage image and the sharp line.

\section{Complementary periods and the two chains}
\label{sec:weighted-complementary-periods}
\subsection{An exchange identity for complementary square integrals}
\paragraph{The square data.}
\teamanchor{proof.weighted-triangle-square-laws}%
In a square let the two exterior spaces have orthogonal sum \(W_*\)
of even rank \(N\), and let the intermediate spaces have ranks
\(a,b\) with \(a+b=N\) and \(e=a-N/2\). Their negative sign counts
add to the count \(q_*\) of \(W_*\). To define partners over the residue
ring \(R_*\) in the order \(b\oplus a\), take \(k\in\mathrm{GL}_N(R_*)\)
and write \(Y_k=k\binom{I_b}{0}\), \(X_k=(0\ I_a)k^{-1}\). The two finite
functions are supported on these frames, with
\(\Phi(X_k)=\chi(\det k)\Psi(Y_k)\), where \(\chi\) is the residue
character of \(\nu\). The product of the edge characters at spaces
whose ranks add to \(N\) must be \(\nu^{-1}\upsilon^{N/2}\).
The weight \(\mu\) of \(\nu\) satisfies \(N\le2\mu+2q_*\) and
\(N\ge2q_*+2\). Let \(S\) be the nonempty set of split places
supporting the square modulus, with \(S\cap\bar S=\varnothing\).
The local determinant
characters on \(S\) are nontrivial of conductor one. For \(e\ge0\)
put
\[
 \Pi_{\nu,S}(e)=\Bigl(\prod_{v\in S}q_v\Bigr)^{e^2}
                  \prod_{l=1}^{e}|L^S(l,\nu)|^2 .
\]
For \(e<0\) take
\(\Pi_{\nu,S}(e)=\Pi_{\nu,S}(-e)^{-1}\).
Complementary integration interchanges the matched kernels with
scalar \(c\), where \(|c|^2=C\Pi_{\nu,S}(e)\) and \(C>0\) is
independent of the twist. On the prescribed form spaces the scalar
is \(\kappa_*/c\), with \(\kappa_*\) also independent of the twist.

\paragraph{Theta growth and small Heisenberg translations.}
\teamanchor{proof.weighted-theta-height}%
Write \(h(g)=\max(1,\lambda_1(L_g)^{-1})\) for the height of a
point in a unitary group, with \(L_g\) its moved integral
lattice in the fixed Euclidean coordinates. The adelic lattice
has fixed covolume by the determinant norm identity. In a
full Euclidean lattice, Mahler's reduced basis has product of
lengths bounded by a dimensional constant times the covolume
\cite[Theorem~1 and (2.1), p.~154]{geom-mahler-compactness}.
In dimension \(D\) each basis length is therefore
\(O(h(g)^{D-1})\), using \(\lambda_1(L_g)\ge h(g)^{-1}\)
on the other basis vectors. At \(\lambda_1(L_g)\ge1/2\)
this bounds the basis matrix and the fixed covolume
bounds its inverse.
In these bases the matrices for a fixed integral basis of
\(\mathcal O_E\) and the entries of the Hermitian Gram matrix
are integral and bounded at all embeddings, so they take
finitely many values. Bases with the same entries are related by
a rational \(E\)-linear isometry. It matches the finite lattices,
so the finite group elements differ by a compact lattice
stabilizer after rational translation. The real transformation
and its inverse are bounded by the bounds on the two bases.
These representatives form a relatively compact set.

Any two moved integral vectors of length less than one are
orthogonal for the Hermitian form: their Hermitian product is an
algebraic integer of absolute value less than one at every
embedding. Their span at each real place is totally isotropic.
If \(J\) is the sign matrix, a Euclidean orthonormal basis of
this span and its image by \(J\) are dual isotropic frames.
Dilation by \(2,1/2\) on the frames and \(1\) on their
orthogonal complement raises the minimum to at least
\(\min(2\lambda_1,1/2)\). Iteration gives a compact representative
times a real transformation with norm and inverse norm \(O(h(g))\).
For a definite space every nonzero moved integral vector has
length at least one by the same algebraic-integer argument.

For \(g,h\) in the two unitary groups put
\(\Lambda=\Theta\circ\omega(g,h)\). Rational invariance lets us
use the compact representatives and real transformations above.
Smoothness gives finitely many translates of a fixed finite datum
\(\phi_f\) on the compact sets. The
\hyperlink{proof.weighted-theta-seminorm}{theta estimate in
representative norms}, with real norms and inverse norms bounded
by \(O(h_G(g))\) and \(O(h_H(h))\), gives
\[
 |\Lambda(f_\infty\otimes\phi_f)|
   \le C\,(h_G(g)h_H(h))^B p_s(f_\infty).
\]
For the normalized coherent-state expansion,
\(p_s(f_\infty)\le C_s M_s(f_\infty)\),
where \(M_s\) is the integral of the absolute coherent-state
coefficient weighted by \((1+\|u\|)^s\). This follows by
differentiating the Gaussian translates and their phases.

Let \(Z\) be a rational isotropic space of Heisenberg shifts.
For a functional invariant under its rational shifts, write
\(\mathcal P\Lambda=\int_{[Z]}\Lambda\circ T_z\,dz\) for its
adelic mean, with Haar probability on \([Z]\).
The operators \(T_z\) are in the moved coordinates. The mean
is idempotent by the additive group law on \(Z\). Hence for
each \(l\ge1\),
\[
 ((1-\mathcal P)\Lambda)(f)
 =\int_{[Z]^l}\Lambda((1-T_{z_1})\cdots(1-T_{z_l})f)\,d\mathbf z .
\]
Use representatives whose finite components fix \(\phi_f\) and
whose real lengths are at most \(\delta\le1\). Integrating along
each shift from the identity gives a factor \(\delta\) and one
Heisenberg derivative. The intervening translates have total
length at most \(l\) and act uniformly on \(p_s\), so the difference
is bounded by
\[
 C_l (h_G(g)h_H(h))^B \delta^l p_{s+l}(f_\infty).
\]
To choose representatives fixing the finite datum, translate each
additive parameter rationally into \(D\widehat{\mathcal O}_E\)
in the moved coordinates for a fixed sufficiently divisible
\(D\). Then reduce its real part modulo \(D\mathcal O_E\).

\paragraph{Primitive support and integration in the split model.}
\teamanchor{proof.weighted-grid-primitive}%
Use the fixed Weil measures. At a nonempty set \(S\) of split
places disjoint from \(\bar S\), take a Bruhat--Schwartz function
\(\Psi\) and use the vacuum at the other places. Write \(G\) for the
external hermitian space, \(H\) for the integrated one, and
\(Y\colon G\to H\) for the matrix in the named coordinates. Suppose at
one named place \(Y\) is row-surjective whenever \(\Psi(Y)\ne0\).
Put \(h_G(g),h_H(h)\ge1\) for the heights from the moved lattices and
write \(M_j(v)=\int |v(u)|(1+\|u\|)^j\,du\) for the Fock moment, with
the normalized coherent-state measure. Then the kernel is bounded by
\[
 |\Theta_{\Psi,v}(g,h)|\,h_H(h)^B\le C M_j(v)h_G(g)^A
\]
for every prescribed \(B\ge0\), for suitable \(A,j,C\).
The constants may depend on the fixed finite function.

For large \(h_H(h)\), take a nonzero short rational vector \(d\) in the moved
integral lattice of \(H\), of real length \(O(h_H(h)^{-1})\).
Its hermitian norm is integral and has all real absolute values less
than one, so \(d\) is isotropic. From the
\hyperlink{proof.weighted-theta-height}{reduced basis bound} take
an \(E\)-basis \(C\) of \(G\) in the moved integral lattice
with real lengths \(O(h_G(g)^{A_0})\). In the original rational
coordinates the shifts are \(d z C^*J_G\), with \(z\) an adelic row.
These shifts span an isotropic space in \(\operatorname{Hom}(G,H)\).
Rational invariance of theta gives the rational shift invariance
required for \(\mathcal P\).

At a selected split pair, restrict \(z\) to the half conjugate to the
matrix coordinates. In the fixed named model this multiplies the
finite function by an additive character of the pairing with \(Y\).
In the transported coordinates \(d',C'\) its linear coefficient is
\(d'{}^*Y C'\), up to the fixed invertible Weil and frame factors.
It is nonzero because \(d'\ne0\), \(C'\) is invertible and \(Y\) is
surjective at the selected place. The averaged functional
\(\mathcal P\Lambda\) is invariant under the modulations in
this half of the shifts, so Lemma~\ref{lem:finite-modulation-support}
gives \(\mathcal P\Lambda(f)=0\). This applies also when
\(C\) is a frame on which \(YC'\) is surjective.

The moved finite columns of \(d,C\) are integral, and the real
shifts with bounded coefficients have length at most
\(C_0 h_G(g)^{A_0}/h_H(h)\). Since \(\mathcal P\Lambda\)
vanishes on this datum, the difference estimate with sufficiently
large \(l\) gives every required inverse power of \(h_H(h)\).
Use \(p_{s+l}\ll M_{s+l}\). In the range
\(h_H(h)\ll h_G(g)^{A_0}\), the initial growth bound suffices
after increasing the exponent of \(h_G(g)\).

For a Fourier coefficient along a fixed isotropic frame \(K\) with
retained frame \(I\), one also needs the sum of absolute values of
the rational slice terms. Use finite sums of the slice functionals
with unit phases chosen to make their values nonnegative on the fixed
datum. In the adapted rational Schr\"odinger polarization the
\hyperlink{proof.weighted-seesaw-zero-term}{normalized mixed model}
writes each slice as the fixed normalization times a theta sum
over the retained rational coordinates at its slice index.
The absolute lattice sum over both sets of coordinates bounds
the weighted sum by the \hyperlink{proof.weighted-theta-seminorm}
{same seminorm estimate}. Rational reduction in the integrated
variable permutes the slices, so the bound is
\(O(h_H(h)^B p_s(f_\infty))\), uniformly in the finite subset and
phases. Here the exterior point and frame are fixed, and the
constants are uniform on compact families of those exterior points.
For this functional take \(C\) to be a common
integral multiple of \((K\mid I)\), in rational coordinates. The
shifts kill \(K\), so the rational invariance of each slice
functional follows from rational invariance of the retained theta
functional. The preceding argument bounds every finite sum
uniformly in \(h\) if the restriction of \(Y\) to this transported
frame is row-surjective. This gives the absolute slice sum bound
on the finite-volume quotient. For the top row datum this restriction
is invertible by the stacked determinant. For the top column datum
its first square block is invertible at the conjugate places.
At a parabolic point the frame changes by an invertible block
triangular matrix. For the lower row test the full row rank follows
from invertibility of the stack of \(P\) and \(Y\). These are the tests
on which termwise integration and the cone estimate below are used.

\paragraph{The two realized line models.}
\teamanchor{proof.weighted-grid-plane-geometry}%
In the ordered frames \(W^+=L\oplus W\oplus L^*\) and
\(V^+=B\oplus V\oplus B^*\), dual isotropic generators pair to one.
The center parameter of the outer line radical multiplies the term
indexed by \(x\in V^+(E)\) by \(\psi(z\,x^*J_{V^+}x)\).
The radical coordinates here are those with central parameter
twice the matrix parameter of the general center formula. The
central mean is therefore the indicator \(x^*J_{V^+}x=0\).
For \(x=0\) the remaining mean is the retained theta functional
at the zero slice. For \(x=\xi b_0\ne0\), where \(b_0\) generates
\(B\) in a rational Witt frame, the other radical coordinate
\(u\) translates the first slice by \(\xi b_0 u^*\) in the
retained hom space. The map \(u\mapsto \xi u^*\) is an automorphism
of the corresponding additive quotient. The normalized zero term
of the seesaw calculation therefore identifies this mean with the
second zero projection, along \(\operatorname{Hom}(W,B)\).
The slice bound is uniform in the integrated point over this
compact family of external points. Since the radical phases
have modulus one, it justifies termwise integration over the
compact radical.

Read the two zero projections in the same hom space. The trace Hermitian
form pairs a map from block \(L_1\) to block \(B_1\) with the map
from its dual block to the dual of \(B_1\). In the lines just
chosen, the common isotropic summand is
\[
\operatorname{Hom}(W\oplus L^*,B)\oplus\operatorname{Hom}(L^*,V).
\]
Its dual is
\(\operatorname{Hom}(W\oplus L,B^*)\oplus\operatorname{Hom}(L,V)\),
as one sees by pairing the matrix units. The orthogonal retained
piece is \(\operatorname{Hom}(W,V)\) together with the hyperbolic
plane \(\operatorname{Hom}(L,B)\oplus\operatorname{Hom}(L^*,B^*)\).
After the common projection the two models keep opposite
coordinates of this plane and are related by self-dual Fourier
transform on \(\mathbb A_E\), with the dual variable read through
conjugation. The original adapted integral frame supplies the finite
scaling and real Gaussian of the normalized zero-term formula.

For the standard row datum \(P I_A'\), the fixed and variable rows
of the zero slice both kill the added first line, so the stacked
determinant vanishes. Witt extension
extends any isometry between subspaces of a nondegenerate
Hermitian space over \(E\) to the whole space
\cite[arXiv v4, \S2.1 and Corollary~4.9]{period-first-witt},
using the sesquilinear form \(\tfrac12 h\) and the skew scalars
as form parameter. The map between any two nonzero isotropic
generators is such an isometry, so they form one orbit.
The stabilizer of \(B\) has radical and Levi
\(E^\times\times U(V)\) on rational points. The line terms are
invariant under its adelic radical because the two zero terms
are invariant under the corresponding unipotent operators. The
line-orbit sum unfolds to the quotient by that stabilizer.
In Iwasawa coordinates the Levi sends the generator of \(B\) to
\(\lambda^{-1}\) times itself. Its action on the radical column
has modulus \(|\lambda|^{-a}\) and that on the central
\(E^+\)-coordinate has modulus \(|\lambda|^{-1}\).
This gives the quotient factor \(|\lambda|^{a+1}\), with one
fixed positive change of Haar measure. The two line arguments
are respectively \(\lambda u\) and
\(\overline{\lambda u}^{-1}\) at an external line scalar \(u\).
The two determinant characters and the zero-term dilation
on the ambient side give the Weil multipliers of the next
calculation. At arbitrary \(u\) we use the formula with equal
lower ranks. The extra modulus \(|u|^{a+1}\) combines with the
Iwasawa factor, so multiplicative translation removes \(u\).

On the column side the upper function is read on transposes at
\(\bar S\), with the \(W\)-projection of the adapted frame. In this
reading the transpose of the dual projection at \(S\) is the
inclusion at \(\bar S\), by the hermitian frame relations. The
finite column datum after a slice at \(x\) is consequently the
lower \(\chi^{-1}(\det(PY^{\mathsf t}))\) on integral \(Y\),
multiplied by the vacuum factor if the finite component of the
scaled slice argument is integral, and zero otherwise. In the
nonzero isotropic term the remaining theta functional is invariant
under translations along that line of the integrated space,
after transport by the same integrated point \(h\). Its
local action at a split pair is a modulation with coefficient
\(x'{}^*Y\), where \(x'\ne0\) is the moved line vector and
\(Y\) has full row rank on the retained named datum.
Lemma~\ref{lem:finite-modulation-support} makes this
functional zero there.
Thus precisely the zero slice remains. The rank twist loses
the splitting character \(\upsilon\) for the removed plane,
and the constant term at \((1,g)\) is the lower integral on
the real zero slice times the fixed nonzero factor
\(\kappa_0\) of the adapted vacuum.

\paragraph{The signed coefficient at the top of the tower.}
\teamanchor{proof.weighted-grid-signed-top}%
Use \(W_1=\mathbb H\perp W_*\), of even rank \(n_1=2j\), and
\(X=\mathbb H^b\perp W_1\), with adapted splitting \(D\) over
\(W_1\). For the small space at the top take \(U=V_{\rm small}^{-}\)
with its form negated. Thus the other space at the top is
\(U\perp W_1\). If \(V_{\rm small}\) has \(q_b\) negative signs,
\(U\) has \(b-q_b\), and this top intermediate space has
\(b-q_b+q_*+1\) negative signs. Removing \(b+1\) planes on the
large side leaves \(q_*-q_b\), the sign count of \(V_{\rm large}\).
The rank difference at the top is \(n_1\), so the signed excess
is \(j\).

In the integral frame \((L,K,I)\) of \(D\), put \(P=L'\), the
dual row block. Right multiplication of the stacked row matrix
by the frame makes its determinant the determinant on the
\((K,I)\) columns, times an integral unit from the frame and
the prescribed row order. Call its character phase \(\epsilon\).
On the small side the same \(L'\) reads the \(K\) columns at
the conjugate split places when the data are transposed.
At a point \(n(c,z)m(q,g)\), the central character of the
rational slice at a frame \(x\) reads its hermitian Gram matrix
\(x^*Jx\). The coefficient with index \(\jmath T\), for the
chosen purely imaginary Weil element \(\jmath\), is the sum
of the orbit integrals of the slices with this Gram matrix.
Here \(\psi(\tfrac12\operatorname{tr}(zT))\) is the common
radical phase in the unscaled matrix parameter. Its normalization
is fixed by the normalized mixed-model zero term. The absolute
slice estimate just proved gives the needed integrability.

Write \(J_U\) for the form of \(U\), \(x_U\) for its adelic frame
and \(\alpha\) for the fixed scale idele. A self-dual test is
\[
 T=J_U,\qquad q=\alpha x_U B,\qquad
 B_f k\in U(1_b)(\mathbb A_f)
 \quad\text{for some }k\in{\rm GL}_b(\widehat{\mathcal O}_E).
\]
Here \(U(1_b)\) is the group of the finite form \(1_b\).
The \hyperlink{proof.weighted-grid-plane-geometry}{Witt extension
argument} gives a single rational orbit on each side,
represented by \(\binom{1_b}{0}\) and \(1_b\). Their stabilizers
are \(U(W_1)\) and the trivial group, respectively.
On the large side unfold first through
\(U(U)\times U(W_1)\) in \(U(U\perp W_1)\).
If a finite translate does not lie in the product of this
block group with the standard integral subgroup, the term
vanishes. Indeed a nonzero value requires that the moved
first columns be integral. Right multiplication by \(k\)
then gives an integral frame of Gram \(I_b\). Its Hermitian adjoint
gives a left inverse, so the frame is primitive in every residue
factor. It is in the \hyperlink{proof.primitive-hermitian-frame-orbit}{integral unitary orbit}
of the first standard columns. An isometry fixing those
columns acts in their orthogonal complement, giving the stated support.

After the allowed finite translate we can use a block point
\(y\oplus y_1\). Put \(B_y=y^{-1}B\) and \(x=(B_y)_f\).
Both slices require integral \(x\). Since \(xk\) is unitary
when \(x\) is integral, the determinants of \(x\) and \(x^{-1}\)
are both integral. In particular \(\det x\) is a finite unit.
On the large side the determinant of
\(\bigl(\begin{smallmatrix}x&*\\0&Y_1\end{smallmatrix}\bigr)\)
factors as \(\det x\det Y_1\). The retained finite vector is
the vacuum for \((W_1,U)\) times the signed determinant datum
for \((W_1,W_1)\), multiplied by
\(\epsilon\chi^{-1}(\det x)\). On the small side it is the
vacuum times \(\chi^{-1}(\overline{\det x})\).
The finite unit identity relating the two readings is
\[
 \chi^{-1}(\det x)\widetilde\nu_f(\det x)
       =\chi^{-1}(\overline{\det x}),\qquad
 \widetilde\nu(\lambda)=\nu(\lambda/\bar\lambda).
\]
The integrated characters on \(U(U)\) differ by
\(\nu(\det y)^2\). In the product Weil action this is the factor
from \(\widetilde\nu(\det y)\), since \(\det y\) has norm one.
The common radical phase and the retained Heisenberg
translate \(x_U^{-1}c^*J_{W_1}\) agree on the first block.

\emph{Real slices.}
Let \(v\) be the prescribed real vector on \((W_1,U)\)
and \(w\) a real vector on \((W_1,W_1)\). In the real chart put
\(J=\operatorname{diag}(J_U,J_{W_1})\) in sign coordinates and
\(Z_0=(1_b,0)^{\mathsf t}\). Near its nondegenerate \(b\)-plane
use the smooth projection
\[
 P(Z)=Z(Z^*JZ)^{-1}Z^*JZ_0 .
\]
It depends only on the plane of \(Z\). Near \(Z_0\), choose
a smooth unitary \(k(P)\) taking the plane of \(Z_0\) to that
of \(P\). This follows by the local section of the orbit
submersion on nondegenerate planes. Take a nonnegative smooth
compactly supported bump \(\sigma\) near \(Z_0\), with
\(\sigma(Z_0)=1\). For the small vector prescribe the real slice
at \(B\) to be
\[
 \kappa\,\sigma(Z_0 B)
       \left|\prod_\tau(\det B_\tau)^{j+\mu_\tau}\right|^2 v .
\]
The scalar \(\kappa\) is chosen using the integral of the
displayed bump and determinant weight, which is positive.
With the Fourier measure of this mixed model the slice at zero
in the opposite splitting is then \(v\).
For the large vector put \(Z'=k(P(Z))^{-1}Z\) and prescribe
the slices
\[
 \kappa\,\sigma(P(Z))\,\sigma(Z')\,
       \prod_\tau\overline{\det Z'_{1,\tau}}^{\,2\mu_\tau}
       \omega_\infty(1,k(P(Z)))(v\boxtimes w).
\]
Here \(Z'_1\) is the first square row block and the
real target weight in \(\omega_\infty\) is \(j-\mu_\tau\).
Define the slices by zero outside the chart. The two cutoffs
make the support compact in \(Z\), with rank bounded away
from degeneration, so the extension is smooth. In the
mixed model these are compactly supported smooth families
of retained Schwartz vectors. Inverse partial Fourier
transformation produces the required vectors with all
Fock moments finite. Every nonzero large slice has real
Gram matrix congruent to \(J_U\).

To compare the periods, set \(Z=h_\infty^{-1}Z_0\). If the
bump at \(P(Z)\) is nonzero, \(h_\infty k(P(Z))\) preserves
the plane of \(Z_0\) and is block diagonal. A left translate
by its inverse in \(U(U)\times U(W_1)\) cancels it. This
translate also aligns the slice at \(Z B_y\) with the slice
at \(Z_0 (B_y)_\infty\), since \(P(ZB_y)=P(Z)\), with the
first block of the left translate included in the former
slice argument. Hence the two real factors have ratio
\[
 \frac{\rho(h_\infty)}
 {\widetilde\nu_\infty(\det (B_y)_\infty)
            |\det (B_y)_\infty|_{E,\infty}^{j}},
 \qquad
 \rho(h_\infty)=\sigma(P(h_\infty^{-1}Z_0)).
\]
The determinant relation follows place by place from
\[
 \overline{d}^{\,2\mu_\tau}
 =\frac{|d|^{2(j+\mu_\tau)}}{(d/|d|)^{2\mu_\tau}|d|^{2j}} .
\]
In the remaining block the integral of \(w\) is the equal-rank
period \(I_\nu(w)\) on \(W_1\), constant by the one-plane formula below.

The integral over the block subgroup modulo the rational
stabilizer is unchanged by left block translates. The weight
\(\rho\) depends only on the plane of \(h_\infty^{-1}Z_0\), and
the finite indicator is also left block invariant. The support
in the quotient lies in the image of the compact real
representatives \(k(P)^{-1}\) over the bump and of the standard
finite compact. The resulting mass \(R\) is finite and positive
because the weight is positive near the identity coset.
Writing \(d_0=\det(\alpha x_U)\) and \(\kappa_D^+,\kappa_D^-\)
for the two fixed vacuum factors, the multiplier in the
original coefficient identity is
\[
 C_{\rm top}=
 R\,\frac{\kappa_D^+}{\kappa_D^-}\,|d_0|_E^{j}\,
     \epsilon\,\widetilde\nu(d_0)\, I_\nu(w).
\]
In fact the Levi modulus ratio is \(|\det q|_E^j\) and its
character ratio contributes \(\widetilde\nu(\det q)\);
\(\det q=d_0\det B\). The real determinant quotient, the
finite unit identity and the \(U(U)\)-character adjustment
cancel the factors containing \(B_y\) and \(y\). This gives
the displayed scalar including the conjugate finite reading.
Its squared modulus is a fixed positive multiple of
\(\Pi_{\nu,S}(j)\mathcal R_\nu(w)\) with
\(\mathcal R_\nu(w)=|I_\nu(w)|^2/\Pi_{\nu,S}(j)\).

For an invertible \(T\) at a real place outside the class of
\(U\), every small orbit is empty. With the supported large
vector just constructed, every large slice at that index is
zero. One also needs the all-negative auxiliary case for
arbitrary real input during the equal-rank nonvanishing
argument. At a place where the Gram form of a frame of rank
\(b\) has a positive direction, move that direction to a
positive coordinate by a real isometry. The projection of
the frame to the negative rows has rank at most \(b-1\).
There are \(b+q(W_1)\) negative rows. For a coherent-state
label, require in addition orthogonality to its
\(q(W_1)\) columns indexed by negative signs of \(W_1\).
A unit negative row remains. Rotation of its line by
\(\bar\eta\) fixes the frame. Its vacuum exponent on the
remaining oscillator is
\[
 n_1-q(W_1)-(j-\mu_\tau)=j-q(W_1)+\mu_\tau>0
\]
since \(q(W_1)\le j\) and \(\mu_\tau>0\).
The coherent label has zero coordinates in the terms
on which the rotation would contribute negative powers
of \(\eta\). Its circle mean therefore vanishes after that
vacuum factor. The compact stabilizer average is zero
on all coherent vectors and hence on every Schwartz vector
by the coherent-state integral. Haar on the stabilizer is
right invariant under its compact subgroup, so the unfolded
orbit integral vanishes. This also covers the alternative
sign hypothesis in the top coefficient calculation when
the real bump restriction is absent.

\paragraph{Propagation from the self-dual tests.}
\teamanchor{proof.weighted-grid-standard-extension}%
Let \(\mathcal D\) be the difference of the large integral and
\(C_{\rm top}\) times the small integral. Write \(\Lambda\) and
\(I_{\rm small}\) for those integrals. At a place \(w\in S\) let
\(\tau_w(x)=\nu((x,x^{-1}))=\widetilde\nu_w(x)\), in the chosen
split coordinate. Its restriction to integral units is \(\chi_w\).
Use the full character, with its value at the uniformizer, and put
\[
 \eta_w(h)=\tau_w(\det h)|\det h|_w^{N/2}.
\]
Here \(N\) is the ambient rank for the two complementary integrals
being compared. Multiplying over the selected pairs gives
\(\eta=\prod_{w\in S}\eta_w\).
The factor \(|\det h|_w^{N/2}\) is the square root of the
additive Jacobian of \(X\mapsto hX\) on \(M_{a,N}(E_w)\).
In the split vacuum convention the unitary factor of the underlying
action on the position space \(T_w\) is
\(\upsilon_{E,w}(\det T_w)^{-1}\).
Indeed, the determinant valuations of the intersection lattices
for \(T^{-1}\) in the two halves differ by
\(-v_w(\det T_w)\), and the two local values of
\(\upsilon_E\) are inverse under the split identification.
On the large integrated group, postcomposition by \(h'\) has
phase \(\upsilon_{E,w}(\det h')^{-N}\).
Multiplication by \((\nu^{-1}\upsilon^{N/2})(\det h')\) leaves
\(\tau_w(\det h')^{-1}\), since
\(\upsilon((x,x^{-1}))=\upsilon_{E,w}(x)^2\).
The action with pullback \(\Phi(hX)\) uses \(h'=h^{-1}\).
On the small group the character adjustment by \(\nu^2\) in the
opposite coordinates gives \(\nu\upsilon^{N/2}\) on the integrated
group. The element with coordinate \(l\) in the chosen half has
coordinate \(l^{-\mathsf t}\) in the other half. Transposing the
pullback in that half gives \(\Psi(Yl)\), with factor
\(\eta_w(l)\). Right invariance of the two quotient measures
therefore gives
\[
 \eta(h)\Lambda(\Phi(h\,\cdot))=\Lambda(\Phi),\qquad
 \eta(l)I_{\rm small}(\Psi(\,\cdot\, l))=I_{\rm small}(\Psi).
\]
Write \(E_S=\prod_{w\in S}E_w\) and
\(\mathcal O_S=\prod_{w\in S}\mathcal O_w\),
with \(K_j=\mathrm{GL}_j(\mathcal O_S)\).
Use Haar measures of compact mass one in the following
pushforwards of the finite sections:
\[
 f_X(k)=\int_{\mathrm{GL}_a(E_S)}\eta(h)\Phi(hX_k)\,dh,
 \qquad
 f_Y(k)=\int_{\mathrm{GL}_b(E_S)}\eta(l)\Psi(Y_kl)\,dl.
\]
The integrals are over compact subsets for each \(k\), since the
supports are compact in the full-rank loci. On the support
\(X\mathcal O_S^N=h\mathcal O_S^a\) for finitely many right
cosets \(hK_a\). The measured row covariance writes the part on
each coset as an integral on primitive \(X\), with weight
\(\eta(h)\) for the pullback \(X\mapsto hX\). The compact average
using this covariance gives \(f_X\). The column reduction to
\(f_Y\) uses right multiplication on the frame. Thus the
original quotient integrals equal those of the primitive reductions.

For the block upper triangular parabolic \(P_{b,a}\) stabilizing
the first \(b\) coordinates, let \(u,v\) be the two diagonal
blocks of \(p\). Then \(X_{kp}=v^{-1}X_k\), \(Y_{kp}=Y_ku\), so
\[
 f_X(kp)=\eta(v) f_X(k),\qquad
 f_Y(kp)=\eta(u)^{-1} f_Y(k).
\]
Put \(\tau=\prod_{w\in S}\tau_w\) and
\(|\det g|_S=\prod_{w\in S}|\det g_w|_w\).
Equivalently, the sections
\[
 |\det g|_S^{a/2} f_X(g^{-1}),\qquad
 |\det g|_S^{-b/2}\tau(\det g)^{-1} f_Y(g^{-1})
\]
have the same left transformation law
\(\delta_{P_{b,a}}(p)^{1/2}\tau(\det v)^{-1}\), where
\(\delta_{P_{b,a}}(p)=|\det u|_S^a|\det v|_S^{-b}\).
Consequently the integral partner relation on \(K_N\) extends,
by \(\mathrm{GL}_N(E_S)=K_NP_{b,a}(E_S)\), to
\(f_X(k)=\eta(k) f_Y(k)\). For any full-rank column test
the relation specifies its primitive row partner from \(f_Y\)
on \(K_N\), and defines \(\mathcal D\) linearly in that test.

To see covariance under the outer group, let \(\beta_X,\beta_Y\)
be the exterior characters before the opposite-space reading,
with \(\beta_X\beta_Y=\nu^{-1}\upsilon^{N/2}\).
In the latter reading the column exterior character is
\(\beta_Y^{-1}\upsilon^b\). For \(g\) at a chosen half the
pullbacks \(X\mapsto Xg\) and \(Y\mapsto g^{-1}Y\)
have Weil multipliers of modulus \(|\det g|_w^{a/2}\) and
\(|\det g|_w^{-b/2}\), respectively. The ratio of their unitary
factors is \(\upsilon_{E,w}^{a-b}(\beta_Y^{-1}\upsilon^b)/\beta_X\),
evaluated in the split coordinate. This is \(\tau_w(\det g)\).
Their full ratio is therefore \(\eta_w(g)\), which is exactly the
factor obtained by replacing \(k\) by \(g^{-1}k\) in the
normalized partner relation. The kernel of \(\mathcal D\) is
stable under the outer split group. Its image retains the
standard integral level off the selected pairs. The
determinant-one shears below have Weil multiplier one.
For the scalar translate by \(-\varpi^{-1}\) and the
dilations \(D_d k\), divide each normalized column translate
by its nonzero Weil multiplier before summing. The multiplier
may depend on \(k\). The linear kernel therefore contains the
bare pullbacks used in the support and multiplicity calculations.

On the exterior blocks of the triangle the character product
uses the opening character \(\alpha_{i,0}^{-1}\upsilon^{N'}\)
at rank \(N'\) and the upper character of step \(i+n+2\).
The exponent from their rank terms is
\(\lfloor a/2\rfloor+\lceil b/2\rceil\), or the same with \(a,b\)
interchanged according to the exterior block. The exponents
equal \(N/2\) since \(a+b=N\) and \(a,b\) have the same parity.
This leaves
\(\nu^{-1}=(\upsilon^{-h}\chi_0\vartheta)^{n+1}\), with
\(\vartheta=1\) on the core triangle.
On a square of the full bordered grid the horizontal and
vertical rank exponents give the same floor and ceiling in
\(V\). In \(Z\) both ranks are even, so their integral halves
also sum to \(N/2\). The remaining product is
\(\mu^0_{j_1}\mu^0_{j_2}\vartheta^\ell\), for horizontal and
vertical step indices \(j_1,j_2\), with \(\ell\) the twisted
step. This calculation holds on each exterior block.
For the full ambient group take exterior characters of product
\(\nu^{-1}\upsilon^{N/2}\). The difference between these
characters and the original block characters contributes the
same multiplier on both paths after the opposite-space reading.
It therefore cancels on return to the original periods.
In the auxiliary comparisons, put
\(\delta_N=\nu^{-1}\upsilon^{N/2}\). For the row pair
\(W_N\to H_a\) write its two characters \((A_R,B_R)\);
for the column pair \(H_b\to W_N\) before taking the adjoint
write \((A_C,B_C)\). Use \(A_R=B_C=\delta_N\) on the
integrated groups and \(A_CB_R=\delta_N\) on the exterior.
On raising the rank by a plane use
\(\delta_{N+2}=\upsilon\delta_N\),
increase \(B_R\) by the factor \(\upsilon\), and keep \(A_C\)
fixed. The zero-term action on descent restores the lower
characters. Taking the opposite small space gives integrated
character \(\upsilon^N B_C^{-1}=\nu\upsilon^{N/2}\)
and exterior character \(\upsilon^b A_C^{-1}\). Thus at the
top, with \(a-b=2j\), the row exterior character divided by
the opposite small one is \(\delta_N\upsilon^{-b}
=\nu^{-1}\upsilon^j\). For the two rank-zero tests use
\((B_R,A_C)=(\delta_N,1)\) when \(b=0\) and
\((1,\delta_N)\) when \(a=0\), giving the same
characters \((\delta_N,\delta_N)\) on the common
equal-rank kernel.
At an old chosen pair retain the trial character's unramified
factor on uniformizers, and at a new pair retain those of the
original stage characters. On \(K_N\) only the specified
residue character remains.

Retain the extra plane of \(W_1=\mathbb H\perp W_*\) outside
the frame of \(D\). Write \(P=L'\) and let
\(\Psi_0(Y)=1_{\rm int}(Y)\chi^{-1}(\det(PY))\), with its
zero extension off the unit determinant locus. Let \(F\)
be its image under \(\mathcal D\). At a point that fixes the
\(D\)-frame at the selected pairs consider the two partial
means of a coefficient \(F_T\), one for each line of the
extra plane. Partial averaging along the opposite line
gives invariance under \(Y\mapsto Y+u z P Y\) in the linear
functional of the finite datum. Here \(u\) is the extra
line column in the moved frame at \(S\), and \(z\) is any row.
Only determinant-one shears occur. This implies invariance
of the value at \(\Psi_0\) under \(Y\mapsto Y+u rY\) for
\(Pu=ru=0\). In detail, average both tests over
\(Y\mapsto Y+u r H P Y\), where \(H\) varies over integral
matrices. If the affine space \(Y+u Z\) meets the support,
take \(Y_0=Y+u Z_0\) in that support. Then
\(H_0=Y_0(PY)^{-1}\) is integral, \(rY_0=rY\), and the
two averages differ by \(H\mapsto H+H_0\). Otherwise both
are zero. The averaging is a finite sum after passage to a
sufficiently small open subgroup. The actual local unitary
shear has its operation \(1+ur\) at \(S\) and its adjoint
inverse at \(\bar S\). The column test reads \(PY\) at the
indicated half and \(Pu=0\). This proves the partial-mean
shear invariance on both lines of the extra plane.

Write \(\Xi=\jmath T\) for the skew-hermitian Fourier
index and \(\delta=\jmath\alpha\bar\alpha\) for the
inverse-different idele in these coordinates. Consider an
invertible index for which \(\delta^{-1}\Xi\) is unimodular
at \(S\). It is then unimodular at \(\bar S\), since this
normalized matrix and its inverse are hermitian. Use the
standard compact level over the complementary finite places.
Let \(\phi_g^+(a)\) be the mean of \(F_T(n_-(b)n_+(a)g)\)
over \(b\in E^b\backslash\mathbb A_E^b\), where \(n_\pm\)
are the two shifts of the added line by a row linking it
to the \(D\)-frame. Define \(\phi_g^-\) with the lines
exchanged. The commutator of the shifts is in the
\(D\)-center. Moving \(g\) by \(n_+(a)\) translates
\(\phi_g^+\) by \(a\) and multiplies \(\phi_g^-(b)\) by
\(\psi(-\operatorname{tr}(\Xi a^*b))\) in the coefficient
convention. Rational translates of \(a\) read all Fourier
coefficients in \(b\), because \(\Xi\) is invertible.
Thus \(\phi_g^+\) determines \(F_T(n_-(b)n_+(a)g)\)
and then \(\phi_g^-\), and scalar identities pass between
the two means.

To straighten a point with a nonzero mean, use Iwasawa for
the extra line and the \(D\)-frame. Right multiplication
by an integral unitary matrix away from the selected
pairs makes the action on this flag block upper triangular,
with the \(D\)-block denoted by \(\gamma\).
The outer radical factor may be removed from the partial
mean. For the center of the extra line this follows
from invariance under a split local shear and additive
approximation with its rational center. The partial mean
then equals the coefficient at \(0\oplus\Xi\) of the
enlarged frame. The rational radical acts on that frame
by \(\bigl(\begin{smallmatrix}1&\lambda\\0&1\end{smallmatrix}\bigr)\),
which preserves \(0\oplus\Xi\). The radical over the
selected split half acts through the shear invariance
just proved. Apply additive approximation in the radical
column and then in its center to remove the whole factor.
In particular straightening preserves a nonzero mean and
gives a representative which scales the two extra lines
by mutually dual scalars \(t,t'=\bar t^{-1}\) and acts
on the original frame by \(\gamma\) away from the selected
pairs. At those pairs it still fixes the original frame.

Among such representatives with a nonzero partial mean
in either orientation, choose one minimizing the denominator index of
\(\det Q_\gamma^{-1}\) away from the selected pairs, where
\(Q_\gamma=\delta^{-1}\gamma^*\Xi\gamma\).
The matrix \(Q_\gamma\) is integral there. Indeed a
nonzero mean gives a nonzero coefficient at a shifted
point with the same original frame. Invariance under
integral central shifts of the moved frame forces
integrality by the integral additive conductor.
The support of \(\phi^+\) now satisfies
\(\gamma^{-1}a^*t\) integral away from these pairs.
To check this, straighten \(n_+(a)g\).
Its triangular frame before straightening has lower-left
block \(-a^*t\) and lower-right block \(\gamma\).
If \(\gamma'\) is the new lower-right block, comparing
the two frames by the inverse integral right factor gives
\[
 -a^*t=\gamma' H_{21},\qquad \gamma=\gamma' H_{22},
\]
with \(H_{21},H_{22}\) integral at these places.
Nonintegrality of \(\gamma^{-1}a^*t\) would force
\(H_{22}\) to be nonunimodular. Both normalized Gram
matrices are integral and
\(Q_\gamma=H_{22}^*Q_{\gamma'}H_{22}\), so the
denominator index would strictly decrease. By symmetry
the support of \(\phi^-\) satisfies the corresponding
condition on \(\gamma^{-1}b^*t'\).
For each column \(x\) of \(Q_\gamma^{-1}\), the shear
with \(a=(\gamma x\,\overline{t'})^*\) supported at the
complementary finite places has character one on this
support of \(\phi^-\). This follows from the preceding
support condition and the integrality of \(Q_\gamma x\).
It is therefore a period of \(\phi^+\), by the transfer
of scalar identities between the two means.
Comparing one nonzero point of \(\phi^+\) with its
translate by that period shows \(x\) is integral. This
makes \(Q_\gamma\) unimodular.

There is then a point with a nonzero coefficient and
this unimodular Gram block, since \(\phi^+\ne0\) is a
mean of coefficients at unchanged original frames.
Combine the unimodular matrices off the selected pairs with
the fixed frame there. After removing the inverse-different
factor \(\delta\), the resulting self-dual lattice has an
\hyperlink{proof.standard-self-dual-hermitian-lattice}{integral
orthonormal frame} at every finite place of \(E/E^+\).
The off-class vanishing leaves the real signatures of \(J_U\).
Landherr's theorem identifies two nondegenerate Hermitian
forms over a quadratic extension of number fields if they are
isometric at every place \cite[p.~247]{geometry-landherr}. The
integral frames and matched signatures give these local isometries
with \(J_U\). The rational isometry carries the coefficient to a
self-dual test, where it vanishes. This proves vanishing at points
trivial at the selected pairs for indices primitive there.

Now use the integral opposite frame at the selected places.
On the translates \(\Psi_z(Y)=\Psi_0(Y+K z L'Y)\), a
central Fourier functional at a point trivial at those
places is multiplied by the character of \(z\) with the
normalized Fourier index. On integral \(z\) the standard
datum is unchanged. Thus nonzero functionals can only
have integral normalized index, by the conductor.
Put \(\varpi=(\varpi_v)_{v\in S}\) and combine the tests
\(\Psi_{\varpi^{-1}\widetilde r}\) with weights
\(\chi^{-1}(\det r)\), over square matrices \(r\) in the
product of residue fields. Use zero extension of the
determinant character and take the lift of \(1\) to be \(1\).
The multiplier is the \hyperlink{proof.residue-determinant-fourier}{finite
matrix transform} of \(\chi^{-1}\circ\det\) for the additive character
of the translation. Each \(\chi_w\) is nontrivial and has conductor
one, so a singular component of the residual frequency makes the
product zero. At the remaining frequencies the primitive coefficient
test gives zero. Fourier uniqueness on the center and weak
approximation away from the selected places put the
combination in the kernel.

The scalar translate by \(-\varpi^{-1}\) of this
combination is \(r(Y)\) times the standard datum for
the opposite row block, with \(r(Y)\) a nonnegative
integer. Indeed, if \(X\) is the sheared variable of
a nonzero summand, then \(Y=K\widetilde r (L'X)-\varpi X\).
The opposite row block of \(Y\) reduces to \(r\) times
the row block \(L'X\). Each nonzero summand is therefore
the value of that opposite standard datum. The term
\(r=1\) is nonzero at \(K-\varpi L\), whose opposite
standard row block is \(1\).

Such a test generates all the required locally constant
column functions in the stable kernel. Let \(Y_0\) be
its witnessing column and \(P_0Y_0=1\) its standard row
block. A column partner is covariant by
\(\chi^{-1}(\det h)\) for right \(h\in{\rm GL}_b(\mathcal O_S)\).
Choose a depth \(d\) at which the given column function
\(\Psi\) is translation invariant on integral matrices.
The map \(D_d=Y_0P_0+\varpi^{-d}(1-Y_0P_0)\) fixes
\(Y_0\) and dilates the kernel of \(P_0\).
Average the test \(p(D_d kY)\) over integral \(k\)
with the weight \(\Psi(k^{-1}Y_0)\).
On its support
\[
 Y\equiv k^{-1}Y_0(P_0D_d kY)\pmod{\varpi^d},
\]
and covariance cancels the determinant character.
Thus the average is \(\Psi(Y)\) times the integral of
\(|p(D_d kY)|\). The latter is constant on primitive
columns by transitivity, and is positive at \(Y_0\).
Compactness and local constancy make this average a finite
linear combination of translates. This proves the extension
to standard rows and columns. The last averaging argument,
starting from an ordinary standard column test in the
kernel after descent, proves the identity on all partners.
The depth \(d\) concerns the matrix functions and can exceed
the conductor of the determinant character.

\paragraph{The normalized Tate factor for one plane.}
\teamanchor{proof.weighted-one-plane-tate}%
Write \(W\) for the lower ambient space of even rank \(N\) and
\(V\) for the lower intermediate space of rank \(a\). The unchanged
intermediate space has rank \(b=N-a\). Let \(A,X\) be the adapted
plane splittings of \(W^+=\mathbb H\perp W\) and
\(V^+=\mathbb H\perp V\). Use the prescribed row orders
\(\sigma\colon b\oplus a\longrightarrow N\) and
\(\sigma^+\colon b\oplus(a+2)\longrightarrow N+2\), where the integers
in these orders denote their coordinate sets. The fixed \(b\) rows
at the lower stage are an integral matrix \(P\) at the selected
split places, and the upper fixed rows are \(P I_A'\), where \(I_A'\)
projects onto the \(W\)-coordinates of the adapted frame. The
standard row datum at either stage is the inverse determinant
character of the stacked, ordered rows on the integral invertible
locus, extended by zero.

Let \(\nu\) be the square character of positive infinite weight
\(\mu\), put \(\widetilde\nu(\lambda)=\nu(\lambda/\bar\lambda)\),
and let \(S\) be the one-sided, nonempty split support of the tame
part, disjoint from \(\bar S\). Put \(Q_S=\prod_{w\in S}q_w\).
For \(w\in S\) let \(\chi_w\ne1\) be the residue-field character
read on the \(w\)-component, and identify \(E_{\bar w}\) with \(E_w\)
via conjugation. The finite character on the two unit factors
is \((\chi_w,\chi_w^{-1})\). Thus \(\widetilde\nu\) has conductor
exponent one on both factors and is unramified off \(S\cup\bar S\).
Set \(e=a-N/2\), so the upper difference is
\((a+2)-(N+2)/2=e+1\). Put \(x=e+1\) for \(e\ge0\) and
\(x=-e\) for \(e<0\).
For the two line models use \(\beta=+\) in the first case and
\(\beta=-\) in the second. With the cone vector formed using this
\((\beta,x)\), the normalized one-plane multiplier \(\gamma\) has
\[
 |\gamma|^2=C_{\beta,x}\,Q_S^{2x-1}|L^S(x,\nu)|^2
   = C_{\beta,x}\frac{\Pi_{\nu,S}(e+1)}{\Pi_{\nu,S}(e)},
 \qquad C_{\beta,x}>0 .
\]
The constant can depend on the fixed spaces, splittings, infinite
weight and measures. It works for all characters of that weight
\(\mu\), ramified sets, integral \(P\), real vectors and adelic
points of the stated types.

\emph{The split line calculation.}
In an adapted frame, a line term fixes a scalar \(s\) on one pivot
and partially Fourier transforms the other removed coordinates. At
\(w\in S\), let \(M\) be the \(N\)-square matrix of the rows of \(P\)
and of the variable lower matrix \(Y\), stacked in order \(\sigma\).
The ambient and intermediate isotropic line coordinates put the
upper stacked matrix, up to fixed integral invertible frame changes
on the left and right, in the form
\[
 T_+=\begin{pmatrix}
       s & z_W & z_0\\
       0 & M & (0,z_V)^{\mathsf T}\\
       0 & 0 & t
      \end{pmatrix}.
\]
Here \(z_W\) is a row of length \(N\), \(z_0\) is a scalar, and
the last column of the middle block has \(b\) zeros and the \(a\)
entries of \(z_V\) in order \(\sigma\). The fixed rows \(P I_A'\)
vanish on the plane, and the integrated blocks come from maps
from \(W\) to a removed line, from the other line to \(V\), and
between the removed lines. Exchanging the fixed and integrated
diagonal pivots \(s,t\) gives \(T_-\).
The frame changes and the permutations \(\sigma,\sigma^+\)
multiply the determinant by a fixed integral unit. In either
model \(\det T_\beta=s\,t\,\det M\). On the integral locus the
determinant is a unit precisely when \(s,t,\det M\) are units.

Write \(D_w(t)=1_{\mathcal O_w^\times}(t)\chi_w(t)^{-1}\) and use
the additive Haar measure of volume one on \(\mathcal O_w\) for
the additive character \(\psi_w\) of conductor \(\mathcal O_w\).
In the line term at \(\alpha=\alpha_0\lambda\), where \(\alpha_0\)
is the fixed Weil scale idele, \(s=\lambda_w\) and the Fourier
frequency of \(t\) is \(\bar\lambda_w\). All other Fourier
frequencies are zero. Those variables give \(\mathcal O_w\)-volumes
one; the determinant phase from the fixed frames has modulus one.
Each residue coset has measure \(q_w^{-1}\). Its additive integral
vanishes for \(v_w(b)<-1\) by orthogonality on \(\varpi_w\mathcal O_w\).
When \(\varpi_w b\) is integral, use the residual additive character
\(\mathbf e(\bar u)=\psi_w(\varpi_w^{-1}\tilde u)\). The transform is
\(q_w^{-1}S_{\chi_w}(\overline{\varpi_w b})\), with the bar denoting
reduction. The \hyperlink{proof.residue-determinant-fourier}{finite
matrix transform} in rank one gives
\[
 \int_{\mathcal O_w}D_w(t)\psi_w(bt)\,dt
   =g_w\,1_{\mathcal O_w^\times}(\varpi_w b)\chi_w(\varpi_w b),
 \qquad
 g_w=q_w^{-1}G_{\chi_w},\qquad |g_w|^2=q_w^{-1}.
\]
Its support has \(v_w(b)=-1\).

For \(p=(p_w)_{w\in S}\), define \(F_p(\lambda_f)\) on the
finite adeles by requiring integrality off \(S\cup\bar S\) and
requiring \(\lambda_w,p_w\bar\lambda_w\) to be units for every
\(w\in S\). On that support put
\[
 F_p(\lambda_f)=\prod_{w\in S}\chi_w(\lambda_w)^{-1}
                                  \chi_w(p_w\bar\lambda_w);
\]
give it value zero elsewhere. The fixed vacuum in the scaled
coordinates gives the integrality condition off \(S\cup\bar S\).
The split calculation expresses the line kernel at
\(\alpha_0\lambda\) as \(l_\beta G_\nu F_{\varpi}(\lambda_f)\)
times the lower theta kernel with the same \(P\) and the real
line slice at \(\lambda_\infty\). Here \(l_\beta\ne0\) is the
fixed vacuum normalization of the adapted splitting and \(G_\nu\)
is the product of the \(g_w\) with the unit determinant phase.
Thus \(|G_\nu|^2=Q_S^{-1}\). For the real slice the upper vector
is acted on by the real component of the compact argument \(k\)
of \(U(V^+)\) in the pair representation with character
\(\nu^{-1}\upsilon^{(N+2)/2}\) on both sides. The finite compact
action fixes the datum because its determinant effect on the
standard rows cancels the splitting-character effect on the
units. At each removed plane the rank twist is
\(\nu^{-1}\upsilon^{N/2}\) on the lower pair.

\emph{Unfolding the line and its finite integral.}
Write \([V]\) for the quotient by rational points of \(U(V)\)
and \(K^+\) for the fixed adelic maximal compact subgroup of
\(U(V^+)\), with its full compact Haar measure.
For a lower \(g\in U(W)(\mathbb A)\), let
\(B_\beta(\alpha;h,k)\) denote the line kernel just described,
with \(h\) in \([V]\) and \(k\in K^+\).
The line constant term at \((1,g)\) is the fixed multiple
\(c_{\rm unf}\ne0\) of the integral at \(z=e+1\) of
\[
 \widetilde\nu(\lambda)|\lambda|^z
 \sum_{\xi\in E^\times} B_+(\xi\lambda;h,k)
\]
on \(E^\times\backslash\mathbb A_E^\times\times[V]\times K^+\).
The \hyperlink{proof.weighted-grid-plane-geometry}{line unfolding}
kills the zero orbit by the stacked determinant and unfolds the
nonzero isotropic vectors along the line stabilizer. The radical
column and center have combined modulus \(|\lambda|^{-(a+1)}\)
for the Levi acting by \(\lambda^{-1}\) on the generator. The
quotient thus contributes \(|\lambda|^{a+1}\), and the direct
line Weil dilation contributes
\(\widetilde\nu(\lambda)|\lambda|^{-N/2}\), giving \(z=e+1\).
For the opposite model its dilation contributes
\(\widetilde\nu(\lambda)|\lambda|^{-(N+2)/2}\), with line
coordinate \(\bar\lambda^{-1}\). The measures here are the fixed
quotient measures of the two adapted splittings. For the equal-rank
period calculation the same relation holds at \((u,g)\), for
\(a=N\), with \(\lambda u\) in place of \(\lambda\). The two
line-slice determinants in that case give a numerator
\(|u|^{a+1}\) in the Weil dilation, as required to replace
\(|\lambda|^{a+1}\) by \(|\lambda u|^{a+1}\).

The two line kernels have zero term at the origin by the split
support just computed. The mixed slices first take the common
zero projection away from the remaining hyperbolic plane. The
two scalar line variables are dual in that plane, and the lower
theta functional commutes with the line Fourier transform.
Adelic Poisson on this line with self-dual measures
\cite[Lemma~4.2.4 in the 1950 thesis]{tate-thesis} gives
\[
 \sum_{\xi\in E^\times}B_-(\xi\bar\lambda^{-1};h,k)
   =|\lambda|\sum_{\xi\in E^\times}B_+(\xi\lambda;h,k).
\]
The bilinear Fourier pairing on that line uses conjugation in the
dual variable. Under \(j_-(\lambda)=\bar\lambda^{-1}\) the norm
inverts and \(\widetilde\nu\) is unchanged, since
\(\bar\lambda^{-1}/\lambda^{-1}=\lambda/\bar\lambda\).
Consequently the Mellin integral at \(z=1-x\) uses the
\(\beta=-\) line kernel at exponent \(x\) in the
\(j_-\)-variable. The integral at \(z=x\) uses \(\beta=+\)
and \(j_+(\lambda)=\lambda\).

Choose the finite idele \(c\) with components \(1\) off
\(\bar S\) and with conjugate component \(\varpi_w\) at each
\(w\in S\). Then \(F_\varpi(\lambda_f)=F_1(\lambda_f c)\).
In the unfolded idele integral write the line argument as
\(\lambda K_\nu\), with \(K_\nu=\alpha_0 c^{-1}\).
One has
\[
 |K_\nu|=|\alpha_0|Q_S,\qquad
 |\widetilde\nu(K_\nu)|=1 .
\]
For \(x>1\), unfold the sum over \(E^\times\) using the
multiplicative quotient measure and split the idele measure in the
variable \(j_\beta\) as the chosen real multiplicative Haar
times a finite multiplicative Haar \(\rho_\beta\). This splitting
is independent of \(\nu\) and translation by \(K_\nu\) preserves
the measure. The finite integral is
\[
 \int_{\mathbb A_{E,f}^\times}F_1(\lambda_f)
       \widetilde\nu_f(\lambda_f)|\lambda_f|^x\,d\rho_\beta
   =\rho_\beta(U_f)L^S(x,\nu),
 \qquad U_f=\prod_{w<\infty}\mathcal O_w^\times .
\]
Indeed both components above a selected split prime are units,
and their character values cancel \(F_1\) on the unit ideles.
At each remaining prime the valuation runs over \(j\ge0\)
and its summand is \(\widetilde\nu_w(\varpi_w)^j q_w^{-jx}\).
The normalized coset volume is the same over every valuation
tuple, namely \(\rho_\beta(U_f)>0\). Absolute convergence
follows by majorization by the Dedekind Euler product for \(x>1\).
Here \(L^S\) omits \(S\cup\bar S\).

The real integral is the lower theta integral on the cone vector.
It averages the real line slice at \(\lambda_\infty\) over
\(K^+\times(E\otimes_{\mathbb Q}\mathbb R)^\times\) against
\[
 |\lambda_\infty|_E^x
 \prod_{\tau}\left(\frac{\lambda_\tau}{|\lambda_\tau|}\right)^{2\mu_\tau}.
\]
This average fixes the real operator before the choice of the finite
part of \(\nu\). Partial Fourier transformation and restriction make
every lower Schwartz seminorm of the mixed slice decay rapidly in
the line coordinate, uniformly in \(k\). The stacked
matrix of \(P\) and \(Y\) is invertible on the lower support, so
\(Y\) has full row rank at the selected places. With height
exponent zero, the primitive-support bound controls the lower
theta kernel by a fixed Fock moment uniformly in \(h\) for fixed
\(g,P,\nu\).
In each complex radial variable the measure is proportional to
\(dr/r\), and the weight at zero is \(r^{2x}\). The cone operator
and the integral after applying the lower theta functional
are therefore absolutely convergent and continuous locally
for \(x>0\). These bounds justify Fubini for \(x>1\).

At \(x=1\) use the common Mellin integral on the idele quotient.
For \(R>1\) its absolute convergence at \(R\) and \(1-R\)
follows from the two unfolded formulas. For \(z\) in between,
the weight \(|\lambda|^{\Re z}\) is bounded by
\(|\lambda|^R+|\lambda|^{1-R}\), giving continuity at the
interior points, including \(0,1\) for \(R>1\).
Tate's continuation of the completed \(L\)-function of a
unitary Hecke character gives a simple pole at \(1\) for the
trivial character and holomorphy there otherwise
\cite[Theorem~4.4.1 and \S4.5 in the 1950 thesis]{tate-thesis}.
Both \(\widetilde\nu\) and \(\widetilde\nu^2\) have nonzero angular
type, so their partial functions are holomorphic at \(1\).
The archimedean factors there are finite and nonzero, and omitting
finite factors \((1-q_v^{-s})^{-1}\) preserves the simple
pole of the Dedekind zeta function.
If \(L^S(1,\nu)=0\), then
for \(\sigma>1\) tending to one the expression
\[
 \bigl(\zeta_E^{S\cup\bar S}(\sigma)\bigr)^3
 |L^S(\sigma,\nu)|^4\,|L^S(\sigma,\nu^2)|
\]
tends to zero by the simple pole of \(\zeta_E\). It is at
least one by taking the logarithm of the Euler products and
using \(3+4\cos t+\cos(2t)\ge0\) term by term. It follows that
\(L^S(1,\nu)\ne0\). Thus the factorization at \(x=1\) uses the
right limit of the partial Euler product. On either branch
the finite and archimedean factors combine to give the
complex scalar
\[
 \gamma = c_{\rm unf}l_\beta G_\nu\,
         \widetilde\nu(K_\nu)|K_\nu|^x
         \rho_\beta(U_f)L^S(x,\nu).
\]
The factor \(Q_S^{2x-1}\) in its squared modulus is the product
of \(Q_S^{-1}\) from the additive Fourier transform and
\(Q_S^{2x}\) from the idele translate. For \(e\ge0\) the
ratio of the two \(\Pi\)'s is \(Q_S^{2e+1}|L^S(e+1,\nu)|^2\).
For \(e<0\), set \(x=-e\) and use
\(\Pi_{\nu,S}(-j)=\Pi_{\nu,S}(j)^{-1}\). The ratio becomes
\(\Pi_{\nu,S}(x)/\Pi_{\nu,S}(x-1)\) and has the same formula.

\emph{Descent of the exchange scalar.}
For the projected standard column with the same \(P\), the
small-side constant-term identity gives the lower theta
integral on the real zero slice times the fixed \(\kappa_0\ne0\).
If the upper large integral equals \(c_+\) times the upper
small integral on the standard data, then
\(\gamma I_{\rm large}=c_+\kappa_0 I_{\rm small}\)
at the lower stage. Thus \(c_-=c_+\kappa_0/\gamma\). For an
upper scalar squared modulus proportional to
\(\Pi_{\nu,S}(e+1)\mathcal R\), the lower squared modulus
is proportional to \(\Pi_{\nu,S}(e)\mathcal R\) with the
same \(\mathcal R=\mathcal R_\nu(w)\) from the fixed determinant
test above. For the equal-rank period use \(a=N\)
and the equal-rank constant function identity. Its numerator
\(|I^+(1)|^2\) has the same factor, up to \(C_{\beta,x}\) and
the fixed radical volume, as the denominator
\(\Pi_{\nu,S}(N/2+1)\) when passing down to rank \(N\).

\paragraph{Nonvanishing and the complementary-period norm.}
\teamanchor{proof.weighted-complementary-period-norm}%
For an even-rank space \(Y\) with an adapted hyperbolic
line write \(I_Y(v)\) for its equal-rank theta integral on
the signed determinant datum. The split equivariance with
zero column rank makes \(I_Y(v)\) right invariant under
the full unitary group at a selected split place. The
derived group is the simply connected, absolutely almost simple
special unitary group. Over the selected split place it is the group
\(\operatorname{SL}_{\dim_E Y}\) with matrix size at least two,
so its local points are noncompact. Kneser's strong approximation
theorem for simply connected, almost simple classical groups
makes the product of the rational points and this local group
dense in the adelic special unitary group
\cite[(1.4) and Satz~2, p.~191]{geom-kneser}.
Conjugating the local factor by \(g\) keeps it in the same
local group, so right invariance there and left rational
invariance extend by continuity to left invariance under the
adelic special unitary group. Thus \(I_Y(v)\) factors through
the determinant and equals its average over the determinant-one
line radical. With equal lower ranks, the integrated line
determinant \(\bar\lambda/\lambda\) enters the direct character
and the exterior determinant \(u/\bar u\) enters the inverse
character. Their combined phase is \(\widetilde\nu(\lambda u)\).
The dilation and quotient modulus give \(|\lambda u|^{a+1}\),
so multiplicative translation removes \(u\) from the constant term.
The determinant of the ambient line Levi is \(s/\bar s\).
For a local norm-one element \(\eta\), take \(s=1+\eta\) if
\(\eta\ne-1\) and a nonzero trace-zero element if \(\eta=-1\).
At a split place one can take \(s=(\eta_1,1)\). At an unramified
field place dividing a lift by a power of the base uniformizer
makes it a unit. The resulting idelic lift shows that the line
Levi covers the entire determinant quotient, so \(I_Y(v)\) is
constant. The local unitary transport to either sign-compatible
space carries the finite datum and the measures along, with a
Weil factor of modulus one.

For the positive branch of the one-plane calculation, the
cone slice is read along the null generator \(b_0\) of
the added plane on the integrated side. For a compact
argument \(k\) and real line variable \(\lambda\), the
moved column is \(x=k^{-1}b_0\lambda\).
Near \(b_0\), the orbit of nonzero isotropic vectors has
a smooth local unitary section \(h(x)b_0=x\). Indeed
the derivative of the action, \(X\mapsto Xb_0\) for
skew-adjoint \(X\), surjects onto the real tangent space
\(\operatorname{Re}\langle b_0,y\rangle=0\). In a
hyperbolic pair this follows by freely choosing the
column at \(b_0\), filling its adjoint row, and imposing
the stated real condition at their intersection.
Choose a smooth nonnegative bump \(\beta\) near
\(b_0\) positive there, using an ambient smooth extension
of the section from the null manifold on this chart.
Extend the lower vector by a
Schwartz scalar of value one in the second zero
projection, and prescribe the first slices to be
\(\beta(x)\) times the translates of this extension by
\(h(x)\), with target weight \(n/2-\mu_\tau\).
The real mixed model realizes these slices
by partial Fourier inversion. On their support \(kh(x)\)
multiplies \(b_0\) by \(\lambda\). The line Levi law
thus gives a lower translated vector times
\(\beta(x)|\lambda|^{n/2}_E\) and angular phase
\((\lambda/|\lambda|)^{-2\mu}\). The angular weight of
the cone cancels this phase, and translating the lower
integrated variable removes the lower unitary element.
The remaining real multiplier is the integral of
\(\beta(x)|\lambda|_E^{z+n/2}\). It is finite since the
bump confines every \(|\lambda_\tau|\) to a compact
subinterval of \((0,\infty)\), and positive by its
value on a neighborhood of \((1,1)\).
Dividing the upper input by this factor gives any
prescribed lower equal-rank integral on its standard
datum. This argument uses only the positive branch.

For the two branches in the nonvanishing argument it
suffices to have preimages on determinant vectors.
Write \(n=2(k_0+q)\) at a lower step and
\(\mu_\tau=k_0+m_\tau\) with \(m_\tau\ge0\).
Use the Gaussian times the conjugate product of
positive-coordinate principal minors of exponents
\(m_\tau\) on the positive block and \(m_\tau+2k_0\)
on the negative block. In the notation of the fixed
Fock model these minors are taken after multiplying the
positive-coordinate matrix by one fixed matrix \(A_0\).
Extend \(A_0\) by zero across the complements and by
the two marked line pivots
\(-\alpha_\infty^{-1}(K_WK_V^*+L_WL_V^*)\) in the
adapted real frames. For the real compact action each
block transforms by the determinant of its compact
matrix. The vacuum and splitting character cancel
both powers because \(n'/2=k_0+q(W^+)\) at the
upper step. In the mixed slice the equal-sign projection
of the added plane has one added \(\lambda_\tau\) pivot
in each compact sign block, with zero off-diagonal
entries relative to the old frame. This is obtained
by projecting the two dual isotropic generators onto
their equal-sign sums and taking the chosen scalar in
the retained line. The two mixed models exchange those
generators. Thus each sign minor acquires a factor
\(\lambda_\tau\) in either model, while the Gaussian
acquires the fixed line Gaussian. The angular factor
of the cone cancels the conjugate determinant power
\(\overline{\lambda_\tau}^{\,2(k_0+m_\tau)}\).
With the normalized real scale, the resulting
integrand is the lower determinant vector times
\[
 \exp\!\left(-\sum_\tau|\lambda_\tau|^2\right)
       |\lambda|_E^z\,\prod_\tau|\lambda_\tau|^{\,2(k_0+m_\tau)} .
\]
For \(z\ge1\) its integral is positive and finite.
Rescaling gives the desired preimage on each
successive plane. The rank-zero vacuum is in this
determinant family.

Take \(J\) positive definite of rank \(2k_0\) and
\(Y=\mathbb H\perp J\). Choose one tame character \(\nu_0\) of
the prescribed weight \(\mu_\tau\ge k_0\). If its
\(I_{Y,\nu_0}(w)(1)\) vanished for every
Schwartz \(w\), every top coefficient of
\((\mathbb H^{2k_0}\perp Y,J^-\perp Y)\) in the self-dual
test would vanish, even for arbitrary large real input.
Indeed the real tensor product first gives this for pure
tensors in the slice, and the coherent-state integral
with all moments gives it for arbitrary slices.
For invertible indices outside the negative class use
the negative-line rotation above. The coefficient
propagation gives zero on all standard rows. Descend
through the \(2k_0+1\) planes, using the determinant
preimages and the nonzero Tate factor at each stage.
On \((J,0)\) this would kill the vacuum on the standard
finite frame, whose theta integral is the positive
volume of the rank-zero quotient. This proves a
nonzero period for the chosen character.

Choose \(w\) with \(I_{Y,\nu_0}(w)(1)\ne0\), and fix this
same real vector for the entire family of characters of weight
\(\mu\). Apply the descended identity to \((J,J,0)\), with
the rank-zero vacuum as the small vector. Then apply it to
\((J,0,J)\) using the resulting real \((J,J)\)-vector on the
small side. In both comparisons the real construction uses
the same \(w\) at the top. The real cone and zero-slice maps
depend on the weights and frames. The top scalar is proportional
to \(I_{Y,\nu}(w)(1)\), including when that period vanishes,
and the descent divides only the scalar by the nonzero
one-plane Tate factor. Thus the two real test vectors are fixed
and the identities hold for every \(\nu\) with the prescribed
tame data and real weights. Put
\(\mathcal R_\nu=|I_{Y,\nu}(w)(1)|^2/\Pi_{\nu,S}(k_0+1)\).
With fixed positive normalization constants \(B,C\), the two
exchange scalars satisfy
\[
 B|c_1|^2=\Pi_{\nu,S}(k_0)\mathcal R_\nu,\qquad
 C|c_2|^2=\Pi_{\nu,S}(-k_0)\mathcal R_\nu .
\]
Use the standard partner tests at the identity frames. Their
common middle kernel on the two copies of \(J\) has the fixed
real vector and the signed determinant datum for \(\nu\).
Write \(m_0\) for the rank-zero quotient volume.
The first comparison integrates this kernel in one variable
and gives \(m_0 c_1\). The second comparison integrates in the
other variable and multiplies by \(c_2\), giving \(m_0\xi\),
where \(\xi\) is the value of the fixed real test on the
rank-zero hom space. The finite rank-zero datum has value one.
Integrating the two identities over the remaining copies of
\([U(J)]\) and using the same Haar gives
\(m_0\operatorname{vol}[U(J)]c_1c_2
 =m_0\operatorname{vol}[U(J)]\xi\).
Fubini applies to the compact definite quotients and Schwartz
tests, so \(c_1c_2=\xi\) for every \(\nu\).
At \(\nu_0\) the two squared-modulus identities show
\(\xi\ne0\). Since the two \(\Pi\)'s are reciprocal, they give
\(\mathcal R_\nu^2=BC|\xi|^2\) for every \(\nu\).
Thus \(\mathcal R_\nu\) has the same positive value throughout
the family.
To pass from the positive
\(J\) to the actual \(W_*\), use the positive preimage
at each added plane. The one-plane factor and the
constant function identity multiply numerator and
denominator of \(\mathcal R_\nu\) by the same
\(\Pi\)-ratio up to a fixed positive factor. The
number of added planes is \(q_*\).

Now use the fixed vector \(w\) on
\((\mathbb H\perp W_*,\mathbb H\perp W_*)\) in the top
coefficient construction. An arbitrary Schwartz vector
on the small pair extends to the required opposite
zero slice, since in the real mixed model one can
multiply it by a Schwartz scalar of value one there.
The \(b+1\) successive removals leave exactly that
small vector. At each step the standard column is
projected using the original adapted dual frame,
and the scalar update is \(c_-\!=c_+\kappa_0/\gamma\).
The powers of \(\Pi_{\nu,S}\) telescope to the final
excess \(e=a-N/2\), including steps with \(e<0\)
in the two rank-zero tests. The top calculation uses
the opposite \(V_{\rm small}^-\); return to
\(V_{\rm small}\) by adjoint coordinates, with the finite
component at its indicated conjugate half. The
conversion of the unitary quotient is measure
preserving and the remaining determinant factor is
a unitary scalar. The rank twist
\(\nu^{-1}\upsilon^{N/2}\) on the exterior group
converts the two original integrals into the
complementary integrals used in the square.
It contributes no factor to the squared scalar.
The general output is the partner identity with
\(|c|^2=C_*\,\Pi_{\nu,S}(e)\), \(C_*>0\) independent
of the twist and of the partner tests. It holds for
the chosen real vector on the small pair, all
Schwartz---Bruhat determinant partners and the
fixed measures. A finite quotient can be of greater
depth than the tame determinant character.

In triangle \(z\) the two exterior ranks are both
\(r+z+(n+1)(t-z)\). The intermediate ranks in the forward
square are \(a=r+z+(n+2)(t-z)\) and \(b=r+z+n(t-z)\), so
the lower endpoint of the plane descent is \(e=t-z\). The square
character has \(\nu^{-1}=(\upsilon^{-h}\chi_0\vartheta)^{n+1}\)
for \(V\) and the same formula with \(\vartheta=1\) for \(Z\).
The finite matrix modulus is \(\mathfrak M Q_\vartheta\) for
\(V\) and \(\mathfrak M^{b_1}\) for \(Z\). In the latter case
the tame character factors through the residue fields. The
scalar uses conductor exponent one at the selected places in
both triangles. The power \(1\le n+1\le m\) preserves
nontriviality of \(\omega^{n+1}\) at the chosen places and
of \(\vartheta^{n+1}\) at the new places. The change from
\((i,n+1),(i+1,n+1)\) to \((i,n+2),(i+1,n)\) flips the two
stem signs exactly when \(A\ge i+n+2\), where their old signs
are opposite. The intermediate negative counts therefore add to
the exterior count. Each exterior node has at most \(r+z\) negative
entries, and \(t-z>r+z\), giving \(N\ge2q_*+2\).
The weight satisfies \((n+1)h\ge N/2-q_*\) at these ranks.
The equal-intermediate-rank exchange of the
reverse square in \(V\) uses \(e=0\). Its exchange scalar
product is \(\Pi_{\nu,S}(0)=1\). The reversal factors enter
through the separate Weil kernel comparison.

\paragraph{The real comparison on the realized form spaces.}
\teamanchor{proof.weighted-grid-real-transport}%
At each exterior point the complementary identity pairs a
small-side real vector \(v\) with \(Tv\) on the large side.
The top zero-slice extension, fixed real bumps and equal-rank
vector, and cone operators give a continuous linear \(T\) on
Schwartz space. It depends only on the signatures, frames and real
weights and can be applied to the real vector in a tensor product.

\teamanchor{proof.weighted-grid-real-contraction}%
For the operator comparison on realized forms, first pair with
the two prescribed exterior types. In an oriented path through
an intermediate group \(H\), regard each edge as a lift from
its exterior group to \(H\), using the transpose with the
contragredient type where required by the bilinear pairing.
For each edge let \(\pi_i\) be the exterior real type and
\(\pi_H^{(i)}\) the resulting intermediate type. The signed
center and weight calculations give the same intermediate
representation on one edge and its contragredient on the
other, with the compact positive order reversed in the
contragredient factor so that the two chosen lines are paired.

With the \hyperlink{proof.weighted-oscillator-sign}{fixed real cocycle},
the inverse transpose converts the right source action to
Ichino's left action. It negates the weights and reverses their
order within each compact source block.
After removing the determinant centers, each edge inserts or
deletes the positive-labeled string of length \(d=|N'-N|\)
from the \hyperlink{proof.weighted-realized-triangle}{signed parameter
calculation}. All common entries have absolute value greater than
\((d+1)/2\), with \(d=t,t-1\) or \(t+1\), all at least two.
In the smaller parameter, \(r_\pi\) counts entries
whose sign agrees with their label and \(s_\pi\) counts those
with the opposite sign. The larger signature is
\((r_\pi+d,s_\pi)\), so Lemma~\ref{lem:weighted-real-string-occurrence}
gives the prescribed pair and first occurrence in both directions.
The opposite model interchanges the target signature as in the
contragredient rule used there.
The normalized zero-term formula preserves the determinant
centers in the transpose when a hyperbolic plane is removed.

For the original bounded row inputs, the
\hyperlink{proof.weighted-seesaw-rapid-test}{constant-term argument}
uses their integrable discrete-series reproducer and its
vanishing real unipotent constant terms to give cuspidality.
The core comparison uses the cuspidal multiplicity space
at the full deep principal level, which contains the core
Poincar\'e tests in the corank-one separation.
Apply the \hyperlink{proof.weighted-theta-seminorm}{normalized
constant-term argument} to these cuspidal exterior inputs.
The lower lifts in Wu's formula, in either orientation of
the edge, vanish by the first-occurrence calculation at the
same determinant centers. This gives cuspidal intermediate
lifts for arbitrary real sections and allows iteration along
the triangles.
The Petersson tests separating the square outputs range
over the corresponding cuspidal spaces. Their rapid decay
and the Schwartz estimates give continuity of the pairings.

On each edge the oscillator quotient map onto the tensor of
the exterior contragredient and the intermediate representation
is unique up to scalar \cite[Theorem~2.1, p.~538]{p2flip-howe-real}.
Paul's maximal-string calculation verifies minimal oscillator
degree for the larger lowest compact type, and the corresponding
joint harmonic type has minimal degree in the smaller representation.
In Paul's blocks the larger weight, after removing the oscillator
signature constants, is \((A,0,B;C,D)\). The joint harmonic rule
gives \((A,D;C,B)\), which is \(\lambda+\rho_G-2\rho_K\) on the
smaller space after removing its oscillator signature constants
\cite[Theorem~2.2(2) and Lemma~2.5(1), p.~640, and (3.6)--(3.8), pp.~645--646]{p2paul-real-theta}.
The joint harmonic of minimal degree generates the corresponding
isotypic part of the maximal isotypic quotient under the
enveloping algebra of the other member. Its image therefore remains
nonzero in the irreducible paired quotient
\cite[Lemma~4.1(c) and (4.5), pp.~545--546]{p2flip-howe-real}.
Pairing the prescribed joint highest polynomial with the
selected conjugate exterior line gives the nonzero intermediate
lowest vector. The fixed characters at infinity transport these
quotients to the chosen splittings of the oscillator action.

To apply the two quotients, fix a product of finite
tests and exterior forms on their selected real lines.
For a polynomial edge vector \(Q_i\), first integrate
against the exterior form. Pairing the lift with
any intermediate cuspidal form on the indicated real
type gives a continuous bilinear oscillator pairing.
After the exterior and intermediate representations
are specified, this factors through the single
paired quotient by Howe's uniqueness. Equivalently,
the lift has the form
\[
 m_i\otimes u_i(Q_i)\quad\text{in}\quad
 \mathcal M_i\otimes\pi_H^{(i)} ,
\]
where \(\mathcal M_i\) is the automorphic multiplicity
space, \(m_i\) contains the finite data and exterior
form in the multiplicity space, and \(u_i\) is the
fixed real quotient contracted against the exterior
lowest vector. Normalize \(u_i(P_i)\) using the
prescribed harmonic \(P_i\). Nonzero images of \(P_i\)
make this normalization common to all choices of
\(m_i\). The Petersson or bilinear contraction through
\(H\) pairs the two multiplicity vectors and contracts
\(u_1(Q_1),u_2(Q_2)\) by the invariant dual pairing
of the two intermediate types. The latter pairing
is nonzero on \(u_1(P_1),u_2(P_2)\). Thus, for
\(Q_1\otimes Q_2\), the integral through \(H\) is its
value on \(P_1\otimes P_2\) times the ratio of the
real pairings. This ratio depends only on the real
vectors and the fixed representations.

Expand a finite residue function of primitive support into
products of matrix indicators on boxes inside that support.
The tensor product of the Weil actions gives the same kernel
in both descriptions on each box. The primitive-support bound
and rapid decay of the exterior forms justify either order of
integration. The real ratio is common to all boxes, and for
each fixed finite datum and pair of exterior forms the period
is Schwartz-continuous. If the prescribed tensor has nonzero
period at one such choice, divide the period functional there
by its value on the prescribed tensor to extend the polynomial
ratio continuously. Density gives the resulting identity for
all real sections and for every choice of finite data and
exterior forms. If all prescribed periods vanish, the polynomial
identity and density give zero for every real section on that path.

Let \(v\) be the prescribed small-path tensor. Comparing \(Tv\)
with the prescribed large-path tensor gives the factor \(\kappa_*\)
on the large-side form pairing, independent of the twist and of
the finite and exterior tests.
In the case where the large-side form pairings all
vanish take \(\kappa_*=0\). Thus the small-path operator on the
prescribed form spaces is \(\kappa_*/c\) times the large-path
operator. The bordered endpoint uses the
pointwise comparison with \(T\) on its transported vectors.

The forward triangle exchange therefore uses at most \(t-z\)
ramified ratios at the power \(\vartheta^{n+1}\).

Set \(p_{i,n+1}=p_{i,n}^+\), where the new block has size \(b=t-z\)
and
\[
 p^+\!\begin{pmatrix}Y&S\\ C&D\end{pmatrix}
 =\begin{cases}p(-Y)/\#\{S\},& C=0,\ D=I_b,\\0,&\text{otherwise.}\end{cases}
\]
For the two square kernels \(L(X)\) and \(L'(Y)\), applying the
partner rule to the graph of \(\binom{I}{-W}\) and \((W\ I)\)
gives \(|\mathrm{GL}_{a_0}(R_*)|L'\binom{I}{-W}
= (\kappa_*/c)|\mathrm{GL}_{a_1}(R_*)|L(W\ I)\), with
\(a_0,a_1\) the smaller and larger intermediate ranks. This follows
by summing over their invertible frames. The inverse determinant
characters in the partner weights cancel the characters of the
kernels. Specialize \(W=\binom{Y}{0}\) after exchanging the common
blocks. The determinant-one shear \(\bigl(\begin{smallmatrix}I&S\\0&I\end{smallmatrix}\bigr)\)
on the larger intermediate space leaves its value unchanged.
Averaging over \(S\) gives exactly \(p^+\) and the two weights
\(q_n,q_{n+2}\). In operator form the identity is
\[
 q_n a_{i+1,n}d_{i,n}
       =(\kappa_*/c)q_{n+2}d_{i,n+1}a_{i,n+1}
       =\frac{q_{n+2}}{\bar s_{i,n}}d_{i,n+1}a_{i,n+1},
\]
where \(s_{i,n}=\overline{c/\kappa_*}\) if \(\kappa_*\ne0\), and is
zero otherwise, with the convention \(0^{-1}=0\). Wherever the chain
gives nonzero \(s\), \(|s_\vartheta/s_1|^{-2}=|c_\vartheta/c_1|^{-2}\).

\section{The comparison spaces and their determinants}
\label{sec:weighted-comparison}
\subsection{Integral comparison forms}
\paragraph{Gluing at the chosen split places.}
\teamanchor{proof.weighted-comparison-glue}%
Fix \(j\) and a table index \(i\). In the prescribed splitting
\(V_j=V''\oplus V^\circ\), write \(N''=\dim V''\) and let \(E''\)
and \(J^\circ\) be the coordinate inclusions of the \(r\) marked
columns into the respective blocks. At a chosen split place \(v\),
write \(\mathcal O_v\) for its valuation ring and \(\varpi\) for
the local component of the generator of the chosen modulus
\(\mathfrak M\). Lift the \(3m\)-row matrix \(s_i\) from
\(\mathcal O_v/\varpi^2\) and form the stacked matrix
\(A_i=[s_i;\varpi I_{N''}]\). Its rows generate a full lattice
between \(\varpi\mathcal O_v^{N''}\) and \(\mathcal O_v^{N''}\).
Choose a basis matrix \(D_i\) for that lattice. Both \(D_i\) and
\(\varpi D_i^{-1}\) are integral. Let \(D_\circ\) be diagonal with
\(\varpi\) on the \(J^\circ\)-coordinates and \(1\) elsewhere.
The two integral matrices
\[
 \gamma_{i,v}=
 \begin{pmatrix}\varpi D_i^{-1}&E''(J^\circ)^{\mathsf t}\\
                  0&\varpi D_\circ^{-1}\end{pmatrix},
 \qquad
 G_{i,v}=
 \begin{pmatrix}D_i&-D_iE''(J^\circ)^{\mathsf t}\\0&D_\circ\end{pmatrix}
\]
have product \(\varpi I\). Use \(\gamma_{i,v}\) at \(v\), its
conjugate inverse transpose at \(\bar v\), and the identity off
the chosen pairs. This gives a finite adelic unitary element
\(\gamma_i\). The inverse at \(\bar v\) is integral. At \(v\) we
have \(\varpi\gamma_{i,v}^{-1}=G_{i,v}\). These choices use only the
untwisted modulus and the fixed splitting.

For \(X=[X'';X^\circ]\) modulo \(\varpi^2\), the condition
\(G_{i,v}X=\varpi[0;J^\circ]\) implies \(X^\circ=J^\circ U\) with
\(U\equiv I_r\bmod\varpi\). The unique \(Y\equiv I_r\bmod\varpi\)
with \(X^\circ Y=J^\circ\) is \(U^{-1}\). The first block of the
condition is then equivalent to \(D_iX''Y=D_iE''\), or
\(A_iX''Y=A_iE''\), since the two matrices generate the same row
lattice. Conversely the two block conditions give back
\(G_{i,v}X=\varpi[0;J^\circ]\). The glued indicator thus equals
the sum of the product indicators over \(Y\), with multiplicity
one. The Chinese remainder theorem gives the identity modulo
\(\mathfrak M^2\). The reduction of \(s_i\) has rank at most
\(3m\), so a basis change in \({\rm GL}_{N''}(\mathcal O_v)\)
puts its rows in the designated \(3m\) coordinates. In that basis
\(\varpi G_{i,v}\) vanishes modulo \(\varpi^2\) on all other
upper columns.

\paragraph{The large-block vectors.}
\teamanchor{proof.weighted-comparison-vectors}%
Fix \(j\). In the large block of rank \(r+9m+1\) use the
prescribed \(3m\)-row residue matrix \(s_i\) and the short
basis \(Y_i\) of the prescribed rank-\((6m+1)\) definite
class.
\teamanchor{proof.weighted-fischer-weyl}%
For a diagram \(\lambda\), let \(b(X)=(b_i(X))_i\) be its column of
standard flag-minor products and \(f_\lambda\) its highest product.
With \(D_\lambda\) the evaluation Gram matrix,
\(B_\lambda=([b_i,b_k])_{ik}\) for the bilinear Fischer pairing and
\(h_\lambda=[f_\lambda,f_\lambda]\), the
\hyperlink{proof.weighted-fischer-gram}{Fischer identity}
gives \(D_\lambda B_\lambda=h_\lambda I\).
Thus the polynomial of a Weyl vector \(v\) is
\(b(X)^{\mathsf t}D_\lambda v\), whose pairing with \(b_k\) is
\(h_\lambda v_k\). These formulas tensor over the real places.

For the large positive block use the complementary diagram. At a
place of rank \(N''\), the substitution
\[
 P(X)\longmapsto \det(X)^c P(X^{-\mathsf t}w_0),
 \qquad c=\sum_{0<h<N''} k^+_\tau(h),
\]
with \(w_0\) reversing the columns, sends the basis products of the
diagram \(\lambda^\vee\), whose multiplicities are
\(k^+_\tau(N''-h)\), to signed products of the original minors.
Jacobi's identity gives this on each minor, since the complementary
columns to the last \(N''-h\) columns are the first \(h\) columns.
Applying the same substitution in the reverse direction composes
to multiplication by \(\det(w_0)^c\), so the matrix on the integer
bases is unimodular by
\hyperlink{proof.weighted-fischer-gram}{integral straightening}.
In particular, the tableau coordinates of a flag polynomial can
be read over its coefficient ring by eliminating leading monomials.
For the diagonal order these monomials are distinct and monic,
with exponents recording the entries of the tableau rows.

On applying this substitution to both variables of the Gram
kernel, its argument becomes \(w_0^{\mathsf t}(Y^{\mathsf t}X)^{-\mathsf t}w_0\).
Jacobi's identity takes each leading principal minor of that
argument to the complementary leading minor of \(Y^{\mathsf t}X\)
divided by \(\det(Y^{\mathsf t}X)\). The determinant factors cancel.
Thus there is an integer matrix \(J\) with integer inverse for which
\[
 J^{\mathsf t}D_\lambda J=D_{\lambda^\vee},\qquad
 h_{\lambda^\vee}D_\lambda^{-1}=J B_{\lambda^\vee}J^{\mathsf t}.
\]
Here and below the diagram and its norm over all infinite places
use the products of the local bases and pairings.

Each stacked determinant of height \(h\) contains exactly \(h\)
entries from the active columns and \(N''-h\) added-block entries
in every nonzero term. Let
\[
 d_j^{\mathrm{pol}}=\sum_\tau\sum_{0<h<N''}(N''-h)k_\tau^+(h),
 \qquad D_j=\sum_\tau|\operatorname{DetIndex}_\tau|.
\]
The added-block degree \(d_j^{\mathrm{pol}}\) is the box count of
\(\lambda^\vee\) and satisfies \(d_j^{\mathrm{pol}}\le31mD_j\)
with \(D_j\le2fb\). Over the
ring generated by the entries of the \(\tau(Y_i)\), and with the
added-block variables as coefficients, each determinant product
lies in the standard flag-polynomial space for \(\lambda\).
In the factors attached to standard rows the upper unit rows
use the other active columns. Expansion along those unit rows
and then the first \(h\) variable columns identifies the needed
minors. For a factor attached to the short basis, all the active
columns are variable, and the same expansion applies.
The coefficients in the standard flag basis belong to this
ring. Multiplying the Weyl coordinate vector by
\(H=h_{\lambda^\vee}\) clears its denominators over the same ring.
The factorial bound for the Fischer norm, applied to the
complementary diagram across all places, gives
\(1\le H\le(d_j^{\mathrm{pol}}!)^3\le(d_j^{\mathrm{pol}})^{3d_j^{\mathrm{pol}}}\)
in positive degree, and \(H=1\) in degree zero.
For the fixed datum the degree and multiplier depend only on \(j\).

For a factor of height \(h\), the stacked determinant has
unit rows in the positive columns from \(h+1\) through
\(r_+=\kappa+j-1\). Subtract multiples of those upper rows
from the lower variable rows to clear the entries in these
columns. In the remaining determinant the first \(h\)
columns are the variables of the Weyl polynomial and have
zero upper block. The complementary columns have entries
from \(0,1,Y_i,z\), with \(z\) the specialized added-block
variables. The column count in this complement is at most
\(12m+1\), since \(r_+-h\le j\) on this diagram.
Expanding along the variable columns gives complementary
minors as the exterior coordinates. Their squared norm
is bounded by the full sum of squared minors of the
complementary columns and hence by the product of their
squared lengths, by Cauchy--Binet and Hadamard. On
\(\max|\sigma(z_a)|\le g^4\) the short basis has the same
entry bound. Each column has squared length at most \(g^9\),
since \(r+11m+1\le g\). The Cartan tensor norm is bounded by
the product of the exterior norms. Thus the squared
Weyl norm of the cleared coordinate vector at any such
specialization is at most \(H^2(g^9)^{(12m+1)D_j}\).

By definition the coordinates of the large-block vector
are the class contraction of three definite kernels. The
first is the degree-zero carrier kernel of ranks \(m,3m\)
at unit modulus. The second is the degree-zero kernel
of ranks \(j,r+9m+1\) from the negative block, read via
the opposite-space identity. The third is the added-block
kernel from rank \(12m-j+1\) to \(r+9m+1\) with the
cleared polynomial. The latter two use
\(\mathfrak M^2 Q_\psi\). The scalar for a standard
definite kernel of ranks \(u,v'\) and degree \(d'\) can be
taken to be
\[
 C_{u,v',d'}
    =(g^2)^{2fuv'}\,v^{uv'}(g^2d\,\eta_0)^{d'}.
\]
Here \(v\) and \(\eta_0\) are the vacuum and jet parameters
and \(d\) is the discriminant prime. The normalized
vacuum datum at \(\mathfrak M^2 Q_\psi\) is integral at
every place over \(\ell\nmid\operatorname N(Q_\psi)\)
after including \((g^2)^{2fuv'}\): the integral
standard-data clearer uses \(g^2\operatorname N(Q_\psi)\)
and the omitted norm power is a unit. The jet then uses
the scale \(g^2d\,\eta_0\). This is the weighted standard
datum calculation with the two stars from the negative
block included in the conjugate reading. Coefficients of
the residue data are sums of additive roots of unity,
or indicators, and are integral.

For the transported gauges, Lemma~\ref{lem:unitary-weak-approximation}
moves the finite arguments into their integral frames at the
places over \(\ell\), where integrality is an open condition.
The class lattice supplies integral short-basis columns in these
frames. The positive stacked minors transform by the corresponding
substitutions on the variable and constant rows, with one
determinant factor per minor from the column change. The two
splitting-character changes have product \(\upsilon^{r+9m+1}\)
in the opposite pair, giving the determinant scalar of the Weyl
action. The transported output coefficients are therefore the
same polynomials evaluated on integral inputs.
\teamanchor{proof.shared-level-group-order}%
Put \(D_{\mathrm{aut}}=\prod_{v\mid\mathfrak M}|{\rm GL}_{rt}(k_v)|\).
The selected half has \(f\) places of residue size \(g_i\)
over each \(g_i\), since both primes split completely in \(E\).
With \(g=g_0g_1\), \(|{\rm GL}_{rt}(k_v)|\le q_v^{(rt)^2}\)
gives \(\log D_{\mathrm{aut}}\le f(rt)^2\log g\).
In the double class sum use
\(D_{\mathrm{aut}}^2\) to clear both stabilizer orders.
The product of this integer, \(H\), the three kernel scalars
with the negative one conjugated, and the opposite-space
phase fixes the nonzero normalization \(\beta_j\) at stage \(j\).

For the complex norm at \(\psi=1\), a normalized kernel
of either degree-zero pair has conjugate modulus
\(\le e^{x_1}\), where \(x_1\) is the secondary cutoff.
For the third apply the weighted Gaussian integral to
the homogeneous polynomial after contraction with an
arbitrary unit vector in the dual Weyl norm. On the
polydisc for its coefficients, the preceding determinant
bound and Cauchy--Schwarz bound this contraction by
\(H(g^9)^{(12m+1)D_j/2}\). Homogeneity extends the estimate
to larger balls, using \((1+R)^{d_j^{\mathrm{pol}}}\le
e^{d_j^{\mathrm{pol}}R}\). With the actual ranks \(\le40\kappa\)
and degree \(\le g\), the Gaussian factor and the residue
and kernel clearers contribute at most \(e^{x_1}\) times
the maximum norm of the finite datum. The latter is at
most \(|{\rm GL}_{3m}(\mathcal O_E/\mathfrak M^2)|\),
the number of terms in the translated trace character.
The two class sums and the residue group orders have polynomial
logarithmic costs. Together with the three factors \(e^{x_1}\),
these fit in \(O_{d,\varepsilon}(fmb\log b)\) in the logarithm,
since \(x_1=b^{o(1)}\). The bound for the cleared determinant
polynomial has the same order, since \(D_j\le 2fb\) and
\(\log H=O(fmb\log b)\). Thus the triangle inequality and the
dual norm give
\[
 \big\|y_{1,i}(h)^\sigma\big\|^2
 \le \exp\!\bigl(O_{d,\varepsilon}(fmb\log b)\bigr)
 \le e^{rB_0}.
\]
Here \(fmb\log b=O(rB_0/(\log b)^2)\) by \(m^2b\le4a\).
The estimate uses the same \(\beta_j\) as the finite gauge.

\paragraph{The comparison forms on these lattices.}
\teamanchor{proof.weighted-comparison-forms}%
Use the \hyperlink{proof.weighted-comparison-vectors}{normalized
vectors} \(y_{\psi,i}(h)\) with the stage multiplier \(\beta_j\).
For the table entry
\(\xi_{i,c}\) at a small-block class \(c\), form the Cartan product
of \(y_{\psi,i}(h)\) and \(\xi_{i,c}\). Let \(D_{i,h,c,\psi}(\xi)\)
be the corresponding point form at
\(\operatorname{diag}(h,c)\gamma_i\), with the original marked
columns and level character. If \(J_i\) is the large-block level
fixing the stacked rows, set
\begin{align*}
 G_\psi\xi&=g^{L_j}\sum_{i,c}\;\sum_{[h]\,\mathrm{at}\ J_i}
                     D_{i,h,c,\psi}(\xi),\\
 L_j&=\sum_\tau
 \left(3m\sum_{a<N''}k_\tau^+(a)
             +\dim V^\circ\sum_{a<\dim V^\circ}k_\tau^-(a)\right).
\end{align*}
Here \(k_\tau^\pm(a)\) count the columns of height \(a\) in the
two parts of the stage weight. The row-fixing condition for
\(\varpi I_{N''}\) puts \(J_i\) inside the principal level
modulo \(\mathfrak M\), so its classes have trivial stabilizers. At primes of the
twist the point form keeps the prescribed determinant character.

The mixed Cartan map used in this product comes from multiplication
of the two polynomial modules, after complementing the negative
diagram. Multiplication is an integral surjection onto the module
for the union of their columns. A standard tableau of the union
can be factored by assigning its columns of each height to the two
diagrams in the prescribed numbers. Each factor is an integer
combination of standard products. The coefficient module of the
union is free, so the dual of the multiplication map has an
integral left inverse. Evaluations span the dual coordinate spaces,
and applying multiplication shows that the dual map sends an
evaluation for the union to the tensor of the two evaluations.
The Gram kernel of the union is the product of the two Gram
kernels, proving that this map is isometric with the normalized
Gram forms. In the complemented factor apply the unimodular
isometry just proved. Its formula on evaluation vectors gives the
contragredient action and the accompanying power
\(-\sum_{h>0} k_\tau^-(h)\) of the determinant. At the identity the
image is the tensor of the highest evaluation for the positive
diagram and the reversed highest evaluation for the negative
diagram. Place their supporting rows in \(V''\) and \(V^\circ\),
respectively, by a permutation of the target coordinates. The
orbits under the two block general linear groups span the two
coefficient modules on those blocks separately. This proves that
their pure tensors lie in the Cartan image. The block extensions
preserve their metrics, since the Gram kernels of the extended
evaluations restrict to those on the blocks. Applying the integral
left inverse to the pure tensors gives the actual integral
product and its asserted norm.

For the gauge bound, transport the coefficient vectors into the
local integral frames at \(h,c\). Lift the local change of columns
to the compact integral group, using the inverse transpose at the
conjugate place. Inserting this matrix between the inverse lattice
and \(h^{-1}\) replaces \(h\) by a compact translate and preserves
the input gauge. In the positive part only the
designated \(3m\) columns of the inverse lattice can have a local
denominator \(\varpi\), by the column bound. In the negative part
use the conjugate inverse on the dual block, for which at most
\(\dim V^\circ\) columns can have this denominator. Every
determinant in a Weyl polynomial is multilinear in the columns.
Thus clearing a column in the positive or negative block
costs at most its number of minor factors in the corresponding
weight. The integral left inverse of the mixed Cartan embedding
carries this bound to the coefficient vector of the product.
\teamanchor{proof.near-level-determinants}%
A class value is integral if its transported coordinates belong to
the integral Weyl lattice. This condition is imposed on the
full space of class values before projection. Since \(g\in\mathfrak M\),
the factor \(g^{L_j}\) clears all the resulting losses at the two
readings. More precisely, at a place \(a\) the input gauge on the
small block is the gauge of \(\bar\xi_{i,c}\) at
\(a\circ\operatorname{conj}\). The point form is an orbit sum of the
transported coefficient vector. Its terms have no extra denominator
and level characters are local units. Summing in \(h,i,c\) therefore
preserves integrality.

The rational Cartan coordinates give the same product norm
after applying a coefficient automorphism to the vectors. At a target
class a point form contributes at most \(D_{\mathrm{aut}}\)
vectors of that norm. Indeed reduction
of a class stabilizer is injective at the chosen levels by freeness,
and \({\rm GL}_{r+t}(k_v)\) embeds in \({\rm GL}_{rt}(k_v)\) for
the ranks under consideration. Each summand comes from a unitary rational
transport and a root of unity, and remains an isometry after
applying the coefficient embedding to the transported matrices.
Apply the triangle inequality to the \(h\)-sum and
Cauchy--Schwarz to the table index sum. If \(C_V\) is the number
of target classes, \(C_J\) bounds the number of \(J_i\)-classes,
and \(I_j\) counts the pairs \((i,c)\), the result is
\[
 \|G_1\xi\|_\sigma^2\le
 C_V D_{\mathrm{aut}}^2 C_J^2 I_j\,g^{2L_j}e^{rB_0}
                         \sum_{i,c}\|\xi_{i,c}^\sigma\|^2 .
\]
At the trivial twist all these definite levels contain the
principal congruence subgroup modulo \(g^2\), with ranks
at most \(r+t\). The
\hyperlink{proof.weighted-short-class-sum}{definite class count}
gives polynomial bounds for their logarithmic class counts.
The logarithm of \(I_j\) is bounded by the two
class counts, \(3mN''\log|\mathcal O_E/\mathfrak M^2|\) for the
matrix choices, and \(2mf r^8\log(6m+1)\) for the row choices.
The number of boxes for the small negative weight is
\(O(f(r+t)^2r^8)\), so the logarithm of its hook number \(k_j\)
is polynomial in \(x\) as well. Finally
\(\sum k_\tau^+=w_j(\tau)-j-\lfloor(t+\kappa-1)/2\rfloor\le2b\)
and \(k_\tau^-(a)\le2r^8\), giving \(2L_j\log g=O(fmb\log b)\).
The extra factors in the table bound, including \(k_j\), have
logarithmic cost \(O_{d,\varepsilon}(fmb\log b)=o(rB_0)\).
Thus the bound used for the compressed operator is
\(k_j\|G_1\xi\|_\sigma^2\le e^{2rB_0}\|\xi^\sigma\|^2\).

\subsection{The three measured exchanges}
\paragraph{The real matching of the determinant products.}
\teamanchor{proof.weighted-real-matching}%
Use the ordered positive and negative blocks on the two signed
spaces. Let \(W\) have signature \((p+a,q)\) and \(S\) signature
\((p,q)\), with complementary target \(I_a\) definite. Write
\(N=p+a+q\), and put \(d_\tau=|\operatorname{DetIndex}_\tau|\)
and \(\gamma_\tau=q-d_\tau\). Order the positive indices of \(W\)
by the fixed bijection from the stack of \(p\) and \(a\) rows.
In these coordinates let \(I\) denote the first \(p\) columns
and \(J\) the remaining \(a\). Write \(Z_+\) for the positive
columns in the \(I_a\)-by-\(W\) Fock variables, and \(Y\) for
the positive-positive block of the \(W\)-by-\(S\) variables.
Let \(Y_{--}\) be the negative-negative block of the latter.
For the constant matrices \(\eta_{\tau b}\) of size \(p\) by
\(p+a\), the two polynomials are
\[
 P_\eta=\prod_{\tau,b}\det\binom{\eta_{\tau b}}{Z_{+,\tau}},\qquad
 Q_\eta=\prod_\tau\det(Y_{--,\tau})^{d_\tau+N-2q}
                    \prod_{\tau,b}\det(\eta_{\tau b}Y_\tau).
\]
Let \(\eta^0=(I_p\ 0)\) for all factors, and put \(P_0=P_{\eta^0}\),
\(Q_0=Q_{\eta^0}\). Empty determinants and products have value one.

For these two oscillator actions use splitting weights
\((\gamma,0)\). The \hyperlink{proof.weighted-oscillator-sign}
{fixed real cocycle} gives creation coordinates from the matrix
on equal signs and its conjugate on unequal signs. The compact
action of a diagonal sign-block pair
\((x,y)\) substitutes \(y^{\mathsf t}Zx^{-\mathsf t}\) on
equal signs and \(y^{-1}Zx\) on unequal signs, with the blocks
read separately. Its scalar in a \(+\) row block of \(y\) is
\(\det(y_+)^{\gamma_\tau-\#\{x\text{ negative indices}\}}\).
For the rank-\(a\) compact group of the first oscillator and
for the positive-block group acting on the second oscillator
this is \(\det(y_+)^{-d_\tau}\). It is the splitting character
times the vacuum determinant of the opposite-sign variables.
The positive-block group acting through \(x\) on the first
oscillator has scalar one because \(I_a\) is definite and the
second splitting weight is zero.

Denote the first and second real actions by \(\Omega_A\) and
\(\Omega_B\). Integrate in the first Fock space over the circle
with normalized measure. At every place let \(t(z)\) act on
the positive block of \(W\) by \(z^{-2}\) on \(I\) and \(z^{-1}\)
on \(J\), trivially on the negative block. Put
\(u_\tau(z)=z^{-1}I_a\). The operator
\[
 \left(\prod_\tau\det(u_\tau(z))^{d_\tau}\right)
                       \Omega_A(t(z),u(z))
\]
substitutes \(z\) times each variable outside \(Z_J\) and
fixes \(Z_J\), and the multiplier is one. Its circle average sends
polynomials to their restrictions to \(Z_J\). After that,
average the action \(\Omega_A(1,U(a))\) over the product of
compact groups with mass one. For a polynomial in \(Z_J\), the
result transforms under left substitution by the determinant
character \(\prod_\tau\det(u_\tau)^{d_\tau}\). The identity
extends to the full general linear groups by polynomial
continuation from the unitary groups. An invertible square
\(Z_{J,\tau}\) is in the orbit of the identity, so such a
polynomial is a multiple of
\(P_0=\prod_\tau \det(Z_{J,\tau})^{d_\tau}\).
Both compact averaging operators are bounded in the Fock norm
by unitarity, and the polynomial vectors are dense there.
The composite sends the real datum \(v\) to
\(\kappa(v)v_{P_0}\), where the scalar depends only on \(v\).

Fix the adelic evaluation point and denote by \(\ell_x\) the
continuous first theta functional at its right translate by \(x\).
Let \(\ell'\) be a linear functional on the second polynomials.
The first functional is invariant under the \(I_a\)-compact
factor, and \(\ell_x(\Omega_A(y,u)w)=\ell_{xy}(w)\) for the
real translations in use. Suppose that
\(\ell_k(v)=\ell'(\Omega_B(1,k)v_{Q_0})\) on the positive compact
block, identifying polynomials and their real Fock vectors on
the right. Apply the two averages and evaluate with \(\ell_k\).
The \(U(a)\) average fixes \(\ell_k\). The polynomial of
\(\Omega_B(1,kt(z))v_{Q_0}\)
is
\[
 z^{a\sum_\tau d_\tau}
       \left(\prod_\tau\det(k_\tau)^{-d_\tau}\right)
       Q_{\eta^0 k^{\mathsf t}}.
\]
Indeed \(\det(t_\tau)^{-d_\tau}=z^{(2p+a)d_\tau}\) and
\(\eta^0 t_\tau^{\mathsf t}=z^{-2}\eta^0\), so the circle
weight cancels with \(\prod_\tau\det(u_\tau(z))^{d_\tau}\).
Substitution in the first stacked determinant gives
\[
 \Omega_A(k,1)v_{P_0}
   =\left(\prod_\tau\det(k_\tau)^{-d_\tau}\right)
                    v_{P_{\eta^0 k^{\mathsf t}}}.
\]
To obtain this identity multiply the stacked matrix on the right by
\(k_\tau^{-\mathsf t}\) after replacing the upper rows by
\(\eta^0k_\tau^{\mathsf t}\). Cancelling the common determinant
scalar proves the matching for all equal-row powers on each
place.

To allow the different rows \(\eta_{\tau b}\) in a product, put
\(F_\eta(Y)=\prod_{\tau,b}\det(\eta_{\tau b}Y_\tau)\).
Cauchy--Binet puts these polynomials in the flag space of
\(d_\tau\) columns of height \(p\) at each place. The
\hyperlink{proof.weighted-fischer-gram}{evaluation Gram kernel}
in this space is \(\prod_\tau\det(A_\tau^{\mathsf t}Y_\tau)^{d_\tau}\)
for a tuple of \(p\)-frames \(A_\tau\). Gram--Schmidt writes a
full-rank frame as an orthonormal frame times an invertible
matrix, whose determinant contributes a scalar. Evaluation at
full-rank frames separates these polynomials, by density.
Thus the kernels for orthonormal frames span the space, and
they are exactly the equal-row powers used above.

Every linear relation among the \(F_\eta\) is also a relation
among the \(P_\eta\). For a specialization of \(Z_{+,\tau}\)
of full row rank, take a matrix \(A_\tau\) whose \(p\) columns
are a basis of its kernel and complete it to an invertible
matrix \((A_\tau\ B_\tau)\). Multiplication by this matrix
puts the lower-left block of each stacked determinant equal
to zero. Thus the stacked determinant is
\(\det(Z_{+,\tau}B_\tau)\det(\eta_{\tau b} A_\tau)/
\det(A_\tau\ B_\tau)\). Its scalar factor is independent of
\(\eta_{\tau b}\). These specializations are dense, proving
the relation as a polynomial identity. The passage from \(F_\eta\)
to \(Q_\eta\) is multiplication by the fixed negative minor
powers and also preserves all relations. Linearity gives
\(\kappa(v)\ell_1(v_{P_\eta})=\ell'(Q_\eta)\) for the full
family of determinant products.

\paragraph{Determinant partners and the exchange scalar.}
\teamanchor{proof.weighted-det-exchange-scalar}%
For the same real spaces let \(b'=p+q\), and suppose
\(a=b'+2e\) and \(N\ge 2q+2\). Let \(\alpha\) have weight
\(\gamma_\tau=q-d_\tau\) and tame character \(\chi_\alpha\)
on \(\mathcal O_E/\mathfrak m\), where \(\mathfrak m\) is supported
on conjugate-disjoint split places. For an arbitrary function
\(F\) on the rectangular residue matrices use
\begin{align*}
 \Phi(X'\ X'')&=\chi_\alpha(\det X'')F((X'')^{-1}X'),\\
 \Psi\binom{Y'}{Y''}&=\chi_\alpha(\det Y')F(-Y''(Y')^{-1}).
\end{align*}
Extend both functions by zero where their indicated square
blocks are noninvertible. They are partners for
\(\chi_\alpha^{-1}\). Write the first \(b'\) columns of an integral
invertible matrix \(k\) as \(\binom{A}{C}\) and the last \(a\)
rows of \(k^{-1}\) as \((E\ D)\). Jacobi gives
\(\det D=\det A/\det k\), so the two supports agree on these
columns and rows. Where they are nonzero, \(EA+DC=0\) gives
\(D^{-1}E=-CA^{-1}\). Substitution yields
\(\Phi(E\ D)=\chi_\alpha(\det k)^{-1}\Psi\binom{A}{C}\),
and the support consists of primitive frames. The argument
uses matrix identities over the product residue ring, including
its squared local factors. At the remaining places use the vacuum.

In the \hyperlink{proof.weighted-complementary-period-norm}{normalized
complementary-period formula} take
\(\nu=\alpha^{-1}\upsilon^{N/2}\). Its weight at \(\tau\) is
\(N/2-q+d_\tau\), within that formula's stable range. Apply the
formula to the fixed real vector \(v_{Q_0}\). It gives a first
real datum \(v\) independent of the tame character and a nonzero
scalar \(c_\alpha\) for the partner equality, with
\[
 |c_\alpha|^2=C\,\Pi_{\nu,\mathcal S}(e),\qquad
 \Pi_{\nu,\mathcal S}(e)=
     \left(\prod_{w\in\mathcal S}q_w\right)^{e^2}
     \prod_{z=1}^{e}|L^{\mathcal S}(z,\nu)|^2,
 \qquad \mathcal S=\operatorname{supp}\mathfrak m.
\]
The scalar on the integral over \([U(S)]\) is \(c_\alpha\).
Use that integral multiplied by \(c_\alpha\) for \(\ell'\) in the
real matching. Translation of the original formula gives the
required equality on the positive compact block. The transfer
of polynomials gives \(\kappa(v)/c_\alpha\) as the multiplier of
the first theta period to obtain the second one.

For the resulting \(P_\eta\), the compact real action of
\(I_a\) is trivial, because substitution in the \(a\) lower rows
of the stack contributes exactly the determinant character
inverse to its vacuum and splitting phase. At finite integral
points of \(I_a\), the multiplier \(\alpha(\det k)\) cancels
\(\chi_\alpha(\det k)^{-1}\) from replacing the matrix argument
by \(k^{-1}X\). By the
\hyperlink{proof.definite-class-mass}{definite class formula}
at full level, this integral is the class sum with weights
\(1/|\operatorname{Aut}|\). Changing the second splitting character on the first
kernel from \(1\) to \(\beta\) multiplies it by
\(\beta(\det g)^{-1}\). The same multiplier on the second
kernel replaces its first splitting character \(\alpha\) by
\(\alpha/\beta\). Hence the exact matched scalar has squared
norm \(C'/\Pi_{\nu,\mathcal S}(e)\), with \(C'=|\kappa(v)|^2/C\)
fixed across the twists. Nonvanishing in the applications is
established by their period identities.

\paragraph{The mass and the three characters in the matching.}
\teamanchor{proof.weighted-comparison-matching-reduction}%
Write \(\chi_\psi=\chi^j\psi\), and
\(b_\psi=\mu_j^0\psi\,\upsilon^{j+\lfloor(t+\kappa-1)/2\rfloor}\).
In the matching construction the first two exchanges on
the carrier have complementary rank differences \(m\)
and \(2m\). Their Hecke characters in the norm of the
exchange scalar are \(\chi_\psi\upsilon^{m/2}\) and
\(\chi_\psi^{-1}\upsilon^m\), at \(m/2\) and \(m\).
In the third exchange the ranks are \(r+9m+1\) and \(3m\),
so half the difference is \(z_*=(r+6m+1)/2\).
The common negative block has rank \(m\), the padded
source has rank \(r+12m+1\) after including the carrier
indices, and this rank exceeds \(2m+1\). For the three
exchanges the square blocks have the tameness required
at \(\mathfrak M^2Q_\psi\), since \(\chi^j\) has nontrivial
tame part at both chosen sets and \(\psi\) is nontrivial
at every prime of its conductor. The real weight check
on the third block is
\(|\operatorname{DetIndex}_\tau|+
j+\lfloor(t+\kappa-1)/2\rfloor=w_j(\tau)\).
The product of the carrier character with \(\chi_\psi\)
is \(b_\psi\upsilon^m\). The character entering the third
exchange at \(z_*\) is
\[
 (b_\psi\upsilon^m)^{-1}\upsilon^{3m+z_*}
  =\bigl(\mu_j^0\psi\,
       \upsilon^{j+\lfloor(t-11m-1)/2\rfloor}\bigr)^{-1}.
\]
Here \(2m+z_*=(11m+\kappa)/2\) and both
integers inside the half-rank floors are even. This
identifies the third exchange factor with the indicated factor of
\(\Gamma_j\).

On the invertible support of \(x''\), write \(x'=x''z\). The
finite datum is \(\chi_\psi(\det x'')\,F(z)\), where
\(F(z)=\sum_{k\in{\rm GL}_{3m}(\mathcal O_E/\mathfrak M^2)}
\operatorname{trchar}_i(zk)\).
Unfold the full-level class sum along the cosets of the
row-fixing subgroup. In the unique coset of each allowed
\(x''\), keep its marked columns and set the other columns
to those of the identity. The relation \(s_iA=s_i\) and
cyclicity of trace give the required invariance of \(F\).
With the normalized class measure, the coset sum gives the
class sum at the row-fixing level, with the comparison-lattice
indicator and the two class variables of the large-block vector.

The first exchange uses \(W=I_m\), \(S=0\), \(a=m\),
\(d_\tau=0\), and \(\alpha=\chi_\psi^{-1}\). The second uses
\(W=I_m\oplus S_0\) with \(S_0\) of signature \((2m,m)\),
\(S=I_m^-\), \(a=3m\), \(d_\tau=0\), and
\(\alpha=\chi_\psi\upsilon^m\). The third uses
\(W=I_{3m}\oplus W_j\oplus I_j^-\oplus I_{3m-j}\oplus I_{6m+1}\),
\(S=S_0\), \(a=r+9m+1\), and \(\alpha=b_\psi\upsilon^m\).
Here the original source has \(m-j\) negative signs, so the
first two nondefinite blocks account for all \(m\) negative
indices of \(W\) in the last exchange. The ambient dimensions
are even and at least \(2q+2\) in all three cases. The half-rank
differences are \(m/2\), \(m\) and \(z_*\). The real block
weights just checked are exactly \(q-d_\tau\) in these spaces.
For the first two exchanges the upper-row determinant
polynomial on \(W\) is the empty product. The corresponding
polynomials on \(S\) are \(1\) and
\(\prod_\tau\det(Y_{--,\tau})^{2m}\). For the third, the negative
exponent is \(d_\tau+r+10m+1\). Its positive factors from the
standard rows select the padded minors in \(W_j\oplus I_j^-
\oplus I_{3m-j}\), and the remaining factors have the indicated
rows of \(Y_i\) in \(I_{6m+1}\). This is the prescribed
polynomial before the row-fixing restriction.

The first class identity is normalized to the constant one
on \(U(I_m)\), by dividing by the fixed mass of the rank-zero
quotient. Conjugating and negating its source yields the
constant one on \(U(I_m^-)\). The sign change of the oscillator
conjugates the two characters and multiplies both by
\(\upsilon^m\). It sends the finite determinant datum to the
new determinant character times a factor of modulus one,
since scaling the matrix by the finite norm-minus-one unit
scales its determinant by the \(m\)-th power of that unit.
The fixed phase of the oscillator also has modulus one.
Thus the conjugated first normalizer has the same squared norm.

Insert its class expression for the constant function in the
integral over \(U(I_m^-)\) in the second exchange. For the
finite datum take \(F=1\) in the determinant partner formula.
The product of the two kernels in this integral is the kernel
for the direct sum with the determinant datum on the square
block. This follows by separating the rational lattice sum and
using the product of the two splitting characters. Apply the
second exchange to each class term and split the larger
kernel on \(I_m\oplus S_0\) again. The untwisted finite function
on the \(I_m\) block is the standard vacuum, so this term is
the full-level class coefficient of the carrier. The resulting
class sum on \(I_{3m}\) comes with the product of the first two
normalizers and the modulus-one phase. On the smaller integral
the first character is \(\chi_\psi\upsilon^m\), so its value is
\(\chi_\psi(\det x)\) times the fixed carrier. Changing the second
character on the class expression to \(\chi_\psi\) multiplies
it by \(\chi_\psi(\det x)^{-1}\) and gives the asserted equality.

For the third exchange insert this carrier class sum. Here take
\(F(z)=\sum_k\operatorname{trchar}_i(zk)\), using the reduction
of the rectangular matrix to \(\mathcal O_E/\mathfrak M^2\),
with \(k\) running through \(\mathrm{GL}_{3m}(\mathcal O_E/
\mathfrak M^2)\). On the support of \(\Psi\), right invariance
of \(F\) makes \(F(-Y''(Y')^{-1})=F(Y'')\). The product kernel
therefore has precisely the determinant partner datum on the
third space. Taking the class sum and applying the third
exchange produces the fixed carrier integral with this sum of
translated trace characters. Full level of the carrier and
triviality of the tame part of its other splitting character
give identical integrals for the translates. Thus the scalar
on the row-fixing class sum is the product of the three
normalizers, including the modulus-one phase, divided by
\(\lvert\mathrm{GL}_{3m}(\mathcal O_E/\mathfrak M^2)\rvert\).
The measure at the smaller row-fixing level is the class sum
with the same stabilizer weights, as in the preceding
unfolding. Each squared norm contributes the reciprocal of
the corresponding factor computed above. It follows that
\(|\kappa_\psi|^2=C/\Gamma_j(\psi)\) on the actual comparison
vectors, with one twist-independent \(C\).

The glued-lattice Weil factor \(\omega_i\) uses the source
splitting character \(\upsilon^{\#\{\text{negative signs of }W_j\}}\)
and a power of the finite idele norm. Both are independent of
\(\psi\), including at the nonintegral chosen-place point.

For the large-block detection calculation put \(n_*=2ft^3\) and \(B=5b\).

\subsection{Separation by the large-block products}
\paragraph{A first minimum at a half-supremum point.}
\teamanchor{proof.weighted-comparison-peak}%
For a moved Hermitian lattice \(L\) use the Euclidean norm of its
complex coordinates, taking one embedding per conjugate pair. Put
\[
 \lambda(L)=\min\bigl(1,\inf_{0\ne y\in L}\|y\|\bigr).
\]
Suppose a bounded automorphic function \(U\) is holomorphic of
weight \(u\) in an order with the positive indices first. Assume that
\(\max_{\tau,i}|u_{\tau i}|\le B\), \(B\ge2\), and that every negative
entry of \(u_\tau\) is at least one larger than every positive entry.
Let \(p\in\mathcal O_E\) satisfy \(\bar p=-p\) and
\(0<\operatorname{Im}\tau p\le C\) at the chosen embeddings, with
\(C\ge1\). Suppose \(U\) is invariant under the principal level of
\(p\). Then every \(z\) such that
\(|U(z)|>\tfrac12\sup|U|\) satisfies
\(\lambda(L_z)\ge (BC)^{-1/2}\).

Indeed, a shorter nonzero vector has integral Hermitian square. At
each embedding the absolute value of that square is bounded by the
squared Euclidean norm of the corresponding component, hence is
strictly less than one. Its field norm gives isotropy. In the moved
frame write \(v_\tau\) for its real-place coordinates, \(J\) for the
diagonal signature matrix and
\(\eta_\tau=\operatorname{Im}(\tau p)\|v_\tau\|^2\). Each \(\eta_\tau\)
is positive and \(B\sum_\tau\eta_\tau<1\). On the upper half-plane
consider
\[
 M_\tau(s)=I-(\tau p)(s-i)v_\tau v_\tau^*J .
\]
Isotropy gives \(M_\tau(s+1)=M_\tau(1+i)M_\tau(s)\).
The transvection at \(1+i\) comes from the rational vector.
Its finite component is congruent to \(I\) modulo \(p\) in the moved
frame, since the finite coordinates of the vector are integral.
Left rational invariance and the right level therefore make the
holomorphic extension of \(U(z\,\cdot)\) along \(M(s)\) periodic
of period one.

To bound this extension, order the coordinates as above and put
\[
 P_l=1-2\operatorname{Re}((\tau p)(s-i))
                  \sum_{i'\le l} J_{i'i'} |v_{\tau i'}|^2 .
\]
The determinant lemma identifies \(P_l\) with the leading Gram
minor of \(M_\tau(s)^*JM_\tau(s)\) divided by the corresponding
minor of \(J\). As \(l\) increases, the \(P_l\) go monotonically
from \(1\) to \(P=1+(\operatorname{Im}s-1)\eta_\tau\) through the
positive indices and back to \(1\) through the negative indices.
They stay positive. Gram--Schmidt for \(J\) thus gives a unitary
factor followed by an upper triangular factor with squared
diagonal moduli \(P_l/P_{l-1}\). If \(\operatorname{Im}s\ge1\),
the logarithms of these ratios have the signs of \(J\) and sum to
zero. The weight gap bounds their \(u\)-weighted sum by
\(-\log P\). If \(0<\operatorname{Im}s<1\), the size of the weights
bounds the sum by \(-2B\log P\le 4B\eta_\tau\), since
\(\eta_\tau<1/2\). The modulus of the weight character uses one
half of these logarithmic bounds. The extension is consequently
bounded by \(e^2\sup|U|\), and tends uniformly to zero as
\(\operatorname{Im}s\longrightarrow\infty\) by the bound
\(\prod_\tau P^{-1/2}\) in the first case. In the variable
\(q=\exp(2\pi i s)\) it extends holomorphically across \(0\) with
value zero. Schwarz's lemma at \(s=i\), where \(M_\tau(i)=I\),
gives \(|U(z)|\le e^{2-2\pi}\sup|U|\). This excludes the putative
short vector. A nonzero bounded \(U\) has such a half-supremum
point by the definition of the supremum.

We use two instances. Write \(G_0=g_0g_1=\pi_G\bar\pi_G\) for
the product of the chosen rational primes, with the prescribed
half \(\mathfrak M=(\bar\pi_G)\), and \(S\) for the Hermitian space of
signature \((2m,m)\). The fixed carrier \(\phi\) on \(U(S)\) has
weight \((0;3m)\). The first two carrier exchanges, at the
untwisted stage character, express it as a finite combination of
theta kernels with determinant character on square matrices.
The finite support forces an invertible residue matrix in the
orientation with \(S\) as source as well, since the matrices are
square. Apply the \hyperlink{proof.weighted-grid-primitive}
{primitive-support decay estimate} with its short isotropic
vector \(d'\) in this source and a full frame \(C'\) in the
fixed target. The corresponding modulation has coefficient
\(C'{}^*Yd'\) up to the invertible Hermitian and frame factors.
It is nonzero on the named support since \(Y\) is injective.
Thus the additive average vanishes there, and repeated differences
of the bounded real translates give every power of the inverse
source height. The definite target runs over finitely many classes.
The level character cancels
the residue determinant character on the full integral group.
The real polynomial \(1\) gives the displayed holomorphic weight.
In its original definition the carrier is the lift
of \(1\) from \(U(0,m)\) to \(U(S)\), with the unit finite vacuum
and the polynomial \(\prod_\tau\det(X_{\tau,-})^{2m}\).
On the compact real source all indices are negative. The source
weight in the block-minor formula is the positive target rank
\(2m\) minus the determinant exponent \(2m\), with zero weight
in the conjugate factor. Thus the real coefficient is constant,
equal to the positive squared norm of the polynomial vector.
The source is definite and \(3m>2m\), so the
\hyperlink{proof.weighted-sharp-real-convolution}{real pairing
for a vanishing lift} applies with the signed standard finite
lattices and full level. Testing against the constant \(1\)
would give zero for the product of its squared Petersson norm,
the compact real Haar mass and the squared norm of the polynomial
vector. We can therefore fix a carrier peak \(z_S\)
independently of the good form to be tested.

For a good form \(F\) on \(W_j\) apply the same estimate to
\(U=\overline F\). To see the holomorphic weight, use the injective
principal-space lift \(L\) at the trivial twist, supplied by the
\hyperlink{proof.weighted-auxiliary-injection}{sharp-point pairing on
the full auxiliary base}. In finite dimension
\(L^*L\) is invertible, so \(F\) is the descent of \(Ly\) for some
\(y\). The highest polynomial of the descent is a product of the
joint harmonics of the edge. Its translates on the definite side
give the conjugate holomorphic type \(k\) on \(W_j\). Its weight
comes from the negated row parameter in the
\hyperlink{proof.weighted-single-compression}{stage lift}.
Its compact order reverses the positive numbering of the stage
and retains the negative numbering.
For \(j<m\) the last positive and first negative row entries
are \(h_2-w_j\) and \(h_2-w_{j+1}\), separated by \(2h_2\).
After negation and the compact reordering the signed gap of
the lowest compact weight \(k=-\lambda+\rho_G-2\rho_K\)
is at least \(2h_2-2r\ge300n_*\), since each root shift
has modulus less than \(r\). This gap condition is vacuous
for \(j=m\). The bounds \(|\lambda_s|\le2b\) and \(r\ll b\)
give \(\max |k|\le5b\). The good level
contains the principal level of \(G_0\sqrt{-d}\), since
\(\bar\pi_G\mid G_0\). Its cuspidal realization makes \(F\) bounded.
Thus one may use \(B=5b\) for both forms. For \(\phi\) take
\(p=\sqrt{-d}\), \(C=\sqrt b\). For \(\overline F\) take
\(p=G_0\sqrt{-d}\), \(C=b^{23}\). These imaginary parts are
positive on the fixed CM type, and \(G_0\le b^{22}\).
The respective first-minimum bounds are
\[
 \lambda_S(z_S)\ge(5b\sqrt b)^{-1/2},\qquad
 \lambda_{W_j}(z)\ge(5b^{24})^{-1/2}
       \quad\text{at every peak of }\overline F .
\]

\paragraph{A sparse theta kernel on the two moved lattices.}
\teamanchor{proof.weighted-comparison-sparse-kernel}%
Let \(\widetilde W_j=W_j\perp I_j^-\perp I_{3m-j}^+\), and put
\(\nu=n_*=2ft^3\). Fix \(z\) with
\(\lambda_{W_j}(z)\ge (5b^{24})^{-1/2}\), and extend it by the
identity on the padding. Both standard padding lattices have first
minimum one with the cutoff at one. Thus
\[
 \lambda_S(z_S)\lambda_{\widetilde W_j}(z\oplus1)
 \ge (5b^{51/4})^{-1}\ge b^{-13}.
\]
Write \(s=3m,\ s'=r+3m\) for the two ranks and \(Q_E=dN_1\).
For their moved Hom lattice the lower bound is
\[
 \lambda_{\operatorname{Hom}}\ \ge\
 \frac{\lambda_S\lambda_{\widetilde W_j}}
 {6Q_E(fs)^2 s s'} .
\]
The Hermitian lattice is self-dual at every finite place. The
Euclidean dual of its archimedean realization is obtained from the
trace dual by the sign matrix and the factor two. The sign matrix
is a Euclidean isometry. Since \(Q_E\) belongs to the different,
the Euclidean dual has minimum at least \(2\lambda_S/Q_E\).
The \hyperlink{proof.euclidean-covering-transference}{transference
bound} in dimension \(2fs\) gives covering radius at most
\(fsQ_E/(2\lambda_S)\). The successive orthogonal targets used
there give an \(E\)-basis in the source lattice with lengths at
most \(3fsQ_E/(2\lambda_S)\le 6Q_E(fs)^2/\lambda_S\).
A nonzero integral Hom matrix takes
one basis vector to a nonzero integral target vector. The
Hilbert--Schmidt bound on this evaluation gives the displayed
inequality, even with the harmless factors \(ss'\). Cutting the
first minima at one preserves this lower bound.

The polynomial \(P\) on \((S,\widetilde W_j)\) in the definition of
\(F_i^\natural\) uses the negative \(m\)-row minor with exponent
\(D_\tau+N''+m\) and the positive \(2m\)-row minors with the column
multiplicities \(k_\tau^+(h)\). Here
\(N''=r+9m+1\), \(D_\tau=\Delta'+\sum_h k_\tau^+(h)\), and
\(\Delta'=h_2-\lfloor(t+1)/2\rfloor\).
For each minor the rows and columns are distinct and have the
same sign, including the rows carried into the padding. Thus \(P\)
is nonzero and is homogeneous of degree
\[
 d_P=\sum_\tau\left[m(D_\tau+N''+m)
                       +2m\sum_h k_\tau^+(h)\right].
\]
We have \(D_\tau\le5b\), \(N''\le t\) and \(m,f,t,N_1\) are
bounded by fixed powers of \(x\). The scale inequalities give
\(100(d_P+4\nu)\le b^2\) at the sufficiently large test squares.
Let \(v_P\) be its Fock vector, with the splitting characters
\(\upsilon^m\) and the fixed carrier character, and put
\(C_P(h,u)=\langle v_P,\Omega(h,u)v_P\rangle\).
In particular \(C_P(1,1)=\|v_P\|^2>0\).

Use the element
\(c=N_1/\bar\pi_G^2\in E\). It satisfies
\(c\alpha\,\mathfrak M^2\widehat{\mathcal O}_E
\subset\widehat{\mathcal O}_E\) since \(N_1\alpha\) is integral,
and \(|\tau c|=N_1/G_0\). The real Heisenberg coordinate at \(\tau\)
is scaled by \(\sqrt{2\pi\operatorname{Im}\tau\mathfrak j}\),
where \(\mathfrak j=-(\sqrt{-d})^{-1}\). The Hom minimum gives
\[
 b^6|\tau c|\le
   \sqrt{2\pi\operatorname{Im}\tau\mathfrak j}\,
       \lambda_{\operatorname{Hom}} .
\]
Indeed \(G_0\ge b^{20}\), and
\(6Q_E(ft)^2t^2 N_1/\sqrt{2\pi/\sqrt d}\le b\) at these scales.
The indices of the finite datum below are residue matrices for
\(\mathfrak M^2\). Let \(\psi_T(X)\) be their additive trace
characters, write \(\Theta_T\) for their kernels with polynomial
\(P\), and set
\[
 \Psi=\frac{1}{\#\{T\}}\sum_T
       \overline{\Theta_T(z_S,z\oplus1)}\,\psi_T .
\]
Only the two base points enter these coefficients.

Apply the rational correlation identity
\eqref{eq:shared-theta-rational-correlation} to the two theta
vectors at their respective points. Transport by the common
adelic Weil element moves the rational vectors into the Hom
frame and cancels its scalar phases in the conjugate pair.
The mean over \(T\) kills every term except those
whose \(\alpha^{-1}\)-scaled finite coordinates are integral and
zero modulo \(\mathfrak M^2\). Thus the zero vector contributes
\(C_P(h,u)\). For all other surviving rational \(y\), \(cy\)
is in the moved Hom lattice, and the finite vacuum factor has
absolute value one. The real Heisenberg coordinates \(Y\) of
these \(y\) have norm at least \(L=b^6\). Their pairwise
distances are also at least \(L\), by the same argument on a
difference.

In \(e=fss'\) complex Fock variables let \(A=d_P+e\)
and \(q=2\nu>e\). For a real Weil operator attached to the matrix
\(\sigma\), the translated coefficient at \(Y\ne0\) satisfies
\[
 |\langle v_P,\rho(Y)\omega(\sigma)v_P\rangle|
 \le \|v_P\|^2
       \|\sigma\|^{e+2q}[4(A+q)]^q\|Y\|^{-2q}.
\]
Indeed the vacuum integral bounds the coefficient by
\(\|\sigma\|^e\int |v_P(X)v_P(\sigma X+Y)|\,dX\).
For \(a=(1+q/A)^{1/2}\), homogeneity and the Gaussian give
\[
 |v_P(X)|=a^{d_P}|v_P(X/a)|
             \exp\!\left(-\frac{q\|X\|^2}{2(A+q)}\right).
\]
Use \(\|Y\|^2\le2\|\sigma\|^2
(\|X\|^2+\|\sigma X+Y\|^2)\), which follows from the
triangle inequality and \(\|\sigma\|\ge1\).
Bounding the product of the two dilated functions by half
the sum of their squares costs \(a^{2(d_P+e)}\le \exp(q)\)
in the integral, since \(\sigma\) preserves real volume.
The Gaussian factor is at most
\([4(A+q)\|\sigma\|^2/(\exp(1)\|Y\|^2)]^q\)
by \(t\exp(-t)\le\exp(-1)\).
In the Hom representation \(\|\sigma\|\le\|h\|\|u\|\).

Disjoint balls of radius \(L/2\) show that at most
\((1+2R/L)^{2e}\) of the points have norm at most \(R\).
Integrating this count against \(2qR^{-2q-1}\) for \(R\ge L\)
gives \(\sum\|Y\|^{-2q}\le(5/L)^{2q}\), since
\(2q\ge2e+2\) and \(3^{2e}\,q/(q-e)\le 5^{2q}\).
Consequently at the same two points the entire error is bounded by
\[
 \left|\Theta_{\Psi,P}(z_Sh,(z\oplus1)u)-C_P(h,u)\right|
 \le b^{-20\nu}\|h\|^{6\nu}\|u\|^{6\nu} C_P(1,1).
\]
Here \(e+2q\le 3q\) and
\(100(d_P+2q)/L^2\le b^{-10}\). The finite trigonometric sum
and the summable majorant justify the averaging.

\paragraph{Holomorphic minors and their real integrals.}
\teamanchor{proof.weighted-holomorphic-minor-integrals}%
On the product of the real unitary groups of rank \(s\), order
the positive coordinates first. For an integral weight \(a\)
weakly decreasing within each sign block, define \(m_a\) by
the product over the real places of
\[
 m_{a_\tau}(h_\tau)
   = \det(h_\tau)^{a_{\tau,s}}
      \prod_{i<s}\det\bigl((h_\tau)_{[i],[i]}\bigr)^{
                          a_{\tau,i}-a_{\tau,i+1}},
 \qquad [i]=\{1,\ldots,i\}.
\]
The only possibly negative exponent on a proper minor is at
the sign boundary. That minor is the determinant of the
positive block, which is invertible. The product is analytic
near the group and equals one at the identity. Right
multiplication by an upper triangular matrix multiplies this
formula by its diagonal character of weight \(a\).

Write \(c_\zeta=\operatorname{diag}(\zeta,\ldots,\zeta^s)\) at
each place, and let \(\chi_a\) be the diagonal character of
weight \(a\) over all those places. If \(V\) is holomorphic of
weight \(a\), its local extension satisfies
\(V(hb)=\chi_a(b)V(h)\) for upper triangular \(b\).
Then with probability Haar on the circle,
\begin{equation}\label{eq:weighted-holomorphic-minor-circle}
 \int_{|\zeta|=1}\chi_a(c_\zeta)^{-1} V(c_\zeta h)\,d\zeta
       = V(1)m_a(h).
\end{equation}
First take \(h\) near the identity and factor it in each
complex matrix group as \(h=l b\), with \(l\) lower
unitriangular and \(b\) upper triangular. For
\(|\zeta|=1\) the normalized integrand is
\(\chi_a(b)V(c_\zeta l c_\zeta^{-1})\), using the local
extension of \(V\). Indeed a matrix near the identity is
a real unitary matrix times an upper triangular matrix
by indefinite Gram--Schmidt, so the transformation law
also applies to the extended function there.
The entries below the diagonal in \(c_\zeta l c_\zeta^{-1}\)
have strictly positive powers of \(\zeta\). The extended
expression is holomorphic on a neighborhood of the disk
and its mean is \(\chi_a(b)V(1)=m_a(h)V(1)\).
Both sides are real analytic on the group, using compactness
of the circle for the averaged extension. The real unitary
group is connected by polar decomposition, so the equality
holds everywhere. Left translation by \(c_\zeta\) multiplies
\(m_a\) by \(\chi_a(c_\zeta)\). Haar invariance and the circle
mean give, whenever \(V\overline{m_a}\) is integrable,
\begin{equation}\label{eq:weighted-holomorphic-minor-reproducing}
 \int V(h)\overline{m_a(h)}\,dh
         = V(1)\int |m_a(h)|^2\,dh .
\end{equation}

Take \(2\le s\le t\), \(\nu=n_*=2ft^3\) and \(B=5b\) as
above. Suppose that the weights \(a,a'\) are dominant within
each compact block, have every negative entry at least
\(300\nu\) above every positive entry, and
\(\max|a'_{\tau,i}|\le B\). For any product real Haar, put
\(I_{a'}=\int |m_{a'}(h)|^2\,dh\). Then \(0<I_{a'}<\infty\) and
\begin{equation}\label{eq:weighted-holomorphic-minor-tail}
 \int\|h\|^{6\nu}|m_a(h)|\,dh \le B^{7\nu}I_{a'} .
\end{equation}
Here \(\|h\|\) is the largest of the local operator norms.
To prove the estimate at an indefinite place, write \(p\)
for the positive rank. The singular values of either sign
block are at least one by the unitary relation. For \(i<p\)
the \(i\)-th leading minor is bounded by the product of the
largest \(i\) singular values of the positive block, hence
by \(|\det h_{++}|\). For \(p<i<s\) its modulus is that of
the complementary minor by Jacobi's identity and
\(h^{-1}=Jh^*J\). That negative-block minor is bounded by
\(|\det h_{--}|=|\det h_{++}|\). In the product for \(m_a\)
the exponents thus telescope to \(a_{\tau,1}-a_{\tau,s}\).
The signed gap, and the hyperbolic cosines in the Cartan
decomposition, give
\[
 |m_{a_\tau}(h_\tau)|\le|\det h_{++}|^{-300\nu},
 \qquad |\det h_{++}|\ge\max(1,\|h_\tau\|/2).
\]
At a definite place all the proper exponents are nonnegative,
the minors have modulus at most one, and \(\|h_\tau\|=1\).
These bounds also apply to \(a'\).

Let \(A=10s^3\) and \(D=48sB\). The absolute sum of
successive weight differences of \(a'_\tau\) is at most
\(6B\), by the two block dominances. If
\(\|h_\tau-1\|\le D^{-1}\), the singular values of each
principal block are between \(1-D^{-1}\) and \(1+D^{-1}\).
As \(|\det h_\tau|=1\), the logarithm of
\(|m_{a'_\tau}|\) then has modulus at most \(12sB/D\).
It follows that \(|m_{a'_\tau}|\ge1/2\) on this ball.
Let \(V_{\tau,D}\) be its Haar mass. The
\hyperlink{proof.weighted-bessel-tail-haar}{radial packing bound}
for the identity homomorphism gives
\[
 \int (2/\|h_\tau\|)^A\,dh_\tau
   \le 2^{A+1}(3D)^{2s^2} V_{\tau,D}.
\]
Here \(A/(A-4s^2)\le2\).
Use \(A+6\nu\le300\nu\) at a place of largest norm and \(A\)
at the other places to absorb \(\|h\|^{6\nu}\) at cost
\(2^{6\nu}\). The lower bound
\(I_{a'}\ge\prod_\tau V_{\tau,D}/4^f>0\) now gives a ratio
at most \(2^{6\nu+f(A+3)}(3D)^{2fs^2}\).
Since \(B\ge144t\) for sufficiently large scales,
\(3D\le B^2\), and \(fs^3\le\nu/2\), this is at most
\(2^{13\nu}B^{2\nu}\le B^{7\nu}\).
The same pointwise decay of \(m_{a'}\) proves its square
integrability by the radial packing bound.

\paragraph{The carrier integral in the comparison span.}
\teamanchor{proof.weighted-comparison-carrier-approximation}%
Keep the carrier point \(z_S\) fixed. Put
\(\iota h=h\oplus1\) on the padded space.
For the following three weights the two entries apply
to every positive and every negative coordinate of \(S\), respectively:
\[
 k_1=(-\Delta',6m+1),\qquad
 k_2=(\Delta',D_\tau+r+2m),\qquad
 k_3=(0,D_\tau+N''+2m).
\]
At each place the positive minors of \(P\) use the whole block of
\(2m\) positive columns and the negative minor uses the whole block
of \(m\) negative columns. Linear substitution on the source
therefore multiplies each such minor by the determinant of that
block of the complex-linear part. In the Fock coefficient this
gives
\[
 C_P(u,1)=C_P(1,1)\,m_{k_2}(u)\overline{m_{k_3}(u)} .
\]
Indeed the two powers of the positive and negative block determinants
from the polynomial are \(\sum_h k_\tau^+(h)\) and \(D_\tau+N''+m\).
The vacuum for \(\widetilde W_j\) has \(m\) negative coordinates
and \(r+2m\) positive ones. Including its splitting weight \(m-D_\tau\)
gives the displayed weights, up to adding the same integer in all
entries of both weights. Such a shift cancels in the product
because the determinant of a unitary matrix has absolute value one.

Use one real Haar measure throughout. At rank \(s=3m\le t\)
the weights \(k_1,k_3\) have constant compact blocks and gaps at least
\(300\nu\), by \(\Delta'+6m+1\ge300\nu\) and \(D_\tau\ge\Delta'\).
The column counts give \(\max|k_3|\le B=5b\).
With \(H=B^{7\nu}\) and \(J=\int_{U(S)(\mathbf R)}|m_{k_3}(u)|^2\,du\),
\eqref{eq:weighted-holomorphic-minor-tail} gives
\(\int\|u\|^{6\nu}|m_{k_1}(u)|\,du\le HJ\).

Define a function on the real group of \(W_j\) by
\[
 K_0(h)=\int_{U(S)(\mathbf R)}
          \phi(z_Su) C_P(u,\iota h)m_{k_1}(u)\,du .
\]
The coefficient has modulus at most \(C_P(1,1)\) by unitarity,
so \(K_0\) is bounded. Its value at one is
\[
 K_0(1)=\phi(z_S)C_P(1,1)J\ne0 .
\]
In fact \((0,3m)+k_1+k_2=k_3\) since \(N''=r+9m+1\). Hence
\(\phi(z_S\,\cdot)m_{k_1}m_{k_2}\) is holomorphic of weight
\(k_3\). Apply \eqref{eq:weighted-holomorphic-minor-reproducing}
to this product. Integrability follows from the coefficient
bound and the preceding integral estimate.

For the chosen \(z\) of the sparse-kernel estimate put
\[
 K_z(h)=\int_{U(S)(\mathbf R)}
   \phi(z_Su)\,
   \Theta_{\Psi,P}\bigl(z_Su,(z\oplus1)\iota h\bigr)
     m_{k_1}(u)\,du .
\]
On \(S\) use the additional definite space
\(W^\flat=I_{6m+1}\), whose rank exceeds \(2\dim S\), with characters
\(\upsilon^m,1\). Fix an inclusion \(e\) of the \(3m\) source
coordinates and take the finite indicator \(\delta_e\) of its
matrix modulo \(\mathfrak M^2\). At infinity use
\(Q_0=\prod_\tau\det X_{\tau,e(+),+}^{\,\Delta'}\).
This vector is nonzero and holomorphic of weight \(k_1\):
it is independent of the negative letters and transforms in the
positive columns by the indicated determinant power, with the
negative vacuum weight \(6m+1\). Fix the actual class representative
\(p\) of \(W^\flat\) and its invertible short basis \(Y_p\).
Write the rows of each real target translate of \(Q_0\) as
linear combinations of those of \(\tau Y_p\). Multilinearity
expands the translate in the prescribed determinant products \(Q_{p,R}\).

For a rapid function \(v\) on \([U(S)]\) of principal level
\(\mathfrak M^2\) write
\[
 \ell_{p,R}(v)=\int_{[U(S)]}v(x)
          \Theta_{\delta_e,Q_{p,R}}(x,p)\,dx .
\]
The flat target is definite. Its finite class representatives
and their real translates exhaust the quotient at this level,
which fixes \(\delta_e\). The polynomial expansion therefore
makes the \((\delta_e,Q_0)\)-lift vanish everywhere if every
\(\ell_{p,R}(v)\) vanishes.

For this zero lift apply the
\hyperlink{proof.weighted-sharp-real-convolution}{real convolution
identity} with \(s=3m,\ M=6m+1\) and the inclusion modulo
\(\mathfrak M^2\). The polynomial \(Q_0\) has holomorphic
weight \(k_1\). The circle projection and Hermitian symmetry
identify its real coefficient with \(\|v_{Q_0}\|^2m_{k_1}\)
by evaluation at one. It is integrable by the bound above.
Evaluating the vanishing convolution at \(z_S\) gives
\(\int v(z_Su)m_{k_1}(u)\,du=0\). Linear algebra on
the image of \(v\mapsto(\ell_{p,R}(v))\) now writes this latter
functional as \(\sum_{p,R}a_{p,R}\ell_{p,R}\), with coefficients
independent of \(v\).

Apply this identity to
\(v(x)=\phi(x)\Theta_{\Psi,P}(x,(z\oplus1)\iota h)\).
Its level is \(\mathfrak M^2\): the second splitting character
has trivial tame part and the finite datum factors through that
quotient. It is rapid because \(\phi\) is rapid and the theta
kernel has at most polynomial growth. The product under
\(\ell_{p,R}\) is the kernel on
\(\widetilde W_j\perp W^\flat\), with polynomial
\(P(X_1)Q_{p,R}(X_2)\) and finite function
\(\Psi(X_1)\delta_e(X_2)\). The primitive additive trace
pairing modulo \(\mathfrak M^2\) gives a finite Fourier expansion
of this function, say with coefficients \(b_T\), over exactly
the residue matrices in the definition of \(F_i^\natural\).
Absolute convergence permits termwise integration against the
same \(\phi\). Thus
\[
 K_z(h)=\sum_{p,R,T} a_{p,R}b_T
                  F_{(T,p,R)}^\natural(z(h,1))
          \qquad\text{for every real }h .
\]
The \(a_{p,R}\) are fixed, while \(b_T\) may vary through \(\Psi\).
The sparse-kernel estimate, \(\|\iota h\|=\|h\|\), and
\(|\phi|\le2|\phi(z_S)|\) give
\[
 |K_z(h)-K_0(h)|\le\epsilon_0\|h\|^{6\nu},\qquad
 \epsilon_0=2Hb^{-20\nu}|K_0(1)|.
\]
Indeed \( (4H+1)\epsilon_0/|K_0(1)|
  \le 10(5^{14}/b^6)^\nu<1\).

On \(W_j\) apply the same reproducing statement with the definite
small block of rank \(s_\circ=t-9m-1>2r\), the given inclusion
datum modulo \(\mathfrak M^2\), and the negative-letter
highest vector of weight \(w\). The positive columns have
weight \(j-m/2\). On a negative column the vacuum adds
\(s_\circ\) to this shift and the polynomial adds the
number of its negative-diagram minors containing the column.
The multiplicities are nonnegative and give a decreasing
weight in the negative column order. For \(j<m\) the
height-\((m-j)\) minors contain every negative column.
Their multiplicity is the centered gap from the nearest
negative entry \(-h_2\) to \((1-t)/2\) in the inserted
string, minus one, namely \(\Delta'=h_2-(t+1)/2\).
By the scale bounds, \(\Delta'\ge300n_*\): indeed
\(f=O(x^{11}\log x)\), \(t=O(x^5)\), and \(h_2\ge x^{40}\).
Thus \eqref{eq:weighted-holomorphic-minor-tail} applies to
\(w,k\) and in particular gives integrability of \(m_w\).
The translates of the highest vector at a small class are
in the span of the negative Weyl basis there, by equivariance of
the letter substitution. A table supported at this class
with the conjugate of any such coordinate as its entry
produces the corresponding functional. To identify the type
of the approximants on \(W_j\), apply the third large-block
matching identity at twist \(1\), with the factorization
\(I_{3m}s_i=s_i\) of the prescribed member matrix. It writes
\(F_i^\natural\) as \(\kappa_1\) times a finite class sum
of kernels from \(W_j\) to the positive definite large block.
In these kernels the polynomial uses the positive letters of the
untwisted diagram. Its highest vector is holomorphic, and
substitution by all definite target translates spans its Weyl
module. The sum of its staircase weight and the negative-letter
weight \(w\) is \(k\), coordinate by coordinate. Thus each
\(F_i^\natural\) is holomorphic of weight \(k-w\). The finite
data have level \(\mathfrak M^2\) with trivial tame part off
that modulus. The kernels have moderate growth, so their products
with the rapid \(F\) give \(FF_i^\natural\) rapid at the table
level. These conclusions follow by multiplying by \(\kappa_1\),
before its nonvanishing is established.

\paragraph{Detection at the large-block products.}
\teamanchor{proof.weighted-comparison-detection-reduction}%
The
\hyperlink{proof.weighted-comparison-carrier-approximation}{carrier approximation}
gives functions \(K_g\) in the span of the prescribed
\(h\mapsto F_i^\natural(g(h,1))\), on the first-minimum
locus, with
\[
 |K_g(h)-K_0(h)|\le \epsilon_0\|h\|^{6n_*},
 \qquad |K_0(1)|>(4B^{7n_*}+1)\epsilon_0 .
\]
The function \(K_0\) is bounded and independent of \(g\).
Let \(k\) be the holomorphic lowest weight of \(U=\bar F\)
and \(w\) the weight of the small kernel. By the untwisted
third exchange in the preceding argument, each \(K_g\)
is holomorphic of weight \(k-w\). If all the table periods
vanish, the preceding small-block reproducing calculation
gives
\[
 \int_{U(W_j)(\mathbf R)}
     F(g(h,1))K_g(h)m_w(h)\,dh=0 .
\]
Here \(m_w\) is the holomorphic principal-minor function
normalized to equal \(1\) at the identity.

Suppose \(F\ne0\) and choose \(g_0\) with
\(|U(g_0)|>\tfrac12\sup|U|\).
By the \hyperlink{proof.weighted-comparison-peak}{first-minimum bound},
\(g_0\) lies on the required locus. The ordered circle of
\eqref{eq:weighted-holomorphic-minor-circle} preserves the
real lattice norm, so put \(K_\alpha=K_{g_0c_\alpha}\)
there. That identity gives circle mean \(U(g_0)m_k(h)\) for
\(U(g_0c_\alpha(h,1))/\chi_k(c_\alpha)\).
The established weight bounds at rank \(s=r\le t\) allow
\eqref{eq:weighted-holomorphic-minor-tail} with \(a=w,\ a'=k\)
to give
\[
 \int_{U(W_j)(\mathbf R)} \|h\|^{6n_*}|m_w(h)|\,dh
          \le B^{7n_*} I_k ,\qquad
 I_k=\int_{U(W_j)(\mathbf R)}|m_k(h)|^2\,dh>0 .
\]
with the real Haar measure of the reproducing identity.
In the vanishing identity at \(g_0c_\alpha\) replace
\(K_\alpha\) by \(K_{g_0}\). Its integral changes by at
most \(4|U(g_0)|\epsilon_0 B^{7n_*}I_k\), since each
approximation differs from \(K_0\) by at most
\(\epsilon_0\|h\|^{6n_*}\). The integrand with \(K_{g_0}\) is
continuous in \(\alpha\) and has an integrable majorant, so
average the rotated translates against this fixed function.
Apply \eqref{eq:weighted-holomorphic-minor-reproducing}
to \(K_{g_0}m_w\) of weight \(k\) to obtain
\(\overline{U(g_0)}K_{g_0}(1)I_k\) for that average.
Thus \(|K_{g_0}(1)|\le4\epsilon_0 B^{7n_*}\) and
\(|K_0(1)|\le(4B^{7n_*}+1)\epsilon_0\), a contradiction.
The table periods therefore detect every good form on this
fixed untwisted span.

\subsection{The common adjoint and the marked periods}
\paragraph{The common adjoint and the finite tests.}
\teamanchor{proof.weighted-comparison-adjoint}%
Each term of the glued indicator identity gives a product of
the two block kernels at \(g\widetilde Y\), with the prescribed
Fock polynomials from the Cartan tensor on the disjoint blocks
and the fixed Weil factor \(\omega_i\ne0\). The representatives
\(\widetilde Y\) fix the good source forms, being principal
modulo \(\mathfrak M\) at the chosen places and trivial at the
twist places. Changing \(g\) to \(g\widetilde Y\) in the Petersson
pairing makes all terms equal, with multiplicity
\(\#\{Y:Y\equiv I_r\bmod\mathfrak M\}\).

\teamanchor{proof.period-row-models}%
The \hyperlink{proof.definite-class-mass}{definite class formula}
converts the quotient integral at \(J\) to the class sum by
the index \([K_0:J]\). The real compact measure is probability,
and the level character enters the stabilizer action on
the coefficient value.
The cuspidal convergence of the block periods permits the finite
sums to be taken outside the integral.

Write \(F_i^\natural\) for the fixed large-block functions and
\(\mathcal T_i(\xi)\) for the small-block theta linear in the
\(i\)-th table row. The matched large-block identity gives
\(F_i^\natural=\kappa_\psi\) times the large-block sum before its
normalization, with
\(\lvert\kappa_\psi\rvert^2=C/\Gamma_j(\psi)\) for a common \(C\).
The unfolding just described gives, with the second entry linear,
\[
 \overline{\kappa_\psi}\langle F,u_\psi^*G_\psi\xi\rangle
   = C_j\sum_i\overline{\omega_i}
         \int_{[U(W_j)]}\overline{F F_i^\natural}\,
                                      \mathcal T_i(\xi) ,
\]
where \(C_j\ne0\) contains \(g^{L_j}\), the conjugated stage
multiplier and the congruence multiplicity. The right-hand side
is independent of \(\psi\). If \(\kappa_\psi=0\), the matched
identity gives \(F_i^\natural=0\) for every \(i\). Detection by
the products \(F_i^\natural\mathcal T_i\) would then give \(U_j=0\),
contradicting \(\dim U_j=R>0\).
Similarly, if \(F\) is orthogonal to \(u_1^*G_1\) of all tables,
take a table supported on one \(i\). Its right-hand period
vanishes for every small-block table. Detection gives \(F=0\).
Thus the common map \(A=u_1^*G_1\) is onto, and the scalar is
\(\gamma_\psi=\overline{\kappa_1/\kappa_\psi}\). It satisfies
\(\lvert\gamma_\psi\rvert^2=\Gamma_j(\psi)/\Gamma_j(1)\).

\paragraph{Two applications of the marked period.}
\teamanchor{proof.weighted-marked-period-reduction}%
At each eligible split place \(w\) off the level, let
\(H_w(\xi_w)\) be the Hecke operator at the genuine root from
the rectangular vacuum calculation. The comparison forms will
be tested on the subspace
\begin{equation}\label{eq:weighted-large-false-space}
  \operatorname{im}e_0\cap\ker H_w(\xi_w)\cap L_\psi^\perp .
\end{equation}
Here \(e_0\) is the good tuple idempotent in the target action.
In the rank-one space use the trivial tuple idempotent
\(e_{\rm triv}\) and the descent \(\Theta\) to \(U(1)\).
The point forms will initially be tested on the subspace
\begin{equation}\label{eq:weighted-line-false-space}
  \operatorname{im}e_{\rm triv}\cap\ker H_w(\xi_w)\cap\ker\Theta .
\end{equation}
In either case we call a form tested when it is orthogonal in the
class-sum pairing to the indicated subspace at every eligible \(w\).

The marked period for the comparison form integrates over
the small block of rank \(t-9m-1\), with the block of rank
\(r+9m+1\) held fixed. For \(Y\) in
\eqref{eq:weighted-large-false-space}, the theta descent is good
by equivariance at the chosen places. Adjunction then makes
the descent zero. The reflection sums at these places kill
\(Y\) because their normalized sums project onto the determinant
character of the rank-one quotient of the hyperplane stabilizer.
In the \hyperlink{proof.green-unipotent-criterion}{finite Mackey
calculation for the squarefree Green label}, a contributing
summand must put a rank-one inducing block with this character in
that quotient. The good-label condition excludes its linear factor
for \(\omega^j\) on the marked block. At a new twist place
the character is nontrivial by definition of the conductor.

For the rank-one point test, keep the first three blocks
fixed and expand the flat lift on the last block into its
rank-one source classes. For each such class the last-block
sum is a marked period of the same form.
For \(Y\) in \eqref{eq:weighted-line-false-space} the label at
each chosen place is trivial and its descent is zero.
The reflection sum on \({\rm GL}_1(k_v)\) is the sum of
\(\omega_v^{-j}\) over \(k_v^\times\) and vanishes on this
summand. At twist places the rank-one character has the
nontrivial tame part of \(\psi\). At chosen places the last
block uses the level fixing \(J_1\). The rank gaps and the
stabilizers of both tests are checked in the
\hyperlink{proof.weighted-marked-descent-extraction}{period extraction}.

Both applications use the same marked-period implication.
Suppose that \(Y\) has zero normalized marked descent, the
chosen-place reflection sums vanish on \(Y\), and the tame
character is nontrivial at every new twist place. Assume the
off-level split Hecke equation at
\((a_{\mathrm{Frob},r}(w)q_w^{n-r-1})^{-1}\), with
\(a_{\mathrm{Frob},r}(w)\) the rank-\(r\) Frobenius value of
the source splitting character. The datum is vacuum off the
chosen and new twist pairs. When the fixed block of rank \(b\)
satisfies \(2r+2b+3<n\), the equivariant period over its definite
complement vanishes on the observed residue frames. The proof
uses the normalized Weil actions on these data and the mixed
zero-term formula in the
\hyperlink{proof.weighted-seesaw-zero-term}{seesaw calculation}.

\paragraph{From the marked section to the allowed descent data.}
\teamanchor{proof.weighted-marked-descent-bottom}%
Write \(A=\mathscr M\cup Q\) for the chosen and new twist places,
all split in the CM field \(E\), with \(A\cap\overline A=\varnothing\).
Let \(F=E^+\), \(V=I_n\), and let the lower space \(W\)
have rank \(r\). Use the marked column frame \(I_{\rm mk}=\binom{I_r}{0}\)
in each indicated ordering of the rows. Write
\(Z_v=\binom{Z_{0,v}}{Z_{1,v}}\) in these coordinates. Let
\(\chi_v\) be the residue character of the actual auxiliary pair.
The marked finite function, with vacuum at the other finite pairs, is
\[
 \Psi_0(Z)=
 \prod_{v\in A}1_{M_{n,r}(\mathcal O_v)}(Z_v)
 \prod_{v\in\mathscr M}1_{\overline Z_v=I_{\rm mk}}\,
 \prod_{v\in Q}\chi_v(\det\overline Z_{0,v}),
\]
where the residue character is extended by zero at zero. The level
\(K_A\) fixes the marked columns modulo \(\mathscr M\) and is block
lower triangular modulo \(Q\). Its character on the form is
\(\lambda(k)=\prod_{v\in Q}\chi_v(\det\overline k_{00,v})^{-1}\).
Throughout the descent the vacuum condition imposes the vacuum
outside \(A\cup\overline A\). The Schr\"odinger coordinates at
\(v\in A\) are \(M_{n,r}(E_v)\); the unitary relation determines
the other place of the pair.

Let \(y\) be the algebraic form whose marked descent vanishes,
with real Weyl type \(\rho\) on \(L\).
For a linear functional \(u\) on \(L\), use the conjugate
scalar coefficient \(Y_u(h)=
\overline{u(\rho(h_\infty^{-1})y(h_f))}\).
For a real Schwartz vector \(P\) and \(g\in
U(W)(\mathbb A_F)\), write \(D(\Phi,y)\) for the descent of \(Y_u\)
at \(g\) with section \(P\otimes\Phi\otimes{\rm vac}\) and splitting
characters \((a,1)\). This pairing is linear in \(\Phi\) and
conjugate-linear in \(y\). The defining marked class sum agrees with
the conjugate of the adelic descent on the highest harmonic and
highest coefficient, multiplied by
\(\dim L\,[K_0:K_A]\). Here \(L\) is the actual archimedean Weyl type
on \(V\), with the highest vector of unit Gram norm. On each class
Schur orthogonality contracts the two \(L\)-coordinates with scalar
\(1/\dim L\) for compact Haar probability. The simultaneous finite
actions have reciprocal phases, so the
\hyperlink{proof.definite-class-mass}{class formula} supplies
the other factor \([K_0:K_A]^{-1}\) relative to the class sum.
The second splitting character contributes
a unitary factor at \(\det g\), so the highest harmonic gives zero
at every \(g\) in the \((a,1)\) model.

Keep the marked finite section and let the real vector and
coefficient vary. Identify a coefficient by the Gram form with
\(u=u_\zeta\),
\(u_\zeta(v)=\langle\zeta,v\rangle_L\), linear in \(v\).
Then \(\zeta\mapsto Y_{u_\zeta}\) is linear. For the compact
action \(R(k)\) it takes \(\rho(k)\zeta\) to
\(R(k)Y_{u_\zeta}\), since the coefficient at \(hk\) reads
\(\rho(k)^{-1}\rho(h_\infty^{-1})y(h_f)\).
The bilinear integral is invariant under simultaneous right
actions of \(U(V)(F_\infty)\) on the oscillator and this
coefficient. In the polynomial oscillator it therefore factors
through contraction of \(L\) with \(L^\vee\).
At each real place \(U(V)\) is compact and its commuting
Lie algebra in the dual pair is the complexified Lie algebra
of \(U(W)\). Howe's irreducibility of the compact isotypic
summand for the joint action gives irreducibility of the
\(L^\vee\) multiplicity space for the \(W\)-side action
\cite[p.~542, (3.9)(a),(d)]{p2flip-howe-real}.
Write \(J\) for the tensor product of these multiplicity spaces.
In the marked polynomial the positive minors substitute the
transpose of the \(U(n)\)-matrix and the negative minors its
inverse. The first splitting character is \(a=\upsilon^{r_-}\)
with \(r_-\) the number of negative columns of \(W\).
The negative-column diagram contributes determinant exponent
\(-\sum_{i=1}^{n-1}c^-_{\tau,i}\) at \(\tau\), where
\(c^-_{\tau,i}\) counts the negative columns of height \(i\).
These are the determinant powers of \(L\), and the substitutions make
\(\bar\zeta\mapsto P_{\bar\zeta}\) an intertwiner from \(L^\vee\).
It is nonzero on the paired highest line, which is the product of
the staircase minors. The compact contraction of this polynomial
with \(\zeta\) at the paired highest vector gives a nonzero
vector, which generates \(J\) by irreducibility.
Moving each real \(W\)-action to the evaluation point \(g\), and
then differentiating, gives zero on the generated polynomial
module. The polynomial Fock vectors
correspond to finite Hermite sums, dense in real Schwartz space.
Continuity of the integral on this space follows from the theta
lattice sum over the compact quotient of \(U(V)\). Thus
\(D(\Psi_0,y)=0\) for all \(P,u,g\).

For any \(B=(B_v)_{v\in A}\) with \(B_v\in{\rm GL}_r(E_v)\), embed \(B\)
as an element of \(U(W)(\mathbb A_{F,f})\) on those split pairs.
The source Schr\"odinger action on the marked datum replaces
\(\Psi_0(Z)\) by \(\Psi_0(ZB)\) times a nonzero scalar.
This follows from change of variables \(Z\mapsto ZB\) in the
Schr\"odinger model. The scalar consists of the splitting
character and \(\prod_v|\det B_v|_v^{n/2}\).
Right translation of \(g\) by this element then gives
\(D(\Psi_0(\,\cdot\,B),y)=0\).
For the integral target elements \(k\) at \(A\) the same model
acts as \(\Phi(Z)\mapsto\Phi(k^{-1}Z)\) since \(a\) is an
unramified splitting power at these places. Haar invariance on
\([U(V)]\) gives
\begin{equation}
\label{eq:weighted-marked-finite-covariance}
 D(\Phi(k^{-1}\,\cdot),R(k)y)=D(\Phi,y).
\end{equation}
Thus the \(K_A\) character projection for the action
\(\overline{\lambda(k)}\Phi(k^{-1}Z)\) preserves \(D(\Phi,y)\).
Use compact Haar probability, equivalently the normalized
average on a finite quotient through which the action factors on
the given function.

Fix a centre \(Z\) and a product of small matrix boxes \(C\) about
it. Suppose first that all \(Z_{0,v}\) are invertible and the
ratios \(Z_{1,v}Z_{0,v}^{-1}\) are integral, in the maximal
ideal at the chosen places. With \(B_v=Z_{0,v}^{-1}\),
the function \(\Psi_0(\,\cdot\,B)\) is nonzero at \(Z\).
Its support is a single \(K_A\)-orbit. After multiplying the
argument by \(B\) on the right, a point of the support is
\(\binom{X_0}{X_1}\) with \(X_0\in{\rm GL}_r(\mathcal O_v)\).
The integral completion
\(\begin{pmatrix}X_0&0\\X_1&I\end{pmatrix}\) takes \(I_{\rm mk}\)
to this point, fixes the marked columns modulo the chosen
place, and is block lower triangular modulo a twist place.
The orbit is compact and open in the product of matrix spaces.
The marked function transforms on it by
\(\Psi_0(kZB)=\overline{\lambda(k)}\Psi_0(ZB)\).
Take \(C\) contained in this orbit. The character projection of
\(1_C\) is supported there and has the same transformation rule.
Transitivity makes it a scalar multiple of \(\Psi_0(\,\cdot\,B)\).
Thus \(D(1_C,y)=0\).

If the ratio condition fails at \(v\), there is an integral row
\(\ell=(\ell_0,\ell_1)\) with
\[
 \ell Z_v=0,\qquad \overline\ell_0\ne0,\qquad
 \overline\ell_1=0\quad(v\in Q).
\]
For singular \(Z_{0,v}\), scale a nonzero left null row of that
block to have integral entries and a unit entry, and append
zeros. Otherwise take a row \(a\) of \(Z_{1,v}Z_{0,v}^{-1}\)
with an entry of maximal modulus at least one at a chosen place
or greater than one at a twist place. Append the negative of the
corresponding coordinate row in the lower block and divide
by the entry of maximal modulus. This gives the three asserted
properties.

For every \(s=1+t\overline\ell_0\in{\rm GL}_r(k_v)\), lift the column
\(t\) integrally and put \(k_t=1+I_{\rm mk}\widetilde t\,\ell\).
The determinant of \(k_t\) is a unit because its residue is
\(\det s=1+\overline\ell_0t\). It fixes \(Z_v\) and preserves the
boxes \(Z_v+\varpi_v^dM_{n,r}(\mathcal O_v)\). At a chosen place
\(k_t\) differs from
the lift of \(\operatorname{diag}(s,1)\) by a level element of
character one. Writing \(\pi_v(s)\) for the chosen action
twisted by \(\chi_v(\det s)\), we get
\(R(k_t)y=\chi_v(\det s)^{-1}\pi_v(s)y\).
Equation~\eqref{eq:weighted-marked-finite-covariance} makes each
term of the weighted reflection sum
pair with \(1_C\) to \(D(1_C,y)\). The sum kills \(y\), so its
nonzero number of terms times \(D(1_C,y)\) is zero.
At a twist place \(\overline\ell_1=0\), so \(k_t\) belongs to
the level and acts by \(\chi_v(\det s)^{-1}\).
The map \(t\mapsto 1+\overline\ell_0t\) takes all nonzero
residue values among these \(s\), and the character is nontrivial.
Equation~\eqref{eq:weighted-marked-finite-covariance}
again gives \(D(1_C,y)=0\).
Every locally constant compactly supported function at \(A\)
is a finite linear combination of such indicators. In the good
case one can shrink boxes inside the orbit, using compactness of
the support and disjoint refinement of the finitely many boxes.
This proves vanishing on all allowed descents to \(W\).

\paragraph{Integral frames and adapted compact subgroups.}
The \hyperlink{proof.standard-self-dual-hermitian-lattice}{unimodular
lattice calculation} gives the standard lattice at each finite place
in a split or unramified local algebra of \(E/F\).

For an isotropic line, take a primitive generator of its intersection
with the self-dual lattice, choosing one generator in each factor at a
split place. This generator and the corresponding generator on the
adapted line are primitive one-column frames of Gram zero. Their
\hyperlink{proof.primitive-hermitian-frame-orbit}{integral unitary orbit}
gives transitivity of the lattice stabilizer on the isotropic lines.
At infinity the positive and negative parts of an
isotropic vector have the same norm, so the product of the two
definite unitary groups is transitive on the isotropic lines.
Factoring the stabilizer of the line into its Levi and unipotent
radical gives the adapted Iwasawa decomposition used below.

\paragraph{Bounded descents up the hyperbolic tower.}
\teamanchor{proof.weighted-marked-descent-bounded}%
Let \(W_j=W\oplus\mathbb H^j\), \(a_j=a\upsilon^j\).
Suppose the allowed descents to \(W_{j-1}\) vanish. For a
fixed allowed section \(\phi\) on \(\operatorname{Hom}(W_j,V)\),
write
\[
  F_j(g)=\int_{[U(V)]}
   \Theta_{W_j,V}(\phi;g,h)\,Y_u(h)\,dh .
\]
Use the given quotient measures on definite groups and Haar
probability for additive means on compact adelic quotients.

Use the adapted Witt splitting of the last plane. Let \(k\) be
its designated isotropic vector and \(J_j\) the form on \(W_j\).
The isotropic space of maps
\(Z=\{d\,k^*J_j:d\in V\}\subset\operatorname{Hom}(W_j,V)\)
acts by modulation of the mixed variable. Its mean on theta,
\(\Theta_0=\int_{[Z]}\Theta\circ\rho(z)\,dz\), selects the mixed
slice at zero by additive Fourier orthogonality. This is the
normalized zero term of the lower-chain calculation, with the
same Haar and vacuum scales. For each \(g\), decompose \(g=u m k_c\)
relative to the last-plane parabolic, with \(k_c\) in the
adapted maximal compact. The zero slice of \(\omega(g,h)\phi\)
is, up to the nonzero scalar of the plane Levi \(m_1\),
the lower Weil action on the zero slice of
\(\omega(k_c,1)\phi\). The unipotent part acts trivially on
the zero slice. For the Levi, the action \(X\mapsto hXg^{-1}\)
on the isotropic map block has determinant
\(\det(h)\,\overline{\det(m_1)}^{\,n}\).
The normalized zero-term law multiplies by
\(\upsilon\) of this determinant to power \(-1\) and its
absolute norm to power \(1/2\). The \(h\)-factor changes \(a_j\)
to \(a_{j-1}\) since \(\det h\) has norm one. The scalar of
\(m_1\) is \(\upsilon(\det m_1)^n|\det m_1|_E^{n/2}\)
for second character \(1\). In the adapted finite bases the
vacuum is a product over the retained space and the split
plane. Compact action off \(A\cup\overline A\) preserves the
vacuum line, and the zero slice of the split vacuum is a
nonzero multiple of the retained vacuum. Hence the lower
section is allowed. The inductive vanishing says that
\(\Theta_0\) has zero integral against \(Y_u\) at every \(g\).

Apply the \hyperlink{proof.weighted-theta-height}{theta growth and
difference estimates}, writing \(H(g)=\max(1,\lambda_1(L_g)^{-1})\).
The definite variable \(h\) has height one and admits a moved
integral \(E\)-basis \(d_1,\ldots,d_n\) of uniformly bounded
lengths by the bounded-basis calculation. For \(H(g)>2\) a
shortest vector is isotropic. The
\hyperlink{proof.weighted-grid-plane-geometry}{rational Witt extension}
allows us to take it to be \(k\), since the original descent is
rationally invariant. The maps \(d_i k^*J_j\) are an \(E\)-basis
of \(Z\), integral in the moved finite frames and of length
\(O(H(g)^{-1})\) at infinity. The additive representatives in
that basis fix the finite factor of \(\phi\) and give shift
lengths \(O(H(g)^{-1})\). For sufficiently large \(H(g)\) the
difference estimate with \(l\ge B\) bounds
\((\Theta-\Theta_0)(\omega(g,h)\phi)\) uniformly in \(g,h\).
For bounded \(H(g)\) the growth estimate for \(\Theta\) suffices.
The integral of \(\Theta_0\) vanishes by the lower descent,
and \(Y_u\) is bounded on a quotient of finite measure.
This proves boundedness of \(F_j\).

\paragraph{The Hecke equation in the tower.}
\teamanchor{proof.weighted-marked-descent-hecke}%
Use the original split place \(w\) off \(A\cup\overline A\)
and let \(q=q_w\). Set \(m=r+2j\), \(e=n-m\) and use
the conjugate root
\[
 X=\overline{(a_{\mathrm{Frob},r}(w)q^{n-r-1})^{-1}},
 \qquad |X|=q^{1-n+r/2}
\]
on the conjugate scalar coefficient. The coefficient map is
conjugate-linear and commutes with the finite right actions,
so \(H_w(X)Y_u=0\). The datum is the vacuum at this pair of
places, and both relevant splitting characters are unramified.
Use the Hecke polynomial with the \(K_w\)-double-coset
coefficient \((-X)^i q^{i(i-1)/2}\), Haar measure giving
\(K_w\) mass one. Put
\[
 \alpha=a_{j,{\rm Frob},m}(\overline w),\qquad
 \beta=1_{{\rm Frob},n}(\overline w),\qquad
 X'=q^e\alpha X/\beta .
\]
The character defining \(a_{j,{\rm Frob},m}(v)\) is
\(z\mapsto a_j(z/\bar z)\upsilon_E(z)^{-m}\), evaluated at
the uniformizer and multiplied by \(q_v^{m/2}\).
Thus \(\beta=q^{n/2}\upsilon_E(\varpi_{\overline w})^{-n}\),
using the trivial norm-one character in rank \(n\).

In the bilinear descent integral, moving the whole double coset
through the integral inverts the translating elements and preserves
measure by unimodularity. Inverse conjugate transpose identifies the
reversed double coset with the positive coset at \(\bar w\), again
with compact mass one. In the \hyperlink{proof.weighted-local-hecke-vacuum}{rectangular
vacuum calculation}, use matrix size \(n\)-by-\(m\) at
\(\bar w\). Its target substitutions act on \(Z^{\mathsf t}\)
with scalar \(\alpha\), and its source substitutions act on
\(Z\) with scalar \(\beta\). These are the determinant
characters just specified times \(q^{m/2}\) and \(q^{n/2}\),
respectively. The degree-\(i\) scalars are their \(i\)-th powers.
The vacuum identity splits off the first \(e=n-m\) factors
and changes the argument to \(X'=q^e\alpha X/\beta\).
The inverse transpose relation sends the resulting source
substitutions to the positive double cosets at \(w\) acting on
\(F_j\). This gives
\[
 0=\left(\prod_{i<e}(1-q^i\alpha X)\right)H_w(X')F_j .
\]
The spherical property follows from the compact action on the
vacuum at \(w\). The transfer is unchanged for arbitrary data
at other places.

At this stage \(1\le j\le b_{\rm fix}\) and \(n>2r+2b_{\rm fix}+3\).
We have \(e+m/2=n-r/2-j\le n-r/2-1\) and
\[
  m+1+e/2=(n+r+2j)/2+1\le n-r/2-1 .
\]
Thus \(q^e|\alpha X|=q^{1-j}\le1\), so every factor in the
product is nonzero. Also
\(q^{m+1}|X'|=q^{(2r+2j+4-n)/2}\le1\).
For a bounded spherical function \(f\) on rank \(m\), the
nonconstant terms of \(H_w(X')\) have total absolute
coefficient at most
\[
  \prod_{i<m}(1+q^i|X'|)-1
       \le \exp\!\left(|X'|\sum_{i<m}q^i\right)-1<1 .
\]
Here \(\sum_{i<m}q^i\le q^m\), so the exponent is at most
\(1/q\le1/2\). The coefficient of degree zero is the
identity. Taking sup norms in \(H_w(X')f=0\) forces \(f=0\).
It applies to \(F_j\) by the preceding estimate.
Induction gives vanishing for all allowed data on
\(W\oplus\mathbb H^{b_{\rm fix}}\) with character
\(a\upsilon^{b_{\rm fix}}\).

\paragraph{Extraction of the complementary period.}
\teamanchor{proof.weighted-marked-descent-extraction}%
Write \(V=V_1\oplus V_2\) in the actual block ordering, with
\(V_1=I_b\), \(b=b_{\rm fix}\), and \(H=U(V_2)\).
Let \(f\) be continuous on \([U(V)]\), right invariant under
the integral compact \(K_{\rm off}\) supported off
\(A\cup\overline A\), with every allowed descent to
\(\mathbb H^b\) zero for the character \(\upsilon^b\).
For the standard frame \(x_0=\binom{I_b}{0}\) and an arbitrary
\(h_1\in U(V_1)(\mathbb A_F)\), put
\(X(h)=h^{-1}x_0h_1\).
In the split mixed model the central element with upper-right
block \(B-B^*\) multiplies the summand for a rational frame
\(x\) by \(\psi_E(-\jmath\,\operatorname{tr}(x^*xB))\).
This follows by substituting \(-2\jmath B\) in the radical
action, whose scalar at the mixed variable \(x\) is
\(\psi_E(\tfrac12\operatorname{tr}(z x^*x))\).
The Fourier coefficient of the descent at
\(\jmath I_b\) is the mean with the multiplier
\(\psi_E(\jmath\,\operatorname{tr}B)\) on
\(M_b(\mathbb A_E)/M_b(E)\), with probability Haar.
Additive orthogonality selects exactly the frames of Gram
matrix \(I_b\). The
\hyperlink{proof.weighted-grid-plane-geometry}{rational Witt extension}
makes these frames a single orbit with stabilizer \(H(F)\). Unfolding
gives integration over \(H(F)\backslash U(V)(\mathbb A_F)\)
with its quotient measure. At a fixed source Levi element, a
compact set of representatives of \([U(V)]\) gives finitely many
finite supports and uniformly bounded real Schwartz seminorms.
The rational sums converge absolutely and uniformly, justifying
Fourier integration and unfolding term by term.

Let \(\kappa\) be the scaling idele of the Weil model.
Its finite component is \(\alpha_f\). At \(\tau\) its real
component is \((2\pi\operatorname{Im}\tau(\jmath))^{-1/2}\).
Put \(\Delta=\jmath\kappa\bar\kappa\). In the split mixed model
use the finite vacuum and choose the real Schwartz vector
to be \(\exp(-\sum_{\tau,i,j}|X_{ij,\tau}|^2)\) in the variable
\(x=\kappa X\). At the finite places the two isotropic half
lattices in these coordinates are dual under
\((B,X)\mapsto\psi_E(\Delta_f\operatorname{tr}(B^{\mathsf t}X))\).
Indeed \(\Delta_f=\jmath\alpha_f\bar\alpha_f\) has the
inverse-different valuations. The normalized vacuum is fixed
by Heisenberg shifts in each of these half lattices. To check
the phase here, its finite matrix coefficient on the integral
phase-space lattice is the unit phase
\(\psi_f((c_0\jmath/2)\langle v,v\rangle)\) in the standard
finite frame, with \(c_0=(1-\jmath^{-1})/2\).
Each half lattice is isotropic, so its phase is one, including
at dyadic places. Lemma~\ref{lem:finite-modulation-support}
for the integral modulating half forces support on integral
\(X\) by self-duality. Invariance under the translating
half makes the function constant there.
Since the vacuum is nonzero, this identifies every allowed
off-level component as a nonzero multiple of the integral
indicator. Choose the same components at the marked pairs.
Thus the datum at \(\kappa X\) is, up to a common nonzero scalar,
\[
w(X)=\exp\!\left(-\sum_{\tau,i,j}|X_{ij,\tau}|^2\right)
                       1_{\widehat{\mathcal O}_E^{\,n\times b}}(X_f) .
\]
A Heisenberg shift with mixed coordinates \(yk=0\) and
\(yl=\kappa\bar u\) in the adapted target frames leaves the
mixed argument unchanged. The mixed action multiplies the
datum by the character with argument
\((\jmath/2)\operatorname{tr}((\overline{\kappa\bar u})^{\mathsf t}
 (x+x))\). At \(x=\kappa X\) this is
\(\jmath\kappa\bar\kappa\sum u_{ij}X_{ij}\).
Taking \(u\) supported at infinity and the marked pairs
leaves every off-level vacuum intact. The determinant of
\(h\) contributes no
character in the split model since
\(\upsilon^b(\det h)\upsilon(\det h)^{-b}=1\).
Using the Levi matrix \(\kappa h_1\) on the \(b\)-plane
gives \(X(h)\) above and contributes the fixed nonzero
Levi scalar. Consequently vanishing of these Fourier
coefficients gives
\[
 \int_{H(F)\backslash U(V)(\mathbb A_F)}
    \psi_E\!\left(\Delta\sum u_{ij}X(h)_{ij}\right)
       w(X(h)) f(h)\,dh=0 \qquad\text{for all such } u.
\]

Disintegrate the last displayed integral through
\(H(\mathbb A_F)\backslash U(V)(\mathbb A_F)\), with the measure
induced by the original Haar measures on \(H\) and \(U(V)\).
The period \(P(h)=\int_{[H]} f(th)\,dt\) is continuous by
compactness of \([H]\).
The frame map identifies the cosets with their frames \(X(h)\).
By integral transitivity its integral support is compact modulo
\(H(\mathbb A_F)\). The function \(P\) there depends only on
the coordinates of \(X\) at infinity and the marked pairs.
For two integral frames with these coordinates equal, an element
of \(K_{\rm off}\) carries one frame into the other. Left \(H\)
and right compact invariance give equality of \(P\).
The induced function on the compact image of the observed
coordinates is continuous. Push the positive measure
\(w(X(h))\,d\dot h\) to this image. The additive characters
tested above separate its points. Their linear span is a
self-conjugate algebra containing the constant function.
By Stone--Weierstrass
the induced function times this measure is zero.
The image of \(x_0\) is in its support, since \(x_0\) occurs at
\(\operatorname{diag}(h_1,1)\), integrality is open there, and
the Gaussian is positive. Thus
\(\int_{[H]}f(\operatorname{diag}(h_1,t))\,dt=0\).

To apply this to the original \(Y_u\), fix an allowed
small-block datum \(\Phi_2\), its character \(b_2\) on the
source determinant, and the actual \(g,h_1\) of the marked
table. Its finite translate is \(\gamma=xA_{\rm pt}\), where
\(x\) is the divided translation and \(A_{\rm pt}\) the
integral point lift of the prescribed residue frames.
Both are supported on \(A\cup\overline A\), so \(Y_u(h\gamma)\)
has the same
off-level invariance and its allowed top descents still vanish.
This follows by right translation of the datum in the
integral, leaving the off-level components fixed. Choose a
datum \(\Phi_1\) on the first block with fixed finite vacuum
and \(\Theta_{W,V_1}^{a,b_2^{-1}}(\Phi_1;g,h_1)\ne0\).
One can choose it directly in a rational Schr\"odinger
polarization. The finite Weil translate of the vacuum is a
nonzero locally constant compactly supported function. A
rational vector meets its nonzero set by finite additive
approximation. The rational vectors on its finite support
are discrete at infinity because their denominators are
bounded. Choose a real smooth compactly supported section
after the real Weil translation that isolates the chosen
rational vector, and apply the inverse real Weil translation.
The theta sum at the given point is nonzero.

The function
\[
    f(h)=\Theta_{W,V}^{a,1}(\Phi_1\otimes\Phi_2;g,h)
               Y_u(h\gamma)
\]
has zero allowed descents to \(\mathbb H^b\) by the top
vanishing for \(W\oplus\mathbb H^b\).
In the orthogonal sum on the source the two kernels multiply,
and the product character is \(a\upsilon^b\).
Its right \(K_{\rm off}\)-invariance follows from
vacuum invariance and the support of \(\gamma\).
On the block \(V_1\oplus V_2\) the same tensor product on the
target gives the two theta factors with \(b_2^{-1},b_2\),
whose product character is \(1\).
The fixed first factor is nonzero, so the extracted period
gives, upon taking complex conjugates,
\[
 \int_{[H]}
    \overline{\Theta_{W,V_2}^{a,b_2}(\Phi_2;g,t)}\,
    \overline{Y_u(\operatorname{diag}(h_1,t)\gamma)}\,dt=0 .
\]
All these integrals use the given class measures.
Expanding the Cartan contraction in the actual Weyl coordinates
gives a finite sum of these periods. The invariant Gram form and
Cartan equivariance cancel the real compact action on the
sum. With the finite contraction fixed by the actual level
\(K\) of \(H\), the
\hyperlink{proof.definite-class-mass}{class formula}
identifies the integral with
\([K_{0,H}:K]^{-1}\sum_c f_c/|\operatorname{Aut}(c)|\).
The original class sum therefore vanishes with its specified
weights.
In the comparison application the principal level at
\(\mathscr M^2\) fixes the kernel and
\(\gamma_{i,v}^{-1}(k_v-1)\gamma_{i,v}\) is in
\(\varpi_v M_n(\mathcal O_v)\) at every chosen \(v\).
Here \(\gamma_{i,v}\) is integral by the conjugate side of
the divided-lattice condition and
\(\varpi_v\gamma_{i,v}^{-1}\) is integral by its chosen side.
At the conjugate place use the inverse transpose.
At a chosen place \(A_{\rm pt} I_{\rm mk}\) is the specified
column in the table. The conjugated complementary element
fixes it and hence conjugation by \(A_{\rm pt}\) fixes
\(I_{\rm mk}\). At twist places \(x=1\) and
\(\overline A_{\rm pt}^{\,\mathsf t}I_{e'}=I_{\rm mk}\)
for the prescribed rows \(e'\) of the fixed block.
The complementary motion fixes those rows, so its conjugate
by \(\overline A_{\rm pt}\) fixes \(I_{\rm mk}\) under
transpose. The corresponding determinant in the level
character is one. Thus the conjugation uses the original
divided lattice and table coordinates.
The rank gap is \(2r+2(r+9m+1)+3<6r\), since
\(r+1=\kappa+m\) and \(\kappa>100m+9\).
In the point application the rank is \(r=1\),
the first \(12+4+4=20\) positions are fixed and
\(45<2z_p\). At the chosen places the level fixes \(J_1\)
and therefore the full column \((x_0,J_2,J_3,J_1)^{\mathsf t}\).
The determinant character is read from the second block.
When the first three factors are fixed, the last-block
contraction is on the same flat character and the same
chosen-level classes as the point test. Its real compact
type is trivial, so the Cartan equivariance used in the
class sum is just invariance on this last block.
In both cases the finite translate is \(\gamma=xA_{\rm pt}\), the
specified divided translation followed by the prescribed integral
point lift. The rank-one test uses the trivial divided translation.
This proves the vanishing of the comparison adjoint tables and the testedness
of the rank-one form on their respective false spaces.

Apply this implication to the same tables. For a form \(Y\) in
\(\operatorname{im}e_0\cap\ker H\cap L_\psi^\perp\) the marked
period vanishes in each \(\mathcal T_i(G_\psi^*Y)\).
Applying the common adjoint formula at \(G_\psi^*Y\) then gives
\(A G_\psi^*Y=0\). Hence \(G_\psi A^*F\) is orthogonal to
that false-lift space for each \(F\). The unit-gauge bounds for
\(G_\psi\) apply to these tested forms used in the compression.

\subsection{The compressed determinant}
\teamanchor{proof.fitted-row-mixed-gram}%
\begin{lemma}[Mixed Gram inequality]
Suppose the Hermitian pairing is represented by a rational positive
definite matrix. For a field automorphism \(\sigma\) of \(\mathbf C\)
put \(\sigma^\#=\operatorname{conj}\circ\sigma\circ\operatorname{conj}\).
If \(X=(x_i)\) and \(Y=(y_i)\) are two \(u\)-tuples of vectors, then
\[
 \left|\sigma\det(\langle x_i,y_j\rangle)\right|^2
 \le
 \det\bigl(\langle x_i^{\sigma^\#},x_j^{\sigma^\#}\rangle\bigr)
 \det\bigl(\langle y_i^\sigma,y_j^\sigma\rangle\bigr).
\]
In particular
\(\sigma(\langle x,y\rangle)=\langle x^{\sigma^\#},y^\sigma\rangle\).
\end{lemma}
\begin{proof}
Rational Gram entries and second-entry linearity give the
one-vector identity. Apply Cauchy--Schwarz in the exterior power,
where the induced pairing of wedge products is the determinant
of pairings of their factors.
\end{proof}

\begin{lemma}\label{lem:weighted-bounded-conjugates}
If \(\{|\sigma(a)|:\sigma\in\operatorname{Aut}(\mathbf C)\}\)
is bounded, then \(a\in\overline{\mathbf Q}\).
\end{lemma}

\begin{proof}
A transcendental \(a\) belongs to a transcendence basis over
\(\overline{\mathbf Q}\). Sending \(a\) to \(na\) for a positive
integer \(n\) and fixing the other basis elements defines an
automorphism of the rational function field. It extends to its
algebraic closure \(\mathbf C\), so the moduli are unbounded.
\end{proof}

\paragraph{The compressed determinant.}
Set \(K_\psi=k_jP_{L_\psi}G_\psi G_\psi^*|_{L_\psi}\) and
\(d_j(\psi)=\det K_\psi\). The matched comparison gives
\(u_\psi^*G_\psi=\gamma_\psi A\), with \(A\) surjective and
\(\gamma_\psi\ne0\), for every trial \(\psi\).
Thus \(u_\psi\) is an isomorphism from \(U_j\) onto \(L_\psi\).
Taking determinants of \(u_\psi^*K_\psi u_\psi\) on \(U_j\) gives
\begin{align*}
  \lambda_j(\psi)d_j(\psi)
       &= k_j^R |\gamma_\psi|^{2R}\det(AA^*),\\
  \frac{\lambda_j(1)}{\lambda_j(\psi)}
       &= \frac{d_j(\psi)}{d_j(1)}
           \left(\frac{\Gamma_j(1)}{\Gamma_j(\psi)}\right)^R.
\end{align*}
In particular \(d_j(\psi)\ne0\). The identity
\(G_\psi^*u_\psi=\overline{\gamma_\psi}A^*\) shows injectivity of
\(G_\psi^*|_{L_\psi}\). For \(z=u_\psi F\) in \(L_\psi\), the
same identity makes \(G_\psi G_\psi^*z\) a scalar multiple of
\(G_\psi A^*F\). The marked-period argument makes it orthogonal
to the subspace in \eqref{eq:weighted-large-false-space} at
every eligible \(w\). Together with injectivity, this allows us
to choose a basis of tests by maximal minors at the coefficient
embedding.

For the archimedean estimate, the projection to \(L_1\) is
contractive on tested forms for each coefficientwise norm. Indeed
the good idempotent \(e_0\) is self-adjoint for this norm because the
finite group acts unitarily. At a split place off the level write
\(H\) for the test Hecke polynomial operator. Its adjoint for the
coefficientwise metric is the Hecke polynomial at the conjugate place
with its parameter conjugated in that metric. It commutes with \(H\)
and with \(e_0\). Consequently \(H\) is normal for every such metric
and the orthogonal complement of \(P=\operatorname{im}e_0\cap\ker H\)
is the same vector space \(\ker e_0+\operatorname{im}H\) for all of
them. The lift image \(L_1\) has the good type selected by \(e_0\).
It lies in \(\ker H\) by the
\hyperlink{proof.weighted-genuine-theta-annihilator}{split vacuum
calculation on that genuine lift}. A tested form, orthogonal in the
original metric to \(P\cap L_1^\perp\), therefore splits as its
\(L_1\)-projection plus a vector in this common orthogonal complement.
The two terms are orthogonal in the coefficientwise metric as well.

Let \(z\in L_1\) be a nonzero eigenvector of \(K_1\), with eigenvalue
\(\mu\), and put \(\xi=G_1^*z\ne0\). Write
\(\sigma^\#=\operatorname{conj}\circ\sigma\circ\operatorname{conj}\),
and choose \(\xi'\) with \((\xi')^{\sigma^\#}=\xi^\sigma\). Both
the form metric and the table metric have rational Gram entries.
With the inner product linear in its second entry, applying \(\sigma\)
to the pairing of \(G_1\xi'\) with
\(\mu z=k_j P_{L_1}G_1\xi\) gives
\[
   \sigma(\mu)\|\xi^\sigma\|^2
    = k_j\big\langle (G_1\xi')^{\sigma^\#},
                         (P_{L_1}G_1\xi)^\sigma\big\rangle.
\]
Since \(G_1\xi\) is tested, contractivity and the two bounds for
\(G_1\) bound the right side in modulus by
\(e^{2rB_0}\|\xi^\sigma\|^2\). Thus
\(|\sigma(\mu)|\le e^{2rB_0}\) and
\(|\sigma(d_j(1))|\le e^{2RrB_0}\).
Lemma~\ref{lem:weighted-bounded-conjugates} gives algebraicity of
\(d_j(1)\).

\section{Integral rank-one tests}
\label{sec:weighted-rank-one-tests}
\paragraph{The signed contribution of the rank-one tests.}
\teamanchor{proof.weighted-rank-one-height}%
Fix a rank-one pair \(p\) at stage \(j\). With trial character \(\psi\),
write \(F_\psi\) for the nonzero lift of the constant source form on
\(U(1)\) in the compact jet and vacuum scales. Write \(h_1\) for the
chosen-level class number. Let \(P_\ell\) be the sum over \(\sigma\) of
the local asks at \(u=w(\sigma)\), including the factor
\((1-\chi_d(\ell))/2\). Then
\begin{equation}
\label{eq:weighted-forced-rank-one}
  \sum_\ell 2P_\ell\log\ell
       =\sum_\sigma \operatorname{Ask}(w(\sigma),\sigma).
\end{equation}
The nonzero terms come from odd powers of inert primes and all
powers of the ramified prime, with \(\ell\le x_1\) by the minimum weight.

For each such \(j,p\), fix the ramified pair \(q_2\), the scalar
\(V_{jp}\ne0\) of the rank-one test, and the flat pair of the same
rank used in its untwisted norm comparison. Set
\[
  S_0=\sum_{\sigma\in\Phi}S(w_0(\sigma)),\qquad
  a_{jp}=I_{jp}/\|F_1\|^2,\qquad
  A_{jp}=a_{jp}V_{jp}\overline{V_{jp}},
\]
where \(I_{jp}\ne0\) is the integral algebraic part at the trivial
twist of the flat pair. The
\hyperlink{proof.weighted-rank-one-character-test}{character selection}
bounds the conjugates of \(V_{jp}\) by \(\exp(B_0)\). The
\hyperlink{proof.weighted-rank-one-flat-bounds}{flat-part comparison}
bounds the conjugates of \(a_{jp}\) by \(\exp(B_0-S_0)\).

For a trial \(\psi\) and a coefficient place with
\(\ell\nmid\operatorname N Q_\psi\), the two readings
\(a=j_\iota,j_\iota\circ\operatorname{conj}\) use the same \(\psi\).
For each \(a\), there is a test form \(\Xi_a\), integral at all
embeddings above \(\ell\), with
\begin{equation}
\label{eq:weighted-rank-one-test}
 |a(V_{jp})|_\ell\ell^{-P_\ell}
  \le\left|a\left(h_1^2\langle\Xi_a,F_\psi\rangle
                         /\rho_{q_2}(\psi)\right)\right|_\ell,
             \qquad \ell\nmid\operatorname N Q_\psi.
\end{equation}

\paragraph{The flat algebraic parts and the untwisted multiplier.}
\teamanchor{proof.weighted-rank-one-flat-bounds}%
For a flat pair of rank \(n=2z\le t\), the diagram is empty
and the coefficient space is one dimensional with rational
Gram matrix \(1\). At the trivial twist, the normalized indicator
calculation makes \(g^{2fn}F_1\) integral. The factor
\(D_{\mathrm{aut}}\) clears the stabilizer weights in the final class
sum, so \(I=D_{\mathrm{flat}}\|F_1\|^2\) is integral at every
coefficient place, where \(D_{\mathrm{flat}}=D_{\mathrm{aut}}g^{4fn}\).
The ramified flat block uses the same calculation away from \(Q_\psi\),
where the conductor power is a unit.

For the untwisted flat pair, use the
\hyperlink{proof.shared-cm-residue-transport}{normalized residue expansion}
of its standard column indicator modulo \(\mathfrak M\), in the
scale \(v^n=c_s^n\) of the integral vacuum. The sum of the conjugate
coefficient moduli is one. The Weyl polynomial is \(1\), so
evaluating the entire majorant \eqref{eq:weighted-cm-envelope} at zero
gives the bound
\[
 C_n=\exp\bigl(C_d(N_1n+1)^2\bigr)
\]
for every conjugate point kernel, since the level determinant scalars
have modulus one at every embedding. The chosen levels in \(U(1)\)
and \(U(n)\) contain the principal level modulo \(gN\).
The \hyperlink{proof.weighted-definite-class-count}{class count}
gives polynomial bounds for their logarithmic counts. In the
mixed pairing at \(\sigma\) and \(\operatorname{conj}\sigma
\operatorname{conj}\), \(C_n^2\) is multiplied by the square of
the source count and by at most the target count, using the
rational stabilizer weights. Since \(\log C_n\) and
\(\log D_{\mathrm{flat}}\) are polynomially bounded as well,
\(\log|\sigma(I)|\) is bounded above by a fixed power of \(x\)
uniformly over the flat blocks.

\paragraph{The mixed reading of the rank-one norm.}
\teamanchor{proof.weighted-rank-one-mixed-norm}%
Fix the rank \(n=2z_p\) and write \(m_\tau=c_p(\tau)-z_p\),
\(D_p=\sum_\tau m_\tau\). At the trivial twist the finite section
\(\Phi_n\) before scaling is the named indicator of the standard
column \(J\) modulo \(\mathfrak M\), with vacuum \(v_0\) off the
chosen split pairs. Let \(\sigma\) fix \(K\) and put
\(\sigma^\#=\operatorname{conj}\circ\sigma\circ\operatorname{conj}\).
For each \(\rho=\sigma,\sigma^\#\), take \(\beta_\rho=z_\rho a_\rho\)
for the support of \(\mathfrak M\) and the real Taylor scale \(t_\rho\)
from the \hyperlink{proof.shared-cm-residue-transport}{CM transport}.
Applied to the named indicator \(\Phi_n\), it gives
\[
 L_\rho\Phi_n=\xi_{\rho,n}\,\omega_f(z_\rho I_n)\Phi_n
\]
with the scalar \(\xi_{\rho,n}\ne0\) for the standard vacuum in this
rank, independent of the weight and rank-one character.

The Weil transport \eqref{eq:weighted-cm-weil-transport} contributes the
ratio \(\rho(\Delta_f(G))/\Delta_f(G)\). To identify its determinant
character, put
\(\eta_\rho(I)=\rho(\chi_{\rm fin}(I))/\chi_{\rm fin}(I)\).
It is trivial on principal ideals since
\(\chi_{\rm fin}((u))=\operatorname N_{E/K}(\bar u)\).
One has \(\eta_\rho(\bar w)=\eta_\rho(w)^{-1}\) at a split pair,
since \(\chi_{\rm fin}(I)\chi_{\rm fin}(\bar I)=\operatorname N(I)\).
At an unramified nonsplit place \(\chi_{\rm fin}(\varpi)=-q_v\)
for the residue cardinality \(q_v\) of the base place, so the ratio
there is one. At a split pair, if the elementary exponents of a
unitary map \(G\) are \(e_i\) at \(w\), the determinant exponents
of its vacuum intersection lattice at \(w,\bar w\) are
\(\sum_i\max(0,-e_i)\) and \(\sum_i\max(0,e_i)\). Consequently
\[
 \frac{\rho(\Delta_f(G))}{\Delta_f(G)}
   =\kappa_\rho(\det G),\qquad
 \kappa_\rho(t)=\prod_{w\ \mathrm{one\ per\ split\ pair}}
                         \eta_\rho(w)^{-v_w(t)} .
\]
By Hilbert 90 a rational norm-one point has the form \(t=u/\bar u\).
On such a point this product equals
\(\eta_\rho((u))^{-1}=1\). Thus \(\kappa_\rho\) is an unramified
weight-zero character of the norm-one quotient. On that quotient
\(\kappa_\rho^{-2}=\rho(\upsilon_f)/\upsilon_f\) by the same
paired valuations.

Write \(b_p=\mu_p(1)\upsilon^{z_p}\) for the original source
splitting character. Its transformed finite action at the two
arguments \(g,h\) is
\(\kappa_\rho(\det h)\widehat b_{p,\rho}(g)^{-1}\), because
\(\det(G(g,h))=\det(h)g^{-n}\). Here
\(\widehat b_{p,\rho,f}=\rho(b_{p,f})\kappa_\rho^n
     =\rho(\mu_p(1)_f)\upsilon_f^{z_p}\)
has the original source weights \(-m_\tau\) in the permuted order.
Those weights make it a global character, since on a rational
norm-one point the conjugated finite value is the inverse of the
permuted angular value. The prescribed principal level still fixes
the datum. The extra \(\omega_f(z_\rho I_n)\) moves the source
argument to \(z_\rho^{-1}g\). Its character factor relative to
the new argument is the single scalar
\(\widehat b_{p,\rho}(z_\rho)^{-1}\). Right translation by this
torus element permutes the full chosen-level \(U(1)\) class quotient.
The real action of the source on the degree-\(m_\tau\) test is
trivial with weight \(-m_\tau\), so the kernel in this sum is
well defined on those classes.

Both \(\rho\) give the same permuted real coordinates since \(E/\mathbb Q\)
is abelian. This relabelling permutes the tensor factors of the Weyl
Gram form. The algebraic finite splitting values of \(b_p\)
have modulus one under all coefficient automorphisms, and hence
\(\sigma^\#(b_{p,f})=\sigma(b_{p,f})\). Likewise
\(\sigma^\#(\chi_{\rm fin}(I))=\sigma(\chi_{\rm fin}(I))\)
because \(|\rho(\chi_{\rm fin}(I))|^2=\operatorname N(I)\).
The two readings therefore give the \emph{same} ordinary unscaled
rank-one lift \(F_{p,\sigma}^{\rm ord}\) with \(\widehat b_{p,\sigma}\),
and the same target factor
\(\kappa_\sigma(\det h)\) of modulus one. In each reading the
remaining scalar is
\[
 \rho(v^n)\xi_{\rho,n}\,
   \bigl(\rho(\bar\pi_G)t_\rho\bigr)^{D_p}\,
   \widehat b_{p,\rho}(z_\rho)^{-1}.
\]
Since \(|\rho(\bar\pi_G)t_\rho|^2=g/\Omega\), the mixed class sum
in the rational Weyl metric gives
\[
 |\sigma(\|F_1\|^2)|
   =|\sigma(v^n)\sigma^\#(v^n)\xi_{\sigma,n}\xi_{\sigma^\#,n}|\,
     (g/\Omega)^{D_p}\,\|F_{p,\sigma}^{\rm ord}\|^2 .
\]
In the \hyperlink{proof.weighted-rank-one-norm}{ordinary rank-one
norm formula} the spherical numerators and the chosen-prime and
measure factors depend only on the rank and level. The row hooks
are \(m_\tau!\) and the compact coefficient dimension is \(d_p\).
This gives
\[
 \log|\sigma(\|F_1\|^2)|
    =c_{\sigma,n}
      +\sum_\tau S(m_\tau)+\log d_p
      +\log|L^S(z_p,\nu_{\sigma,p}^{-1})|,
\]
where \(c_{\sigma,n}\) is common to
the two untwisted pairs of rank \(n\), and
\(\nu_{\sigma,p}=\widehat b_{p,\sigma}\upsilon^{-z_p}\)
is unitary on the rank-one torus.
Absolute convergence at \(z_p\ge2\) bounds the last logarithm
in modulus by \([E:\mathbf Q]\log\zeta(2)\le4f\).
Since \(d_p\ge1\) and the flat dimension is \(1\), subtracting
the formula for the main norm from that for the flat
algebraic part \(I_{jp}\) gives
\[
 \log\big|\sigma(I_{jp}/\|F_1\|^2)\big|
 \le \log D_{\mathrm{flat}}+8f-\sum_\tau S(m_\tau).
\]
An automorphism of \(\mathbf C\) restricting to conjugation
on \(K\) can be composed with complex conjugation on the
output without changing any modulus. The same bound
therefore holds for all conjugates. As \(g/\Omega\ge1\) and
\(m_\tau\ge w_0(\tau)\), \(S(m_\tau)\ge S(w_0(\tau))\).
Since \(\log D_{\mathrm{flat}}+8f\le B_0\), the fixed multiplier
is bounded by \(e^{B_0-S_0}\).

\paragraph{Curve coefficients and the twelve-dimensional indicator.}
\teamanchor{proof.weighted-rank-one-depth-reduction}%
Fix the rank-one pair \(p\) at stage \(j\), with degrees
\(n_\sigma=c_p(\sigma)-z_p\). The rank-one inequalities give
\(w_j(\sigma)-t\le n_\sigma\le w_j(\sigma)\).
Since \(j\ge1\), we have \(w_j-w_0=2jr^8>t\). Rounding and \(j\le m\)
give \(w(\sigma)\le w_0(\sigma)\le n_\sigma\le w(\sigma)+x^{42}\)
and \(n_\sigma\le2b\) for large \(x\). There is a fixed nonzero
\(t_p\) whose conjugates have modulus at most \(\exp(fmb/\kappa)\).
For every prime \(\ell\) and reading \(a_\ell:\mathbf C\to\mathbf C_\ell\)
there is a rank-\(12\) residue indicator at \((\bar\pi_G)\) and
a Taylor monomial of total degree \(n_\sigma\) in each row \(\sigma\).
The coefficient at scale \(\bar\pi_G\eta_0\), multiplied by the
vacuum scale to the twelfth power and by \(\prod_\sigma n_\sigma!\),
has absolute value at least \(\ell^{-P_\ell}|a_\ell(t_p)|_\ell\).

\paragraph{Packing the Frobenius directions.}
\teamanchor{proof.weighted-rank-one-depth-packing}%
Put
\(H=a/x\), \(L=a/x_1\), and \(\Delta=x^{42}\). Thus
\(w_\sigma=H\) on the thick set \(\mathcal J\), and \(w_\sigma=L\)
elsewhere, with \(w_\sigma\le n_\sigma\le w_\sigma+\Delta\) and
\(n_\sigma\le 2b\). Write \(c_* = \lceil 60b/\kappa\rceil\),
\(n_\sigma^- = \max(n_\sigma-c_*,0)\),
\(J_\sigma=\prod_{h=1}^{c_*}(n_\sigma^-+h)\) and
\(D_\sigma=J_\sigma^2\). The consecutive factors give
\(c_*!\mid J_\sigma\).
Set \(\omega_\ell=(1-\chi_d(\ell))/2\) and
\[
 P_{\ell,\sigma}=\omega_\ell\!!\!
 \sum_{\substack{e\ge1\\ e\ {\rm odd}\ \text{or}\ \ell=d}}
 \bigl(w_\sigma/\ell^e-w_{[-\ell^e]\sigma}\bigr)_+,
 \qquad P_\ell=\sum_\sigma P_{\ell,\sigma}.
\]
For nonsplit \(\ell\) the sum of the live powers weighted by
\(\omega_\ell\) is \(1/(\ell-1)-\rho_\ell\) by
\eqref{eq:weighted-live-prime-powers}, with
\(\rho_\ell=\omega_\ell/(\ell^{k_\ell}-1)\).

First let \(\ell\le\kappa\) be inert. It is prime to \(N_1\) and
\(\ell\ge13\), since \(2,3,5,7,11\) all split. Put \(u=[-\ell]\) and
join \(\sigma\) to \(u^i\sigma\) whenever both are thick and
\(0<i<s\) is odd. Modulo \(2^{s+1}\) the multiplier \(u^i\) is
\((-1)^i\ell^i\), so Lemma~\ref{lem:weighted-thick-short-orbits}
rules out loops and any thick triple with exponents \(0<i<j\le2s\).
Two outgoing edges would give such a triple. Two distinct incoming
edges of exponents \(i<j\) give one from the source of the longer
edge, with exponents \(j-i,j\). Equal exponents give the same source.
Two consecutive edges give one with exponents \(i,i+j\). Hence the
directed edges are disjoint.

On an edge out of \(\sigma\), choose \(i_\sigma=i\) and
\(y_\sigma=\lfloor n_\sigma/\ell^i\rfloor\). Elsewhere set \(y_\sigma=0\)
and \(i_\sigma=0\). The outgoing cost \(\ell^iy_\sigma\) is at most
\(n_\sigma\). Each target is thick and has only its single incoming
cost, which is at most \((H+\Delta)/\ell\le H\le n_{u^i\sigma}\).
For two active sources \(\sigma,\tau\), the equality
\(u^e\tau=u^{i_\sigma}\sigma\) at a positive odd \(e<i_\sigma\)
would give the same excluded triple, now with exponents
\(i_\sigma-e,i_\sigma\) from \(\sigma\). At \(e=i_\sigma\), the
equality forces \(\tau=\sigma\). Thus the capacity and lowest-term
conditions both hold. At the ramified prime \(\ell=d\), take
\(i_\sigma=y_\sigma=0\) for every \(\sigma\). All thick places have
class \(-1\) modulo \(M\). Since \(d\equiv M/2-1\pmod M\) and
\(4\mid M\), we have \(d^2\equiv1\pmod M\) and \(-d^e\ne1\pmod M\)
for every \(e\ge1\). Thus each multiplier \([-d^e]\) sends a thick
place to a thin one.

For an exponent \(e<s\) in the sum outside a thick-to-thick edge,
the loss in replacing \(n_\sigma/\ell^e\) by
\((w_\sigma/\ell^e-w_{[-\ell^e]\sigma})_+\) is at most \(2L\).
For a thin source this follows from \(n_\sigma\le L+\Delta\).
For a thick source the target is thin, and the loss is at most
\(L+\Delta/\ell^e\). Here \(\Delta\le L\). At the single edge
of a source the bound \(n_\sigma/\ell^e\le y_\sigma+1\) suffices.
The tail \(e\ge s\) is at most \(2b\sum_{e\ge s}2^{-e}=4b/2^s\).
The factor \(\omega_\ell\) is one in the inert case and one half at
\(d\), so in both cases
\[
 \left(\frac{1}{\ell-1}-\rho_\ell\right)n_\sigma
 \le P_{\ell,\sigma}+y_\sigma+2sL+1+4b/2^s.
\]
In the weighted scales \(b_2\le L+N_1\le2L\), \(s=O(\log x)\),
and \(L=O(bx/x_1)\), with \(x_1\ge x^{10^6}\). For
\(\ell\le\kappa\le 3x^5\) we have
\(c_*/\ell\ge (20/3)b/x^{10}\). This also covers \(\ell=d\) for
large \(x\). Since \(4b/2^s\le 4b/x^{11}\), it follows uniformly
that \(2sL+1+4b/2^s+4b_2\le \lfloor c_*/\ell\rfloor\).
Since \(v_\ell(D_\sigma)\ge\lfloor c_*/\ell\rfloor\),
summing over the places gives the small-prime bound
\begin{equation}
 \label{eq:weighted-depth-small-packing}
 \sum_\sigma \left(\left(\frac{1}{\ell-1}-\rho_\ell\right)n_\sigma
                       +4b_2-y_\sigma\right)
 \le P_\ell+\sum_\sigma v_\ell(D_\sigma).
\end{equation}

For an inert \(\ell>\kappa\), put \(i_\sigma=1\) and
\(y_\sigma=\min(\lfloor n_\sigma^-/\ell\rfloor,n_{[-\ell]\sigma})\).
The partner map is a permutation, and
\(\lfloor n_\sigma^-/\ell\rfloor\le 2b/\ell<c_*\).
At a target with \(n_\sigma<c_*\) the outgoing cost is zero and the
incoming cost is capped at \(n_\sigma\). At any target with
\(n_\sigma\ge c_*\) its outgoing cost is at most \(n_\sigma-c_*\)
and its incoming cost at most \(c_*\). This gives the capacity in
both cases. The least allowed odd exponent is one, and partners
are distinct at that exponent. The first \(n_\sigma-n_\sigma^-\)
factors of \(J_\sigma\) give \(n_\sigma!/n_\sigma^-!\).
With \(q_\sigma=\lfloor n_\sigma^-/\ell\rfloor\), Legendre's
formula gives
\[
 v_\ell(n_\sigma!)\le q_\sigma+v_\ell(q_\sigma!)+v_\ell(J_\sigma).
\]
Here \(q_\sigma\le c_*\), and \(c_*!\mid J_\sigma\). Also
\(n_\sigma^-\le w_\sigma\) since \(c_*\ge\Delta\). Therefore
\[
 q_\sigma-y_\sigma
 \le (w_\sigma/\ell-w_{[-\ell]\sigma})_+
 \le P_{\ell,\sigma}.
\]
Using \(D_\sigma=J_\sigma^2\) yields
\begin{equation}
 \label{eq:weighted-depth-large-packing}
 v_\ell(n!)-\sum_\sigma y_\sigma
     \le P_\ell+\sum_\sigma v_\ell(D_\sigma),
 \qquad n!=\prod_\sigma n_\sigma!.
\end{equation}

\paragraph{The frame of length \(g\) in the rank-one gauge.}
\teamanchor{proof.weighted-rank-one-cm-frame}%
Set \(\nu=N_1\). We use the lattice \(\mathfrak a_0=E\cap
\alpha\widehat{\mathcal O}_E\) and the period factor \(s_1\) from
the \hyperlink{proof.weighted-local-source-gauge}{normalized source gauge}.
The list of powers of \(\zeta\) has frame constant \(\nu\).
For every rational prime \(q\mid\nu\), use the list \(w_{jkh}\)
from that gauge, before repetition. Put \(A_0=(d+1)/4\), choose
\(0\le z_0<\nu\) as in its construction, and write
\(t_1\bar t_1=A_0\nu e_0\), with \(e_0\in\mathbf Z\). Denote
\(\nu'_q=\nu/q^{v_q(\nu)}\). The frame constant of the unrepeated
list is
\[
 C_q=\nu+\nu'_q(1+2A_0z_0)+2q(\nu'_q)^2 A_0 e_0.
\]
This is a positive integer by the same diagonal frame sum. It is
\(0\) modulo each prime divisor of \(\nu\) other than \(q\) and
\(\nu'_q\) modulo \(q\). Thus \(C=\sum_{q\mid\nu}C_q\) is prime to
\(\nu\), where the sum runs over primes. It is of polynomial size
in \(x\), since \(z_0<\nu\), \(e_0=O_d(\nu)\) and \(\nu\) is of
polynomial size. Put \(R=3|n|\), where \(|n|=\sum_\sigma n_\sigma\).
We have \(g\ge b^{20}\) and \(R\le6fb\), so
\(g-R(C+\nu)\ge(\nu-1)C\). The integer on the left is \(a'\nu+b'C\)
with \(a',b'\ge0\), by first choosing \(0\le b'<\nu\) in its
residue class after multiplication by \(C^{-1}\). Repeat each
vector of the powers-of-\(\zeta\) list \(R+a'\) times, and each
vector of the other lists \(R+b'\) times. This gives
\[
 \sum_i c_i\Phi_\sigma(w_i)\overline{\Phi_\tau(w_i)}
       =g\,1_{\sigma=\tau},\qquad c_i\ge3|n|.
\]
The list is in \(\mathfrak a_0\), so for any reading
\(a_\ell:\mathbf C\to\mathbf C_\ell\) all coefficients
\(\mu_{i,\sigma}=a_\ell(s_1\overline{\Phi_\sigma(w_i)})\)
are integral. There is an index \(i\) at which all are units.
If the period factor is a unit, use \(w_i=1\). Otherwise \(\ell\mid\nu\)
and the readings of \(\overline{\Phi_\sigma(w_i)}\) see the side
where \(\alpha=\Phi_\nu'(\zeta)^{-1}\). In the block \(q=\ell\), take
the vector with \((j,k,h)=(0,1,0)\). This is
\(t_1\nu'_\ell(1-\zeta_\ell)/\nu\). The factor \(t_1\) is a unit
on that side. Its valuation is therefore
\(1/(\ell-1)-v_\ell(\nu)=v_\ell(\alpha)\) for every \(\sigma\),
and the period factor cancels it. In particular \(s_1\) and its
conjugate are units at every nonsplit \(\ell\). At these primes
\(g\) is also a unit, since both of its prime factors split.

\paragraph{Invariant derivatives in the marked elliptic chart.}
\teamanchor{proof.weighted-rank-one-local-derivatives}%
At the given coefficient reading let \(L=K_\lambda\), with
ramification index \(e_\lambda\) and residue cardinality \(q_\lambda\).
In the normalized parameter \(Y_0=z+O(z^2)\), the
\hyperlink{proof.shared-marked-formal-height}{marked formal group}
is a formal \(\mathcal O_L\)-module of relative height one.
Over the completed maximal unramified extension of the good-model
field, the residue field is algebraically closed.
Drinfeld's classification identifies the reduction with that of a
Lubin--Tate formal \(\mathcal O_L\)-module \(G\). Its height-one
deformation ring is the completed maximal unramified integer ring
of \(L\) \cite[Proposition~1.7, p.~566, and Propositions~4.1--4.2,
pp.~570--571]{endpoint-drinfeld-formal-height}. Over the extended
base the two lifts are therefore isomorphic by an integral change
of parameter \(T(Y_0)=uY_0+O(Y_0^2)\) with \(u\) a unit.
The normalized logarithm satisfies \(\log_G(T(Y_0(z)))=uz\).

The Tate module of the Cartier dual of \(G[\ell^\infty]\) is
free of rank one over \(\mathcal O_L\). For a generator,
Schneider--Teitelbaum give a period \(\Omega_{\rm LT}\) of valuation
\[
 v_\ell(\Omega_{\rm LT})=\frac{1}{\ell-1}
                         -\frac{1}{e_\lambda(q_\lambda-1)} .
\]
Their formal exponential \(\exp(\Omega_{\rm LT}\log_G(T))\)
has coefficients in the valuation ring of \(\mathbf C_\ell\)
\cite[Lemma~3.4(b), Definition~4.1 and Lemma~4.2(5)]{depth-lubin-tate}.
The normalized \(k\)-th derivative of the pullback to the marked
chart is \((u\Omega_{\rm LT})^k\). Only the monomials \(Y_0^h\)
with \(h\le k\) contribute to this derivative. Their coefficients
are integral, so the ultrametric inequality gives a monomial \(J_k\)
with
\[
 \lvert k![z^k]J_k(Y_0(z))\rvert_\ell
 \ge \ell^{(\rho_\ell-1/(\ell-1))k},
 \qquad \rho_\ell=\frac{1}{e_\lambda(q_\lambda-1)} .
\]
Here \((e_\lambda,q_\lambda)\) is \((1,\ell)\), \((1,\ell^2)\)
or \((2,\ell)\) at split, inert or ramified primes. At nonsplit
primes this gives the same \(\rho_\ell\) as the packing calculation.

\paragraph{Twelve factors on the marked frame.}
\teamanchor{proof.weighted-rank-one-depth-products}%
Write \(Z=(Z_\sigma)_\sigma\), \(\mu_i(Z)=\sum_\sigma\mu_{i,\sigma}Z_\sigma\),
and \(\Theta=\prod_i\theta(\mu_i(Z))^{c_i}\), with coefficients read by
\(a_\ell\) and \(\theta(0)=1\). Let \(\mathcal R\) be the image of the
integral formal series ring in the variables \(Y_0(\mu_i(Z))\).
For each multi-index \(a\), choose \(H_a=\prod_iY_0(\mu_i)^{h_i(a)}\)
maximizing \(N(a)=|[Z^a](H_a\Theta)|_\ell\) among monomials of
total degree at most \(|a|\). The same bound applies to the coefficient
of \(J\Theta\) for every \(J\in\mathcal R\) by the ultrametric
inequality. If a product of \(k\) such factors has a coefficient at
\(a\), the coefficient formula bounds it by some
\(\prod_{j=1}^kN(a_j)\) with \(\sum_j a_j=a\). The same bound holds
for any factor obtained by rescaling \(Z\) by a scalar in
\(\mathbf Z_\ell\), because this multiplies each coefficient by
a scalar of norm at most one.

Put \(L_\theta=-\log\theta\). The
\hyperlink{proof.weighted-local-cm-germs}{marked isogeny formula}
implies \(\exp(t^2L_\theta(z)-L_\theta(tz))\) is an integral unit
in \(Y_0(z)\) for \(t\in\mathbf Z_\ell\). Use nonzero integers and
coefficientwise continuity in the marked parameter. Choose
\(t_1,\ldots,t_4\in\mathbf Z_\ell\) with \(\sum_h t_h^2=-2\), by
the four-squares theorem modulo each power of \(\ell\) and compactness.
It follows that \(U_\theta=\Theta(Z)^2\prod_h\Theta(t_hZ)\) is an
integral unit in \(\mathcal R\) with constant coefficient one.
Its inverse belongs to \(\mathcal R\) by expanding the inverse of
an integral formal series with constant coefficient one. Now
\(\Theta^{-1}=(U_\theta^{-1}\Theta)\prod_h\Theta(t_hZ)\), so each
coefficient of \(\Theta^{-1}\) is bounded by a five-fold product of
maxima \(N\) over a splitting of its degree.

For a residual degree \(r'\), apply the single-variable derivative
bound in order \(|r'|\) to the form with unit coefficients. It gives
an element of \(\mathcal R\) with coefficient at \(r'\) at least
\(\ell^{(\rho_\ell-1/(\ell-1))|r'|+v_\ell(r'!)}\) in absolute value,
by the multinomial formula. Here \(v_\ell(r'!)=\sum_\sigma v_\ell(r'_\sigma!)\).
Writing the element as a product with \(\Theta\) times \(\Theta^{-1}\)
gives this bound on the product of six maxima at indices summing to
\(r'\).

At an inert prime, let \(y_\sigma,i_\sigma\) be the packing above and
\(\sigma^*=[-\ell^{i_\sigma}]\sigma\). Put
\[
 A=\sum_\sigma \ell^{i_\sigma}y_\sigma e_\sigma,\qquad
 B=\sum_\sigma y_\sigma e_{\sigma^*},\qquad b'=A+B\le n.
\]
Use \(\theta(\varpi X)=\exp(\lambda\Xi(X))V_0(X)\) from the marked
germ with no torsion translation. Here \(V_0(0)=1\),
\(|\lambda|_\ell=\ell^{1-1/(\ell-1)}\), and
\(\overline\Xi=\lambda_0\overline S^{\,\ell+1}\) with \(\lambda_0\ne0\).
Thus \(F(Z)=\Theta(\varpi Z)=\exp(\lambda\Psi(Z))V(Z)\), where
\(\Psi=\sum_i c_i\Xi(\mu_i)\) and \(V=\prod_i V_0(\mu_i)^{c_i}\)
are integral and \(V(0)=1\). Write \(r_{i,\tau}=\overline{\mu_{i,\tau}}\)
in the residue field. As \(\overline S-\overline S^{\,\ell^2}=X\),
the coefficient at \(Z_\tau^{\ell^e}\) of
\(\partial_\sigma\overline\Psi\), for odd \(e\ge1\), is
\(\lambda_0\sum_i c_i r_{i,\tau}^{\ell^e}r_{i,\sigma}\).
These are the only possible monomials. Apply
\eqref{eq:weighted-local-frame-frobenius} to the integral frame at
\(\ell\), with its multiplicities \(c_i\), \(l=g\) and
\(\beta=a_\ell(s_1)\), and then reduce to the residue field:
\[
 \sum_i c_i r_{i,\tau}^{\ell^e}r_{i,\sigma}
 =\overline{a_\ell(s_1)}^{\,\ell^e+1}\overline g\,
       1_{[-\ell^e]\tau=\sigma}.
\]
Thus every indicated coefficient is nonzero, even when individual
multiplicities vanish in the residue field.

For each partial derivative, the new integral factor in
\(\lambda^{-|B|}F^{-1}\partial^BF\) comes from multiplying by
the corresponding partial of \(\Psi\), modulo the maximal ideal.
Indeed differentiation of any integral factor, or of \(V\), has
integral coefficients and comes with the factor \(\lambda^{-1}\).
Induction gives the reduction
\(\prod_\sigma(\partial_{\sigma^*}\overline\Psi)^{y_\sigma}\).
Give the active directions weight one and the inactive ones weight
\(\ell^{\max i_\sigma}\) when there is an active direction.
In each of the indicated partials the chosen monomial is the unique
one of lowest weight. For active directions this uses the packing's
collision property and the bijection at a fixed exponent. An inactive
direction contributes only exponents at least \(\ell\). The product
has a unit coefficient at \(A\). If all \(y_\sigma=0\), the product
is the constant one and the same conclusion holds.

In the coefficient of \(F^{-1}\partial^BF\) at \(A\), choose a
summand of maximal \(\ell\)-adic absolute value. Write its indices
as \(\gamma+\beta=A\). The coefficient of \(\partial^BF\) at
\(\beta\) is the coefficient of
\(F\) at \(\beta+B\) times \(B!\binom{\beta+B}{B}\). The binomial
is integral. Undoing the scaling by \(\varpi\) gives
\[
 |[Z^\gamma]\Theta^{-1}|_\ell\,|[Z^{\beta+B}]\Theta|_\ell
 \ge \ell^{(1-1/(\ell-1))|B|+\rho_\ell|b'|+v_\ell(B!)}.
\]
This yields six maxima at indices summing to \(b'\). At \(d\)
use \(A=B=b'=0\) and six degree-zero factors. The corresponding
inequality then has right side one.

For \(\ell\le\kappa\) inert or \(\ell=d\), take the other six
maxima from the residual degree \(r'=n-b'\). Every entry of \(B\)
and \(r'\) is at most \(2b<\ell^{2b_2}\), as \(b_2\ge a/x_1\)
on the weighted scales. Legendre's formula bounds the combined
two factorial losses by \(4fb_2\). Adding the two six-factor
exponents gives at least
\(\rho_\ell|n|+\sum_\sigma y_\sigma-4fb_2\), which by
\eqref{eq:weighted-depth-small-packing} and
\(v_\ell(n!)\le |n|/(\ell-1)\) is at least
\(v_\ell(n!)-P_\ell-\sum_\sigma v_\ell(D_\sigma)\).

For inert \(\ell>\kappa\), all \(i_\sigma=1\), so
\(\rho_\ell|b'|=|B|/(\ell-1)\). The first six maxima have exponent
at least \(\sum_\sigma y_\sigma\). For the residual degree, use
the elements of \(\mathcal R\) with linear terms
\(a_\ell(\bar s_1s_1g) Z_\tau\) obtained by summing
\(c_i a_\ell(\bar s_1\Phi_\tau(w_i))Y_0(\mu_i)\) over \(i\).
Their coefficients as combinations of the generators are integral
by the same period bound at the conjugate reading. The common
linear scalar is a unit. The product of their powers with exponents
\(r'_\tau\), multiplied by \(\Theta\), has a unit coefficient in
degree \(r'\). Use this maximum and pad with degree-zero maxima.
Equation \eqref{eq:weighted-depth-large-packing} gives the same
total exponent. Finally for split \(\ell\), \(P_\ell=0\) and
\(\rho_\ell=1/(\ell-1)\), so the residual construction alone in
degree \(n\), with six more degree-zero maxima, supplies exponent
\(v_\ell(n!)\). In every case there are twelve arrays \(a_1,\ldots,a_{12}\)
with sum \(n\) and
\begin{equation}
 \label{eq:weighted-depth-twelve-maxima}
 \prod_{j=1}^{12}N(a_j)\ge
 \ell^{v_\ell(n!)-P_\ell-\sum_\sigma v_\ell(D_\sigma)}.
\end{equation}

\paragraph{Recovery of the rank-\(12\) indicator.}
\teamanchor{proof.weighted-rank-one-depth-indicator}%
Use the arrays \(a_b\) of \eqref{eq:weighted-depth-twelve-maxima},
where here \(b\) indexes the twelve columns.
Each \(Y_0^{h_i(a_b)}\theta^{c_i}\) is a degree-\(c_i\) elliptic
section, since \(Y_0\theta^3\) is a section of degree three and
\(3h_i(a_b)\le3|n|\le c_i\). Set \(\delta=\pi_G\), so
\(\delta\bar\delta=g\). With \(\eta=(2\pi/\sqrt d)^{1/2}\), the
product on the standard rank-\(12\) space is
\[
 \prod_{b=1}^{12}\prod_i
  (Y_0^{h_i(a_b)}\theta^{c_i})
  \left(\frac{\Omega_0}{\bar\delta\eta}
        \sum_\tau\overline{\Phi_\tau(w_i)}W_{\tau b}\right).
\]
For a period \(\bar\delta r_\infty(\gamma)\), \(\gamma\in\mathfrak a_0\),
the argument in each column is
\(\Omega_0\operatorname{Tr}_{E/K}(\gamma\bar w_i)\in\Lambda\),
by the trace-dual identity for \(\mathfrak a_0\). The frame identity
and \(|\delta|^2=g\) make the sum of the pulled back Hermitian forms
the standard Fock form. The elliptic canonical multipliers then
multiply to the standard multiplier on
\(L'=\bar\delta L^{12}\), where \(L=r_\infty(\mathfrak a_0)\).
This is the lattice and multiplier calculation of the
\hyperlink{proof.weighted-vacuum-projection}{finite vacuum projection},
now with \(\bar\delta\) as the lattice scale.

For the Riemann pairing \(E_{\rm R}\),
\(E_{\rm R}(\bar\delta x,y)=E_{\rm R}(x,\delta y)\), so
self-duality gives \(L'^\vee=\delta^{-1}L^{12}\).
Since \(\delta\bar\delta=g\), the index \([L^{12}:L']\) is \(g^{12f}\).
The \hyperlink{proof.theta-vacuum-translation-basis}{vacuum translation
basis} thus has dimension \(g^{12f}\). Rational finite covariance
identifies these basis vectors with the corresponding translates
of the standard finite vector. Hence the product is the
entire function of a vector \(U\) in the finite part of
\(\operatorname{Hom}(E,E^{12})\) with its standard Weil data. Every
finite value \(U(\operatorname{finVec} x)\) is integral at each
reading. For a rational \(\gamma\) this follows by translating the
elliptic sections to the corresponding torsion points and using
the normalized torsion height bound on each
\(Y_0^{h}\theta^{c_i}=(Y_0\theta^3)^h\theta^{c_i-3h}\). The same
bound at arbitrary finite arguments follows by the local constancy
of the finite translation and approximation by rational \(\gamma\).
The Heisenberg phases are roots of unity.

The Taylor scale \(\bar\delta\eta_0=\bar\delta s_1\eta/\Omega_0\)
turns the complex linear forms in the product into precisely the
forms read as \(\mu_i\) above. The twelve groups of variables are
disjoint. Thus if \(L_\alpha\) denotes coefficient extraction at
\(\alpha_{\sigma b}=(a_b)_\sigma\) in this Taylor scale, then
\(\sum_b\alpha_{\sigma b}=n_\sigma\) and
\[
 \bigl|a_\ell(L_\alpha(U))\bigr|_\ell
   =\prod_{b=1}^{12}N(a_b).
\]

To read a coefficient of a residue indicator, use Schur
orthogonality for the finite group of shifts
\(\mathcal A=L'^\vee/L'\), of order \(g^{24f}\). For each class
choose a representative \(r_\infty(\gamma)\) with
\(\gamma\in\delta^{-1}\mathfrak a_0^{12}\), and put
\(x=\alpha_{\mathrm W}^{-1}\gamma\) at the finite adeles, where
\(\alpha_{\mathrm W}\) is the idele defining \(\mathfrak a_0\).
Then \(\delta x\) is integral. Write \(R_x=\varrho(\operatorname{finVec}x)\)
for the induced shift.
The full shifts act irreducibly by the same
\hyperlink{proof.theta-vacuum-translation-basis}{theta group calculation}.
The normalized conjugation average of \(u\mapsto L_\alpha(u)U\)
is the identity times the trace \(L_\alpha(U)\) divided by the
dimension \(g^{12f}\). The Heisenberg shifts at \(x\) and
\(-x\) are inverse operators. Applied to the scaled vacuum
\(F_{\rm vac}=v^{12}\operatorname{vac}\), the average gives
\[
 |\mathcal A| L_\alpha(U)F_{\rm vac}
    =\sum_{x\in\mathcal A}g^{12f}L_\alpha(R_xF_{\rm vac})R_{-x}U.
\]
Fix a finite argument \(y_0\) with
\(u_0=F_{\rm vac}(\operatorname{finVec}y_0)\ne0\). Such a point
exists because the standard vacuum has a nonzero finite factor
and its Gaussian has nonzero value at zero. Evaluation at \(y_0\) in the last
identity gives the coefficient comparison with
\(g^{24f}u_0L_\alpha(U)\). All its weights
\(g^{12f}(R_{-x}U)(\operatorname{finVec}y_0)\) are integral.

For \(\mathfrak M=(\bar\delta)\), every \(R_x\operatorname{vac}\)
with \(\delta x\) integral is a sum of standard residue indicators
at \(\mathfrak M\), with root-of-unity coefficients. In the
Schr\"odinger coordinates at these split places, the component
of \(x\) conjugate to the residue coordinates multiplies the
vacuum by the additive character pairing \(\bar x\) with the
residue coordinates. It factors through \(\mathfrak M\), since
\(\bar x\) times \(\bar\delta\) is integral. The components of the
shift outside this part are integral and act on the vacuum by
their semicharacter. Expanding the residue character as its
values times the point indicators gives the assertion, in the
normalized vacuum with no averaging denominator. This is the
finite translation formula in the same standard model as the
entire product. Let \(F_y\) be the vacuum multiplied by the
indicator of the residue fibre \(y\) modulo \(\mathfrak M\) in
these coordinates. The ultrametric inequality supplies a residue
\(y\) for which the rank-\(12\) coefficient satisfies
\[
 \bigl|a_\ell(v^{12}L_\alpha(F_y))\bigr|_\ell
 \ge \bigl|a_\ell(g^{24f}u_0 L_\alpha(U))\bigr|_\ell .
\]

Choose, before any prime or reading,
\[
 t_p=g^{24f}u_0\prod_\sigma D_\sigma.
\]
This is nonzero, and the fixed integral vacuum bound gives
\(\log|\gamma(u_0)|\le O_d(N_1^2)\) for every complex
automorphism \(\gamma\). The other factors contribute at most
\(24f\log g+2fc_*\log(3b)\), since \(c_*=o(b)\) and
\(n_\sigma\le2b\). Their sum is at most \(fmb/\kappa\) for large
\(x\), using \(\log b=o(m)\), \(\log g=O(\log b)\), and the
polynomial bound on \(N_1\). Multiplying the indicator
coefficient by \(n!\) and dividing by \(t_p\), equation
\eqref{eq:weighted-depth-twelve-maxima} gives the required
lower bound \(\ell^{-P_\ell}\). The monomial and the residue
can be chosen individually at each reading. The stage, pair,
degree, modulus, character at the depth point, and \(t_p\)
are fixed.

\paragraph{Integral point forms for the rank-one tests.}
\teamanchor{proof.weighted-rank-one-point-test}%
Use the partition \(2z_p=12+4+4+(2z_p-20)\) of the rank-one
target. The three flat blocks are taken at the twist \(\psi\),
the trivial twist, and the trivial twist, in that order.
They have ranks \(4,4,2z_p-20\). Since \(m<z_p\le r\), all
three even ranks lie in \([4,t]\) and the last rank is positive.
Let \(\alpha\) be any exponent array on the first block with
\(\sum_b\alpha_{\tau b}=m_\tau\) at each place \(\tau\).
Write \(X^{\tilde\alpha}\) for its extension by degree zero
on the other blocks. The rank-one harmonic model has one
row of length \(m_\tau\) in the jet polynomial at \(\tau\).
\teamanchor{proof.weighted-rank-one-fischer-test}%
For the integral tableau basis \(N_\lambda\) of this one-row diagram
in rank \(2z_p\), let \(c_\lambda=[X^{\tilde\alpha}]N_\lambda\) be
its column of integer coefficients. These tableaux are monomials,
so \(c\) is the coordinate vector of the indicated monomial.
The \hyperlink{proof.weighted-short-spanning}{symmetric-power Gram
matrix} is diagonal in the evaluation coordinates. Reading its
entry at \(c\) gives the harmonic
\[
 P_c=\frac{\prod_\tau m_\tau!}{\prod_{\tau,b}\alpha_{\tau b}!}
                    X^{\tilde\alpha}.
\]
For any matrix fixing the first twelve columns of the identity,
the transposed row substitution fixes \(X^{\tilde\alpha}\).
By transpose covariance of the Fischer pairing the Weyl action
fixes \(c\). In this one-row pair all columns come from the
positive sign, so the negative determinant exponent is zero.
The coefficient and fixed-vector identities are polynomial over
\(\mathbb Q\), so the two readings use the same frames and levels
for their respective monomials and indicators.

Fix the rank-\(12\) residue column \(x_0\) modulo \(\mathfrak M\).
In the full point form at \(\operatorname{diag}(1,h_2,h_3,h_1)\),
use the column \((x_0,J_2,J_3,J_1)^{\mathsf t}\) at the chosen
places, where \(J_a\) is the standard column of the indicated
flat block. It is primitive there because \(J_1\) is a unit
column. At a twist place read the marked row of the second
block for the determinant character. The prescribed column
at the chosen places and the prescribed row at the twist
places can each be completed to an invertible residue matrix.
Lift these matrices by Chinese remaindering to one compact
finite adelic element. The class delta at the transported
point pairs with a form by evaluation with no mass factor,
since its stabilizer sum cancels the stabilizer divisor in the
class pairing. Transport through this compact element preserves
the integral gauge. Before this compact transport the point
acts trivially on the first twelve columns, so its gauge on
\(c\) is one or less at every embedding over \(\ell\).

Reduce all four finite data modulo \(\mathfrak M^2 Q_\psi\).
At a chosen place the four indicator constraints are exactly
the four consecutive blocks of the full column constraint.
At a twist place the second block alone contributes
\(\psi_w\) of the marked row. By Chinese remaindering their
product is the datum of the full point form. The real test
is \(P_c\) on the first block and the constant polynomial on
the other three blocks. Choose the splitting character of the
first block such that its product with the three flat splitting
characters is the full target splitting character. The
oscillator representation on the direct sum is the tensor
product in these characters, and the theta sum separates into
the four independent lattice sums. The result is the product
of the four kernels with coefficient
\(\prod_\tau m_\tau!/\prod_{\tau,b}\alpha_{\tau b}!\).
This proves the finite and harmonic identity before taking any
class means.

Average the point forms over the flat class variables using
the three lifts of the constant function, each multiplied by
its denominator clearer and the coefficient
\(\operatorname N(Q)^{1-d'}\) of its flat rank \(d'\).
As in the finite class formula, multiplication by
\(D_{\mathrm{aut}}\) clears the stabilizer orders in each
class sum. Each flat coefficient is integral away from its
conductor after including the two powers of its denominator
clearer, since the class average uses an integral point kernel
and the flat coefficient pairing has Gram matrix \(1\).
The factor \(\operatorname N(Q)^{1-d'}\) is a unit at \(\ell\).
Thus the resulting \(\Xi\) is integral simultaneously at all
readings over \(\ell\). The scalar averages are exactly
\(A/(h_1v^{d'})\), where \(A\) is the flat integral algebraic
part, \(v\) is the rank-one vacuum scale and \(h_1\) is the
chosen-level class count of the rank-one source. The three
ranks sum to \(2z_p-12\). Substitution gives the normalized
point test with the multiplier \(h_1^3v^{2z_p-12}\).
The \hyperlink{proof.weighted-marked-period-reduction}{marked-period
calculation} gives orthogonality to \eqref{eq:weighted-line-false-space}.

\paragraph{Character selection for the normalized rank-one test.}
\teamanchor{proof.weighted-rank-one-character-test}%
Keep the same pair and any trial stage character \(\psi\).
Write \(h_1\) for the number of classes of \(U(1)\) at its chosen
level. The \hyperlink{proof.weighted-rank-one-depth-reduction}
{depth calculation} gives a fixed nonzero \(t_p\) and, for
each embedding \(a\) above \(\ell\),
a rank-\(12\) indicator and monomial \(Z^\alpha\) of degrees
\(m_\tau=c_p(\tau)-z_p\). Let \(s_\alpha(g)\) be its kernel at the finite
argument \(g\), with the vacuum factor \(v^{12}\) and with
the coefficient normalization
\(\eta^{\sum_\tau m_\tau}\prod_\tau m_\tau!/\prod_i\alpha_i!\).
Here \(\eta\) is the scaled jet parameter. At \(g=1\) this is
the depth coefficient in the asserted normalization, since an
unscaled derivative multiplies a Taylor coefficient by
\(\prod_i\alpha_i!\). Thus
\(\lvert a(s_\alpha(1)/t_p)\rvert_\ell\ge\ell^{-P_\ell}\).

Choose \(z\) inverse to the representative of the identity
class and use Fourier inversion on the finite torus quotient.
\teamanchor{proof.selected-toric-ratio}%
The class quotient of \(U(1)\) is a finite
abelian group \(C\). Each character of \(C\) lifts to a
weight-zero character, tame on the chosen places and
unramified elsewhere. For each character \(\chi\), form the
average
\[
 B_\chi=\frac1{h_1}\sum_{c\in C}
             \chi(\det(g_cz))\,s_\alpha(g_cz)
\]
on the chosen representatives \(g_c\). Orthogonality gives
\(\sum_{\chi}B_\chi=s_\alpha(1)\). The ultrametric inequality
selects \(\chi\) with
\(\lvert a(B_\chi/t_p)\rvert_\ell\ge\ell^{-P_\ell}\),
including when \(\ell\mid h_1\), since the factor \(1/h_1\)
already enters the Fourier identity.
In the oscillator kernel the source splitting factor is
\(b(\det g)^{-1}\). Replacing \(b\) by \(b/\chi\) on the
rank-\(12\) block supplies precisely the character in the sum.

Let \(\mathcal X\) be the finite group of the permitted
weight-zero characters on the chosen places. Write \(A_\phi\)
and \(B'_\nu\) for the two fixed untwisted algebraic parts of
the flat pairs of ranks \(4\) and \(2z_p-20\), with characters
\(\phi,\nu\in\mathcal X\). Let \(A_2(\psi)\) be the analogous
algebraic part of the fixed ramified rank-\(4\) pair, so
\(\rho_{q_2}(\psi)=A_2(\psi)/A_2(1)\). Use the same normalized
point form above for \(\chi=\phi\nu\).
The \hyperlink{proof.weighted-rank-one-point-test}{four-block pairing}
with the unscaled full kernel \(K_\psi(g)\) gives
\[
 h_1^3 v^{2z_p-12}\langle\Xi,K_\psi(g)\rangle
 =\frac{\prod_\tau m_\tau!}{\prod_i\alpha_i!}
       A_\phi B'_\nu A_2(\psi)\,
                      K_{12,b/\chi,\alpha}(g),
\]
where \(K_{12,b/\chi,\alpha}\) is unscaled.

Now \(F_\psi=v^{2z_p}\eta^{\sum_\tau m_\tau}\sum_{c\in C}K_\psi(g_cz)\),
since class translation preserves the unweighted sum. Substitution
in the pairing identity cancels \(v^{2z_p-12}\), leaves \(h_1^{-1}\),
and gives exactly
\[
 \frac{h_1^2\langle\Xi,F_\psi\rangle}{\rho_{q_2}(\psi)}
                  =A_\phi B'_\nu A_2(1) B_\chi .
\]
Choose \(V_{jp}\) before any embedding by
\[
 V_{jp}^{|\mathcal X|}
   =\prod_{\nu\in\mathcal X}
         t_p A_2(1) A_\nu B'_\nu .
\]
Every factor is nonzero. For fixed \(\chi\), the products
\(t_p A_2(1)A_{\chi/\nu}B'_\nu\) have that same total product.
Their largest absolute value at \(a\) is at least \(|a(V_{jp})|_\ell\).
Use the corresponding two auxiliary characters in the point
test. Each complex conjugate of \(V_{jp}\) is bounded by the product
of the uniform archimedean bounds for the three flat parts and
\(t_p\). Their combined logarithmic cost is
\(O_{d,\varepsilon}(fmb/\kappa)=o(B_0)\), using \(m^2b\le4a\).
This proves \eqref{eq:weighted-rank-one-test} on either reading
of the same \(\psi\). The characters and monomial may vary
with the reading, while \(V_{jp},\psi\) and the ramified pair
remain fixed.

Multiply the two inequalities \eqref{eq:weighted-rank-one-test}.
The product of the pairings, with the second conjugated, equals
\(\|F_\psi\|^2\langle\Xi_{j_\iota},P_{\mathbf C F_\psi}
 \Xi_{j_\iota\circ\operatorname{conj}}\rangle\). Write
\(J_{jp}(\psi)=h_1\langle\Xi_{j_\iota},P_{\mathbf C F_\psi}
 \Xi_{j_\iota\circ\operatorname{conj}}\rangle\).
The two tests give \(J_{jp}(\psi)\ne0\).
The ratios \(\rho_{q_2}(\psi)\) are real. Hence
\[
 \left|j_\iota\left(V_{jp}\overline{V_{jp}}
          \frac{\rho_{q_2}(\psi)^2}{h_1^3\|F_\psi\|^2}\right)\right|_\ell
     \le \ell^{2P_\ell}|j_\iota(J_{jp}(\psi))|_\ell.
\]
Use the bound with \(J_{jp}(\psi)\) and multiply by \(h_1^3 I_{jp}\),
by the unit power of the conductor norm and by
\(\rho_{q_2}(\psi)^{-2}\). The first factor is integral
and the last has local logarithm at most \(2v_\ell\) whenever the
trial character satisfies the ramified inverse-ratio estimate with
allowance \(v_\ell\). The
\hyperlink{proof.weighted-rank-one-norm}{rank-one norm formula}
identifies \(\rho_p(\psi)^{-1}\) with
\(\|F_1\|^2\|F_\psi\|^{-2}\) times that conductor power.
We obtain
\begin{equation}\label{eq:weighted-rank-one-ratio}
 \log|j_\iota(A_{jp}/\rho_p(\psi))|_\ell
       \le\log|j_\iota(J_{jp}(\psi))|_\ell
                           +2P_\ell\log\ell+2v_\ell .
\end{equation}

The factorization of \(\Gamma_j(\psi)/\Gamma_j(1)\) has
\(\kappa/2\) such rank-one factors and \(5m\) ramified factors, all squared,
and a conductor norm power of absolute value one at each reading away from its conductor.
The rank-one factors occupy
\(7m/2<z\le7m/2+\kappa/2\) in the unsigned list. The other factors
come from the first \(7m/2\) places in that list and the two signed
lists of lengths \(m\) and \(m/2\). Put
\[
 K_\Gamma=\prod_{j,p} A_{jp}^{\,2},\qquad
 Q_\Gamma(\vartheta)=\prod_{j=1}^m
            \frac{\Gamma_j(1)}{\Gamma_j(\vartheta^j)} ,
\]
with \(p\) ranging over the sharp pairs in \(K_\Gamma\).

\section{Determinants of the realized chains}
\label{sec:weighted-chain-norms}
\paragraph{The realized reversals in the source triangle.}
\teamanchor{proof.weighted-grid-kernel-reversal}%
Apply reversal to the extended source tests of the first commutation.
Let their ranks be \(n_0,n_1\) and their finite matrix datum be \(D\) over
\(R_*=\mathcal O_E/\mathfrak m\). Set
\(u=\overline{\alpha_f\varpi_\mathfrak m}/
       (\alpha_f\varpi_\mathfrak m)\), with \(\varpi_\mathfrak m\)
the prescribed finite generator. On the two finite half-spaces
the normalized adjoint of a matrix map exchanges its two
polarizations. Conjugation first passes to the opposite
source form, with a finite multiplication by a unit of
norm minus one and the conjugated polynomial. On returning
by the adjoint map the same unit occurs as the change of
Fourier variable. The identity \(c_0^{-1}=-\bar c_0\)
for the fixed unit \(c_0\) of norm minus one shows that
the resulting primitive character is the original
\(\psi_\mathfrak m\). At a split pair the scaled vacuum
support on the second half has now been moved by \(u\);
the two factors in \(u\) are the conjugate and original
scales of this support. Off the modulus the factors from
the fixed Weil scale are included in \(u\) in the
same way.

For a point indicator at \(A\) the adjoint coordinates
carry its finite translation to the modulation
\(\psi_\mathfrak m(\operatorname{tr}(YA))\), in the
transposed variables. This follows from the Heisenberg
pairing of those two polarizations.

\teamanchor{proof.shared-residue-box-norm}%
In a split integral box of mass one with \(a\) entries over a residue
ring \(R\), the point indicator has squared norm \(|R|^{-a}\), the
measure of its coset. A character times the whole box indicator has
squared norm one. Thus a unitary change carrying the point indicator
to a scalar times that character has squared scalar modulus
\(|R|^{-a}\). Here \(R=R_*\) and \(a=n_0n_1\).
The adjoint between the rational Hom spaces identifies the rational
Heisenberg operators, so the
\hyperlink{proof.shared-rational-theta-functional}{rational summation functionals}
agree up to a scalar. This scalar has modulus one by the
\hyperlink{proof.shared-theta-mean-square}{mean-square identity} on
their unit vacua in probability Haar.

At infinity the conjugation and adjoint carry a matrix
coordinate to its signed transpose, so a polynomial
is changed to the signed transpose \(P^\natural\) of
its coefficientwise conjugate. In particular vacuum
moduli introduce no further twist-dependent factor.
Linearity in the functions on the residue quotient gives
\[
 \overline{K_{D,P}(g,h)}
  =\tau_\vartheta K_{\widehat{\bar D},P^\natural}(h,gu),
 \qquad |\tau_\vartheta|^2=|R_*|^{-n_0n_1}.
\]
The determinant characters exchange positions, with the same
signs as the two original groups.

\paragraph{The real entry of a reversed edge.}
\teamanchor{proof.weighted-grid-reversed-entry}%
For a polynomial \(Q\), write \(\ell_\infty(Q)\) for its matrix entry
between the two selected real lines of the one-edge oscillator quotient,
with the edge's determinant characters and measures. The
\hyperlink{proof.weighted-grid-real-contraction}{one-edge oscillator
quotient} gives the factorization and the nonzero entry
\(\ell_\infty(P_{\rm edge})\) of the joint harmonic. With the finite
test fixed, replacing \(P_{\rm edge}\) by \(Q\) multiplies the pairing by
\(\ell_\infty(Q)/\ell_\infty(P_{\rm edge})\). If \(Q\) is represented on
the selected line by convolution by \(\alpha_\infty\)
on the other group, the ratio is
\[
 \int \alpha_\infty(x)\,\overline{e'(x)}/e'(1)\,dx,
\]
where \(e'\) is the prescribed lowest-vector coefficient.
The opposite matrix entry conjugates this scalar.

For the actual reversal use the transported harmonic
\(P^\natural\) on the reversed edge. The signed transpose
and coefficient conjugation interchange the mixed-sign
Laplacians of the two real actions. They exchange the
paired compact types, with the reversed compact order
on the contragredient argument. They send the nonzero
joint highest line to the corresponding joint highest
line in those orders. Thus \(P^\natural\) has nonzero
matrix entry. Using the chosen generator of that same
line changes the reversal by a fixed nonzero real-place
normalization, independent of the finite test, points
and twist.

For the adjoint companion in \(V\), the reversed square has
equal intermediate ranks and the same weight and character
product, so the complementary integral has \(e=0\).
Its finite identity uses the same \(p^+\). Write \(N_0,N_1\) for the
ranks at lengths \(n,n+1\), and \(b\) for the new block size. The
test \(p\) has size \(N_1\times N_0\), and \(p^+\) averages over
the block \(S\) of size \(N_1\times b\). With the raw Fourier sum
using the positive trace character, the transform of \(\overline{p^+}\) at
\(\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)\) is
\(1_{C=0}\widehat{\bar p}(-A)\psi(\operatorname{tr}D)\).
This is the trace expansion of the block product and orthogonality
of the average over \(S\). With \(C=0\) and the other blocks fixed,
the function \(f(D)\) from the paired kernel satisfies
\(f(gD)=\chi(\det g)f(D)\) by the left action of \(\operatorname{diag}(I,g)\).
Thus \(f(D)=\chi(\det D)f(I_b)\) on invertible \(D\). If one
component of \(D\) is singular, its left stabilizer realizes every
determinant there and forces \(f(D)=0\). Indeed the ring
\(R_*=\mathcal O_E/(\mathfrak M Q_\vartheta)\) is squarefree in \(V\).
The residue characters are nontrivial at \(\mathfrak M\) because
\(\omega^{n+1}\ne1\) at each fixed place, and at \(Q_\vartheta\)
because \(\vartheta^{n+1}\) retains its conductor.
The corner sum with the factor \(\psi(\operatorname{tr}D)\) is therefore
\(G_b f(I_b)\), where the \hyperlink{proof.residue-determinant-fourier}{finite
matrix transform} at \(I_b\) with \(\xi=\chi^{-1}\) gives
\(|G_b|^2=|R_*|^{b^2}\). In the transformed sum the free block is
\(B\) of size \(N_0\times b\). Returning to the average over \(B\)
adds the factor \(\#\{B\}=|R_*|^{bN_0}\). Thus the reversed comparison
uses \(|G_b\#\{B\}|^{-2}=|R_*|^{-b(b+2N_0)}\). The translations from
the two reversals move through the intervening upward lift up to
its unitary determinant phase. Taking adjoints of the reversed
edges gives a factor of squared modulus \(|R_*|^{-N_0N_1}\) for
the first reversal and \(|R_*|^{N_1N_2}\) for the inverse second
reversal. Thus the scalar \(t_{i,n}\) in the companion has squared
modulus a fixed multiple of
\(|R_*|^{N_1(N_2-N_0)-t(t+2N_0)}=|R_*|^{t^2}\), since
\(N_1=N_0+t\) and \(N_2=N_0+2t\) in \(V\).
The real type convolutions are fixed in the twist. In detail, one
first writes \(\langle d_{i,n}a_{i,n+1}^*x,y\rangle\) as a multiple
of the pairing of \(a_{i,n+1}^*x\) with the reversed lift of
\(R(u^{-1})y\). Move the upper adjoint to the other argument, commute
the two lifts by the reversed rule, move the central translation
through the lower lift, then reverse the remaining left edge back.
This gives \(t_{i,n}\langle d_{i,n+1}x,a_{i+1,n}y\rangle\).

\paragraph{Injectivity along a forward chain.}
\teamanchor{proof.weighted-forward-chain-injectivity}%
In either triangle the forward square law is
\[
  q_n a_{i+1,n}d_{i,n}
    =\frac{q_{n+2}}{\overline{s_{i,n}}}d_{i,n+1}a_{i,n+1},
\]
with the reciprocal of zero read as zero. The
\hyperlink{proof.weighted-sharp-base-injectivity}{first-arrow Gram
calculation} gives \(d_{i,0}a_{i,0}e_i=e_{i+1}B_i\) with
\(B_i\) injective on the full stated base, including the deep
core in \(Z\).

Write \(s_i^{(n)}\) for the product of the first \(n\) forward
square factors in row \(i\). The identity
\[
 M_{i+1,n}d_{i,0}a_{i,0}
   =\frac{q_{n+1}}{q_1q_0\overline{s_i^{(n)}}}d_{i,n} M_{i,n+1}
\]
starts at \(n=0\) with \(M_{i,1}=q_0a_{i,0}\). Multiplying by
\(q_n a_{i+1,n}\) and using the square law gives the next case.
Apply the identity to \(e_i y\) for a nonzero base form \(y\).
The left side is \(M_{i+1,n}e_{i+1}B_i y\), nonzero by injectivity of
the shorter chain. Starting with \(M_{i,0}=I\), this proves both
injectivity of \(M_{i,n+1}e_i\) and nonvanishing of the forward
product \(s_i^{(n)}\) on the range used.

\paragraph{The Gram recurrence in \(V\).}
The adjoint companion is
\(\langle d_{i,n}a_{i,n+1}^*z,y\rangle
 =t_{i,n}\langle d_{i,n+1}z,a_{i+1,n}y\rangle\).
The forward factor \(s_{i,n}\) contributes the ramified ratios from
one square. The reversed square used for \(t_{i,n}\) has \(e=0\).
Including the finite reversal factors, \(|t_{i,n}|^2\) is a fixed
multiple of \(|R_*|^{t^2}\), so \(t_{i,n}\) contributes no ramified
ratios.
Write \(t_i^{(n)}\) for the product of the first \(n\) adjoint factors.
Then
\[
 \langle z,a_{i,n}M_{i,n}e_i y\rangle
   =t_i^{(n)}\langle d_{i,n}z,M_{i+1,n}e_{i+1}y\rangle.
\]
The case \(n=0\) is first-arrow adjunction. In the next case move
\(a_{i,n+1}\) to the first argument, use the identity at \(n\) and
then the adjoint companion, with \(q_n a_{i+1,n}M_{i+1,n}=M_{i+1,n+1}\).
Take \(z=a_{i,n}M_{i,n}e_i y\) for a nonzero base vector \(y\).
Chain injectivity gives a positive left side, so \(t_i^{(n)}\ne0\).

The first-arrow Gram form is
\(q_0\langle a_{i,0}e_i x,a_{i,0}e_i y\rangle\) on the good
base forms. Write \(S_i\) for its operator.

\paragraph{The determinant of the chain.}
Pairing the two images under
\(M_{i,n+1}\) and using both induction formulas reduces their pairing
to that for \(M_{i+1,n}\) on \(B_i x,y\), multiplied by
\(q_nq_1q_0\cdot t_i^{(n)}s_i^{(n)}/q_{n+1}\). Thus the full Gram form on
\(W\) for the weighted chain in row zero is that of
\(S_0\cdots S_{m-1}\), times
\(\bigl(q_0q_1^m/q_m\bigr)\prod_{i=0}^{m-1}t_i^{(m-i-1)}s_i^{(m-i-1)}\).
The cost of the latter product of square factors is at most
\(\sum_i (m-i-1)\le m^2\) squares. This recurrence takes determinants
of the product without a choice of a common eigenbasis.

The first-arrow calculation gives the precise determinant ratio
\[
  \det S_{j-1}
    =\left(\frac{C_{j-1}}{A_j\Delta_\vartheta}\right)^R
                     \lambda_j(\vartheta^j).
\]

\paragraph{The terminal level in the chain norm.}
\teamanchor{proof.weighted-chain-level-index}%
The class-sum Gram form is the weighted triangle Gram form times the
final weight dimension and the index of the last restriction level \(J_m\).
At a new place with residue field of size \(q\), the block sizes
of its parabolic are \(r,t,\ldots,t\) with \(m\) blocks of size
\(t\). Each strictly upper block is arbitrary, so its unipotent
order is \(q^{e_m}\), where \(e_m=mrt+\binom m2 t^2\).
Writing \(G_u(q)=|{\rm GL}_u(\mathbf F_q)|\), the local index is
\[
 \frac{G_{r+mt}(q)}{G_r(q)G_t(q)^m q^{e_m}}.
\]
The \hyperlink{proof.weighted-auxiliary-local-mass}{single-lift Gram calculation}
gives the local factor \(G_{r+t}(q)/G_t(q)\) of
\(\Delta_\vartheta\), before division by the residue denominator.
The triangle weight \(q_n\) acquires \(G_{r+nt}(q)\) at this place.
All \(m\) powers of the trial twist have the same level modulus, so
\[
 [K_{\rm full}:J_m]=C\operatorname N(Q_\vartheta)^{-e_m}
                  \Delta_\vartheta^{\,m}\frac{q_m}{q_0q_1^m},
\]
with \(C\) fixed by the untwisted chosen places. Hence the
weight product cancels on the realized chain, leaving a conductor power
that is a unit away from \(Q_\vartheta\). Both recurrences use the same
descent datum at each node. Combining the level index, the terminal
coefficient dimension and the first-arrow determinants gives
\[
  Z_\vartheta=|c_\vartheta|^R
                      \prod_{j=1}^m\lambda_j(\vartheta^j),
  \qquad Z_\vartheta\ne0.
\]
Apart from that conductor power and a fixed constant, \(c_\vartheta\)
is the square-factor product.

\teamanchor{proof.shared-square-valuation}%
Relative to the untwisted value, a squared factor from a square
contains at most \(t\) squared inverse ramified ratios and a power
of \(\operatorname N Q_\vartheta\). At a reading with
\(\ell\nmid\operatorname N Q_\vartheta\), the conductor power is a
unit. If each charged inverse ratio has local logarithm at most
\(v_\ell\), \(s\) squares contribute at most \(2st v_\ell\) to
the logarithm of the squared inverse product. The chain uses
\(s\le m^2\). Dividing its squared bound by two gives
\begin{equation}
\label{eq:weighted-unsquared-chain}
 \log|j_\iota(|c_1/c_\vartheta|)|_\ell\le m^2t v_\ell .
\end{equation}

Fix the product of the untwisted compressed determinants
\[
 D_0=\prod_{j=1}^m d_j(1),\qquad
 \log|\sigma D_0|\le 2RrmB_0 \quad\text{for every }\sigma .
\]

\section{Endpoint periods and a completion of the rows}
\label{sec:weighted-endpoint}
\paragraph{Endpoint period maps.}
\teamanchor{proof.weighted-completion-period}%
Write \(\mathcal H_0\) for the full principal-level space on \(Y_0\)
and \(\mathcal H_{\rm c}\) for the prescribed core forms on
\(Z_{0,0}=Y_0\perp\langle1\rangle\). Let \(\mathscr F\) be the level
space on the definite end of the core column. Write
\(S\colon\mathscr F\to\mathcal H_{\rm c}\) for its fixed
untwisted descent. It is onto by the
\hyperlink{proof.weighted-endpoint-first-path}{transpose calculation}
below.

For each real translate \(a_\infty\) let \(r_{a_\infty}\colon\mathcal H_{\rm c}\to
\mathcal H_0\) represent the bordered restriction pairing by Riesz
duality. Write \(K\) for the chosen principal level on \(Y_0\) and
\(K^{\rm deep}\) for the level of modulus \(\bar\pi_G^{b_1}\) there.
The restriction identity against a test of the twisted bottom level
uses the same \(r_{a_\infty}\). Indeed, for \(k\in K\) choose \(v\) supported
at the chosen places with reduction inverse to \(k\) at depth \(b_1\).
Then \(v\) fixes the test, since it is principal modulo the chosen
places and is trivial on the twist places. The element \(kv\) lies
in \(K^{\rm deep}\), so its block image fixes the core form. By
simultaneous finite translation in the period, replacing the test by its \(k\)-translate
does not change the period. Averaging over \(K\) gives the asserted
pairing against \(r_{a_\infty}\), independent of the twist. Put \(Q_{a_\infty}=r_{a_\infty}S\).

Write \(T_\vartheta\) for the final-level chain on \(\mathcal H_0\),
with restriction \(\Theta_\vartheta\) to \(W\). At \(Y_m\) let
\(K_{\rm full}\) be the full integral terminal level. Write
\(K_\vartheta^{\rm pr}\) for its subgroup with identity
reduction at the chosen and twist places, in the specified
split coordinates. Write \(K_\vartheta^{\rm res}\) for the
subgroup with identity reduction at the chosen places and
upper block triangular reduction at the places of \(Q_\vartheta\),
with block sizes \(r,t,\ldots,t\) and \(m\) blocks of size \(t\).
The latter is the restriction level used in the
\hyperlink{proof.weighted-chain-level-index}{chain norm}.
Its tame character on an element with diagonal blocks
\(k_{ll,w}\) is
\(\prod_{w\mid Q_\vartheta}\prod_{l=1}^m
  \vartheta_w^l(\det k_{ll,w})\), trivial on
\(K_\vartheta^{\rm pr}\).
The initial path identity, exchanges and normalization of the
last path give
\begin{equation}
\label{eq:weighted-completion-period}
   [K_{\rm full}:K_\vartheta^{\rm pr}]\int\Delta_{h,v}\,
        T_\vartheta(Q_{a_\infty}\phi)
     =\frac{\alpha_{a_\infty}}{c'_\vartheta}
         \mathcal E_\vartheta(\Delta_{h,v},\phi).
\end{equation}
The integral takes the automorphic realization of the algebraic
form at level \(K_\vartheta^{\rm pr}\), with \(\Delta_{h,v}\)
the dual-weight class delta test at \(h\) of value \(v\).
The determinant uses the class sum at \(K_\vartheta^{\rm res}\).
Both levels use the same lift at a given adelic argument. The denominator
\(c'_\vartheta\) is independent of the real translate, whose scalar is
\(\alpha_{a_\infty}\).

\paragraph{The first path and its level weights.}
\teamanchor{proof.weighted-endpoint-first-path}%
The weighted lift with the inclusion datum and the descent on the
first column of a grid use the same kernel. Their transpose identity
follows by Fubini in the bilinear pairing of a form and its conjugate
type, with the factor \(q_j\) on each arrow. Each endpoint image
after a nonempty sequence is fixed by the kernel of reduction in
its triangle ring. The inclusion datum is fixed there on either
side, since both determinant characters are trivial on this kernel.
In \(Z\) take the actual untwisted ring of depth \(b_1\). The core
descent maps its terminal principal-level space to the bottom
principal-level space. If a bottom vector annihilates the image, test
the transpose identity with the conjugate of its upward image at the
terminal level. The resulting pairing is the squared norm of the
upward image. The
\hyperlink{proof.weighted-forward-chain-injectivity}{forward chain
induction} applies to the full deep base in \(Z\) with triangle
ring \(\mathcal O_E/\mathfrak b\), so the upward chain is injective.
Thus the bottom vector is zero, proving surjectivity of \(S\)
on the full core space.

For the initial path put \(R=\mathcal O_E/(\mathfrak bQ_\vartheta)\).
In the grid let \(I_{z,a,b}\) be the index of the residue subgroup at
node \((a,b)\). This subgroup is trivial on the first column of \(V\).
In \(Z\) and off the first column of \(V\) it is the kernel of reduction
to \(\mathcal O_E/\mathfrak b\). Thus \(I_{1,a,b}\) and
\(I_{0,a,b}\) for \(a>0\) are independent of the twist. On the first
column of \(V\), the ratio \(q_j/I_{0,0,j}\) is independent of the
twist by reduction of matrices from \(\mathfrak bQ_\vartheta\) to
\(\mathfrak M Q_\vartheta\). At a truncated discrete valuation ring
the kernel consists of all matrices congruent to the identity at the
smaller depth. Its size is the corresponding residue cardinality to
the power \(N^2\) at a node of rank \(N\). On the first column of \(Z\)
the two orders are equal.

Expand the two first-column descents by pulling back their respective
inclusion data to \(R\), and then summing point indicators. The
coefficient is either zero or one. The matrices on the twisted edges
have left inverses because they reduce to the inclusion at every maximal
ideal and hence split over each local factor of \(R\). The sum has
at most \(|R|^{(2n_m)^2(2m)}\) terms. Let \(\Phi\) be this sum as a
linear functional on functions of tuples. If \(g_p\) acts at node
\(p\) and a matrix on edge \(p\to q\) changes to
\(g_q^{-1}Xg_p\), the character of the edge is evaluated at
\(\det(g_q)/\det(g_p)\). Write \(\eta(g)\) for the product of these
unitary factors over the two legs. Initially \(\Phi\) has the required
covariance for the residue subgroup at every node because reductions
to the triangle rings act trivially there.

Choose one representative \(t_x\) for each tuple of cosets of these
subgroups at the \(2m\) nonterminal nodes. At the bottom node of
\(Z\), use the block extension of the chosen bottom representative
in \(V\). Keep the former coset index in the sum so its multiplicity
is retained. At the terminal nodes take the identity. For a function
\(F\) of the tuple write \(A_gF(X)=F(g\cdot X)\), and put
\(\Lambda_0(F)=\sum_x\eta(t_x)\Phi(A_{t_x^{-1}}F)\). To check
covariance, permute the cosets by an admissible family \(g\). The
error \(t_{gx}^{-1}gt_x\) lies in the level at each node. At the
modified bottom node of \(Z\) this holds because the error in \(V\)
is the identity and both lifts are the same block extension there.
The character of this error cancels against the changed coefficient
\(\eta(t_{gx})\). Thus \(\Lambda_0(A_gF)=\eta(g)\Lambda_0(F)\). The
coefficient in each term is a root of unity. This second sum adds at
most \(2m\) tuple powers, giving order \(4m\) in the compact model.

In the actual bilinear period at the bottom, simultaneous translation
in the two groups by \(k\) and \(k\perp1\) preserves the integral
for every real translate. Interior translations on each leg cancel,
leaving exactly \(\eta(t_x)^{-1}\) on the term read at \(t_x^{-1}\).
Hence the coset sum contributes the product of the \(2m\) vertex
indices. This converts the weight product from the expansion into
\(\prod_{j<m}(q_j/I_{0,0,j})\), a fixed constant. At the terminal
principal level \(K_\vartheta^{\rm pr}\)
the finite index is \(q_m\). The stage periods put \(I_{0,0,m}\) on
the test form before using the two grid paths. Converting this last
factor to \(q_m\) adds \(q_m/I_{0,0,m}\). The initial identity
therefore holds with \(C_0=\prod_{j=0}^{m}(q_j/I_{0,0,j})\), with
all the \(q_j\) here taken on \(V\). Insert the twist-free bordered
Riesz map \(r_{a_\infty}\) and the core descent \(S\), and transpose
the \(V\)-leg. This gives the left side of
\eqref{eq:weighted-completion-period} with \(Q_{a_\infty}=r_{a_\infty}S\)
and the right side \(C_0\mathscr P_0\). The datum \(\Lambda_0\) is
independent of \(a_\infty\).

\paragraph{Pointwise transport through the off-diagonal squares.}
\teamanchor{proof.weighted-endpoint-grid-transfers}%
\teamanchor{proof.principal-global-flip}%
\teamanchor{proof.weighted-endpoint-pointwise-transport}%
Between the exterior nodes \((a,b+1)\) and \((a+1,b)\), the old path
goes through \((a,b)\) and the new path through \((a+1,b+1)\).
The complementary identity moves the descent past the lift by
replacing the smaller intermediate group with the larger one in
the integrated kernel, at every pair of exterior arguments.
For an off-diagonal square with corner \((a,b)\), the two intermediate
ranks differ by \(2t\). At offset zero the negative count in either
grid depends only on \(b\) and is \(\lfloor(m-b+z)/2\rfloor\).
Indeed, the only negative entries are the stem positions with
\(b<A\le m-1+z\) and \(A+b\) odd. This verifies the signed sum
condition. The exterior rank is at least \(2(r+z+t)\), and each
exterior node has at most \(r+z\) negative signs. Since \(t>r+z\),
the rank is at least twice the negative count plus two. The total
rank is at most \(4n_m\) and
the weight \(w_{a+1}+w_{b+1}\) exceeds \(2n_m\). The floor and ceiling
in \(V\) add to half the total rank because the two ranks have the
same parity. The two products in \(Z\) have integral halves. In
the square rule this gives
\(\nu^{-1}=\mu^0_{a+1}\mu^0_{b+1}\vartheta^{l}\), where \(l=b+1\)
for \(V\) and \(l=a+1\) for \(Z\). The residue exponent of
\(\omega\) at chosen places is \(a+b+2\le 2m\), and the twist is
nontrivial at its places by the \(m\)-fold condition.
Use the
\hyperlink{proof.weighted-grid-real-transport}{pointwise complementary-period identity}
with \(e=t\) on the finite functions of modulus
\(\mathfrak M^{b_1} Q_\vartheta\). Its arbitrary residue depth
covers both grids, including the ordinary \(V\)-square of the
diagonal move.

Let \(\mathcal V_0(a_\infty)\) be the real test on the initial
path. Move the right translate on the core form into the adjacent
real Weil vector by covariance of its theta kernel. This uses the
same real action at every twist, since \(\vartheta\) has weight zero.
At each square let \(T_\square\) be the small-to-large real map
from the pointwise identity. The zero-slice extension uses fixed
Schwartz factors of value one. The top construction uses the
fixed compact chart and bump and tensors with its fixed
determinant vector. The real cone maps have positive exponents
along this descent to \(e=t\). Their estimates give continuity
in the Schwartz topology. Thus \(T_\square\) depends only on the
real data of the square. The finite Tate factors remain in the
normalized comparison scalar \(c_\square(\vartheta)\), whose
squared modulus is the fixed multiple of \(\Pi_{\nu,S}(t)\)
in the complementary identity.

Use \(T_\square\otimes 1\) on the whole real test, with the other
edges as tensor factors. First take a finite sum of decomposable
real tests. At fixed exterior arguments and fixed finite tuple,
the spectator factors come out of the integral over the square
intermediate group. The finite tuple map below then extends
linearly over the partner graph with the same \(T_\square\) on
every term. The primitive-support estimate in the
\hyperlink{proof.weighted-grid-primitive}{split model} bounds
the absolute intermediate integral by a Schwartz seminorm
times a power of the exterior heights. It applies to the
complete column and row stacks of the partner data.
To pair at an exterior node, integrate the prefix of the leg
from its initial form. The
\hyperlink{proof.weighted-grid-real-contraction}{one-edge first-occurrence calculation}
applies in the traversed orientation to each pure Schwartz
factor. The output is a smooth cusp form of the prescribed
type. The theta kernel's derivative bounds and the
zero-constant-term rapid decay estimate bound its rapid-decay
seminorms by Schwartz and input cusp seminorms at the fixed
finite level. These estimates justify Fubini at the
intermediate group and the adjacent exterior node. Rapid decay
also bounds the paired border integral. A short vector in the
smaller lattice is still short in the larger lattice of the
block embedding, and a fixed translate changes the height
bound by a constant. For each fixed finite tuple this gives
continuous multilinear bounds on pure tests and hence continuous
linear periods on the Schwartz space of the direct sum. Density
of finite sums of pure tests gives the same identities for
arbitrary real tests. The seminorm bounds may depend on the tuple.
All tuples use the same real map and scalar in the pointwise identity.

The finite move on the actual tuple sums uses the following direct
description. For matrices \((X,Y)=(X_k,Y_k)\) in the partner graph
give the pair coefficient \(\chi(\det k)/|\mathrm{GL}_b(R)|\), with
\(b\) in this formula the smaller intermediate rank, and give all
other pairs coefficient zero. Completions of a pair differ by a
determinant-one block shear, so the coefficient is well defined. For
fixed primitive \(Y\), sum over its orbit \(Yg\) with weight
\(\chi(\det g)^{-1}\). The two partner sums then give the pointwise
square rule with this graph coefficient. Indeed each of the
\(|\mathrm{GL}_b(R)|\) replacements gives the same product of
weights and kernel values. If a block of \(Y\) has a left inverse,
the opposite block of \(X\) does as well. To see this, reduce at each
maximal ideal and use \(\ker X=\operatorname{im}Y\): a vector in
the kernel of the opposite block would give a vector of
\(\operatorname{im}Y\) with zero projection on the original
primitive block. That projection is injective on
\(\operatorname{im}Y\). Full column rank in all residue fields
gives a left inverse over \(R\).

Use one representative for each right \(\mathrm{GL}_b(R)\)-orbit of
\(Y\). Retaining this representative and multiplying its graph
coefficient by \(|\mathrm{GL}_b(R)|\) gives the same functional as
keeping the average. This follows by averaging over the admissible
change of basis at the removed node, extended by one on the extra
line in a diagonal move. The action is free on the primitive
frames. Under exterior changes \(g\), new-row change \(f\) and
old-column change \(v\), the completion changes from \(k\) to
\(g^{-1}k\operatorname{diag}(v,f)\). The character of its determinant
is exactly the quotient of the new and old edge characters.
Consequently the new functional has the required covariance and
root-of-unity coefficients. The two new matrix variables add at
most two to the tuple order. The finite split matching at depth
\(b_1\) uses this graph over \(R\).

At stage \(j\) move the last vertical descent past the \(j\) lifts
in each grid. Apply the square rule with all other edges fixed and
with the complementary pairing as the linear functional. These
\(2j\) moves raise the order by \(4j\) and use \(2j\) square
products. What remains is the pair of descents to the diagonal
\((j,j)\). There is an isometry
\(Z_{j,j}=V_{j,j}\perp L_j\), with line sign \((-1)^j\), by the
negative counts and the actual diagonal basis identifications. In
the off-diagonal position the groups \(Z_{j,j+1}\) and \(V_{j+1,j}\)
are identified by a relabeling, since they have equal negative
counts and the same even rank \(N_j=r+(2j+1)t\). Use this common
group for the seesaw. At the old diagonal the \(V\)-rank is odd:
adding the line preserves the ceiling of half the rank. Thus the
kernel on the \(Z\)-edge leaving that diagonal splits into the
corresponding untwisted \(V\)-kernel and the kernel from \(L_j\) of
line character one. At the new diagonal the floor increases by one.
The new twisted \(V\)-kernel is multiplied by the kernel to
\(L_{j+1}\) of line character \(\upsilon\). At the common even-rank
group the twisted and untwisted characters differ by
\(\vartheta^{j+1}\). This twist enters the line reversal only through
a unitary determinant factor at the line argument.

\paragraph{The normalized reversal on the diagonal line.}
\teamanchor{proof.weighted-endpoint-line-reversal}%
Fix \(j<m\). Use the identification of \(Z_{j,j+1}\) with
\(S=V_{j+1,j}\) on both kernels. Write \(N=N_j\) for its rank,
\(s_i\) for its signs, and \(\epsilon=(-1)^{j+1}\). The old and
new lines are \(L_{-\epsilon}\) and \(L_\epsilon\), respectively.
Use \(R=\mathcal O_E/\mathfrak m_\vartheta\) with
\(\mathfrak m_\vartheta=\mathfrak b Q_\vartheta\), and write
\(\lambda\) for its finite idele generator, equal to one off the
support \(A\) of the modulus. This support is disjoint from its
conjugate. Put \(u=\overline{\lambda\alpha_{\rm W}}/
(\lambda\alpha_{\rm W})\), \(k=(1,u^j)\) and \(b,a'\) equal to the
horizontal and vertical edge characters on \(S\). Denote the
modulus kernel by \(K^{U,V}_{a,b}[\Psi,P](g,h)\), with character
multiplier \(a(\det h)b(\det g)^{-1}\) on the underlying Weil
action on \(\operatorname{Hom}(U,V)\). There are a primitive
additive character \(\psi\) of \(R\) and an \(f_j=f_j(\vartheta)\ne0\)
such that, for each \(g\in U(S)(\mathbb A)\), column \(v\in R^N\)
and polynomial \(P\),
\begin{align}
 K^{L_{-\epsilon},S}_{1,b}[\mathbf 1_v,P](k,g)
 &=
 f_j\sum_{y\in R^{1\times N}}\psi(\operatorname{tr}(yv))\,
 K^{S,L_\epsilon}_{a',\upsilon}[\mathbf 1_y,P^\vee]
       (g,(1,u^{j+1})),
 & |f_j|^2&=|R|^{-N}.
 \label{eq:weighted-endpoint-line-reversal}
\end{align}
Here \(\upsilon\) is the restriction of the fixed splitting
character to the norm-one ideles. The map \(P\mapsto P^\vee\) is
complex linear. In the \(i\)-th column variable it substitutes
\(-s_i\epsilon\) times the corresponding row variable, at each
infinite place. Thus the substitution is independent of
\(\vartheta\). The identity holds at every exterior argument. The
\hyperlink{proof.weighted-grid-kernel-reversal}{conjugate reversal of a chain edge}
uses coefficient conjugation and a highest-line comparison on
realized form spaces.

Let \(c_{\rm neg}\) be the fixed integral finite unit of norm
\(-1\) in the standard signed line, and put \(c_0=c_{\rm neg}^\epsilon\). The old
line point is \(x_-=(1,c_0)x_+\), where \(x_+\) is the standard
point of \(L_\epsilon\). Set \(\ell_0=(1,\bar\alpha_{\rm W}/
\alpha_{\rm W})\) and
\(\xi=(1,-c_0\alpha_{\rm W}/\bar\alpha_{\rm W})\). Then
\(x_+\ell_0=\bar\xi x_-\). In pointed coordinates let \(D_S\) and
\(D_-\) be the standard Hermitian matrices of \(S\) and
\(L_{-\epsilon}\). They give the prescribed signs at infinity
and are identity matrices at finite places. The adjoint
identification from new row coordinates to old column coordinates is
\[
       Y\longmapsto \xi D_S Y^* D_- .
\]
It identifies rational vectors for the new line pointed at
\(x_+\ell_0\) with the old rational vectors. Indeed, for an
old rational matrix \(M\) the adjoint \(J_-^{-1}M^*J_S\) is
rational, where \(J_-,J_S\) are the rational Hermitian matrices.
If \(X=x_S^{-1}M x_-\) is its old column coordinate, the new row
coordinate of the adjoint is
\((x_+\ell_0)^{-1}x_-D_-X^*D_S\). The displayed identification sends
this row to \(X\).

In the coordinates scaled by \(\alpha_{\rm W}\) on the finite
model, this map is \(Y\mapsto-c_0Y^*\). The self-dual additive
character there is
\(\psi_0(z)=\psi_f(\jmath\alpha_{\rm W}\bar\alpha_{\rm W}z)\),
where \(\bar\jmath=-\jmath\) is the fixed Weil datum. Thus
\(\psi_0(-\bar z)=\psi_0(z)\). The identity
\(\bar c_0c_0=-1\) gives preservation of the finite Heisenberg
bicharacter, including its factor \(1/2\), and of the twisted
integral-box vacuum. At infinity the maps are
\(z\mapsto r\bar z\) on coordinates of old sign
\(r=-s_i\epsilon\) and new sign \(-r\). They preserve the
Gaussian and transport the bicharacter with sign \(-r\) to that
with sign \(r\). With \(\zeta_r(z)=\bar z\) for \(r=1\) and
\(\zeta_r(z)=z\) for \(r=-1\), one has
\(\zeta_r(r\bar z)=r\zeta_{-r}(z)\). This gives precisely
\(P^\vee\) in the same Fock normalization.

For the action \(X\mapsto gXh^{-1}\) of the old pair, put
\(T=g\otimes h^{-{\mathsf T}}\), where \(h\) lies in the old
line group. The action of the exchanged pair in the new
coordinates has matrix \(T^{-{\mathsf T}}\) after the
coordinate permutation. The explicit Weil action in the
vacuum model is
\[
     \omega(T)F=\Delta(T)\int F(X)\rho(TX)e_0\,dX,
\]
where \(\rho\) is the Heisenberg action and \(e_0\) the vacuum.
The unweighted integrals intertwine by the change of
coordinates, which preserves the vacuum Haar measure. To
compare the multipliers, transposition preserves the finite
elementary divisors and the real principal minors. In the real
factor \(\Delta_r(T)=\overline{\det T_{--}}\), Jacobi's
complementary-minor identity gives
\(\overline{\Delta_r(T)}=\det(T)\Delta_{-r}(T)\).
At the finite places \(\Delta_f(T)=\chi_f(\det D)\), where
\(D\widehat{\mathcal O}_E^N=
\widehat{\mathcal O}_E^N\cap T^{-1}\widehat{\mathcal O}_E^N\)
and \(\chi_f=\Upsilon_f|\cdot|_f^{-1/2}\), with \(\Upsilon_f\)
the finite part of the full idele splitting character.
One may use \(TD\) for the corresponding lattice of \(T^{-1}\).
As \(|\det T|_f=1\), it follows that
\(\Delta_f(T^{-1})=\Upsilon_f(\det T)\Delta_f(T)\).
Together with \(\Delta_r(T^{-1})=\overline{\Delta_r(T)}\),
these relations give
\[
      \frac{\Delta_{\rm old}(T)}
                {\Delta_{\rm new}(T^{-{\mathsf T}})}
           =\upsilon(\det T)^{-1}
           =\upsilon(\det h)^N\upsilon(\det g)^{-1}.
\]
Consequently the old characters \(1,b\) become
\(b_*=b^{-1}\upsilon^N,\upsilon\) on the exchanged kernel.

In the rational Schr\"odinger model the theta functional is summation
over the rational position lattice. This sum is preserved by the
rational splitting of the oscillator
action \cite[\S\S18--19 and \S41, (39), p.~193]{endpoint-weil-oscillator}.
The adjoint preserves the vacuum and gives an isomorphism of
the rational quotients and their Heisenberg actions. The
\hyperlink{proof.shared-rational-theta-functional}{uniqueness of the rational sum}
and the \hyperlink{proof.shared-theta-mean-square}{mean-square identity}
on the unit vacua give a proportionality factor of modulus one.
Moving the new line point from \(x_+\ell_0\) to \(x_+\)
puts \(\ell_0\) into the line argument and contributes the
unitary character \(b_*(\det\ell_0)\) in the identity for the
new kernel in terms of the old. This follows by multiplying the
underlying Weil operators and keeping the explicit determinant
character on the moved point.

To compute the factor with the prescribed finite datum, start
with the Heisenberg translate of the old vacuum by
\(-\lambda^{-1}\tilde v\) at \(A\), in the scaled finite
coordinates, for an integral lift \(\tilde v\) of \(v\). The
split Schr\"odinger function of this translate is
\(\mathbf 1_{\mathcal O_A^N}(X-\lambda^{-1}\tilde v)\).
Acting by \(d=(1,\bar\lambda/\lambda)\) in the old line changes
its argument to \(\mathbf 1_{\mathcal O_A^N}
(\lambda^{-1}(X-\tilde v))\), the specified residue indicator.
On the split integral model the action on functions is
normalized pullback by the inverse matrix \(\lambda^{-1}I_N\)
at \(A\), with the unitary splitting and edge characters.
On the new side the transported translation is supported on
\(\bar A\), with coordinate
\(\overline{\lambda^{-1}(-\bar c_0)\tilde v^{\mathsf T}}\)
there. In the split Schr\"odinger model on \(A\), translation
at \(\bar A\) multiplies by the character obtained by
pairing with the new position variable. Thus the new named
function is \(\psi(\operatorname{tr}(yv))\) on the integral box,
with \(\psi(t)=\psi_0(\lambda^{-1}(-\bar c_0)\tilde t)\) on
components in \(A\). The self-dual lattice pairing and the
unit \(-\bar c_0\) make \(\psi\) primitive, including at the
prime powers of \(\mathfrak b\). Since
\(\ell_0 d=(1,u)\), the new line point is exactly
\(k\ell_0 d=(1,u^{j+1})\). The adjusted kernel in terms of the
old kernel at \(k\) has the scalar from the normalized pullback
times the theta and point phases. In the direction of
\eqref{eq:weighted-endpoint-line-reversal}, the
\hyperlink{proof.shared-residue-box-norm}{box norm ratio}
with \(N\) entries gives squared modulus \(|R|^{-N}\).
Finally changing \(b_*\) to \(a'\) on the first
character slot of the new kernel places the factor
\((b_*/a')(\det(1,u^{j+1}))\) on the right of
\eqref{eq:weighted-endpoint-line-reversal}. Its modulus is one
and it is independent of \(g,v,P\). Expand the character
function on the residue box in the row indicators to obtain
the unnormalized sum in \eqref{eq:weighted-endpoint-line-reversal}.

The signed real adjoint, including the fixed change of polarization,
acts continuously on the line factor of Schwartz space. At each fixed
\(g\) and finite column, density extends the identity with the same
finite Fourier row and identity action on the other factors.
With \(C_j\) the normalized complementary scalar
for the ordinary diagonal \(V\)-square, the combined diagonal
denominator is \(C_j/f_j\). Its squared inverse-line factor is
\(|R|^{N_j}\). Relative to the trivial twist this factor
contributes \(\mathrm N(Q_\vartheta)^{N_j}\), a unit at the
coefficient place selected for that twist. The determinant
uses the squared modulus, in which the unitary phases cancel.

\paragraph{The diagonal square and stage product.}
Use the tensor product of the Weil kernels in the first seesaw.
It separates the \(Z\)-edge into the ordinary \(V\)-edge and the
old line kernel on the common exterior group \(S\), using the same
product measures. At the two exterior arguments, reverse the line
by \eqref{eq:weighted-endpoint-line-reversal} and apply
\(T_\square\) to the ordinary \(V\)-square. This square moves from
\(V_{j,j}\) to \(V_{j+1,j+1}\), of rank \(2t\) greater. The line
kernel is a spectator for the square, since it depends on the
exterior \(S\)-argument and the indicated pointed line argument.
The marked old \(Z\)-edge has a left inverse, so its restriction
to the non-line columns does also. The partner graph therefore
preserves the needed primitive block. In the second seesaw tensor
the new row for \(L_{j+1}\) with the new \(V\)-kernel. For pure
tests this is the direct sum identity of the kernel and for
general tests it is the corresponding continuous Schwartz
tensor identification.

In the split presentation the line factor multiplies the
exterior prefix on \(S\). The theta line kernel with its point
fixed is of moderate growth, with the same Schwartz seminorm
bounds for its derivatives. Its product with the rapid prefix
is rapid. The intermediate integral is still bounded by the
primitive-support estimate for the ordinary square. Thus the
two exterior integrations can be grouped with the square as
in the off-diagonal move.

The denominator of the combined move is the product of the
\(2j\) off-diagonal square scalars and the normalized diagonal
denominator \(C_j/f_j\) of
\hyperlink{proof.weighted-endpoint-line-reversal}{the line comparison}.
The tuple order increases by \(4j+2\). At every stage the real
maps act on the same tensor for every finite tuple and both
input forms. The finite graph and Fourier coefficients are
those of the normalized move and are independent of the real
translate. Multiplication yields one real tensor
\(\mathcal V_m(a_\infty)\) on the two last paths, one last finite
datum of order \(4m+2m^2\), and a nonzero denominator
\(c'_\vartheta\) with factors from at most \(2m^2\) squares.
These factors involve \(\sum_{j<m}(2j+1)=m^2\) Hecke products. All modulus
powers in these relative scalars are powers
of \(\operatorname{N}Q_\vartheta\) times fixed constants, hence they
have absolute value one after division by the untwisted value and
evaluation away from the conductor.

\paragraph{The last path and the single multiplier on the completion.}
\teamanchor{proof.weighted-endpoint-last-path}%
The final paths visit \(V_{j,m}\) and \(Z_{j,m}\), respectively,
for \(0\le j\le m\), lifting from each smaller definite space to
the next. Their compact coefficient models use the negatives of
the grid parameters.

For the terminal pairing, compare the doubled \(V\)-row
parameter with the negative of the doubled \(Z\)-row parameter.
Let \(\mathcal B_d(c)\) denote the length-\(d\) string
\(c+d-1,c+d-3,\ldots,c-d+1\). At each real place the entries are
\[
 \begin{array}{c|c|c}
 & V & \text{reflected }Z\\ \hline
 \text{above the center}
   &\mathcal B_t(2w_l)
   &\mathcal B_{t-1}(2w_l),\quad 2w_i-h-1\\
 \text{central stem}
   &\mathcal B_{\kappa-1}(0)&\mathcal B_{\kappa-1}(-1)\\
 \text{below the center}
   &\mathcal B_t(-2w_l),\quad h-2w_l
   &\mathcal B_{t+1}(-2w_l)
 \end{array}
\]
Here \(1\le l\le m\) and \(1\le i\le m+1\). The two blocks at
\(2w_l\) sit between \(2w_{l+1}-h-1\) and \(2w_l-h-1\)
and alternate with a \(V\)-entry at each end. The central
reflected entries lie one below the respective \(V\)-entries.
The last central reflected entry is above \(h-2w_1\).
After \(h-2w_l\) the two blocks at \(-2w_l\) alternate with a
reflected entry at each end. These separations use
\(w_{l+1}-w_l=h\), \(h>t+\kappa+2\) and \(2w_1-h>\kappa\).
In decreasing order the two full lists therefore strictly
alternate, beginning and ending with the reflected list.

\paragraph{An integral compact terminal pairing.}
\teamanchor{proof.weighted-endpoint-compact-branching}%
Use the two definite spaces \(V_{m,m}\) and \(Z_{m,m}\) with
their fixed block embedding. At a CM-type place let \(n\) be the
rank on the \(V\)-side. Write \(\lambda=(\lambda_1,\ldots,
\lambda_{n+1})\) for the highest weight whose doubled parameter
is the negative of the terminal \(Z\) row parameter, and
\(\nu=(\nu_1,\ldots,\nu_n)\) for the highest weight with the
terminal \(V\) row parameter. The two actual algebraic
weights are \(\lambda\) and \(-w_0\nu=(-\nu_n,\ldots,-\nu_1)\).
For descending rank \(d\) entries the \(i\)-th doubled parameter
is \(2\mu_i+d+1-2i\). The two successive doubled gaps are thus
\(2(\lambda_i-\nu_i)+1\) and \(2(\nu_i-\lambda_{i+1})+1\).
Both are positive, so \(\lambda_i\ge\nu_i\ge\lambda_{i+1}\).

Apply the \hyperlink{proof.exterior-branching-contraction}{integral
exterior contraction} to these interlacing weights. It pairs the
\(Z\)-side weight \(\lambda\) with the \(V\)-side weight \(-w_0\nu\)
by an integer bilinear form of norm at most one in the two
unscaled Weyl Gram norms. Its added-line character has exponent
\[
 s_\tau=\sum_{i=1}^{n+1}\lambda_i-\sum_{i=1}^{n}\nu_i
       =\lambda_{n+1}+\sum_{h=1}^n(\lambda_h-\nu_h).
\]
The shortened columns belong to the \(Z\)-side diagram, so their
total number is at most its box count \(C_{\rm W}\).
The last reflected entry is \(-2w_m-t\), hence
\(\lambda_{n+1}=-w_m+(n-t)/2\). The bounds \(w_m\le2b\) and
\(n=O(x^{11/2})\) give \(|\lambda_{n+1}|\le\lceil20b\rceil\).
Tensoring over the CM-type places with the specified block
reindexing gives one integer matrix \(B_{\rm end}\) with
\[
 \|B_{\rm end}\|_{\rm bil}\le1,\qquad
 \sum_\tau |s_\tau|\le C_{\rm W}+f\lceil20 b\rceil .
\]

Take any real coefficient covectors \(L_-,L_+\) in the
terminal compact models, with the translate already in the
real datum. At the finite points \(h\) and \(h\perp u^m\),
write their algebraic values as \(v_-,v_+\). The compact
integral with probability Haar is
\[
 \int L_-(\rho_-(k^{-1})v_-)\,
        L_+(\rho_+((k\perp1)^{-1})v_+)\,dk
      =\beta(L_-,L_+)\, B_{\rm end}(v_-,v_+).
\]
The invariant space for the common compact block is one-dimensional
by the branching calculation, and the same contraction applies in
the conjugate Weyl models. Thus \(\beta\) is a fixed bilinear
functional of the real covectors alone.
The original finite measure is \(I_{0,m,m}^{-1}\) times the
measure giving the grid terminal level mass one. Apply this
rescaling to the tuple-averaged integrand, whose right
invariance and free classes give the finite class sum. This
is the factor \(I_{0,m,m}^{-1}\) in the last-path cancellation.

\paragraph{The two definite CM jet comparisons.}
\teamanchor{proof.weighted-endpoint-edge-jets}%
Write \(z=0,1\) for the \(V,Z\) legs. The rank at step \(j\) is
\(N_{z,j}=r+z+j(t+z)+m(t-z)\) for
\(0\le j\le m\). All signs are positive and the adelic frame is
the standard one, including at \(V_{0,m}=Y_m\). At each embedding
in the CM type \(\Phi\), let \(l_j\) be the negative of the grid
parameter at this node. Write \(l_{j,i}\) in decreasing order
when assigning the highest weight
\(\lambda_{j,i}=(l_{j,i}-N_{z,j}-1+2i)/2\).
The finite matrices and the Weyl bases keep their original
indices. The decreasing order specifies the highest flags.

For one edge put \(n=N_{z,j}\), \(n'=N_{z,j+1}\) and
\(\Delta=n'-n=t+z\). Its splitting characters are
\[
 a=\gamma_{z,j,\vartheta}\upsilon^{\lfloor(n+1-z)/2\rfloor},
 \qquad
 b=\gamma_{z,j,\vartheta}\upsilon^{\lfloor(n'+1-z)/2\rfloor},
 \qquad
 \gamma_{z,j,\vartheta}=
 \begin{cases}
  \mu_{j+1}^0 & z=0,\\
  \mu_{j+1}^0\vartheta^{j+1} & z=1 .
 \end{cases}
\]
Here \(\mu_{j+1}^0\) has real weight \(-w_{j+1}\) and tame part
\(\omega^{j+1}\), and \(\upsilon\) is restricted to norm-one
ideles. Write \(a_\tau,b_\tau\) for the weights of \(a,b\) at
\(\tau\). They are independent of \(\vartheta\).

The new positive block lies above the old grid entries.
The preceding positive centres are at most \(2w_j\), separated
from \(2w_{j+1}\) by at least \(2h\). The small central base
entries have modulus at most \(\kappa\), the remaining base
entries \(2(h_2-w_i)\) are negative, and the negative blocks
are centred below zero. The inequalities for \(w_1,h,t,\kappa\)
put these entries below the first positive block. After negating
the parameter the new block is thus the last \(\Delta\) entries.
In the decreasing orders,
\[
 l_{j+1,i}-l_{j,i}=\Delta+2(a_\tau-b_\tau)\quad(i\le n),\qquad
 l_{j+1,n+k}=2a_\tau+\Delta-n+1-2k\quad(1\le k\le\Delta).
\]
For \(z=0\), \(m\) is even and \(t\) is odd. The old entries
shift by \(+1\) for even \(j\) and \(-1\) for odd \(j\).
The parity \(n\equiv j+1\bmod 2\) gives this shift from the
ceilings in \(a_\tau,b_\tau\). The new negated block has
centre \(-2w_{j+1}+(n\bmod 2)\). For \(z=1\), the old
entries are unchanged, \(n,n'\) are even, and the new
negated centre is \(-2w_{j+1}\). The highest weights therefore
satisfy \(\lambda_{j+1,i}=\lambda_{j,i}+a_\tau-b_\tau\) for
\(i\le n\) and \(\lambda_{j+1,i}=a_\tau\) for \(i>n\).

Set \(e_{z,j,\tau}=\lambda_{j,n}\). The diagram
\(\kappa_{z,\tau}\) has column multiplicity
\(\lambda_{j,i}-\lambda_{j,i+1}\) at \(i<n\), multiplicity
\(e_{z,j,\tau}-b_\tau\) at \(n\), and zero at \(n<i<n'\).
The multiplicity at \(n\) is nonnegative by the decrease
of the target weight. Successive arrows thus use truncations
of one diagram, with the determinant exponents \(e_{z,j,\tau}\)
read separately at their ranks. In this rectangle the polynomial
degree is \(D_{z,j}=\sum_{\tau}\sum_{h<n'}h\kappa_{z,\tau}(h)\).
It includes the columns of full source height \(n\).
The bound on the grid parameters gives row lengths \(O(b)\),
so \(D_{z,j}=O(fn_*b)\), with \(f=|\Phi|\) and \(n_*=2n_m\).
Since \(f=O(x^{11}\log x)\), \(n_*=O(x^{11/2})\),
\(r\asymp x^5\) and \(b_1\ge b\), this is at most
\(C_{\rm W}=b_1r^4\) for large \(x\).

On the transported tuple \(S\) use its component
\(S_e=S((z,j,m),(z,j+1,m))\). Put
\(R_\vartheta=\mathcal O_E/\mathfrak m_\vartheta\), where
\(\mathfrak m_\vartheta=\mathfrak b Q_\vartheta\). The raw
finite datum is \(F_e=\operatorname{name}_{\mathfrak m_\vartheta}
(\mathbf 1_{S_e})v_0\) on \(\operatorname{Hom}(E^n,E^{n'})\).
Naming means multiplication by that residue indicator in the
specified split Schr\"odinger coordinates, with the vacuum
elsewhere. The analytic arrow uses \(F_e\). The algebraic arrow
uses \(F_e^\circ=v^{nn'}F_e\), raising the
\hyperlink{proof.weighted-vacuum-constant}{rank-one vacuum multiplier}
\(v=c_s\ne0\) to the \(E\)-rank \(nn'\) of the Hom space. Use the
\hyperlink{proof.weighted-cm-jet-transport}{CM Taylor scale}
\(c=\mathrm{per}=(s_0/u_0)\eta/\Omega_0\ne0\).
At the actual finite source and target points \(g,h\) put
\[
 J_e(g,h)=\mathcal J_c\bigl(\omega_{a,b,f}(g,h)F_e^\circ\bigr),
 \qquad
 (\mathcal J_c(F))_{i',i}=
     S_{\kappa_z}(\partial)_{i',i}\,T_c(F)(0).
\]
Here the polynomial entries of \(S_{\kappa_z}\) in the Weyl
bases are integral. The finite action is
\(\omega_{a,b,f}(g,h)=a(\det h)b(\det g)^{-1}\omega_f(G(g,h))\),
where \(G(g,h)\) acts by \(X\mapsto hXg^{-1}\).
The Taylor coefficients and factorial differential pairing
are those of
\hyperlink{proof.weighted-fock-jet-coefficient}{the definite Fock calculation}.

For the compact conjugate Weyl actions \(\rho,\rho'\) set
\(P_{\ell,\xi}(Z)=\ell(S_{\kappa_z}(Z)\xi)\).
The real action substitutes \(y_\tau^{\mathsf T}Z_\tau
x_\tau^{-{\mathsf T}}\) and contributes
\(\det(y_\tau)^{a_\tau}\det(x_\tau)^{-b_\tau}\).
Right substitution by \(x_\tau^{-{\mathsf T}}\) in the
rectangular Schur matrix contributes
\(\kappa_{z,\tau}(n)\) powers of \(\det(x_\tau)^{-1}\).
Thus the transformed coefficient is
\(P_{\ell\circ\rho'(y^{-1}),\,\rho(x)\xi}\). Homogeneity
and the factorial pairing give, for every finite \(F\),
\[
 c^{D_{z,j}}\,\Theta\bigl(\omega_{a,b}((x,g),(y,h))
                    (\mathsf v(P_{\ell,\xi})\otimes F)\bigr)
 =\ell\bigl(\rho'(y^{-1})\mathcal J_c(\omega_{a,b,f}(g,h)F)
                       \rho(x)\xi\bigr).
\]
Adelic invariance of \(\Theta\) then gives the rational
covariance \(J_e(\gamma g,\delta h)\rho(\gamma)
=\rho'(\delta)J_e(g,h)\) by testing every \(\ell,\xi\).

Take the two highest evaluation vectors \(u,u'\) on the
decreasing flags and put
\(\ell'=\langle u',\,\cdot\,\rangle_{\mathrm W}\).
The Gram minors of a permutation flag are one, so the
highest vectors have norm one. The shifted source entries
\(l_{j,i}-2b_\tau+n'\) equal \(l_{j+1,i}-2a_\tau+n\)
and exceed \(\Delta\), since \(\lambda_{j+1,i}\ge a_\tau\).
The new shifted string is \(\Delta+1-2k\). This is the
positive definite harmonic match. At \(\tau\), the product
\(H_\tau\) of leading minors in the ordered rectangle,
with the specified column multiplicities, is joint highest.
The opposite-sign Laplacians are vacuous. The lower row
and upper column unipotents preserve the minors, and the
diagonal characters are the row and column lengths with
the splitting weights. These triangular groups have an
open orbit, obtained by elimination when the successive
leading minors are nonzero and by diagonal rescaling.
Hence semi-invariants of the same character on this orbit
are proportional. The prescribed joint harmonic is the
product of \(u_\tau H_\tau\), with \(u_\tau\ne0\) fixed.

If \(P_\tau\) is the permutation matrix of the ordered
source flag, the rectangular Schur action takes the
evaluation at \(P_\tau\) to that at \(Z_\tau P_\tau\) after
multiplication by \(\det(P_\tau)^{\kappa_{z,\tau}(n)}\).
The target Gram covector extracts the leading minors in
its ordered rows. Thus the actual harmonic is
\(\eta_{z,j}P_{\ell',u}\), where
\(\eta_{z,j}=\prod_\tau
 (u_\tau\det(P_\tau)^{\kappa_{z,\tau}(n)})\).

Write \(I_{z,j,m}=[K^0_{z,j}:K_{z,j}]\) for the source index.
For an incoming covector \(L\), the real coefficient is
\(L(\rho(x^{-1})\phi(g))\). With the edge vector
\(\mathsf v(P_{\ell,\xi})\), compact Schur averaging sends
\(\rho(x)\xi L\circ\rho(x^{-1})\) to \(L(\xi)I/d_{z,j}\),
where \(d_{z,j}\) is the source Weyl dimension.
The \hyperlink{proof.definite-class-mass}{definite class formula}
changes the source measure of mass one on \(K^0_{z,j}\) to that
of mass one on \(K_{z,j}\) by a factor \(I_{z,j,m}^{-1}\)
in the integral. The analytic lift using \(F_e\) is therefore
\[
 \frac{L(\xi)}{I_{z,j,m}\,v^{nn'}\,d_{z,j}\,c^{D_{z,j}}}
       \ \ell\bigl(\rho'(y^{-1})(\mathscr L_e\phi)(h)\bigr),
\]
where \(\mathscr L_e\) integrates \(J_e(g,h)\phi(g)\) in the
source measure of mass one on \(K_{z,j}\).
For \(\eta_{z,j}P_{\ell',u}\) and \(L=\langle u,\cdot\rangle_{\rm W}\)
this gives the multiplier \(\beta_{z,j}/(I_{z,j,m}v^{nn'})\), with
\(\beta_{z,j}=\eta_{z,j}/(d_{z,j}c^{D_{z,j}})\).
Using the raw finite datum on both sides removes \(v^{nn'}\) from
the multiplier's denominator. The same \(\beta_{z,j}\) works
for all twists, tuples and class arguments.

\paragraph{Compact averaging of the transported tensor.}
\teamanchor{proof.weighted-endpoint-definite-branching}%
On the final paths the input on each leg has its prescribed
compact type, with its fixed coefficient covector. For a
real place \(\tau\), the polynomial Fock space of an edge
is the rectangular polynomial space with the determinant
characters of the action above. By the
\hyperlink{proof.compact-rectangular-average}{rectangular Cauchy
decomposition}, each diagram with at most \(n\) rows occurs once,
with the action on \(P_{\ell,\xi}\) given by the source action on
\(\xi\) and the dual target action on \(\ell\). The entering weight
forces the partition
\[
    (\lambda_{j,1}-b_\tau,\ldots,\lambda_{j,n}-b_\tau).
\]
Its last entry is nonnegative by the target weight formula.
The outgoing coefficient weight is the same partition padded
with \(\Delta\) zeros and shifted by \(a_\tau\), giving
\(\lambda_{j+1}\) at every step. This component of the Schwartz
oscillator is the span
of the vectors \(\mathsf v(P_{\ell,\xi})\) after taking all
real places. Indeed the compact character projector is
continuous on Schwartz space and the polynomial Fock
vectors are dense there. The projected polynomial component
is finite-dimensional.

The edge average above therefore applies to each
\(\mathsf v(P_{\ell,\xi})\) in the projected tensor, with the same
finite jet integral \(\mathscr L_e\). It sends the incoming
covector \(L\) to the outgoing \(\ell\), with factor
\(L(\xi)/\eta_{z,j}\) relative to the normalized harmonic.

For a pure projected tensor on both legs, write
\(\ell_{z,j}\) for the successive real covectors and
\(\xi_{z,j}\) for the entering vectors of its edge factors.
After retaining the normalized edge constants, the remaining
real coefficient of the period is
\[
 \beta(\ell_{0,m},\ell_{1,m})
             \prod_{z=0}^1\prod_{j=0}^{m-1}
                     \frac{\ell_{z,j}(\xi_{z,j})}{\eta_{z,j}} .
\]
Here \(\beta(\ell_{0,m},\ell_{1,m})\) is the compact
terminal coefficient of \(B_{\rm end}\) just computed.
This is a multilinear contraction on the fixed finite-dimensional
edge components. Composing it with the tensor product of the
compact projections gives one continuous linear functional
\(\beta(\mathcal V)\) on the real Schwartz tests of the last
paths. The period identity extends to arbitrary tensors by
Schwartz density and continuity of the integrals. In particular
for \(\mathcal V_m(a_\infty)\) the functional is the same for
each term of the finite tuple sum, for both input forms, and
for every \(\vartheta\). The finite operator in every term
is the composition of the prescribed jet matrices and the
integer pairing \(B_{\rm end}\), at its indicated block point.

\paragraph{Cancellation on the last path.}
\teamanchor{proof.weighted-endpoint-edge-indices}%
The reduction of \(K^0_{z,j}\) to
\(\operatorname{GL}_{N_{z,j}}(R_\vartheta)\) is surjective
at the chosen split places. At \(V_{0,m}\) the reduction
subgroup defining the level is trivial. At every other node
it is the kernel of reduction modulo \(\mathfrak b\).
Thus every target index and every \(Z\)-index is independent
of \(\vartheta\). At the start of \(V\), \(K_{0,0}\) is
contained in the principal delta level of modulus
\(\mathfrak M Q_\vartheta\), since \(\mathfrak b=\mathfrak M^{b_1}\).
At the start of \(Z\) the level is the core principal level
of \(\mathfrak b\). The two initial forms have these levels.

Write the arrow factor as
\[
  C_{z,j}\frac{I_{z,j+1,m}}{I_{z,j,m}},
  \qquad
  C_{z,j}=\frac{\beta_{z,j}}
        {v^{N_{z,j}N_{z,j+1}} I_{z,j+1,m}(1)} .
\]
Along a leg these factors multiply to
\(\prod_j C_{z,j}\) times \(I_{z,m,m}/I_{z,0,m}\).
The compact terminal pairing at \(h\perp F_\vartheta^m\)
contributes \(I_{0,m,m}^{-1}\) and the contraction
\(\beta(\mathcal V_m(a_\infty))\) accounts for the full real
tensor. Combining this with the initial stage factor
\(I_{0,0,m}\) gives the common multiplier
\[
   \alpha_{a_\infty}
     = C_0\,\beta(\mathcal V_m(a_\infty))\,
          \frac{I_{1,m,m}}{I_{1,0,m}}\prod_{z,j} C_{z,j}.
\]
This proves \eqref{eq:weighted-completion-period} with the
same \(c'_\vartheta\) from the pointwise path moves.

\subsection{Corank-one periods at the specified level}

\teamanchor{proof.corank-one-separation}%
\teamanchor{proof.weighted-endpoint-separation}%
\begin{proposition}\label{prop:weighted-corank-one}
For every nonzero \(y\in\mathcal H_0\), there is a core form
\(u\in\mathcal H_{\rm c}\) and a real translate \(a_\infty\) with
\[
  \int_{[U(Y_0)]}\overline{y(h)}\,u(\iota(h)a_\infty)\,dh\ne0 .
\]
Here \(\iota\) fixes the added positive line and the integral is the
Petersson pairing defining \(r_{a_\infty}\).
\end{proposition}

\begin{proof}
Write the input as \(y=t(w)\), with \(t\) the nonzero row
multiplicity map and \(w\) its prescribed real coefficient vector.
At each real place, let \(\pi\) be the core discrete series of \(U(p,q)\)
and \(\sigma\) the row discrete series of \(U(p-1,q)\), the stabilizer
of the added positive line. In the decreasing merge of their signed
Harish--Chandra entries, He's interlacing condition requires opposite
signs for consecutive entries from the same group and equal signs for
consecutive entries from different groups. Under this condition,
\(\sigma\) occurs with multiplicity one in the Hilbert restriction of
\(\pi\) \cite[Definition~1 and Theorem~0.1]{depth-he}.

The core entries are \(-\lambda_i-1/2\), for \(0\le i\le r\),
and the row entries are \(\lambda_i\), for \(0\le i<r\). The shared signs
are positive for \(i<\kappa-1\), then alternate from positive. The
last core entry at \(i=r\) is positive because \(m\) is even. From
largest to smallest the merge first contains the reflected core
tail, from indices \(r\) to \(\kappa-1\), alternating in sign with
positive endpoints. The middle contains only positive signs and
alternates the row entries \(\kappa/2-1-i\) with the reflected core
entries, starting on the row side and ending on the core side.
The row tail starts positive and alternates. The separation of the
tails from the middle follows from \(b_1,b_2\gg r^C\) for each fixed
\(C\). This checks the adjacency at both interfaces. Let \(j\) be
the resulting isometric intertwiner into \(\pi\), and take the initial
unit vector \(v_0\) on the specified ambient lowest compact-type line.

For this proof put \(d=[F:\mathbb Q]\), \(n=r+1\), and write \(z_0\) for the fixed norm-one vector. In the adapted real frames,
write \(|z|_v\) for the positive Euclidean norm of a vector of
\(C_0\) at a real place \(v\), normalized by \(|z_0|_v=1\).
We construct \(k_\infty\) as a product of matrix coefficients of
translated lowest-compact-type vectors in the specified ambient
discrete series. For some fixed nonzero row vector \(w_*\), put
\(f=t(w_*)\). In the real Haar factors of \(dh\) the identities and
bounds are
\begin{align}
  \int_{U(Y_0)_\infty} \overline{k_\infty(\iota h)}f(xh)\,dh_\infty
   &= c_\infty f(x), \qquad c_\infty\ne0,
   \label{eq:principal-core-reproducing}\\
 \int_{U(Y_0)_\infty}|k_\infty(g\iota h)|\,dh_\infty
   &\le e^Q|c_\infty|
      \prod_{v\mid\infty}|g_v z_0|_v^{-(2n+5)} .
   \label{eq:principal-core-transversal}
\end{align}
The first variation along the row Lie algebra has an
\(L^1\)-bound with constant \(e^Q|c_\infty|\). Moving that variation
to the coefficient in \eqref{eq:principal-core-reproducing} gives
the row Lipschitz constant \(e^Q\|f\|_\infty\). The required
uniform range is \(Q=C d n^4\log b\) with an absolute \(C\).
The same translated vector gives these bounds and the decay needed
for the cuspidal Poincar\'e series.

At one real place write \(H=U(Y_0)(\mathbb R)\).
Take the specified translated ambient vector \(v\),
with \(j^*v\ne0\) and
\(k_v(h)=\langle v,\pi(h)v\rangle\) in \(L^1(H)\). Inner
products are linear in the second argument. Let \(u_0\)
be a unit lowest-compact-type vector in \(\sigma\).
The real weight gaps of the row imply that its diagonal
coefficient is integrable. Write \(\mathcal D\) for the
linear span of its \(H\)-translates, which is dense in
\(\sigma\). All coefficients with both vectors in
\(\mathcal D\) are integrable by left and right translation.

With the Haar measure \(dh\), the
\hyperlink{proof.shared-discrete-series-projector}{formal-degree projectors}
act on \(j\sigma\) by the matrix unit \(|a\rangle\langle c|\)
for kernel \(d_\sigma\overline{\langle a,\sigma(h)c\rangle}\),
\(a,c\in\mathcal D\). They vanish on its orthogonal complement
because \(j\sigma\) is the only copy in the Hilbert restriction.

Taking the coefficient against \(v\) gives
\[
 \int_H \overline{k_v(h)}\,\langle a,\sigma(h)c\rangle\,dh
     =d_\sigma^{-1}\langle a,j^*v\rangle\langle j^*v,c\rangle .
\]
The integral extends continuously to all \(a,c\) by
\(k_v\in L^1(H)\). With \(c=j^*v/\|j^*v\|\), this is
the reproducing eigenvector with eigenvalue
\(\|j^*v\|^2/d_\sigma\). The vector is smooth since \(j^*\)
is a bounded \(H\)-intertwiner and \(v\) is smooth. Multiplying the identities over
the real places gives \eqref{eq:principal-core-reproducing}
in the prescribed measures.

The map \(t\) on the algebraic smooth tensor extends to the Hilbert
tensor. Freeze all but one real factor. Point evaluation on the
remaining smooth Fr\'echet space is continuous by the Sobolev condition
on multiplicity maps. At the fixed finite level, the row group has
compact real center and its arithmetic quotients are covered by
finitely many Siegel sets. On each set Miller--Schmid's rapid decay
theorem bounds the smooth cuspidal outputs of \(t\), which are of
moderate growth and have the fixed row infinitesimal
character \cite[Theorem~A]{p2miller-schmid-decay}.
The uniform boundedness principle applied to the point evaluations
gives continuity into bounded functions, hence into \(L^2([U(Y_0)])\)
by finite volume.
The pullback of the \(L^2\) inner product is invariant on the
compact-finite module. Such a form is a nonnegative scalar
multiple of the model form: on each finite-dimensional compact
isotypic space compare the forms by the Riesz operator, then
invariance makes the combined operator an endomorphism of the
irreducible Harish--Chandra module. Density of compact-finite
vectors in the smooth topology extends the identity to the
smooth factor. On pure tensors, applying the identity in each
factor in turn gives
\[
 \|t(u_1\otimes\cdots\otimes u_d)\|_2^2
     =c_t\prod_j\|u_j\|^2 .
\]
Separate polarization gives the same scalar times the Hilbert
inner product on all pairs of algebraic tensors. The scalar is
positive for \(t\ne0\), since continuous functions zero in
\(L^2\) vanish. Thus \(t\) extends as a scalar isometry and
intertwines the real group on the Hilbert tensor.

Apply the integrated Schur operator in the row Hilbert space and then
the automorphic intertwiner. The pointwise integral against the smooth
bounded row form is continuous by the \(L^1\)-bound on the kernel.
Testing against compactly supported continuous functions and applying
Fubini identifies it with the Hilbert-space integral, so the equality
holds at every \(x\).

\paragraph{The quantitative reproducing kernel.}
Work at one real place with \(G=U(p,q)\) and \(H=U(p-1,q)\),
and write \(N=p+q=n\). Use the adapted frame with signature matrix
\(J=\operatorname{diag}(\epsilon_1,\ldots,\epsilon_N)\), in which the
subgroup fixes \(z=e_{i_0}\) with positive sign. Let \(\lambda\)
and \(\mu\) be the ambient and row Harish--Chandra parameters
in ambient decreasing order. Their differences within each
parameter are integers. Opposite-sign gaps in both lists are at
least \(r^8\), since the tail spacing is \(2r^8\) and the thick
and thin rounded weights separating the tails from the middle
exceed every fixed power of \(r\). Thus the opposite-sign gaps
exceed \(1000N^3\) at the chosen large scale. The entries are \(O(b)\),
and we may use \(B=b^2\) and \(\log(8NB)\le6\log b\) in bounds.

Let \(P=j^*\), and take unit vectors \(v_0\) and \(u_0\) in the lowest
compact types of \(\pi\) and \(\sigma\). Use Haar measures \(dg\) and
\(dh\) in the two groups and denote the corresponding formal degrees
by \(d_\pi\) and \(d_\sigma\). Write \(\|\cdot\|_F\) and
\(\|\cdot\|_{\mathrm{op}}\) for the Frobenius and Euclidean operator
norms of matrices. All implicit constants below are absolute. Set
\(T=8NB\) and \(L=T^2\).

\emph{Derived vectors in the lowest compact type.}
Write \(E_{ab}=d\pi(e_{ab})\) and \(C_G=\sum_{a,b}E_{ab}E_{ba}\).
The \hyperlink{proof.shared-derived-casimir}{derived-vector bound}
\eqref{eq:shared-derived-casimir-frobenius} applies with \(r=N\)
and doubled parameter bound \(2B\). On vectors obtained by
at most \(N+2\) derived factors, its coefficient is at most
\(\sqrt{3N}(2B+2N+3)\le L\). Iterating from \(v_0\) gives
\begin{equation}
 \|d\pi(X_1)\cdots d\pi(X_j)v_0\|
 \le L^j\prod_{i=1}^j\|X_i\|_F\qquad (j\le N+2).
 \label{eq:real-branch-derived}
\end{equation}

\emph{A moment in the transverse coordinate.}
Let \(F(g)=\langle j u_0,\pi(g)v_0\rangle\). The required moment is
\begin{equation}
 \int_G \|g^{-1}z\|^2 |F(g)|^2\,dg
 \le T^{8N}\int_G |F(g)|^2\,dg=T^{8N}/d_\pi .
 \label{eq:real-branch-transverse-moment}
\end{equation}
Use \(\Pi=\pi\otimes (\mathbb C^N)^*\) and put
\(x_a(y)=y\otimes e_a^*\). On coordinate tuples \(x\) its action is
\((\Pi(g)x)_a=\sum_l(g^{-1})_{la}\pi(g)x_l\). Its invariant Hermitian
form is \([x,y]=\sum_a\epsilon_a\langle x_a,y_a\rangle\).

Use the \(\theta\)-stable Borel in the ordered frame, with inducing
weight \(\lambda-\rho_G\). The regular parameters \(\lambda\) and
\(\lambda-e_N\) satisfy Prudhon's condition (C). The tensor identity
computes \(\pi\otimes(\mathbf C^N)^*\) by the tensor Dolbeault complex.
The dual standard Borel filtration has lines of weights \(-e_i\)
with trivial nilradical action. The quotient complexes therefore
induce from \(\lambda-\rho_G-e_i\) and give long exact sequences
\cite[Proposition~3.6 and (14)]{real-branch-prudhon}.
Every strictly decreasing shift \(\lambda-e_i\) is in the good range
for this Borel. Its induction has cohomology only in degree
\(\dim(\mathfrak n\cap\mathfrak k)\), where it gives the discrete
series of parameter \(\lambda-e_i\) \cite[Theorems~5.35, 5.99 and~8.2,
and Chapter~XI, \S8, pp.~730--738]{real-branch-knapp-vogan}.

A shift \(\lambda-e_i\) is singular only when
\(\lambda_i-\lambda_{i+1}=1\). Its adjacent root
\(\alpha=e_i-e_{i+1}\) is compact by the gap bound. Use the
compact rank-two Levi on these coordinates. Its outer half-sum
pairs to zero with \(\alpha^\vee\) since the outer roots are stable
under the corresponding simple reflection. The shifted parameter
has root pairing zero, so subtracting the inner half-sum gives
degree \(-1\) on the compact flag line \(\mathbf P^1\).
Both cohomology groups of \(\mathcal O(-1)\) vanish, and induction
in stages through the Levi then gives zero for the singular
factor \cite[Corollary~11.86]{real-branch-knapp-vogan}.
The remaining shifts are regular in the original chamber.
The long exact sequences of the filtered complex
give a filtration by the discrete series \(\pi_i\) of these
regular parameters, all in the same cohomological degree.
Their ordinary infinitesimal characters are distinct because
each tuple is strictly decreasing and the tuples differ.
The center therefore splits the filtration. The smooth tensor is an
admissible Fr\'echet representation of moderate growth. The
Casselman--Wallach equivalence extends the projections of its
Harish--Chandra module to continuous equivariant projections onto the
smooth spaces of the unitary models \(\pi_i\) \cite[Theorem~10.6
and Proposition~11.2]{real-branch-bernstein-kroetz}.

Write \(p_i\) for the projections and \(R_i\) for the maps onto the
smooth unitary models of \(\pi_i\). The summands are orthogonal for
\([\cdot,\cdot]\). Indeed the total quadratic Casimir is symmetric
for this form and its eigenvalues on the summands are real and
distinct. On each summand the form is a nonzero real multiple of
the unitary inner product, by irreducibility and Schur's lemma on
compact-finite vectors. Nondegeneracy follows from the direct sum
and orthogonality. Rescale \(R_i\) so that
\begin{equation}
 [x,p_i y]=s_i\langle R_i x,R_i y\rangle,\qquad s_i\in\{1,-1\}.
 \label{eq:real-branch-tensor-form}
\end{equation}

The matrix operator \(\mathcal E=(E_{ab})\) on tuples satisfies
\(C_{\Pi}=C_G I+NI-2\mathcal E\), by expanding the action on the
tensor with the dual standard representation. Thus its eigenvalue
on \(p_i\) is \(\lambda_i+(N-1)/2\). Let \(Q_G(u)\) be the Capelli
column determinant with column \(l\) shifted by \(u-l+1\). Its
infinitesimal-character eigenvalue is
\(\prod_j(u+\lambda_j-(N-1)/2)\). Let \(A(u)\) be the matrix whose
\((a,l)\) entry is the signed Capelli minor omitting row \(l\) and
column \(a\), with consecutive column shifts starting from \(u\).
The Capelli comatrix identity gives
\[
 A(u)(\mathcal E+(u-N+1)I)=Q_G(u)I .
\]
Apply the antisymmetrizer identity to
\(T(u)\mapsto I+\mathcal E/u\) and order the columns with \(a\) last.
Grouping its terms by the row of the last factor gives the signs and
consecutive shifts in \(A(u)\) \cite[Proposition~2.7, proof
(4), Remarks~2.8(1) and~2.11]{real-branch-mno}.
The eigenvalue of \(Q_G(u)\)
also follows by evaluation on a highest weight vector: the diagonal
contribution in column \(l\) is \(u-l+1+\lambda_l-\rho_{G,l}\).
The largest displaced column in each other summand gives a raising
operator acting on the highest weight vector after scalar factors.
Keep every original \(\lambda_k\) in \(Q_G\). Evaluating the identity on the surviving eigenspaces and taking
\(u_i=-\lambda_i+(N-1)/2\) gives
\[
 p_i=\frac{A(u_i)}{\prod_{k\ne i}(\lambda_k-\lambda_i)}.
\]
The denominators have absolute value at least \(1\). By
\eqref{eq:real-branch-derived}, each signed minor applied to \(v_0\)
has norm at most \((N-1)!(B+N+L)^{N-1}\le T^{4N}\). In particular,
\(|s_i|\|R_i x_l(v_0)\|^2\le T^{4N}\) by
\eqref{eq:real-branch-tensor-form} and the \((l,l)\) minor.

The \((i_0,i_0)\) minor is the Capelli determinant of the complement
of \(z\). On smooth vectors the bounded intertwiner \(P\) commutes
with its derived action. Comparing the two Harish--Chandra shifts
of rank \(N\) and \(N-1\) therefore gives
\begin{equation}
 P\bigl((p_i x_{i_0}(y))_{i_0}\bigr)
   =\gamma_i P y,\qquad
 \gamma_i=\frac{\prod_j(\mu_j-\lambda_i+1/2)}
                  {\prod_{k\ne i}(\lambda_k-\lambda_i)},\qquad
 |\gamma_i|\le T^N .
 \label{eq:real-branch-subgroup-minor}
\end{equation}
Put \(\xi=j u_0\). The \(L^1(H)\) matrix unit
\(e=d_\sigma\overline{\langle u_0,\sigma(\cdot)u_0\rangle}\) from
the preceding argument acts on \(\pi|_H\) as the orthogonal
projection onto \(\mathbb C\xi\). It acts on \(\pi_i|_H\) as an
orthogonal projection \(Q_i\), by the self-adjoint idempotent
identities. Choose a smooth vector \(\eta\) with
\(\langle\eta,\xi\rangle=1\) and put \(a=x_{i_0}(\eta)\). Since
\(H\) fixes this coordinate, integrating the equality in
\eqref{eq:real-branch-tensor-form} on \(\Pi(h)y\) against \(e(h)\)
gives, for smooth tuples \(y\),
\[
 \langle\xi,(p_i y)_{i_0}\rangle
    =s_i\langle b_i,R_i y\rangle,\qquad b_i=Q_i R_i a .
\]
With \(y=a\), \eqref{eq:real-branch-subgroup-minor} yields
\(s_i\|b_i\|^2=\gamma_i\). This averaging takes place in the
unitary Hilbert spaces of the summands. For each \(l\) we obtain
\[
 (g^{-1})_{l i_0} F(g)
   =\sum_i s_i\langle b_i,\pi_i(g) R_i x_l(v_0)\rangle .
\]
Schur orthogonality bounds the square integral of each summand by
\(T^{5N}/d_{\pi_i}\). For the derived group \(SU(p,q)\), the
formal degree in a fixed Haar measure is proportional to the product
of the absolute root pairings of the Harish--Chandra
parameter \cite[Theorem~(8.1), p.~41]{ar4-atiyah-schmid}.
On \(U(p,q)\) this gives a common constant times
\(\prod_{a<b}|\lambda_a-\lambda_b|\). The compact central factor
has the same contribution to each squared integral because its
character is unitary. Decreasing
one coordinate by \(1\) changes only
\(N-1\) factors and each ratio is at most \(2\), since every difference in a surviving
shift is a positive integer and changes by at most one. Thus
\(d_\pi/d_{\pi_i}\le 2^{N-1}\le T^N\).
Cauchy--Schwarz over \(i\), followed by summation over \(l\),
introduces at most \(N^3\) in the bound \(T^{6N}/d_\pi\).
This proves \eqref{eq:real-branch-transverse-moment}.

\emph{A translate normalized by its reproducing scalar.}
For a matrix unitary group \(D\) of matrix size \(r_D\), let
\(B_D(\delta)=\{g\in D:\|g-I\|_F\le\delta\}\) and
\(D(R)=\{g\in D:\|g\|_F\le R\}\). Any Haar measure on it satisfies
\begin{equation}
 \operatorname{vol}D(R)
 \le(1+2R^2/\delta)^{2r_D^2}\operatorname{vol} B_D(\delta).
 \label{eq:real-branch-volume}
\end{equation}
Use the Frobenius version of the
\hyperlink{proof.weighted-bessel-tail-haar}{Haar volume bound} for
\(D\) with the identity homomorphism and no translate. With
\(\delta=1/4\), summing \eqref{eq:real-branch-volume} over dyadic
shells gives
\begin{equation}
 \int_D\|g\|_F^{-u}\,dg
 \le 2\,33^{2r_D^2}\operatorname{vol}B_D(1/4),
 \qquad u\ge 4r_D^2+1.
 \label{eq:real-branch-power-integral}
\end{equation}

Let \(Y=2T^{8N}\). By \eqref{eq:real-branch-transverse-moment}, the
region \(S=\{g:\|g^{-1}z\|^2\le Y\}\) carries square integral at
least \(1/(2d_\pi)\). This region is left \(H\)-invariant. A vector
\(u\) of Hermitian norm one is the image of \(z\) under a matrix
\(b_u\) with \(\|b_u\|_F^2\le N+2\|u\|^2\). To construct it, take
\(u=u_++u_-\) in the positive and negative subspaces, with lengths
\(a_+,a_-\) satisfying \(a_+^2-a_-^2=1\). First map \(z\) to the
direction of \(u_+\) by an element of the compact group, then act
in the span of the two directions by the block with diagonal
\(a_+\) and off-diagonal \(a_-\). The compact map alone suffices
when \(u_-=0\).

Apply this with \(u=g^{-1}z\) for \(g\in S\). Since \(g b_u\in H\),
every left coset in \(S\) has a representative of Frobenius norm
at most \(R_0=(N+2Y)^{1/2}\). Put \(R_G=2R_0\). The left translates
of each representative by \(B_H(1/4)\) belong to \(G(R_G)\).
Quotient integration with \(dg\) and \(dh\) bounds the quotient
volume of \(H\backslash S\) by
\(\operatorname{vol}G(R_G)/\operatorname{vol}B_H(1/4)\). It also
identifies the square integral on each fiber with
\(\|P\pi(g)v_0\|^2/d_\sigma\), by Schur on \(H\). Consequently some
representative \(g_*\) has \(\|g_*\|_F\le R_0\) and
\begin{equation}
 c=\|P\pi(g_*)v_0\|^2/d_\sigma\ge
  \frac{\operatorname{vol}B_H(1/4)}
       {4d_\pi\operatorname{vol}G(R_G)} .
 \label{eq:real-branch-normalized-lower}
\end{equation}
Here the factor \(4\) allows choosing a value at least half the
average, and the fiber integral is independent of the representative.

For \(\delta=(4L)^{-1}\), the logarithm of \(g\in B_G(\delta)\)
belongs to the real Lie algebra and has Frobenius norm at most
\(2\delta\). This follows from the convergent logarithm series and
\(g^{-1}=Jg^*J\). Integrating the derived orbit along the exponential
and using \eqref{eq:real-branch-derived} shows that
\(|\langle v_0,\pi(g)v_0\rangle|\ge 1/2\) on this ball. Schur on
\(G\) gives \(d_\pi\operatorname{vol}B_G(\delta)\le 4\).
As \(R_G\le T^{O(N)}\), \eqref{eq:real-branch-volume} and
\eqref{eq:real-branch-normalized-lower} yield
\begin{equation}
 \|g_*\|_F\le T^{O(N)},\qquad
 c\ge \operatorname{vol}B_H(1/4)\exp(-C_0N^3\log T)
 \label{eq:real-branch-local-scale}
\end{equation}
for an absolute \(C_0\).

\emph{Decay of the lowest-type coefficient.}
For a group of matrix size \(M\) in this argument, let \(\beta\) be its
Harish--Chandra parameter with opposite-sign gaps at least
\(1000M^3\). If \(\tau\) is the representation and \(V\) is its
lowest compact type, we claim
\begin{equation}
 \|P_V\tau(g)|_V\|_{\mathrm{op}}
  \le \exp(100M^3)\|g\|_F^{-40M^2} .
 \label{eq:real-branch-lowest-decay}
\end{equation}
Both parameters here are regular in the decreasing order, and
their compact weights satisfy the dominance condition in the
\hyperlink{proof.shared-discrete-series-decay}{lowest-type compression bound}.
With \(c=40M^2\) within the opposite-sign gap, that bound is
\((2/\|g\|_{\mathrm{op}})^c\) for the full compression. Since
\(\|g\|_F\le\sqrt M\|g\|_{\mathrm{op}}\) and
\((2\sqrt M)^c\le\exp(100M^3)\), it gives
\eqref{eq:real-branch-lowest-decay}. In particular the row's
diagonal lowest-type coefficient is integrable by
\eqref{eq:real-branch-power-integral} with \(M=N-1\).

\emph{Transversal integrals and first variation.}
Let \(v=\pi(g_*)v_0\), \(k(g)=\langle v,\pi(g)v\rangle\),
\(G_0=\|g_*\|_F\), and \(D_0=40N^2\). Conjugating
\eqref{eq:real-branch-lowest-decay} by \(g_*\) gives
\[
 |k(g)|\le M_0\|g\|_F^{-D_0},\qquad
 M_0=\exp(100N^3)G_0^{2D_0} .
\]
For \(a\in G\), put \(\ell=\|a z\|\ge 1\). By the same block
construction write \(a=b_{az}h_1\) with \(h_1\in H\). Setting
\(x=b_{az} h\), we have \(\|x\|_F\ge\ell\) and
\(\|h\|_F\le \sqrt{N+2}\,\ell\|x\|_F\). For
\(u=4(N-1)^2+1\), this gives
\[
 \int_H |k(a h)|\,dh
 \le M_0(N+2)^{u/2}\ell^{-D_0+2u}
       \int_H\|h\|_F^{-u}\,dh.
\]
In particular \(D_0-2u\ge 2N+5\).

For \(X\) in the Lie algebra of \(H\) with \(\|X\|_F\le 1\),
let \(A_h(t)=k(\exp(-tX)h)\). The bound for the second derived
word in \eqref{eq:real-branch-derived} and
\(\|\operatorname{Ad}(g_*^{-1})X\|_F\le G_0^2\) give
\(\sup_t |A_h''(t)|\le L^2G_0^4\). For \(|t|\le 1\) we also
have \(|A_h(t)|\le M_0 e^{D_0}\|h\|_F^{-D_0}\), since the
operator norm of \(\exp(tX)\) is at most \(e\). Taylor's formula
at \(t=\|h\|_F^{-D_0/2}\) bounds
\[
 |A_h'(0)|\le
 (2M_0 e^{D_0}+L^2G_0^4/2)\|h\|_F^{-D_0/2} .
\]
Both integrals are bounded using \eqref{eq:real-branch-power-integral}.
Dividing by the same \(c\) of \eqref{eq:real-branch-local-scale},
we get the stated transversal and first-variation bounds with a
single \(\exp(C_1N^3\log T)\). For the product over real places
they give one \(Q\le C d n^3\log b\), with
\(d=[F:\mathbb Q]\). The weaker exponent \(C d n^4\log b\) in
the depth argument also suffices. Using the reproducing identity at
\(x\exp(tX)\), translation puts the variation on the kernel as
\(k(\exp(-tX)h)-k(h)\). Its \(L^1\)-norm is at most \(|t|\) times
the first-variation bound, by integration along that curve and
left invariance of Haar measure. This gives the stated Lipschitz
bound for \(f\) and supplies the transversal estimate for the
Poincar\'e seed.

\teamanchor{proof.principal-short-lattice-reduction}%
\paragraph{Reduction at a point with a short lattice.}\label{sec:principal-short-lattice}
Write \(g=g_0g_1\) and
\(\operatorname{rd}(E)=|\Delta_E|^{1/(2d)}\). At an adelic
point \(x\), put \(L=Y_0(E)\cap x_f\widehat{\Lambda_Y}\)
in the finite adeles of the row space.
At the real places give \(L\) the Euclidean norms from
\(x_v^{-1}\) and the adapted frames. In these norms the
original Hermitian form is represented by a self-adjoint
involution \(J_v\). The finite lattice \(L\) is self-dual
for the original \(E/F\)-Hermitian form.

For an \(\mathcal O_E\)-lattice \(D\) of rank \(k>0\) with
induced Hermitian norms, use the size
\[
 \operatorname{sz}(D)
 =\left(2^{dk}|\Delta_E|^{-k/2}\operatorname{covol}(D)\right)^{1/(2dk)} .
\]
The covolume uses one complex embedding over each real place
of \(F\), and quotients use the orthogonal quotient norms.
Write \(\ell(D)\) for the minimum size of a nonzero sublattice
and \(h(D)\) for the maximum size of a nonzero torsion-free
quotient. Put \(\ell=\ell(L)\).
For any nonzero integral ideal \(\mathfrak b\) and
\(0\ne y\in\mathfrak b L\), write \(L\cap Ey=\mathfrak a y\).
The quotient \(L/(L\cap Ey)\) is torsion-free and hence projective
over \(\mathcal O_E\). Splitting this quotient and multiplying the
summands by \(\mathfrak b\) gives
\(\mathfrak b L\cap Ey=\mathfrak b\mathfrak a y\).
Thus \(1\in\mathfrak b\mathfrak a\) and
\(\mathrm N\mathfrak a\le1/\mathrm N\mathfrak b\).
At each complex place the line map \(c\mapsto c y_v\) multiplies
area by \(\|y_v\|^2\). The covolume of \(\mathfrak a\) in the chosen
complex Lebesgue measure is
\(2^{-d}|\Delta_E|^{1/2}\mathrm N\mathfrak a\).
Substituting in the rank-one size formula gives
\(\operatorname{sz}(\mathfrak a y)^{2d}
=\mathrm N\mathfrak a\prod_v\|y_v\|^2\), hence
\[
 \prod_{v\mid\infty}\|y\|_v
 =\operatorname{sz}(\mathfrak a y)^d(\mathrm N\mathfrak a)^{-1/2}
 \ \ge\ \ell^d\sqrt{\mathrm N\mathfrak b}.
\]
In particular, failure of the product lower bound with
\(s^d\sqrt{\mathrm N\mathfrak b}\) forces \(\ell<s\).

\paragraph{Covering integral homomorphisms.}
Let \(D_1,D_2\) be Hermitian \(\mathcal O_E\)-lattices
of ranks \(a,b>0\), with \(\ell(D_1)\ge l>0\) and
\(h(D_2)\le u\). Give the real space of complex-linear
placewise homomorphisms from \(D_1\) to \(D_2\) its sum of
Hilbert--Schmidt squares. The lattice
\(\mathcal L=\operatorname{Hom}_{\mathcal O_E}(D_1,D_2)\)
has covering radius at most
\[
 \frac{ab\sqrt d}{2}\,\operatorname{rd}(E)\frac{u}{l}.
\]
Indeed, the trace pairing of \(\mathcal L\) with the reverse
homomorphisms is \(\operatorname{Tr}_{E/\mathbb Q}\operatorname{tr}(BT)\).
Its trace dual is
\(\mathfrak D_E^{-1}\operatorname{Hom}_{\mathcal O_E}(D_2,D_1)\),
as one sees in integral bases at the finite places. It follows
that the Euclidean dual elements are \((2B_v^*)_v\) for \(B\)
in this trace dual. In the real Hilbert--Schmidt product they pair
with \(T\) by \(\sum_v2\operatorname{Re}\operatorname{tr}(B_v T_v)\),
which is the field trace. The forward homomorphism lattice has real
dimension \(2dab\), and the local reverse matrix trace pairing is
perfect over the integers before applying the field trace.

For such a nonzero \(B\), of rank \(j\), its image in
\(\mathfrak D_E^{-1}D_1\) has size at least
\(l/\operatorname{rd}(E)\). Indeed the different times the
image lies in \(D_1\), and multiplication by the different
changes its size by \(\operatorname{rd}(E)\).
The size of \(D_2/\ker B\) is at most \(u\). Taking
determinants of \(B_v:D_{2,v}/\ker B_v\to\operatorname{im}B_v\)
in the orthogonal quotient and induced norms gives real determinant
\(|\det B_v|^2\) at \(v\). Comparing covolumes gives
\[
 \Big(\prod_v|\det B_v|\Big)^{1/(dj)}
 \ \ge\ \frac{l}{u\operatorname{rd}(E)}.
\]
The \(dj\) nonzero singular values then give
\(\big(\sum_v\|B_v\|_{\mathrm{HS}}^2\big)^{1/2}
\ge\sqrt d\,l/(u\operatorname{rd}(E))\) by the
arithmetic--geometric mean inequality. The
\hyperlink{proof.euclidean-covering-transference}{Euclidean transference bound}
in dimension \(2dab\), with dual minimum at least
\(2\sqrt d\,l/(u\operatorname{rd}(E))\), gives the stated radius.
For either rank zero the homomorphism space has radius zero.

\paragraph{The short isotropic step.}
Suppose \(\ell<1/2\). The Harder--Narasimhan polygon of the
Hermitian \(\mathcal O_E\)-lattice \(L\) gives saturated steps and
decreasing slopes on the successive quotients. Here the
normalized slope is \(-\log\operatorname{sz}\), so their sizes
increase strictly \cite[\S1.2, pp.~438--439]{lt4bostchen}.
At a step \(R_i\) the largest quotient size is its last
successive size, and the least size of \(L/R_i\) is the
next successive size. These assertions follow by comparing
the degree polygon with the chords ending or starting at
the vertex for \(R_i\). They also give that the first
successive size is \(\ell\).

Every step of last size smaller than \(1/2\) spans an
isotropic space for the original Hermitian form. Indeed this
form induces an integral map \(R_i\to\overline{R_i}^{\,*}\)
of operator norm at most \(1\) at each real place, since
\(J_v\) is isometric. The integral metric dual has least
size \(1/h(R_i)\), since duality negates and reverses the
slopes \cite[\S1.3, (2), p.~439]{lt4bostchen}. If the
map were nonzero, its determinant on the quotient by its
kernel would give a geometric mean singular value at least
\(1/h(R_i)^2>1\). This contradicts the operator norm bound.
Consequently the number \(p\) of successive sizes below
\(1/2\) is at most the signature bound \(q\), and \(p\ge1\).
The weighted bottom row has negative index \(m/2\), so \(q=m\)
is a valid upper bound at every infinite place.

Write \(s_1=\ell<s_2<\cdots<s_p<s_{p+1}=1/2\) for these
sizes with the cutoff appended, and put \(\rho=(2\ell)^{1/q}\).
The product of the \(p\) ratios \(s_i/s_{i+1}\) is
\(2\ell\). Some ratio is therefore at most \(\rho\).
For this step \(R=R_i\) and \(W=ER\), use
\(h=s_i\) and \(l=s_{i+1}\). Then
\[
 h(R)\le h,\qquad \ell(L/R)\ge l,\qquad
 h/l\le\rho,\qquad h^2\le\rho/4 .
\]
The last bound follows from \(h\le\rho/2\) and \(0<\rho<1\).

\paragraph{A fundamental set for the unipotent radical.}
Put \(P=L\cap W^\perp\) and \(k=\dim_E W\).
The integral form identifies \(L/P\) with
\(\overline R^{\,*}\). Indeed, self-duality gives all integral
covectors on \(L\), and \(R\subset L\) is a saturated
summand. At a real place the quotient norms agree because
\(V_v=W_v\oplus V_{0,v}\oplus J_vW_v\) is Euclidean
orthogonal, with \(V_{0,v}\) stable under \(J_v\).
In these coordinates the radical of the parabolic
stabilizing \(W\) has Lie algebra of matrices of the form
\[
 \begin{pmatrix}
  0&A&Z\\
  0&0&-J_{0,v}A^*\\
  0&0&0
 \end{pmatrix},
 \qquad Z^*=-Z ,
\]
where \(J_v\) identifies \(J_vW_v\) with \(W_v\).
The first layer \(A\) maps \(V_{0,v}\) into \(W_v\).
Its displayed lift has Hilbert--Schmidt norm
\(\sqrt2\|A\|_{\mathrm{HS}}\). The center consists of
the \(Z\) blocks. All triple matrix products vanish.

The covering bound on
\(\operatorname{Hom}_{\mathcal O_E}(P/R,R)\) gives an
integral approximation to the first layer, since
\(P/R\subset L/R\) is isometric onto its image and
\(\ell(P/R)\ge l\). Any such integral first-layer map
extends to a rational element preserving \(L\) in
the Lie algebra. To see this, extend it to an
endomorphism \(D\) of \(L\), with image in \(R\)
and killing a complement of \(P\). The adjoint
\(D^\dagger\) for the original Hermitian form preserves
\(L\) by self-duality, kills \(P\), and has image in
\(W^\perp\) because \(D\) kills \(R\).
Then \(D-D^\dagger\) is the required lift.
The radius for the first-layer error modulo the center,
in the total Hilbert--Schmidt norm, is at most
\[
 \sqrt2\frac{(r-2k)k\sqrt d}{2}
       \operatorname{rd}(E)\frac h l
 \ \le\ \frac{r^2\sqrt d}{8\sqrt2}\operatorname{rd}(E)\rho.
\]
For the center, use the homomorphisms from \(L/P\) to
\(R\), for which the source has least size
\(1/h(R)\ge1/h\). Approximate half the desired center
and take \(D-D^\dagger\). The adjoint is isometric in
the chosen norms. The resulting radius is at most
\[
 k^2\sqrt d\,\operatorname{rd}(E)h^2
 \ \le\ \frac{r^2\sqrt d}{16}\operatorname{rd}(E)\rho .
\]

Let \(Y\) be a real logarithm in the radical. Apply the
first radius bound to \(Y/(2g)\). Write
\(Y=2gY_0+A+2gZ_1\) with \(Y_0\) rational and integral
on \(L\), \(Z_1\) central and \(\|A\|\) at most \(2g\)
times the first radius. Apply the second radius bound
to \((2gZ_1+[A,2gY_0]/2)/g\). This gives a rational
center \(Z_0\) integral on \(L\) and a real central error
\(Z'\) with \(\|Z'\|\) at most \(g\) times the second
radius. The two-step Baker--Campbell--Hausdorff identity
gives
\[
 \exp Y=\exp(2gY_0+gZ_0)\exp A\exp Z',
 \qquad
 \|A\|+\|Z'\|\le \frac{r^2\sqrt d}{4}\,
                         g\operatorname{rd}(E)\rho .
\]
The first exponential is congruent to the identity
modulo \(g\) on \(L\). Indeed its finite sum is
\(1+2gY_0+gZ_0+2g^2Y_0^2\), and the same argument
applies to its inverse. This gives the principal level
on \(L\) even at primes over \(2\).

For \(n\in N_W(\mathbb A_F)\), first move its finite
component into \(x_f K_Y((g))x_f^{-1}\) by left
multiplication by a rational element of \(N_W\). The
polynomial logarithm identifies its finite-adelic points
with those of its Lie algebra, where the approximation
follows from the density of \(F\) in its finite adeles. Use the
preceding real factorization on the remaining real
component. Its rational factor has finite components in
the same conjugate principal subgroup. Expressed in the
frames transported by \(x\), the outcome is
\[
 n x=\gamma x\Big(\big(\exp A_v\exp Z'_v\big)_v,k_f\Big),
 \qquad k_f\in K_Y((g)),
\]
and the sum of the two real norms over the places is at most
\(r^2 d\,g\operatorname{rd}(E)\rho/4\) by Cauchy--Schwarz.
For any cuspidal row \(f\) invariant under this finite
level and with real Lipschitz constant \(L_f\) in the
stated norms, average \(f(x)-f(nx)\) over
\(N_W(F)\backslash N_W(\mathbb A_F)\) with probability
Haar. Its second term averages to zero by cuspidality.
If \(\ell<s\le1/2\), the variation estimate gives
\[
  |f(x)|\le L_f r^2 d\,g\operatorname{rd}(E)(2s)^{1/q}.
\]
Combined with the line calculation, this is the
short-lattice implication at the prescribed bottom
level used in the Poincar\'e argument.

\paragraph{The Poincar\'e test at the core level.}
Set \(A=r^2d\,g\operatorname{rd}(E)\),
\(\mathfrak m=\mathfrak M^{b_1}\), and
\(s=\tfrac12(2e^Q A)^{-m}\), where \(Q\le C d n^4\log b\) is
the uniform real loss just proved for the same translated
lowest-type vector. The finite condition is
\begin{equation}
 \label{eq:principal-core-depth}
 e^Q A(2s)^{1/m}\le\tfrac12,\qquad
 2e^{Q+(6n+9)d}\le R_{\rm c},\qquad
 R_{\rm c}=s^d\sqrt{\mathrm N\mathfrak m}.
\end{equation}
The first inequality is equality. For the second,
\(\log\mathrm N\mathfrak m=db_1\log g\), whereas
\[
 \log 2+Q+(6n+9)d+d\log(1/s)
 =\log 2+Q+(6n+9)d
          +d\bigl(\log 2+m\log(2e^Q A)\bigr).
\]
This is \(O(d^2mr^4\log b)\). The datum has
\(b_1\asymp b\), \(\log g\asymp\log b\), and \(d,m,r\)
bounded by fixed powers of the size variable. Hence the
last display is less than \(\tfrac12db_1\log g\) at the
chosen scale, as required. Use \(R=R_{\rm c}\) below.

The short-lattice estimate of Section~\ref{sec:principal-short-lattice} says that if
some nonzero \(y\) of the transported rational row lattice
\(\mathfrak a\Lambda_Y(x)\), for a nonzero integral ideal
\(\mathfrak a\), satisfies
\[
 \prod_{v\mid\infty}|x_v^{-1}y|_v
       <s^d\sqrt{\mathrm N\mathfrak a},
\]
then \(|f(x)|\le e^Q\|f\|_\infty A(2s)^{1/m}\).

Since \(t\) has irreducible real source and is nonzero, \(f\ne0\).
Choose \(x\) with \(|f(x)|>\|f\|_\infty/2\). The short-lattice estimate
then forces the length product to be at least \(s^d\sqrt{\mathrm N\mathfrak a}\)
for every \(\mathfrak a,y\) at this \(x\).
By orthogonal addition of the norm-one line it follows that
\[
 \prod_{v\mid\infty}|\iota(x_v)^{-1}z|_v\ge R
 \quad
 (0\ne z\in \mathfrak m\Lambda_C(\iota x)).
\]
Indeed, if the \(Y_0\) component is nonzero, its product gives
the bound. A nonzero vector on the added line has coefficient in
\(\mathfrak m\), so the product is at least
\(\sqrt{\mathrm N\mathfrak m}\).

Let \(v_0\) be the tensor of the unit lowest-type vectors
and let \(v_*=\pi_\infty(g_*)v_0\) be the tensor of their chosen
translates, with \(g_*\) viewed as an adelic element trivial at
the finite places. Use the seed
\[
 k^0(g)=1_{K_C}(g_f)\langle v_*,\pi_\infty(g_\infty)v_0\rangle,
 \qquad
 P_x^0(g)=\sum_{\gamma\in U(C_0)(F)}
                k^0\bigl(\iota(x)^{-1}\gamma g\bigr).
\]
At each real place the first vector translate changes only
the constant in \eqref{eq:real-branch-lowest-decay}, so the
coefficient decays with exponent \(40n^2\).

For fixed \(g\), if a term \(\gamma_0\) survives the finite
indicator, the surviving terms are the right coset
\(\Gamma_x\gamma_0\), where
\(\Gamma_x=U(C_0)(F)\cap\iota(x_f)K_C\iota(x_f)^{-1}\).
Conjugation by \(\iota(x_\infty)^{-1}\) identifies its real
image with a discrete subgroup. Its intersection with each
real compact set is finite because the finite coordinates lie
in a fixed compact and the rational group is discrete adelically.
Use the \hyperlink{proof.weighted-bessel-tail-haar}{product packing bound}
with this conjugation, the translate
\(\iota(x_\infty)^{-1}\gamma_0g_\infty\), Frobenius norm and counting
Haar. Take \(\delta\le1\) small enough that only the identity lies
within Frobenius distance \(\delta\) at every real place. The identity
neighbourhood has mass one, so the number of terms in the box of
component radii \(R_v\) is at most
\(\prod_{v\mid\infty}(1+2R_v^2/\delta)^{2n^2}\).
Dyadic summation against the decay exponent \(40n^2\) bounds the
absolute sum uniformly in \(g\). On a compact set the finite component
meets only finitely many right \(K_C\)-cosets, and bounded real right
translates change the component norms by bounded factors. Thus
convergence is locally normal and \(P_x^0\) is bounded and continuous.

Unfold the constant term of \(P_x^0\) along a proper rational
parabolic. Its unipotent quotient is compact and the uniform
absolute bound permits unfolding over the adelic radical.
At a real place, move the translate of the first vector into
the argument of the coefficient. Both vectors in the resulting
untranslated coefficient are compact-finite. By the
\hyperlink{proof.shared-discrete-series-constant-term}{discrete-series constant-term theorem}
for the left and right translates of this Schwartz coefficient,
the resulting real radical integral vanishes. Right convolution by
compactly supported real approximate identities preserves these
zero constant terms and converges in \(L^2\). Thus the bounded
\(P_x^0\) belongs to the cuspidal Hilbert space at level \(K_C\)
on the finite-volume adelic quotient.

Let \(e\) be the product of the \(L^1\) formal-degree projectors
for the vectors making up \(v_0\), formed with the respective
real Haar measures. Since \(\pi_\infty(e)v_0=v_0\), convolution
on the right by \(e\) fixes each summand of \(P_x^0\). The
uniform bound on the absolute sum permits integration against
\(e\) term by term. Thus \(R(e)P_x^0=P_x^0\). The
\hyperlink{proof.shared-discrete-series-projector}{projector correspondence}
for the real tensor gives a bounded intertwiner \(T_{\rm c}\)
into the cuspidal Hilbert space with \(T_{\rm c}(v_0)=P_x^0\).

At the prescribed finite level, local Sobolev embedding on
each real quotient chart gives the smooth representative of the
image of every smooth vector. It also bounds evaluation at any
fixed adelic point by a finite sum of Hilbert norms of derived
vectors, with the order depending only on the real dimension.
This proves the evaluation condition in the actual multiplicity
space. The same bound at \(xg_\infty\) follows by evaluating
\(\pi(g_\infty)u\) at \(x\). Commuting the fixed Sobolev
operators with \(\pi(g_\infty)\) via the adjoint action gives
one moderate-growth exponent for all right derivatives, by
applying the bound to each derived \(u\). The center acts by
the given infinitesimal character.

The translates of \(v_0\) span a dense subspace of the Hilbert
tensor. Convolution by a fixed compactly supported smooth function
maps Hilbert convergence to convergence in every Sobolev norm, by
moving derivatives onto that function. Taking a smooth approximate
identity thus approximates each smooth vector by convolutions of
finite sums of translates of \(v_0\), in the smooth topology.
Their images have zero constant terms, and local uniform convergence
preserves these means over the compact unipotent quotients. This
gives the required smooth multiplicity map of trivial character at
\(K_C\).

By continuity of the series and of the smooth representative,
the series with seed \(k_\infty 1_{K_C}\) represents
\(P_x=T_{\rm c}(v_*)=R(g_*)P_x^0\) pointwise.

In \(\int_{[U(Y_0)]}\overline{P_x(\iota h)}f(h)\,dh\), unfold
using right cosets by
\(\iota U(Y_0)(F)\). For each coset represented by \(\gamma\)
the finite part of the integral over \(U(Y_0)(\mathbb A_F)\)
has support either empty or a left translate of
\(K'=\iota^{-1}(K_C)\) in \(U(Y_0)(\mathbb A_{F,f})\).
The orthogonal lattice sum gives the row congruence modulo
\(\mathfrak m\). For a unitary automorphism of a self-dual
lattice, the inverse is the adjoint. Taking the adjoint of
the inverse congruence therefore gives the congruence modulo
\(\overline{\mathfrak m}\) as well. Each prime of \(E\) over
\(g_0g_1\) belongs to one of the two chosen split halves, and
\((g_0g_1)\) is squarefree in \(\mathcal O_E\). Thus
\(\mathfrak m\cap\overline{\mathfrak m}\subset(g_0g_1)\)
and \(K'\) lies in the bottom principal subgroup. For the
stabilizer coset, left translation
by \(x\), \(K'\)-invariance and
\eqref{eq:principal-core-reproducing} give the term
\(\operatorname{vol}(K')c_\infty f(x)\).

For every other supported coset, put \(z=\gamma z_0\).
The support condition implies \(z-z_0\in\mathfrak m
\Lambda_C(\iota x)\) by applying the congruence to \(z_0\).
The stabilizer property makes \(z-z_0\) nonzero and distinct
for distinct cosets. Since \(z\) has Hermitian norm one,
\(|\iota(x_v)^{-1}z|_v\ge1\). The triangle inequality gives
\[
 |\iota(x_v)^{-1}z|_v
 \ \ge\ (1+|\iota(x_v)^{-1}(z-z_0)|_v)/3 .
\]
By \eqref{eq:principal-core-transversal}, the absolute tail is at most
\[
\|f\|_\infty e^Q|c_\infty|\operatorname{vol}(K')
\sum_{0\ne y\in\mathfrak m\Lambda_C(\iota x)}
 \prod_{v\mid\infty}
 \left((1+|\iota(x_v)^{-1}y|_v)/3\right)^{-(2n+5)}.
\]

To bound this sum, group the vectors into boxes indexed by
\(j_v\ge0\) with \(2^{j_v}\le1+|\iota(x_v)^{-1}y|_v
<2^{j_v+1}\). Set \(D_{\mathbf j}=\prod_v2^{j_v+1}\).
In the norm on \(\prod_v\mathbb C^n\) obtained by taking the
maximum of the component norms scaled by \(2^{-j_v-1}\), the
box lies in the unit ball and two distinct points are at
distance at least \(D_{\mathbf j}^{-1/d}\). This follows from
the lower product bound for their difference. Packing disjoint
balls of half that radius bounds the count by
\((1+2D_{\mathbf j}^{1/d})^{2nd}\le
3^{2nd}D_{\mathbf j}^{2n}\).
The product of the quantities \(1+|\iota(x_v)^{-1}y|_v\)
is at least \(R\), so one power of that product supplies \(R^{-1}\).
Summing the remaining weights over the boxes gives
\[
 \frac{3^{(4n+5)d}\,2^{2nd}}{R}
     \sum_{\mathbf j\in\mathbb Z_{\ge0}^{d}}2^{-4\sum_v j_v}
 =\frac{(3^{4n+5}2^{2n}\,16/15)^d}{R}
 \le\frac{e^{(6n+9)d}}{R}.
\]
This bound also justifies absolute unfolding. The bound
\(R\ge 2e^{Q+(6n+9)d}\) in \eqref{eq:principal-core-depth} makes
the tail at most \(\|f\|_\infty|c_\infty|\operatorname{vol}(K')/2\).
Since \(|f(x)|>\|f\|_\infty/2\), the stabilizer term exceeds the
tail in modulus and the period is nonzero.

For an arbitrary nonzero \(w\) in the smooth row tensor, the
pairing against \(\overline{P_x}\) defines a continuous functional on the
row Hilbert tensor. Indeed \(t\) is bounded into \(L^2\), and
\(P_x\circ\iota\) is bounded on the finite-volume row quotient.
The tensor of the local irreducible unitary representations
is irreducible for the product real group, so the span of the
real translates of \(w\) is Hilbert-dense. The functional is
nonzero on \(w_*\), hence nonzero on some real translate of
\(w\). Right invariance of the quotient measure moves the
inverse translate to \(P_x\).
The resulting ambient vector is still a translate of the fixed
lowest-type vector \(v_0\) at each real place. Evaluating \(T_{\rm c}\)
on the tensor of those vectors gives \(u\in\mathcal H_{\rm c}\).
Combining the seed translate with the translate of the row variable
gives \(a_\infty\) and the claimed nonzero period at the prescribed
finite level.
\end{proof}

\paragraph{The endpoint scalar at a specified coefficient place.}
\teamanchor{proof.weighted-endpoint-local-scalar}%
Set \(\zeta_\vartheta=c'_\vartheta/c'_1\) for this common path.
At a coefficient reading \(\iota\) with
\(\ell\nmid \operatorname N Q_\vartheta\), use the
\hyperlink{proof.shared-square-valuation}{bound for a product of squares}
with \(s\le2m^2\) on the two paths. Under its inverse-ratio allowance
\(v_\ell\), this gives
\begin{equation}
\label{eq:weighted-completion-scalar}
   \log|j_\iota(|\zeta_\vartheta|^{-2})|_\ell\le4m^2t v_\ell .
\end{equation}

\paragraph{The residue indicators in the arithmetic jet.}
\teamanchor{proof.weighted-endpoint-edge-transport}%
Apply the \hyperlink{proof.shared-cm-residue-transport}{normalized residue expansion}
to the \(n'\)-by-\(n\) matrix \(S_e\) modulo \(\mathfrak m_\vartheta\),
with vacuum \(v_{\rm int}=v^{nn'}v_0\). Index dual matrices \(B\) by
their transposes, so the trace pairing becomes
\([S_e,B]=\sum_{i,j}(S_e)_{ij}B_{ij}\).
For a lift \(\widetilde B\) on the support \(U_\vartheta\) of the
modulus, the dual-half translation has argument
\(x_B=\overline{\mathbf 1_{U_\vartheta}\lambda_\vartheta^{-1}
\widetilde B}\). Its coefficient is
\(|R_\vartheta|^{-nn'}\psi_\vartheta(-[S_e,B])\) for the primitive
character \(\psi_\vartheta\) at \(\lambda_\vartheta\).
The sum of the conjugate coefficient moduli is one.

For \(k,k'\) in the standard compact groups, the finite
Weil action on the indicator datum is
\[
 \omega_{a,b,f}(k,k')F_e^\circ
 =\chi_{e,\vartheta}\!\left(\frac{\det\widetilde k'}
                                  {\det\widetilde k}\right)
     v^{nn'}\operatorname{name}_{\mathfrak m_\vartheta}
             (\mathbf 1_{\widetilde k'S_e\widetilde k^{-1}})v_0 .
\]
The tildes on \(k,k'\) now denote reductions. Indeed the
transformed indicator is evaluated at
\((\widetilde k')^{-1}X\widetilde k\), and the splitting
characters give the displayed determinant quotient.
The components of \(\chi_{e,\vartheta}\) are
\(\omega_w^{j+1}\) in \(V\) and
\((\omega_w\vartheta_w)^{j+1}\) in \(Z\).
The indicator index changes by the inverse of the action on
edge matrices in the
\hyperlink{proof.weighted-endpoint-first-path}{first-path change of basis}.
In the transported tuple sum, the inverse character of this action
cancels the product of the determinant factors.
This gives joint invariance in the class variables with the
fixed input levels, using \((k,k\perp1)\) at the terminal
block. The arithmetic readings preserve this exact identity
on the combined finite sum.

\paragraph{Transport of the integral gauge.}
\teamanchor{proof.weighted-endpoint-edge-gauge}%
Put \(J=g^{b_1}\), \(q_\vartheta=\mathrm N Q_\vartheta\).
For an embedding \(\iota:\mathbf C\to\mathbf C_\ell\) with
\(\ell\nmid q_\vartheta\), use the Weyl gauge at a finite
point \(g_0\) given by the maximum absolute value after
transporting by \(g_0^{-1}\) at the readings
\(\iota\circ\Phi_\tau\circ{\rm conj}\). The transport uses
the determinant exponents \(e_{z,j,\tau}\).
Use the \(\iota\)-integral span \(\mathrm{Std}_J\) of
\(T(x)v_{\rm int}\) with \(Jx\) integral above \(\ell\).
Since \(q_\vartheta J\in\mathfrak m_\vartheta\), \(Jx_B\)
is integral above \(\ell\). Also \(|R_\vartheta|\) divides
\(|\mathrm N_{E/\mathbf Q}(q_\vartheta J)|=(q_\vartheta J)^{2f}\).
The Fourier identity shows that
\(J^{2f nn'}F_e^\circ\in\mathrm{Std}_J\), using the fact that
the phases are roots of unity.

Make \(g,h\) integral at the places over \(\ell\) by independent
rational unitary changes, using
\hyperlink{proof.unitary-weak-approximation}{weak approximation}.
Rational covariance transports both gauges to the integral points.
The Weyl matrices and their inverses are integral there and preserve
the maximum norm. The finite action also preserves
\(\mathrm{Std}_J\). Indeed, the move of the vacuum is the
finite Weil multiplier divided by its squared complex
modulus times the sum indexed by the intersection lattice
quotient. Its multiplier and index are \(\ell\)-units,
since the standard lattice and its inverse image agree at
the primes above \(\ell\). For the multiplier one uses
the product of the local determinant absolute values of
the intersection frame. The algebraic character valuation
formula gives units for both determinant characters at the
integral points. Conjugation of the translations moves
\(x\) by \(X\mapsto hXg^{-1}\), preserving the integral
condition on \(Jx\) over \(\ell\).

The
\hyperlink{proof.weighted-local-source-gauge}{normalized CM product calculation}
applies with \(\delta=J\) and the multiplier \(c_0=1\)
of \(\mathrm{per}\). The prime-to-\(\ell\) frame in that
calculation expresses the normalized data by elliptic
products at \(y_i\) with \(n_0J y_i\in\Lambda\), where \(n_0\)
is prime to \(\ell\). The coefficients
\(\iota((s_0/u_0)\overline{\Phi_\tau(w_i)})\) are integral,
and the frame-length denominator is a unit. The derivative
algebra of the marked elliptic model has integral constant
terms and is preserved by \(d\,\partial_z\).
The isogeny identity then makes the derivatives of the
translated factors integral after rescaling by
\(\overline{n_0J}d\). The chain rule on the products bounds the
factorial jet paired with a homogeneous integral polynomial
of degree \(D_{z,j}\) by \(|\iota(Jd)|_\ell^{-D_{z,j}}\).
The integral Schur entries have exactly this degree when
nonzero. Combining the entrywise estimate with the
ultrametric inequality and the rational changes, the matrix
\[
       J^{2f nn'}(Jd)^{D_{z,j}}J_e(g,h)
\]
preserves the integral gauges between the two class points.
The fixed integer \(\nu=J^{2f n_*^2}(Jd)^{C_{\rm W}}\) works
for all edges and all \(\iota\) above \(\ell\nmid q_\vartheta\).

\paragraph{Complex readings of the same arithmetic edge.}
\teamanchor{proof.weighted-endpoint-edge-growth}%
The normalized Taylor series of the finite translates
have algebraic coefficients by the marked CM products and
finite recovery in the
\hyperlink{proof.weighted-cm-jet-transport}{CM Taylor transport}.
The finite Weil moves are combinations of translations
with algebraic multipliers, and the extra determinant
characters are algebraic as well. Thus the integral Schur
polynomials give algebraic jets on the same data.
The scalar \(\beta_{z,j}\) is used in the complex
automorphic identity before these arithmetic readings.

For \(\sigma\) fixing \(K\), use the
\hyperlink{proof.shared-cm-residue-transport}{named-residue transport}
on \(S_e\) modulo \(\mathfrak m_\vartheta\). Thus \(L_\sigma F_e^\circ\)
is a central move of the same residue indicator, multiplied by
\(\sigma(v^{nn'})c_\sigma\). The Weil move \(G\) keeps its argument and
contributes the ratio \(\sigma(\Delta_f(G))/\Delta_f(G)\) by
\eqref{eq:weighted-cm-weil-transport}. This ratio and the transported
extra determinant characters have modulus one by the principal-ideal
norm formulas. When \(\sigma\) restricts to conjugation on \(K\),
compose it on the output with complex conjugation, which preserves
the norm in the real Weyl Gram matrices.

The moved-vacuum envelope \eqref{eq:weighted-cm-envelope} at the
trivial twist has \(M=\exp(C_d(N_1nn'+1)^2)\). It applies to the
normalized residue expansion since the sum of its coefficient
moduli is one. For unit input and dual test vectors in the conjugate
Weyl norms, take row lengths \(r_{\tau,i}\) and degree
\(D'=\sum_{\tau,i}r_{\tau,i}\). The Taylor scale \(t_\sigma\)
gives squared scale \(A=\Omega^{-D'}\). Apply the
\hyperlink{proof.shared-gaussian-jet-factorial}{factorial bound}
\eqref{eq:shared-gaussian-factorial-bound} in dimension \(D_0=fnn'\)
to obtain
\[
 \|\sigma J_e(g,h)\|_{\mathrm W}\le M4^{D_0}
   \exp\left(\frac12\sum_{\tau,i}
     \bigl[\log(r_{\tau,i}!)+(1-\log\Omega)r_{\tau,i}\bigr]\right).
\]
Here \(\log 2\le1\), and degree zero is covered by evaluation at zero.

\paragraph{Finite class sums and an integer that clears the endpoint period.}
\teamanchor{proof.weighted-endpoint-finite-evaluation}%
In the arithmetic realization of \(\mathcal E_\vartheta\), the last
path has two definite chains of \(m\) arrows. Write \(K_{z,j}\) for
the level at step \(j\) on side \(z\in\{-,+\}\). Put \(J=g^{b_1}\)
and keep \(\mathfrak m_\vartheta=\mathfrak bQ_\vartheta\) and
\(q_\vartheta=\#(\mathcal O_E/Q_\vartheta)\). The residue
ring for every arrow is \(\mathcal O_E/\mathfrak m_\vartheta\), and
\(q_\vartheta J\in\mathfrak m_\vartheta\). Write \(n_*=2n_m\) for
the rank bound on both chains and \(C_{\rm W}=b_1r^4\) for their
bound on the total number of polynomial Weyl boxes. Each terminal
level is read at its prescribed definite group. The \(+\) terminal
point above a \(-\) point \(h\) is the block point
\(\operatorname{diag}(h,F_\vartheta^m)\), in the given order of its
columns, where
\[
   F_\vartheta=\frac{\overline{\lambda_\vartheta\alpha_{\rm W}}}
                     {\lambda_\vartheta\alpha_{\rm W}}.
\]
Here \(\lambda_\vartheta\) generates the finite modulus and
\(\alpha_{\rm W}\) is the fixed Weil idele. Pair the terminal vectors by the
\hyperlink{proof.weighted-endpoint-compact-branching}{integer branching form}
\(B_{\rm end}\). Its character exponents on the added line satisfy
\(\sum_\tau|s_\tau|\le C_{\rm W}+f\lceil20b\rceil\), and its bilinear
norm in the two Weyl metrics is at most one. Its integer entries and the
rational Gram matrices give the same bound at every complex reading.

The last-path datum is a linear combination of at most
\[
   |\mathcal O_E/\mathfrak m_\vartheta|^{\,n_*^2(4m+2m^2)}
\]
evaluations at edge tuples, with every nonzero coefficient a root
of unity. Expand the two kernels on each tuple before summing over
classes. An intermediate level change on one side moves through the
two adjacent jets. The change in the datum is the product of its
edge characters, which cancels the reciprocal factor from the Weil
action. At the input vertices use level invariance of the two forms.
At the paired terminal vertex move the two arguments by \(k\) and
\(\operatorname{diag}(k,1)\), so the last-coordinate character is
one. The resulting sum over edge tuples is separately right
invariant in the class variable at each integration. This is the
\hyperlink{proof.weighted-short-class-sum}{joint class-sum argument}
applied to two branches with a terminal contraction. Every endpoint
level lies in the chosen principal level, so the
\hyperlink{proof.weighted-free-level}{free-level calculation}
gives class mass one. The endpoint period is the sum over \(2m+1\)
class variables of the combined bracket. Inside the bracket each
summand is one root of unity times the branching pairing of two
products of \(m\) jet matrices, applied to the original endpoint
values. The count uses both input levels and a single terminal level.

Use the integer \(\nu=J^{2fn_*^2}(Jd)^{C_{\rm W}}\) of the
\hyperlink{proof.weighted-endpoint-edge-gauge}{transported edge estimate},
which clears each edge in its two Weyl gauges when \(\ell\nmid q_\vartheta\).

The factor \(JN_1\) clears both \(F_\vartheta\) and its inverse at
every finite place over \(\ell\nmid q_\vartheta\). Indeed,
\(q_\vartheta J/\lambda_\vartheta\),
\(N_1\overline{\alpha_{\rm W}}\), \(\overline{\lambda_\vartheta}\)
and \(\alpha_{\rm W}^{-1}\) are integral finite adeles. Their
product is \(q_\vartheta JN_1 F_\vartheta\). Conjugation gives
the same result for \(F_\vartheta^{-1}\), and \(q_\vartheta\) is a
unit at the coefficient place. In transported Weyl coordinates the
integer branching form is evaluated on the two integral vectors
obtained after the \(m\) steps on each side. Undoing the transport
multiplies the pairing by the character of the extra line at
\(F_\vartheta^m\). The common integer
\[
  N_{\rm end}=(JN_1)^{m\sum_\tau|s_\tau|}\nu^{2m}
\]
therefore makes each summand of the combined bracket integral.
Apply the ultrametric inequality to conclude that
\(N_{\rm end}\mathcal E_\vartheta\) is integral when both input
forms are integral in their transported Weyl gauges. The integer
depends only on the datum. From \(b_1=O(b)\), \(\log J=O(b\log b)\),
\(n_m=O(x^{11/2})\) and \(f=O(x^{11}\log x)\), its logarithm is
\(O_d(x^{30}b^2)\).

At the trivial twist the residue cardinality is \(J^f\).
The \hyperlink{proof.weighted-definite-class-count}{definite class
count} with \(q\le n_*\) and \(M=J\) bounds the number of classes at
each endpoint level by \(\exp(x^{36}(1+\log J))\), since the level
contains the principal subgroup modulo \(J\).

The \hyperlink{proof.weighted-endpoint-edge-growth}{one-step bound on the same arithmetic edge}
gives logarithmic loss at most
\[
 C_d(N_1 n_*^2+1)^2+fn_*^2\log 4
 +\tfrac12 C_{\rm W}(1+\log(C_{\rm W}+1)+|\log\Omega|).
\]
Here \(\log(h!)\le h\log(h+1)\) for each row of length \(h\),
and \(|\log\Omega|=O_d(1+\log x)\) by the field and CM
normalization. Applying the bound to the \(2m\) jets and counting the
class and tuple terms gives total logarithmic loss \(O_d(x^{60}b)\),
since \(B_{\rm end}\) has norm at most one. If the
two input Weyl norms are bounded by \(B,B'\) on these conjugate
values, the endpoint bound is
\(|\sigma\mathcal E_1|\le \exp(O_d(x^{60}b))BB'\).

\paragraph{Short endpoint forms.}
\teamanchor{proof.weighted-endpoint-short-source}%
At the definite source \(\mathscr F\) use the
\hyperlink{proof.weighted-classwise-evaluation}{classwise evaluation
construction} with \(q\le n_*\) and \(D=C_{\rm W}\). Its frames,
including the ones for the determinant exponents of this source
weight, have entry bounds \(P_{\rm frame}=6dN_1(fn_*)^2\).
The resulting delta forms span \(\mathscr F\) and are integral at
all coefficient embeddings in the endpoint level.

The squared Weyl norm of an evaluation vector is the product of the
leading Gram minors of its matrix arguments, each raised to its
column multiplicity. This is the highest-weight Weyl kernel evaluated
on the matrix and its conjugate. Hadamard's inequality bounds the
squared norm including the determinant factors by
\((n_*^2P_{\rm frame})^{2(C_{\rm W}+fn_*)}\), uniformly on the conjugates,
because \(C_{\rm W}\) bounds the total number of boxes over all
embeddings. Its logarithm is \(O_d(x^{30}b)\) by \(P_{\rm frame}=x^{O(1)}\)
and \(C_{\rm W}=b_1r^4\).

\paragraph{The integral duality used by the principal tests.}
\teamanchor{proof.weighted-endpoint-dual-extraction}%
At \(Y_m=V_{0,m}\) the row lift and the delta test have
opposite doubled parameters. At each place their algebraic
highest weights are \(\mu\) and \(\mu^\vee=-w_0\mu\), with
\(w_0\) reversing the entries. The test multiplicity at
height \(h\) is the row multiplicity at height \(N-h\),
where \(N=\operatorname{rank}Y_m\). Apply the
\hyperlink{proof.weighted-fischer-weyl}{Jacobi and Fischer calculation}
to these diagrams, in the original Weyl coordinates.
Write \(A\) for the integral isometry from the row
to the test diagram, obtained by the complementary-minor
substitution. Its inverse is integral. Since the two
decreasing flags are reverse to each other, its sign can be
fixed to send the highest evaluation of the row to that of
the test. For a matrix \(g\), the substitution replaces the
row action by \(g^{-{\mathsf T}}\) times the determinant
raised to the number of columns. The determinant exponents
complete the two actions to exact contragredients, since
\(\mu_1-\mu_N\) is that column count and
\(\mu^\vee_N=-\mu_1\).

With \(G^\vee\) the test Gram matrix, the invariant bilinear
pairing therefore has integral matrix \(B=G^\vee A\).
Its dual norm is the row Weyl norm by the isometry. Let
\(F^\vee\) be the integral Fischer matrix of the test shape
and \(h^\vee\) the squared Fischer norm of its highest
flag-minor product. The common calculation gives
\(F^\vee G^\vee=h^\vee I\), so \(B'=A^{-1}F^\vee\)
satisfies \(B'B=h^\vee I\). The grid parameter bound also
applies to the reflected weight, whose number of polynomial
boxes \(D^\vee\) is \(O(fn_* b)\le C_{\rm W}\).
The determinant expansion and factorial norm bound give
\(1\le h^\vee\le(D^\vee!)^3\), including the empty shape.
Thus \(\log h^\vee\le3 C_{\rm W}\log C_{\rm W}\).

Use the delta form of the opposite weight at class \(h\) in
the principal test level \(K^{\rm pr}_\vartheta\), with
value \(v\). Write \(\Delta^\flat\) for its finite algebraic
form. Its highest coefficient at \((x,g)\) is
\(\Delta^\flat(g)^{\mathsf T}B\rho(x)u\), since \(Au=u^\vee\)
and \(B\) is invariant. It pairs with the row-lift
coefficient by compact Schur orthogonality.
As in the definite edge calculation, averaging the Gram-unit
highest projector divides by the row weight dimension \(d_w\).
The index in \eqref{eq:weighted-completion-period} gives
the class-sum measure on the principal test level, and
freeness gives mass one for that delta's class. The result is
\(v^{\mathsf T}B(T_\vartheta Q_{a_\infty}\phi)(h)/d_w\),
with the same pointwise row lift as the determinant at
\(K_\vartheta^{\rm res}\).

\paragraph{One completion of the selected rows.}
\teamanchor{proof.weighted-endpoint-completion-union}%
If \(Q_{a_\infty}\ne0\), then \(\alpha_{a_\infty}\ne0\).
Indeed the untwisted chain on \(\mathcal H_0\) is injective by the
row triangle, and the
\hyperlink{proof.weighted-endpoint-dual-extraction}{principal delta tests}
separate its values by the integral pairing.
For each such translate choose \(s_{a_\infty}\) with
\(s_{a_\infty}\alpha_{a_\infty}d_w/c'_1=h^\vee N_{\rm end}\)
and write \(f_{a_\infty,\phi}=s_{a_\infty}Q_{a_\infty}\phi\)
for a short source form \(\phi\).

The normalizing factors \(s_{a_\infty}\) are independent of the
twist. In the nonvanishing case the pairing of
\(\zeta_\vartheta T_\vartheta f_{a_\infty,\phi}\) with a dual vector is
\(h^\vee N_{\rm end}\mathcal E_\vartheta(\Delta_{h,v},\phi)\).
Use \hyperlink{proof.unitary-weak-approximation}{weak approximation}
to take \(h\) integral at every place above the coefficient prime.
For each row of
\(B'\), the corresponding delta test is integral in its Weyl gauge.
The integrality of \(N_{\rm end}\mathcal E_\vartheta\) shows that
the pairing is \(h^\vee\) times an integral scalar. By \(B'B=h^\vee I\), cancellation proves
coordinate integrality of \(\zeta_\vartheta T_\vartheta f_{a_\infty,\phi}\),
including at primes dividing \(h^\vee\).

For an automorphism \(\sigma\) and a dual vector \(v\), take the
delta test with coefficient \(\sigma^{-1}v\). The conjugate delta
has Weyl norm at most \(\|v\|_{\rm W}\) on the entire class,
by unitarity of the rational action at every embedding. The pairing
matrix is integral and fixed by \(\sigma\). The trivial-twist
endpoint bound and norm duality therefore give
\[
 \bigl\|\sigma (T_1 f_{a_\infty,\phi})(h)\bigr\|_{\rm W}^2
 \le \exp\!\left(2\log(h^\vee N_{\rm end})+O_d(x^{60}b)\right)
 \le \exp(x_1^2b^2).
\]
The combined logarithmic cost is \(O_d(x^{60}b^2)\), and
\(x_1\) dominates every fixed power of \(x\).
Apply the
\hyperlink{proof.weighted-projection-transfer}{projection transfer}
with the identity translate to these rows. Write \(P_W\) for the
orthogonal projector onto \(W\). The transfer is by the fixed
nonzero multiple \(|\mathcal G| P_W\), and it preserves the local
integrality after multiplying by the same \(\zeta_\vartheta\).
The resulting rows have untwisted squared class-sum norms at most
\(e^{B_z}\), where \(B_z=x_1^2 b^2+x^{99}\), uniformly in \(a_\infty\).

Let \(L_y\subset W\) be the span of the original selected rows.
If a vector in \(W\) is perpendicular to both \(L_y\) and every
projected row just constructed, it is perpendicular to
\(r_{a_\infty}\mathcal H_{\rm c}\) for every \(a_\infty\), because the short source
forms span and \(S\) is onto. The corank-one period then forces the
vector to be zero. Consequently the projected short images span \(W/L_y\).

\subsection{Allowances at the coefficient primes}
At each rational prime normalize \(v_\ell(\ell)=1\). Take the
\hyperlink{proof.shared-level-group-order}{same chosen-level group order}
\(G=D_{\mathrm{aut}}\) for the datum of the selected square and set
\[
 c_\ell=v_\ell(G)+2^{-\ell},\qquad v_\ell=9c_\ell\log\ell.
\]
Here \(v_\ell\) without an argument is the ramified ratio allowance.

\paragraph{Special values for the critical parity.}
\teamanchor{proof.shared-critical-selmer-values}%
Let \(L/\mathbf Q\) be abelian CM of degree \(n_L\), with maximal
real subfield \(F_L\), and let \(N_L\) be divisible by the conductors
of its primitive Dirichlet characters. For \(k\ge2\) put
\[
 H_{\ell,k}(L)=H^2_{\mathrm{\acute et}}
          (\mathcal O_L[1/\ell],\mathbf Z_\ell(k)),
 \qquad w_k(L)=|H^0(L,\mathbf Q/\mathbf Z(k))|.
\]
Use the corresponding notation for \(F_L\). The factor
\(\Lambda_k(L)\) is the product of \(L(1-k,\xi)\) over primitive
associates of the characters of \(L\) with
\(\xi(-1)=(-1)^k\). By Artin factorization it equals
\(\zeta_{F_L}(1-k)\) for even \(k\), and
\(L(1-k,\chi_{L/F_L})\) for odd \(k\).

For even \(k\), the cohomological Lichtenbaum formula for the totally
real abelian field \(F_L\) gives the valuation of
\(\zeta_{F_L}(1-k)\) as the valuation of the ratio of the ordinary
degree-two cohomology order to the degree-one torsion order for
\(\mathcal O_{F_L}[1/\ell]\). Huber--Kings give this at odd primes
\cite[Theorems~1.3.1 and~1.4.1]{f2-huber-kings}, and Kolster's
abelian case gives it at \(2\)
\cite[Appendix~A, Theorem~A.1 and Corollary~A.3, p.~45]{f2-rognes-weibel-dyadic}.
The real regulator has rank zero in this parity, degree-one torsion
has order equal to the \(\ell\)-part of \(w_k(F_L)\) by the coefficient
sequence, and the Euler factors at \(\ell\) are \(\ell\)-units at \(1-k\).
Thus
\[
 \log_\ell|H_{\ell,k}(F_L)|
    =v_\ell(\Lambda_k(L))+v_\ell(w_k(F_L)).
\]
For odd \(k\ge3\), \(L/F_L\) is cyclic of degree two and \(L\) is
abelian over \(\mathbf Q\). In the cohomological definition,
the higher class number for \(D=L,F_L\) is
\(h_k(D)=\prod_\ell|H_{\ell,k}(D)|\), with ordinary cohomology
also at \(2\) \cite[pp.~223--224]{f2-voight-relative}.
Kolster's higher relative class number formula gives, up to sign,
\(\Lambda_k(L)=(2^{[F_L:\mathbf Q]+1}/Q_k)
h_k(L)/(h_k(F_L)w_k(L))\)
\cite[\S5 and Theorem~6.1, p.~183]{f2-kolster-sands}.
The higher unit index satisfies \(Q_k\in\{1,2\}\)
\cite[Proposition~1.2(a), p.~224]{f2-voight-relative}.
Taking valuations gives
\[
 \log_\ell\frac{|H_{\ell,k}(L)|}{|H_{\ell,k}(F_L)|}
 =v_\ell(\Lambda_k(L))+v_\ell(w_k(L))
    +v_\ell(Q_k)-([F_L:\mathbf Q]+1)v_\ell(2),
 \qquad Q_k\in\{1,2\}.
\]
Let \(P_k=\prod_{p\le k+1}p\), and let \(f_\xi\) be the primitive
conductor of \(\xi\). For \(f_\xi>1\), grouping the Dirichlet series
by residue classes gives
\(L(s,\xi)=f_\xi^{-s}\sum_{a=1}^{f_\xi-1}\xi(a)\zeta(s,a/f_\xi)\).
When \(f_\xi=1\) the single term is \(\zeta(s,1)=\zeta(s)\).
Using \(\zeta(1-k,u)=-B_k(u)/k\) \cite[(25.15.3) and (25.11.14)]{dlmf} gives
\[
 L(1-k,\xi)=-\frac{f_\xi^{\,k-1}}{k}
      \sum_{a=1}^{f_\xi}\xi(a)B_k(a/f_\xi).
\]
Each even \(B_j\) with \(2\le j\le k\) has squarefree denominator
supported on primes \(p\) with \(p-1\mid j\) by von Staudt--Clausen
\cite[(24.10.1)]{dlmf}.
The only nonzero odd \(B_j\) is \(B_1=-1/2\). Hence \(P_k\) clears
every Bernoulli number in the polynomial \(B_k\), and the expansion
shows that \(kP_k f_\xi L(1-k,\xi)\) is an algebraic integer.
The same expansion and \(|B_j|\le j!\) give
\(|B_k(u)|\le3k!\) on \([0,1]\), so
\(|L(1-k,\xi)|\le3(k f_\xi)^k\).
The parity list is Galois-stable and the factors are nonzero
by the functional equation. Thus
\[
 M_k(L)=\Lambda_k(L)\prod_{\xi(-1)=(-1)^k} kP_k f_\xi
\]
is a nonzero rational integer, and \(P_k\le(2k)^k\) gives
\[
 \log|M_k(L)|
 \le n_L\bigl(\log3+\log(kN_L)+k\log(2k)+k\log(kN_L)\bigr).
\]
In particular \(v_\ell(\Lambda_k(L))\le v_\ell(M_k(L))\).

If \(\ell^a\mid w_k(L)\), the cyclotomic image in
\((\mathbf Z/\ell^a\mathbf Z)^\times\) has index at most \(n_L\)
and exponent dividing \(k\). Its order is at most \(k\) at odd
\(\ell\) and at most \(2k\) at \(2\), by the cyclic structure of
the odd prime-power units and the two cyclic factors at \(2\).
It follows that \(\ell^a\le2n_Lk\) at odd \(\ell\) and
\(2^a\le4n_Lk\) at \(2\). Each odd prime in \(w_k(L)\) contributes
at most \(\log(2n_Lk)\) to its logarithm, and there are at most
\(n_Lk\) of them. In particular
\(\log w_k(L)\ll n_Lk\log(2n_Lk)\).

\paragraph{A common integer for the Tate-twisted cocycles.}
\teamanchor{proof.weighted-fit-odd-class-budget}%
Put \(N_{\rm cyc}=dN_1\), \(F=E^+\), and \(n_E=[E:\mathbb Q]\).
Since \(E/F\) is
\hyperlink{proof.weighted-datum-characters}{unramified at every finite place},
the restriction and corestriction maps between its rings of
\(\ell\)-integers satisfy
\(\operatorname{cor}\operatorname{res}=2\) and
\(\operatorname{res}\operatorname{cor}=1+c\), where \(c\)
is complex conjugation on \(E\).

The cocycles to be bounded have coefficients in
\((O/\ell^\nu O)(-e)\), with \(0\le e<t\). They are unramified
outside \(\ell\). At \(e=0\) they kill inertia above
\(\ell\), so their length for \(O=\mathbb Z_\ell\) is at most
\(v_\ell(h_E)\) by ordinary class field theory. At \(e>0\)
they vanish on the kernels of the cyclotomic character in
the decomposition groups above \(\ell\), and they obey
\(z(cgc^{-1})=-z(g)\).

Take \(e>0\) and \(O=\mathbb Z_\ell\). Embed the coefficients
into \(B=(\mathbb Q_\ell/\mathbb Z_\ell)(-e)\).
At \(v\mid\ell\) the local cocycle factors through the
cyclotomic image of the decomposition group, which is open
because \(E_v/\mathbb Q_\ell\) is finite. At odd \(\ell\)
this image has a procyclic subgroup inside \(1+\ell\mathbb Z_\ell\)
of index prime to \(\ell\). At \(2\) it is itself procyclic since
\(4\mid N_1\) gives \(i\in E\). In either case a topological generator
of the procyclic subgroup acts on \(B\) with its action
minus one a nonzero scalar. That scalar acts surjectively on
the divisible module \(B\), so \(H^1\) of the subgroup
vanishes. The prime-to-\(\ell\) quotient at odd \(\ell\)
has vanishing \(H^1\) on the invariant module as well.
Thus the global cohomology class belongs to the strict
localization kernel at the places over \(\ell\).

\teamanchor{proof.selmer-minus-parts}%

Conjugation acts on coefficients by \((-1)^e\), so the
cohomology class of an odd cocycle has eigenvalue
\(\epsilon=(-1)^{e+1}\). Every coboundary as a function on
\(G_E\) is even, since \(\chi(cgc^{-1})=\chi(g)\). An odd
cocycle that is a coboundary in \(B\) is therefore killed
by two. The map to the strict localization kernel is
injective at odd \(\ell\), and has kernel of order at
most two at \(\ell=2\). For the latter assertion the
image of the coboundary map is \(B/B^{G_E}\), again a
divisible group whose two-torsion has order two, since
\(B^{G_E}\) is finite cyclic.

Set \(k=e+1\) and use \(H_{\ell,k}(L)\) as in the
\hyperlink{proof.shared-critical-selmer-values}{special value calculation}.
For the finite module \((\mathbf Z/\ell^s)(-e)\) and its Tate dual
\((\mathbf Z/\ell^s)(k)\), cohomology on \(\mathcal O_E[1/\ell]\)
agrees with Galois cohomology unramified outside \(\ell\).
Poitou--Tate gives a perfect pairing of their localization kernels
in degrees one and two. Only places over \(\ell\) contribute, since
\(E\) has only complex infinite places \cite[Proposition~II.2.9 and
Theorem~I.4.10(a)]{f1milne-adt}.
Filtered direct limits commute with the localization kernels.
Finiteness of degree-one cohomology at finite coefficients gives the
Mittag--Leffler condition for inverse-limit cohomology in degree two
\cite[Corollary~I.4.15]{f1milne-adt}.
Thus the strict localization kernel for \(B\) is the equivariant
Pontryagin dual of the wild kernel \(A\subset H_{\ell,k}(E)\).
For \(k\ge2\), if \(\ell\) is odd or \(L\) is totally imaginary,
Weibel identifies \(H_{\ell,k}(L)\) with the \(\ell\)-primary part of
the finite group \(K_{2k-2}(\mathcal O_L)\)
\cite[VI, Theorem~8.2 and its proof]{f1weibel-kbook}.
At \(2\) for \(F\), the ordinary degree-two cohomology group is
finite by Rognes--Weibel \cite[Proposition~6.12, p.~35]{f2-rognes-weibel-dyadic}.
The duality controls signed orders even at \(2\), since
\[
 |(A^\vee)^\epsilon|
 = |A/(1-\epsilon c)A|
 = |A^\epsilon|
 \le |H_{\ell,k}(E)^{\,\epsilon}|.
\]
Here superscripts are the kernels of \(c-\epsilon\).
This bounds the raw cocycles by the signed part of \(H_{\ell,k}(E)\)
with the possible factor of two from coboundaries.

Use the
\hyperlink{proof.shared-critical-selmer-values}{critical special values}
with \(L=E\), \(F_L=F\) and \(N_L=N_{\rm cyc}\), so that
\(\Lambda_k=\Lambda_k(E)\). This compares the ordinary groups
\(H_{\ell,k}(L)\) calculated with the same coefficients as the
wild kernel.

At odd \(\ell\), \(H_{\ell,k}(E)^+\simeq H_{\ell,k}(F)\)
by transfer, and \(H_{\ell,k}(E)\) is the sum of its two
sign parts. Thus the even-\(k\) formula controls the
invariant part and the odd-\(k\) ratio controls the
anti-invariant part, both by
\(v_\ell(\Lambda_k)+v_\ell(w_k(E))\), using
\(w_k(F)\mid w_k(E)\).

For the coefficient prime \(2\), abbreviate \(H_L=H_{2,k}(L)\).
If \(k\) is even then \(2H_E^+\subseteq\operatorname{res}H_F\),
so \(|H_E^+|\le |H_F||H_E[2]|\).
If \(k\) is odd, then \(k\ge3\) and
\((1+c)H_E\supseteq 2\operatorname{res}H_F\).
The kernel of restriction is killed by \(2\), and
the kernel of doubling on its image is contained in \(H_E[2]\).
Consequently
\[
 |H_E^-| = \frac{|H_E|}{|(1+c)H_E|}
      \le\frac{|H_E|}{|H_F|}|H_F[2]||H_E[2]|.
\]

The coefficient sequence embeds \(H_L/2H_L\) into
\(H^2_{\mathrm{\acute et}}(\mathcal O_L[1/2],\mu_2)\).
By the Kummer sequence the latter has order at most
\[
 h_L\,2^{\#\{v\mid2\ \mathrm{in}\ L\}+r_1(L)}.
\]
Indeed, the class group of \(\mathcal O_L[1/2]\) is a
quotient of the ordinary class group, and the \(2\)-torsion
of the Brauer group has local invariants only at the real
and dyadic places. Since \(H_L\) is finite,
\(|H_L[2]|=|H_L/2H_L|\).
A common upper bound for the dyadic error, including the
possible factor of two on passing from raw cocycles to
classes, is therefore
\[
 C_2=1+2n_E+\lceil\log_2 h_E\rceil+\lceil\log_2 h_F\rceil .
\]
For \(E\) the integer \(M_k=M_k(E)\) from the
\hyperlink{proof.shared-critical-selmer-values}{special value calculation}
satisfies \(v_\ell(\Lambda_k)\le v_\ell(M_k)\) and
\[
 \log|M_k|\ll n_Ek\log(2kN_{\rm cyc}),\qquad
 \log w_k(E)\ll n_Ek\log(2n_Ek).
\]

The positive integer
\[
 X=h_E\,2^{C_2}\prod_{k=2}^t |M_k|w_k(E)
\]
bounds every finite cocycle length by \(v_\ell(X)\) for
\(O=\mathbb Z_\ell\), with the full dyadic allowance \(2^{C_2}\)
for every \(e\).
For a finite coefficient extension \(O/\mathbb Z_\ell\),
the defining cocycle conditions commute with finite free
base change. In a \(\mathbb Z_\ell\)-basis of \(O\), each
of the coefficient components obeys the identical
conditions at the same modulus \(\ell^\nu\).
Ordinary \(O\)-length is therefore the ramification
index times \(\mathbb Z_\ell\)-length. With
\(v_\ell(\ell)=1\), the normalized bound remains \(v_\ell(X)\).

Finally \(E,F\) lie in the
\hyperlink{proof.weighted-datum-characters}{cyclotomic field of conductor \(N_{\rm cyc}\)},
so their root discriminants are at most \(N_{\rm cyc}\) by the
cyclotomic different and the discriminant tower formula. Minkowski's bound and the
count of ideals of each possible norm give
\(\log h_L\ll n_E^2\log(2N_{\rm cyc})\) for \(L=E,F\).
Summing the displayed estimates gives
\[
 \log X \ll n_E^2\log(2N_{\rm cyc})
          + n_E t^2\log(2n_EtN_{\rm cyc}).
\]

\teamanchor{proof.weighted-fitting-budget}%
\paragraph{The local length and its sum over primes.}
Put \(h_2=r^8\), take \(b_1\) to be the datum's integral rounding of
\(a/x\), and set \(g=g_0g_1\) and
\[
  A=(2b_1)!\left(\prod_{\max(0,b_1-30h_2^3)<u\le b_1+30h_2^3}
                       u\right)^{h_2^3}.
\]

The Selmer tests use normalized local budget \(b_\ell\) and
finite length \(M_\ell\), given by
\[
 b_\ell=h_2^{27}\bigl(c_\ell+v_\ell(X)\bigr)
       +4f\,10^6\frac{m}{\kappa}
            \bigl(b_1 v_\ell(g)+v_\ell(A)\bigr),\qquad
 M_\ell=\lfloor r b_\ell\rfloor+1 .
\]
At every stage \(\beta_{j,\ell}=b_\ell\log\ell\). The main block has
modulus \(\ell^{M_\ell}\) and the first-order Hecke test uses a larger
depth \(\nu\). Both depths use the Tate cocycle bound \(v_\ell(X)\)
and the local lattice estimates.

For a positive integer \(C\), the sum of
\(v_\ell(C)\log\ell\) over a finite set of primes is at most
\(\log C\). Also
\(\sum_\ell 2^{-\ell}\log\ell
 \le\sum_{n\ge1} n2^{-n}=2\).
The bound \(\log G\le f(rt)^2\log g\) for the same group order
is \(O(x^{31+\varepsilon}\log x)\) on the scales of \(D\).
Thus for large \(x\) the allowances \(v_\ell=9c_\ell\log\ell\) sum to
at most \(9(\log G+2)\le x^{999}\) over any finite set of primes.

The bounds on \(X\), \(f\), \(N_{\rm cyc}\), \(r\) and \(t\) imply that
\(h_2^{27}(\log G+2+\log X)\) is polynomial in \(x\).
It is \(o(B_0)\) because \(a\ge xb\) and \(b=\exp(x^\varepsilon)\).
For the other term, the interval product in \(A\) has at most
\(60h_2^3\) terms. Since \(b_1=O(b)\), \(h_2\) is polynomial in \(x\)
and \(\log g=O(\log b)\), we have \(\log A=O(b\log b)\).
Consequently its contribution together with that of \(g\) is
\[
 O\!\left(f\frac{m}{\kappa}b\log b\right)
   =O\!\left(\frac{B_0}{(\log b)^2}\right),
\]
using \(a\ge xb\) and \(m^2\le4x\). Hence
\(\sum_\ell\beta_{j,\ell}\le B_0\) for large \(x\), uniformly in
the coefficient readings and stages.

\section{The untwisted determinant and the choice of a prime}
\label{sec:coefficient-choice}

\teamanchor{proof.weighted-completion-cost}%
Keep the \(n\) rows \(y=(y_1,\ldots,y_n)\) of
\eqref{eq:weighted-selected-rows}, their translates and their chosen
short preimages. Write \(L_y\) for their span in the \(R\)-dimensional
space \(W\), and put \(u=R-n\). The
\hyperlink{proof.weighted-endpoint-completion-union}{endpoint construction}
gives a spanning family in \(W/L_y\). Choose \(u\) rows
\(z=(z_1,\ldots,z_u)\) mapping to a basis there, with the empty
tuple for \(u=0\). Fix \(w=(y,z)\) before choosing a finite
coefficient place. At each complex embedding every untwisted lifted
completion row has squared norm at most \(\exp B_z\).

\teamanchor{proof.weighted-mixed-gram}%
For a trial character \(\vartheta\) write
\[
 H_\vartheta=\det\operatorname{Gram}(\Theta_\vartheta w).
\]
Injectivity of \(\Theta_1\) on \(W\) gives \(H_1>0\). For any
automorphism \(\sigma\) of \(\mathbf C\), the original lifted rows
have squared volume at most \(\exp V\) in the \(\sigma\)-reading,
where \(V=nh_{\rm sh}\) as in \eqref{eq:weighted-selected-rows}.
Adjoining each lifted completion row multiplies the squared volume
by at most its squared norm, so the full frame has squared volume at
most \(\exp(V+uB_z)\). The class weights and Weyl pairing are rational.
The \hyperlink{proof.fitted-row-mixed-gram}{mixed Gram inequality} for
this frame at \(\sigma^\#=c\sigma c\) and \(\sigma\), with \(c\) complex
conjugation, gives \(\log|\sigma H_1|\le V+uB_z\).

\teamanchor{proof.weighted-selected-coefficient}%
Use the fixed untwisted compressed determinant product \(D_0\)
and sharp multiplier product \(K_\Gamma\) from the lift comparisons.
Set \(Y=H_1D_0K_\Gamma^R\).
All factors are nonzero. The archimedean estimates for the
compressed determinant and the sharp pair give
\(\log|\sigma d_j(1)|\le 2RrB_0\),
\(\log|\sigma V_{jp}|\le B_0\), and
\(\log|\sigma a_{jp}|\le B_0-S_0\).
The bound for \(V_{jp}\) also applies to its complex conjugate,
since \(\sigma c\) runs through the same automorphisms.
There are \(\kappa/2\) sharp pairs at each of the \(m\) stages
and \(K_\Gamma\) contains the square of each multiplier
\(a_{jp}V_{jp}\overline{V_{jp}}\). Thus
\begin{equation}\label{eq:weighted-selected-place-arch}
 \log|\sigma Y|\le V+uB_z+2RrmB_0+Rm\kappa(3B_0-S_0).
\end{equation}
Write \(C_\infty\) for the right side of this bound.
Lemma~\ref{lem:weighted-bounded-conjugates} gives \(Y\) algebraic.

For the fixed rows and the selected set of translates, use the allowance
\(F_\ell\) from \eqref{eq:weighted-paired-row-allowance}. The numerical allowances
\(\beta_{j,\ell},v_\ell,P_\ell\) were also fixed on the untwisted
datum. For every prime \(\ell\) define the fitted and lift allowances
\[
 E_\ell=(r+\kappa)\sum_{j=1}^m\beta_{j,\ell},\qquad
 A_\ell^{\rm lift}=E_\ell+2m\kappa P_\ell\log\ell
             +(2m\kappa+10m^2+m^2t)v_\ell.
\]
The total allowance, including the paired rows and the \(u\) added
rows, is
\begin{equation}\label{eq:weighted-selected-place-cost}
 A_\ell=F_\ell+4um^2t\,v_\ell+R A_\ell^{\rm lift}.
\end{equation}

\paragraph{A local witness.}
\teamanchor{proof.weighted-denominator-witness}%
Let \(f_Y\) be the monic minimal polynomial of \(Y\) over
\(\mathbf Q\) and \(e=\deg f_Y\). Put \(q_\ell=e^{-1}\log|f_Y(0)|_\ell\),
where \(|\ell|_\ell=\ell^{-1}\), and let \(S_Y=\{\ell:q_\ell>0\}\),
the finite set of primes dividing the denominator of \(f_Y(0)\).
The rational product formula for
\((-1)^e f_Y(0)=\mathrm N_{\mathbf Q(Y)/\mathbf Q}(Y)\) gives
\[
 \sum_{\ell\in S_Y} q_\ell\ge \sum_\ell q_\ell
   =-\frac1e\sum_{\sigma:\mathbf Q(Y)\hookrightarrow\mathbf C}\log|\sigma Y|
   \ge -C_\infty .
\]
If \(S_Y\) is empty, this gives \(C_\infty\ge0\).
If \(C_\infty+\sum_{\ell\in S_Y}A_\ell<0\), some prime
\(\ell\in S_Y\) satisfies \(q_\ell>A_\ell\). The logarithms of
the \(\ell\)-adic norms of the roots of \(f_Y\) have mean \(q_\ell\).
Choose a root with logarithmic norm at least \(q_\ell\) and extend
the resulting embedding of \(\mathbf Q(Y)\) to an isomorphism
\(\iota:\mathbf C\longrightarrow\overline{\mathbf Q}_\ell\).
Such an extension exists by first taking algebraic closures of
\(\mathbf Q\) and then identifying transcendence bases, both of
cardinality \(2^{\aleph_0}\). This gives
\begin{equation}\label{eq:weighted-denominator-witness}
 \log|\iota(Y)|_\ell>A_\ell .
\end{equation}
At this place write \(j_\iota=\iota\) and \(j_\iota^\#=j_\iota c\).
The local fit supplies the first-order estimate at \(j_\iota\) and
the integral tests at \(j_\iota,j_\iota^\#\) with one character on the
fixed rows.

\section{Fitting at the selected coefficient place}
\teamanchor{proof.weighted-fit}%
\teamanchor{proof.weighted-fit-local-output}%
Fix the prime \(d\) and the precision. At any sufficiently large
integer square, take the datum, the untwisted basis and its
completion, the comparison scalars, and the stage and sharp tests. If the
norm test gives a strict local excess, choose any coefficient place
\(\iota=(\ell,j_\iota)\) witnessing it before choosing a trial
character. Take \(j_\iota:\mathbf C\simeq\overline{\mathbf Q}_\ell\)
with \(|\ell|_\ell=\ell^{-1}\) and write
\(j_\iota^\#=j_\iota\circ\operatorname{conj}\).
We fit one finite-order norm-one character \(\theta\). Its first
\(m\) powers have the same added conductor support, prime to
\(\ell\), and their inverse avatars are trivial on the
decomposition groups above \(\ell\). At stage \(j\), write
\(\vartheta=\theta^j\).
Use the allowances \(\beta_{j,\ell}\) and \(v_\ell\) from the
\hyperlink{proof.weighted-fitting-budget}{coefficient-prime bounds}.
Write \(\upsilon=\upsilon_E\) and
let \(\upsilon_{U(1)}\) be its norm-one restriction.

\begin{enumerate}
\item Let \(Z_{j,\vartheta}\) be the image of the single lift on
good forms on \(U(W_j)\). Let
\(g_{j,\vartheta}\) be the comparison map from the tables, and
\(k_j\) its positive integral hook factor. The compressed Gram operator
\[
 K_{j,\vartheta}
   = k_j\,\operatorname{pr}_{Z_{j,\vartheta}}\,
             g_{j,\vartheta}g_{j,\vartheta}^*\big|_{Z_{j,\vartheta}}
\]
satisfies
\[
 |j_\iota(\det K_{j,\vartheta})|_\ell\le
        \exp(R r\beta_{j,\ell}).
\]
Here \(\dim Z_{j,\vartheta}=R\), and the unitary source rank is \(r\).

\item The \(\kappa/2\) auxiliary lines at stage \(j\) use the lower
members \(p=p_j(z)\) of the unsigned character pairs of lift rank \(2z\),
where \(7m/2<z\le 7m/2+\kappa/2\).
Let \(Z_{p,\vartheta}\) be the line of the lift of the constant
function from \(U(1)\), and let \(h'\) count the \(U(1)\)-classes
at the chosen level. The jet test at \(j_\iota,j_\iota^\#\) gives
forms \(\Xi,\Xi'\) with the same \(p,\vartheta\) and height
witness. Both forms are integral at every embedding above \(\ell\).
Their projected pairing satisfies
\[
  \left|j_\iota\!\left(
     h'\langle\Xi,\operatorname{pr}_{Z_{p,\vartheta}}\Xi'\rangle
                  \right)\right|_\ell\le\exp(\beta_{j,\ell}).
\]
Their Hecke tests use the tuple idempotent labelled \(X-1\) at the chosen
places and the kernel of the descent map from \(U(2z)\) to \(U(1)\).

\item For the ramified pairs and signs used in this comparison,
write \(\rho_{p,s}(\vartheta)\) for the ratio of the twisted
Hecke value to the untwisted value. The local fit gives
\(\log|j_\iota(\rho_{p,s}(\vartheta)^{-1})|_\ell\le v_\ell\).
The list consists of the auxiliary flat pair \(q_2\) with sign \(+1\)
in the jet test, the lower members of the unsigned stage-\(j\) pairs
up to \(7m/2\) with sign \(+1\), the lower members of the two signed
families up to \(m\) and \(m/2\) with signs \(+1\) and \(-1\) respectively,
and the lower members with sign \(+1\) in the scalar square
calculations for the chain and the completion. Each of the latter
calculations uses one product over the lower points of its specified
ramified pair, at its own specified stage.
\end{enumerate}
Use the table map and jet test of the single-lift proof, and
the grid-pair and triangle-pair characters of the fixed datum
in the square calculations. Both determinant tests follow
from one diagonal Hecke estimate at \(j_\iota\).

\subsection{The Galois rows and their local conditions}
\teamanchor{proof.weighted-fit-rank-one-avatars}%
Let \(\eta_f\) be the finite part of an algebraic Hecke character of
\(E\) with infinity exponents \(m_\sigma\), so on \(E^\times\) it is
\(\prod_\sigma\sigma(x)^{-m_\sigma}\). For the selected coefficient
reading \(j_\iota\), put
\[
 \eta_\ell(\operatorname{Art}^{\rm geom}_E x)
   =j_\iota(\eta_f(x))
      \prod_{w\mid\ell}\prod_{\sigma\mapsto w}
            (j_\iota\sigma)(x_w)^{m_\sigma}.
\]
Here \(\sigma\mapsto w\) means that \(j_\iota\sigma\) induces \(w\).
The value on \(x_w\) uses the continuous extension of that embedding.
The right side kills principal ideles. Choose an open subgroup of the finite
integral units on which \(\eta_f\) is trivial. The quotient by this
subgroup and by \(E^\times\) is a finite ray class group. A power of each
representative of the quotient is therefore principal up to that
subgroup, which shows that the values of \(\eta_f\) are algebraic and
lie in a single number field. The corrected character has values in a
finite \(\ell\)-adic field. Its values on integral ideles are units,
since the smooth character has finite image on the integral units
and each local algebraic factor there is a unit. The finite ray
quotient shows that all values of the corrected character are units.
It is continuous and takes values in a profinite group, so global
reciprocity gives the continuous character displayed above.

Write \(\eta_w^\iota(x)=j_\iota(\eta_f(\operatorname{idele}_w x))\).
For \(w\nmid\ell\) the avatar on the local Weil group is
\(\eta_w^\iota\) via geometric reciprocity. Its inertia has finite
image, and is trivial if \(\eta_f\) is unramified there. For \(w\mid\ell\)
write \(L=E_w\), \(f_w=[k_w:\mathbf F_\ell]\), and
\(\lambda(x)=\prod_{\sigma\mapsto w}(j_\iota\sigma)(x)^{m_\sigma}\).
Then \(\eta_\ell\circ\operatorname{Art}^{\rm geom}_w=\eta_w^\iota\lambda\).
Remove the finite character \(\delta\) of \(G_L\) corresponding to the
restriction of \(\eta_w^\iota\) on units, extended to have value \(1\)
at a chosen uniformizer \(\varpi\). Put \(\xi=\eta_\ell/\delta\).
Enlarge the coefficient field to contain all the embeddings of
\(L\). Under arithmetic reciprocity \(\xi\) agrees on units with
\(\lambda^{-1}\). Conrad \cite[Propositions~B.3 and B.4(i)--(ii)]{fitting-conrad}
gives crystallinity from algebraicity on these units and computes
weights \(m_\sigma\) in the convention
where the cyclotomic character has weight \(1\). Thus the jump at
\(j_\iota\sigma\) is \(-m_\sigma\) here. On the covariant crystalline
module his formula gives \(\varphi^{f_w}\) the scalar
\[
 \xi(\operatorname{Art}^{\rm ar}_w\varpi)^{-1}
              \lambda(\varpi)^{-1}=\eta_w^\iota(\varpi)
\]
On the potentially crystalline periods the operator for a Weil
element \(s\) of geometric degree \(b\) is the
linear operator induced by \(\varphi^{b f_w}s\). For \(\xi\) it has
scalar \(\eta_w^\iota(\varpi)^b\) because \(s\) fixes the crystalline
periods. For \(\delta\), periods may be formed over the finite extension
killing \(\delta\). They have jump zero and on their span the operator
is \(\delta(s)\), since \(\varphi^{b f_w}s\) acts trivially on the
unramified period scalars. The extension cut out by \(\delta\) is
totally ramified, since \(\delta\) has value \(1\) on the symbol of
\(\varpi\), so these period scalars have unramified subfield \(L_0\).
Tensoring gives \(\eta_w^\iota(x)\) when
\(s\) has symbol \(\operatorname{Art}^{\rm geom}_w(x)\), with
\(\operatorname{ord}_w x=b\). This gives every degree-zero inertia
operator and the degree-one geometric Frobenius operator at every
inducing embedding. The avatar is crystalline if the smooth local
character is unramified. In general it is potentially crystalline
with the same jumps. The calculation also holds in residue
characteristic two.

For a norm-one character \(b\) with weights \(c_\tau\), write
\(b^{\rm bc}(x)=b(x/\bar x)\). Its algebraic character
\[
  \eta_{b;k,h}=b^{\rm bc}\upsilon^{-k}|\cdot|^{h-k/2}
\]
has exponents \(h+c_\tau-k\) and \(h-c_\tau\) at \(\tau\) and
\(\bar\tau\). Indeed \(b^{\rm bc}\upsilon^{-k}\) has angular exponent
\(2c_\tau-k\) and the norm factor gives radial exponent \(2h-k\).
Its smooth finite part is unramified at a split pair when \(b\)
is trivial on the integral norm-one units of that pair, since
\(\upsilon\) and the norm are unramified. For an upper auxiliary pair of ranks \(r',n\), the character
\(a=\upsilon_{U(1)}^{r_-}\) has weight \(r_-\), the number of negative
source signs. Its normalizing avatar is that of
\(\eta_{a^{-1};-r',0}\). Its jumps at \(\tau,\bar\tau\) are
\(r_- - r'\) and \(-r_-\), and its smooth parameter is unramified
at every finite place. The lower block uses
\(\eta_{(\mu_j^0)^{-1};0,(r'-t')/2}\), with \(t'=n-r'\).
It subtracts \((r'-t')/2+\epsilon_\sigma w_j\) from the source jump
when \(\mu_j^0\) has weight \(-w_j\). The same formula with the actual
point weight applies for the rank-one source. Its finite character
on a chosen-place inertia operator is the inverse of the tame part
of \(\mu_j^0\) through reciprocity. A trial stage character
\(\vartheta\), specialized to \(\theta^j\) in the fit, uses the
weight-zero avatar of \((\vartheta^{-1})^{\rm bc}\), with conductor
prime to \(\ell\).
Its inertial action at an added place is the character labelling
the inverse-twist determinant slot on the marked block. Conjugation inverts its
norm-one parameter, so it has the same value at the
inverse-conjugate inertia element. The cyclotomic character is the
avatar of \(|\cdot|\), with geometric Frobenius value \(q_w^{-1}\),
jump \(-1\), and trivial inertia on the degree-zero operators at
\(w\mid\ell\). Its inverse powers give the normalized string and its
first power gives the jump \(-u-1\) for the Tate dual \(V^\vee(1)\).%

For the conjugate reading \(j_\iota^\#=j_\iota\circ\operatorname{conj}\),
write the \(\ell\)-adic embedding \(j_\iota\sigma\) as
\(j_\iota^\#\bar\sigma\). The same formula uses \(m_{\bar\sigma}\)
and the smooth value read by \(j_\iota^\#\). Both readings use the
same stage character and the same conjugate pair of local tests.

\paragraph{The catalogue of normalized rows.}
\teamanchor{proof.weighted-fit-rows}%
For stage \(j\) the source of the auxiliary lift is \(W_j\), of
rank \(r\), and its target is the standard definite space of rank
\(r+t\), \(t=5r\). The common Hecke system is taken on the
\emph{good} principal-level forms on \(W_m\). The rigid-label
transfer compares the traces of the common Hecke algebra on
the good spaces of \(W_j\) and \(W_m\). For any of the finitely
many systems in their sum, interpolate a polynomial in
common Hecke operators that is \(1\) on this system and \(0\)
on the others. Its trace is the dimension of the corresponding
isotypic part in each good space. The two dimensions agree, so the
nonzero source of each genuine packet in the stage-\(j\) lift has
its Hecke system on \(W_m\). For each nonzero isotypic part fix
a nonzero component of one good tuple idempotent.
The group-algebra action at the chosen places commutes with every
Hecke operator used here. Thus taking that component preserves the
Hecke system. Its source attachment is taken on the standard model
of \(W_m\). The label compatibility needed is annihilation by the
polynomials for the actual squarefree product type on the indicated
tame inertia, and the Hodge jumps of the actual Harish--Chandra
parameter at \(\ell\). For the rank-one sharp pair one starts with
the constant on \(U(1)\), the trivial source representation and
source label \(X-1\). Its target has rank \(2z\), with \(t'=2z-1\).
The row uses the rank-normalized avatar of this source.

\paragraph{Galois attachment on the definite catalogue.}
\teamanchor{proof.weighted-fit-spherical-cancellation}%
Keep the field \(E=K(\mu_{N_1})\) at the given square and write
\(F=E^+\). Take the standard positive definite Hermitian form in
rank \(a\) for the lower group \(U(W_m)\) of rank \(r\) and for the
upper groups of ranks \(6r\) and \(2z\) at the base, twisted and
deeper levels. Use the highest weight of the form at its actual
level, including its determinant twist. We have \(E=F\mathbf Q(i)\)
and \(\mu_{5040}\subset E\). The subfield
\(\mathbf Q(\zeta_7+\zeta_7^{-1})\subset F\) gives \([F:\mathbf Q]\ge3\).
Since \(E/F\) is
\hyperlink{proof.weighted-datum-characters}{unramified at every finite place},
the standard self-dual lattice gives a reductive model by descent from
\(\mathrm{GL}_a\) over the unramified quadratic ring at a nonsplit
finite place. Its stabilizer there is hyperspecial.
The lower principal level and all the upper levels keep this
stabilizer at every nonsplit place. The chosen \(g_i\), the new level
places \(Q\) and the Taylor--Wiles primes are split. Thus at a
nonsplit completion above \(\ell\) the comparison uses a spherical
vector on the given packet.

At a split \(v=w\overline w\), use the projection \(i_w\) onto the
\(w\)-matrix. In that frame the standard compact is
\(\mathrm{GL}_a(\mathcal O_{E_w})\).

Let \(f\) be a nonzero algebraic eigenform in the catalogue, with
monic polynomials \(P_w\) at almost all places of prime norm. Fix the
coefficient isomorphism \(j_\iota:\mathbf C\longrightarrow
\overline{\mathbf Q}_\ell\) extending the reading under consideration.
Realize \(f\) in scalar automorphic forms by taking matrix coefficients
against the dual of its weight module. The definite rational group
is anisotropic and the quotient is compact. Project onto an irreducible
automorphic constituent \(\pi\) on which the realization is nonzero.
Projection preserves the weight and all the Hecke equations on \(f\).
For a specified local test one may first take the local translate,
mean or finite idempotent occurring in that test, and project the
resulting nonzero vector. The uniqueness below gives the same attachment
for all such choices with this Hecke system.

The standard form gives Thorne's group (4.1). Its pure-twist
cocycle in odd rank is integral. In even rank take the
anti-invariant unit \(i\) in that cocycle. The proof of Lemma~4.1
therefore identifies the standard hyperspecial stabilizer at every
nonsplit finite place. Thorne's Theorem~4.2 gives
\(\Pi=\boxplus_i\Pi_i\) with each \(\Pi_i\) discrete and conjugate
self-dual \cite[\S4, (4.1), Lemma~4.1 and Theorem~4.2]{fitting-thorne-level}.
The split match is \(\Pi_w=\pi_v\circ i_w^{-1}\)
for every split \(v=w\overline w\). At a hyperspecial spherical
place the match is the unramified local base change. At infinity the
infinitesimal character is the base change of that of \(\pi\).

\teamanchor{proof.weighted-fit-spherical-shifts}%
By the residual spectrum theorem of M{\oe}glin and Waldspurger
\cite[Introduction and \S1.11]{rank-moeglin},
\(\Pi_i\) is the Speh representation attached to a unitary cuspidal
\(\sigma_i\) of rank \(a_i\) and a positive integer \(d_i\).
Its exponents are \(\nu_{ik}=(d_i-1)/2-k\) for \(0\leq k<d_i\).
Here \(\sum_i a_i d_i=a\). The Speh datum is unique, so
\(\sigma_i^c\simeq \sigma_i^\vee\) for each \(i\).
In fact conjugation and duality replace \(\sigma_i\) by
\((\sigma_i^c)^\vee\) and reverse the same string of exponents.
Write
\[
 t_{ik}=\nu_{ik}+\frac{a_i-a}{2},
 \qquad \pi_{ik}=\sigma_i\otimes|\det|^{t_{ik}}.
\]
At a complex embedding \(\tau\), let \(h\) range over the
infinitesimal entries of \(\sigma_i|\det|^{\nu_{ik}}\).
Together over \(i,k\) these are the entries of \(\Pi\).
They are distinct and lie in \((a-1)/2+\mathbf Z\) at each
embedding. Thus the entries \(h+(a_i-a)/2\) of \(\pi_{ik}\) are
distinct and lie in \((a_i-1)/2+\mathbf Z\).
Subtracting the Harish--Chandra shift in rank \(a_i\) gives the
dominant integral weight that verifies regular algebraicity.
The cuspidal \(\pi_{ik}\) is polarized by
\[
 |\cdot|_F^{2t_{ik}}\delta_{E/F}^{\,a_i\bmod 2}.
\]
The absolute value on \(E\) is pulled back by the norm. The
quadratic character is trivial on norms and gives the required
sign \((-1)^{a_i}\) at every real place.

For these regular algebraic polarized cuspidal \(\pi_{ik}\),
Barnet-Lamb, Gee, Geraghty and Taylor
\cite[Theorem~2.1.1(2)--(4)]{f1-blggt-pacw} give continuous
semisimple representations. The local parameter off \(\ell\)
has the rank-\(a_i\) Tate shift \((1-a_i)/2\). At every place over
\(\ell\) it is de Rham and its jumps for coefficient weight
\((b_1,\ldots,b_{a_i})\) are \(b_j+a_i-j\). At a place over
\(\ell\) where the automorphic component is unramified it is
crystalline. Form the direct sum as in Anastassiades and Thorne
\cite[proof of Corollary~3.4]{fitting-anastassiades-thorne}
\[
 R=\bigoplus_{i,k}r_{\ell,j_\iota^{-1}}(\pi_{ik}).
\]
The total local shift for this summand is
\(t_{ik}+(1-a_i)/2=\nu_{ik}+(1-a)/2\). At a hyperspecial spherical
place the unramified base change is a subquotient of the normalized
induction from the translated seeds. Exactness of maximal compact
invariants gives a nonzero fixed space in the induction. By the
Iwasawa decomposition this space is the tensor of the fixed spaces
of the seeds, so each seed is unramified. At \(w\nmid\ell\) the local
comparison gives unramifiedness. At \(w\mid\ell\) the spherical
clause of the same theorem gives crystallinity, also when \(E_w\)
is ramified over \(\mathbf Q_\ell\). Both statements hold for every
\(\ell\), including \(2\).

To calculate the labelled jumps at \(\tau\), a rank-\(a_i\) block with
infinitesimal entry \(H\) has jump \((a_i-1)/2-H\).
This is the formula in Theorem~2.1.1(3) with the coefficient weight
dual to the infinitesimal weight. Substituting
\(H=h+(a_i-a)/2\) gives \((a-1)/2-h\).
At the chosen CM embedding \(\Phi\) over a real place, the scalar
realization acts on the functionals by \((\tau_\lambda\circ c)^\vee\),
of highest weight \(\lambda\) in that frame. Hence the entries there
are \(h_j=\lambda_j+(a+1)/2-j\), and at the conjugate embedding they
are their negatives in reverse order. The resulting lists are
\[
 \{j-1-\lambda_j:1\leq j\leq a\},
 \qquad
 \{\lambda_j+a-j:1\leq j\leq a\}.
\]

\teamanchor{proof.weighted-fit-split-wd}%
\teamanchor{proof.weighted-fit-tame-restriction}%
\teamanchor{proof.weighted-fit-standard-spherical}%
At a split spherical \(w\), take the maximal compact of volume one
and geometric Frobenius as the Artin symbol of a uniformizer.
If \(\alpha_i\) are the normalized Satake parameters, the \(i\)-th
minuscule double coset acts by \(q_w^{i(a-i)/2}e_i(\alpha)\)
\cite[equation~(3.14)]{gross-satake}.
Multiplying by \((-1)^i q_w^{i(i-1)/2}\) gives the coefficient
of degree \(a-i\) in the monic polynomial with roots
\(q_w^{(a-1)/2}\alpha_i\). These are the parameters of
\((\pi_v\circ i_w^{-1})\otimes|\det|_w^{(1-a)/2}\).
The total shift of the direct sum gives this polynomial at every
spherical split place away from \(\ell\). A place of \(E\) of prime norm
is split over \(F\), since \(E/F\) is unramified. Thus at all such
places \(w\) outside a finite set, the characteristic polynomial of
every geometric Frobenius lift is \(j_\iota P_w\). This gives
coefficientwise approximation
on the Frobenius filter. More explicitly, on the triples \((w,A,s)\)
with \(A\) above \(w\) and \(s\) geometric, in every nonempty open
subset of \(G_E\) the equality holds on every such triple outside the
same finite set of \(w\). As \(s\) approaches any \(g\in G_E\) on this
filter, the coefficients tend to those of \(\det(X-R(g))\).
If a second continuous semisimple representation has the corresponding
approximation property for each error \(\eta>0\), use a nonempty
open subregion furnished by its Frobenius filter, and then a place of
prime norm outside both finite exceptional sets by Chebotarev.
Its trace differs from that of \(R\) by at most \(\eta\) on a dense
set, and thus everywhere by continuity. Letting \(\eta\) tend to zero
and applying Brauer--Nesbitt proves uniqueness.

Thorne \cite[Corollary~4.3]{fitting-thorne-level} gives a continuous
semisimple representation for this \(\pi\) at every coefficient
prime. It is unramified off \(\ell\) at spherical places and de
Rham above \(\ell\). For every split \(w\), including \(w\mid\ell\),
clause~(3) gives the Tate-normalized parameter of this attachment.
At almost all split places its spherical polynomials agree
with those of \(R\), so uniqueness identifies the attachments.
Thus the comparison on \(R\) is
\[
 \mathrm{WD}(R|_{G_{E_w}})^{F\text{-}\mathrm{ss}}
   \ \simeq\
 j_\iota\mathrm{rec}_{E_w}\!\left(
   (\pi_v\circ i_w^{-1})\otimes|\det|_w^{(1-a)/2}\right).
\]
This is Thorne's Tate normalization
\cite[\S2.1, p.~6]{fitting-thorne-level}, with a uniformizer
mapping to geometric Frobenius.
In particular, if \(f\) has Hecke polynomial \(Q\) at a specified
spherical split \(w\), projection preserves \(Q\) and the characteristic
polynomial on the local parameter is exactly \(j_\iota Q\).
Frobenius semisimplification fixes inertia and monodromy. At a
Weil element it removes a commuting unipotent factor
\cite[Deligne, (8.5.1), p.~570]{deligne-frobenius-ss}, which
preserves the characteristic polynomial with all multiplicities.

For a spherical \(w\nmid\ell\), this is the polynomial of \(R(s)\)
for any geometric Frobenius lift \(s\). For a spherical
\(w\mid\ell\), put \(f_w=[k_w:\mathbf F_\ell]\).
The comparison uses the first linear power \(\varphi^{f_w}\) on
the crystalline periods. For a lift \(s\) of geometric Frobenius
the paired operator there is \(\varphi^{f_w}(s\otimes R(s))\),
where \(s\otimes R(s)\) fixes the crystalline periods.
The components of the unramified base field are permuted by
\(\varphi\), so the characteristic polynomial on each component
is \(j_\iota Q\). Cayley--Hamilton gives the required polynomial
on the comparison space for every prolongation \(A\) and every
compatible inducing embedding. More generally, at a split place
where the local parameter has \(N=0\), the same argument reads its
characteristic polynomials on all Weil elements. In residue
characteristic \(\ell\) the representation is then potentially
crystalline, and the operator of a geometric-degree-\(k\) element
on the potentially crystalline periods is
\(\varphi^{f_w k}(s\otimes R(s))\). At degree zero it is the finite
inertia action. Away from \(\ell\), \(N=0\) gives finite inertia on
the original representation and the Weil action agrees with that
restriction. These conclusions use the local parameter of the
same split component that retains the test.

At almost all split places the conjugate Satake roots are their
inverses, since the conjugate matrix projection is inverse transpose.
The cyclotomic value at a geometric Frobenius is \(q_w^{-1}\).
The two normalized sets of roots therefore give
\(R^c\simeq R^\vee\otimes\varepsilon_\ell^{1-a}\) by uniqueness.
For the determinant let \(\omega_\pi\) be the central character of
\(\pi\) on the norm-one ideles. The algebraic character
\[
 x\longmapsto \omega_\pi((x/x^c)I_a)\,|x|_E^{-\binom a2}
\]
has determinant avatar \(\det R\) by comparing it with the product
of the normalized roots at almost all split places. At a split \(w\)
its value on a unit equals the scalar by which that central matrix
acts. On a spherical uniformizer it equals \((-1)^a Q(0)\).
The infinity exponents are \(\sum_j\lambda_j-\binom a2\) at the
chosen embedding and \(-\sum_j\lambda_j-\binom a2\) at the conjugate
embedding. Apply the rank-one avatar formula to this character and
to the row twists at the same \(j_\iota\).

\paragraph{The product label and its inertial polynomial.}
\teamanchor{proof.weighted-fit-tame-product}%
At a split place \(w\) of residue size \(q_w\), write
\(c=\prod_a Q_a\) for the squarefree Green factor, with distinct
monic irreducible \(Q_a\) of nonzero constant term. We allow
\(c=1\). With \(x_{\eta_b}\) the names of the
determinant characters, write
\[
  C(X)=c(X)\prod_b(X-x_{\eta_b})^{t_b}.
\]
The irreducible factors of \(c\) and the distinct determinant factors
have pairwise disjoint roots. Project a nonzero vector of this finite
type to a constituent on which it remains nonzero. Its local reduction-kernel invariants
contain the finite parabolic product of the cuspidal Green
representations of the \(Q_a\) and the determinant representations
\(\eta_b\circ\det\) of ranks \(t_b\).

Write the local \(\pi\) as a Langlands quotient with essentially
square-integrable segment factors \(\Delta_j\)
\cite[Zelevinsky, \S\S6, 9]{p2zelevinsky-induction-ring}
\cite[Henniart, \S\S2.6--2.9]{henniart-llc-characterization}.
Taking fixed vectors under the kernel of reduction is exact over
\(\mathbf C\). Iwasawa decomposition identifies the fixed space of
the standard induction with the finite parabolic induction of the
block fixed spaces of the \(\Delta_j\). A fixed function is determined
by its restriction to the maximal compact, where it factors through
reduction with the finite parabolic equivariance. The parabolic
modulus is one on the integral subgroup. The finite label of \(\pi\)
therefore occurs already in that finite induction.

Each \(\Delta_j\) is an unramified twist of a segment of length
\(m_j\) on a supercuspidal \(\rho_j\). It is a subquotient of
induction of the corresponding unramified twists of \(\rho_j\).
Applying the same calculation shows that any nonzero fixed
space of \(\Delta_j\) requires a nonzero reduction-kernel fixed
space of \(\rho_j\). This puts \(\rho_j\) in depth zero
\cite[Moy--Prasad, Theorem~6.11]{trace-moy-prasad}.
Its fixed space is the finite cuspidal \(\bar\rho_j\) of its
maximal compact type. Indeed the depth-zero
compact induction is from the maximal compact times the center.
In the Cartan decomposition, a noncentral diagonal has a gap
between consecutive valuations. The conjugated reduction kernel
has determinant valuation zero, so its intersection with the
compact times the center lies in the compact. The reduction
of this intersection contains the unipotent radical across the gap.
Cuspidality kills the corresponding fixed values in the compact induction.
The central double coset gives precisely \(\bar\rho_j\).
Consequently every constituent of the finite fixed space of
\(\Delta_j\) has the single finite cuspidal support
\(\bar\rho_j\), with multiplicity \(m_j\).

The distinct Green factors contribute distinct cuspidal
supports, each once. The determinant block of rank \(t_b\)
has support \(\eta_b\) in rank one, repeated \(t_b\) times.
The separability of \(c\prod_b(X-x_{\eta_b})\) in the actual
label makes all these supports disjoint. The finite parabolic
induction ring factors by cuspidal support
\cite[Shotton, Proposition~6.9 and Corollary~6.10]{fitting-shotton},
so the multiplicity of the given product is the product of the
multiplicities on these separate supports. For every Green
factor, its occurrence forces its sole segment to have length
one. For a determinant block, its occurrence forces
\(\eta_b\circ\det\) to occur in the induction of the finite
fixed spaces on that support. Here the supercuspidal is of rank
one, so \(\Delta_j\) is a determinant twist of the local Steinberg
of rank \(m_j\). Its fixed space is the same twist of the finite
Steinberg, the rank-one case of Schneider and Zink
\cite[\S5, Proposition~6]{fitting-schneider-zink}.
Indeed, apply exact fixed vectors to the presentation of Steinberg
as the quotient of the induction of the trivial Borel character
by the larger parabolic inductions, using the Iwasawa calculation for
each term. After twisting by \(\eta_b^{-1}\circ\det\), Frobenius
reciprocity requires every finite Steinberg factor to be trivial for
the trivial character to occur. Hence each segment on this support
has length one as well, since the finite Steinberg is nontrivial in
higher rank. The local parameter has zero monodromy for every
irreducible factor containing the label.

Put \(d_a=\deg Q_a\) and \(D_a=q_w^{d_a}-1\). If \(x\) is
a root of \(Q_a\), write \(T(x)=\exp(2\pi i b_x/D_a)\) for the
chosen faithful residue character \(T\). The Green cuspidal
representation uses the regular character \(T^{b_x}\) of
\(\mathbf F_{q_w^{d_a}}^\times\) \cite[\S\S7--8]{tr3green}.
The depth-zero local Langlands correspondence extends this
character to the unramified degree-\(d_a\) field and induces
the rectified Weil character
\cite[\S2.2 and Corollary~3.3]{fitting-bushnell-henniart-i}.
The rectifier is unramified in this depth-zero case
\cite[Proposition~21]{fitting-bushnell-henniart-iii}
\cite[Proposition~3.4]{fitting-adrian-roe}. The rank Tate twist
is also unramified.

Take \(f_0\ge1\) divisible by all \(d_a\), and a
\((q_w^{f_0}-1)\)-st root \(z\) of a uniformizer. For the
chosen inertia element \(s\) write
\[
 T(\overline{s(z)/z})=\exp(2\pi i b/(q_w^{f_0}-1)).
\]
The corresponding root of degree \(D_a\) is
\(z_a=z^{(q_w^{f_0}-1)/D_a}\). In the Lubin--Tate model
\([\varpi](Y)=\varpi Y+Y^{q_w^{d_a}}\), the first layer is
generated by a \(D_a\)-th root of \(-\varpi\). The geometric
unit symbol of \(u\) acts by the formal endomorphism \([u]\),
whose linear term is \(uY\)
\cite[pp.~384--385, (14)--(15)]{p2lubin-tate-reciprocity}.
A \(D_a\)-th root of \(-1\) lies in an unramified extension,
so the same residue formula holds for \(z_a\). Thus the
unit symbol of \(s\) has residue \(\overline{s(z_a)/z_a}\),
giving the induced inertia eigenvalues \(T(x^{q_w^j})^b\),
\(0\le j<d_a\).
Apply the same calculation in degree one to each determinant
slot with its prescribed multiplicity. The
\hyperlink{proof.weighted-fit-split-wd}{split Weil comparison}
gives the characteristic polynomial
\[
     \prod_{x\,:\,C(x)=0}\bigl(X-j_\iota(T(x)^b)\bigr)
\]
on the actual inertia operator, counting multiplicities and
using the degree-zero operator on potentially crystalline periods
when \(w\mid\ell\). Its constant coefficient determines the
determinant. Finite inertia is diagonalizable in characteristic
zero, so the distinct-root polynomial annihilates it.

\paragraph{Application to the good lower packet.}
\teamanchor{proof.weighted-fit-good-lower-attachment}%
Take the nonzero good component on \(W_m\) with the selected
lower Hecke system. Choose a constituent on which the component
has nonzero projection, preserving the weight, the Hecke values
and the chosen tuple idempotent. The
\hyperlink{proof.weighted-fit-spherical-cancellation}{definite catalogue comparison}
in rank \(r\) gives its semisimple attachment \(R\). The
\hyperlink{proof.weighted-fit-standard-spherical}{spherical normalization}
gives the required polynomials at all spherical split places,
including those over \(\ell\), and the labelled jumps are those
computed above for the prescribed highest weight.
The lower principal level imposes reductions only at split places.
At nonsplit finite places apply the hyperspecial clause, giving
unramifiedness off \(\ell\) and crystallinity above \(\ell\).
The constant lower packet in rank one starts with the trivial
representation, polynomial \(X-1\) and jump zero.

\teamanchor{proof.weighted-fit-good-lower-labels}%
At the chosen split places the lower component has the
squarefree Green type \(c_w\). Apply the
\hyperlink{proof.weighted-fit-tame-product}{product-type calculation}
with no determinant slots. This gives the annihilating polynomial
for \(c_w\), and the characteristic polynomial with multiplicities
used for the determinant. The conjugate places use the dual
local matching in the same geometric convention. The stage twist
of this lower column and the character string give the genuine
upper attachment when its theta polynomial has that factorization.

\paragraph{The labels of the fitted catalogue.}
\teamanchor{proof.weighted-fit-quadratic-inertia}%
At each chosen split place the lower packet has the prescribed
squarefree label of degree \(r'\). The character-corrected
action on the upper block scales its roots by the name of the
inverse prescribed tame character. The remaining \(t'\) slots
have the trivial determinant character. Inducing from the
parabolic and applying the finite central projector gives
the character tests of these product labels on the cyclic
spans. At every added place
\(w\in Q\) there are only determinant slots, of ranks \(r'\)
and \(t'\). The marked determinant reads the inverse fitted
character and the complementary determinant reads the trivial
one. The added conductor is disjoint from the chosen places.
Every prescribed power stays nontrivial there, so the fitted
character gives the full tame part on the marked block and
the two determinant names are distinct. The shifted squarefree
label at the old places omits \(1\) by the good tuple condition,
so its roots are disjoint from the trivial slots. The projections
commute with the other finite
levels, so these statements apply to the whole catalogue at
each allowed auxiliary level.

At a chosen place with \(q=g_i\), each label value at inertia
has order dividing \(q^a-1\) for some \(1\le a\le r\), since a
root of the squarefree factor has irreducible degree at most
\(r'\le r\) and the determinant slots are defined over the
base residue field. The finite-image inertia matrices away
from \(\ell\) are semisimple, and \(q^a-1\) divides the factor
\(|\mathrm{GL}_{rt}(\mathbf F_q)|\) of \(G\). Hence
\(N_x(s)^G=I\). For a chosen tame generator, its exponent is
prime to \(q^{r!}-1\), taking \(f_0=r!\) in the tame symbol.
Thus every nontrivial label root still
gives a nontrivial eigenvalue. This is used for the pure row,
where there are no complementary trivial slots. At a chosen
place above \(\ell\) the degree-zero Weil
operators have the same eigenvalue orders. Their eigenvalues
lie in unramified coefficient extensions of degree at most
\(r\), since here \(q=\ell\). Taking the product of the
minimal polynomials of the labelled values, with multiplicity,
gives the common annihilator of degree at most \((r+t)r\)
used for the crystalline test. The normalizing avatar of the
upper model has unramified finite parameter at these split
places. It shifts the labelled jumps by its own algebraic
weights and preserves the inertial Weil eigenvalues. The
additional character of the lower row scales its inertia
labels by the value of its tame avatar, with the corresponding
shift of its labelled jumps. These assertions transport to
the conjugate chosen place by sending each inertial element
\(s\) to \(c s^{-1}c\), where \(c\) is complex conjugation.
For the unshifted upper attachment the polarizing exponent
is \(1-n\). The upper normalizing avatar \(\eta\) adds jumps
\(-u,-r_-\) at a conjugate pair with \(u+r_-=r'\), and
\(\eta^c\eta=\chi^{r'}\) by its algebraic character formula.
Thus the normalized packet satisfies
\(N_x^c\simeq N_x^\vee\otimes\chi^{1-t'}\).
Away from \(\ell\) the cyclotomic factor is trivial on
inertia. Above \(\ell\) it is crystalline and its degree-zero
Weil action is trivial. Thus on inverse conjugation the
inertial operator is transposed, at the conjugate inducing
embedding in the period interpretation. The same labelled
polynomial and root orders hold there, and the labelled
jumps transport by the polarizing weights.

For \(w\in Q\), the squarefree Green factor is \(1\) and
the product-label calculation uses \(f_0=1\). Put \(a(s)=\psi(s)\), the inverse fitted
avatar, on inertia at \(w\). Local reciprocity identifies it
with the character labelling the marked determinant block.
Since \(w\nmid\ell\), the normalizing avatar is trivial on
inertia. The normalized packet matrix \(N_x(s)\) has finite
order and is therefore diagonalizable. The two determinant
slots give the exact relation
\[
 (N_x(s)-a(s)I)(N_x(s)-I)=0.
\]
If \(a(s)=1\), the matrix is the identity by semisimplicity.
Its determinant is \(a(s)^{r'}\). The inverse fitted avatar has
the same value under inverse conjugation, so the same
quadratic relation holds on \(Q\cup\bar Q\) for the same
normalized packet, including nonlift packets.%

\paragraph{The labelled weights on the stage and sharp targets.}
\teamanchor{proof.weighted-fit-stage-hecke-weights}%
At an infinite place of the full stage pair, write \(u=r-r_-\).
Use the positions \(p=0,\ldots,n-1\) in descending order on the
definite target and \(q=0,\ldots,r-1\) on the source. The target
highest weight in these positions is
\[
 \lambda'_p=
 \begin{cases}
   \varsigma_q+w_j-u+p-\lfloor t/2\rfloor,& p=q<u,\\
   0,&u\le p<u+t,\\
   \varsigma_q+w_j-u+p-\lfloor t/2\rfloor,&p=q+t,\ q\ge u.
 \end{cases}
\]
To see this from the diagram, the positive columns give its
adjacent differences up to position \(u\), and the negative
columns give the differences at the opposite end in reverse
order. In the interiors these differences are
\(\varsigma_{q-1}-\varsigma_q-1\).
The positive boundary length is
\(\varsigma_{u-1}+w_j-\lfloor t/2\rfloor-1\), and the first
negative weight after the zeros is
\(\varsigma_u+w_j+\lceil t/2\rceil\) when the negative branch
is present. At the given square \(h_2>\lceil t/2\rceil\).
The active entries satisfy \(\varsigma_q+w_j\ge h_2\) on the positive
branch and \(\varsigma_q+w_j\le-h_2\) on the negative branch.
At the final stage \(u=r\), the positive column formula uses
the next entry of the same row-parameter function,
\(\varsigma_r=h_2-w_{m+1}\). Hence
\(\varsigma_r+w_m=-h_2\) there and the positive boundary
formula also holds at that stage.
The cutoffs in the two column formulas are therefore active
exactly at their boundary differences. Starting at the zero
block and summing the differences gives the displayed highest
weight, with the determinant exponent cancelling the negative
columns on the zero block. Equivalently its half
Harish--Chandra parameter at an active position is
\(\varsigma_q+w_j-u+r/2\), since \(t\) is odd. The zero
positions have the ordinary consecutive half-sum entries
\((n-1)/2-p\).

The unshifted target jumps at \(\tau,\bar\tau\) are
\(p-\lambda'_p,\lambda'_p+n-1-p\). The upper normalizing
avatar adds \(-u,-r_-\), respectively. At the active
positions this gives \(\lfloor t/2\rfloor-(\varsigma_q+w_j)\)
and \(\lfloor t/2\rfloor+(\varsigma_q+w_j)\). At the zero
positions \(p=u+i\) the two entries are \(i,t-1-i\), giving
the same multiset \(0,\ldots,t-1\) at each embedding. The
active entries agree with the normalized row on the definite
lower packet. Its unshifted jump is
\((r-1)/2-\epsilon_\sigma\varsigma_q\), and the lower
normalizer subtracts \((r-t)/2+\epsilon_\sigma w_j\).

For a sharp point of rank \(n=2z\) with character of weight
\(-c_p(\tau)\), the target has one row of length \(c_p(\tau)-z\) and
determinant exponent zero. The source has weight zero and
\(r_-=0\). The upper shift \((-1,0)\) then gives active
jumps \(z-1-c_p(\tau)\) and \(z-1+c_p(\tau)\) and the complementary
multiset \(0,\ldots,2z-2\) at either embedding. The weight-zero
twist \(\vartheta\) leaves these ambient weights valid on the
base, twisted and deeper packets.%

In monic form, if \(\operatorname{sr}_v\) multiplies all roots
by \(v\), the identity becomes
\[
 \operatorname{sr}_{A_w^{-1}} Q_w(X)
   =\prod_{i=0}^{t'-1}(X-q^i)\,
                           \operatorname{sr}_{q^{t'}/B_w}P_w(X),
 \qquad
 \frac{q^{t'}}{B_w}=q^{(t'-r')/2}\mu^{\rm bc}(\varpi_w)^{-1}.
\]
At geometric Frobenius the upper normalizing avatar of
\(\eta_{a^{-1};-r',0}\) has value \(j_\iota(A_w^{-1})\), and the
lower avatar of \(\eta_{\mu^{-1};0,(r'-t')/2}\) has value
\(j_\iota(q^{t'}/B_w)\). Both exponents are integral
in the formula defining an algebraic character. Consequently
the untwisted lower normalization is fixed before fitting, and
its change at the trial stage character is the inverse weight-zero
avatar of \(\vartheta\). The string is the polynomial of the
inverse cyclotomic powers at a geometric Frobenius. Comparison
on the Frobenius filter gives the trace identity for the same
lower Hecke system, transferred from \(W_m\) to \(W_j\) as above.
The root identity holds at each prescribed off-level split
place on the given vector, independently of the approximation
used in the trace comparison.%

For a full or sharp pair of source rank \(r'\) and target rank
\(n=r'+t'\), write \(T\) for the source attachment with the fixed
lower normalization and \(\psi\) for the inverse avatar of \(\vartheta\).
Taking the trace coefficient in the
\hyperlink{proof.weighted-fit-stage-hecke-transfer}{spherical transfer}
and using Frobenius density gives, for every genuine lift with that source,
\begin{equation}
\label{eq:weighted-fit-galois-string}
 \operatorname{tr}N_\vartheta(g)=
       \psi(g)\operatorname{tr}T(g)+\sum_{0\le a<t'}\chi(g)^{-a}.
\end{equation}
The Hecke tests below use the
\hyperlink{proof.weighted-fit-split-wd}{local polynomial
annihilator} at the specified spherical place.
Both attachments are semisimple, so
\eqref{eq:weighted-fit-galois-string} identifies \(N_\vartheta\)
with \(T\psi\oplus\bigoplus_{0\le a<t'}\chi^{-a}\) by
Brauer--Nesbitt, giving the full characteristic polynomial as well.
On each genuine lift choose the direct-sum lattice from the stable
lower lattice for \(T\) and the standard rank-one lattices. On the
other packets choose stable lattices for their normalized attachments.

Let \(\epsilon_\sigma=1\) on the chosen CM type and \(-1\) on its
conjugate. For the full range the normalized jumps are
\[
 u_q(\sigma)=\lfloor t/2\rfloor-
  \epsilon_\sigma\bigl(\varsigma_q(\sigma)+w_j(\sigma)\bigr),
 \qquad 0\le q<r .
\]
For \(q+1<\kappa\) we
have \(\varsigma_q=\kappa/2-1-q\), so
\(|\epsilon_\sigma u_q+w_j|\le t\). Its jump is above the
\(2h_2^2\) small window in absolute value. On the remaining \(m\)
coordinates write \(i=q+2-\kappa\), \(1\le i\le m\). Then
\(\varsigma_q+w_j=(j-i+1/2)h\), with \(h=2h_2\). The modulus of
the shifted jump is between \(h_2-t/2\) and
\((2m-1)h_2+t/2\). The scale inequalities put it in
\([h_2/2,h_2^2]\), and \(m\kappa\le rm\) gives the required
bound on the number of small jumps. At a conjugate pair of
embeddings the two jumps in each coordinate sum to
\(2\lfloor t/2\rfloor\), hence at most \(r\) are negative.
For a sharp point \(p=(\nu,z)\) the jump is
\(z-1-\epsilon_\sigma c_p(\sigma)\), with \(-c_p\) the weight of
\(\nu\). Since \(m<z\le r\) and \(w_j+r-t\le c_p\le w_j\), the
high-window inequality follows from
\(|w_j-c_p+\epsilon_\sigma(z-1)|\le t-r+z-1\).
There is no small jump and at most one negative jump at the two
embeddings.

\paragraph{Integral rows and scalar estimates.}
\teamanchor{proof.weighted-fit-integral-rows}%
A continuous representation of the compact group \(G_E\) into
\(\operatorname{GL}_d(\overline{\mathbf Q}_\ell)\) descends to a
finite coefficient extension. To see this, exhaust
\(\overline{\mathbf Q}_\ell\) by an increasing sequence of finite
Galois extensions. Such a sequence exists by Krasner's lemma:
approximate the coefficients of a separable minimal polynomial
by rational coefficients and lift a nearby root in the same
finite extension. Krasner's inequality places the original root
in the field of the nearby root. The fields generated by roots
of rational polynomials thus suffice. The preimages of the
general linear groups over these fields are closed subgroups that
cover \(G_E\). One is open by the Baire theorem and has finite
index. Adjoin the entries of the matrices of finitely many
coset representatives. The \(O\)-span of the translates of
\(O^d\) is then an invariant lattice: it contains \(O^d\) and
lies in a bounded multiple of \(O^d\) by compactness. This works
over one sufficiently large finite coefficient DVR for any finite
list of packets and additional scalar or root data. An
unramified coefficient enlargement also gives a residue field
of size greater than \(4d+2\) for each row in the list.
Finite free enlargement preserves normalized length. Above \(\ell\) the
inverse avatar \(\psi\) used here is trivial on the decomposition
groups, so the local relations of \(T\psi\) use the same
coefficient model as those of \(T\).

At a chosen primitive type prime \(q=g_i\ne\ell\) of a full
row, the roots are a primitive \(q\)-Frobenius orbit of length
\(r=3^{a+1}\). Scaling by the label of \(\omega^{-j}\) preserves
primitivity. In a cyclic group of order \(q^r-1\), a factor of
order dividing \(M_\omega\), with \(M_\omega^2\mid q-1\), is a power
of a generator whose exponent is divisible by each prime
dividing \(q^r-1\). Multiplying by that factor preserves generator
order. On reduction modulo the coefficient maximal ideal an
\(\ell\)-power factor can disappear. Write \(s=r/3\).
If the residual orbit had size less than \(r\), it would be
fixed by the \(q^s\)-power map. This would force
\(q^{2s}+q^s+1\) to divide a power of \(\ell\). Since
\(q\equiv1\bmod 9\), this integer is \(3\bmod9\) and exceeds
three. It has the prime \(3\) and a different prime divisor.
Hence the residual orbit still has length \(r\).

Let \(\tau,\phi\) be tame inertia and geometric Frobenius at this
prime. In the residual lattice, the eigenvalue of \(\tau\) and
its \(q\)-power orbit give all \(r\) distinct lines, and
\(\phi\) cycles these lines. Interpolation in the single matrix
\(T(\tau)\) gives the projections on the residual eigenlines.
Multiplying them by powers of \(T(\phi)\) gives all matrix units
up to invertible scalars. Nakayama therefore gives
\(O[T(G_E)]=\operatorname{Mat}_r(O)\) as a linear span, for any
stable lattice over a coefficient DVR containing the eigenvalues.
The rank-one span holds directly. In the full row the orbit
and the tame relation imply that \(T(\phi^{-r})\) commutes with
\(T(\tau)\) and \(T(\phi)\), thus is a scalar over the field,
and a unit scalar in the lattice. In rank one use \(\phi^{-1}\).
For \(d=r'\) the cyclotomic value of \(g_*=\phi^{-d}\) is \(q^d\).

In the full row
\(T(\tau^{(q^r-1)/(q-1)})\) is a scalar of order \(q-1\).
In the sharp line the tame scalar comes from the label
\(\omega^{-j}\), of order \(M_\omega/\gcd(M_\omega,j)\).
For each \(\ell\), one of the prime factors \(2,5\) of the fixed
modulus is different from \(\ell\); its \((s_0+6)\)-th power
divides \(M_\omega\), where \(s_0\) is the parameter of the weighted
cyclotomic datum. Thus the residual scalar has order greater than
\(4d+2\), by \(m(4r+2)<2^{s_0+6}\). Denote this scalar inertia
element by \(\delta\) and its scalar by \(y\). Both \(y-1\) and
\(y+1\) are units. The polarization on traces of \(T\) is
\(\operatorname{tr}T(cgc)=\chi(g)^{1-t'}\operatorname{tr}T(g^{-1})\).
The perfect matrix trace pairing with \(T(G_E)\) gives
\(T(cg^{-1}c)=\chi(g)^{t'-1}\alpha I\) whenever \(T(g)=\alpha I\).
In particular it gives the same scalar \(y\) at
\((c\delta c)^{-1}\), and the polar term for \(g_*\) is
\[
 d\,v_\ell(\alpha-\chi(cg_*c)\alpha')
     =d\,v_\ell(q^{dt'}-1)\le d\,v_\ell(G).
\]
Here \(q^{dt'}-1\) divides the indicated general linear group
order because \(dt'\le rt\).

At each old level place above \(g_i\ne\ell\), the twisted label
lacks root \(1\) and its tame eigenvalues \(\lambda\) have
\(\lambda^{q^a-1}=1\), \(a\le r\). Since
\(\lambda-1\) divides \(q^a-1\) in \(O\) for \(\lambda\ne1\), the
two readings of a chosen pair satisfy separately
\begin{equation}
\label{eq:weighted-fit-helper-determinants}
 v_\ell\det(T(\tau)-1)\le d\,c_\ell,\qquad
 v_\ell\det(T((c\tau c)^{-1})-1)\le d\,c_\ell.
\end{equation}
To see the divisibility, the quotient of \(X^{q^a-1}-1\) by \(X-1\)
vanishes at \(\lambda\) and takes value \(q^a-1\) at \(1\).
This applies also to the rank-one label
scaled by \(\omega^{-j}\). The tame relation bounds the local
cocycle length at such a prime by \(d\operatorname{length}_O(O/a)\)
plus the length of \(\ker(T(\tau)-1\bmod a)\). Evaluation at \(\tau\)
accounts for the first term. For a cocycle zero there, the relation
shows that its value at a Frobenius lies in that kernel.
These two evaluations determine the cocycle because the wild
pro-\(g_i\) inertia acts trivially and contributes no continuous
maps to the finite \(\ell\)-module.

For a row module \(J\subset O^d\) with Smith exponents \(a_i\),
including \(a_i=\infty\) in missing directions, and a nonzero
\(P\in O\), one has
\begin{equation}\label{eq:weighted-smith-kernel}
 \operatorname{length}_O\operatorname{Hom}_O(O^d/J,O/PO)
     =\sum_i\min(a_i,v_O(P)).
\end{equation}
In Smith coordinates the \(i\)-th annihilator is the kernel of
multiplication by \(\varpi^{a_i}\) on \(O/PO\), with zero
multiplication for a missing direction. Thus the kernel of a
square matrix modulo \(P\) has length at most \(v_O\) of its
determinant. For the two tame readings \(P=a\), so
\eqref{eq:weighted-fit-helper-determinants} bounds each kernel
by \(d v_O(\ell)c_\ell\).

\teamanchor{proof.shared-crystalline-cocycle-rank}%
For \(K/\mathbf Q_\ell\) finite, let \(T\) be a finite free stable
lattice over the coefficient DVR \(O\) in a de Rham representation
\(V=T[1/\ell]\). Write \(Z_f^1(K,T)\) for the continuous integral
cocycles whose rational classes lie in
\[
 H_f^1(K,V)=\ker\!\left(
   H^1(K,V)\longrightarrow H^1(K,B_{\rm cris}\otimes_{\mathbf Q_\ell}V)
 \right).
\]
Their image \(H_f^1(K,T)\) in integral cohomology includes torsion.
The finite cocycles are finitely generated by finiteness of
integral cohomology and of the module of coboundaries, and are
torsion-free in the cochains. They are therefore free over \(O\).
Bloch--Kato gives
\(\dim H_f^1(K,V)=\dim H^0(K,V)+
\dim(D_{\rm dR}(V)/\mathrm{Fil}^0)\), with dimensions over
\(\operatorname{Frac}(O)\)
\cite[Corollary~3.8.4, p.~355]{bk-local}.
Adding the coboundary rank \(R_T-\dim H^0(K,V)\), where
\(R_T=\operatorname{rank}_O T\), gives
\begin{equation}\label{eq:weighted-fit-finite-cocycle-rank}
 \operatorname{rank}_O Z_f^1(K,T)
  = R_T+\dim_{\operatorname{Frac}(O)}
              \bigl(D_{\rm dR}(V)/\mathrm{Fil}^0\bigr)
  \le (1+[K:\mathbf Q_\ell])R_T .
\end{equation}
A quotient of \(Z_f^1(K,T)\), or of \(H_f^1(K,T)\), killed by
\(\ell^k\) is a quotient of this free cocycle module modulo
\(\ell^k\). Its normalized length is at most
\((1+[K:\mathbf Q_\ell])R_T k\), on dividing \(O\)-length by
\(\operatorname{length}_O(O/\ell O)\).

At \(K=E_v\) for the balanced row of rank \(d\), impose the
linear relations among evaluations of \(Z_f^1(K,T)\). For
\(a\mid\ell^M\), the space obeying the relations embeds into the
homomorphisms to \(O/a\) on the span of the coordinate evaluations
in the \(O\)-dual of \(Z_f^1(K,T)\). Its length is at most
\(\operatorname{rank}_O Z_f^1(K,T)\operatorname{length}_O(O/a)\).
The rank in \eqref{eq:weighted-fit-finite-cocycle-rank} is
\(d\) plus the sum of the negative-jump multiplicities over the
embeddings inducing \(v\). Summing over \(v\mid\ell\) counts each
embedding once, so the total from negative jumps is at most \(fd\),
using the bound of \(d\) per conjugate pair.
There are at most \(4f\) old level places off \(\ell\). The
excess over the balanced baseline, the polar term and the two
additional determinants \eqref{eq:weighted-fit-helper-determinants} at the helper pair total at most
\((4f+3)d\,c_\ell\le10fd\,c_\ell\).

At the chosen coefficient place, take the union of the full rows indexed by
\((j,\text{good packet on }W_m)\) and the sharp rows indexed by
\((j,p)\). These are untwisted lower lattices. The local conditions and
the balanced and helper bounds are fixed on that union. The
comparison of ambient and crystalline conditions is uniform on the
normalized packets of any allowed trial twist, including the genuine
direct-sum lattice.

\subsection{Local finite loss at the two coefficient precisions}
\teamanchor{proof.weighted-fit-crystalline-duality}%
Fix one auxiliary pair and tuple label in the finite normalized
catalogue \(N_x\) at the base and deeper Taylor--Wiles levels.
The local generic fibres at each \(v\mid\ell\) have the same
labelled Hodge multiset. They are crystalline away from
\(g_0g_1\). At \(\ell=g_i\) they are potentially crystalline,
with the Weil inertia eigenvalues prescribed by the shifted
squarefree labels and the \(t'\) trivial slots. The
\hyperlink{proof.weighted-fit-quadratic-inertia}{label calculation}
gives a common monic annihilator of degree at most \((r+t)r\)
at each inertia element. The eigenvalues also satisfy
\(X^{L_{\rm tame}}=1\), where
\(L_{\rm tame}=\operatorname{lcm}_{1\le a\le r}(\ell^a-1)\).
The auxiliary twist and Taylor--Wiles primes differ from \(\ell\).
The auxiliary twist is locally trivial on \(T\psi\).
The row \(T\psi\) and the Tate slots \(O(-a)\) of jump \(a\)
occur together in the lattice of a genuine lift and inherit the
catalogue's allowed jumps and inertia.

For \(K=E_v\), let \(\mathcal Q\) consist of finite free stable
\(O\)-lattices in the stated local class, allowing any
multiplicities of the allowed jumps and imposing the same tame
annihilators when \(\ell=g_i\). Write \(Z_f^1(K,T)\) for the
integral finite cocycles as in the
\hyperlink{proof.shared-crystalline-cocycle-rank}{lower-row calculation}.
The catalogue lattices have de Rham rationalizations \(V\),
including at the tame primes. Thus \(H_f^1(K,V)\) and
\(H_f^1(K,V^\vee(1))\) are exact annihilators under local cup
duality \cite[Proposition~3.8]{bk-local}.
For a block \(L\) put \(L^\dagger=L^\vee(1)\). Let
\(\mathcal H(L^\dagger)\subset Z_f^1(K,L^\dagger)\) consist of the
cocycles \(c\) such that the cup of \(a\) and \(c\) vanishes for
every \(Y\in\mathcal Q\), every \(a\in Z_f^1(K,Y)\), every
integer \(M\ge0\), and every equivariant pairing
\[
 (Y/\ell^M Y)\otimes_{O/\ell^M}(L^\dagger/\ell^M L^\dagger)
          \longrightarrow (O/\ell^M)(1)
\]
followed by a \(\mathbf Z_\ell\)-linear coefficient functional
\(O\to\mathbf Z_\ell\) reduced modulo \(\ell^M\). These pairings
are exactly the reductions of \(O\)-linear pairings whose
coboundary is divisible by \(\ell^M\). The divided coboundary
is rationally a coboundary, so it is itself a finite cocycle.
By allowing scalar multiples of the pairings, \(\mathcal H(L^\dagger)\)
is an \(O\)-submodule.

The local estimate proved below is
\begin{equation}\label{eq:weighted-crystalline-local-loss}
 \frac{\operatorname{length}_O\bigl(Z_f^1(K,L^\dagger)/
                      \mathcal H(L^\dagger)\bigr)}
      {\operatorname{length}_O(O/\ell O)}
 \ \le\ [K:\mathbf Q_\ell]\,\mathrm{loss}_{\mathrm{crys}}(\ell)
 \begin{cases}
     r'&\text{for }L=T\psi,\\
     1/t&\text{for }L=O(-a),
 \end{cases}
\end{equation}
where
\[
 \mathrm{loss}_{\mathrm{crys}}(\ell)=10^6\frac m\kappa
       \left(b_1v_\ell(g_0g_1)+v_\ell(A_{\rm crys})\right),
\]
and \(A_{\rm crys}\) is the integer denoted by \(A\) in the
\hyperlink{proof.weighted-fitting-budget}{coefficient budget}.
The denominator \(\operatorname{length}_O(O/\ell O)\) is the absolute
ramification index of the coefficient field.

\paragraph{The tuple relations at finite precision.}
Let \(B_{\rm mat}\) be the finite direct sum of the matrix
lattices of the \(N_x\), with \(g\) acting by left multiplication.
Let \(C\) be the \(O\)-span of the tuples \((N_x(g)-1)_x\).
A cocycle in \(L/\ell^M L\) respecting their linear relations
defines an \(O\)-linear map on \(C\), which is equivariant by
\[
 N_x(g)(N_x(h)-1)=(N_x(gh)-1)-(N_x(g)-1).
\]
For \(M>0\), let \(C^{\rm sat}=B_{\rm mat}\cap C[1/\ell]\).
Choose \(k\ge0\) with \(\ell^k C^{\rm sat}\subset C\).
Then \(C\cap\ell^{M+k}B_{\rm mat}\subseteq \ell^M C\).
Extend the map by zero on \(\ell^{M+k}B_{\rm mat}\)
to \(Y=C+\ell^{M+k}B_{\rm mat}\).
This is a stable free lattice with the rationalization of
\(B_{\rm mat}\), hence it belongs to \(\mathcal Q\) at \(v\).
The tuple cocycle in \(Y\) is the rational coboundary of
\((1)_x\), so its restriction belongs to \(Z_f^1(K,Y)\).
The induced pairing \(Y\times L^\dagger\to O/\ell^M(1)\) is
among those defining \(\mathcal H(L^\dagger)\). Use the trace
functional from a generator of the inverse different of
\(O/\mathbf Z_\ell\). Modulo \(\ell^M\) this is a perfect trace
pairing and identifies the Tate dual of \(L/\ell^M L\) as a
finite \(\mathbf Z_\ell\)-module with \(L^\dagger/\ell^M L^\dagger\).

Write \(A_f,A_f^\dagger\) for the reductions of the integral
finite cocycles of \(L,L^\dagger\). They contain the finite
coboundaries and are full annihilators of each other, by the
\hyperlink{proof.weighted-fit-cup-length}{rank and local duality
calculation below}. The tested tuple cocycle annihilates the
reduction \(H\) of \(\mathcal H(L^\dagger)\). The quotient of the
tested cocycles by their intersection with \(A_f\) therefore
injects into the finite dual of \(A_f^\dagger/H\). Its order is
bounded by that of \(Z_f^1(K,L^\dagger)/\mathcal H(L^\dagger)\).
The reductions \(A_f\) obey every local linear relation shared
by \(Z_f^1(K,L)\), so imposing those relations costs at most
\eqref{eq:weighted-crystalline-local-loss}. For \(M=0\) the
finite coefficient module is zero.

The global quotient by the intersection of the local relation
conditions injects into the sum of the local quotients. In the
\hyperlink{proof.weighted-fit-ribet-fitting}{first-order calculation},
apply the estimate at \(P_0=\ell^{M_\ell}\) for the row block and
at \(P=\ell^\nu\) for the Tate blocks.
The normalized total is at most
\(2f(r'+t'/t)\mathrm{loss}_{\mathrm{crys}}(\ell)
\le4fr'\mathrm{loss}_{\mathrm{crys}}(\ell)\), since
\(\sum_{v\mid\ell}[E_v:\mathbf Q_\ell]=[E:\mathbf Q]=2f\).

\subsubsection{Completions and labelled jump windows}

\paragraph{Local fields and the cyclotomic letters.}
\teamanchor{proof.weighted-fit-crystalline-chart}%
Work at a fixed place \(v\mid\ell\) of \(E\) in the
\hyperlink{proof.weighted-fit-crystalline-duality}{dual defect
calculation}. Fix its embedding \(e:E\hookrightarrow\overline{\mathbf Q}_\ell\),
and identify the image of the completion group with
\(\Gamma_v=\operatorname{Gal}(\overline{\mathbf Q}_\ell/E_v)\).
Write \(e_v,f_v\) for the ramification and residue degrees, so
\([G_\ell:\Gamma_v]=e_vf_v=[E_v:\mathbf Q_\ell]\).
With the chosen coefficient-field identification \(\iota_\ell\), the
complex embedding attached to \(g\in G_\ell\) is
\(\sigma_g=\iota_\ell^{-1}g^{-1}e\). Two such embeddings are equal
exactly when \(g'g^{-1}\) fixes \(E_v\). Let \(\tau_g\) denote the
infinite place of \(\sigma_g\), indexed by the chosen CM embedding
as in the \hyperlink{proof.weighted-thick-places}{thick set construction}.
Let \(\epsilon_g=1\) for that chosen embedding and \(-1\) for its
conjugate. On the cyclotomic generator \(\zeta_E\), the power read by
\(\sigma_g\) is \(\epsilon_g\tau_g\) modulo \(N_1\), using the
identification of the place group with \((\mathbf Z/N_1)^\times\).

Choose a uniformizer \(\pi_v\) of \(E_v\), taking \(-\ell\) when
unramified, and a compatible tower of its \(\ell\)-power roots
\(\pi_{v,a}\). Write \(C_\ell=\widehat{\overline{\mathbf Q}_\ell}\)
and let \(\theta:A=W(\mathcal O_{C_\ell^\flat})\to\mathcal O_{C_\ell}\)
be the Witt evaluation. Set \(z=[\underline\pi_v]\), so
\(\theta(z)=\pi_v\). Put
\(\Lambda=W(\mathbf F_{\ell^{f_v}})\) and \(S=\Lambda[[z]]\subset A\).
The image of \(\Lambda\) under \(\theta\) is the integer ring of the
maximal unramified subfield of \(E_v\). The monic Eisenstein polynomial
of \(\pi_v\) over this ring is \(z^{e_v}+\ell a(z)\) with \(a(0)\)
a unit. Scale it by \(a(0)^{-1}\) to
\(E_0(z)=\ell U_0(z)+a_ez^{e_v}\), where \(U_0(0)=1\) and
\(a_e=a(0)^{-1}\). Dividing by \(U_0\) gives
\(\mathcal E_v(z)=\ell+z^{e_v}u(z)\), where
\(u(z)=a_e/U_0(z)\) is a unit.
If \(E_v\) is unramified then \(\mathcal E_v(z)=z+\ell\).
For the Kummer shifts, the polynomials \(X^{\ell^n}-\pi_v\)
are Eisenstein over \(E_v\), so \(\Gamma_v\) acts transitively
on their roots. Fix a compatible tower of \(\ell\)-power roots
of unity \(\underline\varepsilon=(1,\varepsilon_1,\varepsilon_2,\ldots)\).
For each integer \(j\) the sets of elements of \(\Gamma_v\) taking
\(\pi_{v,n}\) to \(\varepsilon_n^j\pi_{v,n}\) are nested nonempty closed
sets. Their intersection supplies the shift
\(z\mapsto[\underline\varepsilon]^j z\).

The letters are the Teichm\"uller lifts of the nonzero elements
of \(\mathbf F_{\ell^{f_v}}\). Frobenius acts by
\(q\mapsto q^\ell\). Enlarge the coefficient ring \(O\) to
contain the integer ring of \(E_v\) and a primitive root
\(\zeta_O\) of order
\(q_v=\ell^{f_v}-1\). Each embedding \(O\to\mathbf C_\ell\) is
the restriction of some \(g\in G_\ell\), and its letter is
\(F(g)=g(\zeta_O)\). Since \(E_v/\mathbf Q_\ell\) is Galois,
the coefficient embedding determines its reading \(\sigma_g\).
Set \(T(q)=1\) if some \(g\) with
\(F(g)=q\) reads a thick place. Letters without such a reading
have \(T(q)=0\). In the unramified case two readings of the same
letter restrict to the same embedding of \(E_v\), because
\(g'g^{-1}\) fixing the primitive root fixes every
\(q_v\)-th root of unity. Thus at unramified places the thick indicator and the CM sign
depend only on the letter. Give each letter the sign of its
readings, with an arbitrary choice on empty fibers.

Let \(N_1'=N_1/\ell^{v_\ell(N_1)}\). The prime-to-\(\ell\)
roots of unity in \(E_v\) inject into its residue field, so
\(N_1'\mid q_v\). If \(F(g')=F(g)^{\ell^n}\), the quotient
\(g'g^{-1}\) raises every \(q_v\)-th root to the power \(\ell^n\).
Applying this to the \(N_1'\)-part of \(e(\zeta_E)\) gives
\begin{equation}
 \label{eq:weighted-fit-letter-ratio}
 \tau_g/\tau_{g'}\equiv \epsilon_g\epsilon_{g'}\,\ell^n
       \pmod {N_1'} .
\end{equation}
Indeed \(g^{-1}e(\zeta_E)\) on that part equals
\((g'^{-1}e(\zeta_E))^{\ell^n}\).

At a ramified place the only possible rational primes divide
\(N_1d\). Each prime dividing \(N_1\) splits in \(K\), so
its absolute local Galois group fixes the image of \(K\)
and all readings at this place have the same CM sign.
At \(\ell=d\), the quotient of any two readings acts on
the \(N_1\)-th roots of unity by a power of \(d\), since
these roots are unramified at \(d\). If two readings
are thick, their ratio of infinite places has class one
modulo \(M\). By \eqref{eq:weighted-fit-letter-ratio},
opposite signs would give \(-d^n=1\bmod M\), excluded by
\(d\equiv M/2-1\bmod M\). Thus the thick readings over \(d\)
also have a common sign. For \(\ell\mid N_1d\), take this common
sign on every letter, choosing one sign if there is no thick
reading. All these primes satisfy \(\ell\le\kappa t\) for large
\(x\), since \(d\) and every prime divisor of \(N_1\) are fixed.

\paragraph{Spacing in the Frobenius orbits.}
\teamanchor{proof.weighted-fit-crystalline-spacing}%
Put \(H=r^8\), the half-gap of the weights, and \(Q=\kappa t\)
with \(t=5r\). Let \(\ell\le Q\) and
\(J_\ell=\lfloor\log_\ell(H^3)\rfloor\). For large \(x\),
\(H^3\le 2^{12s}\), since \(r\le3x^5\) and \(2^s=m^{22}\ge x^{11}\).
Suppose that \(q,q^{\ell^{a_1}},q^{\ell^{a_1+a_2}}\) are all thick
letters, where \(1\le a_1,a_2\le J_\ell\). Pick thick lifts with
places \(\tau_0,\tau_{a_1},\tau_{a_1+a_2}\). Their signed ratios from
the last place, by \eqref{eq:weighted-fit-letter-ratio},
are \(\pm\ell^{a_1+a_2}\) and \(\pm\ell^{a_2}\) modulo \(N_1'\).
Here \(a_1+a_2\le24s<27s\).

For odd \(\ell\), the modulus \(N_1'\) is divisible by \(2^{s+1}\).
Apply the \hyperlink{proof.weighted-thick-short-orbits}{signed short-orbit lemma}
to the thick places with base \(\tau_{a_1+a_2}\) and exponents
\(a_2,a_1+a_2\). The two ratios are impossible, including when
some of the thick places coincide.

For \(\ell=2\), use the modulus \(3^c\mid N_1'\) with
\(c=\lfloor\log_3 s\rfloor+5\). All thick places have the
same class modulo \(3^c\). Already the last two places would
give \(4^{a_2}=1\bmod3^c\) after squaring their ratio.
The order of \(4\) modulo \(3^c\) is \(3^{c-1}\), since
\(v_3(4^{a_2}-1)=1+v_3(a_2)\). This order exceeds \(27s\).
In either case,
\begin{equation}
 \label{eq:weighted-fit-letter-spacing}
 T(q)=T(q^{\ell^{a_1}})=1 \quad\Longrightarrow\quad
 T(q^{\ell^{a_1+a_2}})=0
 \qquad(1\le a_1,a_2\le J_\ell).
\end{equation}
This includes repeated positions in a Frobenius cycle.

\paragraph{The two jump windows and the local degree.}
\teamanchor{proof.weighted-fit-crystalline-windows}%
Let \(B=b_1\) and \(G=b_2\) be the rounded thick and thin
weights. In the row type take the common stage \(j\le m\)
for all its high jumps. Use the window parameters
\[
 \delta=(2j+1)H-2t,\qquad W=4t,\qquad \eta=H^2+1,
 \qquad
 \beta_g=\begin{cases}B+\delta&\tau_g\text{ thick},\\
                       G+\delta&\tau_g\text{ thin}.
         \end{cases}
\]
For the original class, let \(U(g)\) be its allowed jumps
at the coefficient embedding read by \(g\). Each is attained
by a given row or Tate block. The row jumps have either
\(H/2\le |u|\le H^2\) or
\(|\epsilon_g u+w_j(\tau_g)|\le t\). The high case puts
\(-\epsilon_g u\) in \([\beta_g+t,\beta_g+3t]\).
The Tate jumps \(0,\ldots,t'-1\), \(t'\le t\), fit in the
low window. The actual Tate-dual weights are \(u'=-u-1\).
In the high case \(\epsilon_g u'\) belongs to
\([\beta_g,\beta_g+4t]\), since the translation changes the
signed value by at most one. Its low window is
\([-\eta,\eta]\), which also contains all the dual Tate jumps.
Thus the original sign is \(-\epsilon_g\), and the dual
sign is \(\epsilon_g\). Use for \(U'(g)\) precisely the dual
jumps of the block being tested, a subset of the reflected
set \(\{-u-1:u\in U(g)\}\).

The limit on low jumps for a row of rank \(r'\) gives at most
\(\lfloor r'm/\kappa\rfloor\) jumps of its dual in the low
window, counted with multiplicity. Indeed a dual jump of
absolute value at most \(H^2+1\) has original absolute value
at most \(H^2+2\le2H^2\). The negative members of \(U(g)\)
and the negative jumps of this dual row are all at most
\(-H/2\). The original Tate jumps are nonnegative.
For a tested Tate block, \(U'(g)\subseteq[-\eta,0]\).

The letter jump sets are the unions of the embedding jump
sets over each fiber of \(F\), with zero added. At a thick
reading they carry the sign and far window of that letter.
For small \(\ell\le Q\), enlarge the low window to
\([-2G,2G]\). All the thin far jumps lie in this window
because \(G+\delta+W\le2G\). This remains true when a thin
reading shares its letter with a thick one. Thus the
window on letter \(q\) has far center \(B+\delta\) if \(T(q)=1\)
and \(G+\delta\) otherwise, with the sign already chosen.
For \(\ell>Q\) the chart is unramified and \(\ell\ge7\), and
the original low window \([-\eta,\eta]\) suffices. In this
case every embedding on a letter fiber has the same thick
indicator and sign.

The numerical hypotheses for the local estimate follow from
the weighted scales. In fact \(Q=O(x^{10})\), \(W=O(x^5)\),
\(H\asymp x^{40}\), \(m\asymp\sqrt{x}\),
\(G\asymp bx/x_1\), and \(B\asymp b\). Consequently
\[
\begin{gathered}
 99\bigl(Q^2+(W+1)Q+Q+W+m\bigr)\le H,\qquad
 99H^3\le G,\qquad 99(GH^3+G)\le B,\\
 2\log(4B)<m,\qquad
 0\le\delta<\eta,\qquad
 99\bigl((\eta+W)Q+\eta+H\bigr)\le H^3 .
\end{gathered}
\]
Also \(e_v\le[E_v:\mathbf Q_\ell]\le2f\le H\) for large \(x\),
since \(f=\varphi(M)3^c2^s=O_d(x^{11}\log x)\).
The degree used at this place is therefore the completion
degree \(e_vf_v\) and is independent of the enlarged coefficient
ring. At \(\ell=g_i\), the congruence \(g_i\equiv1\bmod N_1d\)
makes \(E_v=\mathbf Q_\ell\). The Hodge windows then use one
embedding of \(E\) at \(v\), and the tame case has degree one.

\subsubsection{Integral graph lifting}

\paragraph{Two projections for a finite pairing.}
\teamanchor{proof.shared-crystalline-graph-cup}%
Let \(f:Y\to L/\ell^M L\) be the map associated to an
equivariant pairing in the definition of \(\mathcal H(L^\dagger)\).
Use its graph lattice
\[
 \mathcal G_f=\{(l,y)\in L\oplus Y:l\bmod \ell^M L=f(y)\}.
\]
The map \(\mathcal G_f\to Y\) is surjective and its kernel
is the image of the embedding \(i(l)=(\ell^M l,0)\).
The rationalization is \((L\oplus Y)[1/\ell]\), so the graph
has the allowed jumps and inertia of the original class.
The dual projection \(i^\dagger:\mathcal G_f^\dagger\to L^\dagger\)
is also an integral surjection and the graph dual has the
reflected jumps \(u\mapsto-u-1\) and inverse Weil types.

Put \(P=\ell^M\). The dual graph is itself the graph for the
transpose pairing map \(f^\dagger:L^\dagger\to Y^\dagger/PY^\dagger\)
under the identification
\[
 d\longmapsto (b,c),\qquad b(y)=-d(0,Py),\qquad c(l)=d(Pl,0).
\]
Indeed, the inverse on \((l,y)\in\mathcal G_f\) is
\(d(l,y)=(c(l)-b(y))/P\), integral precisely when
\(b\bmod P=f^\dagger(c)\). The identification is equivariant
and carries \(i^\dagger\) to the projection onto \(L^\dagger\).

In either orientation, suppose \(\ell^k\) kills the cokernel
of the projection on integral \(H_f^1\). Given a finite class
in the projection target, lift its \(\ell^k\)-multiple to the graph
and take the other coordinate. Its reduction is the image of
the scaled class under \(f\) in the first orientation and under
\(f^\dagger\) in the dual orientation. Thus for
\(a\in Z_f^1(K,Y)\), \(c\in Z_f^1(K,L^\dagger)\) the
original cup multiplied by \(\ell^k\) reduces from an integral cup
of two finite classes in \(L,L^\dagger\) or \(Y,Y^\dagger\),
respectively. Such a cup vanishes rationally by Bloch--Kato
orthogonality, hence integrally, since the local invariant
identifies \(H^2(K,O(1))\) with \(O\) by passing to the limit
in finite local duality
\cite[Theorem~2.1]{tate-local}.
This gives annihilation after every coefficient functional on
the original local field.

\begin{lemma}[Lifting an extension in Fontaine--Laffaille modules]
\label{lem:weighted-fl-extension-lift}
\teamanchor{proof.shared-fl-extension-lifting}%
Let \(K/\mathbf Q_\ell\) be finite unramified and \(O\) a finite
coefficient DVR splitting \(K\).
Let \(A,B,C\) be finite free over \(\mathcal O_K\otimes_{\mathbf Z_\ell}O\),
with split labelled filtrations and divided Frobenius maps in a
common interval \([0,h]\), satisfying the Fontaine--Laffaille
relations and generation. Let \(A\to B\) be a morphism surjective
on the underlying modules, and let \(0\to B\to E'\to C\to0\) be
an extension exact on each filtration step. There is a free
extension \(0\to A\to E\to C\to0\) mapping to the given extension
by the prescribed map on \(A\) and the identity on \(C\).
\end{lemma}

\begin{proof}
In each labelled factor choose a filtration-adapted basis \(e_b\)
of \(C\) with degrees \(d_b\). Lift its vectors to elements
\(x_b\in\operatorname{Fil}^{d_b}E'\). They give a filtered splitting.
At degree \(d_b\), the divided Frobenius of \(x_b\) differs from the
split lift of the quotient value by a vector in the target label of
\(B\). Lift this vector to the same label of \(A\).

Give \(E=A\oplus C\) the direct-sum filtration and keep the divided
Frobenius of \(A\). On \(e_b\) use the divided Frobenius of \(C\) at
degree \(d_b\) plus the lifted vector. For \(i\le d_b\) multiply this
value by \(\ell^{d_b-i}\). Extend semilinearly for the inverse of
geometric Frobenius on \(\mathcal O_K\) and linearly over \(O\).
The images generate because
those of \(A\) generate the kernel and those of \(C\) generate
the quotient.
The new Frobenius maps commute with the map to \(E'\) defined by
the chosen splitting.
\end{proof}

\paragraph{Zero crystalline defect in the Fontaine--Laffaille range.}
\teamanchor{proof.weighted-fit-crystalline-fl-width}%
Let \(v\mid\ell\) be a crystalline place in the weighted catalogue with
\(K=E_v\) unramified over \(\mathbf Q_\ell\). At each embedding
\(\tau:K\hookrightarrow\overline{\mathbf Q}_\ell\), let \(I_\tau\)
be the smallest integral interval containing zero and all the allowed
jumps of the original class at \(\tau\). Suppose
\[
             \max_\tau(\max I_\tau-\min I_\tau)\le\ell-2.
\]
Then the cup-orthogonal defect at this place is zero for each of the
tested row and Tate blocks, at every coefficient precision.

Take the product \(\xi\) of powers of the labelled Lubin--Tate
characters with jumps \(-\min I_\tau\), using the convention
that the cyclotomic character has jump \(-1\)
\cite[Lemma~5.1.6(i)]{gee-herzig-lt}.
The characters take values in \(O^\times\), since \(O\)
contains the images of \(K\). Twisting puts the catalogue jumps
and the jump of the extension parameter in \([0,\ell-2]\).

Over the unramified field \(K\) with \(O\) splitting \(K\), the
covariant Fontaine--Laffaille realization is exact and fully
faithful for \(0\le h\le\ell-2\). Its image is closed under
subquotients and contains every stable lattice in a crystalline
representation with labelled jumps in \([0,h]\)
\cite[\S2.3]{gee-herzig-liu-savitt-fl}. The labelled jumps of
the realization equal the filtration degrees. Apply the
comparison to the twisted graph projection and the twisted
crystalline extension of \(O\) by \(Y\) for an integral finite
class. Write \(A\to B\) for the resulting projection of
Fontaine--Laffaille modules and \(C\) for the module of \(O(\xi)\).
The Galois lattice sequences stay exact on finite reduction
because their quotients are free. Exactness and strictness on the
finite filtered modules \cite[Proposition~1.8]{fontaine-laffaille}
then give a surjection \(A\to B\) and exactness on each filtration
step of the extension by \(B\), by inverse limit. The filtered
quotients are \(\mathcal O_K\)-torsion-free, hence split over \(O\)
on each coefficient factor. Apply
Lemma~\ref{lem:weighted-fl-extension-lift} with quotient \(C\).
Realizing the lift and untwisting gives the surjection
\[
 H_f^1(K,\mathcal G_f)\longrightarrow H_f^1(K,Y).
\]
The \hyperlink{proof.shared-crystalline-graph-cup}{first graph projection}
therefore gives zero defect at every precision.

In the \hyperlink{proof.weighted-fit-crystalline-windows}{weighted
windows} the upper bound for the labelled width is
\(\beta_\tau+W+\eta\), since only one of the two signs of the far
interval occurs at a given embedding. Hence the test holds whenever
\(\ell\ge B+\delta+W+\eta+2\), and the smaller bound with \(G\)
holds when every label of the completion is thin. Here
\(\delta+W+\eta=o(B)\), so \(\ell>2B\) suffices for all large
squares at crystalline unramified places. This includes
\(\lambda_\ell=v_\ell(A_{\rm crys})=0\), which implies
\(\ell>2B\) by the factorial in \(A_{\rm crys}\).

\subsubsection{Numerical conditions for the local estimates}
\teamanchor{proof.weighted-fit-crystalline-budget}%
In the notation of the jump windows, \(H=h_2\) and \(B=b_1\).
Use the valuation of the same integer \(A_{\rm crys}\) and set
\[
 \lambda_\ell=v_\ell(A_{\rm crys}),
 \qquad K_\ell=\left\lfloor\frac{2\lambda_\ell}{Q}\right\rfloor .
\]
For \(\ell\le Q\) the factorial gives
\(\lambda_\ell\ge\lfloor 2B/\ell\rfloor\) and hence
\(K_\ell\ge B/Q^2\) for large \(x\).
First use the zero defect in the
\hyperlink{proof.weighted-fit-crystalline-fl-width}{Fontaine--Laffaille width range}.
If the tested block has rank \(R\), put \(x_L=1\) for the row and
\(x_L=t\) for a Tate block. Put
\(\mu=\lfloor Rm/(\kappa x_L)\rfloor\). The signed windows
above give the \(\mu\) bound for a row, and there are no
low-jump restrictions to check for a Tate block in the
one-sided case.

For \(\ell\le Q\) and \(\ell\nmid N_1d\), the
\hyperlink{proof.weighted-fit-small-unramified-cup}{small unramified argument}
gives the annihilator exponent \(K_\ell\). At a crystalline prime with
\(\ell\le Q\) and \(\ell\mid N_1d\), use the
\hyperlink{proof.weighted-fit-small-ramified-cup}{sparse-letter estimate}
on the actual letter jump sets.
Here its low half-width is \(2G\), its far width is \(W\),
and its combined width can be taken to be \(9G\) since
\(W+8G\le9G\). The far centers are
\(\widetilde B=B+\delta,\widetilde G=G+\delta\), with
\(\widetilde G+W\le2G\).
For \(J_\ell=\lfloor\log_\ell H^3\rfloor\), the spacing
condition is \eqref{eq:weighted-fit-letter-spacing}, and the
thick sign is common at each completion. Take precision
parameter \(K_\ell\). Since
\(\ell^{J_\ell}\le H^3<\ell^{J_\ell+1}\) and \(e_v\le H\), we have
\[
\begin{gathered}
 11(\ell^{J_\ell}+1)\,9G\le\widetilde B,\qquad
 2e_v\widetilde B\le\ell^{J_\ell+1}K_\ell,\qquad
 8e_v\le\ell^{J_\ell+1},\\
 4\bigl(J_\ell+1+d_v'+\lfloor\log_\ell(2\widetilde B)\rfloor\bigr)\,9G
       \le K_\ell .
\end{gathered}
\]
Here \(d_v'=0\) for \(e_v=1\), and
\(d_v'=v_\ell(e_v)+1\) otherwise. The first three inequalities
follow from \(B/G\gg H^3\) and \(H^2\gg Q^2\); the last follows
from \(B/G\gg mQ^2\) and \(\log(2\widetilde B)=o(m)\).
The sparse estimate yields the cup annihilator exponent
\(10^4 K_\ell(J_\ell+1)\) with \(J_\ell+1\le m\).

At a crystalline \(\ell>Q\) with \(\lambda_\ell\ge H^3\), use
the \hyperlink{proof.weighted-fit-large-two-sizes}{unramified estimate with two sizes}. Keep the same
far centers and take the combined width \(W'=W+4\eta\).
We have \(2B<\ell(\lambda_\ell+1)\), obtained from
\(\lambda_\ell\ge\lfloor 2B/\ell\rfloor\). Since
\(K_\ell\ge\lambda_\ell/Q\) in this range, the weighted scales
give
\[
 5W'\le\widetilde G\le\widetilde B,\qquad
 \widetilde B<K_\ell\ell^2,\qquad
 2\widetilde G<K_\ell\ell,\qquad W'\le K_\ell .
\]
For the two inequalities with \(\ell\), use
\(\lambda_\ell\ell>3B/2\) and \(B/G\gg Q\).
For the width use \(H^3/Q\gg H^2\). The exponent supplied is
\(10^4K_\ell(\lfloor\log_\ell(2\widetilde B)\rfloor+1)\),
also at most \(10^4K_\ell m\).

At a crystalline \(\ell>Q\) with \(\lambda_\ell<H^3\), the
\hyperlink{proof.weighted-fit-large-few-low}{few-low-jumps estimate}
uses \(A=2(\lambda_\ell+1)\), with the prime-free intervals
verified there from the factors of \(A_{\rm crys}\).
It gives zero defect for the Tate block. For a row it gives
zero when \(\lambda_\ell<H/5\), since then \(A<H/2\) and
neither jump set has negative members between \(-A\) and zero.
When \(\lambda_\ell\ge H/5\) its defect bound is
\(11 f_v(\mu(A+1)+R(W+1))\) in normalized length. Here
\(A+1\le3\lambda_\ell\) and \(W+1\le K_\ell\), by \(H/Q\gg W\).

By \eqref{eq:weighted-fit-finite-cocycle-rank}, a defect annihilated
by \(\ell^k\) has normalized length at most \(2e_vf_vRk\).
The crystalline cases above therefore give length at most
\[
 e_v f_v\,10^5(RK_\ell m+\mu\lambda_\ell)
 \le e_v f_v\,\frac{R}{x_L}\,
     \mathrm{loss}_{\mathrm{crys}}(\ell).
\]
The inequality uses \(x_L\le t\) and \(K_\ell\le2\lambda_\ell/(\kappa t)\).
The \hyperlink{proof.weighted-fit-tame-cup}{tame-place argument}
gives the same bound at the two chosen primes.

\subsubsection{Integral lifting at a prime of tame type}
Let \(\Sigma\) be a finite Frobenius-stable set of tame inertia
characters at \(p\) of size at most \(N\), with \(N\ge2\),
containing the trivial character. Let \(q\) be the largest Frobenius period
of a ratio of characters in \(\Sigma\), with period one for the trivial
ratio. Let \(U\subset[-\eta,H]\cap\mathbf Z\) contain zero and have at
most \(N+1\) elements. Suppose
\[
 1\le\eta<H,\qquad 40(HN^2+N^3)<p.
\]
For an integral surjection of potentially crystalline lattices whose
tame types and jumps lie in \(\Sigma\) and \(U\), respectively, the
cokernel on \(H^1_f(\mathbf Q_p,-)\) is killed by
\(p^{7(Nq+\eta(N+q))}\). The bound is independent of the coefficient
field and the tame splitting degree.

Take a common tame crystalline extension
\(K'=\mathbf Q_{p^a}(\varpi)\), with
\(\varpi^e=-p\), \(e=p^a-1\), where \(a\) is the least common multiple of
the character periods. For a character of period \(d\), its order
divides \(p^d-1\). Thus inertia over \(K'\) acts trivially on the
potentially crystalline period modules. Descent on the unramified
coefficient fields gives crystalline representations over \(K'\). The
unramified part contains \(\mu_e\), so the extension is Galois of
degree \(ae\), prime to \(p\) since each period is at most \(N<p\).
The two characters of a ratio belong either to the same cycle or to
distinct cycles. The ratio period divides the length of the common
cycle or the least common multiple of the two lengths. The trivial
character occupies a separate cycle. Consequently
\(q\le\lfloor N^2/4\rfloor\).

\paragraph{Breuil--Kisin lattices and maps.}
After a finite free coefficient extension with field \(F\) and
integers \(O\), use the product over the unramified embeddings,
with \(A=O[[u]]\) on each factor. Put
\(v=u^e\), \(E=v+p\), and let \(\Delta=\operatorname{Gal}(K'/\mathbf
Q_p)\). Frobenius sends \(u\) to \(u^p\) and shifts the factors.
Annihilation descends to the original coefficient ring because
the integral cochains and rational period maps commute with
this finite faithfully flat extension of coefficients.
For the covariant Kisin module \(M\), write \(L=A\Phi(M)\).
Let \(S\) be the Breuil divided-power ring of \(E\) and
\(\mathcal L=SL\). Let \(R\) be the rational analytic ring on
\(\lvert u\rvert\le \lvert p\rvert^{1/e}\); \(M_R\) and \(L_R\)
denote base change. Compute principal parts in the
rational jets at the roots of \(E\).
The comparison data give
\[
 E^H M\subset L\subset E^{-\eta}M,\quad
 \delta\mathcal L\subset\mathcal L,\quad
 E\delta M_R\subset M_R,\quad
 \delta\Phi=p\Phi\delta .
\]
Here \(\delta\) is the connection in the direction \(u\,d/du\).
It commutes with descent and has zero constant matrix coefficient
in a Frobenius frame at \(u=0\).

Twist by \(\mathbf Z_p(-\eta)\), of jump \(\eta\) and
covariant Kisin multiplier \(E^\eta\), since \(E(0)=p\)
\cite[proof of Theorem~3.6]{cgm-integral}.
The crystalline restriction to \(K'\) now has jumps in
\([0,H+\eta]\) with \(H+\eta\le p-2\). Use the dual of the
contravariant strongly divisible realization to match our
covariant convention \cite[Lemma~2.7]{cgm-integral}.
Liu's comparison over \(K'\), with perfect residue field of odd
characteristic, identifies the divided-power base change of the
shifted Kisin module with a strongly divisible lattice
\cite[Theorems~2.3.5 and~3.5.4]{liu-strongly-divisible}.
In the Frobenius span the integral connection \(\delta\) is the
negative of Breuil monodromy. To untwist, use the connection
coefficient of the Tate factor in its Frobenius basis,
\[
 -\eta\sum_{n\ge1}u\,\frac{d}{du}
    \log\bigl(\varphi^n(E/p)\bigr).
\]
This follows from its horizontal section
\(\prod_{n\ge0}\varphi^n(E/p)^\eta\) in the original basis.
Here \(\varphi(E)/p=1+v^p/p\) is a unit in \(S\), since
\((v^p/p)^p\in pS\) by \(v_p((p^2)!)=p+1\). The terms of the
derivative series are in \(S\) and tend to zero \(p\)-adically. This yields the
integral connection on the signed Frobenius span. For \(E\delta M_R\)
work at a root of \(E\) in a filtration-adapted horizontal basis
\((d_i)\) of \(L_R\). In the effective convention the recursive
Breuil filtration has step \(r\) generated there by
\(E^{(r-i)_+}d_i\) \cite[\S2.2 and Corollary~3.2.3]{liu-strongly-divisible}.
At height \(r\) this step equals \(E^rM_R\) in the root completion,
by the Kisin base change filtration
\cite[\S3.3 and Corollary~3.3.2]{liu-strongly-divisible}.
Thus the original lattice is generated by \(E^{-i}d_i\) at that
root. This description gives the stated stability by Euler
differentiation. Away from the roots the two analytic spans agree.

\teamanchor{proof.tame-inertia-kisin}%
Apply the inertial comparison to the effective twist over
\(K'\), whose Tate factor has trivial Weil inertia. It identifies
the Weil inertia with that on \((M/uM)[1/p]\)
\cite[Corollaries~F.23 and~F.25]{emerton-gee-moduli}.
The tame action fixes the coefficient factor and sends
\(u\mapsto\zeta u\) for \(\zeta\in\mu_e\).
Since \(e\) is a unit and \(O\) splits \(\mu_e\), the character
projectors on \(M/uM\) are integral. The characters are in
\(\Sigma\) on \(M/uM\) and on \(L/uL\), since linearized
Frobenius commutes with descent and reindexes the unramified factors.

The crystalline lattices on \(K'\) restrict to an exact sequence
of free lattices on the Kummer tower. The comparison for the
common Tate shift puts them in the essential image of the signed
Kisin realization. The covariant Kisin functor gives
\(0\to M_0\to M_1\to M_2\), exact through \(M_1\) with
last cokernel killed by a power of \((p,u)\)
\cite[Proposition~3.4]{cgm-integral}.
The maps commute with the coefficient action and tame descent.
After inverting \(p\) the sequence
splits as a sequence of modules since \(M_2[1/p]\) is free,
so base change gives exactness in the rational jet rings at all
roots of \(E\).

\paragraph{Two Euler degree intervals.}
\teamanchor{proof.tame-type-lifting}%
Put \(\rho=2(N-1)q\), \(\beta=\rho+1\), and \(m_*=H+\eta+\beta\).
Then \(2m_*+2<p\). For \(f:M_1\to M_2\), let \(I_\tau\)
be \(\operatorname{Ann}_A(\operatorname{coker} f_\tau)\).
The corresponding annihilator on the Frobenius spans is
\(J_\tau=\varphi(I_{\tau-1})A\), by the decomposition of
\(A\) into the \(p\) residue classes of degrees over its
Frobenius image.
The height inclusions imply \(E^{H+\eta}I_\tau\subset J_\tau\).
Let \(s_\tau\) be least with \(u^{s_\tau}\in I_\tau+(p^\beta)\).
The binomial expansion \(v^{m_*-1}\in(E^{H+\eta},p^\beta)\)
implies \(p s_{\tau-1}\le s_\tau+e(m_*-1)\). Taking the maximum gives
\(s_\tau\le e\) for all factors. One more application of the same
expansion gives
\[
 v^{m_*}L_2\subset f L_1+p^\beta L_2 .
\]
Indeed \(u^e\in I_\tau+(p^\beta)\) and the product of \(u^e\)
with \(v^{m_*-1}\) belongs to \(J_\tau+(p^\beta)\).

Write \(\mathcal L_{i,\mathrm{hi}}
=\mathcal L_i\cap u^{pe}F[[u]]L_i\).
The coefficients of degrees below \(pe\) in \(S\) are integral
because their allowed denominators \(\lfloor d/e\rfloor!\) are
units. Hence \(\mathcal L_i=L_i+\mathcal L_{i,\mathrm{hi}}\)
and the intersection with \(L_i\) is \(v^pL_i\).
The operator \(\delta\) preserves the high module and acts by \(d\)
on the graded piece of degree \(d<pe\). In the inertia
isotypic component \(c\) these degrees have the form
\(d(c,c')+je\), with \(c'\in\Sigma\) and \(d(c,c')\) the residue
of \(c-c'\) in \([0,e)\). Let \(P_1,P_2\) be the monic polynomials
of these degrees for the respective ranges
\(0\le j<m_*\) and \(m_*\le j<2m_*\).
Their Euler actions raise the corresponding vectors from degree
\(0\) to \(em_*\), and from degree \(em_*\) to \(2em_*\), modulo
the high module.

In a Lagrange denominator at a fixed root, roots of the same
character differ by a \(p\)-adic unit. Each other character
contributes at most one root with a difference divisible by \(p\),
since the whole range of \(j\) has length less than \(p\).
For such a difference \(D\), the reduced denominator of \(D/e\)
divides \(p^h-1\), where \(h\le q\) is the ratio period.
Since \(\lvert D/e\rvert < 2m_*+1<p\), the numerator has
magnitude less than \(p^{h+1}\) and \(v_p(D)\le h\).
The whole Lagrange denominator has valuation at most
\((N-1)q\). Interpolating \(p^\rho\) on the first set of roots
and zero on the second gives \(p^\rho\in(P_1,P_2)\) over
\(\mathbf Z_p\).

For \(x\) in an inertia component of \(L_2\), both
\(P_i(\delta)v^{m_*}x\) belong to
\[
 v^{m_*}f L_1+p^\beta L_2+\mathcal L_{2,\mathrm{hi}}.
\]
For \(P_1\) this follows from the preceding lift modulo \(p^\beta\)
and the first degree interval on its source. For \(P_2\) the
result is in \(v^{2m_*}L_2+\mathcal L_{2,\mathrm{hi}}\), and the
same lift applies again. The displayed sum is stable under
\(\delta\). The Bézout identity puts \(p^\rho v^{m_*}x\) in
it. The high term lies in \(v^pL_2\), and the term in
\(p^\beta L_2\) is divisible by \(v^{m_*}\) in that module by
coefficient comparison. Cancel \(v^{m_*}\) and use the lift at
\(v^{p-m_*}L_2\). This yields \(p^\rho L_2\subset f L_1+p^\beta L_2\).
Nakayama gives \(p^\rho L_2\subset f L_1\). Faithful flatness of
Frobenius pullback proves \(p^\rho M_2\subset f M_1\).
Inertia and tame projections are integral since \(ae\) is a unit.

\paragraph{Principal parts of the Euler connection.}
At all roots of \(E=u^e+p\) and all unramified embeddings,
use the rational \(E\)-adic completions
\(M_{\rm an}\) and \(L_{\rm an}\). Put
\[
\begin{aligned}
 Y&=(E^{-\eta}M)^\Delta, &Y'&=vY,\\
 Z&=(E^{-\eta}M/M)^\Delta, &J&=(E^{-\eta}M_{\rm an}/M_{\rm an})^\Delta .
\end{aligned}
\]
Brackets denote principal parts in \(J\). Division by the distinguished
monic \(E^\eta\) identifies \(A/E^\eta\) with the \(O\)-module of
polynomials in \(u\) of degree \(<e\eta\). Rational interpolation at its
roots identifies the corresponding rational jets with
\((A/E^\eta)\otimes_O F\). In particular a vector of \(M[1/E]\)
regular in \(M_{\rm an}\) belongs to \(M\). Since \(|\Delta|=ae\) is a
unit, averaging shows that \([Y]=Z\), \(Z\) is finite free, and
\(J=Z[1/p]\). The module \(Y'=vE^{-\eta}M^\Delta\) is \(p\)-adically
complete.

The endomorphism \(D[y]=[E\delta y]\) of \(J\) preserves \(Z\).
Indeed the connection preserves \(M_{\rm an}\) after multiplication
by \(E\), and for \(j<p\) every member of \(\mathcal L\) has an
integral representative in \(L\) modulo \(E^jL_{\rm an}\).
For the latter assertion expand each divided power \(v^n/n!\) in
\(E\). Its coefficient at \(E^k\) for \(k<j,\ k\le n\) is
\((-p)^{n-k}/(k!(n-k)!)\in O\). Apply this calculation to the
convergent divided-power expansions in an \(L\)-basis.
For \(y\in E^{-\eta}M\), put \(h=H+\eta\). Then \(E^h y\in L\) and
\[
 E^{2H}E\delta y
 =E^{H-\eta}\bigl(E\delta(E^hy)-h(\delta E)E^hy\bigr)
 \in\mathcal L .
\]
Choose \(\ell\in L\) representing this last vector modulo
\(E^{\,2H+\eta}L_{\rm an}\), which is possible since \(2H+\eta<p\).
Thus \(E\delta y-E^{-2H}\ell\in E^\eta L_{\rm an}\subset M_{\rm an}\).
Moreover \(E^\eta E^{-2H}\ell\in M[1/E]\cap M_{\rm an}=M\), since
\(E\delta y\in E^{-\eta}M_{\rm an}\). This gives the required
integral principal part.

Let \(U\subset[-\eta,H]\) be the common set of jumps and put
\[
 B=\{i+h:i\in U,\ 1\le h\le\eta\},\qquad
 d=|B\setminus\{0\}|\le (N+1)\eta .
\]
At a root use \(t=E\), so \(\delta t=e(t-p)\).
The elementary divisors of \(M_{\rm an}\) relative to \(L_{\rm an}\)
are \(t^{-i}\) for the labeled jumps \(i\). The filtration on
\(t^{-\eta}M_{\rm an}/M_{\rm an}\) induced by \(t^sL_{\rm an}\)
therefore has a nonzero graded piece only for \(s=-i-h\) with
\(1\le h\le\eta\). For \(\ell\in L_{\rm an}\),
\[
 (t\delta+sep)(t^s\ell)=t^{s+1}(\delta\ell+se\ell).
\]
Hence the product of \(D+sep\) over the distinct occupied degrees \(s\)
annihilates the filtered space. It has simple roots, so \(D\) is
semisimple on this space and on \(J\), with spectrum in \(ep B\).
In particular \(D(J)\cap V=D(V)\) for every \(D\)-stable
\(F\)-subspace \(V\subset J\).

Let \(W=Z\cap D(J)\), \(b=(N+2)\eta\), and write
\[
 P(T)=\prod_{\beta\in B\setminus\{0\}}(T-ep\beta)
     =P(0)+TQ(T).
\]
The factors use integers \(0<|\beta|<p\), hence \(v_p(P(0))=d\).
For \(w\in W\), the vector \(-Q(D)w\in Z\) maps under \(D\) to
\(P(0)w\), because \(P\) annihilates \(D(J)\).
Also \(p^\eta Z\subset[Y']\) by the identity
\[
 v\sum_{j=0}^{\eta-1}p^{\eta-1-j}E^j=E^\eta-p^\eta.
\]
Dividing \(P(0)\) by its unit factor gives \(p^bW\subset D[Y']\).

\paragraph{The Frobenius series.}
For \(y=y'+\Phi m\), \(y'\in Y'\), \(m\in M^\Delta\), write
\[
 \zeta(y)=-\sum_{n\ge1}(p\Phi)^n\delta y,\qquad
 \operatorname{Mon}(y)=[E(\delta y-\zeta(y))],\qquad
 c_1=(q+1)\eta .
\]
In a horizontal frame \(\delta\) is the Euler operator \(u\partial_u\),
so the formal series converges in positive \(u\)-degree. We shall use
\[
 p^\eta\zeta(y')\in\mathcal L,\qquad
 [E\zeta(y')]\in p^{p+1-2\eta}Z,\qquad
 p^{c_1}\zeta(\Phi m)\in\mathcal L .
\]
Since \(\varphi(E)/p\in S^\times\), the inclusion \(E^\eta L\subset M\)
gives \(p^\eta\Phi\mathcal L\subset\mathcal L\).
For \(y'=vE^{-\eta}x\), \(x\in M^\Delta\), one has
\(\Phi y'\in p^{-\eta}v^p\mathcal L\). Using
\(\delta\mathcal L\subset\mathcal L\) and \(\delta\Phi=p\Phi\delta\)
gives for \(n\ge1\)
\[
 (p\Phi)^n\delta y'=\delta\Phi^n y'
       \in p^{n-1-n\eta}v^{p^n}\mathcal L .
\]
For \(n\ge2\) the monomial contributes at least
\(v_p((p^n)!)\ge p^{n-1}\ge (n-1)p\), which gives the first
membership and \(p\)-adic convergence. Modulo \(E^\eta\) the expansion
of \(v^{p^n}=(E-p)^{p^n}\) is divisible by \(p^{p^n-\eta+1}\).
Represent the remaining \(\mathcal L\)-factor integrally modulo
\(E^\eta L_{\rm an}\). The discarded terms disappear in the principal
part after multiplication by \(E\), since \(E^\eta L_{\rm an}\subset
M_{\rm an}\). Thus \([E\delta\Phi^n y']\) is divisible in \(Z\) by
\(p^{p^n+n-(n+1)\eta}\). The minimum occurs at \(n=1\) and the
exponents tend to infinity.

For the third membership take \(w=\delta\Phi m\in\mathcal L\).
It is invariant, and has zero constant coefficient in the formal
horizontal frame. If \(w\ne0\), let \(s=\min(e,\operatorname{ord}_u w)\)
in the rational formal module at zero, taking the minimum over the
components. If \(s<e\), a nonzero leading coefficient has fiber inertia
character \(-s\bmod e\) when inertia acts on \(u\) by its tautological
character. Its period \(h\le q\) gives \(e\mid s(p^h-1)\). Thus
\(sp^q\ge e\) in either case. In a Frobenius basis of \(L\) every
coefficient \(f\) of \(w\) belongs to \(S\cap u^sF[[u]]\).
For \(n\ge1\), \(\varphi^n(f)/u^{sp^n}\in S\). Indeed a term of
degree \(j\ge s\) moves to degree \((j-s)p^n\). For \(j<ep\) its
original factorial \(\lfloor j/e\rfloor!\) is a unit, while for
\(j\ge ep\) the new degree is at least \(j\). The new factorial
therefore absorbs the denominator and preserves convergence of the
divided-power coefficients. It follows that
\[
 (p\Phi)^nw\in p^{-n(\eta-1)}u^{sp^n}\mathcal L .
\]
For \(1\le n\le q+1\) multiplication by \(p^{c_1}\) suffices.
For \(n=q+1+t\), \(t\ge1\), \(sp^n\ge ep^{t+1}\), so the monomial
contributes at least \(p^{p^t}\). The net exponent after multiplying
by \(p^{c_1}\) is at least \(q+1+t+p^t-t\eta\), which is positive
and tends to infinity since \(p^t\ge tp\).

\paragraph{Correction in an exact triple.}
For these \(y\), \(\omega=\operatorname{Mon}(y)\) belongs to
\(D(J)\) and \(p^{c_1}\omega\in Z\). The integral assertion follows
from \(y\in Y\), \(DZ\subset Z\), and the existence of integral
representatives for the coefficients of \(p^{c_1}\zeta(y)\) modulo
\(E^\eta L_{\rm an}\). For the rational assertion solve
\(\delta s=\zeta(y)\bmod t^\eta L_{\rm an}\) at each root.
In an \(L_{\rm an}\)-basis, \(\delta=e(t-p)d/dt+C(t)\) with \(C(t)\)
regular. Set \(s_0=0\). At degree \(j\), obtain \(s_{j+1}\) by
division by \(-ep(j+1)\), for \(0\le j<\eta\). Rational interpolation
realizes the jets in \(L_{\rm an}\), and averaging gives an invariant
solution. Now \(s\in E^{-\eta}M_{\rm an}\) and
\(E(\delta s-\zeta(y))\in M_{\rm an}\), so \(D[y-s]=\omega\).

Set \(k=p-14H>b\). On \(Y'\) the difference
\(\operatorname{Mon}(y')-D[y']\) lies in \(p^kW\), by the series
estimate and \(p\)-saturation of \(W\) in \(Z\).
Since \(p^bW\subset D[Y']\), for a target \(p^bw\) choose \(y'\) with
\(D[y']=p^bw\). Its error is in \(p^kW\).
If an error belongs to \(p^{b+j(k-b)}W\), subtract a multiple
\(p^{j(k-b)}z\) with \(z\in Y'\) whose leading term corrects it.
The new error belongs to \(p^{b+(j+1)(k-b)}W\). The corrections
converge in \(Y'\) and the errors tend to zero in \(Z\), giving
\(p^bW\subset\operatorname{Mon}(Y')\).

Finally let \(0\to M_0\xrightarrow{i}M_1\xrightarrow{g}M_2\) be
the given exact triple with \(p^\rho M_2\subset gM_1\).
The split rational jet sequence makes \(i:J_0\to J_1\) injective. For
\(w\in Z_1\cap\ker g\) pick \(y\in Y_1\) representing \(w\).
Then \(gy\in M_2[1/E]\cap M_{2,\rm an}=M_2\).
Lift \(p^\rho gy\) to an invariant \(x\in M_1\) by averaging.
Write \(E^\eta(p^\rho y-x)=im_0\). It follows that
\(p^\rho w=i[E^{-\eta}m_0]\in iZ_0\).

Given \(y_2\in Y'_2,\ m_2\in M_2^\Delta\) with
\(\operatorname{Mon}(y_2+\Phi m_2)=0\), the two terms after
multiplication by \(p^\rho\) lift to \(y_1\in Y'_1\) and
\(\Phi m_1,\ m_1\in M_1^\Delta\). The error
\(\omega=\operatorname{Mon}(y_1+\Phi m_1)\) belongs to \(D_1(J_1)\),
satisfies \(g\omega=0\), and \(p^{c_1}\omega\in Z_1\). Use the
preceding paragraph to write \(p^{\rho+c_1}\omega=iw_0\) with
\(w_0\in Z_0\). Semisimplicity gives
\(D_1(J_1)\cap iJ_0=iD_0(J_0)\), hence \(w_0\in D_0(J_0)\).
Choose \(y_0\in Y'_0\) with \(\operatorname{Mon}(y_0)=p^bw_0\).
Then \(p^{\rho+c_1+b}(y_1+\Phi m_1)-iy_0\) has zero monodromy
and maps to \(p^{2\rho+c_1+(N+2)\eta}(y_2+\Phi m_2)\).

\paragraph{The target finite class.}
For \(c\in H^1_f(\mathbf Q_p,T)\) the corresponding integral
extension of the unit by \(T\) is crystalline over \(K'\), with
its jumps and tame types in the same sets. Use the integral
Kisin map to the unit to lift \(p^\rho\) to an invariant vector
\(z\). Then \(y=\Phi z-z\) belongs to \(Y\).
The extension with Frobenius vector \(y\) is the pullback by
\(p^\rho\) of the original étale extension, hence represents
\(p^\rho c\). The Frobenius--connection equation
gives \(\delta z=\zeta(y)-\delta y\) in positive \(u\)-degree.
The series represents \(\delta(\Phi z)\) in the analytic
Frobenius span, and this vector lies in the rational kernel span.
Since \(E\delta z\) belongs to the analytic extension lattice
and maps to zero in the unit, \(\operatorname{Mon}(y)=0\)
by exactness at the roots. The correction from \(y\) to a vector
of the required form uses \(m=E^\eta y\). The cohomologous
Frobenius representative of \(p^{\rho+\eta}c\) is
\[
 p^\eta y+(\Phi-1)m=y'+\Phi m,\qquad
 y'=(p^\eta-E^\eta)y\in Y',\quad m\in M^\Delta.
\]
Its monodromy still vanishes because modifying the integral
section by \(m\) changes the error by the class of \(E\delta m\).

\paragraph{Realization of the corrected lift.}
The corrected vector \(y=y'+\Phi m\) has zero monodromy.
Multiplying first by \(p^{c_1}\), \(c_1=(q+1)\eta\), puts
\(\zeta(y)\) in the integral Breuil lattice. With this scaled vector
form \(M_y=M\oplus Az\) with \(\Phi_y z=z+y\) and \(z\) fixed under
\(\Delta\). Its Frobenius span is \(L_y=L\oplus A(z+y)\), with
\[
 E^\eta L_y\subset M_y,\qquad E^{H+\eta}M_y\subset L_y.
\]
For the second inclusion use \(E^{H+\eta}y\in E^HM\subset L\).
The common effective Tate twist of this extension has
Frobenius span \(L_{\rm tw}=E^\eta L_y\) in the twisted basis.
It lies in its original lattice \(M_{\rm tw}\) and has height at
most \(r_{\rm tw}=H+2\eta\le p-2\).

Define \(\delta_yz=\zeta(y)-\delta y\). The series equation for
\(\zeta\) gives \(\delta_y\Phi_y=p\Phi_y\delta_y\).
Since \(\delta_y(\Phi_yz)=\zeta(y)\), the enlarged Frobenius span
over \(S\) is stable. The equality \(\operatorname{Mon}(y)=0\)
gives \(E\delta_yz\in M_R\), so \(E\delta_y\) also preserves
\((M_y)_R\). The Tate factor preserves both conditions.

For the effective module of height \(r_{\rm tw}\le p-2\),
the Kisin base change \(S\otimes_{\varphi,A}M_{\rm tw}\)
gives the filtered Frobenius lattice
\(\mathcal L_{\rm tw}=S L_{\rm tw}\) via linearized Frobenius
\cite[\S3.3 and Corollary~3.3.2]{liu-strongly-divisible}.
Its filtration step, given by \(\mathrm{Fil}^{r_{\rm tw}}S\)
on the original span, is tested by the rational jets of
degree less than \(r_{\rm tw}\) at the roots of \(E\).
It is \(\mathcal L_{\rm tw}\cap E^{r_{\rm tw}}(M_{\rm tw})_R\),
with \(p\)-torsion-free quotient. At this step the base change
gives \(\varphi_{r_{\rm tw}}=p^{-r_{\rm tw}}\Phi_{\rm tw}\)
with generating image, also modulo \(p^n\).
Put \(N_{\rm Br}=-\delta_{y,\rm tw}\).
The Leibniz rule and preservation of \((M_{\rm tw})_R\) by
\(E\delta_{y,\rm tw}\) give
\(EN_{\rm Br}(\mathrm{Fil}^{r_{\rm tw}})\subset
\mathrm{Fil}^{r_{\rm tw}}\). Compatibility of \(\Phi_{\rm tw}\)
and the connection gives
\[
 \varphi_{r_{\rm tw}}(EN_{\rm Br}x)
  =(\varphi(E)/p)\,N_{\rm Br}\varphi_{r_{\rm tw}}(x)
\]
on that filtration.
Thus the corrected data give a strongly divisible lattice of
height \(r_{\rm tw}\le p-2\). Realize the underlying
\(\mathbf Z_p\)-lattice by the contravariant functor and
dualize \cite[Proposition~2.3.4 and Theorem~2.3.5]{liu-strongly-divisible}.
The result is semistable over \(K'\) with coefficient action. Its monodromy
on the filtered isocrystal is obtained by evaluating the connection
at \(u=0\). It vanishes there in the Frobenius frame,
including the coefficient \(\zeta(y)(0)=0\) on the added vector.
Thus the lattice is crystalline, and we undo the common twist.

On \(G_{K'_\infty}\) the dualized Breuil realization agrees with
the covariant \'etale realization of \(M_y\)
\cite[Lemma~3.3.4 and \S3.5]{liu-strongly-divisible}.
The integral \'etale realization is exact on the Frobenius
extension after base change to \(W(C_p^\flat)\)
\cite[\S2.2 and Lemma~2.7]{cgm-integral}.
It recovers the prescribed kernel \(T\) and unit quotient.
The maps extend over \(K'\) by full faithfulness of restriction
on crystalline lattices \cite[Corollary~7.10]{bhatt-scholze-prismatic}.
For tame descent, use \(\varpi_{n+1}^p=\varpi_n\) with
\(\varpi_0=\varpi\). Each \(\gamma\in\Delta\) acts on the Kummer
tower by
\(\varpi_n\mapsto(\gamma(\varpi)/\varpi)^{p^{-n}}\varpi_n\),
using the unique \(p^n\)-th root in \(\mu_e\).
The preimage of these actions in \(G_{\mathbf Q_p}\) normalizes
\(G_{K'_\infty}\), maps onto \(\Delta\), and intersects \(G_{K'}\)
in \(G_{K'_\infty}\).
The semilinear action on \(M_y\) intertwines the corresponding
actions on the étale restriction. By full faithfulness the
intertwiners also intertwine the crystalline \(G_{K'}\)-lattice.
The two actions give an integral \(G_{\mathbf Q_p}\)-action on the
exact sequence. Its class is finite by injectivity of restriction
on rational \(B_{\rm cris}\)-cohomology.
Comparisons of finite extension classes can be checked on
\(G_{K'_\infty}\) by full faithfulness over \(K'\), followed by
restriction and corestriction of the \(p\)-adic unit degree \(ae\).

The costs of choosing the target representative, correcting
monodromy and realizing the lift are \(\rho+\eta\),
\(2\rho+c_1+(N+2)\eta\) and \(c_1\), respectively. Their sum is
\[
 3\rho+2c_1+(N+3)\eta\le 7\bigl(Nq+\eta(N+q)\bigr).
\]

\paragraph{Application at the two type primes.}
\teamanchor{proof.weighted-fit-tame-cup}%
Let \(\ell=g_i\), and fix a place \(v\mid\ell\). Then
\(E_v=\mathbf Q_\ell\) and both the complex embedding and CM sign
are fixed at this place.

The catalogue's Weil inertia factors through the prime-to-\(\ell\)
cyclic quotient of order \(L_{\rm tame}\) specified above.
Apply its common monic annihilator of degree at most \(N=(r+t)r\)
at a generator of this quotient. The roots among the
\(L_{\rm tame}\)-th roots of unity determine the possible
tame characters. Adding the trivial character gives a
Frobenius-stable set of cardinality at most \(N_*=N+1\).
The inverse set serves the Tate duals because the Tate twist
has trivial Weil inertia.

All members of \(\mathcal Q\) have jumps among the row jumps and
the scalar Tate jumps \(0,\ldots,t'-1\), \(t'\le t\). At the
fixed place there are at most \(r+t\) allowed integers.
The \hyperlink{proof.weighted-fit-crystalline-windows}{jump
comparison} puts the large jumps on a common side. Choose the
original orientation if they are positive and the Tate-dual
orientation if they are negative, using either orientation when
there are no large jumps. In the chosen orientation all jumps lie
in \([-\eta_*,H_*]\), where
\(\eta_*=\eta+1\) and \(H_*=\widetilde B+W+1\). Reflection
\(u\mapsto-u-1\) is included in those endpoints. Adjoining the
trivial jump still gives at most \(r+t+1\le N_*+1\) integers.
The prime threshold of the tame lifting lemma holds:
\(1\le\eta_*<H_*\) and
\[
   40(H_*N_*^2+N_*^3)<\ell .
\]
Indeed \(H_*=O(b)\), \(N_*=O(r^2)\) and
\(\ell\ge b^{10}\). The
\hyperlink{proof.tame-type-lifting}{tame lifting lemma} gives the uniform exponent
\[
             k=7\bigl(N_*q+\eta_*(N_*+q)\bigr),
             \qquad q\le N_*^2.
\]
In particular \(k=O(r^{20})\).

The chosen graph projection and its kernel have the stated
common types and jumps, as do the lattices in any finite
extension of the target by the unit. Apply the lifting estimate
to that projection and then use the
\hyperlink{proof.shared-crystalline-graph-cup}{graph cup calculation}.
For every pairing in the definition of \(\mathcal H(L^\dagger)\)
this gives \(\ell^k Z_f^1(K,L^\dagger)\subset\mathcal H(L^\dagger)\).
For \(R=\operatorname{rank}_O L\), the normalized defect is at most
\(2Rk\) at this degree-one place by
\eqref{eq:weighted-fit-finite-cocycle-rank}. The allowance pays this since
\[
 2k\ \le\ \frac{\mathrm{loss}_{\mathrm{crys}}(\ell)}{t},
 \qquad
 \mathrm{loss}_{\mathrm{crys}}(\ell)
       \ \ge\ 10^6\,\frac m\kappa\,b_1 ,
\]
using \(v_\ell(g_0g_1)=1\), \(2kt=O(r^{21})\),
\(m/\kappa\ge1/r\) and \(b_1\ge b=\exp(x^\varepsilon)\gg r^{22}\).

\subsubsection{Integral lifting on an unramified signed cluster}
Let \(\ell\ge11\) be prime and \(K_\ell/\mathbf Q_\ell\) be unramified
of degree \(n_\ell\). Take a finite coefficient field \(E_\ell'\) splitting
\(K_\ell\), with valuation ring \(O\) and valuation normalized by
\(v(\ell)=1\). Label its embeddings of \(K_\ell\) by
\(i\in\mathbf Z/n_\ell\) with \(\tau_{i+1}\circ\sigma_{K_\ell}=\tau_i\),
where \(\sigma_{K_\ell}\) lifts residue Frobenius. Let
\(F_\ell:T_1\twoheadrightarrow T_2\) be an equivariant surjection of
finite free stable \(O\)-lattices in crystalline representations.
A labelled jump \(a\)
means \(\operatorname{gr}^{a}D_{\rm dR}(T_1[1/\ell])_{\tau_i}\ne0\)
in the decreasing filtration.

For any sufficiently large absolute \(C\), take nonnegative integers
\(b_*,w_*,S_*,\eta_*\), and \(1\le j_*\le n_\ell-1\). At each label
choose an integer \(s_i\ge0\) and a sign, independently of the other
labels. Its jumps lie in \([-\eta_*,\eta_*]\) together with either
\([s_i,s_i+S_*]\) or \([-s_i-S_*,-s_i]\), according to that sign.
The multiplicities are arbitrary. Set \(g_*=w_*+S_*+\eta_*\) and
\(I=\{i:b_*\le s_i\le b_*+\eta_*\}\). Require \(s_i\le w_*\)
outside \(I\) and \(b_*\ge C(j_*+1)(g_*+1)\). For each \(t_0\in I\),
either \(t_0-1,\ldots,t_0-j_*\) are outside \(I\), or there is
\(1\le d_*'\le j_*\) with \(t_0-d_*'\in I\) and
\(t_0-a\notin I\) for \(1\le a\le d_*'+j_*\), \(a\ne d_*'\).
All indices are cyclic. Filtered strictness puts the target jumps
in the same windows.

Put \(H_{\rm loc}=b_*+\eta_*+S_*\) when \(I\ne\varnothing\)
and \(H_{\rm loc}=g_*\) otherwise. Both choices bound every
prescribed endpoint \(s_i+S_*\).
Use the integral \(H^1_f(K_\ell,T)\), the full inverse image of
the rational Bloch--Kato finite subgroup in \(H^1(K_\ell,T)\).
The cokernel \(D_{F_\ell}\) of the induced map is killed by
\(\ell^e\), where the nonnegative integer \(e\) is bounded
by an absolute constant times
\[
  \frac{H_{\rm loc}}{(\ell-1)^{j_*+1}}
      +(g_*+1)(j_*+1)+\log_\ell\max(1,H_{\rm loc}).
\]
\teamanchor{proof.crystalline-cluster-lifting}
\paragraph{The cut exponent.}
In the proof write \(p=\ell\), \(G_0=g_*\),
\(g=\max(1,G_0)\), \(h=\max(1,H_{\rm loc})\), and \(j=j_*\).
Choose the minimal bounds \([-M_i,h_i]\) enclosing
the jumps and zero. Their widths are at most \(2h\)
and at most \(2G_0\) at thin labels, while a single
signed outer window gives width at most \(h+g\).
Group successive large labels whose cyclic distance is at most
\(j\). The predecessor condition makes each group have at most
two large labels and leaves at least \(j\) thin labels between
groups. Cut at the last label of each group. If the next group's
first label lies more than \(2j+1\) steps away, insert cuts at
successive distances \(j\). Thus all arcs have length from
\(j\) to \(a_*\le3j+1\) and start with \(j\) thin labels.
Divide an all-thin cycle into lengths from \(j\) to \(2j\).

Write \(\mu_{\rm cyc}=[\varepsilon]-1\) for the full cyclotomic
parameter and \(A_K^+=\mathcal O_{K_\ell}[[\mu_{\rm cyc}]]\).
Over the unramified field \(K_\ell\), the Wach lattice of
an effective crystalline lattice \(T\) is free over \(A_K^+\),
has trivial cyclotomic action modulo \(\mu_{\rm cyc}\), and
satisfies \(N(T)=N(T[1/p])\cap D(T)\), with \(D(T)\) its
integral \'etale module
\cite[Proposition~II.1.1 and Lemma~II.1.3]{berger-wach}.
Effective here means decreasing-filtration jumps \(\ge0\),
the negatives of Berger's Hodge--Tate weights. A common Tate
shift gives the signed construction and the rational tensor
and kernel comparisons \cite[Proposition~III.4.2]{berger-wach}.
For a stable saturated sublattice \(U\subset T\), intersecting
the rational Wach kernel with the integral \'etale kernel gives
\(N(U)=N(T)\cap D(U)\).

The \(O\)-action passes to \(N(T)\). Its reduction modulo
\(\mu_{\rm cyc}\) is \(\mathbf Z_p\)-torsion-free, so each
labelled factor there is free over \(O\). Lifting a basis and
using \(\mu_{\rm cyc}\)-adic completeness and injectivity of
multiplication by \(\mu_{\rm cyc}\) makes each factor
free over \(O[[\mu_{\rm cyc}]]\). For a crystalline \(O\)-line
a generator of each Wach factor generates its integral \'etale
line. Cancel these generators in the intersection formula to
pass from the rational tensor comparison to compatibility
with this line on integral lattices.

In the full parameter the factor at cut \(i\)
is the factor of \(e_{i+1}\), with \(e_i\) the idempotent of
\(\tau_i\). Thus Frobenius maps the factor at cut \(i-1\)
to that at \(i\), and specialization by \(\varphi^{-s-1}\)
at cyclotomic level \(s\) on the latter reads
\(\tau_{i-s}\). Write \(P_i^{\rm tar}\) for the target factor
and \(P_i^{\rm im}\) for the image of the source. Let \(s_i'\)
be the least exponent of \(\mu_{\rm cyc}\) killing their quotient.
For labelled bounds \([-M_i,h_i]\) put \(H_0=\max_i(M_i+h_i)\).
Use the \hyperlink{proof.weighted-fit-crystalline-fl-width}{labelled
Lubin--Tate twist} with jump \(M_i\) in factor \(i\). It moves
the interval to \([0,M_i+h_i]\). The Wach factors of the twist
are invertible, so tensoring preserves the cokernel exponent.

\begin{lemma}[Integral scalar retraction]\label{lem:weighted-period-scalar-retraction}
\teamanchor{proof.weighted-period-scalar-retraction}%
Let \(S=W(k)[[u]]\to A\) be a unital map, with \(k\) a perfect
field. Write \(I=(p,u)A\) and \(I_S=(p,u)S\). Suppose \(A\)
is complete and separated for \(I\), that \(p\) is a
nonzero divisor in \(A\), that \(u\) is a nonzero divisor in
\(A/p\), and that \(k\to A/I\) identifies \(k\) with a subfield.
Then \(S\to A\) admits an \(S\)-linear retraction \(A\to S\).
\end{lemma}

\begin{proof}
The regular sequence \(p,u\) is quasi-regular
\cite[0, Proposition~15.1.9]{ega-regular-sequence}. Thus
\(\operatorname{gr}_I A=(A/I)[P,U]\), with \(P,U\) the
initial forms of \(p,u\). Likewise \(\operatorname{gr}_{I_S}S=k[P,U]\).
Lift a \(k\)-basis of \(A/I\) to elements \(b_\alpha\in A\),
including \(1\) as the lift of the basis element \(1\).
The map \(\bigoplus_\alpha S\to A\) sending the basis vectors
to the \(b_\alpha\) is an isomorphism on associated gradeds.
By induction it is an isomorphism modulo every power of \(I_S\),
where \(I_S^n A=I^n\). Passing to the inverse limit gives an
isomorphism from the completed direct sum to \(A\). Projection
to the copy of \(S\) indexed by \(1\) is the required retraction.
\end{proof}

For the Wach application take
\(S=A_K^+=\mathcal O_{K_\ell}[[\mu_{\rm cyc}]]\) and
\(A=A_{\inf}(\mathcal O_{C_p})=W(\mathcal O_{C_p^\flat})\).
For the perfect prism \((A,(\xi))\) of \(\mathcal O_{C_p}\),
the ring \(A\) is \(p\)-torsion-free and \((p,\xi)\)-adically
complete and separated, where \((\xi)=\ker\theta\)
\cite[Lemma~3.8 and Theorem~3.10]{bhatt-scholze-prisms}.
In the rank-one valuation ring \(A/p\), the reduction of \(\xi\)
generates the ideal of elements whose sharp lies in \(p\mathcal O_{C_p}\).
It has positive finite valuation, as does the reduction of
\(u=\mu_{\rm cyc}\). Thus each of \(\bar u,\bar\xi\) has a
power divisible by the other. Lifting these divisibilities gives
cofinal powers of \((p,u)\) and \((p,\xi)\). The element \(\bar u\)
is a nonzero divisor, and the residue field of
\(\mathcal O_{K_\ell}=W(\mathbf F_{p^{n_\ell}})\) embeds in
\(A/(p,u)\). The same verification applies to the Kummer
parameter below, whose reduction also has positive finite valuation.

For lattices with jumps in \([0,H_0]\), Berger's integral
comparison places the Wach lattice after Witt base change
between the representation lattice and its multiple by
\(\mu_{\rm cyc}^{H_0}\) \cite[Theorem~III.3.1]{berger-wach}.
Apply this to the effective twists of the source and target.
An integral representation-lattice lift of a target vector,
scaled by \(\mu_{\rm cyc}^{H_0}\), lies in the source Wach
lattice after Witt base change. Apply
Lemma~\ref{lem:weighted-period-scalar-retraction} to its
coefficients in a free frame to descend the lift to \(A_K^+\).
With \(O\)-coefficients use the retraction tensored with
\(O\), which is linear over \(A_K^+\otimes_{\mathbf Z_p}O\)
and commutes with the original lattice map. Thus \(s_i'\le H_0\).
For the map from a crystalline extension of \(T_2\) to the
trivial quotient, use the target jumps together with zero and
the same widths.

If \(c\mu_{\rm cyc}^{k+1}P_i^{\rm tar}\subset P_i^{\rm im}\)
for \(c\in O\), apply \(\gamma-1\) to a source lift and
divide by \(\mu_{\rm cyc}\), using the Wach congruence on
the source. The resulting image has leading term
\(c(\chi(\gamma)^{k+1}-1)\mu_{\rm cyc}^kP_i^{\rm tar}
\subset P_i^{\rm im}\),
after subtracting the correction in degree \(k+1\). Choose
\(\chi(\gamma)\) generating \(\mathbf Z_\ell^\times\). Descending
from \(s_i'\) to power \(a\le s_i'\) costs at most
\[
 \sum_{\substack{a<k\le s_i'\\\ell-1\mid k}}(1+v_\ell(k))
 \le(s_i'-a)\frac{\ell}{(\ell-1)^2}+c_H,
 \qquad c_H=\lceil1+\log_\ell(H_0+1)\rceil .
\]
For the inequality count multiples of \((\ell-1)\ell^j\)
in that interval, allowing one endpoint error at each power.

Let \(q_{\rm cyc}=\varphi(\mu_{\rm cyc})/\mu_{\rm cyc}\) and
\(u_i' =\lceil s_i'/(\ell-1)\rceil\). Since
\(q_{\rm cyc}=\mu_{\rm cyc}^{\ell-1}+\ell B\) with \(B\) integral,
the binomial expansion shows
\(\mu_{\rm cyc}^{u_i'}q_{\rm cyc}^{u_i'+c_H+2}P_i^{\rm tar}
\subset P_i^{\rm im}\).
A term with exponent \(v\) on \(\mu_{\rm cyc}^{\ell-1}\) has
degree \(a=(\ell-1)v+u_i'\). If \(a<s_i'\), the bound
\((s_i'-a)\ell/(\ell-1)^2\le u_i'-v\) puts its cost within the
available \(\ell\)-exponent after paying \(c_H\). For higher degrees
use the definition of \(s_i'\). If the labelled jumps at \(i\)
are in \([-M_i,h_i]\), the two Frobenius height inclusions with
\(q_{\rm cyc}^{M_i}\) and \(q_{\rm cyc}^{h_i}\) now yield
\[
s_{i-1}'\le M_i+h_i+c_H+2+u_i'.
\]
For this descent the height inclusions follow by testing poles
at the first cyclotomic roots. Quotients by powers of their monic
polynomial are coefficient-free, so the bounds descend integrally.
The linearized Frobenius is injective and the parameter ring is
free over its Frobenius image with basis \(1,\mu_{\rm cyc},\ldots,
\mu_{\rm cyc}^{\ell-1}\). Thus membership of a Frobenius image
in the span of the previous image descends to membership before
Frobenius.

In cut notation the recurrence uses the width \(M_{c+1}+h_{c+1}\)
when descending to \(c\). Iteration around the orbit, retaining
\(H_0\) as a second upper bound, gives the minimum of \(H_0\)
and the integer part of the geometric sum with ratio \(1/(p-1)\)
of the successive widths plus \(c_H+3\). At a cut the first
\(j\) widths are at most \(2G_0\). Inserting the resulting
bound in the \(\gamma\)-descent at degree zero gives one
common exponent \(r_0\) for the two maps under consideration,
with
\[
 r_0\ll \frac{h}{(p-1)^{j+1}}+\frac gp+1+\log_p h .
\]
For the mixed-sign margin, stop the recurrence after the
first \(j\) thin widths and use \(s_{c+j}'\le H_0\le h+g\).
The \(h\)-term in the bound on \(s_c'\) is at most
\(h/(p-1)^j\). The \(\gamma\)-descent multiplies it by
\(p/(p-1)^2\), so the coefficient of \(h\) in \(r_0\) is
at most \(p/(p-1)^{j+2}\).
This descends to the tame invariant modules by averaging a
preimage over the tame group. The same exponent lifts
constant residues modulo its parameter.

\paragraph{Truncation on an arc.}
Use the tame invariant parameter
\[
 X=\frac1{p-1}\sum_{\delta\in\Delta}\delta(q_{\rm cyc})-p,
 \qquad P_s=\varphi^s(X+p),\qquad R=O[[X]] .
\]
The tame average of \(\mu_{\rm cyc}\) against the inverse
Teichm\"uller character is a parameter transforming by that
character. Its \((p-1)\)-st power generates the invariants,
and \(X\) has that initial degree modulo \(p\).
The same averaging lifts an invariant Wach basis from
modulo \(\mu_{\rm cyc}\). The first cyclotomic roots are
zeros of \(X+p\), and monic division makes \(X+p\) associated
to \(q_{\rm cyc}\) in the full parameter ring. Thus
\(\varphi^aX\) is associated to \(X\prod_{s<a}P_s^{p-1}\).
Each \(P_s\) has constant term \(p\), is congruent to
\(X^{p^s}\bmod p\), and is associated to a monic distinguished
polynomial of degree \(p^s\). Use \(\gamma\) now for a
generator of the pro-\(p\) cyclotomic group and put
\(u=\chi(\gamma)\), with \(v_p(u-1)=1\).
It preserves the divisors and \(\gamma(X)/X\equiv u^{p-1}\bmod X\).

Set
\[
 M=\left\lfloor\frac{h+2g}{p-1}\right\rfloor+1,\qquad
 \sigma=\left\lceil
    \left(3g+\frac{M}{p^{j-1}}\right)\frac{p}{(p-1)^2}+1
                 \right\rceil,\qquad
 J_j=X^M\prod_{s<j}P_s^{3g}.
\]
For \(b\le pk/(p-1)\),
\(p^\sigma\varphi^j(X)^k\in (p^b,J_j)\).
For \(b>\sigma\) put \(e=\lceil M/p^{j-1}\rceil\).
The choice of \(\sigma\) gives
\((p-1)k-3g\ge b-\sigma+e\). Retain
\(\prod_{s<j}P_s^{3g}\) in the factorization of
\(\varphi^j(X)^k\), and expand the remaining power
of \(P_{j-1}\in(p,X^{p^{j-1}})\).
Each term of its power \(b-\sigma+e\) either has
\(p\)-exponent at least \(b-\sigma\) or
\(X\)-exponent at least \(p^{j-1}e\ge M\).
This proves the congruence. Applying \(\varphi^{a-j}\)
gives the same estimate modulo \(J'_a=\varphi^{a-j}(J_j)\)
on an arc of length \(a\).

The horizontal formal frame for \(\gamma\) at the
preceding cut is specified by its constant vector at \(X=0\).
The equation in degree \(k\) divides by \(u^{(p-1)k}-1\).
Thus the \(k\)-th coefficient of the frame and of its
inverse has denominator at most \(p^{k+v_p(k!)}\).
The same denominator bound applies to the solution of
\((\gamma-1)v=q\) for \(q\in XN\) with zero constant.
Since \(k+v_p(k!)\le pk/(p-1)\), the congruence makes the
transported frames and solutions integral modulo their transported
ideals after scaling by \(p^\sigma\). For all sufficiently large \(k\),
\((p-1)k-3g\ge2k-\sigma+\lceil M/p^{j-1}\rceil\) also holds.
Using \(b=2k\) in the same congruence proof shows that the
valuations of the truncated terms tend to infinity after
division by \(p^{k+v_p(k!)}\). The quotients by those ideals are
coefficient-free by monic division, so these comparisons
are compatible with the lattice maps.

Index the levels \(s=0,\ldots,a-1\) backwards from the
arc endpoint \(c\). The rational completion at \(P_s\)
uses the transported field at label \(\tau_{c-s}\).
Its logarithmic parameter \(t_s\) is scaled by \(u\) under
\(\gamma\), and the coefficient action has order dividing
\(p^s\) after taking tame invariants. In the effective range
the regular representation lattice contains the Wach image.
In de Rham coordinates its coefficient of \(t_s^k\) belongs
to \(\operatorname{Fil}^{-k}\) of the transported constant
space. The inclusion of the constant lattice in the Wach
lattice has elementary divisors with orders given by the
jumps at each positive level, and order zero at the origin
\cite[Propositions~II.2.1, II.3.1 and~III.2.1]{berger-wach}.
After splitting coefficients the containing lattice and the
image have equal total colength, so each endpoint lattice
\(N_{i,s}\) is given by the indicated filtration. Apply this
to both lattices with the label at level \(s\) read by
\(\varphi^{-s-1}\) and untwist the filtered comparison.

At the preceding cut, Berger's inclusion of \(D_{\rm cris}\)
in the analytic Wach module and its specialization at the
origin give the crystalline frame with prescribed reduction
modulo \(X\)
\cite[Proposition~II.2.1 and Corollary~III.4.5]{berger-wach}.
For signed jumps, removing the common Tate twist changes the
crystalline-to-Wach period ratio by a power of \(t/\mu_{\rm cyc}\),
a unit at the origin. The Taylor expansion of the normalized crystalline
frame is the unique formal \(\gamma\)-fixed frame with that
constant term. Transport by \(\varphi^a\) transports the
coefficients and substitutes \(\varphi^a X\) for \(X\).
For \(s<a\) the substituted parameter has order \(p-1\) at
\(P_s\). The change of frame and its inverse are therefore
regular at each such divisor. Their values at its roots are
the transported constant terms, and their higher jets use
the whole substituted expansion.

Round the jumps to \(0\) at thin levels, to \(b_s,0\) at
up levels, and to \(0,-b_s\) at down levels. The \(b_s\)
line of the rounded filtration is the subspace
\(\operatorname{Fil}^{b_s}\) for an up level. The zero part
at a down level is \(\operatorname{Fil}^{-\eta_*}\).
Denote their saturated constant lattices by \(U_s\).
The rounded local lattice \(B_{i,s}\) differs from
\(N_{i,s}\) by multiplication by \(P_s^g\) in either
direction. Put \(\Lambda=\prod_sP_s^{H_s}\) with
\(H_s=g+g_*,g+b_s+S_*,g+\eta_*\) at thin, up, and
down levels respectively. The arc lattice \(W_i\) is
\(\Lambda^{-1}\operatorname{span}_R(\varphi^a N_{i,c-a})\).
Its constant partner has the same \(\Lambda^{-1}\)
factor on the free constant-lattice series.

The preceding truncation gives partners in both directions,
each with cost \(p^\sigma\) and the same local errors
of order at least \(\operatorname{ord}_{P_s}J'_a-H_s\).
At the first \(a-j\) levels the first term is
\((p-1)M\); at the last \(j\) thin levels it is \(3g\).
These orders are at least the lattices' required orders,
namely \(\eta_*\) at an up level, \(b_s+S_*\) at a down
level, and \(g_*\) at a thin level. Thus every partner
error belongs to \(N_{i,s}\cap B_{i,s}\).
An error on the constant side forces divisibility by
\(P_s^{H_s}\) before dividing the series by \(\Lambda\).
The partners commute with the lattice maps modulo
these same errors, since maps between horizontal frames
are constant in the initial parameter. Their constant
map \(F_0\) is precisely reduction of the Wach map
at the preceding cut modulo \(X\).

Write \(\Theta=\prod_sP_s^g\). The linearized Frobenius
matrices and inverses have denominators only at the first
divisor, with pole orders given by the labelled jumps.
Iterating gives exactly the height tests at the \(P_s\).
Weierstrass saturation shows that
\(\Theta^{-1}N_{i,c}\subset W_i\) consists of the elements
whose localizations lie in \(P_s^{-g}N_{i,s}\) for all \(s\).
On this submodule the map lifts \(p^{r_0}\) times any
target by the cut bound. Membership in \(XN_{i,c}\)
is tested by membership in \(XW_i\) and local membership
in all \(N_{i,s}\), since \(X\) is a unit at the rational
cyclotomic divisors. Finally \((\gamma-1)W_i\subset XW_i\)
by the Wach action on the previous cut and the constant
terms of the divisor multipliers.

A residue fixed modulo \(XN_{2,c}\) has localizations
in constants plus \(N_{2,s}\). Apply \(\gamma^{p^s}\) to
each nonzero degree to see that the coefficient in its
filtration quotient is zero. In degree zero average the
finite coefficient action to take a constant.
To pass from \(P_s^{-g}B_{2,s}\) back to \(B_{2,s}\),
kill the nonzero degrees in the rounded boundary windows.
For the reverse comparison use the union of the intervals
\([-w-g,-w-1]\) for actual jumps \(w\) of the source.
Each union has one central interval and at most two
translated intervals of total width \(O(g+1)\).
For an arc of length \(a\), the polynomial is the product of
\(Z^{p^a}-u^{kp^a}\) over the indicated nonzero degrees \(k\),
times \(\sum_{j_0=0}^{p^a-1} Z^{j_0}\) to make degree zero
constant. It kills the desired degrees since the
coefficient action has order dividing \(p^s<p^a\).
Its valuation at one is
\(a+\sum_k(a+1+v_p(k))\).
Counting multiples of successive powers of \(p\) in each
interval gives a common bound
\(\kappa_{\rm arc}=O((g+1)(a_*+1)+\log_p(2h))\)
for the two polynomials \(P,P'\).

\paragraph{Integral constants on the signed levels.}
Let \(L\) be one of the free constant lattices and write
\(L_R=L\otimes_O R\). In these coordinates, before division
by \(\Lambda\), the rounded condition \(\mathcal N\) is
membership at each \(s\) in
\[
 \begin{array}{ll}
 P_s^{H_s}L_R &\text{at a thin level},\\
 P_s^{H_s-b_s}(U_s)_R+P_s^{H_s}L_R &\text{at an up level},\\
 P_s^{H_s}(U_s)_R+P_s^{H_s+b_s}L_R &\text{at a down level}.
 \end{array}
\]
The condition \(\mathcal I\) allows subtraction of
\(\Lambda d_s\) with \(d_s\in L[1/p]\) at each level.
Divisibility over \(R[1/p]\) by products of the distinct
distinguished powers descends to \(R\) by monic division,
also after projecting to \(L/U_s\).

Without a down level the conditions coincide.
With one down level and no up level, write \(y=\Lambda z\).
The class of \(z\) modulo \(P_s^{b_s}\) in \(L/U_s\) is
a constant, integral because \(1\) occurs in the integral
remainder basis. Lift it to \(\lambda\in L\). Subtracting
\(\Lambda\lambda\) puts \(y\) in \(\mathcal N\).
With two down levels \(i=0,1\) put \(g_i=P_i^{b_i}\)
for their two powers, relabelling these two indices.
The quotient \(R/(g_0,g_1)\) is finite torsion over \(O\).
If it is killed minimally by \(\varpi^v\) for a uniformizer
\(\varpi\), the constant \(1\) has order \(\varpi^v\).
A largest Smith-length coordinate of \(1\) is primitive,
so its constant submodule \(O/\varpi^v\) splits.
The two integral constants in \(L/U_i\) therefore agree
modulo \(U_0+U_1+\varpi^v L\). Take lifts
\(\lambda,\lambda+\varpi^v\lambda'\) in \(L\), respectively
for the second and first constants. A scalar series \(B\)
congruent to zero modulo \(g_1\) and \(\varpi^v\bmod g_0\)
exists by the definition of \(v\).
Subtracting \(\Lambda(\lambda+B\lambda')\) suffices.
The coefficients of this scalar series are integral, so
only the two ordinary vectors have to be lifted.

For an up level \(u\) and a down level \(d\), put
\(g_u=P_u^{b_u}\), \(g_d=P_d^{b_d}\), and write
\(y=(\Lambda/g_u)z\). Then \(z\in(U_u)_R+g_uL_R\),
and \(q_dz\equiv g_ud_0\bmod g_d\) over the fraction
field, where \(q_d:L\to L/U_d\).
Write the remainder of \(g_u\) modulo \(g_d\) as
\(\varpi^v\alpha\) with \(\alpha\) primitive. Applying
an integral functional taking \(\alpha\) to one shows
that the remainder of \(q_dz\) is \(\alpha v_0\) with
\(v_0\in q_d(U_u)+\varpi^v(L/U_d)\).
Consequently one can remove
\(\Lambda\lambda+(\Lambda/g_u)\alpha\lambda'\),
where \(\lambda\in L\) and \(\lambda'\in U_u\).
If \(u<d\), then \(b_u<pb_d\) gives
\(\deg(P_u^{b_u})<\deg(P_d^{b_d})\).
The monic remainder is primitive and one can take
\(\lambda'=0\). The order \(d<u\) can require that
filtered constant.

Put \(A_0=2\sigma+r_0+2ga_*\). For \(d<u\) we
need \(2b_d\le pb_u\) and \(2A_0<b_u\).
To lift the filtered constant, let \(v_2\in U_{2,u}\)
and take \(y_2=(\Lambda/g_u)g_d v_2\) in
\(\mathcal N_2\). Its arc partner belongs to
\(\Theta^{-1}N_{2,c}\) by the level tests. Lift
\(p^{r_0}\) times that partner and return to the
constant model. The two partner factors are
\(p^{2\sigma}\). Their local errors force divisibility
by \(\Lambda\) on the constant side. Thus there is
\(y_1\) with \(\Theta^2y_1\in\mathcal N_1\) and
\(F_0y_1\equiv p^{2\sigma+r_0}y_2\bmod\Lambda\).
Divide \(\Theta^2y_1\) by \(\Lambda/g_u\) and reduce
modulo \(g_u\). The residue belongs to the source up
filtration and maps to \(D v_2\), with
\(D=p^{2\sigma+r_0}\Theta^2g_d\bmod g_u\).

For its scalar content use Gauss valuation assigning
\(X\) the value \(\theta/p^u\) for \(0<\theta<1\).
The values of \(P_u\) and \(P_d\) are \(\theta\)
and \(\theta p^{d-u}\), by the leading terms of their
distinguished polynomials. Every \(P_s\) has value at
most one. With \(A'=2\sigma+r_0+2ga\),
choose \(A'/(b_u-b_d/p)<\theta<1\). This gives
\[
 v_\theta(p^{2\sigma+r_0}\Theta^2 g_d)
 \le A'+\theta b_d/p <\theta b_u=v_\theta(g_u).
\]
If the remainder has content \(\varpi^v\), the
Gauss inequality for an expression in the ideal
\((\varpi^v,g_u)\) gives
\(v/v_\varpi(p)\le A'+\theta b_d/p\).
Letting \(\theta\) decrease to the lower endpoint
bounds the content by \(2A_0\) in normalized units.
A linear functional on the integral remainder module
taking its primitive part to one now gives
\(p^{2A_0}U_{2,u}\subset F_0(U_{1,u})\).

Together the cases show that for any \(y_2\in\mathcal I_2\)
there is \(y_1\in\mathcal I_1\) with
\(p^{2A_0}y_2-F_0y_1\in\mathcal N_2\), using the same
integral scalar series for the lifted constants.
Start with an invariant target residue \(w\bmod XN_{2,c}\).
Apply \(P(\gamma)\) so the localizations belong to constants
plus \(B_{2,s}\), then take the constant partner. Lift its
constants as above and return to an arc partner \(z_1\).
The discrepancy
\(p^{2\sigma+2A_0}P(\gamma)w-fz_1\) belongs locally
to \(B_{2,s}\), by the two partner comparisons.
Lift it in \(\Theta^{-1}N_{1,c}\) with cost \(p^{r_0}\)
and add the lift to \(p^{r_0}z_1\).
This gives an exact arc lift whose localizations
are in constants plus \(P_s^{-g}N_{1,s}\).
The second polynomial \(P'(\gamma)\) takes these
into constants plus \(N_{1,s}\). Its \(\gamma\)-difference
thus belongs locally to \(N_{1,s}\), and globally to
\(XW_1\), so it lies in \(XN_{1,c}\).
Modulo \(XN_{2,c}\) the image of the resulting invariant
residue is
\[
 p^{2\sigma+2A_0+r_0}P(1)P'(1)\,w .
\]
The valuation cost is at most
\(2\sigma+2A_0+r_0+2\kappa_{\rm arc}\).

\paragraph{The finite classes represented by the cut residues.}
On the mod-\(p^n\) reductions of the \'etale modules use
the Herr complex \cite[Theorem~2.1]{herr-complex}. Averaging
over the tame subgroup of order \(p-1\) gives the complex
with the pro-\(p\) generator \(\gamma\). The inverse limit
computes integral cohomology, since the finite cohomology
groups satisfy the Mittag--Leffler condition. A cocycle
\((y,z)\) satisfies \(d_\gamma y=d_\varphi z\), with
\((d_\varphi v)_i=\varphi(v_{i-1})-v_i\) and
\(d_\gamma=\gamma-1\). On the direct sum of the \(X^MN_i\)
the operator \(d_\varphi\) is invertible by its negative
geometric series. One Frobenius step multiplies by
\(P_0^{(p-1)M}\) in the parameter part, which clears the
possible pole of order \(h\) and leaves a factor in \((p,X)\).
Hence if \(d_\gamma y\) is in this direct sum there is
a unique second cochain there. Changing \(y\) by a member
of the same direct sum changes the pair by a coboundary.

Suppose the first cochain has only finitely many cyclotomic
denominators. Write the associated integral \'etale extension with
quotient vector \(e\) fixed by the tame group. If the
pole order of the first cochain at \(P_s\) is at most
\(m_s\), choose nonnegative integers \(c_s\) eventually
zero with \(c_{s-1}-c_s\ge m_s\) for \(s\ge1\).
Put \(D=\mu_{\rm cyc}^k\prod_s P_s^{c_s}\) with
\(k\ge c_0+m_0\), large enough for
\(\mu_{\rm cyc}^kN\) to be Frobenius-stable.
In the enlarged full-parameter free lattice with added
generator \(De\), the quotient multiplier
\(\varphi(D)/D\) is integral and the off-diagonal entry
\(\varphi(D)y/\mu_{\rm cyc}^k\) is integral.
The cyclotomic action has scalar \(\chi^k\) modulo
\(\mu_{\rm cyc}\) because the second cochain is in
\(\mu_{\rm cyc}N\). This lattice generates the \'etale
module, since its cyclotomic factors are units in the
\'etale period ring. To see that it lies in the positive
period module, write the frame in
\(W(C_p^\flat)\otimes_{\mathbf Z_p}T_{\rm ext}\) as the matrix
\(U\), where \(T_{\rm ext}\) is the extension lattice.
Then \(\varphi(U)=UA\) for an integral Frobenius matrix
\(A\) over \(A_K^+\). If the least valuation of the entries
of \(U\bmod p\) were \(\alpha<0\), the left side would have
least valuation \(p\alpha\) and the right side at least
\(\alpha\), a contradiction. After the first \(m\) Witt
digits are integral, subtract their integral lift and divide
by \(p^m\). The resulting relation has an extra integral
term, so the same minimum argument proves integrality of
the next digit. The frame thus spans a full-rank free sublattice
of the positive module, with cyclotomic action \(\chi^k\)
modulo \(\mu_{\rm cyc}\). The rational extension is crystalline
by the finite-height criterion \cite[Proposition~II.1.4]{berger-wach},
and its integral class is finite.

At a cut \(c\), take an invariant residue \(w\) with
\(q=d_\gamma w\in XN_c\). Solve
\((\gamma-1)v=q\) in the horizontal formal frame with
zero constant, and take an integral approximation
\(\tau(q)\) to \(p^\sigma\varphi^j(v)\) modulo \(J_j\)
in the Frobenius pull span. Its class modulo that
ideal is unique by saturation and depends only
on \(q\bmod X^MN_c\). The first \(j\) steps are
thin, so \(J_j\) times this span lies in \(X^MN_{c+j}\).
The first cochain supported at \(c+j\) with value
\(p^\sigma\varphi^j(w)-\tau(q)\) has
cyclotomic difference in \(X^MN_{c+j}\).
Solve for its second cochain as above. This defines
a finite class \(\mathcal R_c(w)\) functorially, since
changing the integral approximation adds a coboundary.
It kills \(XN_c\), by taking \(v=w\) in that case.

Represent a target class \(\xi\) by a crystalline lattice
extension of the trivial quotient. At each cut \(c\)
choose \(x_c\) mapping to \(p^{r_0}\) in the quotient Wach
lattice. By tame invariance and the cyclotomic congruence,
\(q_c=(\gamma-1)x_c\) is divisible by \(X\) in the extension's
Wach lattice. After division by \(X\) it projects to zero
in the \'etale quotient, so kernel exactness gives \(q_c\in XN_{2,c}\).
The vector \(R_c=p^\sigma\varphi^j(x_c)-\tau(q_c)\)
lifts \(p^{r_0+\sigma}\) at \(c+j\).
Propagate each \(R_c\) by Frobenius to the next shifted
cut. These quotient lifts give a pair representing
\(p^{r_0+\sigma}\xi\), with second cochain in \(X^MN_2\).
For the arc from \(c\) to \(d=c+a\), put
\(w_d=\varphi^{a-j}(R_c)-p^\sigma x_d\).
The quotient cancels. The height test and exactness of
the Frobenius pull spans place \(w_d\) in the target arc
lattice. Its \(\gamma\)-difference is congruent to
\(-p^\sigma q_d\bmod X^MN_{2,d}\).
The first difference of the propagated quotient lifts
at \(d+j\) is \(\varphi^j w_d+\tau(q_d)\).
By the functorial truncation of \(\tau\) the first
cochain of \(\mathcal R_d(w_d)\) is \(p^\sigma\) times
that difference modulo \(X^MN_2\).
Second cochains there are uniquely determined, so
\[
               \sum_d\mathcal R_d(w_d)=p^{r_0+2\sigma}\xi .
\]
By functoriality of \(\mathcal R_d\), applying the common factor
\(p^{2\sigma+2A_0+r_0+2\kappa_{\rm arc}}\) lifts all these cut
classes. The resulting annihilating exponent for the cokernel is
\[
 e=2r_0+4\sigma+2A_0+2\kappa_{\rm arc}.
\]
The two mixed sign inequalities hold for the actual
clustered windows. Indeed \(b_u,b_d\in[b_*,b_*+\eta_*]\)
and \(b_*\ge C(j+1)(g_*+1)\) imply \(b_u<pb_d\) and
\(2b_d\le pb_u\). For \(2A_0<b_u\), use \(j\ge1\)
and \(H_0\le h+g\). The \(h\)-term in \(4\sigma\) is bounded
by \(4hp/(p-1)^3\). The \(h\)-term in \(2r_0\) is bounded
by \(2hp/(p-1)^3\) by the stopped recurrence. Their sum is
at most \(6hp/(p-1)^3\le0.066h\), since \(p\ge11\).
The rest is
\(O((g+1)(j+1)+\log_p(2h))\); the assumed separation
and \(h\le b_*+\eta_*+S_*\) make it smaller than the
remaining margin for large enough absolute \(C\).
Finally \(a_*\le3j+1\) gives
\[
 e\ll h/(p-1)^{j+1}+(g_*+1)(j+1)+\log_p h.
\]
When \(H_{\rm loc}=0\), the change to \(h=1\) is
absorbed by \((g_*+1)(j+1)\).

\paragraph{Application at the small unramified primes.}
\teamanchor{proof.weighted-fit-small-unramified-cup}%
Let \(\ell\le Q=\kappa t\) and \(\ell\nmid N_1d\). Here
\(E_v/\mathbf Q_\ell\) is unramified, \(\ell\ge13\), and the
catalogue at the fixed place \(v\mid\ell\) is crystalline.
Write \(n_v=f_v=[E_v:\mathbf Q_\ell]\). The coefficient ring
contains the integer ring of \(E_v\). The component at \(q\)
has \(1\otimes\zeta_O=q\otimes1\), so its left-factor label
\(\tau_i:E_v\hookrightarrow O[1/\ell]\) satisfies
\(\tau_i(q)=\zeta_O\). For \(q=F(g)\), this identifies
\(\tau_i=g^{-1}|_{E_v}\), the local embedding in
\(\sigma_g=\iota_\ell^{-1}g^{-1}e\).
The \(\ell\)-power orbit of a starting letter runs through
all these labels. As \(q\) advances to \(q^\ell\), left
Frobenius \(\sigma_{E_v}\) gives
\(\tau_{i+1}\circ\sigma_{E_v}=\tau_i\).

Use the
\hyperlink{proof.crystalline-cluster-lifting}{signed cluster
lifting argument} with
\[
      j_*=J_\ell=\lfloor\log_\ell(H^3)\rfloor,\qquad
      b_*=\widetilde B,\quad w_*=\widetilde G,\quad
      S_*=W,\quad \eta_*=\eta .
\]
Each coefficient embedding has large jumps in one allowed
signed interval at its own center. At the thick labels this
center is \(b_*\), and elsewhere it is \(w_*<b_*\). Put
\(g_*=w_*+S_*+\eta_*\). The scale inequalities give
\(g_*=O(G)\) and \(b_*\ge C(j_*+1)(g_*+1)\) for any fixed
constant \(C\) from the cluster lifting argument and all
sufficiently large \(x\).

We have \(j_*\ge1\), since \(\ell\le Q\le H^3\), and
\(j_*<n_v\). Indeed the \(N_1\)-th roots of unity in \(E_v\)
inject into the residue field, since \(\ell\) is prime to \(N_1\).
Thus \(2^{s+1}\mid N_1\mid\ell^{n_v}-1\). The
\hyperlink{proof.weighted-thick-short-orbits}{signed short-orbit lemma}
gives \(n_v>27s\), and the spacing calculation gives \(j_*\le12s\).
If a thick label has a thick predecessor at distance
\(a\in[1,j_*]\), the spacing relation excludes a second thick
predecessor at a smaller distance. It also excludes every
thick label in the \(j_*\) positions immediately before that
predecessor. These are exactly the cyclic predecessor conditions
of the cluster lifting lemma. Either sign and either order of two
different signs in a cluster are allowed by its proof.

Apply the lifting to the coefficient projection
\(\mathcal G_f\twoheadrightarrow Y\) of the
integral graph construction.
Both lattices are crystalline, because \(\mathcal G_f[1/\ell]\)
is the direct sum of \(L[1/\ell]\) and \(Y[1/\ell]\).
Its allowable windows are the same windows for every member
of the catalogue, including when \(L\) is one of the Tate
blocks. The theorem uses the decreasing-filtration jump
convention in which the cyclotomic twist has jump \(-1\).

The cokernel on integral \(H_f^1\) is killed by
\(\ell^{k_{\rm cl}}\), where \(k_{\rm cl}\) is independent of both ranks
and satisfies
\[
 k_{\rm cl}\ll
   \frac{H_{\rm loc}}{(\ell-1)^{j_*+1}}
       +(g_*+1)(j_*+1)+\log_\ell\max(1,H_{\rm loc}),
\]
where \(H_{\rm loc}=b_*+\eta_*+S_*\) if a thick label occurs,
and \(H_{\rm loc}=g_*\) otherwise.
Since \(\ell-1\ge\sqrt{\ell}\) and \(\ell^{j_*+1}>H^3\), the
denominator in the first term exceeds \(H^{3/2}\). This term is
uniformly \(o(B/Q^2)\) by \(H_{\rm loc}=O(B)\) and \(H^{3/2}\gg Q^2\).
The second term is \(O(G\log x)=o(B/Q^2)\) by the thin-to-thick
scale ratio, and the logarithmic term is \(O(\log b)=o(B/Q^2)\).
Since \(K_\ell\ge B/Q^2\), for all sufficiently large \(x\) the
exponent \(k_{\rm cl}\) is at most \(K_\ell=\lfloor2\lambda_\ell/Q\rfloor\).

The \hyperlink{proof.shared-crystalline-graph-cup}{graph cup calculation}
therefore gives annihilation by
\(\ell^{K_\ell}\) for every pairing in the one-place defect on
the row and Tate lattices, including its arbitrary integral
coefficient functional.

\subsubsection{The Kummer chart cup calculation}

\paragraph{Placement of cuts for the sparse-letter estimate.}
\teamanchor{proof.weighted-fit-crystalline-cuts}%
Write \(\varphi(q)=q^\ell\) for letter Frobenius and \(J=J_\ell\).
A cut is a letter whose next \(J\) successors are thin.
Fix a letter \(q\). If \(\varphi^{-(J+1)}q\) is a cut, it
lies in the required previous \(2J+1\) positions. Otherwise
some \(\varphi^{-a}q\), \(1\le a\le J\), is thick. If it
is a cut, use it. Otherwise a thick successor occurs within
\(J\) steps of \(\varphi^{-a}q\). By the spacing condition,
\(\varphi^{-(a+J+1)}q\), at distance \(a+J+1\le2J+1\), is
a cut. Indeed any thick
successor of this last letter within \(J\) steps would
lie before \(\varphi^{-a}q\) at distance at most \(J\),
giving three thick letters with successive gaps at most \(J\).

Let \(\varphi^{-l}q\) be the nearest strictly preceding cut.
If \(\varphi^{-a}q\) is thick for some \(0<a<l\),
it has a thick successor within \(J\) steps, since it is
not a cut. The preceding argument gives a cut at
\(\varphi^{-(a+J+1)}q\) and thus \(l\le a+J+1\).
On the other hand \(l-a>J\), since \(\varphi^{-l}q\)
has only thin successors for \(J\) steps. Thus
\(a=l-J-1\). The only possible thick positions after the cut,
counted backwards from \(q\), are \(0\) and \(l-J-1\).
If at most one thick position occurs or their signs agree,
all far jumps between the cut and \(q\) outside the enlarged
low window have a common sign. Thin jumps are absorbed by
the enlarged low window.

At the conductor-dividing places the thick sign is common.
Mixed-sign clusters at small unramified primes use the
signed Wach bound. In the large-prime calculation with two
sizes the mixed-sign case uses the
\hyperlink{proof.weighted-fit-crystalline-long-gap}{two-letter lift}
under its own size bounds.

\paragraph{The chart and the integral pairing.}
\teamanchor{proof.weighted-fit-cup-chart}%
Fix a completion \(K=E_v\), put \(p=\ell\), and write
\(e_K,f_K\) for its ramification and residue degrees. Denote
the completion of \(\overline{\mathbf Q}_p\) by \(C_p\), its tilt
by \(F\), and put \(W_F=W(F)\). Use the uniformizer \(\pi=\pi_v\),
its roots \(\pi_a=\pi_{v,a}\), and the rings \(A,S\) and homomorphism
\(\theta\) of the
\hyperlink{proof.weighted-fit-crystalline-chart}{fixed Kummer chart}.
Write \(E=\mathcal E_v=E_0/U_0\) there.
The kernel of \(\theta\) is generated by \(E\). Indeed its
reduction mod \(p\) has tilt valuation \(1\), the valuation
of the reduction of a generator of \(\ker\theta\). Hence the
quotient of the two generators is a unit of \(A\).
Write \(E_a=\varphi^a E\) and
\(\theta_a=\theta\circ\varphi^{-a}\). Then the \(E_a\) generate
distinct prime ideals, since \(\pi_a\) has valuation
\(1/(e_Kp^a)\). Use the shifts \(g_j z=[\varepsilon]^j z\)
for \(j\in\mathbf Z\) from the chart, writing
\(\varepsilon=\underline\varepsilon\).

We use \(\tau=\varphi^{-1}([\varepsilon]-1)\) and
\(\Delta=z\tau\). Thus \(E\tau\) is associated to
\([\varepsilon]-1\). For all \(g\in G_K\) the difference
\(gz-z\) is a multiple of \(\Delta E\). In fact
\(gz=[\varepsilon]^u z\) for some \(u\in\mathbf Z_p\), and
\([\varepsilon]^u-1\) is divisible by \([\varepsilon]-1\)
by the binomial expansion in the complete period ring. It follows
that \(gs-s\) is in \(\Delta E A\) for \(s\in S\).
The product \(\Delta\) is a unit of \(W_F\) and its image is a
unit at each de Rham divisor \(\theta_a\) with \(a\ge0\).
For \(0\le a<q\),
\(E_a\mid\varphi^q\tau\), by factoring successive differences
\([\varepsilon]^{p^j}-1\). The Frobenius permutation \(\sigma:i\mapsto i^p\)
on the nonzero residue letters and the change of complex
embedding are as in the
\hyperlink{proof.weighted-fit-crystalline-chart}{local chart calculation}.

At the crystalline primes outside \(g_0,g_1\), let \(Y\) range over
\(\mathcal Q\) and write \(L_2=L^\vee(1)\) for the tested dual block. At an
arbitrary modulus \(p^M\) take an \(O\)-linear form
\(\psi:Y\otimes_O L_2\to O(1)\) whose coboundary divided by
\(p^M\) is an integral finite cocycle \(c_3\). Every equivariant
map \(Y\to L/p^M L\) gives such a form by lifting linearly,
since its divided coboundary is rationally a coboundary.
Let \(h:O\to\mathbf Z_p\) be any \(\mathbf Z_p\)-linear
functional. The pairing used in the cup is
\(b=h\circ\psi\bmod p^M\), with values in
\(T_M=\mathbf Z/p^M(1)\). It is equivariant. This includes
the scaled block maps and the inverse-different trace functional
of the congruence argument.

Use the convention \(d_g V=(g-1)V\) for an ordinary vector.
The finite cocycles on \(Y,L_2\) give extensions of their trivial
parameter lattices by \(Y,L_2\). We write \(\widetilde Y\) and
\(\widetilde L_2\) for these extensions, using a module splitting
to write their action as
\((v,c)\mapsto(gv+a_c(g),c)\) and
\((v,c')\mapsto(gv+a'_{c'}(g),c')\).
Since \(Y\) and \(L_2\) are crystalline, the extensions attached to
their finite classes are crystalline
\cite[remark after (3.7.4), p.~354]{bk-local}.
For the universal extension on either side, the parameter
lattice is the free integral cocycle module \(Z_f^1(K,-)\)
of \eqref{eq:weighted-fit-finite-cocycle-rank}.
The third extension \(\widetilde T_3\) is the extension of \(O\)
by \((Y\otimes_O L_2)^\vee(1)\) for \(c_3\). Its equivariant
pairing with \(Y\otimes_O L_2\), with values in \(O(1)\), is
\[
   ((d,c),y\otimes v)\longmapsto p^M d(y\otimes v)+c\psi(y\otimes v).
\]
Substitution of \(p^M c_3(g)=g\psi-\psi\) verifies equivariance.
The third jumps are \(w=-u-v-1\) for jumps \(u,v\) of the
first two sides, together with zero for the trivial parameter.
At a letter with opposite far signs at a common centre \(\beta\),
far width \(W\) and low half-width \(W_0\), the sum \(u+v\)
has absolute value at most \(2W_0\) when both jumps are low
and at most \(W\) when both are far. A single far jump puts
the sum within \(W+W_0\) of its signed centre. Including the
zero jumps gives
\begin{equation}\label{eq:weighted-fit-third-window}
 \operatorname{dist}(w,\{0,\beta,-\beta\})\le 2W_0+W+1,
 \qquad \max(u,v,w)\le \max(2W_0,\beta+W+W_0).
\end{equation}

\paragraph{A Witt-vector cochain for cup annihilation.}
\teamanchor{proof.weighted-fit-cup-witt}%
Let \(x,w\in W_F\otimes\widetilde Y\) project to
\(1\otimes p^{k_1}c\), and let \(y\in W_F\otimes\widetilde L_2\)
project to \(1\otimes p^{k_2}c'\).
Call a pair of vectors \emph{safe} if the pairing of their
first components, via the \(W_F\)-bilinear extension \(B\) of
\(p^{k_3}b\), is in \(N=W_M(\mathfrak m_F)(1)\) inside
\(D=W_M(F)(1)\). Here \(M\) denotes the length of truncated
Witt vectors, \(\mathfrak m_F\) is the tilt maximal ideal, and
\(W_M(\mathfrak m_F)\) consists of vectors with every coordinate
in \(\mathfrak m_F\). Suppose that for all \(g,h\in G_K\)
the four pairs
\begin{equation*}
\begin{split}
 &(gx-x,\ g(hy-y)),\qquad (w-x,\ gy-y),\\
 &(gw-w,\ g(\varphi y-y)),\qquad
 (\varphi x-w,\ g\varphi y-\varphi y)
\end{split}
\end{equation*}
are safe. This implies that the cup of \(a_c\) and
\(p^{k_1+k_2+k_3}a'_{c'}\) is zero.

Write \(X,W,Y_0\) for the
first components of \(x,w,y\), and \(A_g=p^{k_1}a_c(g)\),
\(C_g=p^{k_2}a'_{c'}(g)\). The first components of their
Galois differences are \(\delta_g X=(g-1)X+A_g\),
\(\delta_g W=(g-1)W+A_g\), and
\(\delta_g Y_0=(g-1)Y_0+C_g\). Frobenius acts on the
scalar factor. Set \(T=\varphi Y_0-Y_0\) and choose
\(q\in D\) with \((\varphi-1)q=B(W,T)\).
Surjectivity of \(\varphi-1\) on \(D\) follows from the
Artin--Schreier equation in the algebraically closed tilt,
then induction on the Witt length. Define
\[
   d_g=B(A_g,gY_0)-B(X,\delta_gY_0)+(g-1)q.
\]
Since \(\varphi\) commutes with Galois and fixes the constant
coefficient vectors, expansion gives
\[
 (\varphi-1)d_g=B(\delta_gW,gT)-B(W-X,\delta_gY_0)
                 -B(\varphi X-W,\delta_g(\varphi Y_0)).
\]
All three terms belong to \(N\). The inhomogeneous cochain differential is
\[
 g d_h-d_{gh}+d_g=B(A_g,gC_h)-B(\delta_g X,g\delta_hY_0),
\]
by the two cocycle laws. The last term is in \(N\).
The fixed elements of \(D/N\) under \(\varphi\) are precisely
\(T_M\), embedded by constant Witt vectors. Indeed
\(\varphi-1\) is surjective on \(N\) by the convergent sum
\(-\sum_{j\ge0}\varphi^j\) there, the fixed elements in \(D\)
are the Witt vectors over \(\mathbf F_p\) with the Tate twist,
and these intersect \(N\) trivially. Thus \(d_g\bmod N\) is
a \(T_M\)-valued cochain with differential equal to the claimed
cup. The Witt vectors of length \(M\) carry the product of the
valuation topologies of their coordinates. Their Galois action
is continuous and \(N\) is open, so the reduced cochain is
continuous. If the chart is taken over a subgroup of index
prime to \(p\), restriction followed by corestriction multiplies
the finite cup class by that index, which is invertible on
\(H^2(G_K,T_M)\).

\paragraph{The integral period modules used in the cut calculation.}
\teamanchor{proof.weighted-fit-cup-frame}%
For a crystalline lattice \(T\) over the finite completion
\(K=E_v\), let \(\mathcal E_T\) be the prismatic \(F\)-crystal
corresponding to its underlying free \(\mathbf Z_p\)-lattice
\cite[Theorem~5.6]{bhatt-scholze-prismatic}.
Its evaluation \(M_T=\mathcal E_T(S,(E))\) is the finite free
covariant Kisin module with linearized Frobenius invertible
after inverting \(E\). Its \'etale realization is the
restriction of \(T\) to the Kummer tower
\cite[Theorem~7.9 and Remark~7.11]{bhatt-scholze-prismatic}.
Evaluation on \((A,(E))\) gives \(P_T=A\otimes_S M_T\)
in \(W_F\otimes_{\mathbf Z_p} T\). Write \(S_E,A_E\)
for the rings with every \(E_a\), \(a\ge0\), inverted, and
put \(\mathcal N_T=S_E\otimes_S M_T\).
Functoriality retains the coefficient action.

The Fontaine prism for \(\mathcal O_{C_p}\) in
\cite[Theorem~5.2]{bhatt-scholze-prismatic} uses
\(\theta\varphi^{-1}\). The integral \'etale comparison
over this prism inverts \(\mu=[\varepsilon]-1\)
\cite[Lemma~4.26]{bms-integral}. Transport along
\(\varphi:(A,\ker\theta)\xrightarrow{\sim}
(A,\ker(\theta\varphi^{-1}))\) replaces \(\mu\) by \(\tau\).
In these coordinates the de Rham lattice is the Frobenius
pullback of \(P_T\), identified by the crystalline comparison
\cite[Remark~5.4]{bhatt-scholze-prismatic}. Thus at \(\theta\),
\[
 P_T[1/\tau]=A[1/\tau]\otimes_{\mathbf Z_p}T,
 \qquad
 B_{\rm dR}^+\otimes_A\varphi P_T
     =B_{\rm dR}^+\otimes_K D_{\rm dR}(T[1/p])
\]
where \(\varphi P_T\) denotes the span of the Frobenius pullback
in the common period representation. Since \(\tau\) is a unit
at \(\theta\), extending \(P_T\) to \(B_{\rm dR}^+\) gives
\(B_{\rm dR}^+\otimes_{\mathbf Z_p}T\).

The Frobenius map on \(M_T\) is an isomorphism after inverting
\(E\). Thus the frames \(\varphi^j M_T\) and \(M_T\) differ
by an invertible matrix over \(S[1/E_0,\ldots,1/E_{j-1}]\).
At the divisor \(E_a\) the
\(\varphi^{-a}\)-reading of \(\varphi^j P_T\) is the constant
de Rham lattice when \(a<j\), since all further intervening
divisors are units at \(\theta\). It is the representation
lattice if \(a\ge j\), since the image of \(\varphi^{j-a}\tau\)
is a unit at \(\theta\) in this range. An invariant basis of
forms adapted to the decreasing filtration reads these two
lattices by orders \(0\) and \(-u\), respectively, where \(u\)
is the jump of the corresponding type. A form of type \(u\)
is a combination over \(K\) of basis forms with jumps
\(\le u\). This also holds on a letter after applying its
Teichm\"uller idempotent. The tensor product filtration
gives the tensor order rule in the cut calculation.

These order tests characterize \(\varphi^j P_T\) inside
\(A_E\otimes_A P_T\), with the profile \(\operatorname{st}_j\).
In a basis of \(\varphi^j P_T\), the coordinates of a localized
element have denominators bounded by a finite product of the \(E_a\).
The test at \(E_a\) requires the numerator order to be at least
the corresponding denominator exponent. The rule
\(\ker\theta_a=(E_a)\), applied repeatedly in the de Rham
DVR, gives divisibility by that power in \(A\). Distinct
prime factors cancel simultaneously. This proves the standard
profile test, including the profile \(1\) in the Tate lattice
of jump \(-1\). For \(\mathbf Z_p(1)\) the vector
\(\tau^{-1}(1\otimes1)\) generates the prismatic lattice
over \(A\). Its Frobenius factor is \(\tau/\varphi\tau\).
Its \'etale realization and the constant de Rham lattice on
its Frobenius pullback determine it by the above comparison.
Consequently multiplication by
\(\tau\) carries the standard lattice into the integral
Tate lattice, also after extending scalars to \(O\).

\teamanchor{proof.weighted-fit-kisin-kernel}%
The free lattices of \(0\to T\to\widetilde T\to C\to0\) stay
exact on the Kummer tower and are in the essential image of
the finite-height realization above. The covariant Kisin
functor is exact through \(M_{\widetilde T}\)
\cite[Proposition~3.4]{cgm-integral}. The map \(S\to A\)
with parameter \(z=[\underline\pi_v]\) is faithfully flat
\cite[Proposition~2.2.14]{emerton-gee-moduli}, applied with
coefficient algebra \(\mathbf Z_p\). Base change and localization
preserve the kernel, and the localized module for \(C\)
embeds in \(W_F\otimes C\). Hence
\[
   (W_F\otimes T)\cap (A_E\otimes_A P_{\widetilde T})
      =A_E\otimes_A P_T.
\]
Strictness of the rational de Rham filtration extends
each typed form on \(T\) to one of the same type on
\(\widetilde T\), so the kernel inherits the order tests.
Tensor compatibility also puts bilinear images in the
corresponding localized period modules.

\teamanchor{proof.weighted-fit-kisin-galois}%
For crystalline \(T\) over the finite completion \(K\) with jumps
in \([0,h]\) in the decreasing-filtration convention, the integral
criterion in Bartlett \cite[Theorem~2.1.12]{bartlett-crystalline} gives
\((g-1)M_T\subset z\varphi^{-1}(\mu)P_T=\Delta P_T\) for \(g\in G_K\).
This applies to the underlying \(\mathbf Z_p\)-lattice also at \(p=2\),
with its covariant Kisin realization as above.
For general signed jumps choose \(m\ge0\) so that both
\(T(-m)\) and the line \(\mathbf Z_p(-m)\) have nonnegative jumps.
In a Kisin basis \(b\) of the line we have
\(gb=a_g b\) with \(a_g\in 1+\Delta A\subset A^\times\).
Tensor compatibility of the evaluated crystals identifies
the twist of \(x\in M_T\) with \(x\otimes b\). The theorem
on \(T(-m)\) gives \(a_ggx-x\in\Delta P_T\), and hence
\((g-1)x\in\Delta P_T\). The argument on underlying
\(\mathbf Z_p\)-lattices carries the commuting \(O\)-action.
The scalar chart congruence gives \(gE/E-1\in\Delta A\).
Apply \(\varphi^a\) and use \(\Delta\mid\varphi^a\Delta\)
to get \(gE_a/E_a-1\in\Delta A\). Each denominator
transforms by a unit congruent to one modulo \(\Delta\),
and the divisibility remains true on \(\mathcal N_T\).
Division by \(\Delta\) preserves all orders at nonnegative
divisors. The normalized Galois difference is therefore a
kernel vector with the depth profile. Frobenius gives
\(\Phi_q^0\) on the ordinary profiles and \(\Phi_q^1\)
on depths by the factor \(E_a\mid\varphi^q\Delta\) for
\(0\le a<q\).

\paragraph{Crystalline coordinates and their finite jets.}
\teamanchor{proof.weighted-fit-cup-radius}%
Put \(\Lambda=W(\mathbf F_{p^{f_K}})\). Let \(\mathscr R\) be
the \(p\)-adic completion of the divided-power polynomial
ring over \(\Lambda\) with basis \(y^{[n]}=y^n/n!\).
An element is \(\sum b_n y^{[n]}\) with \(b_n\in\Lambda\)
tending \(p\)-adically to zero. Give it Frobenius extending
Witt Frobenius with \(\varphi(y)=p^{p-1}y^p\). This preserves
the ring and reduces to Frobenius. For \(n>0\), both
\(\varphi(y^{[n]})=p^{(p-1)n}(pn)!y^{[pn]}/n!\) and
\((y^{[n]})^p=(pn)!y^{[pn]}/(n!)^p\) vanish modulo \(p\).
For the latter coefficient the valuation is the positive
base-\(p\) digit sum of \(n\). The specified Frobenius thus
defines a \(\delta\)-structure. The ring is \(p\)-torsion-free
and \(p\)-complete, so \((\mathscr R,(p))\) is a bounded
crystalline prism. The completion of the divided-power
envelope defining \(A_{\rm cris}\) has the same
\(\delta\)-ring property. Its Frobenius is inherited from
\(A\) and sends \(E\) to a multiple of \(p\). It therefore
sends each positive divided power of \(E\) to zero modulo
\(p\), as does taking its \(p\)-th power.

For \(j\ge1\) the two maps from \(S\) have the same
coefficient map \(\varphi^j\) on \(\Lambda\) and send \(z\)
to \(py\) and \(0\), respectively. They commute with
Frobenius and send \(E\) to \(p\) times a unit. Here we use
the normalized generator \(E=E_0/U_0=p+z^{e_K}u(z)\)
from the \hyperlink{proof.weighted-fit-cup-chart}{chart},
with \(U_0\in S^\times\) and \(y\) topologically nilpotent.
Both maps induce \(\mathcal O_K\to\mathscr R/p\) by reduction to the residue
field followed by its \(p^j\)-power automorphism and
inclusion.
The second map factors through the crystalline prism
\((\Lambda,(p))\) over \(\mathcal O_K\) with that residue
map. For a basis \(m\) of \(M_T\), choose a basis of the
evaluation on this second prism. The crystal identifies
their pullbacks to \(\mathscr R\) by a matrix
\(V(y)\in\operatorname{GL}(\mathscr R)\).

For sufficiently large \(j\) put \(y=z^{p^j}/p\in pA_{\rm cris}\),
where \(A_{\rm cris}\) is the \(p\)-complete divided-power
envelope of \((E)\). The expansion of \((E-p)^q/q!\) in
the products \((E^i/i!)((-p)^{q-i}/(q-i)!)\) belongs to
\(A_{\rm cris}\). Since \(z^{e_K}=u(z)^{-1}(E-p)\), this
gives divisibility of \(z^{p^j}\) by \(p^3\) whenever
\(v_p(\lfloor p^j/e_K\rfloor!)\ge3\). Substitution on the
divided powers is integral, is continuous for the \(p\)-adic
topology and commutes with Frobenius. This is a map of the
crystalline prisms over \(\mathcal O_K\), where the base map
to \(A_{\rm cris}/p\) has the same \(p^j\)-power residue twist.
The first structural map \(S\to A_{\rm cris}\) is now
precisely \(\varphi^j\). The inclusion with Frobenius
\(\varphi^j:(A,(E))\to(A_{\rm cris},(p))\) is a prism
map over the indicated base. In fact
\(\varphi(E)/p=\delta(E)+(p-1)!E^{[p]}\) is a unit, since
\(\delta(E)\) is a unit and \(E^{[p]}\) is nilpotent modulo
\(p\). The same holds for \(\varphi^j(E)/p\), \(j\ge1\).
The evaluation of \(\mathcal E_T\) there is
\(A_{\rm cris}\otimes_{\varphi^j,A}P_T\) by transitive
base change. After extending to \(B_{\rm cris}\), the
element \(\varphi^j\tau=\varphi^{j-1}([\varepsilon]-1)\)
is invertible. The étale comparison therefore identifies
this pullback with \(B_{\rm cris}\otimes T\). Under that
identification a vector in the frame \(m\) is sent to its
scalar Frobenius translate. The resulting relation is
\begin{equation}\label{eq:weighted-cup-prismatic-jet}
            \varphi^j m=C\,V(z^{p^j}/p).
\end{equation}
The residue Witt prism \((\Lambda,(p))\) supplies \(C\)
under the crystalline comparison
\cite[proof of Proposition~5.3]{bhatt-scholze-prismatic}, with
residue map twisted by \(\varphi^j\) as above. Its columns are
\(G_K\)-fixed because \(G_K\) fixes \(\Lambda\) and the
comparison is equivariant. A \(G_K\)-invariant de Rham form
therefore takes values in \(K\) on \(C\).

For qualitative estimates at the \(a\)-th divisor put
\(K_a=K(\pi_a)\). The completion of
\(\varphi^{-a}(S)[1/p]\) along \(E\) has coefficient field
\(K_a\) and parameter \(E\). Weierstrass division gives
the residue field since \(\theta(\varphi^{-a}z)=\pi_a\)
and \(\pi_a\) has Eisenstein degree \(e_Kp^a\). Hensel's
lemma lifts this separable residue field to the coefficient
field, and the completion maps into \(B_{\rm dR}^+\).
Both \(V(z^{p^j}/p)\) and its inverse have finite jets in
this scalar completion. For a fixed order \(H\), write
\(z^{p^j n}=z^r u(z)^{-q}(E-p)^q\) with
\(q=\lfloor p^j n/e_K\rfloor\) and \(0\le r<e_K\).
Modulo \(E^H\), the last factor is divisible by
\(p^{q-H+1}\) for \(q\ge H\). The denominator of the
\(n\)-th divided power has valuation \(n+v_p(n!)\le2n\).
For large enough \(j\), \(q-H+1-2n\) tends to infinity.
This gives convergence in each finite jet of the scalar
ring with \(p\) inverted, including at \(p=2\). If
\(\varphi^{j+a}m=mH_{j+a}\) is the iterated height matrix,
then
\[
   \varphi^{-a}m=(\varphi^jm)\varphi^{-a}(H_{j+a}^{-1}).
\]
The last matrix has meromorphic jets over \(K_a\) by the
finite height inclusions. Equation
\eqref{eq:weighted-cup-prismatic-jet} now shows that the
evaluation of \(\varphi^{-a}x\) for \(x\in\mathcal N_T\)
by an invariant form has meromorphic jets over \(K_a\).

In the unramified chart, if \(p\ge5\) and \(j\ge2\), the
evaluation \(y=z^{p^j}/p\) already works at this \(j\),
since \(z=E-p\) and \(v_p((p^j)!)\ge3\). Suppose
\(H\le p^j\delta\) for integers \(H,\delta\ge0\).
Both \(p^{2\delta}V\) and \(p^{2\delta}V^{-1}\) then have
order-\(H\) jets that lift to matrices over \(S\). For
\(n<\delta\), the denominator of the corresponding divided
power has valuation at most \(2n\), paid by \(2\delta\).
For \(n\ge\delta\), the coefficient of \(E^h\) for
\(0\le h<H\) in \((E-p)^{p^jn}\), including this scalar
multiplier and denominator, has valuation at least
\(p^jn-h-2n+2\delta\ge0\). It tends to infinity with \(n\).
When \(H=0\) there is no jet restriction. Take matrices
\(P_1,P_2\) over \(S\) lifting the jets of
\(p^{2\delta}V^{-1}\) and \(p^{2\delta}V\). The columns
\(a\) of \(P_1\) have \(Va\) constant modulo \(E^H\).
The columns of \(p^{4\delta}I-P_1P_2\) have
\(Va\equiv0\bmod E^H\). The \(S\)-span of the two sets
contains \(p^{4\delta}S^{\operatorname{rank}T}\). By
\eqref{eq:weighted-cup-prismatic-jet} this proves that
\(p^{4\delta}\) times the level-\(j\) module over \(S\)
is in the \(S\)-span of vectors all of whose form values
are \(G_K\)-invariant modulo \(t^H\). The same holds at
each letter after applying the Teichm\"uller idempotent.
The two-letter lift below uses the factor \(p^{4\delta}\).

\paragraph{The integral coefficient retraction.}
\teamanchor{proof.weighted-fit-cup-retraction}%
Apply Lemma~\ref{lem:weighted-period-scalar-retraction} to
the Kummer parameter \(z\). Its reduction in \(A/p=\mathcal O_F\)
has valuation \(1/e_K>0\). Thus the same Witt-ring completeness
and regularity verification applies, and the residue subfield
is \(\mathbf F_{p^{f_K}}\). Write \(\lambda:A\to S\) for the
scalar retraction. Localize
and extend the scalar map in an \(S\)-basis to obtain a
functorial retraction \(\mathcal R:A_E\otimes_A P_T\to
\mathcal N_T\).

In particular \(S_E\cap A=S\) inside \(A_E\), since the
localized retraction fixes \(S_E\) and maps \(A\) to \(S\).
For a point of \(\mathcal N_T\) with the level-\(j\)
standard profile, its coordinates in the frame
\(\varphi^jm\) are in \(A\) by the order tests and in
\(S_E\) by the finite-height change of basis. Thus this
point already belongs to the level-\(j\) module over \(S\).

The retraction preserves form orders after subtracting any constant
in \(K_a\). At the \(a\)-th divisor express the vector in an
\(S\)-basis and clear its finitely many scalar denominators.
The meromorphic jet calculation lets us approximate
the form values of the basis vectors and the constant to the needed
order by elements of \(\varphi^{-a}S[1/p,1/E]\). After clearing powers of
\(p\) and of \(E_a\), the claimed vanishing to a prescribed
order is a divisibility by a power of \(E_a\) of a scalar
\(\sum s_j r_j-s_0\), with \(s_j,s_0\in S\) and
\(r_j\in A\). The equivalence holds in \(A\) because
\(\ker\theta_a=(E_a)\). The divisibility survives
\(\lambda\) by \(S\)-linearity. Undoing the denominators
proves the assertion. In particular the retraction preserves
the exponent profiles and commutes with projection to the
trivial parameter. If a vector of the \(S\)-module maps to
zero in that parameter, the strictness at the localized
\(A\)-level and the natural retraction place it in the
\(S\)-module of the kernel.

\paragraph{Integral operators for raising depth.}
\teamanchor{proof.weighted-fit-cup-depth}%
Use the \hyperlink{proof.weighted-fit-cup-chart}{Kummer chart} and the
\hyperlink{proof.weighted-fit-cup-frame}{integral period modules}
for one of the three extensions, denoted by \(T\) in this
paragraph. Write \(\iota_a:A\to B_{\rm dR}^+\) for the map
through \(\varphi^{-a}\), \(F^n=t^nB_{\rm dR}^+\) for its
de Rham filtration for any integer \(n\), and \(Y_a(x)\) for
the value of a form of type \(u\) at \(i[-a]\) on
\(\varphi^{-a}x\). The form is Galois-equivariant, and its
value is \(\iota_a\)-linear in scalars. Recall two properties
of the crystalline coordinates. The finite-jet calculation
puts the residue of an integral form value of a localized
point in \(K_a=K(\pi_a)\). This also holds after subtracting a
constant in \(K\) and shifting the filtration by a power of
\(\iota_a(E_a)\). The
\hyperlink{proof.weighted-fit-cup-retraction}{coordinate projection}
\(\lambda:A\to S\) induces a retraction \(\mathcal R\) from
the ambient localized module to \(\mathcal N_T\). It is
functorial for maps of the lattices and preserves the congruence
\(Y_a(y)-c\in F^n\) for \(c\in K\). This includes preservation
of every order bound. In particular the correction below is
taken in \(\mathcal N_T\) at every step.

Let \(d=0\) when \(e_K=1\), and \(d=v_p(e_K)+1\) otherwise.
For each pair \((a,n)\) with \(a\ge0\) and \(n\in\mathbf Z\),
there is an additive operator on \(\mathcal N_T\) of cost
\[
              c(a,n)=v_p(n)+d+3a,\qquad v_p(0)=0.
\]
On points over constants it multiplies the projected parameter
by \(p^{c(a,n)}\). It preserves all orders and all previously
valid depths and raises depth \(n\) to \(n+1\) at level \(a\).
Every form at this level whose value is invariant
modulo \(F^n\) has invariant value modulo \(F^{n+1}\) on
the output. The same operator works for every such form.

For \(n\ne0\), write \(\gamma=[\varepsilon]\) and choose
\(g\in G_K\) with \(gz=\gamma^{p^a}z\). Set \(\omega_0=gE/E\),
which is a unit of \(A\) with \(\omega_0-1\in\Delta A\), and
let \(\omega=\varphi^a\omega_0=gE_a/E_a\).
Under \(\theta_a\), \(\gamma^{p^a}\) maps to one, so \(g\)
fixes the residue \(\pi_a\) of \(z\), and hence fixes \(K_a\).
The identity \(\gamma-1=E\tau U\) for a unit \(U\in A\) gives
\[
       \theta\bigl((gz-z)/E\bigr)
                   =p^a\theta(U)\theta(\Delta).
\]
Taylor expansion of the Eisenstein polynomial at \(z\),
followed by division by \(E\) and evaluation at \(\theta\), gives
\[
  \theta(\omega_0-1)=E'(\pi)\,p^a\theta(U)\theta(\Delta).
\]
For a unit normalization \(E=E_0/U_0\) of the polynomial
\(E_0\), division by \(E_0\) in Taylor's formula replaces
\(E_0'(\pi)\) by \(E_0'(\pi)/U_0(\pi)=E'(\pi)\).
The multiplying factor \(U_0/gU_0\) in the Galois quotient
has image one under \(\theta\). The derivative of the
Eisenstein polynomial is nonzero at \(\pi\). The valuations of
its nonzero terms of degrees \(j-1\), \(1\le j\le e_K\),
have distinct fractional parts \((j-1)/e_K\). Its valuation
is at most that of the leading term,
\(v_p(e_K)+(e_K-1)/e_K\), and is zero if \(e_K=1\).
In particular \(v_p(E'(\pi))\le d\).

Here \(v_p(\theta\Delta)=1/e_K+1/(p-1)>1/(p-1)\).
If \(v_p(q-1)>1/(p-1)\), the binomial expansion for \(q^p-1\)
has its unique lowest-valuation term \(p(q-1)\). Raising to a
positive exponent prime to \(p\) preserves the valuation of
\(q-1\), and inversion preserves it as well. Applying these
facts to \(q=\theta(\omega_0)\) proves
\[
 v_p\bigl(\theta(\omega_0^n-1)\bigr)
    =v_p(n)+a+v_p(E'(\pi))+v_p(\theta\Delta).
\]
At \(p=2\) the strict bound \(v_2(q-1)>1\) gives
\(v_2(2(q-1))=1+v_2(q-1)<2v_2(q-1)\), so the same identity holds.
Since \(\Delta\mid\varphi^a\Delta\)
and \(\Delta\mid\omega_0^n-1\), set
\(X=(\omega^n-1)/\Delta\in A\). The valuation of
\(\theta_a(\Delta)\) is \(p^{-a}v_p(\theta\Delta)\), computed
from \(\pi_a\) and \(\zeta_{p^{a+1}}-1\). Thus
\[
  v_p(\theta_a X)
  \le v_p(n)+d+a+(1-p^{-a})\bigl(1/e_K+1/(p-1)\bigr)
  \le c(a,n).
\]
Surjectivity of \(\theta_a\) lifts \(p^{c(a,n)}/\theta_a X\)
to \(\nu\in A\). We have obtained \(\nu X\equiv p^{c(a,n)}\)
modulo \(E_a\), with integral \(\nu\).

The congruence improvement uses
\((B_{\rm dR}/F^n)^{G_K}=\operatorname{im}(K)\) for finite
\(n\). The successive graded pieces are \(C_p(j)\).
For the finite completion \(K\), \(C_p^{G_K}=K\) and
\(C_p(j)^{G_K}=0\) for \(j\ne0\)
\cite[Theorems~1--2]{tate-pdiv}. For the twisted vanishing
pass first to a finite layer where the cyclotomic tower is
totally ramified with group \(\mathbf Z_p\), also when \(p=2\).
An invariant class in \(B_{\rm dR}/F^n\) has finite pole order.
Successive graded pieces remove every nonzero degree below \(n\),
with a constant from \(K\) subtracted in degree zero.
If \(Y_a(x)=C+y\) with \(C\in K\) and
\(y\in F^n\), then \(\iota_a(E_a)^{-n}y\) has residue in
\(K_a\). It is fixed modulo \(F^1\) by the chosen \(g\).
Since \(gE_a=\omega E_a\), this yields
\[
        gy-\iota_a(\omega^n)y\in F^{n+1}.
\]
The scalar \(\iota_a(\Delta)\) is a unit for the de Rham
filtration. It follows that the value on \((gx-x)/\Delta\)
is congruent to \(\iota_a(X)y\) modulo \(F^{n+1}\).
Consequently the value of
\[
            p^{c(a,n)}x-\nu(gx-x)/\Delta
\]
is congruent to \(p^{c(a,n)}C\) modulo \(F^{n+1}\). The
retraction \(\mathcal R\) preserves this congruence and gives the
desired output in \(\mathcal N_T\).

For \(n=0\) take \(N=p^{d+3a}\) and automorphisms \(g_j\)
with \(g_jz=\gamma^jz\), \(0\le j<N\). Before retraction
use \(\sum_j g_jx=Nx+\Delta\sum_j(g_jx-x)/\Delta\).
If \(Y_a(x)\) is invariant modulo \(F^0\), it is integral
and has residue in \(K_a\). Write this residue in the basis
\(1,\pi_a,\ldots,\pi_a^{p^a-1}\) over \(K\), which exists
because \(X^{p^a}-\pi\) is Eisenstein over \(K\).
The residue of the sum on each term with exponent
\(1\le m<p^a\) is zero by the geometric sum in
\(\zeta_{p^a}^m\), since \(p^a\mid N\). Its constant
term belongs to \(K\). The retraction preserves congruence
to that constant modulo \(F^1\). This also applies when
\(a=0\), where every residue already lies in \(K\).

In both cases, a normalized difference \((g_jx-x)/\Delta\)
lies in the ambient localized module and has zero projection
when \(x\) lies over a constant. It retains the original
orders, since the order tests are Galois-stable and division
by \(\Delta\) leaves their bounds unchanged. It has orders
at least the previous depth bounds as well. Its multiplying
coefficient belongs to \(A\), so after retraction the
correction lies in both order submodules. The latter is
Galois-stable, which proves retention of depth. Functoriality
gives compatibility with the coefficient-lattice action.

Suppose a point over \(p^m c\) has orders \(o\) and depth
\(D\), and the target is depth \(D'\ge D\). Take a finite
set \(I\) of pairs containing every \((a,n)\) with
\(D(a,u)\le n<D'(a,u)\) for an allowed jump \(u\) at
\(i[-a]\). Applying the operators at each level in increasing
order of \(n\) gives depth \(D'\) and costs exactly
\(C_I=\sum_{(a,n)\in I}c(a,n)\) in the multiplier of the
parameter. A single operation serves all the forms and jumps
using its pair \((a,n)\). Multiply by the remaining power
of \(p\) to obtain any exponent at least \(m+C_I\).
The resulting orders are at least
\[
  \begin{cases}
    \max(o(a,u),D'(a,u)),&o(a,u)>0,\\
    \max\bigl(o(a,u),\min(0,D'(a,u))\bigr),&o(a,u)\le0.
  \end{cases}
\]
Each value is congruent to a constant modulo the new depth.
If the old order and the new depth are both positive, the
constant is zero. For a nonpositive old order, integrality of
the constant gives the second bound in the display. This applies also to a
localized point whose initial orders below the Frobenius level
are zero. The only additional cost comes from the specified
steps. At level \(a\), the nonzero terms have the usual
\(v_p(n)\) charge and every term, including zero, has the
\(d+3a\) charge. In particular the unramified steps at level
zero have zero cost if their range contains no nonzero multiple
of \(p\). For an interval of real length \(L\) in \([-H,H]\)
with \(H\ge1\), the sum of the \(v_p(n)\) over its nonzero
integers is at most \(L/(p-1)+\lfloor\log_p H\rfloor\).
For each \(h\ge1\) up to \(\lfloor\log_p H\rfloor\), count
at most \(L/p^h+1\) multiples of \(p^h\).%

\paragraph{Lifting ideals and propagation along Frobenius.}
\teamanchor{proof.weighted-fit-cup-lift-ideal}%
Let \(C\) be the trivial parameter lattice of any side, write
\(c_i\) for the letter component of \(1\otimes c\), and denote
the projection to the parameter by \(\operatorname{pr}\).
For a nonnegative integer modulus \(r\), let \(J_l(i;r)\)
be the sum of \((r)\subset A\) and the ideal of scalars taking
every \(c_i\) into the image of the ambient module at letter
\(i\) with standard orders \(\operatorname{st}_l\). The second
term is an ideal because the ambient order conditions are
\(A\)-linear. Equivalently \(f\in J_l(i;r)\) if one \(b\in A\)
works for all \(c\), with a lift of \((f-rb)c_i\) of standard
orders for each \(c\). If \(f\in S\), applying \(\mathcal R\) gives
lifts in \(\mathcal N_T\) with common witness \(\lambda(b)\in S\),
since the retraction commutes with projection and is the identity
on the \(S\)-localized module. The same argument works for
lifting \((f-r\lambda(b))y\) for any standard localized point
\(y\) in the trivial quotient at \(i\). Such \(y\) is integral
in \(A\otimes C\), by the level-zero standard test for the
trivial lattice. Its letter part is generated over \(A\) by
the \(c_i\), so an ambient lift of \((f-rb)y\) exists before
retraction.

The exact ideal \(J_l(i;0)\) records the cokernel multipliers.
If \(p^c\in J_l(i;p^{c+1})\), then \(p^c(1-pb)\) is in the
exact ideal, and \(1-pb\) is invertible in the \(p\)-complete
ring \(A\) by the geometric series. Thus \(p^c\) is in the
exact ideal and \(J_l(i;p^{c+1})=J_l(i;0)\). If
\(p^c E^s\in J_0(i;0)\), lift \(p^c E^s c_i\) and divide by
\(E^s\) in \(\mathcal N_T\). The result lies over \(p^c c_i\)
with orders \(-u-s\) at level zero and \(-u\) above.
The depths satisfy the same bounds by Galois stability of
the order tests. This keeps the \(p\)-charge at \(c\).

The standard profile test identifies the ambient lattices of
orders \(\operatorname{st}_l\) with the Frobenius translates of
the level-zero lattice, so
\[
  \varphi^l\bigl(J_0(i;r)\bigr)=J_l(\sigma^li;r).
\]
In particular \(p^c z^{pa}\in J_1(\sigma i;r)\) if and only
if \(p^c z^a\in J_0(i;r)\). If the jumps at \(i\) are all at
most \(h\ge0\), multiplication by \(E^h\) sends \(J_0(i;r)\)
into \(J_1(i;r)\), since it raises the level-zero order to
\(h-u\ge0\) and preserves the others.

The operation \(\alpha(g-1)/(\Delta E)\) on a multiplier
\(f\in J_1(i;r)\cap S\) stays in \(J_1(i;r)\) for
\(\alpha\in A\) and \(g\in G_K\). Indeed start with a
localized lift of \((f-rb)c_i\) at standard level one and
\(b\in S\). Its level-zero values are integral for the de
Rham filtration and have residue in \(K_0=K\). The Galois
difference increases that order by one. Dividing by \(\Delta\)
preserves the orders and is integral in the ambient localized
module by the frame calculation. Division by \(E\) uses up the
gain at level zero, leaving the other orders unchanged. The
result after multiplication by \(\alpha\) lies over
\[
 \left(\alpha\frac{gf-f}{\Delta E}-r\alpha\frac{gb-b}{\Delta E}\right)c_i.
\]
Both scalar quotients lie in \(A\) by the chart congruence
on \(S\), and the second is independent of \(c\). This
proves the assertion. Any integral multiple of \(f\) can be
subtracted from the resulting multiplier within the ideal.

To lower a positive power \(z^n\) at level one, take
\(g_1z=\gamma z\), let \(j=v_p(n)\), and put
\(\xi=(\gamma-1)/\tau\). The prime-to-\(p\) part of \(n\)
gives a unit geometric sum in \(A\), since \(\gamma\equiv1\)
in the residue field of the local ring \(A\). The factorization
\[
     \gamma^{p^j}-1=\tau\prod_{h=0}^{j}\varphi^h(\xi)
\]
and \(\xi\sim E\) show that \((\gamma^n-1)/(\tau E)\) is a
unit times \(\prod_{h=1}^{j}E_h\). Here \(E_h\equiv p\)
modulo \(z\). Invert that unit as the coefficient \(\alpha\).
On \(f=p^c z^n\) the operation gives
\(p^{c+j}z^{n-1}\) up to an \(A\)-multiple of \(f\), which
can be subtracted. Iterating and then using Frobenius gives
\[
 \begin{split}
 p^c z^N\in J_1(\sigma i;r),\ pM\le N
 \quad\Longrightarrow\quad
 p^{c+v_p(N!)-v_p((pM)!)}z^M\in J_0(i;r).
 \end{split}
\]
Taking \(M=\lfloor N/p\rfloor\) adds zero cost. Starting and
ending at level zero, one can first apply Frobenius and lower
from \(pN\) to \(pM\); the added cost for \(M\le N\) is
\(N-M+v_p(N!)-v_p(M!)\), by Legendre's formula.

To exchange one factor of \(E\) for \(z\), let
\(f=p^c z^b E^n\) with \(n>0\) lie in \(J_1(i;r)\).
Use the scalar depth calculation at \(a=0\) and this \(n\),
so \(gE=\omega E\), \(\omega^n-1=\Delta X\), and
\(\nu X=p^{d+v_p(n)}+E B\) with \(B\in A\). The chart
identity gives \(gz^b=z^b(1+\tau E Q)\) for \(Q\in A\).
Expanding \(gf-f\) yields
\[
  z\nu\frac{gf-f}{\Delta E}
    =p^{c+d+v_p(n)}z^{b+1}E^{n-1}+(zB+\nu Q\omega^n)f.
\]
Subtract the last multiple of \(f\). Iteration gives
\(p^{c+dn+v_p(n!)}z^{b+n}\in J_1(i;r)\). These two
divided differences apply at every prime, and the \(E\)-exchange
uses the chart bound on the derivative through \(d\).

For \(r=p^{\kappa+1}\), a common power of \(z\) belongs to
\(J_0(i;r)\) at all letters. The period-lattice comparison
after inverting \(\tau\) supplies one power \(\tau^b\) taking
the integral lattice of the extension into the standard
level-zero module. Lifting a constant in the underlying
integral splitting and projecting to its letter gives \(\tau^b\)
in the exact ideal at every letter. Modulo \(p\), the ring
\(A/p\) is a rank-one valuation ring and \(z,\tau\) have
positive finite valuation. Thus some power of \(z\) belongs
to \((p,\tau^b)\); raising it to the power \(\kappa+1\) gives
the claimed common multiplier. Suppose all jumps are bounded
above by \(h\) at every letter, and take the least \(B\) with
this property for \(z^B\). At level one the ideals contain
\(z^B E^h\). The identity \(z^{e_K}\in(E,p)\) implies
\(z^{B+e_K(h+\kappa)}\in J_1(i;r)\) for all \(i\), since
each binomial term is a multiple of \(z^BE^h\) or of
\(p^{\kappa+1}\). The descent with no added cost gives the
common power with exponent \(\lfloor(B+e_K(h+\kappa))/p\rfloor\).
Minimality therefore yields
\[
                       (p-1)B\le e_K(h+\kappa).
\]

Finally suppose \(K/\mathbf Q_p\) is unramified with \(p\ge5\)
and that every jump at every letter is at most \((p-3)(s+t)\),
where \(s,t\) are nonnegative integers. Take \(\kappa=s+t\)
and \(h=(p-3)\kappa\). The last inequality gives
\((p-1)B\le(p-2)\kappa\). Since
\((p-1)v_p(B!)\le B\), it follows that
\[
       (p-2)\bigl(B+v_p(B!)\bigr)\le(p-1)B,
       \qquad B+v_p(B!)\le\kappa.
\]
For \(0\le m\le t\), if \(m\le B\) the level-zero lowering
cost is \(B-m+v_p(B!)-v_p(m!)\le\kappa-m\). If \(m>B\),
multiply by \(z^{m-B}\) within the ideal. In either case
\(p^{\kappa-m}z^m\in J_0(i;p^{\kappa+1})\). The case \(m=0\)
removes the modulus by the unit argument. With \(E=z+p\)
the binomial expansion of \(p^s E^t\) now uses only these
exact multipliers. This proves \(p^s E^t\in J_0(i;0)\) for
every letter and each of the three extensions to which the
jump bound applies.%

\paragraph{Exponents and safety at a cut.}
\teamanchor{proof.weighted-fit-cup-walk}%
Use any of the three extensions above, with its allowed letter
sets. A point at \(i\) over a parameter \(p^kc\) has
exponents \(o(a,u)\) if each de Rham form of type \(u\) at
\(\sigma^{-a}i\), evaluated on \(\varphi^{-a}x\), has order
at least \(o(a,u)\). Type \(u\) means that on the original
lattice the form has order at least \(-u\). Equivalently, it belongs
to \(\operatorname{Fil}^{-u}\) of the filtered de Rham dual in that
coefficient factor. Let its depth
\(D(a,u)\) mean that \(gx-x\) has those exponents for every
\(g\in G_K\). We use points in the localized period module of
the comparison, where the exponents and depth test the indicated
vectors before reduction. Write \(i[-a]=\sigma^{-a}i\) and
\[
 (\Phi_q^j o)(a,u)=
   \begin{cases}j,&a<q,\\o(a-q,u),&a\ge q,\end{cases}
 \qquad
 \operatorname{st}_q(a,u)=
   \begin{cases}0,&a<q,\\-u,&a\ge q.\end{cases}
\]
The \hyperlink{proof.weighted-fit-cup-frame}{integral period
comparison} gives the following properties.
Differences of points over the same parameter belong to the
kernel, with the minimum of their two exponent profiles.
On a point of depth \(D\), \((g-1)x/\Delta\) belongs to the
kernel with exponents \(D\). The Frobenius iterate \(\varphi^q x\)
is a point at \(\sigma^q i\), with exponents \(\Phi_q^0 o\) and
depth \(\Phi_q^1 D\). For the latter assertion at \(a<q\),
use the vanishing of \(\varphi^q\Delta\) at \(E_a\) in
\((g-1)\varphi^qx=\varphi^q(\Delta)\varphi^q((g-1)x/\Delta)\).
In the localized period module of the Tate lattice, the
standard level-zero exponents \(1\) at every \(E_a\) imply
that multiplication by \(\tau\) gives an integral \(A\)-vector.

Suppose that a point of the third extension over \(p^{k_3}\)
has exponents \(Z(a,w)\) antitone in the jump \(w\), and that
kernel vectors on the two sides have exponents \(D,D'\) at
the same letter. If for every pair of allowed jumps
\begin{equation}\label{eq:weighted-cup-safe-exponents}
       Z(a,-u-v-1)+D(a,u)+D'(a,v)>0,
\end{equation}
then multiplying either kernel vector by \(\Delta\) gives a
safe pair. To see this, use filtered de Rham bases on both
sides. In a bilinear map, the pullback of a form of type \(s\)
uses only pairs of basis forms with \(u+v\le s\), by the tensor
product filtration. Thus the tensor vector has exponents at
least \(1-Z(a,-s-1)\) for type \(s\), by antitonicity and
\eqref{eq:weighted-cup-safe-exponents}. In the final pairing
to the Tate lattice a third type \(w\) can contribute together
with tensor type \(s\) only if \(w+s\le-1\). The inequality
\(Z(a,w)\ge Z(a,-s-1)\) gives order at least \(1\) on each
term. Hence \(\tau\) sends the paired vector into the integral
Tate lattice, and multiplying by \(z=[\pi^\flat]\) sends it
into Witt vectors with coordinates in \(\mathfrak m_F\).
Reduction of the third pairing and application of \(h\) then
give the claimed safety for \(p^{k_3}b\). Distinct letters
pair to zero, since their Teichm\"uller eigenvalues have unit
difference and the pairing is balanced for the action of
\(\zeta_O\). Thus safety on matching letters gives safety
for sums over all letters.

Let \(\mathcal C\) be a set of cut letters meeting each cycle
and let \(q_i\) be the least positive distance from \(i\) to
a preceding cut. At each cut \(i\) take two points \(x_i,y_i\)
over \(p^{k_1}c,p^{k_2}c'\), with exponents \(o_i,o_i'\) and
depths \(D_i,D_i'\). At each cut also take a third point over
\(p^{k_3}\), with antitone exponents \(Z_i\) in the jump.
For each of the two points at \(i\), allow its own distance
\(r\ge0\) to a cut for use of that third point. For the first
point require, at every \(a,u,v\),
\begin{equation}\label{eq:weighted-cup-walk-base}
 Z_i(a,-u-v-1)+D_i(a,u)+\min(-v,o_i'(a,v))>0.
\end{equation}
For the second point require the interchanged condition.
Designate one side at each cut. If the first is designated,
require also \(o_i\ge\operatorname{st}_{q_i}\) and
\begin{equation}\label{eq:weighted-cup-walk-cross}
 (\Phi_r^0 Z_{i[-r]})(a,-u-v-1)+D_i(a,u)
       +\min\bigl(o_i'(a,v),(\Phi_{q_i}^0 o'_{i[-q_i]})(a,v)\bigr)>0.
\end{equation}
If the second is designated, require the interchanged
condition with its corresponding \(r\). This includes the
case \(r=0\) in which the direct third point serves both
inequalities.

At all letters put \(X_i,Y_i\) equal to the direct points at
the latest cut, transported by Frobenius. The distance is
zero at each cut and is \(q_i\) elsewhere. At a cut \(i\),
\((\varphi X)_i\) and \((\varphi Y)_i\) are the transports
from the preceding cut at positive distance \(q_i\). Away
from the cuts they equal \(X_i,Y_i\). Choose \(W_i=X_i\)
where the first side is designated and
\(W_i=(\varphi X)_i\) where the second is designated, with
\(W_i=X_i=(\varphi X)_i\) off the cuts. Summing gives \(x,w,y\)
with the required constant projections.

The first safety pair in the cochain calculation follows
from \eqref{eq:weighted-cup-walk-base} at the latest cut,
using the first Galois difference divided by \(\Delta\).
At levels before that cut's transport distance the three
orders are \(1,0,0\). The other three safety pairs need
only be tested at cuts. If the first side is designated,
\(W_i-X_i=0\). For \((gW_i-W_i,\ g((\varphi Y)_i-Y_i))\)
use \eqref{eq:weighted-cup-walk-cross}, since the second
difference has the minimum of its two exponent profiles.
For \(((\varphi X)_i-W_i,\ (g-1)(\varphi Y)_i)\) use the
second point's condition \eqref{eq:weighted-cup-walk-base}
at the preceding cut and transport it. At \(a<q_i\) the
orders are \(0,1,0\), since \(o_i\ge\operatorname{st}_{q_i}\).
At \(a\ge q_i\) the same inequality gives \(o_i(a,u)\ge-u\),
so the minimum required for the difference follows from the
\(\min(-u,o)\) in \eqref{eq:weighted-cup-walk-base}.
If the second side is designated,
\((\varphi X)_i-W_i=0\). The pair with \(W_i-X_i\) then
uses the interchanged condition \eqref{eq:weighted-cup-walk-cross},
and the pair with \(gW_i-W_i\) uses the transported first
point's condition \eqref{eq:weighted-cup-walk-base}. At the
levels \(a<q_i\), safety again follows from the order \(1\)
of the transported depth and order \(0\) of the difference
on the designated side. This proves the four safety tests
and hence the scaled cup assertion. A larger exponent
works by bilinearity.

\paragraph{The length of the resulting local quotient.}
\teamanchor{proof.weighted-fit-cup-length}%
Suppose the cup assertion with exponent \(k\) holds for
every \(Y\in\mathcal Q\), every \(M\), every integral pairing
above and every finite cocycle of \(Y\). A tested cocycle
\(a'\in Z_f^1(L_2)\) then satisfies
\(p^ka'\in \mathcal H(L_2)\) by the definition of the
orthogonal module. A fixed \(\mathbf Z_p\)-submodule of finite cocycles
on which the uniform cup assertion holds with exponent zero also
lies in \(\mathcal H(L_2)\).

Write \(R=\operatorname{rank}_O L_2\) and \(F_O=O[1/p]\).
For a finite \(O\)-module \(D_0\) the same normalized
length is \(\operatorname{len}_{\mathbf Z_p}(D_0)/[F_O:\mathbf Q_p]\).
This follows by taking the cardinality of both modules from
the residue fields. If a \(\mathbf Z_p\)-submodule of finite
cocycles of index at most \(p^A\) lies in the cup-orthogonal
part, the normalized length is therefore at most
\(A/[F_O:\mathbf Q_p]\).

For the finite cocycle application, \(Z_f^1(L_2)\) is
\(p^M\)-saturated in the cochains with coefficients in
\(L_2\): division by \(p^M\) preserves the cocycle identity
and the rational finite condition. Hence its reduction
has cardinality \(|O/p^M|^{\operatorname{rank}_O Z_f^1(L_2)}\).
By \eqref{eq:weighted-fit-finite-cocycle-rank}, the ranks for \(L\)
and \(L_2\) sum to \((2+[K:\mathbf Q_p])R\), since the
complementary jumps are \(u\) and \(-u-1\). Both reductions contain all
finite coboundaries. The cup of finite rational classes
vanishes after inverting \(p\), and integral cup vanishes
as well because \(H^2(K,O(1))\simeq O\) is torsion-free.
Reduction gives orthogonality of the two reduced subgroups.
Put \(V=L/p^M L\) and identify its finite Tate dual \(V^D\)
with \(L^\dagger/p^M L^\dagger\) using the inverse-different
trace functional above. By local duality and the Euler
characteristic formula \cite[Theorems~2.1--2.2]{tate-local},
the \(H^1\) pairing is perfect and
\(|H^1(K,V)|=|V|^{[K:\mathbf Q_p]}|H^0(K,V)||H^0(K,V^D)|\).
Each side's coboundary order is the order of its coefficient
module divided by the order of its invariants. Thus the product
of both coboundary orders and \(|H^1(K,V)|\) is
\(|O/p^M|^{(2+[K:\mathbf Q_p])R}\). The two orthogonal
reductions have the orders of full annihilators in finite
cocycles, as used in the finite tuple reduction.

\paragraph{Lifting across thin Frobenius successors.}
\teamanchor{proof.weighted-fit-crystalline-thin-successors}%
Use the \hyperlink{proof.weighted-fit-cup-chart}{Kummer period
coordinates} over a local field \(K/\mathbf Q_p\). Write
\(e_K\) for its ramification index and \(d_K\) for the chart
bound \(d_K=0\) if \(e_K=1\), and \(d_K=v_p(e_K)+1\)
otherwise. Denote Frobenius on letters by \(\sigma\).
Consider one crystalline extension of a trivial lattice by a
crystalline lattice, and include zero in its allowed jumps at each
letter. Suppose all its jumps are at most \(\omega\), and all jumps
at \(\sigma i,\ldots,\sigma^J i\) are at most \(\omega'\). If
\begin{equation}
\label{eq:weighted-fit-thin-successor-cost}
 p^{J+1}\ge 8e_K,\qquad
 k_0\ge
 2Jd_K\omega'+\frac{(2J+4)\omega'}{p-1}
                  +\frac{8e_K\omega}{p^{J+1}},
\end{equation}
then \(p^{k_0}\) lifts every constant at \(i\) to the period module
with the standard exponents of level zero.

Here and below use the
\hyperlink{proof.weighted-fit-cup-lift-ideal}{lifting ideals}
at the fixed modulus \(p^{k_0+1}\). The least exponent \(A\)
such that \(z^A\) belongs to the level-zero ideal at every
letter satisfies \((p-1)A\le e_K(\omega+k_0)\), by the
initial multiplier calculation with global jump bound \(\omega\).

Start with \(z^A\) at \(\sigma^J i\). If a multiplier
\(p^c z^n\) lies in the level-zero ideal at a successor whose jumps
are at most \(\omega'\), multiply by \(E^{\omega'}\) to reach
level one. Exchanging the Eisenstein factors there gives
\(p^{c+d_K\omega'+v_p(\omega'!)}z^{n+\omega'}\).
Descending again costs no additional \(p\)-power and replaces
the exponent by \(\lfloor(n+\omega')/p\rfloor\).
After the \(J\) steps, there is a multiplier \(p^c z^n\)
at level zero at \(i\) with
\[
     c\le J\bigl(d_K\omega'+v_p(\omega'!)\bigr),\qquad
     n\le A/p^J+\omega'/(p-1).
\]
Frobenius transports this multiplier to \(p^c z^{pn}\) at level
one at \(\sigma i\). Descending to exponent zero at \(i\) costs
\(v_p((pn)!)=n+v_p(n!)\le 2n\). Legendre's formula and
\eqref{eq:weighted-fit-thin-successor-cost} bound the total by
\[
\begin{aligned}
 c+2n
 &\le Jd_K\omega'+(J+2)\frac{\omega'}{p-1}
            +\frac{2e_K(\omega+k_0)}{(p-1)p^J}\\
 &\le Jd_K\omega'+(J+2)\frac{\omega'}{p-1}
            +\frac{4e_K\omega}{p^{J+1}}+\frac{k_0}{2}
 \le k_0 .
\end{aligned}
\]
The \(p\)-adic unit argument turns the resulting multiplier
\(p^{k_0}\) modulo \(p^{k_0+1}\) into an exact one.

\subsubsection{Crystalline bounds from the cup calculation}

\paragraph{The small conductor-dividing places.}
\teamanchor{proof.weighted-fit-small-ramified-cup}%
Fix an actual place \(v\mid\ell\) with \(\ell\mid N_1d\) and
\(p=\ell\le Q\). The fixed block \(L\) is the row of rank \(r'\)
or a scalar Tate block. For any allowed \(Y\), the two finite
cocycles and the pairing modulo \(p^M\), use the three extensions
from the \hyperlink{proof.weighted-fit-cup-chart}{cup calculation}.

Keep the letters and Frobenius order of the
\hyperlink{proof.weighted-fit-crystalline-chart}{actual completion}.
Put \(b_*=B+\delta\), \(g_*=G+\delta\), \(V=W=4t\),
\(\eta_0=2G\), \(D=9G\), and \(J=J_\ell\).
At letter \(i\) write \(\beta_i=b_*\) if it is thick,
and \(\beta_i=g_*\) otherwise. The common thick sign over \(v\)
lets us designate one side as the negative side at every letter,
and one as the positive side. Their allowed jump sets are in
\[
 [-\eta_0,\eta_0]\cup[-\beta_i-V,-\beta_i],
 \qquad
 [-\eta_0,\eta_0]\cup[\beta_i,\beta_i+V],
\]
respectively. Thin jumps are included in the low interval even
in a letter fibre that also contains a thick reading.
With \(W_0=\eta_0\) and far width \(V\) in
\eqref{eq:weighted-fit-third-window}, all three jump sets
are bounded above by \(\beta_i+D\), since \(D\ge V+4\eta_0\).

Use the \hyperlink{proof.weighted-fit-crystalline-cuts}{cuts with
\(J\) thin successors}. Write \(l_i\le2J+1\) for the least
positive backward distance to a cut.

At every cut use \eqref{eq:weighted-fit-thin-successor-cost}
on the three extensions with \(\omega=2b_*\),
\(\omega'=2D\) and \(k_0=16(J+1)K_\ell\).
Indeed \(\beta_i+D\le2b_*\) everywhere and
\(g_*+D\le2D\) on thin successors. The
\hyperlink{proof.weighted-fit-crystalline-budget}{small-prime
inequalities} give \(p^{J+1}\ge8e_K\),
\(2e_Kb_*\le p^{J+1}K_\ell\), and
\[
 4\bigl(J+1+d_K+\lfloor\log_p(2b_*)\rfloor\bigr)D\le K_\ell.
\]
Using \(p-1\ge1\), the cost on the right side of
\eqref{eq:weighted-fit-thin-successor-cost} is at most
\((2J+10)K_\ell\le k_0\). Thus all three extensions give
points over \(p^{k_0}\) times the respective constants,
with standard exponents and the same Galois-difference depth
\(-u\) on jump \(u\) at every level.

For the first two points raise the depth at level \(a\) to
\(-u+C_a\), where
\[
  A_a=\eta_0\,\mathbf1_{a\le 2J},\qquad
  C_a=\eta_0\,\mathbf1_{a\le 4J+1}.
\]
Here use the \hyperlink{proof.weighted-fit-cup-depth}{integral
depth operators}. At each affected level the required integers
lie in two intervals of radius \(D\), centred at zero and at
the signed opposite of the far centre of the jump window at
\(\sigma^{-a}i\). They have absolute value at most \(2b_*\).
Their total cost at that level, with the cost of zero
defined using \(v_p(0)=0\), is at most
\[
 (4D+2)\bigl(\lfloor\log_p(2b_*)\rfloor+d_K+3a\bigr)
   \le 18K_\ell .
\]
The last inequality uses \(D\ge1\) and \(a\le4J+1\).
The sum over at most \(4J+2\) levels is at most
\(72(J+1)K_\ell\). Hence both points can be taken over
\(p^{25k_0}\) times the corresponding constants. Keep the third
point over \(p^{k_0}\) with exponents and depth \(-w\)
on its jump \(w\).

For the \hyperlink{proof.weighted-fit-cup-walk}{Frobenius passage
between cuts}, the negative and positive points at cut \(i\)
have exponents at least
\[
 o_-(a,u)=\max\{\operatorname{st}_{l_i}(a,u),-u-A_a\},
 \qquad
 o_+(a,v')=-v'-A_a,
\]
using the standard profile \(\operatorname{st}_l\) of the walk.
The improved exponent once the depth
has been raised is \(-u+C_a\) if \(u<0\), and
\(\min(0,-u+C_a)\) if \(u\ge0\). On the negative-far side
any nonnegative jump is at most \(\eta_0\). When \(a<l_i\)
we have \(A_a=C_a=\eta_0\), so the improved exponent is at
least \(\operatorname{st}_{l_i}(a,u)=0\) in that case as
well. For \(a\ge l_i\) it is at least \(-u\). These facts
give both displayed exponents.

In the third point take \(w=-u-v'-1\), so its exponent is
\(u+v'+1\), an antitone function of \(w\). For each of
the two sides, add its depth to this third exponent and
the minimum of the exponent of the other side and that
side's standard exponent \(-\text{jump}\).
The result is at least \(1+C_a-A_a\ge1\).
Let the negative side lead the passage, since it retains
\(\operatorname{st}_{l_i}\). For its additional
inequality replace the other side's standard exponent
by its exponent transported from the preceding cut.
When \(a<l_i\), the transported exponent is zero and
\(o_+(a,v')=-v'-\eta_0\le0\). When \(a\ge l_i\), the
transported exponent is \(-v'-A_{a-l_i}\). Both required
lower bounds follow from
\[
 C_a\ge A_a,\qquad C_a\ge A_{a-l_i}\quad(a\ge l_i),
\]
the second since \(l_i\le2J+1\). In all comparisons the
third point is taken at the cut itself. The walk permits
either original side to lead. Graded symmetry in cohomology
and bilinearity also allow the scaling power to be placed
on the tested cocycle of \(L^\dagger\).

The three exponents add to \(51k_0\le k_\ell=10^4K_\ell(J+1)\),
so \(p^{k_\ell}\) annihilates the cup-orthogonal quotient at \(E_v\).

\paragraph{The two sizes at large unramified primes.}
\teamanchor{proof.weighted-fit-large-two-sizes}%
Fix the actual unramified \(E_v/\mathbf Q_p\), where \(p=\ell>Q\)
and \(\lambda_\ell\ge H^3\). Write
\[
 b=B+\delta,\qquad g=G+\delta,\qquad W_1=W+4\eta,
 \qquad k=K_\ell,\qquad \beta_i\in\{g,b\}.
\]
Use the opposite windows at the letters of the chart constructed
above, with far width \(W\) and low half-width \(\eta\).
We use the point notation of
\hyperlink{proof.weighted-fit-cup-depth}{the depth calculation}.
In this paragraph \(E\) denotes the chart's polynomial \(z+p\),
and \(i_{-a}\) is the letter \(a\) Frobenius steps before \(i\).
By \eqref{eq:weighted-fit-third-window} with \(W_0=\eta\),
all three sets of jumps are bounded above by \(\beta_i+W_1\).

Put
\[
 \begin{gathered}
 q=\lfloor b/p\rfloor,\qquad
 s_i=\begin{cases}\max(0,q-7k)&\beta_{\sigma i}=b,\\
                    0&\beta_{\sigma i}=g,\end{cases}\\
 s_* =q+12k,\qquad C=g+W_1,\qquad D=2(b+W_1).
 \end{gathered}
\]
Take \(i\) as a cut when \(s_i<\beta_i\).
The inequalities in the allowance calculation give
\[
 \begin{gathered}
 b<kp^2,\qquad 2g<kp,\qquad W_1\le k,\\
 C\le(p-1)k,\qquad
 \beta_i+W_1\le(p-3)s_*,\qquad D\le4kp^2.
 \end{gathered}
\]
For the penultimate inequality use \(b<pq+p\), \(q<kp\),
\(W_1\le k\), and \(p\ge7\) in
\((p-3)(q+12k)-pq=12k(p-3)-3q\).
We also have \(s_i+W_1\le pk\) and
\(\beta_i+s_i+W_1\le D\).
Every thick letter is a cut, and the predecessor of every thin
letter is a cut. Thus the distance \(l=l(i)\) to the nearest
strict predecessor cut is either \(1\) or \(2\), including on
Frobenius orbits of length one or two.

Let \(L_p=\lfloor\log_p D\rfloor\), \(\Delta=4k\) and
\(\kappa_*=120k+24L_p+1\).
At any cut on each of the three sides, \(p^{\kappa_*}E^{s_i}\)
kills the cokernel at level zero. If the successor is thick,
\(s_i+\kappa_*\ge s_*\) because \(s_*-s_i\le19k\). Apply
the unramified calculation of
\hyperlink{proof.weighted-fit-cup-lift-ideal}{the lifting ideals}.
If the successor is thin, \(s_i=0\) and the
\hyperlink{proof.weighted-fit-crystalline-thin-successors}{thin-successor calculation}
with one successor uses \(D\) and \(C\), and its bound is
\[
 6C/(p-1)+8D/p^2\le 38k<\kappa_* .
\]
Choose the third point at each cut over \(p^{\kappa_*}\cdot1\)
with orders \(z_i(0,w)=-w-s_i\) and \(z_i(a,w)=-w\) for
\(a\ge1\). These orders are antitone in \(w\).

\emph{Lifts for the two-letter gap.}
\teamanchor{proof.weighted-fit-crystalline-long-gap}%
Take \(l=2\), \(p\ge7\), and \(D\le p^l\Delta\).
By the quantitative clause of the
\hyperlink{proof.weighted-fit-cup-radius}{crystalline frame},
choose a finite family of points of standard orders of level \(l\)
and depth at least \(D\) at level zero whose span contains the
\(p^{4\Delta}\)-multiple of that standard module. For a standard
point \(y\), express \(p^{4\Delta}y\) in this family and expand its
scalar coefficients in \(E=z+p\) using \(\Lambda[[z]]=\Lambda[[E]]\),
where \(\Lambda=W(\mathbf F_{p^{f_v}})\). This gives
\[
 p^{4\Delta}y=\sum_{a=0}^{N}E^a\xi_a+E^{N+1}y_{N+1}
\]
with the remainder of standard orders. The coefficients \(\xi_a\)
are \(\Lambda\)-linear combinations of the same points, so they
have standard orders and depth at least \(D\) at level zero.
The chart group fixes \(\Lambda\).

If \(y\) has extra order \(d(u)\le D\) at level zero, then
\(\xi_N\) has order \(D\) there on \(d(u)>N\).
For the constant term reduce the expansion modulo \(E\)
on the indicated jump. In the truncated de Rham value of an
almost invariant coefficient, the positive-order part must vanish
modulo \(t^D\) by the fixed period calculation of
\hyperlink{proof.weighted-fit-cup-depth}{the improved-order rule}.
Thus an order of at least one improves to \(D\).
Subtract the coefficient
and divide by \(E\). This lowers \(d(u)\) by one at level zero
and leaves the constraints at every higher level intact. Repeat
through \(N\). The same argument applies to the projection of
the expansion into the trivial quotient.

Suppose now that \(E^{s_*}\) kills the cokernel at \(i\), that
\(p^{\kappa_*}\) kills it at \(i_{-l}\), and that all jumps on
the side being lifted are at most \(C\) between these two letters,
including \(i\) and excluding \(i_{-l}\). Start with a point over
\(c\) at \(i\) with orders \(-u-s_*\) at level zero and \(-u\)
above. Multiply it by
\[
 F(E)=E^{s_*}\prod_{a<l}\bigl((E-p)^{p^a}+p\bigr)^C .
\]
This is monic of degree \(N=s_*+C\sum_{a<l}p^a\). The new
orders are at least \(C-u\) below \(l\) and \(-u\) above, so
the point is standard of level \(l\). If \(N<D\), the
\(N\)-th coefficient of its expansion, after multiplication
by \(p^{4\Delta}\), has order \(D\) at level zero for
\(u<-N\). In the standard module of the trivial quotient, the
projection of each \(\xi_a\) is constant modulo \(E^D\) by its
depth at level zero and monic division. Compare the coefficient
of \(E^N\) with that of \(p^{4\Delta}F(E)c_i\). Since \(N<D\) and
\(F\) is monic, the difference between the projection of \(\xi_N\)
and \(p^{4\Delta}c_i\) is a multiple of \(E^D\) in that module.
Divide by \(E^D\) there and lift \(p^{\kappa_*}\) times the quotient
using the lifting ideal transported by \(\varphi^l\) from
\(i_{-l}\). Multiplying the lift by \(E^D\) gives order and depth
at least \(D\) at level zero and preserves the standard orders at
all other levels. Subtract it from \(p^{\kappa_*}\xi_N\).
The resulting point over
\(p^{\kappa_*+4\Delta}c_i\) has depth \(D\) at level zero,
\(0\) at \(0<a<l\), and \(-u\) above. Its orders are at
least \(D\) at level zero for \(u<-N\) and standard of level
\(l\) elsewhere. All terms are in the localized Kisin
module, so the removal of the error is an exact lift.%

\emph{Depth choices and the cup.}
For each cut \(i\), call the side with negative far sign at \(i\)
the leading side. Set \(A_a=\eta\) for \(a\le2\) and \(A_a=0\)
for \(a>2\). Use orders \(-u-A_a\) on the other side and
\(\max(\operatorname{st}_{l}(a,u),-u-A_a)\) on the leading
side, with \(l=l(i)\).

First consider the ordinary point on either side at \(i\).
The cut supplies an initial lift with orders and depth
\(-u-s_i\) at level zero and \(-u\) above. Raise its depth to
\[
 d_i(a,u)=-u+\eta\,\mathbf 1_{a\le5}+s_i\mathbf 1_{a=0}.
\]
At level zero the steps are within \(s_i+W_1\) of \(0\)
or the negative of the far center of that side. At levels
\(1,\ldots,5\) the radius is \(W_1\). On the nonzero integers in an
interval of radius \(pk\) in \([-D,D]\), the sum of \(v_p(n)\) is at most
\(2pk/(p-1)+L_p\), by counting the multiples of each \(p^h\).
For the two intervals at any level use \(8k+2L_p\) as a bound.
The extra cost \(3a\) per step at positive levels is at most
\(90k\) at each level, since there are at most \(4W_1+2\)
possible steps. Each of the six levels therefore costs at most
\(98k+2L_p\), and
\(\kappa_*+4\Delta+6(98k+2L_p)\le25\kappa_*\).
This bound pays for the ordinary point and for the additional
steps of the gap point below.

The improved orders of the ordinary point supply the prescribed
nonleading orders. At level zero, if the initial order is
nonpositive, \(s_i<\beta_i\) excludes a far negative jump, and
then \(-u-\eta\le0\). At higher levels the initial order is
\(-u\). If all letters from \(i_{-(l-1)}\) through \(i\) have
the same sign, the leading side has \(u\le\eta\) at all levels
below \(l\). Its improved orders then supply zero below \(l\)
and \(-u\) at levels \(a\ge l\).

The sole remaining case for the leading side has \(l=2\)
and opposite signs at \(i\) and \(i_{-1}\).
The noncut \(i_{-1}\) is thin and is followed by the thick
letter \(i\). It follows that \(s_{i_{-2}}=0\) and
\(g+7k\le q\). On the leading side the jumps at \(i\) are
at most \(\eta\) and those at \(i_{-1}\) are at most \(C\).
The \hyperlink{proof.weighted-fit-cup-lift-ideal}{unramified lifting-ideal
estimate} gives the exact multiplier \(E^{s_*}\) at \(i\), taking
exponents \(0,s_*\). At each letter \(j\) all its upper jumps are
at most \(\beta_j+W_1\le(p-3)s_*\).
The preceding construction applies with \(l=2\), since
\[
 s_*+C(1+p)\le(p+2)q-(6p-6)k<pq\le b<D .
\]
The strict inequality uses \(q<kp\) and \(p\ge7\).
Thus the far negative jumps at \(i\) are \(u<-N\).
Raise the depth to \(D\) at \(a=0\), \(3\eta\) at \(a=1\),
and \(-u+3\eta\,\mathbf1_{a\le5}\) for \(a\ge2\).
The new steps at level one are near zero, and those at
levels two through five are within \(W_1\) of the same
centers as for the ordinary points. The improved orders give
the required leading orders. At \(a=0\) the coefficient
argument gives the order on negative far jumps, and the order
is at least zero on low jumps. At \(a=1\) all leading
jumps are \(\ge-\eta\), so order zero suffices there.
From level two on the required order is \(-u\).
Multiply each point by the remaining power to put both sides
over \(p^{25\kappa_*}\) times their constants.

To verify the strict inequalities of
\hyperlink{proof.weighted-fit-cup-walk}{the Frobenius walk},
write \(w=-u-v-1\).
For a comparison at the same cut, the other order in the
minimum with \(-v\) is at least \(-v-A_a\).
The ordinary depth therefore gives a sum at least \(1\).
For the gap depth, at \(a=0\) the sum is at least
\(D+u+1-s_i-\eta>0\) by \(-u\le b+W\). At \(a=1\)
it is at least \(u+2\eta+1>0\) by \(u\ge-\eta\).
At higher levels it is again at least \(1\).
For the leading comparison with the preceding cut in the
ordinary case use the third point at \(i\). Below \(l\),
the moving side has \(v\ge-\eta\), which gives
\(\min(-v-A_a,0)=-v-A_a\). At \(a\ge l\) the two
moving orders are bounded below by \(-v-\eta\) if
\(a\le l+2\), and by \(-v\) otherwise. The extra \(\eta\)
in the ordinary depth covers these levels. In the gap case
use the third point from \(i_{-2}\), whose shift is zero.
At level zero its transported order is zero and the
moving orders have minimum at least \(-v-\eta\), as
\(v\ge-\eta\). The sum is at least \(D-v-\eta>0\).
At level one the moving jumps have \(v\le\eta\), so the
minimum of the moving order and zero is at least \(-2\eta\).
With depth \(3\eta\) the sum is positive. From level two on the
transported third order is \(-w\), and the additional
\(3\eta\) in the gap depth covers both moving orders
until both become standard. The walk gives the cup bound with
exponent \(51\kappa_*\) for every pair of crystalline cocycles and
every finite pairing.
Since \(W_1\le b\), \(L_p\le\lfloor\log_p(2b)\rfloor+1\).
With \(k\ge1\), the exponent is bounded by
\[
 51\kappa_*\le10^4 k\bigl(\lfloor\log_p(2b)\rfloor+1\bigr)
 \le 10^4K_\ell m.
\]
For the last inequality use \(2b\le4B\) and
\(\log_p(4B)\le\log_2(4B)<m\).

\paragraph{The loss from low jumps at large unramified primes.}
\teamanchor{proof.weighted-fit-large-few-low}%
Keep \(p=\ell>Q\), now with \(\lambda=\lambda_\ell<H^3\).
Let \(A=2(\lambda+1)\), and keep \(\eta,W,\beta_i\) from
the actual jump windows. The factorial gives \(p A>4B\)
and \(p>2B/H^3>9G\). Since \(A\le2H^3\), the scale
inequalities give
\[
 \beta_i+W+\eta\le(p-3)A,\qquad 6(A+\eta+W)<\beta_i .
\]
Indeed \((p-3)A>4B-6H^3\), and
\(\beta_i+W+\eta\le B+\delta+W+\eta<2B\).
No nonzero multiple of \(p\) is within \(6(A+\eta+W)\)
of \(0,\beta_i,-\beta_i\).
Near 0 or the thin center the absolute value is less than \(p\).
Near the thick center the absolute value belongs to
\((B-30H^3,B+30H^3]\), since
\(\delta<\eta\) and \(6(A+\eta+W)+\delta<30H^3\).
One multiple there would contribute at least \(H^3\) to \(\lambda\).

Write \(T\) for an arbitrary crystalline side in the original
class and \(S\) for the side with the actual tested dual lattice.
The far sign on \(S\) is \(\epsilon_i\). By
\eqref{eq:weighted-fit-third-window} with \(W_0=\eta<\beta_i\),
the third jumps lie within \(2\eta+W+1\) of \(0,\pm\beta_i\),
and all three jump sets are bounded above by \(\beta_i+W+\eta\).
In particular \(E^A\) kills the level-zero cokernels of all three sides by
\hyperlink{proof.weighted-fit-cup-lift-ideal}{the unramified lifting calculation}.

Write \(r(t)\) for the orders \(t-u\) at level zero and
\(-u\) at higher levels, with \(u\) the jump under test.
An initial point over any constant at a letter has orders and
depth \(r(-A)\). The depth can be raised with cost zero
to \(r(2A+\eta)\) on \(T\) or \(S\), and to \(r(A)\) on the
third side. Every step is at level zero, and is in the
three neighborhoods just considered. The unramified step
cost is \(v_p(n)\) at level zero with the cost at \(n=0\)
defined as zero. By the improved-order rule, a point of
depth \(r(2A+\eta)\) obtained in this way on either side has
level-zero order
\[
 o_0(u)=
 \begin{cases}
   2A+\eta-u & u<-A,\\
   \min(2A+\eta-u,0)& u\ge-A .
 \end{cases}
\]
The third side, when deepened to \(r(A)\), has antitone
order \(z_0(w)=A-w\) for \(w<-A\) and
\(z_0(w)=\min(A-w,0)\) otherwise.
In particular \(o_0(u)\ge-u-A\), with
\(o_0(u)\ge-u\) on the far jumps, and \(z_0(w)\ge-w-A\).

\emph{Two cases of zero defect.}
Suppose first that the allowed jumps on both sides miss
\([-A,0)\). Then \(o_0(u)\ge-u\) on both sides. All letters
are cuts separated by one step. At a cut the side with
negative far sign leads and has \(u\le\eta\), so its level-zero
orders are also nonnegative. Leave the third point at
orders \(r(-A)\). The same-cut depth inequality at level zero
has sum at least \(A+\eta+1\), using \(w=-u-v-1\).
For the comparison with the previous cut, use the third
point at the present cut. The moving side's level-zero order
has minimum at least \(\min(-v,0)\) with the shifted
order from the preceding cut. Since its present jumps satisfy
\(v\ge-\eta\), the sum is at least \(A+1\). At higher
levels all bounds are the standard ones and the sum is at least
\(1\). Thus the walk gives orthogonality at exponent zero.

\teamanchor{proof.weighted-fit-tate-exactness}%
For a parameter \(c\) of the tested dual Tate block \(S\),
pull back its extension along \(\mathbf Z_p\to C,\ 1\mapsto c\),
where \(C\) is the trivial parameter lattice. The pullback is
crystalline with jumps in \([-\eta,0]\), which are weights in
\([0,\eta]\) in the source convention. Its Kummer evaluation
therefore surjects onto the unit
\cite[Theorem~3.14 and Remark~3.15(1)]{cgm-integral}. Map a lift of \(1\)
to the original module and project to each letter. This gives
a lift of \(c\) with orders and depth \(r(0)\). Raise the depth to
\(r(2A+\eta)\) with cost zero. Transport the point from the
previous letter by Frobenius. This gives depth \(1\) at
level zero and \(2A+\eta-v\) at level one. Raise the level-zero
depth to \(2A+\eta-v\) by steps near zero, again with cost zero.
Use these points on \(S\), with orders \(0\) at level zero
and \(-v\) above, and with depth \(2A+\eta-v\) at levels zero
and one and \(-v\) above. Use the preceding points on
\(T\) and a third point of orders \(r(-A)\) at each cut.
Now \(S\) leads at every letter. For the same-cut comparison
at level zero the \(T\)-depth sum is at least
\(A+\eta+v+1\ge A+1\), and the \(S\)-depth sum is at
least \(\eta+1\) since the \(T\)-order is at least \(-u-A\).
Above level zero the sums are at least \(1\).

When comparing the \(T\) points across one step, use
the third point at the current letter if the \(T\)-far
sign is positive there. Then \(u\ge-\eta\). At level
zero the moving order is at least
\(\min(o_0(u),0)\ge-u-A-\eta\), so its sum with the
third order and \(S\)-depth is at least \(1\).
At level one the third order is standard and the moving
order is at least \(-u-A\).
If the \(T\)-far sign is negative, use the third point from
the preceding letter. At level zero this gives order zero
and \(u\le\eta\), so the sum is at least \(A-v>0\).
At level one the transported third order is \(-w-A\), and
the moving order is at least \(-u-A\), giving a sum
at least \(\eta+1\). Above level one the orders and depths
are standard. This proves orthogonality at exponent zero
on the one-sided dual block.%

\emph{The price of increasing a single order.}
\teamanchor{proof.weighted-fit-large-jump-colength}%
We use the following basis choice here and for the determinant test.

\begin{lemma}[Integral coordinates from a maximal minor]
\label{lem:weighted-integral-maximal-minor}
Suppose a finite family of vectors spans a space of dimension \(d\)
over a nonarchimedean valued field. In a fixed basis choose \(d\)
of the vectors whose determinant has largest absolute value.
The chosen vectors form a basis, and each vector in the family
has coordinates in the valuation ring in that basis.
\end{lemma}

\begin{proof}
A nonzero determinant exists by spanning. Cramer's rule expresses
the coordinates as determinants with one vector replaced, divided
by the chosen determinant. Their absolute values are at most one.
In dimension zero use the empty basis.
\end{proof}

For a fixed letter \(i\), let \(m_i(u)\) be the sum of the
multiplicities of jump \(u\) over the coefficient embeddings
on that letter. The following relation applies to both the
kernel and the extension lattice.
Suppose \(c_a(u)<c_a(v)\) for every jump \(v<u\) at \(i_{-a}\).
Among \(f_v m_{i_{-a}}(u)+1\) localized points of orders \(c\)
there is a \(\mathbf Z_p\)-linear combination with one coefficient
one which splits as the sum of a point whose orders are raised
by one at level zero and a point whose order is raised by one
only at \((a,u)\).

To see this, use a basis of leading forms for jump \(u\)
modulo forms of smaller jump at \(i_{-a}\).
The number of forms is at most \(m_{i_{-a}}(u)\).
Evaluating \(\varphi^{-a}\) of the points and removing the
power \(t^{c_a(u)}\) gives a matrix over \(B_{\rm dR}^+\).
Its rows modulo the de Rham parameter span a space over
\(C_p\) of dimension at most \(m_{i_{-a}}(u)\). Apply
Lemma~\ref{lem:weighted-integral-maximal-minor} to this row
space and lift the integral coefficients to \(A_{\inf}\)
and apply \(\varphi^a\) so that the evaluation at level \(a\)
reads the chosen lifts. The residual point has gained the
single order at \((a,u)\). Forms of smaller jump have
already gained that order by the strict inequality for
the exponents. Apply the
\hyperlink{proof.weighted-fit-cup-retraction}{order-preserving coefficient retraction}
to make the coefficients lie in \(\Lambda[[z]]\).
It fixes the localized points and preserves the orders
of their residual points. Modulo \(E\), each coefficient
is in \(\Lambda\). The corresponding vectors of
remainders lie in at most \(m_{i_{-a}}(u)\) copies of
\(\Lambda\), each of \(\mathbf Z_p\)-rank \(f_v\).
Take a relation over \(\mathbf Q_p\) between these vectors
and divide by a coefficient of least valuation to get the
stated primitive relation. The remaining multiples of \(E\)
give the summand with all level-zero orders raised by one.%

Let \(D_i(c)\) be the constants at \(i\) that admit
points of depth \(c\) and of orders at least \(r(0)\).
Assume \(c_b(v)\ge-v\) at every level \(b\) and jump \(v\).
Fix \((a,u)\) with \(c_a(u)<c_a(v)\) for every jump \(v<u\)
at \(i_{-a}\), and let \(c'\) be obtained by raising only
\(c_a(u)\) by one. If no multiple of \(p\) is strictly between
\(c_0(v)\) and \(c_0(v)+p^a\) for each jump \(v\) at \(i\),
then
\[
 \operatorname{length}_{\mathbf Z_p}
       \bigl(D_i(c)/D_i(c')\bigr)
 \le f_v m_{i_{-a}}(u)\bigl(v_p(c_a(u))+3a\bigr).
\]
Here the constants are read in the trivial quotient of
the side. To prove the inequality, let \(X_c\) be the
points defining \(D_i(c)\) and \(M_c\) the kernel points
of orders \(c\). The constant quotient is a quotient of
\(X_c/(X_{c'}+M_c)\). The single step operator gives
\(p^{v_p(c_a(u))+3a}\) times any element of this group equal to
zero. It raises the depth and differs from the indicated
scalar multiplication by a point of \(M_c\), which has no pole.

Take \(f_v m_{i_{-a}}(u)+1\) lifts of elements killed by
\(p\) in \(X_c/(X_{c'}+M_c)\). For each, write its
\(p\)-multiple as a sum of a point of depth \(c'\) and a
kernel point of orders \(c\). Apply the primitive relation
to the kernel points. For the resulting combination \(x\)
of the lifts, \(p x-w\) is of depth \(c'\), where
\(w\) is over zero and has orders \(c\) raised by one
at level zero. An operator \(J\) of cost zero raises
this level-zero depth from \(c_0(v)+1\) to \(c_0(v)+p^a\).
The steps avoid multiples of \(p\) by hypothesis.
The improvement rule gives order \(c_0(v)+p^a\) for
\(Jw\) at level zero. If \(c_0(v)+1>0\) use the positive
initial order, and otherwise the interval avoids zero
and \(c_0(v)+p^a\le0\). Thus \(Jw=E^{p^a}w'\)
with \(w'\in M_c\). On this unramified chart
\(E^{p^a}=E_a+p r\) for \(r\in\Lambda[[z]]\). Put
\(y=rw'-(Jx-x)\in M_c\). Then
\[
 p(x-y)=J(px-w)+E_a w'.
\]
The first summand keeps depth \(c'\), since a cost-zero
operator differs from the identity by a kernel point of
the input depth. The second has orders at least \(c'\),
so its Galois differences also have depth \(c'\).
No \(E_b\) divides \(p\). It follows that \(x-y\) has depth
\(c'\) and still has no pole. This is a primitive relation
on the \(p\)-torsion quotient. Its dimension is therefore
at most \(f_v m_{i_{-a}}(u)\). Filtering a module killed
by \(p^q\) by the kernels of successive powers gives length
at most \(q\) times that dimension. This proves the estimate
also when the individual point modules have infinite length.

When raising several orders at one level to an antitone
target, raise the smallest jump whose current order is still
below its target. Each lower jump is already at least its own
target, which is at least the target at the chosen jump. This
gives the strict inequality needed for each one-step estimate.
Orders at the other levels may be lowered after this
calculation without adding to the length.%

\emph{The colength of the useful constants.}
Apply the calculation to the universal side on
\(Z_f^1(S)\) that sends each parameter to its own cocycle.
Set
\[
 n_i=f_v\sum_{|v|\le\eta}m_i(v),\qquad
 r_i=f_v\sum_v m_i(v)
\]
for the kernel lattice \(S\).
All constants have points of depth \(r(2A+\eta)\) and
orders at least \(r(-\eta)\) by the initial calculation.
Indeed negative far jumps are below \(-A\).
Also \(p^A\) times every constant has a point of depth
\(r(2A+\eta)\) without a pole, by starting with the
cokernel killer \(p^A\) and then making the free steps
from \(r(0)\).

Remove the pole in stages \(r(t)\) to \(r(t+1)\) for
\(-\eta\le t<0\). The quotient of projected constants at
each stage is killed by \(p^A\).
Lift any \(f_v m_i(t)+1\) constants, in particular
representatives of elements of the \(p\)-torsion in the
stage quotient, to points with orders \(r(t)\) and
the assigned depth. The primitive relation for the extension
lattice gives a combination that gains the order at the jump
\(t\) at level zero. Its other summand
gains all level-zero orders, and hence also gains at \(t\).
On jumps \(v<t\) the original order \(t-v\) is already
positive, so the depth improves it to \(2A+\eta-v\).
For \(v>t\), the required \(t+1-v\le0\) follows by the
same improvement rule and the assigned depth.
Thus the combination has orders \(r(t+1)\) and retains
depth \(r(2A+\eta)\). The extension by the trivial
parameter has the same multiplicity at \(t<0\) as its
kernel. The resulting primitive relation on the projected
quotient bounds the dimension of its \(p\)-torsion by
\(f_v m_i(t)\). If \(t\) is absent there is no order to
raise and the same argument gives zero loss. The length of
this stage is at most \(A f_v m_i(t)\).
Consequently \(D_i(r(2A+\eta))\) costs at most \(A n_i\)
in colength.

If \(\epsilon_i=1\), retain this depth. If \(\epsilon_i=-1\),
take the least multiple \(N_i\) of \(p\) at least
\(\beta_i+W+2A\). First impose depth \(N_i\) at level
zero, using the single-depth estimate at \(a=0\). Lower any initially
stronger bound to \(N_i\). All these level-zero depths still exceed
or equal \(-v\) since \(N_i\ge\beta_i+W+2A\).
The hypothesis excluding multiples in an open interval
of length \(p^0=1\) is automatic. On a far negative jump
the steps \([2A+\eta-v,N_i)\) cost zero. A divisible
integer there would be at most \(N_i-p\), hence would
be nonzero and within \(6(A+\eta+W)\) of \(\beta_i\).
On a low jump the cost is at most \(v_p(N_i!)\le A+1\).
Indeed \(N_i<\beta_i+W+2A+p\le(p-1)A+p\), so integrality
gives \(N_i\le(p-1)(A+1)\) and the bound follows by
Legendre's formula.
The cost is at most \((A+1)n_i\).

Next raise the depth at level one to
\[
 W+1-v+2A\mathbf{1}_{|v|\le\eta}
\]
and lower the level-zero depth to \(\beta_i+W+2A\).
The hypothesis on multiples for the single-depth estimate
at \(a=1\) holds because \((N_i,N_i+p)\) contains no
multiple of \(p\). The new depth at level one is
antitone on the jump set. A crossing from a far negative
jump to the low window changes \(-v\) by more than \(2A\).
All steps are within the prescribed three neighborhoods at
\(i_{-1}\), so each has cost \(3\), including the step at
zero if present. They cost at most
\(3(W+1)r_{i_{-1}}+6A n_{i_{-1}}\).
Thus in either sign the final constants with no pole
have colength at most
\[
 (2A+1)n_i+3(W+1)r_{i_{-1}}+6A n_{i_{-1}} .
\]
Intersect the inverse images in \(Z_f^1(S)\) of these
spaces of constants at all letters. Denote the result by
\(V\). The predecessor permutes the letters, so the length
of the quotient by \(V\) is at most
\[
 11\sum_i\bigl((A+1)n_i+(W+1)r_i\bigr).
\]
The construction of \(V\) uses only \(S\) and its jump windows,
so it works for every choice of \(T\) and every finite pairing.%

\emph{The cup bound on \(V\).}
Use all letters as cuts, and take the \(T\) points of
depth \(r(2A+\eta)\) and the third points with orders
\(z_0(w)\) at level zero and \(-w\) above.
For \(d\in V\), the chosen \(S\) points have the two
depths just computed. Their orders may be taken as \(-v\)
at all levels, except that when \(\epsilon_i=-1\) the
level-zero order can be taken as \(\max(0,-v)\) by the
improved-order rule. At the same cut the inequalities
at level zero for the \(T\) and \(S\) depths give
respectively lower bounds \(A+\eta+1\) and \(\eta+1\)
when the corresponding depth is \(r(2A+\eta)\).
When the \(S\) depth at level zero is \(\beta_i+W+2A\),
the same-cut lower bound there is
\(\beta_i+W+v+1\ge1\). At higher levels the assigned
depths are at least the standard orders, giving sums
at least \(1\).

When \(\epsilon_i=1\), the \(T\) side leads. Its
jumps at level zero are \(\le\eta\) and its orders are
nonnegative there. Use the third point at the current
cut. The moving order at level zero is at least
\(\min(-v,0)\) with \(v\ge-\eta\), giving a sum at least
\(A+1\). Above level zero the sums are at least \(1\).
When \(\epsilon_i=-1\), the \(S\) side leads at \(i\).
Use the third point transported from \(i_{-1}\).
At level zero its order is zero, the \(T\) move has order
at least \(\min(-u-A,0)\), and \(u\le\beta_i+W\).
The sum is at least \(A\).
At level one the three orders in the inequality are
\[
 z_0(-u-v-1),\qquad
 \min(-u,o_0(u)),\qquad
 W+1-v+2A\mathbf{1}_{|v|\le\eta}.
\]
If \(v\) is low, use the lower bounds \(-w-A\) and
\(-u-A\) for the first two terms. If \(v\) is far and
\(u\) low, \(|w|>A\) so \(z_0(w)=A-w\), on either branch
of the definition. The sum is again at least \(W+2\).
If both are far, \(|w|\le W+1\)
gives \(z_0(w)\ge-w-(W+1)\), and the moving order is at
least \(-u\). The resulting sum is at least \(1\).
Above level one the orders are standard with sum \(1\).
The Frobenius walk now gives cup products that are
coboundaries with exponent zero for every integral \(T\)
and every finite pairing on the indicated lattices.

It follows that \(Z_f^1(S)/V\) surjects onto the cup-orthogonal
quotient on the tested dual row as a \(\mathbf Z_p\)-module.
Each coefficient embedding
contributes its actual multiplicity to a single letter.
Thus \(\sum_i n_i\le f_v[O:\mathbf Z_p]\mu\) and
\(\sum_i r_i\le f_v[O:\mathbf Z_p]R\).
The \hyperlink{proof.weighted-fit-cup-length}{normalized length}
of the cup-orthogonal quotient is therefore at most
\[
 11 f_v\bigl(\mu(A+1)+R(W+1)\bigr).
\]
For the row, if \(\lambda<H/5\) then
\(A< H/2\) for sufficiently large \(x\)\@. Hence both
allowed sets miss \([-A,0)\), so the defect is zero.
The Tate branch always has zero defect here.
For the remaining row case \(\lambda\ge H/5\),
\(A+1\le3\lambda\) and
\(W+1\le K_\ell\), using \(H/Q\gg W+1\).
For a row, \(\mu\le Rm/\kappa\) and
\(K_\ell\le 2\lambda_\ell/(\kappa t)\).
Thus the charge is at most
\(11 f_v (3Rm\lambda_\ell/\kappa+
  2R\lambda_\ell/(\kappa t))\),
within \(f_vR\,\mathrm{loss}_{\rm crys}(\ell)\).%

\subsection{Paired ray coordinates and finite character sums}
\teamanchor{proof.weighted-fit-ray-primes}%
Fix the coefficient prime \(\ell\), a ray order
\(q_0=\ell^{N_{\mathrm{ray}}}\) with \(N_{\mathrm{ray}}\ge1\), and a
conjugation-stable finite set \(T_0\) containing the places over
\(\ell\). The next coordinate must kill the decomposition groups at
\(T_0\). Suppose the target Frobenius belongs to the closed normal
subgroup generated by inertia at finitely many places outside \(T_0\).
Collect those places and the other exclusions in \(B\).
Extend \(T_0\) to a conjugation-stable set \(T\) whose prime classes
generate the ideal class group. In a finite Galois quotient,
Chebotarev gives positive Dirichlet density for each Frobenius
class, and a choice of prime above it realizes the prescribed
representative \cite[Ch.~V, Theorem~3.23]{f1milne-cft}.
In the Hilbert class field this lets the extra generators
avoid \(B\) and its conjugate.
Adjoin \(\mu_{q_0}\) and \(q_0\)-th roots of a finite set of \(T\)-unit
generators. The extension is unramified at each place whose inertia
generates the target subgroup, since \(q_0\) is prime to its residue
characteristic and the generators are units there. The target maps
to the identity on this extension. Thus the split condition and the
finite-quotient prescription agree on the intersection.
The Chebotarev set has positive Dirichlet density over \(E\).
The places of absolute degree at least two have density zero
because their sum of \(q_P^{-s}\) is bounded at \(s=1\).
Choose \(P\) of absolute degree one in the Chebotarev set, outside
the exclusions and the ramified rational primes. It is split
over the real field and satisfies \(q_P\equiv1\bmod q_0\).

\teamanchor{proof.twist-ray-quotient}%
The ray exact sequence for the ring with the primes of \(T\) inverted
is
\[
 \mathcal O_{E,T}^{\times}\longrightarrow k_P^\times
 \longrightarrow\operatorname{Cl}_{P}(\mathcal O_{E,T})
 \longrightarrow\operatorname{Cl}(\mathcal O_{E,T})\longrightarrow1.
\]
The last class group is trivial, and the \(T\)-units reduce to
\(q_0\)-th powers, so the residue-unit quotient of order \(q_0\)
descends to this ray group. Global reciprocity realizes the
quotient as the Galois group of a ray subfield in which the
primes of \(T\) split \cite[Ch.~V, Theorems~3.5--3.6]{f1milne-cft}.
Use geometric uniformizer symbols and subtract the conjugate
character. Since \(P\ne\overline P\), this
gives a character \(h_P\) onto \(\mathbb Z/q_0\mathbb Z\) on inertia at
\(P\), the inverse character at \(\overline P\), and a trivial
character on the decomposition groups at \(T\). Normalize the
coordinate to give \(1\) on the chosen tame generator \(\delta_P\).
Change the new Frobenius lift by a power of \(\delta_P\) to give
\(h_P(\phi_P)=0\). It has the same image in the finite quotient used
for its prescription, since \(P\) can be chosen outside that quotient's
ramification.

\teamanchor{proof.twist-picard-ray-map}%
The quotient characters are anticyclotomic. To compute their
restriction to ideles extended from \(F=E^+\), choose a complex
conjugation \(c\) of order two in \(G_F\).
Transfer to \(G_E^{\rm ab}\) sends \(g\in G_E\) to
\(g(cgc^{-1})\) and sends \(hc\), \(h\in G_E\), to
\((hc)^2=h(chc^{-1})\). Both have zero image under the coordinate.
Global reciprocity identifies this transfer with extension of ideles
\cite[Ch.~V, transfer diagram, pp.~162--163]{f1milne-cft}.
Local Hilbert 90 identifies the quotient of the \(E\)-ideles by the
\(F\)-ideles with the norm-one ideles via \(x\mapsto x/\bar x\).
Principal norm-one ideles lift to principal ideles by field Hilbert 90.
Consequently a torsion tuple \((y_P)\) gives the norm-one character
\[
 \vartheta(x/\bar x)=j_\iota^{-1}\left(
               \prod_P y_P^{h_P(\operatorname{Art}^{\rm geom}_E x)}
                              \right)^{-1}.
\]
The inverse avatar given by the tuple is trivial on every
decomposition group above \(\ell\). At a split pair, transfer kills
diagonal units and tameness kills principal units, so the character
descends to the order classes at the chosen modulus.

\paragraph{Reciprocity for a tied Selmer group.}
\teamanchor{proof.weighted-fit-paired-reciprocity}%
We use the Selmer order formula for the tied rows over \(E\)
and the primitive reciprocity law over \(E^+\). Let \(F\) be a number
field, \(O\) a coefficient DVR finite over \(\mathbf Z_\ell\),
and \(M\) a finite \(O\)-module with continuous \(O\)-linear Galois
action and Tate dual \(M^{\mathrm D}=\operatorname{Hom}(M,\mu_{\ell^\infty})\).
Let \(S'\) be a finite set of places containing the archimedean places,
those over \(\ell\), and those where \(M\) is ramified. For \(v\in S'\),
let \(Z_v\) be an \(O\)-module of local cocycles containing the coboundaries, and
use unramified conditions off \(S'\). Write \(L_v\) for the
image in \(H^1(F_v,M)\), and \(L_v^\perp\) for its local
annihilator. With \(h^i\) denoting \(O\)-length, the formula is
\begin{equation}\label{eq:weighted-selmer-order}
 h^1_L(F,M)-h^1_{L^\perp}(F,M^{\mathrm D})
 = h^0(F,M)-h^0(F,M^{\mathrm D})
     +\sum_{v\in S'}\bigl(\operatorname{length}_O Z_v
                              -\operatorname{length}_O M\bigr).
\end{equation}
Indeed, if \(I_M,I_{\mathrm D}\) are the two global localization
images on \(S'\), the degree-one part of Poitou--Tate gives
\(I_M^\perp=I_{\mathrm D}\) \cite[Theorem~I.4.10(a)]{f1milne-adt}.
Taking lengths of the intersections with the local conditions
expresses the left side as
\[
 h^1(G_{F,S'},M)-\operatorname{length}_O\ker(\mathrm{loc}_{\mathrm D})
   +\sum_{v\in S'}(\operatorname{length}_O L_v-h^1(F_v,M)).
\]
The degree-two terms of the same sequence identify the kernel length with
\(h^2(G_{F,S'},M)-\sum_v h^2(F_v,M)+h^0(F,M^{\mathrm D})\).
At finite \(v\) the
local Euler characteristic gives \(h^2-h^1=-h^0\)
\cite[Theorem~I.2.8]{f1milne-adt},
with an extra \(-[F_v:\mathbf Q_\ell]\operatorname{length}_O M\)
at \(v\mid\ell\). At a real place, the norm \(1+c\) and
difference \(c-1\) for complex conjugation \(c\) give the
two groups \(\ker(1+c)/\operatorname{im}(c-1)\) in degree one
and \(\ker(c-1)/\operatorname{im}(1+c)\) in degree two. Their
orders agree because the order of each image times the order
of its kernel is \(|M|\). At complex places both groups vanish.
The global Euler characteristic
\(h^0-h^1+h^2=-[F:\mathbf Q]\operatorname{length}_O M+
\sum_{v\mid\infty}h^0(F_v,M)\)
uses ordinary invariants at every place
\cite[Theorem~I.5.1]{f1milne-adt}.
Subtracting the local coboundary length
\(\operatorname{length}_O M-h^0(F_v,M)\) from
\(\operatorname{length}_O Z_v\) gives \eqref{eq:weighted-selmer-order}.

Use the finite local conditions of one balanced row \(\rho\) on
\(O^n\), where \(O\) is a coefficient DVR finite over
\(\mathbb Z_\ell\). Write \(c\) for complex conjugation on the
absolute Galois group \(G_E\), and \(\chi\) for the cyclotomic
character of \(G_E\). Let \(a\mid\ell^{M_\ell}\) be a nonunit
and \(V=(O/a)^n\).
At the conjugation-stable set \(S\) of fixed finite places, including
all places above \(\ell\), use the prescribed modules of local
cocycles containing coboundaries. At an existing
auxiliary pair use the same slope \(t\) for the two relations
\[
 z(\delta_P)=t z(\phi_P),\qquad
 z((c\delta_P)^{-1})=t z((c\phi_P)^{-1}).
\]
Here \(cg\) means conjugation of \(g\) by complex conjugation.
The ties contain coboundaries. Tame inertia acts trivially at
an auxiliary place, and a nonzero slope is allowed only where
both Frobenius readings act trivially on \(V\).
Away from these places require unramifiedness. Normalize the
global cocycles by \(z(\gamma)=0\), where the distinguished inertia
element \(\gamma\) has \(\chi(\gamma)=1\),
\(\rho(\gamma)=sI\), \(\rho((c\gamma)^{-1})=sI\), and \(s^2-1\)
is a unit. This normalization is available and unique on each
cohomology class, since the coboundary at \(\gamma\) is
\((s-1)\) times its defining vector. Denote the resulting module by
\(X\).

Assume \(X\) contains a cocycle \(z\) having a unit coordinate in
some value. Suppose that at every admissible new pair the two
Frobenius values of this \(z\) are the two tame values of a single
cocycle with the old conditions and ramification allowed at the new
pair. We show that \(\operatorname{length}_O X\le\beta\), the
balanced-row allowance. The contrapositive gives the new pair used
in the slope argument.

If there is a choice of decomposition group in the local length
bound, use one attaining the least length at each place. The
resulting Selmer group contains the image of \(X\). At an
auxiliary place the local module of tied
cocycles injects into \(V\) by evaluation at Frobenius. Indeed the
tie determines the value at a generator of tame pro-\(\ell\)
inertia, wild inertia gives zero, and the representation is
unramified there. Write \(Y\) for the dual Selmer group with the
annihilator local conditions on
\(V^{\mathrm D}=\operatorname{Hom}(V,\mu_{\ell^\infty})\).
The scalar at \(\gamma\) kills global invariants on both modules.
Apply \eqref{eq:weighted-selmer-order} with \(F=E\), \(M=V\), and
\(S'\) consisting of \(S\), the tied places and the \(f\) complex
places. Each tied place contributes at most zero and each
complex place contributes \(-\operatorname{length}_O V\). Thus
\[
 \operatorname{length}_O X
 \ \le\ \operatorname{length}_O Y+\sum_{v\in S}
 \operatorname{length}_O Z_v-(|S|+f)\operatorname{length}_O V ,
\]

Let \(U\) be the common kernel of the actions on \(O^n/\ell^{M_\ell}\),
its conjugate, and \(\mu_{\ell^{M_\ell}}\). Let \(H\) be the closed
normal subgroup generated by the commutators \([g,\gamma]\) and their
conjugates under \(c\). The two scalar conditions give \(H\subset U\).
Let \(\delta_0\) be the tame generator at the helper prime. It lies
in \(U\) as well. For each \(h\in H\) take a new pair with Frobenius
arbitrarily close to \(\delta_0h\), using the preceding ray
construction. The target is in the normal closure of inertia at the
helper and the fixed places away from \(\ell\). The coordinate just
constructed kills the groups at the nonhelper auxiliary places.
The old coordinate values at the target are \(1\) at the helper
and zero at the other places, since old coordinates kill commutators.
Require the new Frobenius to lie in the open subgroup \(U\).
The pair may therefore be assigned any slope in this row and zero
in the other rows.

Write \(x\) for a dual cocycle representing an element of \(Y\).
Identify the roots of unity of order \(\ell^{M_\ell}\) with their
additive cyclic group via a fixed generator. On \(U\) the
restrictions of \(x,z\) are homomorphisms, and the restriction of \(x\)
is independent of its cocycle representative. At the new pair,
\(x\) is unramified. By the hypothesis on \(z\), let \(z'\) be a
relaxed cocycle with the two tame values equal to the two
Frobenius values of \(z\). The global sum of local invariants of
\(tz'\cup x\), for \(t\in O\), vanishes by reciprocity
\cite[Tate, Theorem~3.1]{tate-local}. All terms outside the
new pair vanish by the local conditions and unramifiedness
\cite[Tate, Theorems~2.1 and~2.4]{tate-local}.
At a finite place off \(\ell\) with trivial coefficient actions,
the cup of a cocycle \(b\) and an unramified dual cocycle \(x\)
has local invariant
\begin{equation}\label{eq:weighted-split-tame-cup}
 \operatorname{inv}(b\cup x)=\pm x(\phi)(b(\delta)).
\end{equation}
Here the target roots of unity are read in \(\mathbf Q/\mathbf Z\),
and the tame generator \(\delta\) is normalized using the
corresponding generator of those roots. The unramified part
of \(b\) pairs to zero. On each cyclic summand of the coefficient
module, use the Kummer class of a uniformizer to represent the
tame coordinate. Its cup with the unramified character evaluates
that character at the uniformizer's Artin symbol
\cite[Ch.~III, Proposition~3.6 and \S4]{f1milne-cft}.
The sign is fixed by the cup order and Frobenius convention.
At \(P\) the term is \(x(\phi_P)(t z'(\delta))\), up to
the fixed sign. At \(\overline P\) the corresponding normalized
generator is \((c\delta)^{-1}\), since \(c\) inverts the roots of unity.
The chosen generator and its conjugate inverse use the same
multiple of the respective normalized generators in tame
pro-\(\ell\) inertia, so the relation holds for both actual values.
Since \(z((c\phi_P)^{-1})=-z(c\phi_P)\),
prescribing the values of \(x,z\) on the Frobenius and its
conjugate yields
\[
 x(\delta_0 h)(t z(\delta_0 h))
   -x(c(\delta_0h))(t z(c(\delta_0h)))=0\qquad(h\in H).
\]
Both prescriptions use finite quotients because the cocycles
have finite target. At those quotients the change of Frobenius
lift by the new inertia is trivial.

For \(h,h'\in H\) put
\[
 B_t(h,h')=x(h')(t z(h))-x(ch)(t z(ch')) .
\]
Taking the mixed difference of the last equality at \(hh',h,h',1\)
gives \(B_t(h,h')+B_t(h',h)=0\) by additivity on \(U\).
Let \(h_\gamma=\gamma h\gamma^{-1}\). Equivariance on \(U\) gives
\[
 B_t(h_\gamma,h')=B_{st}(h,h'),\qquad
 B_t(h',h_\gamma)=B_{s^{-1}t}(h',h).
\]
Indeed \(x(ghg^{-1})(v)=x(h)(\chi(g)\rho(g)^{-1}v)\) and
\(z(ghg^{-1})=\rho(g)z(h)\). Apply antisymmetry with
\(h_\gamma\) and \(st\), then subtract antisymmetry with \(h\)
and \(t\). Since \(B_t\) is additive in \(t\), it follows that
\(B_{(s^2-1)t}=0\). The unit condition gives \(B_t=0\) for all
\(t\), including at coefficient prime \(2\).

The values \(z(H)\) span \(V\) over \(O\). In fact
\(z([g,\gamma])=(1-s)z(g)\), so one such value has a unit
coordinate, and its orbit spans \(V\) because \(\rho(G_E)\)
spans the full matrix algebra over \(O\). The equality \(B_t=0\)
now gives an \(O\)-linear map \(\eta:V\longrightarrow(V^{\mathrm
D})^c\) with \(\eta(z(h))=x(ch)\). A linear relation among
the \(z(h)\) gives a linear combination of the \(x(ch)\)
vanishing on every \(t z(ch')\) by \(B_t=0\). This proves
that the combination vanishes everywhere. The same conjugation
identities show that \(\eta\) is \(G_E\)-equivariant. If \(\eta=0\),
then \(x(H)=0\). Comparing \(x(u)\) with
\(x(\gamma u\gamma^{-1})\) for \(u\in U\) gives \(x(U)=0\),
since \([u,\gamma]\in H\) and \(s-1\) is a unit. The class
inflates from \(H^1(G_E/U,V^{\mathrm D})\). In this quotient
\(\gamma\) is central and acts by \(s^{-1}\) on \(V^{\mathrm D}\).
For any cocycle on the quotient, comparing its values on
\(\gamma g\) and \(g\gamma\) writes it as a coboundary,
using \((s^{-1}-1)^{-1}\). Thus \(Y\) injects into the module
of equivariant maps.

Let \(g_*\) be the element from the balanced-row bound, with
\(\rho(g_*)=\alpha I\) and \(\rho((cg_*)^{-1})=\alpha'I\).
Equivariance gives \(\eta((\alpha-\chi(cg_*)\alpha')V)=0\).
An equivariant map is determined by its value on one vector with
unit coordinate, because the orbit of that vector spans \(V\).
The length of their module is therefore at most
\(n\,v_O(\alpha-\chi(cg_*)\alpha')\). The balanced inequality is
\[
 \sum_{v\in S}\operatorname{length}_O Z_v
   +n\,v_O(\alpha-\chi(cg_*)\alpha')
 \ \le\ (|S|+f)\operatorname{length}_O V+\beta .
\]
Combining the two bounds gives \(\operatorname{length}_O X\le\beta\).

\paragraph{The slope at two successive coefficient lengths.}
For one row and a new admissible pair let \(Y\) be the relaxed
module modulo \(a=\varpi^s\), and \(A,B:Y\longrightarrow(O/a)^{2n}\)
its paired tame and Frobenius evaluations. The old tied module
is \(\ker A\), because vanishing on both tame generators restores
unramifiedness at the two new places. Let \(D\) be the sum of the kernels of \(uA-B\)
over \(u\in O\), so that \(B(D)\subseteq A(D)\). The inverse
image \(P\) of \(A(D)\) in \(O^{2n}\) is free of rank \(2n\).
Choose a lift \(\sigma:P\to D\) of reduction through \(A\), and an
endomorphism \(T\) of \(P\) lifting \(B\sigma\). Both lifts exist
because \(P\) is free. If \(u\) avoids the roots of the reduction
of \(\det(U-T)\), then \(u-T\) is invertible on \(P\).
Applying \(uA-B\) to \(\sigma (u-T)^{-1}P\) proves that
\((uA-B)D=A(D)\). Since its kernel on \(Y\) is contained
in \(D\), it follows that
\[
 \operatorname{length}_O\ker(uA-B)
 \le \operatorname{length}_O(\ker A\cap B^{-1}A(Y)).
\]
There are at most \(2n\) exceptional residue classes at each length.
The residue-field bound allows one unit \(u\) that avoids the
exceptional classes at both \(s\) and \(s-1\). The new slope
in this row is \(u^{-1}\).

For a fixed finite list of rows, apply induction on \(s\), starting
at \(s=0\) with the helper prime and zero slopes. A pencil with \(d\)
pairs has length at most the length at the original places plus
\(2nsd\) in each row, by evaluating at the paired tame generators.
Thus a bound for the number of pairs at \(s-1\), independent of
ray order, gives such a bound \(C_s\) for the number of pairs plus
the sum of the lengths at \(s\) on a pencil already working at
\(s-1\). Among pencils satisfying that sum bound which still
work at \(s-1\), minimize the sum of lengths at \(s\).
If some row exceeds its \(\beta\), its module contains a cocycle
with a unit coordinate, since otherwise division by \(\varpi\)
would put the whole module in the one at \(s-1\) by homogeneity
of the cocycle equations and local relations. The paired
reciprocity implication supplies a new admissible pair with
\(B(\ker A)\not\subseteq A(Y)\). The new slope makes the
length drop strictly at \(s\) and prevents an increase at \(s-1\).
Give the other rows slope zero at this pair, so they retain
the previous unramified condition there. The strict integral length
drop offsets the one new pair and preserves \(C_s\), contrary to
minimality. This proves the simultaneous tied bounds at \(s\) with
a bound on the number of pairs independent of the ray order.
The induction reaches \(s=v_O(\ell^{M_\ell})\).

\paragraph{Finite interpolation of the signed values.}
\teamanchor{proof.weighted-fit-signed-values}%
Fix a critical pair \(p=(\nu,z)\) from the ramified signed list.
Its tame part is nontrivial at each fixed chosen place and trivial
away from those places. For \(z\ge2\), put \(n=2z\), \(k_\tau=c_\tau-z\) and
\(k=\sum_\tau k_\tau\), where \(-c_\tau\) is the weight of
\(\nu\). Fix the modulus \(I\) of paired auxiliary places,
write \(q=N(I)\), and let \(G\) be the common multiple of the
orders of the class stabilizers. The section at each added place
requires the first coordinate to equal \(1\) in the residue
field. Keep this section even if the character on that modulus
is imprimitive. For every \(\ell\nmid q\) the fixed integer
\[
             D_z=g^{2fn}(gd)^k
\]
clears its point kernel in the integral Weyl gauges
(\(f=\#\Phi\)). In fact the Fourier expansion of the residue
indicator on a box of \(n\) entries puts \(g^{2fn}\) times the
normalized vacuum section in the standard-data module of level
\(g\). The added part of the modulus has norm prime to \(\ell\).
After moving to integral frames, the
\hyperlink{proof.weighted-local-source-gauge}{integral CM jet}
at scale \(gd\,\mathrm{per}\) applies in degree \(k\).
The point kernel uses \(\bar\pi_G\,\mathrm{per}\), and
\(\bar\pi_G\) is integral, so multiplying by \((gd)^k\)
suffices. Returning to the original frames gives the asserted
Weyl gauges.

At the chosen modulus write the lift as
\(\Xi_\vartheta=\sum_a\vartheta(u_a)^{-1}K_a\), summing over the
source classes and the residue lifts. Its squared norm is a sum
of \(\vartheta(u_a/u_b)\langle K_a,K_b\rangle\), with the inner
product linear in the second entry. The common class-level sum
over the target of the pairings of the cleared kernels is integral
after multiplication by \(G\). Indeed the Weyl pairing is integral
in the point gauges and the only class weights are the reciprocal
stabilizer orders. Integrality at the conjugate reading covers the
conjugated entry of the pairing. Division by \(q^{n-1}\) is a unit
at the same places. Thus
\[
       F(I,\vartheta)=G D_z^2\|\Xi_\vartheta\|^2/q^{\,n-1}
\]
is the evaluation of a single finite sum in the ray group ring
with coefficients integral away from \(q\). In the
\hyperlink{proof.weighted-rank-one-norm}{rank-one norm calculation}
the modulus fixes the source support and the target index. At an
added place the support in source units is the kernel of reduction,
on which every allowed tame character is trivial. The same local
calculation therefore contributes \(q_v^{n-1}(1-q_v^{-n})\)
also when the character at \(v\) is imprimitive. The spherical
Euler factors and the factors at the fixed places are those in
the cited calculation. After dividing by \(q^{n-1}\) one obtains
a fixed nonzero multiple of the incomplete Hecke value at \(z\).
For exact additional conductor the quotient by the trivial value
is \(\rho_{p,+}(\vartheta)\).

\smallskip
\noindent\textit{The rank-two determinant period.}
\teamanchor{proof.weighted-fit-signed-determinant}%
For \(z=1\), the test is the determinant period \(\Lambda_\vartheta\)
on \(U(2)\). Put \(\alpha=\nu\vartheta\upsilon_{U(1)}\) and
\(Q(X)=\prod_\tau\det(X_\tau)^{c_\tau-1}\), of total degree
\(h=2\sum_\tau(c_\tau-1)\). Each \(c_\tau\ge1\).
Set \(\delta=g^2\) and let \(v_0\) normalize the rank-one vacuum.
The clearing factor
\[
              N_p=\delta^{8f}\,v_0^4
                        (\delta d\,\mathrm{per})^{h}
\]
is nonzero and independent of the modulus and the reading.
The four entries of the residue matrix give a Fourier
denominator dividing \(\delta^{8f}\) at \(\ell\nmid q\), since
the modulus ideal contains \(q\delta\). Multiplying the vacuum
by \(v_0^4\) and by this integer puts it in the standard-data
module of level \(\delta\). Integral finite translates preserve
that module. Pairing its Taylor series at scale
\(\delta d\,\mathrm{per}\) with the integral homogeneous polynomial
\(Q\) multiplies the kernel by \((\delta d\,\mathrm{per})^h\).
Thus \(N_p\) times the kernel is integral in every such reading
at integral arguments.

For \(x=(u,A)\), where \(u\) represents a rational double coset
at maximal compact level and \(A\) is an invertible residue matrix
for the fixed modulus, write \(g_x=u\widetilde A\). Let \(K_1\)
be the untwisted kernel for the indicator of the identity matrix
at this modulus, and set
\[
    b_x=\frac{G}{|\operatorname{Aut}(u)|}\,N_p K_1(g_x).
\]
These numbers are integral away from \(q\). For each coefficient
prime, \hyperlink{proof.unitary-weak-approximation}{unitary weak
approximation} gives a simultaneous rational translate of \(g_x\)
into the integral subgroups above that prime. The determinant character from
a rational translate cancels the determinant weight of \(Q\);
the kernel is unchanged. The character of \(K_1\) is
\(\nu\upsilon_{U(1)}\), with its original weight and tame part.
Expanding the residue character as translates of the identity
indicator now gives
\[
       G N_p\Lambda_\vartheta
               =\sum_x b_x\,\vartheta(\det g_x).
\]
At this fixed modulus the square
\(F(I,\vartheta)=|G N_p\Lambda_\vartheta|^2\) has
coefficients \(b_x\overline{b_y}\) on
\(\det(g_x)/\det(g_y)\). The preceding test at every coefficient
embedding gives integrality for both factors of the coefficient.

For an exact twist apply the
\hyperlink{proof.weighted-complementary-period-norm}{normalized
complementary exchange} on \(W=I_2\), with larger space \(I_2\)
and smaller space \(0\). The rank difference is two and the
half-difference is one. The finite partners are
\(\chi(\det X)\), extended by zero on singular matrices, and
the function \(1\) on a single point. On the fixed places
\(\chi\) has the original nontrivial tame component. On the
disjoint added places the exact twist has nontrivial tame
component. At each real place the exchange weight is
\((c_\tau-1)+1=c_\tau\ge1\), as required in rank two.
The partner identity follows from the
block partner formula with the rectangular block empty.
The real polynomial on the large side is exactly \(Q\);
on the small side the empty determinant is one.
Consequently that exchange, evaluated at the identity, gives
\[
      \gamma_\vartheta\Lambda_\vartheta=1,\qquad
      |\gamma_\vartheta|^2=
          C\big/\Pi_{S_\vartheta}((\nu\vartheta)^{-1},1).
\]
The mass of the zero-dimensional quotient is absorbed in the
same fixed constant \(C\) by normalizing the first identity.
Here \(S_\vartheta\) consists of the fixed chosen places and
the added ones. By definition
\(\Pi_{S}(\xi,1)=(\prod_{v\in S}q_v)\,|L^{S}(1,\xi)|^2\),
where the omitted Euler places include the conjugates.
Dividing by the identity at the trivial twist cancels the mass,
\(G\), \(N_p\) and the contribution of the fixed conductor.
This proves
\[
       F(I,\vartheta)/F(\varnothing,1)
                     =q\,\rho_{p,+}(\vartheta)^2 .
\]
Evaluating the finite sums at the inverse character gives the
minus reading.%

Add an unramified pair \(P,\overline P\). Write
\(Y=(\nu\vartheta)_{\rm bc}(\varpi_P)\) for the unitary base-change
value. At \(z\ge2\) omission of the
two Euler factors gives
\((1-Yq_P^{-z})(1-Y^{-1}q_P^{-z})\).
At \(z=1\) use \eqref{eq:finite-subspace-product} at \(1\)
on \(\ker\overline X\) to write the new invertibility condition as
\[
 {\boldsymbol 1}_{\ker\overline X=0}
    =\sum_{U\subseteq\ker\overline X}
             (-1)^{\dim U}q_P^{\binom{\dim U}{2}} .
\]
The subspace condition at \(U\) is given by translating
the split vacuum by the lattice which is the inverse image
of the prescribed residue column condition, using transpose
in the matrix coordinates for the right action. If
\(d=\dim U\), choose bases reducing it to the first \(d\)
coordinates and use a diagonal matrix with \(d\) entries
\(\varpi_P\) and the rest one. The split Weil action gives the
indicator of this column condition multiplied by \(A^d\),
where \(A=q_P\,\alpha_{\rm bc}(\varpi_P)\upsilon(\varpi_P)^{-2}
=q_PY\). Here \(q_P\) is the determinant factor of the
vacuum in rank two, and
\((\upsilon_{U(1)})_{\rm bc}=\upsilon^2\) by restriction to
norm-one ideles. Thus the local sum is the split Hecke
polynomial at \(A^{-1}\) applied to the vacuum. Integrating
over the class sum leaves every right translate unchanged.
Evaluating \eqref{eq:finite-subspace-product} at \(A^{-1}\)
on the full residue space gives the sum of the Hecke
coefficients \(\prod_{d=0}^1(1-q_P^d A^{-1})\). Squaring gives
\(\prod_{d=0}^1(1-Yq_P^{d-1})(1-Y^{-1}q_P^{d-1})\).

Pull back each of these finite character sums by the
\hyperlink{proof.twist-picard-ray-map}{norm-one ray map}, using
the inverse avatar. Each character argument becomes a monomial
in the paired ray coordinates, with exponents taken modulo
\(\ell^{N_{\mathrm{ray}}}\). Enlarge the coefficient field
to contain the cleared coefficients of the signed value polynomials.

\teamanchor{proof.weighted-torsion-specialization}%
\subsection{Specialization at the first \texorpdfstring{\(m\)}{m} powers}
Fix the order of the paired ray coordinates before choosing the
auxiliary primes. The specialization covers all powers \(1\le j\le m\),
including those divisible by \(\ell\).

Normalize \(v_\ell(\ell)=1\). For a polynomial \(F\) over the
valuation ring in \(\overline{\mathbf Q}_\ell\) let
\(\|F\|_s=\max_i |[T^i]F|_\ell s^i\). This Gauss norm is
multiplicative because in a product the coefficient at the sum
of the lowest maximizing indices has a unique contribution of
maximal weighted norm. Fix \(0<s<1\) and positive targets \(y_i\)
for a finite list. For every sufficiently large \(N_{\mathrm{ray}}\),
the inequalities \(\|F_i\|_s\ge y_i\) give one
\(\zeta\in\mu_{\ell^{N_{\mathrm{ray}}}}\) with
\(|F_i(\zeta-1)|_\ell\ge s y_i\) for all \(i\).

Put \(v=v_\ell\), \(\Delta_s=-\log_\ell s>0\), and
\(Q=\prod_i F_i\). For each \(n\ge1\), let \(X_n\) consist of
\(\zeta-1\) for the primitive \(\ell^n\)-th roots \(\zeta\). Its
\(d_n=\varphi(\ell^n)\) distinct elements have valuation \(t_n=1/d_n\).
Consider \(n\ge n_s\), where \(n_s\) is the least \(n\) with
\(t_n\le\Delta_s\). Let \(k_n\) count the roots of \(Q\) of valuation
\(t_n\), with multiplicity. For a polynomial \(F\) with leading
coefficient \(c_F\), multiplicativity and linear factorization give
\[
  -\log_\ell\|F\|_{\ell^{-t}}
      =v(c_F)+\sum_{F(a)=0}\min(t,v(a)).
\]
Each root contributes a nonnegative amount to the difference between
this expression at \(t=\Delta_s\) and at \(t=0\). A root on the
\(n\)-th circle contributes \(t_n\). Since all \(F_i\) are integral,
\[
 \sum_{n\ge n_s} k_n t_n
  \le -\log_\ell\|Q\|_s+\log_\ell\|Q\|_1
  \le -\log_\ell\prod_i y_i .
\]

Suppose every \(x\in X_n\) fails a test. At such an \(x\), a failed
factor has \(|F_i(x)|_\ell<s y_i\le s\|F_i\|_{\ell^{-t_n}}\),
and every other factor is bounded by its Gauss norm at this radius.
Thus \(v(Q(x))+\log_\ell\|Q\|_{\ell^{-t_n}}>\Delta_s\).
This excess equals \(\sum_{v(a)=t_n}(v(x-a)-t_n)\), by
ultrametricity for the roots on the other circles. Truncating each
nonnegative summand at \(\Delta_s\) leaves a sum at least
\(\Delta_s\), including when \(Q(x)=0\).
For a root \(a\) on this circle choose \(x_a\in X_n\) maximizing
\(v(x_a-a)\). At the other points \(v(x-a)\le v(x-x_a)\).
The differences \(x-x_a\) are unit multiples of distinct factors
\(1-\xi\), \(\xi\in\mu_{\ell^n}\setminus\{1\}\). The product of all
these factors is \(\ell^n\), so their valuations are nonnegative
and sum to \(n\). The total truncated contribution of \(a\) on
\(X_n\) is therefore at most \(\Delta_s+n\). Summing in the two
orders gives \(k_n/d_n\ge\Delta_s/(n+\Delta_s)\).
If every point through level \(N_{\mathrm{ray}}\) failed, the sum of these lower
bounds would grow without bound with \(N_{\mathrm{ray}}\), contrary to the fixed
bound \(-\log_\ell\prod_i y_i\). This gives a threshold independent
of the degrees and coefficients of the polynomials.

To include integral monic guards \(D_b(U)\) of total degree
at most \(L_*\), add \(\prod_bD_b(1+T)\) with target \(s^{L_*}\)
from its leading coefficient. At the same \(\zeta\) this gives
\begin{equation}\label{eq:weighted-torsion-guards}
 \sum_b v_\ell(D_b(\zeta))\le (L_*+1)\Delta_s .
\end{equation}
In particular every guard is nonzero there.

For at most \(q\) variables fix an integer \(a_0>0\), a tolerance
\(\epsilon_0>0\) and bounds \(B_i\ge0\). Suppose the integral
polynomials \(F_{i,j}\), for \(1\le j\le m\), have respective
points \(u_{i,j}\) satisfying
\[
 v_\ell(F_{i,j}(u_{i,j}))\le B_i,\qquad
 |(u_{i,j})_v-1|_\ell^{a_0}\le|\ell|_\ell
 \quad\text{at each coordinate }v.
\]
Choose \(s\) close enough to one that
\[
    |\ell|_\ell<s^{ma_0},\qquad
    s^q\ge|\ell|_\ell^{\epsilon_0},\qquad
    (m(m+1)/2+1)\Delta_s\le\epsilon_0.
\]
Include the guards \(D_b(X)=X^b-1\), \(1\le b\le m\), in each
coordinate.
For the next coordinate replace the variable by
\((1+T)^j\). Some \(j\)-th root \(\alpha\) of \((u_{i,j})_v\) has
\(|\alpha-1|_\ell\le s\). Otherwise the product of all
\(|\alpha-1|_\ell\) would exceed \(s^j\), contrary to the assumed
bound on \(|(u_{i,j})_v-1|_\ell\). Evaluating at \(T=\alpha-1\)
shows that the one-variable Gauss norm is at least the lower bound
already attained with the unchosen coordinate \(u_{i,j}\).
The one-variable argument with the guards gives one
\(\zeta_v\in\mu_{\ell^{N_{\mathrm{ray}}}}\) for this coordinate.
Substituting \(\zeta_v^j\) loses at most a factor \(s\) for every
\(i,j\). At each step the targets are the original bounds scaled by
the accumulated powers of \(s\), so one threshold for
\(N_{\mathrm{ray}}\) suffices and
\[
  v_\ell(F_{i,j}((\zeta_v^j)_v))\le B_i+\epsilon_0
                 \qquad\text{for all } i,j.
\]
By \eqref{eq:weighted-torsion-guards}, every required power
has nontrivial inertia at each chosen pair and the sum of
guard valuations there is at most \(\epsilon_0\).

\teamanchor{proof.weighted-fit-line-points}%
\paragraph{Finite polynomial relations at a fixed coefficient depth.}

Write \(p=\ell\), let \(O\) be a finite coefficient DVR with \(v(p)=1\), and let \(K_0=M_\ell\)
be the positive integer defining the modulus \(p^{K_0}\). Fix an auxiliary pencil with
coordinates \(h_P:G_E\to\mathbf Z/p^{N_{\mathrm{ray}}}\) and a finite allowed set of ramification containing
the original places and the auxiliary pairs. For a row \(\rho\colon
G_E\to\operatorname{GL}_a(O)\), define the matrix function

\[
 B_{\mathbf Y}(g)=\rho(g)\prod_P Y_P^{[h_P(g)]},
\]

where the brackets choose the representative in \([0,p^{N_{\mathrm{ray}}})\). Impose the crossed-homomorphism
equations with this matrix function, the original unramified and integral linear relations on
the cocycle, and the fixed normalization at the distinguished inertia element. We may also
impose a specified subset of the linear ties at the auxiliary pairs. For a finite extension
DVR \(O'\) and a point \(\mathbf y\in O'^J\) satisfying \(y_P^{p^{N_{\mathrm{ray}}}}=1\bmod p^{K_0}\) for all
\(P\), these equations define the intended module of continuous cocycles over
\(A'=O'/p^{K_0}O'\).

For all points satisfying those congruences we can use the same
finite set of evaluation coordinates. First factor out the closed normal subgroup of \(G_E\) generated by the inertia groups
outside the allowed finite set. The action and every unramified crossed homomorphism factor
through the resulting group \(\Pi\). Choose an open normal subgroup \(U\) of \(\Pi\) in the
kernels of all \(h_P\) and of the row representation modulo \(p^{K_0}\). Over \(U\) a cocycle
restricts to a homomorphism into a finite abelian \(p\)-group killed by \(p^{K_0}\). The
largest abelian quotient of \(U\) killed by \(p^{K_0}\) is finite. In fact \(U\) comes from a
finite extension of \(E\), with ramification still confined to a finite set, and its abelian
\(p\)-quotient of bounded exponent is finite by the ray class description. The finite class
group and the local unit groups at the allowed finite places give the bound. At residue
characteristic \(p\) the deep units are finitely generated over \(\mathbf Z_p\), and at the
other allowed places the \(p\)-part of the unit quotient is finite. The kernel of this abelian
quotient is characteristic in \(U\) and normal in \(\Pi\). All the cocycles under
consideration vanish on the kernel and therefore are determined by their values on one fixed
finite set of coset representatives. The original relations are groups of linear equations
with coefficients in \(O\) evaluated on these same coordinates. The crossed-homomorphism
equations are polynomial linear forms in the coordinates by the displayed formula for
\(B_{\mathbf Y}\).

Include the relation rows \(p^{K_0} e_i\) as well. If \(d\) is the number of coordinates, the
\(O\)-module generated by the specialized rows at a point \(\mathbf y_0\in O^J\) has full rank
\(d\). Take finitely many rows that generate this module at \(\mathbf y_0\).
By Lemma~\ref{lem:weighted-integral-maximal-minor}, the \(d\) rows with
largest determinant absolute value at \(\mathbf y_0\) form an integral
basis of the module there. Let \(F(\mathbf Y)\) be the determinant
of those polynomial rows. Since the module at \(\mathbf y_0\)
contains \(p^{K_0}O^d\), \eqref{eq:weighted-smith-kernel} gives its cocycle annihilator
normalized length \(v(F(\mathbf y_0))\). At every other admissible point all cocycles
annihilate the specialized matrix modulo \(p^{K_0}\), so the same
formula bounds their normalized length by \(v(F(\mathbf y))\). If the center
lies in \(O'\), use the same polynomial relations and choose the maximal minor over \(O'\).
All inequalities continue to hold over larger DVRs. This uses \(v(p)=1\) in every
extension, and length is divided by the ramification index in whichever coefficient DVR is
used.

\paragraph{Cost of removing ties on the helper line.}

Let \(P_0\) be the helper and \(J\) the full auxiliary set. The anticyclotomic ray coordinates
give, at \(P\ne P_0\) and at the inverse-conjugate reading, character value \(y_P\) on tame
inertia and \(y_{P_0}\) on the selected Frobenius. Write \(t_P\) for the slope of an
individual row there. A nonzero \(t_P\) implies that \(\rho(\phi_P)\) and
\(\rho((c\phi_Pc)^{-1})\) are the identity modulo \(p^{K_0}\). For a root \(u\) of order
dividing \(p^k\) set

\[
 y_{P_0}=u,\qquad y_P=1+t_P(u-1)\quad(P\ne P_0).
\]

If \(N_{\mathrm{ray}}\ge k+2K_0\), the reductions of these entries define a character modulo \(p^{K_0}\). To
see this, raise the formula for \(y_P\) to \(p^k\) modulo \(p\), obtaining \(1\), then use the
binomial theorem successively modulo higher powers of \(p\). The order of its reduction
divides \(p^{k+K_0}\), which suffices for the ray order. In addition

\[
 |y_P-1|_p^{p^k}\le |p|_p.
\]

For \(u=1\) this is immediate. Otherwise its order is \(p^b\) with \(b\le k\), and
\(v(u-1)=1/\varphi(p^b)\).

For a cocycle \(z\) at a new pair, use its affine local representation
\(g\mapsto (B_{\mathbf y}(g),z(g))\) over \(O'/p^{K_0}O'\).
Wild inertia and the prime-to-\(p\) part of tame inertia act trivially
on the coefficient module, and their translation homomorphisms into
the finite \(p\)-group vanish. The linear action of the tame pro-\(p\)
part is scalar of exponent dividing \(p^{k+K_0}\), so its affine
exponent divides \(p^{k+2K_0}\). Since \(q_P\equiv1\bmod p^{N_{\mathrm{ray}}}\),
the tame Frobenius relation makes the images of \(\delta_P\) and
\(\phi_P\) commute at both readings. For \(P\ne P_0\), set
\(B=\rho(\phi_P)\) using the Frobenius of that reading. The affine
equality is

\[
 (uB-I)z(\delta_P)=(y_P-1)z(\phi_P).
\]

Since \(t_P(I-B)=0\) in the coefficient module, it follows that
\((uB-I)(z(\delta_P)-t_P z(\phi_P))=0\). The discrepancies give an
injection of the quotient obtained by dropping the ties into the
sum of the indicated kernels, one for each reading of each pair.
By \eqref{eq:weighted-smith-kernel} the increase in normalized length
is at most the sum of \(v\det(uB-I)\), where \(B\) can be the fixed
integral characteristic-zero Frobenius matrix. At \(u=1\), the
helper tie is \(z(\delta_{P_0})=0\). Dropping only this tie costs
the kernel bound for \(B-I\) with the unrestricted Frobenius matrix \(B\).

\paragraph{Initial points and fixed costs.}

Fix the row modules and signed families before choosing the ray
order. The tied-pencil induction gives a bound \(J_0\) on the
number of its coordinates. For each row, choose the polynomial
\(G_i\) for the relations with all nonhelper ties, sharp at the
identity tuple. The fully tied untwisted module has normalized
length at most \(\beta_i^{\rm bal}\). Removing the helper tie costs
at most the sum of the two helper determinant valuations. The
Frobenius and inverse-conjugate Frobenius of the helper can lie
in the valuation neighborhoods of the inertia elements in
\eqref{eq:weighted-fit-helper-determinants}, so each determinant
in rank \(d_i\) costs at most \(d_i c_\ell\). Thus

\[
 v(G_i(\mathbf 1))\le \beta_i^{\rm bal}+2d_i c_\ell\le 10 f d_i c_\ell.
\]

Evaluate \(G_i\) on the helper line with the slopes of that row, using
\(U-1\) as the polynomial variable.

For a signed family, at the modulus consisting only of the helper set its single coordinate to
\(U\). Its value at \(U=1\) is its original nonzero untwisted value times the omitted Euler
factors at the helper. The helper can satisfy the finite approximation for all the signed
families at once. At the prescribed inertia element each Euler parameter has a nontrivial root
of unity with order dividing \(q_w-1\), and the Tate factor there is one.
The product of \(1-\xi\) over the nontrivial \((q_w-1)\)-st roots of
unity is \(q_w-1\), and each factor is integral. Thus each Euler
factor has valuation at most \(v(q_w-1)\) there. Continuity gives
the same bound at the helper. The at most four factors together
cost at most \(4v(q_w-1)\le8c_\ell\). At the extra pairs the signed
family uses the helper line with \(y_P=1\) for \(P\ne P_0\). Adding their modulus when the
character on it is unramified multiplies the value by the Euler factors in the signed
interpolation calculation. At these pairs the avatar takes value \(U\) on the prescribed
Frobenius. For the sign \(s_0\) of the test, the base-change value at
the local reading \(\epsilon=\pm1\) is
\(j_\iota(\nu_{\rm bc}(\varpi_P)^\epsilon)U^{-s_0\epsilon}\).
Each omitted Euler factor is \(1-aU^{-s_0\epsilon}\) with \(a\)
an integral unit, since the fixed norm factor is prime to \(\ell\).
For unit \(U\) this is either \(U^{-1}(U-a)\) or \(-a(U-a^{-1})\).

For the row polynomials the extra factors to control are \(\det(U\rho(\phi_P)-I)\) at both
readings of each nonhelper pair. Each is a unit multiple of a monic polynomial since
\(\rho(\phi_P)\) is integral and invertible. The signed factors are the preceding linear
factors. If there are \(a\) signed families, the total degree of the guard factors is at most
\(D_*=2J_0\sum_i d_i+4J_0a\). The one-variable torsion lemma proved above applies to each of
the row line polynomials and the signed helper polynomials with the target given by its
displayed valuation bound at \(U=1\). The Gauss norm on the disc in \(U-1\) is at least the
absolute value at its center. Include the monic factors with total
degree bound \(D_*\) in \eqref{eq:weighted-torsion-guards}. With
\((D_*+2)(-\log_p s)<c_\ell/2\), the common lemma chooses one
\(u\in\mu_{p^k}\) with valuation increase for each line plus total
guard valuation at most \(c_\ell/2\). Its threshold
\(k\) depends only on the fixed lower targets and the degree bound for the guards. Thus \(k\)
can be fixed before \(N_{\mathrm{ray}}\) and before choosing the primes.
At this \(u\) the removal-of-ties calculation bounds the normalized
length of the untied row module by \(10 f d_i c_\ell+c_\ell/2\).
The imprimitive norm identities bound the valuation of the signed
full-modulus value by the untwisted valuation plus \(8c_\ell+c_\ell/2\).
The separate line points for these inputs share the helper coordinate \(u\).

Now construct the second row polynomials \(F_i\) for the untied relations, sharp at the
specific points just obtained over the valuation ring of a finite coefficient extension
containing \(O\), \(u\) and the signed coefficients. Use the full-modulus signed polynomials.
The inequalities \(|y_P-1|_p^{p^k}\le |p|_p\) hold for every center. Take \(N_{\mathrm{ray}}\ge k+2K_0\) also
beyond the degree-free threshold in the multivariate lemma above, with \(a_0=p^k\), the
preceding valuation bounds as targets, \(q=J_0\), and losses at most \(c_\ell/2\) in that
lemma. The targets and the bound on the number of coordinates fix an admissible
\(N_{\mathrm{ray}}\) before we build the pencil. The multivariate lemma
gives one torsion tuple whose first \(m\) powers satisfy all the bounds. Taking its monic factors
\(X^b-1\), \(1\le b\le m\), with loss per coordinate less than \(c_\ell/J_0\) gives exact
support at every power, and bounds the sum of the inertia-generator valuations at each power
by \(c_\ell\). The ray construction identifies the tuple with the inverse avatar
of a single character, trivial on the prescribed local groups above \(\ell\).
Its powers give the required common conductor at both coefficient readings.

The total row bound is \((10fd_i+1)c_\ell\). For each signed family the total increase in
valuation is at most \(9c_\ell\). The conductor norm is a \(p\)-unit. By the exact-conductor
value relation this gives
\(\log|j_\iota(\rho_{p,s}(\theta^j)^{-1})|_\ell\le9c_\ell\log\ell=v_\ell\) for each critical
pair and sign, including the square of the ratio at rank two.

\teamanchor{proof.weighted-fit-denominators}%
\subsection{Split Hecke tests at the selected reading}
\teamanchor{proof.weighted-fit-hecke-packets}%
Fix an auxiliary pair and the corresponding power of the common
fitted twist. Let
\(\xi_w=(A_wq_w^{t'-1})^{-1}\) be the test parameter at an
eligible split place. The
\hyperlink{proof.weighted-genuine-theta-annihilator}{spherical kernel identity}
gives \(H_w(\xi_w)=0\) on the genuine lift image. We prove a local
determinant bound for this image \(Z\) and label idempotent \(e_c\).
The left vectors are integral at all readings above \(\ell\) and the
right vectors are integral at \(j_\iota\). Each right vector is
orthogonal to \(Z^\perp\cap\operatorname{im}e_c\cap\ker H_w(\xi_w)\)
at the applicable split tests.

\paragraph{The local Hecke polynomial.}
\teamanchor{proof.weighted-fit-string-orthogonality}%
At a split place \(w\) write \(q=\operatorname{N}w\) and let \(\pi\)
be the unitary local action of \(\mathrm{GL}_n(E_w)\). Let \(I_w\)
be the upper pro-\(p_w\) Iwahori, where \(p_w=\operatorname{char}k_w\),
and \(P_I\) its orthogonal averaging operator. For a uniformizer \(\varpi\), put
\(t_w=\operatorname{diag}(\varpi,1,\ldots,1)\). On \(I_w\)-fixed
vectors the unnormalized Hecke operator \(U\) of \(I_wt_wI_w\)
is \(q^{n-1}P_I\pi(t_w)\). The \(q^{n-1}\) translations are
indexed by the freely varying first-row entries of
\(I_w/(I_w\cap t_wI_wt_w^{-1})\).

Let \(x\) be a nonzero spherical eigenvector at \(w\), and \(s_j\) the
eigenvalue of the sum of the translations indexed by sublattices
of \(\mathcal O_w^n\) containing \(\varpi\mathcal O_w^n\) and having
residue codimension \(j\). For a lattice \(L\), its translate
\(x_L\) is well defined because \(x\) is spherical. Write \(T_j\)
for the corresponding partial sum over the lattices whose reduction
contains the first line. Thus \(T_0=x\), \(T_n=0\), and
\(s_n\pi(t_w^{-1})x=T_{n-1}\), since the full top spherical
translation is by \(\varpi I_n\). It follows that \(s_n\ne0\).

These sums are \(I_w\)-fixed. For \(0\le j<n\),
\[
 U T_j=q^j(s_{j+1}x-T_{j+1}).
\]
Indeed \(t_w\) takes a lattice containing the first coordinate
line modulo \(\varpi\) to a lattice whose reduction lies in the
tail \(k_w^{n-1}\) and has dimension \(n-1-j\). The upper row
unipotents in \(I_w\) add all linear maps from that tail subspace
to the first line. Each one occurs with relative measure
\(q^{-(n-1-j)}\) under the average. The tail action permutes
the summed subspaces. All subspaces of codimension \(j+1\)
avoiding the first line occur as these graphs.

The adjoint on the \(I_w\)-fixed subspace is
\(U^*=q^{n-1}P_I\pi(t_w^{-1})\). For \(1\le j<n\), applying
\(t_w^{-1}\) to all the lattices of residue codimension \(j\)
gives \(T_{j-1}\) together with the translates at
\[
 \mathcal O_w(\varpi^{-1}e_1+\widetilde c)+L_W,\qquad
 W\subseteq k_w^{n-1},\quad
 \dim W=n-1-j,\quad
 c\in k_w^{n-1}/W ,
\]
where \(L_W\) is the inverse image of \(W\) in the tail lattice.
For subspaces containing the line, this is \(c=0\). For a graph
of a nonzero functional, \(W\) is its kernel and \(c\) is the
coset of the vectors of functional value \(1\). The graphs of
the zero functional give \(T_{j-1}\). The lower column
unipotents with entries in \(\varpi\mathcal O_w\) translate
\(c\) uniformly through its \(q^j\) possibilities, and the
tail action permutes \(W\). Averaging the transforms of
\(T_j\) gives \(q^{-j}\) times the sum over the displayed
family. Thus
\[
 s_j U^*x=q^{n-1}T_{j-1}+q^j U^*T_j,\qquad
 U^*x=q^{n-1}T_{n-1}/s_n,\qquad
 UU^*x=q^{2n-2}x .
\]

Let \(P_j(Z)=\sum_{i=0}^j(-1)^i q^{i(i-1)/2}s_iZ^{j-i}\),
where \(s_0=1\), and let \(P_x=P_n\) be the monic spherical
Hecke polynomial. The forward recurrence gives
\(P_j(U)x=(-1)^j q^{j(j-1)/2} T_j\).
If \(P_x(c)=0\), put \(z=(P_x(Z)/(Z-c))(U)x\). Then \(Uz=cz\).
Expand \(P_x(Z)/(Z-c)=\sum_{j<n}c^{n-1-j}P_j(Z)\).
The adjoint recurrence gives
\[
 cU^*z=q^{-n}P_x(qc)U^*x+q^{n-2}z .
\]
For this calculation the term with \(s_n U^*x\) cancels the
missing last \(T_{n-1}\) term by the displayed endpoint identity.
Taking the inner product of \(U^*x\) with this formula, with the
second argument linear, yields
\[
 c(q^n-1)\langle x,z\rangle=P_x(qc)\langle x,x\rangle .
\]
Every root \(c\) is nonzero since \(s_n\ne0\).
Taking the inner product with \(z\) and using \(Uz=cz\) gives
\[
 (|c|^2-q^{n-2})\|z\|^2
   =\frac{q^{-n}|P_x(qc)|^2}{q^n-1}\,\|x\|^2 .
\]
If \(|c|^2<q^{n-2}\), then \(P_x(qc)=0\).
Whenever \(P_x(qc)=0\), the adjoint identity gives
\(U^*z=q^{n-2}z/c\) and \(\langle x,z\rangle=0\).
It follows that \(z\) is orthogonal to every \(U^i x\), and
hence zero. The cyclic space generated by \(x\) under \(U\)
is the span of the \(T_j\), so both \(U\) and \(U^*\) preserve it.

The roots of \(P_x\) are also closed under
\(c\mapsto q^{n-1}/\overline c\).
Indeed, the inverse of the \(i\)-th minuscule double coset
is the \((n-i)\)-th minuscule double coset multiplied by
\((\varpi I_n)^{-1}\). The adjunction on spherical vectors
gives \(s_{n-i}=s_n\overline{s_i}\). Substituting the
coefficients of \(P_x\) then gives
\[
 Z^n\overline{P_x(q^{n-1}/\overline Z)}
   =(-1)^n q^{n(n-1)/2}s_n^{-1}P_x(Z).
\]

\paragraph{Cofinality on the fixed denominator packet.}
\teamanchor{proof.weighted-fit-packet-cofinality}%
Fix the auxiliary pair of ranks \(r'\) and \(n\), its
base level and label, the coefficient reading \(j_\iota\),
and the chosen auxiliary twist \(\vartheta\) with inverse
avatar \(\psi\). Put \(t'=n-r'\). Denote the attached
normalized representations of the finite set of base
packets by \(N_x\), and let \(x_0\) be the genuine packet
under test. Its main block is \(U_0=\psi T\) for the same
row \(T\) as in the Selmer estimate. By
\eqref{eq:weighted-fit-galois-string} its characteristic
polynomial at \(g\) is that of \(U_0(g)\) times
\(\prod_{0\le i<t'}(X-\chi(g)^{-i})\).
A packet is weak when each \(N_x(g)\)
has eigenvalue \(1\). The stable integral lattices of \(N_x\)
and \(U_0\) give integral characteristic polynomials.

Write \(q=\operatorname{N}w\) and \(\phi\) for the
geometric Frobenius of an off-level split datum. Let \(A_w\)
be the scalar of the spherical test. Thus the multiplier
in \(N_x(\phi)\) relative to the attached representation is
\(j_\iota(A_w)^{-1}\), and
\(|A_w|_{\mathbf C}^2=q^{r'}\). Its \(\ell\)-adic image has
norm \(1\), by continuity of the normalizing character
on the compact Galois group. The
\hyperlink{proof.weighted-fit-split-wd}{split spherical comparison}
at \(w\nmid\ell\) gives
\[
 C_{x,w}(X)=j_\iota(A_w)^{-n}j_\iota\bigl(P_{x,w}(A_w X)\bigr)
           =\det(X-N_x(\phi)),
\]
where \(P_{x,w}\) is the monic spherical Hecke polynomial and
\(j_\iota\) acts on the coefficients. Thus \(P_{x,w}(A_w)=0\)
on every weak packet.

For the spherical eigenvector on this packet, the
\hyperlink{proof.weighted-fit-string-orthogonality}{local Hecke polynomial}
\(P_x\) is \(P_{x,w}\), with coefficient
\((-1)^i q^{i(i-1)/2}s_i\) in degree \(n-i\).
Starting with the root \(A_w\), the local norm identity gives
the roots \(A_wq^i\) through \(i=\lfloor(t'-1)/2\rfloor\).
At each preceding index \(i\) one has \(2i<t'-2\), so
\[
 |A_wq^i|^2=q^{n-t'+2i}<q^{n-2}.
\]
The reciprocal-conjugate root symmetry sends \(A_wq^i\) to
\(A_wq^{t'-1-i}\) because \(|A_w|^2=q^{n-t'}\).
This gives the distinct exact roots \(A_wq^i\) for \(0\le i<t'\).
In particular the reciprocal test at
\(\xi_w=(A_wq^{t'-1})^{-1}\) vanishes on weak packets.

Use the distinguished row's scalar inertia element
\(\gamma_{\mathrm{sc}}\) at a chosen level prime off \(\ell\)
and write \(T(\gamma_{\mathrm{sc}})=yI\). The label
calculation above gives residual order \(>4r'+2\) for
\(y\). The auxiliary twist and its conjugate conductor
avoid all the chosen level primes, and \(\chi\) is
unramified at this prime. Thus
\(\psi(\gamma_{\mathrm{sc}})=\chi(\gamma_{\mathrm{sc}})=1\).
The powers \(y^{i\ell^\nu}\), \(0\le i\le r'\), have
distinct residues for every \(\nu\), since taking an
\(\ell^\nu\)-power is injective in the residue field.
For any \(g\in G_E\), the residual polynomial
\(\det(1-ZU_0(g))\) has degree at most \(r'\) and constant
term \(1\). Choose \(i\) for which its value at the
residue of \(y^{i\ell^\nu}\) is nonzero. Then
\(\delta=\gamma_{\mathrm{sc}}^i\) lies in \(\ker\chi\), and
\(\det(1-U_0(\delta^{\ell^\nu}g))\) is an \(\ell\)-adic unit.
This unit condition persists throughout an open neighborhood
of \(\delta^{\ell^\nu}g\).

For each weak packet, the string gives \(C_{x,w}=B_w T_{x,w}\),
where \(B_w(X)=\prod_{0\le i<t'}(X-q^i)\). Since \(C_{x,w}\)
is integral and \(B_w\) is monic and integral, \(T_{x,w}\)
is integral. If the packet is residually congruent to \(x_0\),
then \(C_{x,w}\equiv B_w\det(X-U_0(\phi))\) modulo the maximal
ideal, since \(\chi(\phi)^{-1}=q\). Cancel the reduced monic
factor \(B_w\). The unit test on \(U_0(\phi)\) now gives
that \(T_{x,w}(1)\) is a unit.
The product \(e_w\) of the integral polynomials
\(T_{x,w}/T_{x,w}(1)\) has value \(1\) at \(1\).
Each exact Hecke quotient in the rescaled variable differs
from \(T_{x,w}\) by a nonzero scalar, so it divides \(e_w\)
over the coefficient field.

Intersect any prescribed neighborhood of \(\delta^{\ell^\nu}g\)
with the open unit condition. Chebotarev gives a degree-one
Frobenius datum there, excluding the base-level bad places,
the coefficient prime, the conductor of the fixed twist,
their conjugates and any further finite set required by the
triangle. Exact local comparison at this eligible place
serves every base packet. In the triangular application
the prescribed neighborhood includes membership in \(G_\nu\)
and the evaluation conditions. The scalar perturbation
\(\delta^{\ell^\nu}\) contributes zero to the additive
evaluations on \(G_\nu\).%

For each packet whose Galois characteristic polynomial differs
from that of \(x_0\) on residue coefficients, choose a
coefficient function \(h\) at a group element witnessing the
difference. Chebotarev and exact local comparison express \(h\)
as a limit of normalized spherical Hecke coefficients.
Preservation of the Weyl integral class values is a closed
condition, so \(h\) is an integral Hecke function and
\(h-h(x)\) vanishes at that packet and has unit value at
\(x_0\). Write \(A\) for the product over all residue-incompatible
base packets of these integral functions. Its value at \(x_0\) is a
unit.

\paragraph{The triangular and first-order inputs.}
\teamanchor{proof.weighted-fit-first-order}%
Let \(t'\) be the rank difference of the auxiliary pair in this
denominator test. Choose a cyclotomic separator \(\gamma_{\rm cyc}\) with
\(\chi(\gamma_{\rm cyc})^j-1\mid\ell^{h_0}\) for \(0<j<t'\).
For \(\ell\le h_2^2\) use Frobenius above one of the designated
primes \(g_i\ne\ell\): every \(g_i^j-1\) for \(0<j<t\) divides \(G\),
so one may take \(h_0\le v_\ell(G)\). For \(\ell>h_2^2\) the base
is unramified over \(\mathbf Q_\ell\) because its cyclotomic conductor
is smaller than \(h_2\). Use cyclotomic inertia with residue order
\(\ell-1>t-1\) and \(h_0=0\). Set \(a=\gamma_{\rm cyc}^{-1}\) and
\(h_*=H=h_2h_0\). The assembled auxiliary
primes have \(q_w\equiv1\bmod\ell^\nu\) and avoid the conductor
of the fitted twist.

\paragraph{Separating the test from the unwanted packets.}
\teamanchor{proof.weighted-fit-hecke-separator}%
For the fixed tuple label \(c\), use the base space containing
the image of its idempotent \(e_c\). The finite group character
formula shows that \(G e_c\) preserves the integral smooth
forms at \(j_\iota\): the group order divides \(G\), the
character values are algebraic integers, and the tame factors
are units. Work packetwise on this base level and then at the
indicated Taylor--Wiles level. Take the Ribet normalizer
\[
 B_x=N_x(\gamma_0 a)-I-y_0(N_x(a)-I)
          +\ell^{M_\ell+h_*}\sum_g \lambda_g(N_x(g)-I),
 \qquad b_x=\det B_x ,
\]
where \(\gamma_0,y_0\) are the scalar data on \(x_0\) in its
short Selmer condition and \(a=\gamma_{\rm cyc}^{-1}\).
For every genuine packet \(b_x=0\) by the trivial summand in
\eqref{eq:weighted-fit-galois-string}. For every nonweak base packet there is \(g\) with
\(\det(N_x(g)-I)\ne0\). One can choose the finitely supported
nonnegative integers \(\lambda_g\) so \(b_x\ne0\) on all such
packets. Add the terms successively: at the next packet the
determinant as a polynomial in the new integer coefficient
has nonzero leading term, and the determinants on the
previous packets are nonzero at coefficient zero. Avoid
their finitely many roots. Each \(b_x\) is integral by the
stable lattice. The polynomial
\[
 p(T)=\prod_{x\ {\rm nonweak}}(T-b_x)
\]
is integral and \(p(0)\ne0\), with the empty product equal to
\(1\). The base normalizer and \(p(0)\) here are fixed before
choosing the depth of the triangular primes. The locus
\(p(b_x)\ne0\) on the base is contained in the weak packets.
Thus the fixed base function \(T=Ap(b)\) is supported on weak
packets residually congruent to \(x_0\).

Write \(l=e_c\Xi'\) and \(w=e_cP_Z\Xi'\). The commuting normal
Hecke actions and \(e_c\) preserve the orthogonal decomposition
by packets, and \(Z\) is an invariant subspace. Thus the
weak-packet components of \(l-w\) lie in
\(\operatorname{im}e_c\cap Z^\perp\cap\ker H_v(\xi_v)\) for
an eligible split \(v\). The right-hand test makes \(\Xi'\)
orthogonal to each such component. Since the component lies in
\(\operatorname{im}e_c\), it is also orthogonal to \(l\) by
self-adjointness of \(e_c\), and to \(w\) because \(w\) lies in
\(Z\). Thus these components vanish, and \(l,w\) agree after
every diagonal operation supported where
\(p(b_x)\ne0\). The form \(w\) is supported on the genuine packets.%

\paragraph{Uniform detection of the unramified Tate cocycles.}
\teamanchor{proof.weighted-fit-triangle-detection}%
Let \(E\subseteq\mathbf Q(\zeta_N)\) and let \(\chi\) be the
\(\ell\)-adic cyclotomic character on \(G_E\). There is a finite
set \(S_{\rm det}\subset G_E\) that detects every continuous
\(O/\ell^\nu O\)-valued cocycle for \(\chi^{-e}\) unramified off
\(\ell\), for every \(\nu\ge1\), \(e\ge0\), and ring of integers
\(O\) of a finite extension of \(\mathbf Q_\ell\). Each such
cocycle is zero on the inertia groups outside the allowed set,
and vanishing on \(S_{\rm det}\) forces it to vanish everywhere.
The same set satisfies
\(\#S_{\rm det}\le y^{20}\) for \(N\le y\) and \(\ell\le y^2\).

Put \(M'=N\ell^2\), \(F=\mathbf Q(\zeta_{M'})\), and \(d=[F:\mathbf
Q]\le M'\). Since \(M'\ge4\), the field \(F\) is totally imaginary.
Take coset representatives for \(G_E/G_F\) and lifts
in \(G_F\) of a basis of the maximal elementary abelian
\(\ell\)-quotient of \(G_F\) unramified away from \(\ell\).
Global Artin reciprocity
\cite[Ch.~VII, \S3 and Ch.~VIII, \S\S1--2]{fitting-artin-tate}
bounds the dimension of that quotient by
\[
 \dim_{\mathbf F_\ell}\operatorname{Cl}(F)/\ell+
 \sum_{v\mid\ell}\dim_{\mathbf F_\ell}
 \mathcal O_{F_v}^{\times}/(\mathcal O_{F_v}^{\times})^\ell
 \ \le\ \log_\ell h_F+2d.
\]
Indeed, in the inverse limit of the ray class groups for
moduli supported above \(\ell\), the kernel of passage to the ordinary
class group is the image of the product of local unit groups.
At \(v\mid\ell\) the deep principal units are isomorphic by the
local logarithm to a full additive lattice of rank
\([F_v:\mathbf Q_\ell]\). The pro-\(\ell\) unit group has this
rank and cyclic torsion (the local \(\ell\)-power roots of
unity). Summing its generator bounds uses
\(\sum_{v\mid\ell}[F_v:\mathbf Q_\ell]=d\) and
\(\#\{v\mid\ell\}\le d\).

The cyclotomic different gives \(|\operatorname{disc}(F)|\le(M')^d\).
Use the \hyperlink{proof.weighted-definite-class-count}{Minkowski and zeta
bound for the class number} with \(X_F=(4/\pi)^{d/2}
\sqrt{|\operatorname{disc}(F)|}\). It gives
\[
 h_F\le X_F^2\zeta_F(2)\le\bigl((4/\pi)\zeta(2)M'\bigr)^d
       \le (M')^{2d}.
\]
Thus \(\#S_{\rm det}\le d+2d\log_\ell M'+2d\le3(M')^3\),
using \(d\le M'\), \(M'\ge4\) and \(\log_\ell M'\le M'\).
If \(N\le y\) and \(\ell\le y^2\), then \(M'\le y^5\) and
\(3y^{15}\le y^{20}\).

For detection, fix the module \(M=O/\ell^\nu O\) and
induct on \(k\) for cocycles with values in \(M[\ell^k]\),
starting with the zero module at \(k=0\). If \(z\) vanishes
on \(S_{\rm det}\), so does \(\ell z\), which takes values
in \(M[\ell^{k-1}]\) and is zero by induction. The resulting
\(\ell\)-torsion-valued restriction to \(G_F\) is a
homomorphism, since \(F\) contains \(\mu_\ell\). It is
unramified off \(\ell\) and vanishes on the chosen
generators, hence is zero. For \(b\in G_F\) and a chosen
coset representative \(s\), the identity
\(z(sb)=z(s)+\chi(s)^{-e}z(b)\) gives \(z=0\).

\paragraph{Triangular primes from the primitive reciprocity laws.}
\teamanchor{proof.weighted-fit-triangle-assembly}%
Fix the field \(E\), selected coefficient prime \(\ell\),
denominator test and fitted twist of this application.
Here \(E\) is the CM field containing \(\mu_{5040}\).
The number of complex places is at least \(\varphi(5040)/2\ge4\).
The extension \(E/E^+\) is \hyperlink{proof.weighted-datum-characters}
{unramified at finite places}.
Use \(N\) equal to the cyclotomic conductor used for \(E\),
\(y=h_2\), and \(t_{\mathrm a}>0\) equal to the rank difference of
the auxiliary pair in the current denominator test. Use the
cyclotomic separator \(\gamma_{\rm cyc}\) and loss \(h_0\) described above.
Thus \(N+t_{\mathrm a}<y\), \(\ell\le y^2\) or \(h_0=0\), and
\[
 \chi(\gamma_{\rm cyc})^j-1\mid\ell^{h_0}\quad(0<j<t_{\mathrm a}).
\]
Here \(y\ge t_{\mathrm a}+2\). For \(0\le e,k<t_{\mathrm a}\)
with \(k\ne e\), every difference
\(\chi(\gamma_{\rm cyc})^e-\chi(\gamma_{\rm cyc})^k\) is a unit times a signed
difference \(\chi(\gamma_{\rm cyc})^j-1\) with \(0<j<t_{\mathrm a}\).
Thus the character-separation product
\[
 \prod_{\substack{0\le k<t_{\mathrm a}\\ k\ne e}}
      \bigl(\chi(\gamma_{\rm cyc})^e-\chi(\gamma_{\rm cyc})^k\bigr)\mid\ell^H
       \qquad (0\le e<t_{\mathrm a})
\]
has the required divisibility in \(\mathbf Z_\ell\), including
the empty product if \(t_{\mathrm a}=1\). For \(t_{\mathrm a}>1\)
one also has \(v_\ell(4)\le h_0\). At \(\ell=2\) this uses
\(\mu_4\subset E\) and the nonzero difference at exponent \(1\);
at odd \(\ell\) it holds because \(v_\ell(4)=0\). It follows for
\(0<e<t_{\mathrm a}\) that \(4(\chi(a)^{-e}-1)^2\mid\ell^H\)
in \(\mathbf Z_\ell\), hence also in \(O\).

For each \(\nu\ge1\),
put \(A=\mathbf Z/\ell^\nu\) and \(G_\nu=\ker(\chi\bmod\ell^\nu)\).
An even cocycle of type \(e\) has values in \(O/\ell^\nu O\)
with action \(\chi^{-e}\), is invariant under \(g\mapsto g^c\)
for the fixed complex conjugation \(c\), and vanishes on the
intersection of each decomposition group above \(\ell\) with
\(\ker\chi\). Its other possible ramification off \(\ell\) is
at the indicated set of split primes and their conjugates.

The primitive law uses the earlier places of the same type. For a
list of \(s\) earlier type-\(e\) Frobenius data, off \(\ell\),
at degree-one primes over distinct primes of \(E^+\), with
Frobenii in \(G_\nu\), prescribe at most \(s\) elements of
\(G_\nu\). There is a locally constant \(z:G_E\to A\) that
vanishes on these elements and takes a unit value on \(G_\nu\).
Its restriction to \(G_\nu\) is additive and satisfies
\[
 z(gbg^{-1})=\chi(g)^{e+1}z(b),\qquad
 z(b^c)=-z(b)\qquad (g\in G_E,\ b\in G_\nu).
\]
It comes with a finite exceptional set of primes of \(E^+\).
For a further family of \(\nu\)-split Frobenius data
\((w_i,\phi_i)\) over distinct primes outside this set, if
\(z(\phi_i)=0\) except possibly at \(j\), every even
type-\(e\) cocycle \(b\) ramified only at \(\ell,w_i,\bar w_i\)
and vanishing at the earlier listed type-\(e\) Frobenii
satisfies
\[
 n\,b(\tau_j)=0\qquad\text{whenever }2z(\phi_j)\mid n
 \text{ in }A .
\]
Here \(\tau_j\) is the tame generator at the chosen place
above \(w_j\) in its Frobenius datum. We use this assertion
with \(n=\ell^H\), including its factor \(2\) in residue
characteristic \(2\).

\paragraph{Primitive reciprocity on the real subfield.}
\teamanchor{proof.weighted-fit-primitive-reciprocity}%
Put \(K=E^+\) and retain the fixed complex conjugation \(c\).
Since \(E/K\) is unramified, every prime of \(E\) of prime norm
lies over a split prime of \(K\).
Write \(\chi_K\) for the cyclotomic character on \(G_K\).
Extend its restriction \(\chi\) from \(G_E\) to the character
\(\kappa(gc^a)=\chi(g)\) of \(G_K\), for \(a=0,1\). The
cyclotomic character is invariant under conjugation by \(c\), so
this is a character, unramified away from \(\ell\) at finite
places. Every real complex conjugation has \(\kappa\)-value \(1\).
At odd \(\ell\), \(\mathbf Z_\ell^\times\) is procyclic. At
\(\ell=2\), the inclusion \(\mu_4\subseteq E\) puts the image
of \(\kappa\) in \(1+4\mathbf Z_2\), also procyclic.

Fix \(\nu\ge1\), let \(A=\mathbf Z/\ell^\nu\), and put
\[
 M=A(\kappa^{-e}),\qquad B=\operatorname{Hom}(M,\mu_{\ell^\nu}),
 \qquad U=G_{E(\mu_{\ell^\nu})}=G_\nu .
\]
Both coefficient modules are trivial on \(U\), and \(G_K/U\)
is the product of the group of order two generated by \(c\)
and the cyclic image of \(\chi\bmod\ell^\nu\) on \(G_E\).
The character of \(B\) is \(\chi_K\kappa^e\bmod\ell^\nu\).
Write \(P_0\) for the \(s\) distinct primes of \(K\) below the
earlier type-\(e\) data. Let \(k\le s\) be the number of
prescribed elements \(u_1,\ldots,u_k\in U\). Let \(S\) consist
of \(P_0\), the primes over \(\ell\) and the real places.

Use Tate's local pairings for \(M,B\)
\cite[Theorems~2.1 and~2.4]{tate-local} and Poitou--Tate
orthogonality of the two global localization images
\cite[Theorem~3.1]{tate-local}
\cite[\v{C}esnavi\v{c}ius, Theorems~5.1 and~6.2]{fitting-cesnavicius}.
For any finite set \(V\) of test primes split in \(E(\mu_{\ell^\nu})/K\)
and disjoint from \(S\), take the following local conditions for
primal cocycles. At \(v\mid\ell\), require zero on
\(D_v\cap\ker\kappa\), with \(D_v\) the chosen decomposition
group in \(G_K\). At \(P_0\) and at the real places require zero
on \(D_v\). Allow all cocycles at \(V\) and unramified cocycles
at other finite places. The conditions include all local
coboundaries. At \(P_0\) the chosen Frobenius is in \(U\), so
the entire local coefficient action is trivial. At \(V\) a
local primal cocycle is determined by its unramified and tame
coordinates. Evaluation on an \(\ell^\nu\)-tame generator
\(\tau_v\) gives the tame coordinate. By
\eqref{eq:weighted-split-tame-cup}, the local unramified dual
group pairs perfectly with this coordinate. In the cyclic
coefficients the pairing is the product of the tame and dual
Frobenius values divided by \(\ell^\nu\), with a unit determined
by the generators. At all finite places off
\(\ell\) where the modules are unramified, the unramified
subgroups are mutual annihilators. At a real place the degree
one local group in Tate duality is the usual \(H^1\), including
at \(\ell=2\) \cite[\S4.2]{fitting-cesnavicius}.

Write \(\bar M=M[\ell]\) and
\(\bar B=\operatorname{Hom}(\bar M,\mu_\ell)\).
Choose \(V\) using the two finite groups
\(H^1(G_{K,S},\bar B)\) and \(H^1(G_{K,S},B)\), where
\(G_{K,S}\) is the Galois group unramified outside \(S\).
Finiteness follows from the finite-coefficient global duality
theorem. For each element of the first group with nonzero
restriction to \(U\), choose a witness in \(U\) with nonzero
value. Add a distinct prime to \(V\) with an arithmetic
Frobenius in \(U\) having this value. For each \(u_i\), add a
distinct prime \(v_i\) whose arithmetic Frobenius in \(U\) has
the same values as \(u_i\) under all classes of the second
group. Restrictions to \(U\) are homomorphisms independent of
the choice of cocycle representative, so these conditions
specify open neighborhoods in \(G_K\). The
\hyperlink{proof.weighted-fit-ray-primes}{degree-one Chebotarev choice}
gives primes with chosen places above them outside any finite
exclusions. Each of these primes splits in the fixed
field of \(U\). Extra primes split in that field may also
be included in \(V\).

Let \(Y_\nu\) be the group of primal global cocycles with the
listed conditions. Its \(\ell\)-torsion is exactly the group
of cocycles with those conditions valued in \(\bar M\).
The dual Selmer conditions for \(\bar B\) are zero at \(V\),
since the primal conditions are full there. In particular
these dual classes are in \(H^1(G_{K,S},\bar B)\).
By the choice of \(V\), they restrict to zero on \(U\).
Inflation--restriction puts them in
\(H^1(G_K/U,\bar B)\). This last group has dimension at most
\(1+h^0(K,\bar B)\). A cocycle on the two-generated group
\(G_K/U\) is determined by its two values on generators, and
its coboundaries have dimension \(1-h^0(K,\bar B)\).

Apply \eqref{eq:weighted-selmer-order} to \(\bar M\) over \(K\)
with \(O=\mathbf Z_\ell\) and \(S'=S\cup V\). At \(v\mid\ell\)
the permitted cocycles factor through the procyclic group
\(\kappa(D_v)\), and evaluation on a generator is injective.
Thus \(\dim Z_v\le 1\) there. The local cocycle space is zero
at \(P_0\) and at each of the \([K:\mathbf Q]\) real places,
so each contributes \(-1\). At \(V\) the two coordinates
give \(\dim Z_v=2\) and a contribution of \(1\).
Adding back the global coboundary dimension
\(1-h^0(K,\bar M)\) yields
\[
 \dim_{\mathbf F_\ell}Y_\nu[\ell]
 \le |V|+2-s-[K:\mathbf Q]\le |V|-k-1 .
\]
This calculation uses the group killed by \(\ell\) at the
original depth. It therefore controls the number of
generators of \(Y_\nu\) over \(A\).

Let \(D\subseteq A^V\) be generated by the tame evaluation
vectors of \(Y_\nu\) and the \(k\) coordinate vectors of the
primes \(v_i\). The bound shows that \(D\) has at most
\(|V|-1\) generators. Smith form over \(A\) yields a vector
\(r\in A^V\) in its annihilator for the coordinate dot
product, with a unit coordinate. Indeed, in elementary-divisor
coordinates one index has zero cyclic summand, and the dual
coordinate vector is primitive. In particular \(r_{v_i}=0\).
Use the local unramified dual coordinates at \(V\) to
represent \(r\) by a tuple \(\beta_{\mathrm{loc}}\) whose
pairing with a primal local tuple is
\(\ell^{-\nu}\sum_{v\in V} r_v x_v(\tau_v)\bmod\mathbf Z\).
Set its coordinates on \(S\) equal to zero. Write \(I_M,I_B\)
for the localization images of the two full-depth modules
\(M,B\) on \(S\cup V\). The tuple annihilates
\(I_M\cap \prod_v L_v\), where \(L_v\) are the full-depth
primal conditions. By Poitou--Tate the annihilator of this
intersection is
\[
 I_B+\bigl(\textstyle\prod_v L_v\bigr)^\perp.
\]
Consequently a global class \(\beta\) has the same
localizations as \(\beta_{\mathrm{loc}}\) at \(V\), and meets
the dual conditions at \(S\). Since it is unramified at
\(V\), it comes from \(H^1(G_{K,S},B)\). Restrict a
representative to \(U\), identify the value module with \(A\)
by a generator of \(\mu_{\ell^\nu}\), and call the resulting
homomorphism \(z\). Then \(z(u_i)=0\) by the choice of \(v_i\).
A unit coordinate at \(V\) makes \(z\) a unit at its
arithmetic Frobenius. For \(g\in G_K\) and \(b\in U\), the
cocycle identity gives
\(z(gbg^{-1})=\chi_K(g)\kappa(g)^e z(b)\). Its two
specializations give the required twist and oddness.
Extend \(z\) by zero on the open-and-closed complement of
\(U\) in \(G_E\). The resulting function is locally constant.

Take the finite exceptional set to contain the finite places
of \(S\) and \(V\). For any further family in the reciprocity
statement, first take an \(A\)-valued even cocycle \(b\) on
\(G_E\). It extends to a \(\kappa^{-e}\)-cocycle \(b^+\) on
\(G_K\) by \(b^+(gc^a)=b(g)\), using its evenness and
\(\kappa(c)=1\). At \(v\mid\ell\), for
\(g\in D_v\cap\ker\kappa\) one has \(g^2\in
G_E\cap D_v\cap\ker\chi\). Hence
\(2b^+(g)=b(g^2)=0\). At a real place the same calculation
uses the square of a complex conjugation. At \(P_0\), the
unramified restriction is zero on the prescribed geometric
Frobenius, and hence on the decomposition group. At every
remaining finite place where \(b\) is unramified, so is
\(b^+\), since the inertia group lies in \(G_E\).

Thus the local invariant of \((2b^+)\cup\beta\) is zero
at \(S\), by the dual conditions, and at every other
place outside the new ramification set, by unramifiedness.
At a new place the given geometric Frobenius and tame
generator are those of the same decomposition group over
\(K\), because the place splits in \(E\). The dual
Frobenius value is \(z(\phi_i)\), up to switching arithmetic
and geometric Frobenius. The sum of local invariants is
zero. Since all the other \(z(\phi_i)\) vanish, the pairing
at \(j\) gives \(2z(\phi_j)b(\tau_j)=0\) in \(A\), with a
unit change allowed for the given tame generator. This
implies the assertion for any multiple \(n\) of \(2z(\phi_j)\).
For \(O/\ell^\nu O\)-valued cocycles, take coordinates in a
\(\mathbf Z_\ell\)-basis of \(O\). All the local conditions
and equality at the prescribed points hold coordinatewise,
and the same \(z\) works on every coordinate.
Thus no division by \(2\) enters this reciprocity law.%

Order \(J=\{1,\ldots,t_{\mathrm a}-1\}\times S_{\rm det}\)
lexicographically, using any fixed order on \(S_{\rm det}\).
The first coordinate is the type. For the test point
\(s\in S_{\rm det}\) write \(g_s=(as)^{-1}sa\in\ker\chi\).
At depth \(\nu\) construct the primes, laws \(z_j\) and
exceptional sets in this order. Before the step
\(j=(e,s)\), the simultaneous image of \(G_\nu\) under the
earlier type-\(e\) laws is an \(A\)-submodule of \(A^q\),
where \(q\) is the number of those laws. Any submodule of
\(A^q\) is generated by at most \(q\) elements, by taking its
preimage in \(\mathbf Z_\ell^q\). Prescribe lifts of these
generators as the zeros of the new primitive law. Take an
element where the new law is a unit and multiply by powers
of the lifts to cancel its image under the earlier type-\(e\)
laws. The resulting \(b_0\in G_\nu\) still gives a unit value
for \(z_j\). For an integer \(m_0\) representing
\(\chi(\gamma_{\rm cyc})\) in \(A\), apply, successively for
\(0\le k<t_{\mathrm a}\), \(k\ne e\), the operations
\[
 b\ \longmapsto\
 (\gamma_{\rm cyc} b\gamma_{\rm cyc}^{-1}) b^{-m_0^{\,k+1}} .
\]
Each operation stays in \(G_\nu\) and multiplies the value
of a law of type \(d_0\) by \(m_0^{d_0+1}-m_0^{k+1}\).
The resulting element \(u\) kills all earlier laws. Also
\[
 z_j(u)=z_j(b_0)m_0^{t_{\mathrm a}-1}
     \prod_{k\ne e}(m_0^e-m_0^k).
\]
Lift \(z_j(b_0)\) to a unit in \(\mathbf Z_\ell\) and
lift \(m_0\bmod\ell^\nu\) by \(\chi(\gamma_{\rm cyc})\). The resulting
lift of \(4z_j(u)\) has valuation at most
\((t_{\mathrm a}-1)h_0+v_\ell(4)\le H\).
Reducing the divisibility in \(\mathbf Z_\ell\) gives
\(4z_j(u)\mid\ell^H\) in the ring \(A\), including
when \(H\ge\nu\) and the right-hand side is zero in \(A\).

Set \(g=g_sg_s^c u(u^c)^{-1}\). Apply the
\hyperlink{proof.weighted-fit-packet-cofinality}{cofinality on the fixed denominator packet}
at the already chosen twist. On the off-level set where the
distinguished unit test and weak-packet comparisons hold,
choose \(\delta\in\ker\chi\) such that the data are cofinal at
\(\delta^{\ell^\nu}g\). At this
element each of the laws has value \(2z_i(u)\), by oddness
and additivity on \(G_\nu\). Each even type-\(e\) cocycle
unramified away from \(\ell\) has value \(2b(g_s)\), by
evenness and additivity on \(G_\nu\). The factor
\(\delta^{\ell^\nu}\) contributes zero to all these values.
There are only finitely many such scalar \(A\)-valued
cocycles by detection. The values of all cocycles with
coefficients \(O/\ell^\nu O\) are then controlled in the
same neighborhood, by taking coordinates in a
\(\mathbf Z_\ell\)-basis of \(O\). Impose these finitely
many scalar conditions, the values of all current and
earlier laws, and membership in \(G_\nu\), which are open
conditions. The \hyperlink{proof.weighted-fit-ray-primes}{degree-one
Chebotarev choice} gives a prime \(w_j\) off \(\ell\) with a
Frobenius datum in this open set.
Exclude the conductor primes of the fixed twist,
the primes above the real primes already chosen or in the
current and earlier exceptional sets, and those ramified in \(E/E^+\). The
same datum gives \(\tau_j\) and \(\phi_j\); in particular
\(\operatorname{N} w_j\equiv1\bmod\ell^\nu\), by the
cyclotomic value \((\operatorname{N} w_j)^{-1}\)
of geometric Frobenius.

For an even cocycle of type \(e\) vanishing at the earlier
\(\tau_i\) and at the earlier \(\phi_i\) of type \(e\),
the earlier conjugate pairs can be removed from its
ramification set. Its restriction to old tame inertia is
additive, its value at the conjugate generator is zero by
evenness, and wild inertia at these primes has residue
characteristic different from \(\ell\). Apply the law \(z_j\)
to the current and later primes. All the later
\(z_j(\phi_i)\) vanish by construction, and
\(z_j(\phi_j)=2z_j(u)\), so \(\ell^H b(\tau_j)=0\).
Here the divisor in reciprocity is \(2z_j(\phi_j)=4z_j(u)\),
whose valuation was charged above.

For the remaining coboundary assertion, suppose \(b\) is
even of type \(e>0\), unramified off \(\ell\), and zero at
every \(\phi_j\) of type \(e\). Then \(2b(g_s)=0\) for
each test point \(s\). Put \(d_e(g)=\chi(g)^{-e}-1\).
The identity \((as)g_s=sa\) and the cocycle law give
\[
 d_e(a)(2b)(s)-d_e(s)(2b)(a)
       =-\chi(as)^{-e}(2b)(g_s)=0 .
\]
The expression \(d_e(a)(2b)(g)-d_e(g)(2b)(a)\) is an
unramified-off-\(\ell\) cocycle, so detection makes it zero
on \(G_E\). The argument works integrally at \(2\),
and is paired with
\(4d_e(a)^2\mid\ell^H\), already proved. Finally
\[
 (\#J+\#S_{\rm det})H=t_{\mathrm a}\#S_{\rm det}\,y h_0
     \le y^{22}h_0 .
\]
For \(h_0=0\) the cost is zero at every prime with a finite
detecting set. The ordered types and their count are
independent of \(\nu\). These are the triangular inputs to
the Tate-block argument on the current packet at the actual
depth. Each prime and its inverse-conjugate reading use the
same variable and the already chosen fitted character.

For a Tate character \(\xi=\chi^{-e}\), the paired differences
at \(\tau,\phi\) read \(c+c\circ\operatorname{conj}\), since
\(\xi(\tau)=\xi(\phi)=1\) modulo \(\ell^\nu\) and the conjugate
arguments are inverses. This even cocycle is subject to the
triangular relation. On the module left after all the prescribed
tame zeros and Frobenius equalities, the odd map
\(c\mapsto c\circ\operatorname{conj}-c\) has kernel killed by
\(C=\ell^{h_*}\) when \(e>0\). In its kernel \(c\) is even.
The triangle applied to \(c+c\circ\operatorname{conj}\) says
\(4(\xi(a)-1)c\) is a coboundary; the Ribet normalizer's
coboundary condition kills it on multiplying by \(\xi(a)-1\).
The factor \(4(\xi(a)-1)^2\) divides \(C\). This works at \(2\)
without a parity projector. The strict local condition away
from the ramified places follows from the local crystalline
relations: at \(\ell\), crystalline cocycles in \(O(-e)\)
vanish on the cyclotomic kernel for \(e>0\), since their rational
classes are coboundaries. For \(e=0\) the finite condition is
unramified and the final everywhere-unramified group is
bounded by the class number. Therefore the quotient used in
the Tate-block cost is bounded by the local defect and the
already established odd or class-number bound.

Adjoin one variable \(X_i\) per pair to the integral Hecke
algebra. The generators of the trace ideal include
\(\ell^\nu\operatorname{tr}N_x(g)\) and
\[
 \operatorname{tr}((N_x(\tau_i)-1)N_x(g))-
 X_i\operatorname{tr}(((X-1)e_i)(N_x(\phi_i))N_x(g)).
\]
To compare the inverse-conjugate reading in the same variable,
write \(\bar h=chc\). Polarization gives
\[
 \operatorname{tr}N_x((\bar h^{-1})^a g)=
 \chi(g)^{1-t'}\chi(h)^{a(t'-1)}
 \operatorname{tr}N_x\bigl(h^a(cgc)^{-1}\bigr).
\]
The factor \(\chi(h)^{a(t'-1)}\) is \(1\) modulo \(\ell^\nu\)
for \(h=\tau_i,\phi_i\).
Its error is thus in the trace ideal.

\paragraph{The first-order Ribet polynomial.}
\teamanchor{proof.weighted-fit-ribet-fitting}%
Fix the coefficient reading, auxiliary pair, tuple, fitted twist and
triangular primes of the preceding test. Write \(x_0\) for its
distinguished genuine packet, \(\mathcal X\subseteq Y\) for the genuine
packets, and \(Y\) for the finite catalogue at the deeper level.
Put \(P=\ell^\nu\), \(P_0=\ell^{M_\ell}\), \(C=\ell^{h_*}\), and
\(\Lambda=O[X_j:j\in J]\), where \(O\) is a common finite coefficient
DVR. On \(\mathcal X\) take the direct-sum lattice
\(U_x=\rho_x\oplus\bigoplus_{0\le e<t'}\xi_e\), with
\(\rho_x=T_x\psi\) and \(\xi_e=\chi^{-e}\). On the other packets
of \(Y\), write \(U_x\) for a stable integral model of the
normalized attachment. Enlarge \(O\) to
contain the coefficients of every \(e_j\) and the scalar data. The
normalized length of an \(O\)-module of finite length is its length
divided by \(v_O(\ell)\). Thus \(v_\ell(d)=v_O(d)/v_O(\ell)\) for
\(d\in O\).

Let \(S\) be the image of the integral Hecke algebra with the variables
adjoined, read in \(\prod_{x\in Y}\overline{\mathbf Q}_\ell[X_j:j\in J]\).
Its scalars contain the diagonal \(O\), and the normalized
characteristic-polynomial coefficients on every Galois element lie
in \(S\). Indeed the normalized spherical coefficients come from the
integral Hecke operators. Their value tuples lie in a finite
product of copies of \(O\) after a finite coefficient enlargement.
The \(O\)-submodule given by the constant Hecke algebra in that
product is finite and hence closed. Thus the coefficient tuples
at arbitrary Galois elements, obtained as Frobenius limits, still
lie in the integral Hecke algebra. Denote the trace ideal of the preceding
paragraph by \(\mathfrak I\subset S\). It contains the two copies of
each trace tie, with one \(X_j\) for both copies. Write
\(\tau_{j,+}=\tau_j\), \(\tau_{j,-}=(c\tau_jc^{-1})^{-1}\) and use the
same convention for \(\phi\). The \(e_j\) satisfy
\(e_j(\xi_e(\phi_{j,\pm}))\equiv1\bmod P\) for every \(e\), since
\(\xi_e(\phi_{j,\pm})\equiv1\bmod P\) and \(e_j(1)=1\).

\emph{A module of tied rows.}
Write \(A=\Lambda[G_E]\), with \([g]\) the basis element for \(g\),
and let \(U_x\), \(\rho_x\) and \(\eta_e\) denote the induced
representations of \(A\), the last given by
\(\eta_e([g])=\xi_e(g)\). Choose a finite list of group elements
\(g_i\) as follows. The first part consists of the two tame readings
\(\delta_v\) at each twist place and old level place away from \(\ell\).
The second part spans the tuples \((U_x(g)-I)_{x\in Y}\) over
\(O\), which is possible since this span is a submodule of a finite
free \(O\)-module. The last part is a set \(s\) formed from the
detecting set \(S_{\mathrm{det}}\) and all \(\tau_{j,\pm}\). An element
occurring in more than one part has a separate coordinate in each.
Choose constant coordinate vectors \(z(g)\) with
\(\sum_i z(g)_i(U_x(g_i)-I)=U_x(g)-I\) for every \(x\).
For a row \(w\), put \(V(w)=\sum_i w_i([g_i]-1)\).
Write \(\gamma_0,y_0\) for the scalar data of the short Selmer
condition on \(x_0\), and set
\[
 \omega=z(\gamma_0a)-y_0 z(a)+P_0C\sum_g\lambda_gz(g),
 \qquad B=V(\omega).
\]
Here \(a\) and \(\lambda_g\) are the separator and the correction
already chosen in the normalizer. Thus \(b_x=\det U_x(B)\) uses
the base-level normalizer evaluated on the deeper catalogue.

Let \(\mathfrak T\) consist of the elements \(b\in A\) for which
\((\operatorname{tr}U_x(b[g]))_x\in\mathfrak I\) for every \(g\).
Multiplication in \(A\), linearity and cyclicity of trace show that
\(\mathfrak T\) is a two-sided ideal. Define the left row module
\[
 \mathcal N=V^{-1}\bigl(\mathfrak T+(\ker\eta_0)B\bigr).
\]
It contains \(P A^{\{i\}}\), the rows
\[
 \begin{gathered}
 z(gh)-z(g)-[g]z(h),\qquad z(g_i)-\mathbf e_i,\qquad
 ([g]-1)\omega,\\
 z(\tau_{j,\pm})-X_j e_j([\phi_{j,\pm}])z(\phi_{j,\pm}),
 \end{gathered}
\]
and every constant row representing an \(O\)-linear relation among
the tuples \(U_x(g)-I\). These assertions follow by applying \(V\)
and then the \(U_x\). For the last displayed row the trace is exactly
the corresponding generator of \(\mathfrak I\).

For each old tame coordinate \(\delta_v=g_i\) the module also
contains \(o_v([\delta_v])\mathbf e_i\), where
\[
 o_v(Z)=
 \begin{cases}
   \psi(\delta_v)-Z,&\text{at a fitted-twist place},\\
   1+Z+\cdots+Z^{G-1},&\text{at an old level place}.
 \end{cases}
\]
The \hyperlink{proof.weighted-fit-quadratic-inertia}{inertia relations
for the fitted catalogue} give \(U_x(\delta_v)^G=I\) at the old
level places and the quadratic relation with roots \(1,\psi(\delta_v)\)
at the twist places. Both give
\(o_v(U_x(\delta_v))(U_x(\delta_v)-I)=0\) on all of \(Y\).
All \(\xi_e(\delta_v)\) equal \(1\).

\emph{The main-block determinant.}
Evaluate \(\mathcal N\) at all \(X_j=0\) through \(\rho_{x_0}\).
Let \(L\subseteq O^{r'|\{i\}|}\) be the span of the ordinary rows
of the resulting block rows. A vector \((w_i)\) modulo \(P_0\)
annihilating \(L\) gives
\(u(g)=\sum_i z(g)_i w_i\), a cocycle for \(\rho_{x_0}\) which
obeys the tuple relations and vanishes on the two readings of each
\(\tau_j\). The row \(([\gamma_0]-1)\omega\) forces
\((y_0-1)\sum_i\omega_iw_i=0\). Since \(y_0-1\) is a unit and
\(\rho_{x_0}(\gamma_0)=y_0 I\), the cocycle rule and \(P_0=0\) on
the coefficient module give
\(\sum_i\omega_iw_i=u(\gamma_0)\). Therefore \(u(\gamma_0)=0\).
The generator relations give \(u(g_i)=w_i\), so this map of
annihilators into cocycles is injective. These cocycles are
continuous because they factor by an \(O\)-linear map on the
finitely generated span of the tuples, which has its lattice
topology by Smith normal form. The tuple relations force
\(u(g)=0\) whenever every \(U_x(g)=I\), giving unramifiedness
outside \(\ell\), the old level, the fitted-twist places and
the triangular pairs. The two tame zeros remove the
triangular pairs from this list. The Artin--Rees graph
construction in the
\hyperlink{proof.weighted-fit-crystalline-duality}{local reduction}
applies to these cocycles and to the scalar cocycles below.

Let \(L_0\) denote the normalized crystalline defect on this
block, at \(P_0\), and \(L_e\) the corresponding defects on the
Tate blocks at \(P\). The preceding local reduction gives
\(L_0+\sum_e L_e\le4fr'\mathrm{loss}_{\mathrm{crys}}(\ell)\).
The short Selmer condition and this reduction bound the length
over \(O\) of the above annihilator by
\[
 b_{\mathrm{main}}
    =v_O(\ell)\bigl((10fr'+1)c_\ell+L_0\bigr)
    < v_O(P_0).
\]
The strict inequality uses the definition of \(b_\ell\) and
\(M_\ell>r b_\ell\). By \eqref{eq:weighted-smith-kernel}, every
Smith exponent contributes in full because the truncated sum is
below \(v_O(P_0)\). Hence \(L\) has full rank and its cokernel
length is at most \(b_{\mathrm{main}}\).

Full matrix span means \(\rho_{x_0}(\Lambda[G_E])|_{X=0}
=M_{r'}(O)\). Left multiplication by preimages of matrix units
permits placing any ordinary row of \(L\) in any one position of
an evaluated block row, with the other positions zero. Group a
basis of \(L\) into \(r'\)-row blocks and lift them in this way
to rows of a square matrix \(M_0\) over \(A\), all in \(\mathcal N\).
For \(x\in\mathcal X\) write \(D_x=\det\rho_x(M_0)\), the determinant
of the flattened main blocks over \(\Lambda\). Then
\(v_O(D_{x_0}(0))\le b_{\mathrm{main}}\).

\emph{The scalar rows and their relations.}
Apply \(\eta_e\) to the rows, discarding the first, old-tame
coordinates. Any \(O\)-linear form on the constant coordinate
space with values in \(O/P\) annihilating an indicated projected
relation module gives a scalar cocycle \(u(g)\) by evaluation
at \(z(g)\). Here and below annihilation means that the form
kills constant vectors whose images belong to the module.
The displayed rows supply the cocycle and tuple relations.
The old-tame coordinates have been discarded, so the generator
relations give \(u(\delta_v)=0\). The cocycles are therefore
continuous and unramified away from \(\ell\) and the new pairs.

If one of these cocycles is a coboundary
\(u(g)=(\xi_e(g)-1)m\), the row \(([g]-1)\omega\) gives
\((\xi_e(g)-1)u(\omega)=0\), where \(u(\omega)\) is the form
applied to \(\omega\). For \(e>0\), the triangular separation
gives \(\xi_e(a)-1\mid C\). Since \(\xi_e(\gamma_0)=1\),
\[
 u(\omega)=
  \left(1-y_0+
   P_0\,\frac{C}{\xi_e(a)-1}\sum_g\lambda_g(\xi_e(g)-1)\right)u(a).
\]
The scalar in parentheses is a unit. It follows that
\((\xi_e(a)-1)u(g)=0\) for every \(g\). For \(e=0\) every
coboundary is zero. These are the hypotheses of the Tate-block
length argument. On every projected module used below, that
argument gives the triangular cost at type \(e\) with constant
\(C\) and length bound \(b_e=v_O(\ell)(L_e+v_\ell(X))\).
In this expression \(X\) is the integer bounding the odd
cocycle modules in the budget calculation, including the
class-number bound for \(e=0\).

If all the last coordinates are also discarded, the cocycle
vanishes on \(s\), hence on both tame readings, so it is unramified
outside \(\ell\). The detecting condition now makes the cocycle
zero. Duality for \(O/P\) shows that the projection of
\(\eta_e(\mathcal N)\) to the middle coordinates contains each
standard basis row. Indeed a constant row outside this projection
has nonzero image detected by an \(O/P\)-valued form, by Smith
normal form applied to the preimage of the projection in the
constant coordinate lattice, which contains \(P\) times that lattice.
For a middle generator such a form would have a nonzero value
on the corresponding \(g_i\). Choose rows \(m_{e,i}\in\mathcal N\)
projecting to the middle unit rows under \(\eta_e\).
They can be made simultaneous. Starting with a zero row for each
\(i\), correct a row \(w\) at the next \(e\) by adding
\(\sum_j(\mathbf e_i(j)-w_j)m_{e,j}\), with \(j\) running over the
middle coordinates. At the already treated characters these
coefficients evaluate to zero. Call the resulting rows \(\nu_i\).

For each \(e\), use the rows \(\eta_e(\nu_i)\) to clear the
middle coordinates and keep the last coordinates \(s\).
Let \(N_e\subseteq\Lambda^s\) be the image of \(\mathcal N\)
under this linear operation after \(\eta_e\), and \(\Phi_e\)
its restriction to constant rows. The image of \(z(g)\) for
\(g\in s\) is the corresponding standard basis vector modulo
\(N_e\). Also
\[
  \Phi_e(z(\tau_{j,\pm}))-
           X_j\Phi_e(z(\phi_{j,\pm}))\in N_e.
\]
Here one can remove \(e_j\) because its value on
\(\xi_e(\phi_{j,\pm})\) is \(1\bmod P\) and \(P\Lambda^s\subseteq N_e\).
Every form on the constant lattice vanishing on
\(\Phi_e^{-1}(N_e)\) still gives one of the cocycles just examined.

\begin{lemma}[Cost of adjoining constant Fitting relations]
\label{lem:weighted-fitting-constant-rows}
\teamanchor{proof.weighted-fit-constant-fitting-rows}%
Let \(O\) be a DVR with uniformizer \(\varpi\), \(\Lambda\) a
commutative Noetherian \(O\)-algebra, and \(E_0\) a finite free
\(O\)-module. Let \(\Phi:E_0\to\Lambda^s\) be \(O\)-linear and let
\(H\subseteq\Lambda^s\) be a \(\Lambda\)-submodule containing
\(P\Lambda^s\) for a nonzero \(P\in O\). Write
\(I(H)=\operatorname{Fitt}_0(\Lambda^s/H)\).
For an \(O\)-submodule \(U\subseteq E_0\), put
\[
  H_U=H+\Lambda\Phi(U),\qquad J_H=\Phi^{-1}(H),\qquad
  d_U=\operatorname{length}_O((U+J_H)/J_H).
\]
Then \(\varpi^{d_U} I(H_U)\subseteq I(H)\). The exponent \(d_U\)
is the length of the quotient of the forms in
\(\operatorname{Hom}_O(E_0/J_H,O/PO)\) by those that kill \(U\).
\end{lemma}

\begin{proof}
The constant quotient \(E_0/J_H\) is killed by \(P\) and has finite
length. Choose lifts \(v_i\in U\) of cyclic generators of
\((U+J_H)/J_H\) with annihilators \((\varpi^{a_i})\).
The rows \(\Phi(v_i)\) generate \(H_U/H\) over \(\Lambda\), and
\(\varpi^{a_i}\Phi(v_i)\in H\). Expand a full square determinant
from \(H_U\) in these rows and rows of \(H\). A term uses each
added row at most once by alternation. Multiplication by
\(\prod_i\varpi^{a_i}=\varpi^{d_U}\) puts the determinant in \(I(H)\).

On \(P\)-killed modules, the dual with values in \(O/PO\) is the
dual with values in \(\operatorname{Frac}(O)/O\), using
\(x\mapsto x/P\bmod O\). This dual is exact because
\(\operatorname{Frac}(O)/O\) is divisible over the DVR. It
preserves finite length, as one sees on cyclic modules.
Restriction of forms to \((U+J_H)/J_H\) therefore has image of
length \(d_U\) and kernel the forms killing \(U\).
\end{proof}

\emph{Fitting determinants for the types.}
Let \(\mathfrak q=(X_j^2:j\in J)\),
\(I_e=\{j:\mathrm{ty}(j)=e\}\),
\(P_e=\prod_{j\in I_e}X_j\), and
\(P_{<e}=\prod_{u<e}P_u\).
Set \(N_e^+=N_e+(\mathfrak q:P_{<e})\Lambda^s\).
For \(j\in I_e\), any earlier \(i\notin I_e\) has
\(\mathrm{ty}(i)<e\) and \(X_i\Lambda^s\subseteq N_e^+\).
We claim there is \(\Gamma_e\in\Lambda\) such that
\[
 \Gamma_e P_e\ \in\operatorname{Fitt}_0(\Lambda^s/N_e^+),
 \qquad
 v_O(\Gamma_e(0))\le b_e+(|I_e|+|s|)v_O(C).
 \tag{*}
\]
Here \(\operatorname{Fitt}_0\) is generated by the full square
determinants of rows of the relation module.

Fix \(e\), abbreviate \(\Phi_e\) as \(\Phi\), and take \(E_0\)
to be its lattice of constant coordinate rows. Use a uniformizer
\(\varpi\) of \(O\) and write \(I(H)=\operatorname{Fitt}_0(\Lambda^s/H)\).
For \(H\supseteq N_e^+\) write \(Z(H)\) for the cocycles
\(u(g)=\alpha(z(g))\) from the
forms on \(E_0/\Phi^{-1}(H)\) with values in \(O/PO\). The relations
\(z(g_i)-\mathbf e_i\) recover \(\alpha\) from \(u\). These forms
separate points of the constant quotient, which is killed by \(P\).

The strict-local-zero subset of \(G_E\) in the triangular cost
condition is denoted by \(\mathcal L_e\). Apply
Lemma~\ref{lem:weighted-fitting-constant-rows} to \(H=N_e^+\) and
the \(O\)-span of the \(z(g)\) for \(g\in\mathcal L_e\). The cost
is \(\lambda_1\), the length of the image of \(Z(N_e^+)\) by
restriction to \(\mathcal L_e\). All forms for the enlarged
module now vanish on \(\mathcal L_e\).

Next, in order for \(j\in I_e\) adjoin
\(v_j=\Phi(z(\phi_{j,+})-z(\phi_{j,-}))\).
Before adjoining \(v_j\), a form in \(Z(H)\) has equal values
on the two \(\tau_i\) for every \(i<j\). For earlier \(i\in I_e\)
the difference of their ties gives this because \(v_i\in H\).
For earlier \(i\notin I_e\) it follows from \(X_i\Lambda^s\subset H\).
The two Frobenius values also coincide at earlier \(i\in I_e\).
The triangular condition now makes every form kill
\(C\,(z(\tau_{j,+})-z(\tau_{j,-}))\).
Smith duality and the difference of the ties show
\(C X_jv_j\in H\), so adjoining \(v_j\) costs the Fitting
multiplier \(C X_j\). In a determinant expansion the new row
occurs at most once, which gives this polynomial multiplier.

Call the resulting module \(H'\), and temporarily add the ideal
of all the variables times \(\Lambda^s\), obtaining \(H'_0\).
The forms in \(Z(H'_0)\) vanish on both tame readings of every
pair and agree on the Frobenius readings of type \(e\).
Write \(\lambda_2\) for the length of \(Z(H'_0)\) modulo its
\(C\)-torsion. The triangular cost is \(\lambda_1+\lambda_2\le b_e\).
Apply Lemma~\ref{lem:weighted-fitting-constant-rows} again to
\(H'_0\), with \(U\) the \(O\)-span of the \(Cz(g)\) for \(g\in s\).
Every \(C\)-torsion form kills \(U\), so its cost \(d_U\) is at
most \(\lambda_2\). The congruences
\(\Phi(z(g))\equiv\mathbf e_g\bmod N_e\) show that the enlargement
contains \(C\) times each standard basis row. Thus
\(\varpi^{d_U}C^{|s|}\in I(H'_0)\). Evaluating the generating
determinants at zero, any row of \(H'_0\) agrees there with a row
of \(H'\). Hence some \(D_e\in I(H')\) has
\(D_e(0)=\varpi^{d_U}C^{|s|}\).
Now take \(\Gamma_e=\varpi^{\lambda_1}C^{|I_e|}D_e\).
Multiplying by \(P_e\) inserts the factors \(C X_j\) from the
ordered adjunctions. The constant coefficient has valuation
\(\lambda_1+d_U+(|I_e|+|s|)v_O(C)\), which proves \((*)\).

Expansion modulo \((\mathfrak q:P_{<e})\) gives
\[
  \Gamma_e P_e=d_e+\zeta_e,\qquad
  d_e\in\operatorname{Fitt}_0(\Lambda^s/N_e),\quad
  \zeta_e\in(\mathfrak q:P_{<e}).
\]
In the difference between \(\prod_e(\Gamma_eP_e)\) and
\(\prod_e d_e\), telescope with the original factors
\(\Gamma_uP_u\) to the left of the \(e\)-th difference and the
factors \(d_u\) to its right. Each summand has the factor
\(P_{<e}\zeta_e\) and thus belongs to \(\mathfrak q\). Consequently
\[
 \prod_e d_e\equiv \left(\prod_e\Gamma_e\right)\prod_j X_j
                    \pmod{\mathfrak q}.
 \tag{**}
\]

\emph{Combining the blocks in the trace ideal.}
Write each \(d_e=\sum_i c_{e,i}\det B_{e,i}\) with
\(c_{e,i}\in\Lambda\), the rows of \(B_{e,i}\) in \(N_e\).
Lift the rows to \(\mathcal N\). Choose an element \(q_e\in A\)
by multiplying
\(\prod_{u\ne e}([a]-\xi_u(a))\) by the scalar
\(C/\prod_{u\ne e}(\xi_e(a)-\xi_u(a))\). Then
\(\eta_u(q_e)=C\) if \(u=e\) and zero otherwise.
There is also \(k\in A\) acting by \(1\) on every Tate block and
by zero on every \(\rho_x\) for \(x\in\mathcal X\). For each
such \(x\), use its own scalar pair \(\gamma_x,y_x\) from the
short Selmer condition and take the product of
\((y_x-[\gamma_x])/(y_x-1)\). The order of these factors can be
fixed arbitrarily.

For a tuple \(\mathbf i=(i_e)_e\), form a matrix \(M_{\mathbf i}\)
with rows in \(\mathcal N\). Its first rows are the old-tame
polynomial rows, followed by the middle pivot rows \(\nu_i\).
Its last rows are the sums over \(e\) of \(q_e\) times the chosen
lifts of the rows of \(B_{e,i_e}\). Under \(\eta_e\), its
determinant is
\[
 A_*\,\det B_{e,i_e},\qquad
 A_*=\left(\prod_v o_v(1)\right)C^{|s|}.
\]
Indeed the first rows give the displayed old-tame diagonal, the
middle pivot is identity, and clearing that pivot gives the last
block \(C B_{e,i_e}\). Replace \(M_{\mathbf i}\) by
\(M_{\mathbf i}'=M_0+k(M_{\mathbf i}-M_0)\), with left
multiplication entry by entry. On a genuine packet its main
block then has determinant \(D_x\) and its Tate blocks have
the determinants just computed. The element
\(h_{\mathbf i}=k q_0\prod_e c_{e,i_e}\) acts on a genuine packet
only on the trivial Tate slot, there by \(C\prod_e c_{e,i_e}\).
In particular every element of \(\ker\eta_0\) annihilates
\(U_x(h_{\mathbf i})\) by left multiplication on that packet.

To read the determinants in the Hecke algebra, write a matrix
over \(S[G_E]\) as a finite sum of scalar multiples of \(E_{ij}[g]\).
The Amitsur determinant formula expresses the characteristic
coefficients of the flattened sum as integral polynomials in those
of the word products
\cite[Reutenauer--Sch\"utzenberger, Theorem and (6)]{reutenauer-schuetzenberger-det}.
A product is zero, supported in a single off-diagonal block, or
supported in a single diagonal block with a scalar times a group
element there. In the first two cases its determinant factor is \(1\).
In the last case its coefficients belong to \(S\) by the group-element
assertion. Hence the flattened characteristic coefficients belong to
\(S\), including for matrices over \(A=\Lambda[G_E]\) and for size one.

Now let \(M\) have rows in \(\mathcal N\). Write
\(V(M_i)=r_i+\lambda_i B\) with \(r_i\in\mathfrak T\) and
\(\lambda_i\in\ker\eta_0\). Work also over \(S[G_E]\), with
the central \(S\)-action on the evaluated matrices. Let \(D\)
be the evaluated flattened determinant of \(M\), and \(W\) a
matrix over \(S[G_E]\) whose evaluated flattening is the adjugate
of that matrix. Such a lift is a polynomial in \(M\) by
Cayley--Hamilton, with the characteristic coefficients in \(S\).
Multiplying \(V(M_i)\) by \(W\) and then by the row \(\omega\)
gives, after evaluation in the packet family,
\[
 (D-\omega W\lambda) B=\omega W r .
\]
For \(h\in A\) put
\(f_{M,h}=(\operatorname{tr}U_x((D-\omega W\lambda)h))_x\).
It belongs to \(S\) by the characteristic coefficient assertion
over \(S[G_E]\). Multiply the last
identity by the adjugate of \(U_x(B)\) and then by \(U_x(h)\);
taking traces gives \(b f_{M,h}\in\mathfrak I\).
Indeed the adjugate of \(U_x(B)\) also lifts by Cayley--Hamilton,
and the trace of each term containing an \(r_i\) belongs to
\(\mathfrak I\), by cyclicity and the trace ideal property.
On a genuine packet on which \(U_x(\lambda_i h)=0\) for each \(i\),
this formula gives
\(f_{M,h}(x)=\det U_x(M)\operatorname{tr}U_x(h)\).

Take \(f=\sum_{\mathbf i} f_{M_{\mathbf i}',h_{\mathbf i}}\).
Then \(bf\in\mathfrak I\), and \(b\in S\) with \(b_x=0\) on
\(\mathcal X\) because \(B\) vanishes on the trivial Tate slot.
On every genuine packet, the sum of products is
\[
 f(x)=C A_*^{t'}D_x\prod_e d_e .
\]
By \((**)\), every proper squarefree coefficient of \(f(x)\)
below \(\prod_jX_j\) vanishes. Its full squarefree coefficient at
\(x_0\) is
\[
 d=C A_*^{t'}D_{x_0}(0)\prod_e \Gamma_e(0),\qquad
 v_O(d)\le b_{\mathrm{main}}+\sum_e b_e
   +t'\sum_v v_O(o_v(1))
   +(2t'|s|+|J|+1)v_O(C).
\]
The constant coefficient of \(D_{x_0}\) is the only contribution
from that determinant to the full squarefree monomial.

At the two readings of the twist places the normalized sum of
\(v_O(o_v(1))\) is at most \(2c_\ell\), by the ramification bound
for the twist and the identity \(v_\ell(u^{-1}-1)=v_\ell(u-1)\)
for a unit \(u\). At the two
readings of old level places it is at most \(8f\,v_\ell(G)\).
There are at most \(4f\) such places before taking the two readings.
The triangular estimate gives
\((|J|+|S_{\mathrm{det}}|)h_*\le h_2^{22}h_0\), and
\(|s|\le |S_{\mathrm{det}}|+2|J|\). Using
\(h_*=h_2h_0\) and \(h_0\le v_\ell(G)\le c_\ell\) therefore gives
\[
 \begin{split}
 v_\ell(G^3d)\ \le\ 
 &4fr'\mathrm{loss}_{\mathrm{crys}}(\ell)+t'v_\ell(X)\\
 &+\bigl(10fr'+4+t'(2+8f)+(4t'+1)h_2^{22}+h_2\bigr)c_\ell .
 \end{split}
\]
Since \(r'\le r\) and \(f,t',r\le h_2\), the coefficient of
\(c_\ell\) is \(O(h_2^{23})\) with an absolute constant. For large
\(x\) this coefficient and \(t'\) are both at most \(h_2^{27}\).
Thus \(v_\ell(G^3d)\le r'b_\ell\) on the whole coefficient-prime range.
The count uses the cost inequality multiplied by \(h_*\), which
also covers \(h_0=0\). Use the multiplier at the selected reading
in the determinant and the conjugate reading in the local test forms
and integral row recombinations.

\paragraph{Local operators for the two first-order ties.}
\teamanchor{proof.weighted-fit-integral-ties}%
Work at one selected auxiliary place \(w=w_j\), with residue size
\(q\), at the same coefficient reading and depth as the Fitting
polynomial. Put \(m_1=\ell^\nu\), \(n=r'+t'\), and let
\(\Gamma=\mathrm{GL}_n(k_w)\) act by the residue action \(\rho\)
on the deeper forms. Write \(N_w=\sum_{g\in\Gamma}\rho(g)\)
and \(N\) for the product of the norms at all the selected
auxiliary places. The split local action, written \(\pi\), agrees
with \(\rho\) on the integral lifts of residue matrices. Let
\(H\subseteq\Gamma\) stabilize the first coordinate line.
Its inverse image in \(\mathrm{GL}_n(\mathcal O_w)\) is the
parahoric \(P_H\). The pro-\(p\) Iwahori group \(I_w\)
reduces to the upper unitriangular group. The chosen Artin data give
a uniformizer \(\varpi\) and a unit \(u\) representing the geometric
Frobenius \(\phi\) and tame inertia element \(\tau\), respectively.
The residue of \(u\) generates \(k_w^\times/(k_w^\times)^{m_1}\).
Write \(R_x\) for the attachment before normalization at this step,
so \(N_x(h)=a_{\mathrm{nor}}(h)R_x(h)\). The normalizing avatar
is unramified at this auxiliary place and has unit values at
the coefficient place. Thus \(a_{\mathrm{nor}}(\tau)=1\), and
the complex Frobenius factor
\(\alpha_w=j_\iota^{-1}(a_{\mathrm{nor}}(\phi))\) is \(A_w^{-1}\)
in the preceding spherical test.

Use \(t_w\), \(P_I\) and \(U\) from the
\hyperlink{proof.weighted-fit-string-orthogonality}{local Hecke calculation}.
Let \(P_H^1\) be the kernel of the first diagonal residue
on \(P_H\). For \(D=I_w,P_H^1,P_H\), the intersection
\(D\cap t_wDt_w^{-1}\) requires the first row outside the
diagonal to be zero modulo \(\varpi\). In the matrix
\(\bigl(\begin{smallmatrix}a&b\\ \varpi c&d\end{smallmatrix}\bigr)\),
subtracting the upper row \(bd^{-1}\) achieves this. Thus
the same \(q^{n-1}\) first-row translations represent the
cosets for each \(D\). On \(P_H^1\)-fixed vectors \(U\) is
the full coset sum for \(P_H^1t_wP_H^1\). Diagonal units
represent \(P_H/P_H^1\), normalize \(P_H^1\), and commute
with \(t_w\), so \(U\) preserves every first-entry character
space, including the \(P_H\)-fixed space.

Apply the cofactor conclusion of the
\hyperlink{proof.weighted-fit-string-orthogonality}{local Hecke calculation}
to the string \(A_wq^i\), \(0\le i<t'\), on each spherical
base packet on which \(T=Ap(b)\) is nonzero. By the
\hyperlink{proof.weighted-fit-hecke-separator}{base separator}
these packets are weak and residually congruent to \(x_0\).
For \(0\le i<t'-1\) the root \(c=A_wq^i\) has \(P_x(qc)=0\),
so the cofactor obtained by deleting one occurrence of \(c\)
kills \(x\) under evaluation at \(U\). Their greatest common
divisor is
\[
 S_x(Z)=P_x(Z)\Big/\prod_{0\le i<t'-1}(Z-A_wq^i).
\]
It kills the entire \(U\)-cyclic space of \(x\). For \(t'=1\)
the empty product gives \(S_x=P_x\), which kills this space
by the forward recurrence. Adjoint invariance makes \(x\)
orthogonal to the image of \(S_x(U)\) on all \(I_w\)-fixed vectors.

Recall that \(\alpha_w=A_w^{-1}\).
The polynomial \(S_x(A_w Z)\) is a nonzero scalar times
\((Z-q^{t'-1})j_\iota^{-1}(T_{x,w}(Z))\), with \(T_{x,w}\)
the quotient by the full string in the residual Hecke test.
Since \(T_{x,w}\) divides \(e_j\) at the selected reading, put
\[
 Q_j(Z)=(Z-q^{t'-1})e_j(Z).
\]
Here and below the coefficients act on complex forms through
\(j_\iota^{-1}\). The divisibility just proved gives
\(Q_j(\alpha_w U)\) as a polynomial multiple of \(S_x(U)\).
Thus \(x\) is orthogonal to \(Q_j(\alpha_w U)y\)
for every \(I_w\)-fixed \(y\).

\emph{Integral weighted sums and their norm.}
Let \(\lambda:k_w^\times\to\mathbf Z/m_1\) be the logarithm
with \(\lambda(\bar u)=1\), which exists since \(m_1\mid q-1\).
Define \(b_H(h)=\lambda(h_{11})\) on \(H\).
Its transfer to \(\Gamma\) is \(b^\Gamma=\lambda\circ\det\).
Indeed for \(g=\operatorname{diag}(z,1,\ldots,1)\) the
transfer is computed on the cycles of the action on lines.
The first line contributes \(z\) before applying \(\lambda\).
Lines in the complementary hyperplane contribute \(1\), and
all other lines have orbit length \(\operatorname{ord}(z)\)
and also contribute \(1\), since \(g^{\operatorname{ord}(z)}=I\).
The transfer is multiplicative before taking the logarithm,
by permuting the lines in the transfer product. Its logarithm
kills each elementary transvection because the residue
characteristic is prime to \(m_1\). Diagonals of the displayed
form, their conjugates and elementary transvections generate
\(\Gamma\), proving the assertion. Choose
\(\gamma_\Gamma=\operatorname{diag}(\bar u,1,\ldots,1)\), so
\(b^\Gamma(\gamma_\Gamma)=1\).

For an integer-valued weight \(f\) on \(\mathbf Z/m_1\) define
\[
 J_f=\sum_{h\in H} f(b_H(h))\rho(h),\qquad
 D_f=\sum_{g\in\Gamma} f(b^\Gamma(g))\rho(g),\qquad
 B_f=Q_j(\alpha_w U)J_f .
\]
Translating \(J_f\) or \(D_f\) on either side by \(\rho(h)\)
in its subgroup replaces the weight \(f(x)\) by \(f(x-b(h))\),
with its coordinate \(b=b_H\) or \(b=b^\Gamma\).
Write \(\Delta f(x)=f(x-1)-f(x)\).
The range of \(J_f\) is \(I_w\)-fixed, since the pro-\(p\)
Iwahori residues belong to \(\ker b_H\). The coset sum \(U\)
preserves integrality on this range, since each translation is
at \(w,\bar w\) away from \(\ell\) and preserves the coefficient
gauge at \(\ell\). Its output is \(I_w\)-fixed and hence
fixed by the principal subgroup at \(w\). The old-level
conditions and the conditions at the other auxiliary places
are preserved by commutation. Thus \(J_f,D_f,B_f\) are
integral operators on the actual deeper space, supported
locally at \(w\). They commute with the diagonal Hecke
operators by preservation of the packets. In particular reducing
their integral weight functions modulo \(m_1\) gives valid
operator congruences. The operator \(B_1\) for weight \(1\)
has \(H\)-fixed image by the parahoric invariance of \(U\).

Let \(\Delta\) be any subgroup of the full product of auxiliary
residue groups.
On the full principal-level class set, with maximal compact
at the old places, choose a point in each \(\Delta\)-orbit.
Use the multiplier \(G/|\operatorname{Stab}_\Delta|\) on
that point and zero on the other points of its orbit.
Each stabilizer is a subgroup of the reduction of a class
automorphism group at maximal compact level. The
\hyperlink{proof.weighted-free-level}{principal-level torsion calculation}
injects that group by reduction at a chosen split prime. Its order
divides \(G\), since the catalogue ranks are at most \(rt\). Multiplication by this integral scalar function
preserves the coefficient lattice. It commutes with the
old compact translations and therefore preserves the specified
old-type subspace of the deeper forms. Denote the resulting
operator by \(\Psi_\Delta\). Each chosen orbit point is counted
exactly \(|\operatorname{Stab}_\Delta|\) times in the conjugate
sum, giving
\[
 \sum_{g\in\Delta}\rho(g)\Psi_\Delta\rho(g)^{-1}=G I .
\]
Use \(\Psi_H\) here and take the full-product operator as
\(\Psi\) in the extraction.

Fix representatives \(c_\eta\) for the lines \(\Gamma/H\),
and write \(g c_\eta=c_{g\eta}h(g,\eta)\).
Put \(A_+=\sum_\eta\rho(c_\eta)\) and
\(A_-=\sum_\eta\rho(c_\eta^{-1})\).
For an integer lift \(v\) of the residue coordinate
\(x\mapsto x\) on \(\mathbf Z/m_1\) set
\[
 F=-A_+ B_v A_- .
\]
The right shift on \(J_f\), and hence on \(B_f\), yields
\[
 F(\rho(g)-1)\equiv
 A_+ B_1\sum_\eta v(b_H(h(g,\eta)))\rho(c_\eta^{-1})\pmod{m_1}.
\]
Let \(V_g\) be the same last sum preceded by \(\Psi_H B_1\).
By \(H\)-invariance of \(B_1\) and the norm identity,
\(N_w\Psi_H B_1=G A_+ B_1\).
Thus \(G F(\rho(g)-1)\equiv N_w V_g\bmod{m_1}\).

To check the required vanishing, write \(L=\widehat{T}N\).
The norm has image in the base level. On a spherical base
eigenpacket on which \(T\ne0\), the string orthogonality
shows that the image of \(B_1\) is orthogonal to the base vectors.
The other base packets are killed by \(\widehat{T}\).
Using the invariant positive inner product and \(N^*=N\)
gives \(LB_1=0\).
Moreover \(L\rho(g)=L\) for every \(g\) at this auxiliary place,
so the exact equation for \(N_w\Psi_H B_1\) gives
\(|\Gamma|L\Psi_H B_1=0\) before reduction.
Cancel \(|\Gamma|\) on the complex form space to get \(LV_g=0\).

\emph{Frobenius on the residue character spaces.}
\teamanchor{proof.weighted-fit-tame-iwahori}%
Work on an irreducible local constituent \(\pi_w\) containing
the specified residue character. Its global attachment is
\(R_x\) by the Hecke system away from \(w\). For a determinant
character \(\xi\circ b^\Gamma\), extend the unit character
\(\xi\circ\lambda\) to a character of \(E_w^\times\).
Twisting \(\pi_w\) by the inverse determinant character makes
it spherical. Twisting the unramified Langlands parameter back
multiplies every inertia eigenvalue by \(\zeta=j_\iota(\xi(1))\).
Monodromy is zero, so \(N_x(\tau)=\zeta I\).

Now let \(\xi\circ b_H\) be a first-entry character with
\(\xi\ne1\). Choose a unit \(z\) with
\(\xi(\lambda(\bar z))\ne1\). The central matrix \(zI_n\)
acts by this scalar on \(\pi_w\) and belongs to the
hyperspecial subgroup, so \(\pi_w\) has no hyperspecial
fixed vector. Write \(J_n\) for the reversing permutation
matrix and put \(\alpha(g)=J_n g^{-T}J_n\).
This involution sends \(P_H\) to the last-row parahoric of
Clozel, Harris and Taylor, and \(P_H^1\) to their \(U_1(w)\).
The first diagonal residue becomes the inverse last diagonal
residue. Thus \(\sigma=\pi_w\circ\alpha\) has a nonzero
\(U_1(w)\)-fixed vector and last-entry character \(\xi^{-1}\).
The scalar at \(zI_n\) is inverted by \(\alpha\) and by
duality. Hence \(\sigma\) and \(\sigma^\vee\) also have
no hyperspecial fixed vector.

For this nonspherical constituent with \(U_1(w)\)-invariants,
Clozel, Harris and Taylor's characteristic-zero calculation
\cite[proof of Lemma~3.1.5, pp.~89--91]{cht-minimal-parahoric}
gives \(\dim \sigma^{U_1(w)}=1\). The two local possibilities are
a Langlands quotient with one conductor-one character and
unramified characters, or the case with an unramified
Steinberg block of rank two. The latter has trivial last-entry
character, as the formula for the unit operators \(V_a\)
in that proof shows. Hence \(\sigma\) has one ramified
character \(\mu\) in its inducing data. The operator
\(V_\varpi\) for the last diagonal uniformizer on this line
has scalar \(q^{(n-1)/2}\mu(\varpi)\). Here \(V_a\) is
the double coset sum for \(\operatorname{diag}(1,\ldots,1,a)\)
with \(U_1(w)\) of volume one
\cite[\S3.1, pp.~81--83]{cht-minimal-parahoric}.

Under \(\alpha\), the operator \(U\) on \(\pi_w^{P_H^1}\)
becomes the coset sum for the inverse last diagonal uniformizer.
The smooth-dual pairing on \(U_1(w)\)-fixed spaces is perfect
by compact averaging. The transpose of this inverse coset sum
is \(V_\varpi\) on \((\sigma^\vee)^{U_1(w)}\). The Langlands
data of \(\sigma^\vee\) use the inverse characters, so the
same calculation gives the scalar
\(b_w=q^{(n-1)/2}\mu^{-1}(\varpi)\) for \(U\) on the
original line.

Transporting the normalized Borel induction by \(\alpha\)
reverses the order and inverts the inducing characters, so
\(\pi_w=\sigma\circ\alpha\) also has \(\mu^{-1}\) as its
unique ramified character. Its restriction to units is
\(\xi\circ\lambda\). The rank-one Langlands quotient formula
\cite[\S1.1 and \S\S2.8--2.9]{henniart-llc-characterization}
and the
\hyperlink{proof.weighted-fit-split-wd}{split comparison}
give zero monodromy and a unique \(\zeta\)-inertia line in the
Frobenius-semisimplified parameter. On that line the Tate shift
gives the scalar \(j_\iota(b_w)\) at \(\phi\). Here \(w\nmid\ell\),
so zero monodromy gives finite inertia on \(R_x\).
Frobenius semisimplification keeps this inertia action and
removes a commuting unipotent factor
\cite[\S\S8.4--8.6, equation~(8.5.1)]{deligne-frobenius-ss}.
That factor acts trivially on the one-dimensional eigenspace
of \(R_x(\tau)\) for \(\zeta\). Thus \(R_x(\phi)\) itself
acts on the line by \(j_\iota(b_w)\).

For any coefficient matrix \(M\) and vector \(y\) of nontrivial
first-entry character in the packet this gives
\[
 j_\iota^{-1}\!\bigl(\operatorname{tr}((R_x(\tau)-I)M)\bigr)\, U y
 =
 j_\iota^{-1}\!\bigl(\operatorname{tr}((R_x(\tau)-I)R_x(\phi)M)\bigr)y .
\]
Indeed \(Uy=b_w y\), and \(R_x(\tau)-I\) kills the unramified
part and multiplies the marked line by \(\zeta-1\).
Testing the identity with \(R_x(\phi)^bM\) and iterating
substitutes \(\alpha_w U\) for \(N_x(\phi)\) in any polynomial
in this trace identity. These channel calculations apply to
the full catalogue at the deeper level.

\emph{The second tie.}
For the group argument \(g_0\) of a trace generator, write
\(\widehat r\) for the operator of
\(\operatorname{tr}((N_x(\tau)-I)N_x(g_0))\).
Write \(\widehat r'\) and \(\widehat s'\) for the operators of
\(\operatorname{tr}((N_x(\tau)-I)Q_j(N_x(\phi))N_x(g_0))\) and
\(\operatorname{tr}(Q_j(N_x(\phi))N_x(g_0))\), respectively,
and \(\widehat s\) for the trace operator with
\((Z-1)e_j(Z)\) in place of \(Q_j(Z)\).
These traces are integral Hecke operators by the coefficient
argument above. The difference
\(\widehat s'-\widehat s\) is divisible by \(m_1\) as an
integral operator, since \(q\equiv1\bmod{m_1}\) and the
difference of the polynomials is \((1-q^{t'-1})e_j(Z)\).

On the range of \(D_f\), decompose over \(\mathbb C\) into the
characters \(\xi\circ b^\Gamma\). On each such space
\(N_x(\tau)-I=(\zeta-1)I\), and \(\rho(\gamma_\Gamma)-1\)
acts by \(\xi(1)-1\). Hence exactly
\[
 D_f\widehat r'=(\rho(\gamma_\Gamma)-1)D_f\widehat s',
 \qquad
 N_w\widehat r=(\rho(\gamma_\Gamma)-1)N_w=0.
\]
On a first-entry character space the shift gives
\(J_{\Delta f}=(\xi(1)-1)J_f\), so \(J_{\Delta f}\)
kills the trivial character space. The Frobenius identity on
the other spaces gives
\[
 B_{\Delta f}\widehat r=J_{\Delta f}\widehat r'.
\]
Both sides preserve the integral lattice. For \(f=v(v+1)\),
the congruence \(v(x-1)\equiv v(x)-1\bmod{m_1}\) gives
\(\Delta f\equiv -2v\bmod{m_1}\). The transfer formula gives
\(A_+J_v A_-\equiv D_v\bmod{m_1}\), as the coefficient of
\(\rho(g)\) in the left sum reduces to
\(\sum_\eta b_H(h(g,\eta))=b^\Gamma(g)\).
Also \((\rho(\gamma_\Gamma)-1)D_v\equiv-N_w\bmod{m_1}\)
by the weight shift. Combining the identities gives
\[
 2F\widehat r
   \equiv -2D_v\widehat r'
   =-2(\rho(\gamma_\Gamma)-1)D_v\widehat s'
   \equiv 2N_w\widehat s\pmod{m_1}.
\]
The operators \(F_i,N_i\) and the residue translations commute
across distinct auxiliary places by their disjoint support. The
first tie keeps \(V_g\), which contains the class multiplier,
on the right of the norm.

\paragraph{Extracting the diagonal operator from the first-order input.}
\teamanchor{proof.weighted-fit-first-order-extraction}%
Let \(\mathcal E\) be the ring of integral endomorphisms at
the deeper level. For each triangular prime \(i\) use the
operators \(N_i,F_i,V_{i,g}\) from the
\hyperlink{proof.weighted-fit-integral-ties}{local ties},
with \(N=\prod_iN_i\) and the full-product norm operator
\(\Psi\). For an integral diagonal Hecke function \(a\),
write \(\widehat a\) for its operator. The separator is
\(T=Ap(b)\).

Use the integral vector \(l_0=G l\) as input and work in
\(\mathcal E l_0/\ell^\nu\mathcal E l_0\).
For a squarefree multi-index \(d\) use \(\Theta_d\) with
factor \(F_i\) when \(d_i=0\), \(N_i\) when \(d_i=1\),
and zero for any exponent above \(1\). Thus
\(\Theta_{\mathbf 1}=N\). Put \(P=G^2T\) and \(k=|I|+1\),
where \(I\) is the set of triangular primes. The identities
imply
\begin{equation}
\label{eq:weighted-fit-tie-iteration}
 \widehat P^{\,m}\Theta_d z=0
 \quad\text{if}\quad |d|+m\ge k
                \ \text{and}\ N\widehat T z=0.
\end{equation}
For \(m=0\) this follows from the definition of \(\Theta_d\).
For the induction step consider the operator
\(W=\widehat P^{\,m}\Theta_d G\).
If \(d_i=1\), then \(W(\rho_i(g)-1)=0\) by the averaging
factor. If \(d_i=0\), the first tie makes this expression
\(\widehat P^{\,m}\Theta_{d+e_i}V_{i,g}\), which vanishes
on every vector by the induction hypothesis, since
\(\widehat T N V_{i,g}=0\). Hence \(W\rho(g)=W\).
The identity of \(\Psi\) yields \(WG=W\Psi N\).
Apply it to \(\widehat T z\) to obtain \eqref{eq:weighted-fit-tie-iteration} at \(m+1\).

The linear evaluation of a Hecke polynomial
\(\sum a_d X^d\) by \(2\sum\Theta_d\widehat a_d\) kills the
trace ideal in this quotient. For a monomial multiplied by a
generator \(r-X_i s\), its \(i\)-th factor is the second
tie or the zero \(2N_i\widehat r\). The paired generators
reduce to these generators by polarization, since \(\chi\)
is \(1\bmod\ell^\nu\) on both \(\tau_i\) and \(\phi_i\).
The generators with \(\ell^\nu\) vanish in the quotient.
The number \(|I|\) of triangular primes is independent of \(\nu\),
and the nonzero \(p(0)\) was fixed at the base level.
Choose \(\nu\ge M_\ell\)
before the triangular primes, large enough that
\(\ell^\nu=2w_0(G^2p(0))^k\) with \(w_0\in O\).
There is an integral Hecke function \(v\) with
\[
 P^k-(G^2p(0))^k A^k=bv .
\]
Apply this evaluation to \(vbf\) at \(z_0=\Psi l_0\) and
multiply by \(w_0\). The second term in the displayed formula
vanishes in the quotient. Each proper squarefree
coefficient \(f_d\) satisfies \(N\widehat T\widehat f_d z_0=0\):
in the original space this is \(G\widehat T\widehat f_d l_0\),
which vanishes by projection agreement and the lower coefficient
vanishing on \(w\). Thus \eqref{eq:weighted-fit-tie-iteration} kills its term. At the top one
obtains \(2w_0 N\widehat{P^k f_{\mathbf 1}}z_0=0\)
in the quotient. Since \(N\Psi l_0=G l_0\) and \(P^k\) is
divisible by \(T\), the element in that last congruence
before reduction is
\(\ell^\nu G\widehat{A^k f_{\mathbf 1}}(G w)\).
Cancellation in the original vector space gives
\(G^2\widehat{A^k f_{\mathbf 1}}w\in\mathcal E l_0\),
which is integral. Its eigenvalue on \(x_0\) is
\(A(x_0)^k f_{\mathbf 1}(x_0)\) before the two factors \(G\),
and \(A(x_0)\) is a unit. One more factor of \(G\) clears the
stabilizer denominators in the pairing with the original left test.
Thus the pairing multiplied by \(G^3\) is integral, with
\(v_\ell(G^3 A(x_0)^k f_{\mathbf 1}(x_0))\le r'b_\ell\).

\paragraph{From diagonal tests to the two determinants.}
For each required \(Z\), use the good idempotent on the full
range and the \(X-1\) tuple idempotent on a line. The diagonal
operators just constructed give the eigenvalue lower bound
\(e^{-r_Z\beta_{j,\ell}}\), including \(G^3\), and integral
pairings on the indicated tests. Here \(r_Z=r\) for the full
range and \(r_Z=1\) for a line. The left test is integral at
all embeddings above \(\ell\). The right test is integral at
\(j_\iota\) and orthogonal to
\(Z^\perp\cap\operatorname{im}(e)\cap\ker H_w(\xi_w)\)
for the indicated split places.

Combine the \(G^3\)-multiplied diagonal operators. For a given
eigenbasis coordinate, divide the corresponding
linear form in the combination coefficients by one of its
coefficients of largest \(\ell\)-adic norm. This gives a nonzero
linear form over the residue field. After a finite unramified
enlargement of the coefficient field, its residue field has more
elements than the number of forms. Each zero set occupies a
fraction at most the reciprocal of the residue field size, so we
can choose integral combination coefficients avoiding their union.
Every diagonal entry of the resulting operator then has norm at least
\(e^{-r_Z\beta_{j,\ell}}\). For \(D=\dim Z\), write the \(D\)
projected right test vectors \(y_b\) in the common eigenbasis of
\(Z\). The matrix pairing the diagonal operator on these vectors
with the \(D\) left test vectors \(x_a\) is integral. Its determinant
is the tested Gram determinant times the product of the diagonal
entries. Thus
\begin{equation}\label{eq:weighted-fit-det-test}
 \left|j_\iota\!\left(\det\bigl(\langle x_a,P_Zy_b\rangle\bigr)_{a,b}\right)\right|_\ell
 \le \exp(D r_Z\beta_{j,\ell}).
\end{equation}

\section{The determinant tests at the selected place}
\label{sec:weighted-fitted-geometry}

At a witness as in \eqref{eq:weighted-denominator-witness}, let
\(\theta\) be the character fitted at the chosen embedding \(j_\iota\)
above \(\ell\). At stage \(j\), set \(\psi=\theta^j\), of conductor
prime to \(\ell\). Apply the trial-character comparisons using the
first-order estimate at \(j_\iota\) and both integral evaluations
for this \(\psi\).

\subsection{Two integral tests for one stage}
\teamanchor{proof.weighted-fit-table-frame}%
On the small block \(V^\circ\) take \(D_-=D_{k^-}\),
\(B_-=B_{k^-}\) and \(k_j=h_{k^-}\) in its exact rank. The tables
are the direct sum of these Hermitian coordinate spaces, one for
each member index \(i\) and principal \(\mathfrak M^2\)-class \(c\),
with the unweighted sum metric. The target metric sums its Gram form over
classes with weights \(1/|\operatorname{Aut}|\). The adjunction with the
good source uses the original Petersson measure on \([U(W_j)]\).

For each small-block representative \(c\), use
\hyperlink{proof.unitary-weak-approximation}{weak approximation} to choose
a rational unitary \(\delta_c\) with \(\delta_c c\) integral and
invertible at all places above \(\ell\). The small-block gauge at \(c\)
of a vector \(v\) at a reading \(a\) is then at most one exactly
when the coordinates of \(\rho_-(\delta_c)v\) are \(a\)-integral.
Here \(\rho_-\) is the small-block rational weight action. Indeed
rational transport moves both the representative and the vector,
and integral invertible matrices act in both directions on the
small-block coordinate lattice. The same choice of \(\delta_c\)
works for every coefficient reading above \(\ell\).

For \(a_0=(i,c)\) and each coordinate vector \(e_b\), let
\(f_{a_0,b}\) be the table supported at \(a_0\) with value
\(\overline{\rho_-(\delta_c)^{-1} B_-e_b}\). This conjugation
fixes the integral matrix \(B_-\) and changes the transport to
the one required in the second reading. With the pairing linear
in the second entry, unitarity of \(\rho_-\) and the identity
\(D_-B_-=k_j I\) give
\[
 \langle f_{a_0,b},\zeta\rangle
     = k_j\,\overline{[\rho_-(\delta_c)\bar\zeta_{a_0}]_b}.
\]
The transport of \(\bar f_{a_0,b}\) is \(B_-e_b\), so the gauge
bound for the divided point forms makes \(G_\psi f_{a_0,b}\)
integral at every reading above \(\ell\), even if \(\ell\mid k_j\).

On \(L_\psi\) use the
linear functions \(\ell_{a_0,b}(z)=\langle f_{a_0,b},G_\psi^*z\rangle\).
They separate \(L_\psi\) because \(G_\psi^*|_{L_\psi}\) is
injective and \(D_-B_-=k_jI\). Among the determinants of \(R\)
of these functions on any basis, choose a nonzero determinant of
maximal absolute value at \(j_\iota\), and let \(z_i\) be the
dual basis. Lemma~\ref{lem:weighted-integral-maximal-minor} over
\(\overline{\mathbf Q}_\ell\) makes every
\(j_\iota(\ell_{a_0,b}(z_i))\) integral. In the formula for the
linear functions this is
the condition that the conjugate table of \(k_jG_\psi^*z_i\)
has integral gauges at \(j_\iota\circ\operatorname{conj}\).
Thus the second frame \(k_jG_\psi G_\psi^*z_i\) is integral at
\(j_\iota\) and orthogonal to \eqref{eq:weighted-large-false-space}
by the marked-period calculation and the common-adjoint identity.
The first frame consists of the images \(G_\psi f_i\) of the selected
test tables. The paired entry for \(f_i,z_j\) is
\[
 \big\langle G_\psi f_i, P_{L_\psi} k_jG_\psi G_\psi^* z_j\big\rangle
        =\ell_i(K_\psi z_j).
\]
This is the matrix of the compressed operator in the dual basis.
The fitted denominator estimate on the two frames gives
\(|j_\iota(d_j(\psi))|_\ell\le\exp(Rr\beta_{j,\ell})\).

\paragraph{The paired rank-one bound on the same twist.}
\teamanchor{proof.weighted-rank-one-paired-test}%
Put \(Z=\mathbf C F_\psi\). The normalized point forms
\(\Xi=\Xi_{j_\iota}\) and \(\Xi'=\Xi_{j_\iota\circ\operatorname{conj}}\)
are initially orthogonal to \eqref{eq:weighted-line-false-space}.
To apply the determinant estimate the second form must be
orthogonal to
\(\operatorname{im}e_{\rm triv}\cap\ker H_w(\xi_w)\cap Z^\perp\).
Write \(h_1=h'\) for the chosen-level \(U(1)\) class number.
Choose class representatives \(g_c\) integral above \(\ell\).
Let \(C^*\) be the sum of the character-corrected central
operators at \(g_c^{-1}\). Its summands are unitary, commute
with \(e_{\rm triv}\) and \(H_w(\xi_w)\), and fix \(Z\). Applying
their adjoints to a vector
\(y\in\operatorname{im}e_{\rm triv}\cap\ker H_w(\xi_w)\cap Z^\perp\)
and descending gives the \(U(1)\) class sum of \(\Theta y\).
This is constant, and the class-sum adjunction identifies its
value at \(1\) with the pairing with \(F_\psi\), up to a fixed
nonzero factor. As \(y\in Z^\perp\), the descended class sum vanishes.
The sum of the adjoint translates of \(y\) therefore belongs to
\eqref{eq:weighted-line-false-space}, which gives the required
orthogonality of \(C^*\Xi'\) to the intersection with \(Z^\perp\).
The integral \(g_c\) and unit character factors preserve integrality.
Using \(P_ZC^*=h_1P_Z\),
the fitted determinant on this line gives
\begin{equation}\label{eq:weighted-paired-line-bound}
  |j_\iota(J_{jp}(\psi))|_\ell
  =\bigl|j_\iota(h_1\langle\Xi,P_Z\Xi'\rangle)\bigr|_\ell
      \le \exp(\beta_{j,\ell}).
\end{equation}
The two Fourier selections may give different test forms.
The projection and the central operators are those of the
same \(\psi\) in both readings.

\paragraph{The joint fitted product.}
\teamanchor{proof.weighted-fit-joint-det}%
In the reciprocal volume ratio the projected pairings and the
compressed determinants occur through the sum
\[
 \frac1R\log\left|j_\iota\left(\prod_j d_j(\theta^j)\right)\right|_\ell
        +2\sum_{j,p}\log|j_\iota(J_{jp}(\theta^j))|_\ell .
\]
At each stage the dimension-\(R\) test contributes at most
\(r\beta_{j,\ell}\) and the \(\kappa/2\) sharp pairs at most
\(\kappa\beta_{j,\ell}\). Thus the sum is bounded by the fitted
allowance \(E_\ell\) of Section~\ref{sec:coefficient-choice},
whose finite subsums are at most \((r+\kappa)mB_0\).

\paragraph{The full lift-volume bound.}
Sum \eqref{eq:weighted-rank-one-ratio} with weight two over the
\(\kappa/2\) sharp pairs per stage, and add the \(5m\) squared
ramified factors per stage. This gives
\begin{equation}
\label{eq:weighted-aggregate-hecke}
 \begin{aligned}
 \log|j_\iota(K_\Gamma Q_\Gamma(\theta))|_\ell
 &\le 2\sum_{j,p}\log|j_\iota(J_{jp}(\theta^j))|_\ell\\
 &\quad+2m\kappa P_\ell\log\ell
             +(2m\kappa+10m^2)v_\ell .
 \end{aligned}
\end{equation}

The single-lift ratio identity gives
\(D_0K_\Gamma^R Z_1/Z_\theta
 =|c_1/c_\theta|^R\bigl(\prod_j d_j(\theta^j)\bigr)
                       (K_\Gamma Q_\Gamma(\theta))^R\).
The compressed determinants and line tests together cost \(R E_\ell\).
The other terms are the \(P_\ell\) and \(v_\ell\) terms of
\eqref{eq:weighted-aggregate-hecke} and the chain term of
\eqref{eq:weighted-unsquared-chain}. Hence
\begin{equation}
\label{eq:weighted-volume-lift}
 \log|j_\iota(D_0K_\Gamma^R Z_1/Z_\theta)|_\ell\le R A_\ell^{\rm lift}.
\end{equation}

\section{The signed arithmetic estimate}
\label{sec:signed-arithmetic}

\teamanchor{proof.weighted-selected-coefficient-tests}%
At a witness in \eqref{eq:weighted-denominator-witness}, use the fixed
frame \(w=(y,z)\) of Section~\ref{sec:coefficient-choice} and the same
fitted character \(\theta\) as in
Section~\ref{sec:weighted-fitted-geometry}.
Its added conductor is prime to \(\ell\), so the chosen preimages
of \(y\) admit the two recombinations in
\eqref{eq:weighted-A-paired-index}, at \(j_\iota\) and
\(j_\iota^\#=j_\iota c\). Extend each recombination on the \(u\)
completion rows by the scalar matrix \(\zeta_\theta I_u\). The
endpoint construction gives integral coordinates for these added
rows after the same multiplication.

Write \(U_+,U_-\) for the recombinations on the first \(n\) rows,
in the convention of \eqref{eq:weighted-A-paired-index}.
In the Hermitian Gram determinant over \(\mathbf C\), the first
frame is conjugated. After applying \(j_\iota\), its entries are
therefore read at \(j_\iota^\#=j_\iota c\), and those of the
second frame at \(j_\iota\). The resulting pairing is bilinear over
\(\overline{\mathbf Q}_\ell\). Integrality of the two frames and the Weyl pairing, together with
triviality of the terminal class stabilizers, gives an integral mixed
Gram matrix with determinant
\[
 j_\iota\!\left(H_\theta |\zeta_\theta|^{2u}\right)
              j_\iota^\#(\det U_-)\,j_\iota(\det U_+) .
\]
Integrality of this determinant and the bound on the sum of the two
negative log determinants give
\(\log|j_\iota(H_\theta|\zeta_\theta|^{2u})|_\ell\le F_\ell\).
The endpoint scalar bound \eqref{eq:weighted-completion-scalar}
now gives
\begin{equation}\label{eq:weighted-exact-completion-height}
 \log|j_\iota H_\theta|_\ell\le F_\ell+4u m^2t\,v_\ell .
\end{equation}
The norm comparison on the same basis gives
\(H_\theta/H_1=Z_\theta/Z_1\). Multiplying \(H_\theta\) by the
factor \(D_0K_\Gamma^R Z_1/Z_\theta\) in
\eqref{eq:weighted-volume-lift} thus gives \(Y\). Adding the two
log bounds gives \(\log|j_\iota Y|_\ell\le A_\ell\),
with \(A_\ell\) as in \eqref{eq:weighted-selected-place-cost}.

\teamanchor{proof.weighted-selected-product-formula}%
The local estimate excludes \eqref{eq:weighted-denominator-witness}.
The product-formula argument of Section~\ref{sec:coefficient-choice}
therefore gives \(0\le C_\infty+\sum_{\ell\in S_Y}A_\ell\).
Enlarge \(S_Y\) to include the finite support of \(P_\ell\).
This preserves the inequality since the allowances are nonnegative.

In this sum the contributions of \(F_\ell,\sum_j\beta_{j,\ell}\)
and \(v_\ell\) are bounded by \(2\delta,mB_0,x^{999}\),
respectively, before taking the multipliers in
\eqref{eq:weighted-selected-place-cost}. By
\eqref{eq:weighted-forced-rank-one},
\(\sum_\ell 2P_\ell\log\ell=\sum_\sigma
\operatorname{Ask}(w(\sigma),\sigma)\). Its coefficient \(Rm\kappa\)
combines with \(-Rm\kappa S_0\) in
\eqref{eq:weighted-selected-place-arch} to give
\(-Rm\kappa\mathcal U=-R h_{\rm main}\).
Consequently the product formula gives
\begin{equation}\label{eq:weighted-exact-lower}
 R(h_{\rm main}-B_*)\le V+2\delta+u(B_z+B_{\rm c}),
\end{equation}
where
\[
\begin{aligned}
 B_{\rm c}&=4m^2t\,x^{999},\\
 B_*&=(3r/\kappa+4)\mathcal B
                      +(2m\kappa+10m^2+m^2t)x^{999}.
\end{aligned}
\]
Here \(m\kappa B_0=\mathcal B\), \(r/\kappa\to1\), and the
remaining term grows polynomially in \(x\), so \(B_*=O_d(\mathcal B)\).
By \(B_z=x_1^2b^2+x^{99}\) and
\(\log x_1/\log b=x^{-5\varepsilon/6}\), multiplying \(B_z+B_{\rm c}\)
by \(u/R\le4b^{-3/2}\) gives \(O(b^{1/2+o(1)})\). Hence, for large \(x\),
\begin{equation}\label{eq:weighted-volume-rows}
 u(B_z+B_{\rm c})\le Rb .
\end{equation}

\teamanchor{proof.weighted-height}%
For large \(x\), \(x_1\ge x\) and \(w(\sigma)\le a\), so
\(w([-\nu]\sigma)\ge a/x_1\ge w(\sigma)/x_1\) at every place.
The nonnegative weights \(\lambda_{d,1}(\nu)\) in
\eqref{eq:weighted-remainder} therefore give
\[
 \operatorname{Ask}(w(\sigma),\sigma)\le w(\sigma) S_{d,1}(x_1)
   =w(\sigma)\bigl(\log x_1+O_d(1)\bigr)=o\bigl(w(\sigma)\log b\bigr).
\]
Here \eqref{eq:weighted-fixed-remainder} bounds the centered sum at
modulus one, and \(\log x_1/\log b=x^{-5\varepsilon/6}\).
By \(g\ge b^{20}\), \(\operatorname{rd}_E\ge1\) and
\(\Omega=(2\pi/\operatorname{rd}_E)e^{\ell_d}\), we have
\(S(w_0(\sigma))\ge w_0(\sigma)(20\log b-O_d(1))\).
Since the rounded value satisfies \(w_0(\sigma)\ge w(\sigma)\), summing over \(\sigma\)
proves \(h_{\rm main}=m\kappa\mathcal U\ge0\) eventually.

Substitute \(V=n(h_{\rm main}-m\operatorname{rem}+L)\) in
\eqref{eq:weighted-exact-lower}. With \(u=R-n\) this gives
\[
 nm\operatorname{rem}\le nL+RB_*+2\delta+u(B_z+B_{\rm c}-h_{\rm main}).
\]
Now \(h_{\rm main}\ge0\), \(u(B_z+B_{\rm c})\le Rb\),
\(b\le L=\mathcal B\log b\), and
\(\delta\le5R\log(1+b^2)\mathcal B=O(RL)\). Since \(n\ge R/2>0\)
for large \(x\), division by \(n\) gives, for a fixed \(C_{d,\varepsilon}\),
\begin{equation}\label{eq:weighted-star}
 m\operatorname{rem}\le C_{d,\varepsilon}fa(\log b)^4
\end{equation}
on every sufficiently large integer square for fixed \(d,\varepsilon\).

\section{From the signed bound to the zeros of zeta}
\label{sec:classical-rh}
\teamanchor{proof.weighted-analytic-finish}%
Fix \(k\) as in Section~\ref{sec:analytic-setup}, with \(d=d_k\) and
\(\varepsilon=\varepsilon_k\). The signed estimate \eqref{eq:weighted-star}
holds for the datum at each sufficiently large integer square \(x\).

\subsection{Two scales in the weighted remainder}

\teamanchor{proof.weighted-prime-identity}%
The places of the datum at \(x\) are indexed by
\((\mathbf Z/N_1\mathbf Z)^\times\), and \(N_1\) has the same prime
divisors as \(M\). The \(T\) top places form the fiber of \(1\bmod M\)
and the \(J\) thick places lie in the fiber of \(-1\bmod M\). Thus
\(f=\varphi(M)T\). For a unit \(n\bmod M\), multiplication by \([-n]\)
sends the top places bijectively to the fiber of \(-n\bmod M\).
For a nonunit, \([-n]\) is the identity. The number of top places
\(\tau\) with \([-n]\tau\) thick is therefore \(J\mathbf 1_{n\equiv1\bmod M}\).

In \eqref{eq:weighted-remainder} the nominal weight \(w\) is \(a/x\)
at the thick places and \(a/x_1\) elsewhere. Since \(a\ge xb\) and
\(1\le x_1\le b\), the cutoff \(n\le a\) includes all nonzero
terms of the ramps at \(x\) and \(x_1\). Dividing each
\(\operatorname{Ask}(a,\tau)\) by \(a\) turns its positive parts into
\((1/n-1/x)_+\) or \((1/n-1/x_1)_+\) according to the translated
place. The fiber count gives
\[
 \frac1a\sum_{\tau\in\mathcal T}\operatorname{Ask}(a,\tau)
   =J\bigl(S_{d,M}(x)-S_{d,M}(x_1)\bigr)+T S_{d,1}(x_1).
\]
Taking the mean over all \(f\) places gives
\(\bar w=\log a-\log x_1-(J/f)(\log x-\log x_1)\).
By \eqref{eq:weighted-modulus-one-center}, the main term satisfies
\[
 \frac{T}{a}\operatorname{MainAsk}
   =\frac{J}{\varphi(M)}(\log x-\log x_1)
           +T(\log x_1+c_{d,1}).
\]
The progression difference cancels \(c_{d,M}\), giving
\begin{equation}\label{eq:weighted-prime-identity}
 \mathrm{rem}
 =a\bigl[J(R_{d,M}(x)-R_{d,M}(x_1))+T R_{d,1}(x_1)\bigr].
\end{equation}

\teamanchor{proof.weighted-second-scale}%
Since \(\log x_1=x^{\varepsilon/6}\) by \eqref{eq:weighted-data-scales},
the fixed-modulus estimate \eqref{eq:weighted-fixed-remainder} with
\(B>12/\varepsilon\) gives
\(\lvert R_{d,Q}(x_1)\rvert\le x^{-2}\) for both \(Q=M,1\) once \(x\)
is sufficiently large.

Divide \eqref{eq:weighted-star} by \(maJ>0\) and use
\eqref{eq:weighted-prime-identity}. The datum has \(T/J\le\log b\),
\(f=\varphi(M)T\), \(m\ge\sqrt x\), and \(\log b=x^\varepsilon\).
The signed estimate contributes at most
\(C_{d,\varepsilon}\varphi(M)x^{-1/2+5\varepsilon}\),
and the two \(x_1\) terms contribute at most
\((1+x^\varepsilon)x^{-2}=o(x^{-1/2+5\varepsilon})\).
Thus, with \(M\) fixed, there is a constant \(C_{d,\varepsilon}>0\)
such that every sufficiently large integer square \(x\) satisfies
\begin{equation}\label{eq:weighted-square-bound}
 R_{d,M}(x)\le C_{d,\varepsilon} x^{-1/2+5\varepsilon}.
\end{equation}

\subsection{The real one-sided estimate}

\teamanchor{proof.weighted-squares}%
For real \(x\ge1\) let \(y=\lceil\sqrt x\rceil^2\).
The nonnegative weights and the nondecreasing ramp kernels in
\eqref{eq:weighted-ramp-weights} give \(S_{d_k,M}(x)\le S_{d_k,M}(y)\).
The corresponding upper bound for \(R_{d_k,M}(x)\) is
\(R_{d_k,M}(y)\) plus the centering difference
\(\log(y/x)/\varphi(M)\le 2/(\varphi(M)\sqrt x)\).
Since \(-1/2+5\varepsilon<0\), the upper bound
\eqref{eq:weighted-square-bound} at \(y\ge x\) is at most
\(C_{d,\varepsilon}x^{-1/2+5\varepsilon}\).
Both terms are \(o(x^{\beta_k-1})\) for \(\beta_k=1/2+16\varepsilon\), so
\begin{equation}\label{eq:weighted-real-bound}
 R_{d_k,M}(x)\le x^{\beta_k-1}
\end{equation}
for all sufficiently large real \(x\).

\subsection{The Mellin transform and the sign at real poles}

\teamanchor{proof.weighted-polar}%
For the centered weights in \eqref{eq:weighted-centered-ramp}, the Mellin
identity \eqref{eq:common-ramp-mellin} gives, on \(\Re s>1\),
\begin{equation}\label{eq:weighted-polar}
 \Phi_{d,Q}(s)=\int_1^\infty yR_{d,Q}(y)y^{-s-1}\,dy
             =\frac{G_{d,Q}(s)/s-c_{d,Q}}{s-1}.
\end{equation}
This continues meromorphically to \(\Re s>0\).
It is holomorphic on \(\Re s\ge1\), by the cancellation at \(1\)
and the boundary nonvanishing of the regularized \(L\)-functions.
At \(0<\Re\rho<1\), the logarithmic derivative in
\eqref{eq:weighted-centered-log-derivative} has at most simple poles,
with residue \(\operatorname{ord}_\rho\mathcal L_{d,Q}\), negative for
a pole of \(\mathcal L_{d,Q}\). Dividing the residue of \(G_{d,Q}\)
by \(\rho(\rho-1)\) gives
\begin{equation}\label{eq:weighted-residue}
 r_{d,Q}(\rho)=
 \frac{\operatorname{ord}_\rho\mathcal L_{d,Q}}
      {\varphi(Q)\rho(1-\rho)} .
\end{equation}
By \eqref{eq:weighted-twist-free}, every denominator factor of
\(\mathcal L_{d_k,M}\) is nonzero at real \(\beta_k<\sigma<1\).
The quotient is holomorphic there, so its order and the
residue of \(\Phi_{d_k,M}\) are nonnegative.

\teamanchor{proof.weighted-landau}%
\begin{lemma}[Landau's argument for the upper bound]
\label{lem:weighted-landau}
For the fixed \(k\) and \(d_k\), the transform \(\Phi_{d_k,M}\)
is holomorphic on \(\Re s>\beta_k\).
\end{lemma}
\begin{proof}
Write \(\beta=\beta_k\) and \(d=d_k\).
By \eqref{eq:weighted-real-bound} and continuity on compact intervals,
choose \(K>0\) so that \(A(x)=Kx^{\beta-1}-R_{d,M}(x)\ge0\) for
all \(x\ge1\). For \(\Re s>1\), \eqref{eq:weighted-polar} gives
\begin{equation}\label{eq:weighted-landau-P}
 P(s)=\int_1^\infty A(x)x^{-s}\,dx
     =\frac{K}{s-\beta}-\Phi_{d,M}(s).
\end{equation}
The integral for \(P\) is holomorphic to the right of its abscissa
of convergence \(\sigma_c\). Since \(A\) is continuous and nonnegative
on \([1,\infty)\), Landau's lemma gives a singularity at \(\sigma_c\)
whenever that abscissa is finite
\cite[Lemma~15.1, p.~463]{z6montgomery-vaughan}.
If \(\sigma_c>\beta\), the meromorphic continuation in
\eqref{eq:weighted-landau-P} has at most a simple pole at \(\sigma_c\),
with residue \(-r_{d,M}(\sigma_c)\le0\). For real \(\sigma>\sigma_c\),
\((\sigma-\sigma_c)P(\sigma)\ge0\), so the right limit shows that the
residue is also nonnegative. A zero residue would make the singularity
removable, contradicting the lemma.
Thus \(\sigma_c\le\beta\), and \eqref{eq:weighted-landau-P} makes
\(\Phi_{d,M}\) holomorphic on \(\Re s>\beta\).
\end{proof}

\subsection{Exclusion of zeros off the critical line}

\teamanchor{proof.weighted-rh}%
Suppose \(\zeta(\rho)=0\) with \(1/2<\Re\rho<1\).
Choose \(k\ge13\) so that \(\beta_k<\Re\rho\) and \(|\Im\rho|\le k\).
For this \(k\), take the same prime \(d_k\) in the transform as in
\eqref{eq:weighted-twist-free}. For the principal character
\(\xi_0\bmod M\), \eqref{eq:common-character-conductor} gives
\[
 \widetilde L_{\xi_0}(s)=(s-1)\zeta(s)
            \prod_{p\mid M}(1-p^{-s}).
\]
The multiplier of \(\zeta(s)\) is nonzero at \(\rho\).
The other numerator factors of \(\mathcal L_{d_k,M}\) are holomorphic
there and all its denominator factors are nonzero. Hence the quotient
has positive order, and \(r_{d_k,M}(\rho)\ne0\), contrary to
Lemma~\ref{lem:weighted-landau}.

\teamanchor{proof.zeta-reflection}%
The nontrivial zeros lie in \(0<\Re s<1\), where
\(\pi^{-s/2}\Gamma(s/2)\) is holomorphic and nonzero
\cite[\S\S25.10(i), 5.2(i)]{dlmf}. Riemann's functional equation makes
\(\pi^{-s/2}\Gamma(s/2)\zeta(s)\) invariant under \(s\mapsto1-s\)
\cite[Wilkins translation, pp.~2--3]{riemann-zeta}. A zero with
\(0<\Re s<1/2\) would give a zero in the excluded right half of the strip.
This proves Theorem~\ref{thm:riemann-hypothesis}.

\end{document}